\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\usepackage{booktabs,tabularx,longtable,indentfirst}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Alternative Constructions of the Local Langlands Correspondence and Applications to Automorphic Tensor Products}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Alternative Constructions of the Local Langlands Correspondence\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\AddToHook{cmd/section/before}{\Needspace{6\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{6\baselineskip}}
\AddToHook{cmd/subsubsection/before}{\Needspace{5\baselineskip}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\different}{\mathfrak d}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\Art}{\mathrm{Art}}
\newcommand{\rec}{\mathrm{rec}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\St}{\mathrm{St}}

\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\widetilde}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\ur}{\mathrm{ur}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}

\newcommand{\Rea}{\operatorname{Re}}

\title{Alternative Constructions of the Local Langlands Correspondence and Applications to Automorphic Tensor Products}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\maketitle

\begin{abstract}
We present alternative constructions of the local Langlands
correspondence for $\GL_n$ over finite extensions of $\Q_p$,
following arguments of \textit{constantterm}. The correspondence
is due to Harris and Taylor and to Henniart. Scholze later
gave another proof. Simultaneous global tests give an injection
from irreducible Weil representations to supercuspidal
representations. We prove surjectivity in two ways, by
Henniart's numerical theorem and by cyclic base change.
In the reverse direction we recover the Weil character from
cohomological traces of powers of Frobenius composed with inertia.
We specify where these arguments use the geometric results of
Harris and Taylor and of Scholze.

Over every CM or totally real field we prove that two isobaric
sums of arbitrary ranks admit a unique weak automorphic tensor
product. We realize the tensor of the local parameters, including
monodromy, at all finite places simultaneously in an automorphic
subquotient. The proof constructs tensor products in two families
of prime ranks by cyclic induction and congruences, then applies
a restricted converse theorem twice.

Over the same fields we prove that a unitary cuspidal automorphic
representation tempered at one place is tempered everywhere.
We obtain the generalized Ramanujan conjecture through rank six
and in rank seven when a fixed unitary Hecke character contributes
a Satake eigenvalue at almost every finite place. We also give
a separate analytic criterion for weak tensor products over
arbitrary number fields.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\sectionopening{In this section, we compare alternative constructions
of the local Langlands correspondence and state their applications
to automorphic tensor products. We fix notation in
Section~\ref{sec:notation} and outline the proofs in
Section~\ref{sec:outlines}.}

Let $K$ be a finite extension of $\Q_p$. The theorem of Harris and
Taylor~\cite[Thm.~A, pp.~1--2]{HT99}, \cite{HT01} and Henniart~\cite{Hen00} identifies, in
particular, the following two sets of isomorphism classes.
\[
 \{\text{supercuspidals of }\GL_n(K)\}
 \ \longleftrightarrow\
 \{\text{irreducible }n\text{-dimensional representations of }W_K\}.
\]
Scholze~\cite[Thms.~1.2, 12.3 and 14.1]{Sch} subsequently gave a
different proof. We use his geometric trace comparison in
the construction of Galois representations below.
In rank one the map is given by local class field theory.
In higher rank the local factors of pairs characterize the map.
Our first question is how to construct it and verify these identities
without invoking the existence of the correspondence in higher rank.

We reconstruct arguments of \textit{constantterm}~\cite{CT}.
The constructions in Section~\ref{sec:intro-constructions} give
alternative proofs of the same correspondence. They share several
ingredients with the classical proofs. In particular, Henniart's
numerical theorem enters one proof of surjectivity, and the geometry
of Shimura varieties enters the construction by traces.
Section~\ref{sec:comparison-cyclic} specifies these dependencies.

Our second question is global. Given two cuspidal representations
$\pi,\sigma$ of ranks $n,m$ over a number field $F$, when do the
local parameters
\[
           \rec_{F_v}(\pi_v)\otimes\rec_{F_v}(\sigma_v)
\]
come from an automorphic representation of $\GL_{nm}(\A_F)$?
Strong multiplicity one determines the cuspidal summands of a
possible transfer from its Euler factors at almost all places.
Over CM and totally real fields, Theorem~\ref{th:intro-transfer}
proves existence in arbitrary ranks and specifies the local
components one can prescribe simultaneously.
Theorem~\ref{th:intro-tempered} applies these tensor products
to temperedness. The key step in both proofs is
Proposition~\ref{prop:intro-marked}, which constructs products
for two families of cuspidal representations of prime ranks.

\subsection{The local Langlands correspondence}\label{sec:intro-local}

\sectionopening{In this subsection, we state the local theorem in
the normalization of Sections~\ref{sec:art}--\ref{sec:llc}.
The character calculation in Section~\ref{sec:char} fixes the direction
of Frobenius.}

Let $\Phi$ denote geometric Frobenius, $I_K$ inertia, $q$ the
cardinality of the residue field and $\varpi$ a uniformizer.
Write $a_K:W_K\to K^\times$ for the inverse of reciprocity on
the abelianization. For unramified $\chi$,
\[
 \chi(a_K(\Phi))=\chi(\varpi),\qquad
 L(s,\chi)=(1-\chi(\varpi)q^{-s})^{-1}.
\]
Write $\nu(w)=|a_K(w)|_K$. A Weil--Deligne parameter $D=(r,N)$
consists of a smooth Weil representation with semisimple Frobenius
and a nilpotent endomorphism satisfying
\[
 r(w)Nr(w)^{-1}=\nu(w)N,\qquad
 L(s,D)^{-1}=\det(1-q^{-s}r(\Phi)\mid(\ker N)^{I_K}).
\]
We take isomorphism classes on both sides of the correspondence.

\begin{theorem}[Harris--Taylor and Henniart, with a later proof by Scholze]\label{th:intro-local}
For every $n\ge1$ there is a bijection
\[
 \rec_K:\Irr(\GL_n(K))\longrightarrow
       \{D:\dim D=n\}.
\]
It sends supercuspidal representations to irreducible Weil
representations with $N=0$, and $\chi$ to $\chi\circ a_K$ in rank one.
It respects twists and duality, and
$\det\rec_K(\pi)=\omega_\pi\circ a_K$.
For generic $\pi,\tau$ of any positive ranks and any nontrivial
additive character $\psi$ of $K$, put $D=\rec_K(\pi)\otimes\rec_K(\tau)$.
Then
\[
 L(s,\pi\times\tau)=L(s,D),\qquad
 \eps(s,\pi\times\tau,\psi)=\eps(s,D,\psi).
\]
Together with the quotient rules of Theorem~\ref{th:llc}, these
properties determine $\rec_K$ uniquely, and $\rec_K$ commutes with
isomorphisms of local fields.
\end{theorem}
For Scholze's proof on supercuspidals see
\cite[Thms.~1.2, 12.3 and 14.1]{Sch}. His Theorem~14.1 compares
factors on the free group generated by supercuspidals. For a
general quotient one must retain the strings and their monodromy.
For the characterization in the supercuspidal case see
Henniart~\cite[\S\S1.3--1.4, pp.~589--590]{Hen}. For the passage to all
irreducible representations, Theorem~\ref{th:llc} gives
\[
 \rec_K\bigl(J(\St_{a_1}(\sigma_1),\ldots,\St_{a_k}(\sigma_k))\bigr)
       =\bigoplus_i\rec_K(\sigma_i)\otimes S_{a_i}.
\]
Here $J$ denotes the ordered Langlands quotient, the $\sigma_i$
include the twists, and $S_a$ is the centered string of length $a$.
Thus it suffices to construct the correspondence on supercuspidals
and compare their pair factors. Proposition~\ref{prop:pair-blocks}
gives the calculation for two strings.

\subsection{Alternative constructions in the supercuspidal case}\label{sec:intro-constructions}

\sectionopening{In this subsection, we distinguish two problems.
Starting with a Weil representation, one must construct a
supercuspidal representation and prove that every supercuspidal
occurs. Starting with a supercuspidal representation, one must
recover an irreducible Weil character. We treat the two directions
in Sections~\ref{sec:sim}--\ref{sec:towers} and
\ref{sec:pointwise}, respectively.}

\proofstep{From Weil representations to supercuspidals}

The first construction starts with an irreducible Weil representation
$R$. After an unramified twist it factors through a finite Galois
group. Brauer induction expresses its character as an integral
linear combination of characters induced from lines. The difficulty
is to obtain a single supercuspidal representation from this
difference of sums.

\begin{theorem}[Simultaneous global tests]\label{th:intro-tests}
Using the weak induction of Proposition~\ref{prop:multiple},
Henniart's numerical theorem~\cite[Thm.~1.2]{Num} and the factor
theorems of Sections~\ref{sec:recognition}--\ref{sec:sim}, one obtains
a bijection $R\mapsto\pi(R)$ from irreducible Weil representations
to supercuspidal representations. It preserves rank, twists and
duality, and for every pair $R,U$,
\[
 \gamma(s,\pi(R)\times\pi(U),\psi)=
 \gamma(s,R\otimes U,\psi).
\]
The $L$- and epsilon factors agree separately.
\end{theorem}
Theorem~\ref{th:sim} proves this assertion. The simultaneous tests
give an injection and compare the pair factors. Henniart's
numerical theorem~\cite[Thm.~1.2]{Num} turns the injection into
a bijection. This use of the numerical theorem of 1988 is distinct
from invoking the correspondence proved in~\cite{Hen00}.

\proofstep{Surjectivity by cyclic base change}
The alternative in Theorem~\ref{th:tower} keeps the finite
comparisons and replaces the count by descent through a tower.
The key fact is the following termination theorem, familiar from
Henniart's cyclic base change theorem
\cite[\S1, pp.~138--139]{Hen90} and from
Scholze~\cite[\S12, pp.~30--31]{Sch}.

\begin{theorem}[Cyclic base change]\label{th:intro-cyclic}
Let $\pi$ be supercuspidal on $\GL_n(K)$, $n>1$. There is a tower
\[
 K=K_0\subset K_1\subset\cdots\subset K_b,\qquad
 [K_i:K_{i-1}]\ \text{prime},\quad K_i/K_{i-1}\ \text{cyclic},
\]
such that the successive base change of $\pi$ to $K_b$ is no
longer supercuspidal.
\end{theorem}
The proof of Theorem~\ref{th:first-stop} uses a trace at one
geometric Frobenius. Theorem~\ref{th:tower} then uses the regular
representation of a finite Galois group to prove surjectivity.
For $p\nmid n$, Corollary~\ref{cor:tower-tame} gives a separate
proof of bijectivity. Its uniqueness assertion extends to
$n\le 2p-1$, including $n=p$.

\proofstep{From supercuspidals to Weil representations}
The geometric construction uses the work of Harris and
Taylor~\cite{HT01} and the local test functions and point count of
Scholze~\cite[\S\S2,8--9, Thm.~9.3]{Sch}. Instead of evaluating
the trace at Frobenius alone, we retain the inertia element $i$ in
$\Phi^j i$. This is
essential at ramified places.

\begin{theorem}[The Weil character from cohomology]\label{th:intro-trace}
For a supercuspidal representation $\pi$ of rank $n$, the normalized
traces of Proposition~\ref{prop:point-W} satisfy
\[
 u_{K,m}(\{\pi\},\Phi^j i)
   =\tr\mathcal W_K(\pi)(\Phi^j i)
       \qquad(j\ge1,\ i\in I_K)
\]
at each level $m$ where the normalizing denominator is nonzero.
The class $\mathcal W_K(\pi)$ is a single irreducible Weil
representation of dimension $n$ with multiplicity one. It is
independent of the coefficient prime $\ell\ne p$ and the embedding
$\iota:\overline{\Q}_\ell\simeq\C$. The map $\pi\mapsto\mathcal W_K(\pi)$
is a bijection with the pair identities of Theorem~\ref{th:intro-local}.
\end{theorem}
Proposition~\ref{prop:point-W} first gives a positive rational
combination of irreducible characters. Theorem~\ref{th:point-before}
gives the bijection before the full epsilon comparison.
Theorem~\ref{th:point-correspondence} proves the assertions on
the factors and the auxiliary choices. Uniqueness in
Theorem~\ref{th:llc} identifies the two directions:
\[
          \mathcal W_K(\pi(R))\simeq R,\qquad
          \pi(\mathcal W_K(\sigma))\simeq\sigma
\]
for irreducible $R$ and supercuspidal $\sigma$.

For a conjugate self-dual cuspidal $\Pi$ of rank $n$ and algebraic
infinitesimal character over a CM field $F$, with a supercuspidal
component at some finite place, Theorems~\ref{th:point-patch}
and~\ref{th:point-full} recover monodromy as well. For every
finite $v\nmid\ell$ they give
\[
 \iota\,\WD^{\rm F\text{-}ss}(R_\Pi|_{G_{F_v}})
 \simeq\rec_{F_v}(\Pi_v)\otimes\nu_v^{(1-n)/2}.
\]
Here $R_\Pi$ is the $n$-dimensional Galois representation of
Theorem~\ref{th:point-patch}. The identity includes the nilpotent
operator at ramified places.

\subsection{Isobaric sums and Rankin--Selberg products}\label{sec:intro-global}

\sectionopening{In this subsection, we recall two classical results.
The proofs in Part~\ref{part:autom} apply with any construction
of Theorem~\ref{th:intro-local}. The first result gives uniqueness
in the tensor product problem of Section~\ref{sec:intro-converse}.}

Let $F$ be a number field, $\A_F$ its ring of adeles and
$A=\{\pi_i|\det|_{\A_F}^{t_i}\}_{i=1}^k$ a multiset of unitary
cuspidal representations $\pi_i$ with real twists $t_i$.
Let $\Pi(A)$ denote the restricted tensor product of the ordered
local quotients of Section~\ref{sec:sum}.
In this introduction $D_v$ denotes the full local parameter
(written $\mathcal D_v$ below), including monodromy at finite places.

\begin{theorem}[Isobaric sums and strong multiplicity one]\label{th:intro}
The representation $\Pi(A)$ occurs as an irreducible automorphic
subquotient. Its parameter at every place $v$ is
\[
 D_v(A)=\bigoplus_i D_v(\pi_i)\nu_v^{t_i}.
\]
For any two such multisets,
\[
 \begin{aligned}
 A=B &\ \Longleftrightarrow\ \Pi(A)\simeq\Pi(B)\\
     &\ \Longleftrightarrow\ L(s,\Pi(A)_v)=L(s,\Pi(B)_v)
                    \quad\text{for almost all finite }v .
 \end{aligned}
\]
Equality includes all twists and multiplicities.
\end{theorem}
Theorem~\ref{th:sum} gives automorphic occurrence and the parameter
formula. For strong multiplicity one, Theorem~\ref{th:strong} uses
the argument of Jacquet and Shalika~\cite[\S\S4.1--4.4, pp.~804--809]{JS}
at the least real exponent.

Suppose now that all real twists in $A,B$ vanish. For a cuspidal
class $\rho$ write $m_A(\rho)$ for its multiplicity in $A$, and
put $\nu=|\det|_{\A_F}$. Put $\mathcal D_v=D_v(A)\otimes D_v(B)$ and $d=\dim\mathcal D_v$.

\begin{theorem}[Conductor and boundary poles]\label{th:intro-poles}
The completed product $\Lambda(s,\mathcal D)=\prod_v L(s,\mathcal D_v)$
continues meromorphically and satisfies
\[
 \begin{aligned}
 \Lambda(s,\mathcal D)&=W C^{1/2-s}\Lambda(1-s,\mathcal D^\vee),\\
 C&=|\operatorname{disc}F|^d\prod_{v<\infty}q_v^{a(\mathcal D_v)},
          \qquad |W|=1 .
 \end{aligned}
\]
For $t\in\R$,
\[
 -\ord_{s=1+\ii t}\Lambda(s,\mathcal D)
   =\sum_{\rho\in\operatorname{supp}A}
      m_A(\rho)m_B(\rho^\vee\nu^{-\ii t}).
\]
\end{theorem}
See Theorem~\ref{th:complete} for the functional equation and the
nonvanishing on the boundary after cancellation of the poles.

For instance, if $A$ consists of two copies of $\rho$ and one
copy of a distinct unitary cuspidal representation $\eta$, the pole for $A\times A^\vee$
at $1$ has order $2^2+1^2=5$. The full comparison, including
cuspidal realizations and transport of local parameters, is
Theorem~\ref{th:comparison}.

\subsection{Existence of tensor products and converse theorems}\label{sec:intro-converse}

\sectionopening{In this subsection, we formulate the existence
problem left by Theorem~\ref{th:intro}. We distinguish the two
converse theorems discussed in Section~\ref{sec:outline-converse}.}

We call an isobaric sum over $F$ \emph{unitary} if each of its
cuspidal summands is unitary. For unitary cuspidal automorphic
representations $\pi_i$ of $\GL_{n_i}(\A_F)$ we write
\[
 X=\boxplus_{i=1}^k\pi_i,\qquad r(X)=\sum_{i=1}^k n_i,\qquad
 s_v(X)=\coprod_{i=1}^k s_v(\pi_i)
\]
at a common spherical place $v$. Repetitions count with multiplicity.
For instance, if $\pi$ has rank two and $\chi$ is a unitary
Hecke character, then $\pi\boxplus\pi\boxplus\chi$ has rank five.
Cuspidality is required of each summand.

An isobaric sum $A$ is a \emph{weak tensor}
of $X,Y$ if
\[
 s_v(A)=\{\alpha\beta:\alpha\in s_v(X),\ \beta\in s_v(Y)\}
                 \quad\text{for almost all finite }v .
\]
For example, two rank-two representations prescribe four eigenvalues
$\alpha_1\beta_1,\alpha_1\beta_2,\alpha_2\beta_1,\alpha_2\beta_2$.
The question is whether one isobaric sum of rank four realizes
these eigenvalues simultaneously.

One approach tests the proposed product against cuspidal
representations of larger rank. The following criterion makes
the required uniformity explicit.

\begin{theorem}[An analytic criterion for a weak tensor]\label{th:intro-line}
Let $X$ and $Y$ be nonempty isobaric sums of unitary cuspidal
automorphic representations over a number field $F$.
Put $r=r(X)r(Y)$ and choose an even integer
$m>8[F:\Q]r(r^2+r+1)$. Fix the auxiliary data and the set $S$
of Corollary~\ref{cor:triple-line}, with $Z=Y$.
There is a weak tensor with the prescribed spherical parameters
at every $v\notin S$ if and only if the following hold for the
testing cuspidal representations $\Omega$ of rank $m$ specified there.
\begin{enumerate}
\item The products
\[
 \mathcal F_\Omega(w)=
 \prod_{v\notin S}\ 
 \prod_{\substack{\alpha\in s_v(X),\,\beta\in s_v(Y)\\
                  \gamma\in s_v(\Omega)}}
 (1-\alpha^{-1}\beta^{-1}\gamma q_v^{-w})^{-1}
\]
extend to entire functions of finite order on vertical strips.
\item With $\sigma_0=1/2-h_0$, one constant $C$ works for all
levels, all $\Omega$ and all $t\in\R$ in the estimate
\[
 |\mathcal F_\Omega(\sigma_0+\ii t)|
    \le C |L_f(\sigma_0+\ii t',\Omega)|^r
       \quad\text{for some }t'\in[t-1,t+1].
\]
\end{enumerate}
\end{theorem}
This is Corollary~\ref{cor:triple-line}. The bound in part~2
is uniform in the level and the testing representation. For fields
obtained from a CM or totally real field by a tower of cyclic
extensions of prime degree, it follows for every allowed $S$ from
Proposition~\ref{prop:intro-marked}, Theorem~\ref{th:up-finite}
and the necessary direction of Corollary~\ref{cor:triple-line}.
We do not establish this bound over arbitrary number fields.
Theorem~\ref{th:finite-line} gives an equivalent condition on
finite sums. The applications below use a different converse
theorem, Corollary~\ref{cor:two-split-converse}. Its testing
representations have prescribed supercuspidal components at
split places and may ramify arbitrarily elsewhere.

\subsection{Tensor products and temperedness}\label{sec:intro-products}

\sectionopening{In this subsection, we state and prove the two
global applications. We first deduce them from
Proposition~\ref{prop:intro-marked} below, then prove that
proposition using Sections~\ref{sec:wt-end}--\ref{sec:grp21}.
Neither proof requires the uniform estimate in
Theorem~\ref{th:intro-line}.}

\begin{theorem}[Automorphic tensor products]\label{th:intro-transfer}
Let $F$ be a CM or totally real field.
Every two isobaric sums $X,Y$ over $F$ have a unique weak tensor
$A=X*Y$. At every finite place where both are spherical, $A$ is
spherical with the prescribed product parameters. There exists
an irreducible automorphic subquotient whose parameter at every
finite place is
\[
              D_v(X)\otimes D_v(Y),
\]
including monodromy. If $X,Y,A$ are unitary isobaric sums
(all real shifts of their cuspidal summands vanish), the ordered
quotient $\Pi(A)$ has this parameter at every place.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:intro-marked} supplies marked products
over every admissible field. In Proposition~\ref{prop:regular-product-adm}
the two applications of Corollary~\ref{cor:two-split-converse}
first remove the larger prime-rank test factor and then the smaller.
By Theorem~\ref{th:regular-product-exist}, descent
and the restoration of the real twists give an isobaric sum $A$
over $F$ satisfying
\[
 s_v(A)=\coprod_{\alpha\in s_v(X)}\coprod_{\beta\in s_v(Y)}
                   \{\alpha\beta\}
 \qquad\text{for almost all finite }v .
\]
Any other such sum has the same Satake multiset almost everywhere
and hence equals $A$ by Theorem~\ref{th:intro}.

Theorem~\ref{th:regular-product-finite}(1) extends the equality
to every finite place of common sphericity. Part~(2) of the same
theorem realizes all the prescribed finite components in a single
automorphic subquotient. If $X,Y,A$ are unitary, apply
Theorem~\ref{th:regular-product-all}(3) to obtain the asserted
identity for $\Pi(A)$ also at infinity. If either factor has
rank zero, the tensor is the empty sum and the parameter is zero.
\end{proof}

At a finite place, temperedness means that every real segment
center is zero. Equivalently, the restriction to $W_{F_v}$ of the
$W_{F_v}\times\mathrm{SL}_2(\C)$ parameter has bounded image.
For a spherical representation this says that all Satake roots
have modulus one. For a Steinberg representation with unitary
central character the segment is centered at zero even though
the associated Weil--Deligne representation in rank greater
than one has Frobenius roots of different moduli. At infinity
the real parts of all radial exponents must vanish.

\begin{theorem}[Temperedness]\label{th:intro-tempered}
Let $F$ be a CM or totally real field and $\pi$ a unitary cuspidal
automorphic representation of $\GL_n(\A_F)$.
\begin{enumerate}
\item If $\pi_{v_0}$ is tempered at some place $v_0$, then
$\pi_v$ is tempered at every place $v$.
\item If $n\le6$, then $\pi$ is tempered at every place.
\item For $n=7$ the same conclusion holds if a unitary Hecke
character $\chi$ satisfies
$\chi_v(\varpi_v)\in s_v(\pi)$ at almost all finite places.
In particular it holds if $\pi\simeq\pi^\vee\otimes\lambda$
for a Hecke character $\lambda$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:intro-marked} the marked products required
in Sections~\ref{sec:regular-product}--\ref{sec:grp26} exist.
Theorem~\ref{th:intro-transfer} supplies every tensor power
$\pi^{*m}$. By Theorem~\ref{th:regular-product-height} the number
\[
 c(\pi)=\max_{\alpha\in s_v(\pi)}\log_{q_v}|\alpha|
\]
is independent of the spherical finite place $v$.
Theorem~\ref{th:regular-product-all}(2) gives, for any place $v_0$,
\[
 \pi_{v_0}\text{ tempered}\quad\Longleftrightarrow\quad
 c(\pi)=0\quad\Longleftrightarrow\quad
 \pi_v\text{ tempered for every }v .
\]
This proves part~(1).

Suppose $c(\pi)>0$. By Proposition~\ref{prop:regular-product-square}
its multiplicity $k$ satisfies $3\le k\le\lfloor n/2\rfloor$.
Thus $n\ge6$. Theorem~\ref{th:regular-product-six} excludes $n=6$,
and Theorem~\ref{th:regular-product-seven} excludes $n=7$ under
the stated character condition. Indeed, either finite-place
conclusion forces $c(\pi)=0$ at a spherical place.

Finally suppose $n=7$ and $\pi\simeq\pi^\vee\otimes\lambda$.
Then $\omega_\pi^2=\lambda^7$, so $\lambda$ is unitary.
At a common spherical place put $b=\lambda_v(\varpi_v)$.
The multiset $s_v(\pi)$ is stable under $\alpha\mapsto b/\alpha$.
Remove pairs of product $b$ until a single root remains.
This is possible since the fixed roots are $\pm\sqrt b$ and
exactly one of their multiplicities is odd. The remaining root is
$\omega_{\pi,v}(\varpi_v)b^{-3}$. Thus $\chi=\omega_\pi\lambda^{-3}$
satisfies part~(3).
\end{proof}

Over these fields a non-tempered unitary cuspidal representation
$\pi$ of rank seven would satisfy
\[
 \pi*\pi^\vee=1\boxplus R,\qquad
 R\simeq R^\vee,\qquad r(R)=48
\]
with $R$ a single unitary cuspidal representation, by Theorems~\ref{th:regular-product-all}
and~\ref{th:seven-simple}. The square argument alone does
not exclude this case.

\proofstep{Relation with the general Ramanujan conjecture}
The generalized Ramanujan conjecture predicts temperedness
in every rank. Part~(1) has no rank restriction. The bounds
in parts~(2) and~(3) describe the range in which our argument
supplies a tempered place without assuming one.
Theorem~A(1) of the companion paper \cite{LiuRam} treats
all ranks over arbitrary number fields. Its conclusion implies every
temperedness assertion of Theorem~\ref{th:intro-tempered},
and gives temperedness in rank seven without the character
hypothesis. Its first proof uses weak tensor products over
general number fields, a finite-place temperedness theorem
and a separate argument at infinity. That paper cites the
local correspondence in the earlier version of the present
work. Here the direction of the argument is
\[
 \text{tensor transfer over CM and totally real fields}
 \ \Longrightarrow\ 
 \text{propagation of temperedness}.
\]
We obtain the low-rank conclusions by analyzing the square
with the contragredient. Theorem~A of \cite{LiuRam} is used
only for comparison. In particular neither the construction
of tensor products nor the exclusion of non-tempered
representations in the stated ranks depends on it.

\proofstep{The prime-rank construction}
We use the notation $\mathcal T(T,d)$ of
Section~\ref{sec:wild-auxiliary-tensor} for the family of unitary
conjugate self-dual cuspidal representations with prescribed
supercuspidal classes $T$ and centered weight steps $d$.
Ramification away from the marked places is unrestricted.

\begin{proposition}[Existence of marked products]\label{prop:intro-marked}
Let $k$ be an admissible CM field as in
Section~\ref{sec:wild-auxiliary-tensor}, let $p<p'$ be odd primes,
and let $S$ be a finite set of places of $k$. There exist
distinguished types $T,T'$ of ranks $p,p'$ on a common set of
representatives of at least two split pairs, with both places
of every pair outside $S$, having the following property.
For every $H>0$ there are positive integral steps $d_\phi,d'_\phi$,
constant on conjugate pairs of embeddings, such that
\[
 d_\phi\ge H,\qquad d'_\phi\ge p d_\phi
\]
and every pair in $\mathcal T(T,d)\times\mathcal T(T',d')$
admits an isobaric weak tensor over $k$.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:marked-choice} to choose three completely split
rational primes outside the primes below $S$, with the order
bounds of Section~\ref{sec:wt-end}. At every pair above these
primes choose the simultaneous types there. This fixes $T,T'$
before $H$ is given.

Theorem~\ref{th:pd-strict} proves the crystalline component
assertion $(\mathrm C_0)$. The geometric comparisons in
Proposition~\ref{prop:aux-geo} and the residual image and component
calculations in Lemmas~\ref{lem:aux-image} and~\ref{lem:aux-common}
permit the use of Theorem~\ref{th:any-lift} in
Theorem~\ref{th:aux-transfer}. Starting with the known product
of Lemma~\ref{lem:wt-start}, Theorem~\ref{th:wt-test} uses this
transfer along the congruences and Theorem~\ref{th:one-descent}
to return to $k$. Section~\ref{sec:conditional-table} details
the order of these arguments and the external results used.

Given $H>0$, choose an integer $s\ge H$ prime to $pp'$ and set
\[
 d_\phi=s,\qquad d'_\phi=p^2s\qquad\text{for every }\phi .
\]
Then $p\nmid d_\phi$, $p'\nmid d'_\phi$ and $d'_\phi\ge p d_\phi$.
Thus Theorem~\ref{th:wt-test} applies with the same steps to
every pair in the two families. The auxiliary extensions and
coefficient primes may vary with the pair. The prescribed types
and both weight steps are fixed before the pair is chosen.
\end{proof}

\proofstep{Related work}
OpenAI's papers on the arithmetic tensor curve
\cite{openaiATC4,openaiATC7,openaiATC8} give a different approach
to global reciprocity, tensor products and temperedness.
Their local compatibility theorem uses the classical local
correspondence~\cite[Thm.~1.1 and \S2.2]{openaiATC8}.
We use none of these papers in our proofs. We compare the precise
statements in Section~\ref{sec:related-curve}.

\proofstep{Organization of the proofs}
Parts~\ref{part:local} and~\ref{part:autom}, together with
Part~\ref{part:comparison}, give the global comparison using the
classical local theorem. Parts~\ref{part:cyclic} and~\ref{part:cyclicbc}
give the simultaneous tests and the cyclic argument.
Parts~\ref{part:trace} and~\ref{part:integralclass} construct the
Weil character and recover monodromy.

Parts~\ref{part:converse}--\ref{part:cmtower} develop the converse
theorems and the comparison on unitary groups.
Parts~\ref{part:weak} and~\ref{part:definite} specify the local
conditions on weak tensors. Parts~\ref{part:hecke}--\ref{part:polygons}
treat the Hecke algebras, congruences and crystalline lifts used
in Corollary~\ref{cor:marked-steps}. The last two applications are
Theorems~\ref{th:intro-transfer} and~\ref{th:intro-tempered}.

\proofstep{Acknowledgments}
The proof strategies presented here are due to the anonymous author
\textit{constant\-term}~\cite{CT}. In view of the bearing of these
statements on the Langlands program, we anticipate that shorter and
more streamlined proofs will follow. This paper is intended to provide
a readable account of these proofs to facilitate examination and
verification by experts. The author thanks Freydoon Shahidi and
Dihua Jiang for their encouragement, helpful comments and suggestions.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning and auditing.

\section{Notation and preliminaries}\label{sec:notation}

\sectionopening{In this section, we fix the conventions for
Sections~\ref{sec:art}--\ref{sec:arch} and the notation for
isobaric sums in Sections~\ref{sec:forms}--\ref{sec:completed}.
Representations are over $\C$ unless a coefficient field is specified.}

\subsection{Absolute values and additive characters}\label{sec:not-places}

\sectionopening{In this subsection, we choose compatible local
characters. Proposition~\ref{prop:globalpsi} proves the resulting
adelic character is trivial on $F$.}

Let $K=F_v$. At a finite place write $\OO=\OO_K$, $\pp=\pp_K$,
$k=\OO/\pp$, $q=\#k$ and choose a uniformizer $\varpi$.
We normalize the absolute values by
\[
 v(\varpi)=1,\qquad |x|_v=q^{-v(x)},\qquad
 |x|_\R=|x|,\qquad |z|_\C=z\bar z .
\]
For $x\in\A_F^\times$ put $|x|_\A=\prod_v|x_v|_v$.
If $v\mid p$, write $\{y\}_p$ for the representative of
$y+\Z_p$ in $\Z[1/p]\cap[0,1)$. Set
\[
 \psi_v^0(x)=
 \begin{cases}
 \exp\bigl(-2\pi\ii\{\Tr_{K/\Q_p}x\}_p\bigr),&v\mid p,\\
 \exp\bigl(2\pi\ii\Tr_{K/\R}x\bigr),&v\mid\infty ,
 \end{cases}
 \qquad \psi_v^c(x)=\psi_v^0(cx)\quad(c\in F^\times).
\]
For a nontrivial additive character $\psi$ of $K$ we take $dx$
self-dual for $\widehat f(y)=\int_K f(x)\psi(xy)\dd x$.
At a finite place our convention for the conductor exponent is
\[
 \{y\in K:\psi(y\OO)=1\}=\pp^{-b(\psi)},\qquad
 b(\psi_v^c)=v(\different_{K/\Q_p})+v(c).
\]
In particular $b(\psi_v^0)=0$ at the unramified places of $F/\Q$.
We give $\OO^\times$ multiplicative measure one.

\subsection{Weil groups and local factors}\label{sec:not-weil}

\sectionopening{In this subsection, we record the conventions for
reciprocity and monodromy. They determine the signs and shifts in
Sections~\ref{sec:char} and~\ref{sec:wd}.}

For $K$ nonarchimedean let $I_K\subset W_K$ denote inertia.
Write $\Frob_q(x)=x^q$ on $\bar k$. For $w\in W_K$ put
\[
 w|_{\bar k}=\Frob_q^{d(w)},\qquad \nu(w)=q^{d(w)},\qquad
 a_K(w)=\Art_K^{-1}([w]).
\]
We use geometric reciprocity. Thus for a lift $\Phi$ of
$\Frob_q^{-1}$, Lemma~\ref{lem:art} and \eqref{eq:artnorm} give
\[
 \nu(\Phi)=q^{-1},\qquad
 a_K(\Phi)\in\varpi\OO^\times,\qquad
 |a_K(w)|_v=\nu(w).
\]
In particular $\chi(a_K(\Phi))=\chi(\varpi)$ for unramified
$\chi$. For arbitrary $\chi$ the corresponding Weil character
is $\chi\circ a_K$.

Our Weil--Deligne parameters $D=(r,N)$ are Frobenius semisimple.
For $u\in\C$ put
\[
 r(w)Nr(w)^{-1}=\nu(w)N,\qquad D(u)=(r\nu^u,N),\qquad
 P_D(T)=\det(1-T\,r(\Phi)\mid(\ker N)^{I_K}).
\]
Here $T$ is an indeterminate. At an infinite place we use
semisimple representations of $W_\R$ or $W_\C$, with the norm
induced by the absolute values of Section~\ref{sec:not-places}.
At every place put
\[
 \gamma(s,D,\psi)
 =\eps(s,D,\psi)\frac{L(1-s,D^\vee)}{L(s,D)} .
\]

\begin{lemma}\label{lem:not-twists}
At a finite place, for parameters $D,D'$ and $u,u'\in\C$,
\begin{align*}
 P_{D(u)}(T)&=P_D(q^{-u}T),&
 P_{D\oplus D'}(T)&=P_D(T)P_{D'}(T),\\
 (D(u))^\vee&=D^\vee(-u),&
 D(u)\otimes D'(u')&=(D\otimes D')(u+u').
\end{align*}
If $D$ and $D'$ are unramified with Frobenius eigenvalues
$(\alpha_i)_i$ and $(\beta_j)_j$, respectively, then
\[
 P_{D(u)\otimes D'(u')}(T)
      =\prod_{i,j}(1-\alpha_i\beta_j q^{-u-u'}T).
\]
\end{lemma}
\begin{proof}
Twisting preserves $(\ker N)^{I_K}$ and multiplies $r(\Phi)$
by $q^{-u}$. Kernels and invariants commute with direct sums.
For the dual and the tensor the monodromy operators are
$-{}^tN$ and $N\otimes1+1\otimes N'$, respectively. The Weil
actions give the indicated twists. In the unramified case $N=N'=0$
and inertia is trivial. The last formula follows by tensoring
Frobenius eigenbases.
\end{proof}

For ramified parameters one takes inertia invariants after
tensoring. For instance, if $\chi$ is ramified, then
\[
 P_\chi(T)=P_{\chi^{-1}}(T)=1,\qquad
 P_{\chi\otimes\chi^{-1}}(T)=1-T .
\]

\subsection{Normalized induction and isobaric sums}\label{sec:not-sum}

\sectionopening{In this subsection, we specify the induction and
duality conventions used in Theorem~\ref{th:llc} and in the
construction of $\Pi(A)$ in Section~\ref{sec:sum}.}

Put $G_n=\GL_n(K)$ and $\nu(g)=|\det g|_v$. For the standard
parabolic $P=MU$ with Levi factors $G_{n_i}$ write
\[
 \pi_1\times\cdots\times\pi_k
  =\Ind_P^{G_n}\bigl(\delta_P^{1/2}
              (\pi_1\boxtimes\cdots\boxtimes\pi_k)\bigr),
 \qquad n=\sum_i n_i ,
\]
where $\Ind$ on the right is ordinary induction. Thus
\[
 f(mug)=\delta_P(m)^{1/2}
       \bigl(\bigotimes_i\pi_i(m_i)\bigr)f(g),
 \qquad m=(m_i)\in M,\quad u\in U .
\]
A standard module has essentially square-integrable factors in
decreasing order of real exponents. For $\St_a(\sigma)$ we use the
quotient of the increasing induction in Theorem~\ref{th:llc}.
At infinity we take compact-finite vectors.

On $\GL_n(\A_F)$ put $\nu(g)=|\det g|_\A$. For a cuspidal
representation $\sigma$ of positive rank, Section~\ref{sec:forms}
gives
\[
 \sigma=\rho\nu^x,\qquad \rho\text{ unitary},\quad
 |\omega_\sigma(z)|=|z|_\A^{nx}\quad(z\in\A_F^\times),\quad x\in\R.
\]
We write $m_A(\sigma)$ for the multiplicity of $\sigma$ in $A$,
$r(A)=\sum_\sigma m_A(\sigma)r(\sigma)$ for its rank, and
$A^\vee$ for the multiset with entries $\sigma^\vee$.
We call $A$ unitary if every $x$ is zero. The empty sum has rank
zero, parameter zero and all factors equal to one.

For two finite multisets, $L(s,A\times B)$ denotes the product of
the factors for ordered pairs of entries. A contragredient, when
intended, is written explicitly. A superscript $S$ omits the
places in $S$ and a subscript $f$ denotes the finite part.
At a common spherical place write $s_v(A)$ for the multiset in
\[
      L(s,\Pi(A)_v)^{-1}
        =\prod_{\alpha\in s_v(A)}(1-\alpha q_v^{-s}).
\]
Thus the $\alpha$ are the eigenvalues of geometric Frobenius,
with multiplicities.

\section{Outlines of proofs}\label{sec:outlines}

\sectionopening{In this section, we give the proof of the
multiplicity formula used in Section~\ref{sec:strong} and outline
the constructions of Parts~\ref{part:cyclic}--\ref{part:smallrank}.
Only the first subsection is needed for the proof of
Theorem~\ref{th:intro}.}

\subsection{The comparison for isobaric sums}\label{sec:outline-comparison}

\sectionopening{In this subsection, we explain the passage from
the supercuspidal correspondence to Theorem~\ref{th:intro}.
We use the notation of Section~\ref{sec:not-sum}.}

Let $\sigma$ be supercuspidal over $K$ and let $S_a$ be the
centered string of length $a$ of Section~\ref{sec:llc}.
The two quotient rules of Theorem~\ref{th:llc} give
\[
 \St_a(\sigma)\nu^u \longmapsto
     \bigl(\rec_K(\sigma)\otimes S_a\bigr)(u),\qquad
 J(\delta_1,\ldots,\delta_k)\longmapsto
     \bigoplus_i\rec_K(\delta_i).
\]
Here $J$ denotes the quotient in decreasing order of exponents.
For a pair of generic representations, the comparison of local
factors follows by multiplicativity and Proposition~\ref{prop:pair-blocks}.
Theorem~\ref{th:sum} identifies the local quotients occurring
globally. It remains to recover their cuspidal summands.

\begin{proposition}[Multiplicity at the least exponent]\label{prop:outline-pole}
Let $A,B$ be finite multisets of cuspidal classes, and put
\[
 m(\rho,x)=m_A(\rho\nu^x)-m_B(\rho\nu^x)
       \qquad(\rho\text{ unitary cuspidal},\ x\in\R).
\]
Suppose that $m(\rho,x)=0$ for $x<x_0$. Let $S$ be a finite set containing the
infinite places and all places of ramification of $A,B$ and
a fixed unitary cuspidal representation $\tau$. Then
\begin{equation}\label{eq:outline-pole}
 \lim_{h\downarrow0} h^{m(\tau,x_0)}
   \frac{L^S(1-x_0+h,A\times\tau^\vee)}
        {L^S(1-x_0+h,B\times\tau^\vee)}
       \ \in\ \C^\times ,
\end{equation}
where common factors are cancelled before evaluation.
\end{proposition}
\begin{proof}
For $h>0$ the quotient after cancellation is
\[
 \prod_{m(\rho,x)\ne0}
    L^S(1+h+x-x_0,\rho\times\tau^\vee)^{m(\rho,x)} .
\]
Every factor with $x>x_0$ has a finite nonzero limit by absolute
convergence. For $x=x_0$ the boundary theorem of Jacquet--Shalika
and Shahidi gives
\[
 \lim_{h\downarrow0}
 h^{\mathbf1_{\rho\simeq\tau}}
 L^S(1+h,\rho\times\tau^\vee)\in\C^\times
\]
by \cite[\S3.2, Props.~3.3,3.6 and Thm.~3.7,
pp.~794--795,802--804]{JS} and
\cite[Thm.~5.2, p.~353]{Sha81}. Multiplication proves
\eqref{eq:outline-pole}, including negative multiplicities.
\end{proof}

If $s_v(A)=s_v(B)$ for $v\notin S$, Lemma~\ref{lem:not-twists}
makes the quotient in \eqref{eq:outline-pole} equal to $1$.
The least exponent of a nonzero difference would therefore satisfy
$m(\tau,x_0)=0$ for every $\tau$. This is the least-exponent
argument of Jacquet and Shalika~\cite[\S\S4.1--4.4, pp.~804--809]{JS}.
For the completed product Theorem~\ref{th:complete} also uses
meromorphic continuation to obtain the precise pole orders.

\subsection{Two proofs of surjectivity}\label{sec:outline-cyclic}

\sectionopening{In this subsection, we compare the two proofs
of surjectivity in Theorems~\ref{th:sim} and~\ref{th:tower}.
Both begin with an injection from Weil classes to supercuspidal
classes. The first uses Henniart's count and the second uses
cyclic descent.}

After unramified twists, a finite family of irreducible Weil
representations factors through a common finite Galois group.
We apply Brauer induction to this group. Proposition~\ref{prop:multiple} uses a positive multiple of
the Frobenius data in the cohomology of unitary groups. Comparison
of supports and twists of high conductor remove the multiplicity
and the scalar in the local functional equations. We use this
proposition since the general Galois attachment theorem invoked
in Proposition~\ref{prop:cyc} uses the local correspondence.
Proposition~\ref{prop:uniform} treats both conductor parities.
Proposition~\ref{prop:split-test} gives the local conditions that
can be imposed simultaneously.

Theorem~\ref{th:sim} uses Henniart's numerical theorem~\cite{Num}
for surjectivity. In Theorem~\ref{th:tower} we use instead a tower
of cyclic extensions of prime degree. For a finite Galois
extension $M/K$ the regular representation gives, by \eqref{eq:adjreg},
\[
 [C_M,S]=[\{1_M\},B_*S].
\]
Here $S$ is a supercuspidal support, $B_*S$ its successive lift,
$C_M$ the support corresponding to $\C[\Gal(M/K)]$, and the
brackets pair multiplicities. To prove surjectivity by this method we need termination, as in
Lemma~\ref{lem:stop}. Corollary~\ref{cor:bcomp} gives compatibility
with cyclic lifting. Proposition~\ref{prop:rankdrop} describes the
successive decreases of the sum of squared ranks.

Scholze's theorem~\cite[Thm.~12.1(ii),(iv),(v)]{Sch} gives one proof
of this lemma. Proposition~\ref{prop:sch-geometric-input}
supplies the cohomological trace required for part (ii),
including the case of generalized Speh representations.
The proof of part (iv) is given after Theorem~\ref{th:tower}.
Another proof uses Henniart's cyclic base change theorem of 1990,
\cite[\S1, pp.~138--139]{Hen90}. In Section~\ref{sec:towers}
we also derive the required rank drop from the essentially
ramified construction and the numerical theorem of \cite{Num}.

For $p$ the residue characteristic, Jacquet--Langlands and the
local theorems of Arthur and Clozel give a third proof when
$p\nmid n$. Corollary~\ref{cor:tower-tame} gives, without the
numerical theorem or the book of Harris and Taylor,
\[
 \begin{array}{ll}
  p\nmid n&\Longrightarrow\ \text{bijectivity in rank }n,\\
  \lfloor n/2\rfloor<p&\Longrightarrow\ \text{uniqueness in rank }n.
 \end{array}
\]
The second assertion uses the local converse theorem of
Section~\ref{sec:local-converse}. In particular uniqueness for
$n=p$ does not settle surjectivity.

Sections~\ref{sec:ell-global}--\ref{sec:lab-adjoint} also deduce
cyclic transfer from the noninvariant trace comparison for
extensions split at infinity. The pair factors determine the
local map. The Whittaker-normalized character identity gives
descent on invariant classes and the adjoint induction formula,
including its epsilon factor. The trace formulas used here are
specified in Section~\ref{sec:range}.

\subsection{Cohomology and the local Weil representation}\label{sec:outline-trace}

\sectionopening{In this subsection, we outline the construction in
Part~\ref{part:trace}. We explain how the Frobenius trace used in
Theorem~\ref{th:first-stop} also determines the action of inertia.}

A fourth proof of Lemma~\ref{lem:stop} uses the geometric point
count of Scholze~\cite[Thm.~9.3]{Sch}, the two-place globalization
of Lemma~\ref{lem:first-produce} and the trace comparisons in
Sections~\ref{sec:first-orbital} and~\ref{sec:div-sep}. Killing
the finite inertia action on the cohomology space and then passing
to an unramified extension suffices. Theorem~\ref{th:first-stop}
requires neither a parameter for the initial representation nor
the numerical theorem. The geometric results used in this proof
are specified after Corollary~\ref{cor:first-all}.
The compact trace comparison of Section~\ref{sec:pc-def} also gives
the finite components after conjugation in
Proposition~\ref{prop:direct-conj}.

For each $j\ge1$ pass to the unramified extension $K_j/K$
of degree $j$. For every $i\in I_K$, the element $\Phi^j i$
is a geometric Frobenius lift over $K_j$. Its trace for all
$j\ge1$ determines the trace on $W_K$ by the recurrence in
Proposition~\ref{prop:point-W}. In its notation, with $t_n=(n-1)/2$,
\[
 \mathcal W_K(P)=a^{-1}[\iota R_{\rm W}^{\rm ss}]\otimes\nu^{t_n},
 \qquad
 \mathcal W_E(B_*P)=\operatorname{Res}^{W_K}_{W_E}\mathcal W_K(P)
\]
under the hypotheses of \eqref{eq:point-global}--\eqref{eq:point-res}.
Here $a$ is the cohomological multiplicity. In
Section~\ref{sec:point-tame} a free orbit of tame characters at the
second place gives a matrix identity of degree $n$ which removes $a$.
Cyclic descent gives the bijection. Rationality at the unramified
levels gives equivariance under $\operatorname{Aut}(\C)$ after
the twist $\nu^{-t_n}$.

Section~\ref{sec:point-swan} determines the pair conductors.
The interpolation formula of Section~\ref{sec:point-scalar}
determines individual epsilon factors in Theorem~\ref{th:point-wide}.
Proposition~\ref{prop:point-marks} fixes the descent at the auxiliary
place. Globalizing two inducing characters at a time then gives
the general comparison. Alternatively, the finite tests give a
preimage of each irreducible Weil class. Descending one constituent
at a time excludes a second preimage and gives multiplicity one
in Theorem~\ref{th:point-correspondence}.

For a general local support, Theorem~\ref{th:point-all} gives the
semisimple Weil action at the places $v\nmid\ell$ of
Theorem~\ref{th:first-lines}. To determine $N$ for the attachment
of Theorem~\ref{th:point-patch}, we use the Harris--Taylor trace
theorem for Igusa varieties and the weight argument of Taylor and
Yoshida. For $\Pi_v=\times_i\St_{s_i}(\rho_i)$,
Theorem~\ref{th:point-full} gives
\[
 \iota\,\WD^{\rm F\text{-}ss}(R_\Pi|_{G_{F_v}})
  \simeq\bigoplus_i\bigl(\mathcal W_{F_v}(\rho_i)\otimes S_{s_i}\bigr)
          \nu_v^{-t_n}.
\]
Theorems~\ref{th:point-ds} and~\ref{th:point-essential} treat the
essentially conjugate self-dual case with one finite essentially
square-integrable component. Theorems~\ref{th:point-step}
and~\ref{th:point-both} give cyclic descent, including the half
twist when both tensor ranks are even.

\subsection{The two converse theorems}\label{sec:outline-converse}

\sectionopening{In this subsection, we distinguish the converse
theorem for prescribed local types in Section~\ref{sec:wild-auxiliary-tensor}
from the larger-rank converse of Theorem~\ref{th:one-line-even}.}

For the first theorem we prescribe supercuspidal representations at a
nonempty set of split places. With one such place we use an
Euler--Poincar\'e function at infinity in Theorem~\ref{th:trace-one}.
Lemma~\ref{lem:nonempty} gives nonempty families.
In hypothesis \textup{(WT)} of Theorem~\ref{th:wild-conditional}
the two enlarged types $T,T'$ are fixed first. The order of the
remaining choices is
\[
 \forall H\quad\exists\,d,d'\quad
 \forall(\tau,\tau')\in\mathcal T(T,d)\times\mathcal T(T',d'),
 \qquad d_\phi\ge H,\quad d'_\phi\ge p d_\phi .
\]
For each pair one needs a unitary cuspidal weak tensor with the
specified local invariants after cyclic lifting.
Theorem~\ref{th:induced-wt} proves this for a pair whenever either
member has a nontrivial global character self-twist.

For the larger-rank tests of \emph{constantterm} \cite{CT}, take two unitary isobaric sums $X,Z$ over $k$ and put $r=r(X)r(Z)$, $d=[k:\Q]$.
Choose an even $m>8dr(r^2+r+1)$. In Corollary~\ref{cor:triple-line}
a weak tensor with the prescribed roots outside $S$ is equivalent
to entire continuation of finite order on strips for the products
$\mathcal F_\Omega$ of \eqref{eq:triple-test} and the estimate
\[
 |\mathcal F_\Omega(1/2-h_0+\ii t)|
   \le C|L_f(1/2-h_0+\ii t',\Omega)|^r,\qquad |t'-t|\le1 .
\]
One constant must work for all levels, all allowed testing cuspidal representations
$\Omega$ of rank $m$ and all $t\in\R$. The choice of $t'$ may
depend on these data. Theorem~\ref{th:finite-line} gives an
equivalent bound for finite sums. The general estimate remains
open here.

The proof in Sections~\ref{sec:uniform-edge}--\ref{sec:even-limit}
uses matrix Poisson summation, a height exponent independent of $m$
and a limit of Hecke equations. Theorem~\ref{th:one-line-even}
and Corollary~\ref{cor:one-line-equivalent} treat roots of modulus
one. Theorem~\ref{th:power-one-line} allows bounds by fixed powers
of the residue cardinality.

\subsection{Hecke operators and crystalline representations}\label{sec:outline-hecke}

\sectionopening{In this subsection, we describe how the local conditions
in Parts~\ref{part:weak} and~\ref{part:definite} enter the congruence
arguments of Parts~\ref{part:hecke}--\ref{part:polygons}.}

Weak matching determines the segment lengths with rank
multiplicities in Section~\ref{sec:first-shape}. To prove existence
for the specified types, put
\[
 N=pp',\qquad k=(p-1)(p'-1)/2,\qquad
 U_w=q_w^k T_{p,w}\otimes T_{p',w}.
\]
Here $T_{j,w}$ denotes the first Hecke operator on the space $H_j$
of forms on a definite unitary group in the notation of
Section~\ref{sec:finite-wt}. Corollary~\ref{cor:linear-wt}
reduces existence for all pairs in the two spaces to
\[
 \sum_{w\in\mathcal V} a_wT_{N,w}=0
       \quad\Longrightarrow\quad
 \sum_{w\in\mathcal V} a_wU_w=0\qquad(a_w\in\C).
\]
Theorem~\ref{th:one-descent} requires a single tower on which
one marked residue degree is prime to $N$.

Section~\ref{sec:order} constructs polarized Galois representations
over the integral Hecke algebra. Theorem~\ref{th:tw-order}
supplies the auxiliary level and inertia conditions for the
Taylor--Wiles argument. The proof of Theorem~\ref{th:wt-test}
starts with cyclic induction, changes the marked representations
by congruences at fixed weights and uses a second cyclic induction
to compare lifts across each congruence. A self-twist and the
inertial characters remove the auxiliary factor.

Corollary~\ref{cor:wt-end} uses the local crystalline assertion
$(\mathrm C_0)$ of Section~\ref{sec:aux-cyclic}. For the strict
regular case needed here, Sections~\ref{sec:strict-poly}--\ref{sec:grp21} give an
exterior-power argument following Dieulefait and
Freitas~\cite[Thm.~1.2]{DF}. Proposition~\ref{prop:wt-no-stop}
specifies how to prepare the enlarged types without assuming
termination. Under the geometric, analytic and trace comparisons
stated there and in Theorem~\ref{th:wt-stop}, this proves
Lemma~\ref{lem:stop} by a fifth method.

\subsection{Local constituents and temperedness}\label{sec:outline-tempered}

\sectionopening{In this subsection, we outline how the marked
products of Proposition~\ref{prop:intro-marked} yield
Theorems~\ref{th:intro-transfer} and~\ref{th:intro-tempered}
in Parts~\ref{part:tempered} and~\ref{part:smallrank}.}

Over a CM or totally real field, Theorem~\ref{th:regular-product-exist}
constructs the weak tensor $X*Y$ by two applications of the
restricted converse theorem and descent through varying quadratic
extensions. The pair functional equations give the finite
supercuspidal supports. Lemma~\ref{lem:regular-product-shifts}
bounds the shifts using the Rankin--Selberg boundary theorem.
Theorem~\ref{th:regular-product-finite} gives a constituent with
the required finite parameters simultaneously.

For a nonempty unitary isobaric sum $P$, let $E(P)$ be the multiset of
real exponents at a spherical place, as in
Theorem~\ref{th:regular-product-height}. Its maximum $c(P)$ satisfies
\[
 0\le c(P)<1/2,\qquad
 c(P)=\sup_D b(P,D),
\]
where $b(P,D)$ is the largest absolute real shift in $P*D$ and
$D$ runs over unitary cuspidal representations. For the real
segment centers $Z_v(P)$, \eqref{eq:regular-product-center-major}
gives
\[
       \sum_{z\in Z_v(P)} e^{tz}\le\sum_{x\in E(P)}e^{tx}
       \qquad(v<\infty,\ t\in\R).
\]
Proposition~\ref{prop:regular-product-square} and
Theorems~\ref{th:regular-product-six} and~\ref{th:regular-product-seven}
give finite-place temperedness through rank six and in rank seven
under the stated character condition.

Now let $P$ be a unitary cuspidal representation of rank seven. Then Theorem~\ref{th:seven-square} and
Proposition~\ref{prop:seven-mixed} give unitary squares. If $c(P)>0$,
Theorem~\ref{th:seven-simple} gives
\[
 P*P^\vee=1\boxplus R,\qquad r(R)=48,\qquad
 R^\vee\simeq R,\qquad c(R)=2c(P)
\]
with $R$ cuspidal. This possibility remains. The finite centers
satisfy $|z|<1/6$ by Proposition~\ref{prop:seven-mixed} and
\eqref{eq:regular-product-center-major}.

At infinity Theorem~\ref{th:regular-product-nonzero} gives
simultaneous nonvanishing of the finite pair products. Counting
poles after angular twists gives the inequalities of
Theorem~\ref{th:regular-product-rectangle}. A rank-two
differential operator gives the occurrence of the prescribed
tensor over CM fields in Theorem~\ref{th:regular-product-complex}.
Theorems~\ref{th:regular-product-one} and~\ref{th:regular-product-all}
yield
\[
 P_v\text{ tempered for some }v
   \ \Longleftrightarrow\ c(P)=0
   \ \Longleftrightarrow\ P_v\text{ tempered for every }v .
\]
The latter theorem also determines the signs at real places when
$X*Y$ is unitary. Corollary~\ref{cor:regular-product-low} gives
the corresponding low-rank conclusions at every place.

\paperpart{Local parameters and local factors}\label{part:local}

\section{Reciprocity and the direction of Frobenius}\label{sec:art}

\sectionopening{In this section, we normalize local reciprocity and
prove its uniqueness. In Section~\ref{sec:char} this convention
determines the Euler factor of a character.}

Let $K/\Q_p$ be finite, with the notation of Section~\ref{sec:not-places},
$G_K=\Gal(\overline K/K)$ and $I=I_K$. Put
\[
 W_K=\{w\in G_K: w|_{\bar k}\in\Frob_q^{\Z}\},\qquad
 w|_{\bar k}=\Frob_q^{d(w)},\qquad
 \nu(w)=q^{d(w)},\qquad d(\Phi)=-1,
\]
so $\nu(\Phi)=q^{-1}$, and $I\subset W_K$ is open with its profinite
topology. The integer $d(w)$ is unique, since $\Frob_q$ has order $m$ on
$\mathbf F_{q^m}$. Equivalently, $d(w)=1$ if and only if $w(\zeta)=\zeta^q$
for every root of unity $\zeta$ of order prime to $p$; indeed Hensel's lemma
lifts the roots of $X^{q^m}-X$ uniquely. Lifts of $\Frob_q$ exist
\cite[Prop.~7.50 and Cor.~7.51--7.52]{Milne}, and they form one coset of $I$.

Normalize local class field theory as in
\cite[pp.~9--13, (1.1.3)--(1.1.11)]{Wed} and
\cite[pp.~3--6, norm diagram and (1.4.1)]{Tate}:
\begin{equation}\label{eq:art}
 \Art_K:K^\times\xrightarrow{\ \sim\ }W_K^{\ab},
 \qquad a_K(w)=\Art_K^{-1}([w]),
\end{equation}
where $W_K^{\ab}$ is the maximal Hausdorff abelian quotient,
$\Art_K(\varpi)$ is a class of geometric Frobenius, and
$\Art_K(\OO^\times)$ is the image of $I$. Hence, for every finite abelian
extension $L/K$,
\begin{equation}\label{eq:artnorm}
 v(a_K(w))=-d(w),\qquad
 w|_L=1\ \Longleftrightarrow\ a_K(w)\in N_{L/K}L^\times .
\end{equation}
Every lift $\Phi$ has $a_K(\Phi)\in\varpi\OO^\times$, and some
$\Phi'\in\Phi I$ has $a_K(\Phi')=\varpi$. In the arithmetic convention
$\Art_K^{\rm ar}(x)=\Art_K(x)^{-1}$, so
$\Art_K^{\rm ar}(a_K(w))=[w]^{-1}$.

\begin{lemma}\label{lem:art}
Among homomorphisms $W_K\to K^\times$, \eqref{eq:artnorm} determines $a_K$
uniquely. For a finite extension $E/K$ and a compatible embedding of
closures one has $a_K(w)=N_{E/K}a_E(w)$ on $W_E$.
\end{lemma}
\begin{proof}
Let $d(w)=-1$ and $\pi=a_K(w)$. For $j\ge1$ the subgroup
$H_j=\pi^{\Z}(1+\pp^j)$ is open of finite index, hence a norm subgroup by
the existence theorem \cite[Ch.~I, Thm.~1.4, p.~22]{CFT}. If $a'$ also satisfies \eqref{eq:artnorm}, then
$a'(w)\in H_j$ and $v(a'(w))=1$, so $a'(w)\in\pi(1+\pp^j)$ for all $j$,
whence $a'(w)=\pi$. Elements of degree $-1$ generate $W_K$.

For $w\in W_E$ the reciprocity diagram of \cite[(1.2.2), p.~4]{Tate} gives
\[
 a_K(w)=N_{E/K}a_E(w),\qquad
 d_K(w)=f(E/K)d_E(w),
\]
the second also on residue fields. By \eqref{eq:art}, smooth characters of
$W_K$ correspond to continuous characters of $K^\times$. Conversely, a
continuous character of the profinite group $\OO^\times$ has finite image,
since $\C^\times$ has no small nontrivial subgroups, so it is smooth.
\end{proof}

\proofstep{Fields and choices}
We record the facts on completions used later. Let $F$ be a number field
and $K=F_v$.
\begin{enumerate}
\item \emph{Every finite $E/K$ is a completion.} Approximate the minimal
polynomial of a primitive element of $E/K$ by a monic $f\in F[X]$ of the
same degree. By Krasner's lemma \cite[Prop.~7.60--7.61, Cor.~7.62]{Milne}
a root $\beta\in E$ of $f$ satisfies $E=K(\beta)$, $f$ is irreducible over
$K$, hence over $F$, and the closure of $F(\beta)$ in $E$, which contains
$K$ and $\beta$, is $E$. With $F=\Q$
this gives every $K/\Q_p$.
\item \emph{Weil groups of extensions.} An embedding $i:\bar K\to\bar E$
extending $K\subset E$ gives
\[
 W_E\hookrightarrow W_K,\quad w'\mapsto i^{-1}w'i,\qquad
 d_K(i^{-1}w'i)=f(E/K)\,d_E(w'),
\]
since the residue cardinality of $E$ is $q^{f(E/K)}$. Two choices of $i$
differ by Galois conjugation. The same holds for completions of an extension
of number fields at a prolongation of $v$.
\item \emph{Frobenius on Galois extensions.} Let $M/F$ be Galois, possibly
infinite, and embed $\bar F\subset\overline{F_v}$. An arithmetic Frobenius
lift restricts to an automorphism of $M$ preserving the induced prime and
acting by $x\mapsto x^q$ on residues. It is canonical modulo inertia, also
at ramified $v$.
\item \emph{Decomposition groups.} For a prime $\mathfrak P$ of $\bar F$
over $v$, $D_{\mathfrak P}\simeq G_{F_v}$: this holds at each finite Galois
level by \cite[Prop.~8.10, p.~139]{Milne}, and completions are cofinal by
(1). Since the primes over $v$ form one orbit at each finite level and the
compatible choices form a nonempty intersection of closed sets, $\mathfrak P$
may be prescribed. The identification matches inertia and Weil subgroups,
and smoothness: a character is smooth if and only if its kernel contains
$I\cap U$ for some open normal $U\subset G_{F_v}$, and these groups form a
basis since $I$ is open in $W_K$ with its profinite topology.
\item \emph{Degree on residues.} $\mathfrak P=\{x\text{ integral}:|x|<1\}$,
and $w$ has degree $d$ if and only if
\[
 w(x)^{q^{\max(-d,0)}}\equiv x^{q^{\max(d,0)}}\pmod{\mathfrak P}
 \qquad(x\text{ integral}),
\]
in every residue extension.
\item \emph{Arithmetic reciprocity on $D_{\mathfrak P}^{\ab}$.} Its finite
abelian projections are surjective with kernels the norm groups, its image
is dense, uniformizers act by $x\mapsto x^q$ on residues, and hence units act
trivially. These conditions characterize it by \cite[(1.1.7)]{Wed}, with
inversion, because every finite abelian local extension is a completion at
$\mathfrak P$ by (1) and finite abelian quotients separate points of the
profinite abelianization. Equivalently,
$[w]^{-1}=\Art_K^{\rm ar}(a_K(w))$.
\end{enumerate}

\section{The character calculation}\label{sec:char}

\sectionopening{In this section, we compute Tate's local integral and
the dependence of the local constant on the additive character. We use
the reciprocity map of Section~\ref{sec:art}.}

Write $U=\OO^\times$. Use multiplicative Haar measure of mass one on
$U$. For a continuous nontrivial additive character $\psi:K\to S^1$ let
\[
 \OO^\perp=\{y:\psi(y\OO)=1\}=\pp^{-b},\qquad
 \widehat f(y)=\int_K f(x)\psi(xy)\dd x .
\]
Here $\OO^\perp$ is a proper $\OO$-submodule containing a neighborhood of
$0$, since $S^1$ has a neighborhood of $1$ with no nontrivial subgroup.
The self-dual measure satisfies
\begin{equation}\label{eq:sd}
 \vol(\OO)=q^{-b/2},\qquad
 \widehat{\mathbf1}_{a+\pp^j}(y)
 =q^{-j-b/2}\psi(ay)\mathbf1_{\pp^{-j-b}}(y),
\end{equation}
since translation by $\pp^j$ kills the integral off $\pp^{-j-b}$. Applying
\eqref{eq:sd} twice gives $\widehat{\widehat f}(x)=f(-x)$ on coset
indicators, hence on $C_c^\infty(K)$, which fixes the normalization. On
$\GL_m(\OO)$ we use any positive Haar measure, e.g.\ the limit of uniform
probabilities on congruence quotients. A nontrivial $\psi$ exists by
\eqref{eq:psi}.

A smooth character $\chi$ of $K^\times$ has parameter $(\chi\circ a_K,0)$ by
\eqref{eq:art}, and every one-dimensional parameter is of this form ($N=0$,
and the kernel is open, so the representation factors through $W_K^{\ab}$).
Put $a=a(\chi)=0$ if $\chi|_U=1$, and otherwise
$a=\min\{j\ge1:\chi(1+\pp^j)=1\}$.
Put
\[
 Z(f,\chi,s)=\int_{K^\times} f(x)\chi(x)|x|^s\dd^\times x,\qquad
 L(s,\chi)=
 \begin{cases}
 (1-\chi(\varpi)q^{-s})^{-1}&a=0,\\
 1&a>0.
 \end{cases}
\]
We first integrate for $\Rea s$ large, then use rational continuation
in $q^{-s}$.

\begin{proposition}\label{prop:tate}
As $f$ varies, $Z(f,\chi,s)$ spans $L(s,\chi)\C[q^s,q^{-s}]$. With
$\chi_s(x)=\chi(x)|x|^s$ one has
\begin{align}
 \frac{Z(\widehat f,\chi^{-1},1-s)}{L(1-s,\chi^{-1})}
 &=\eps(s,\chi,\psi)\frac{Z(f,\chi,s)}{L(s,\chi)},\label{eq:tate}\\
 \eps(s,\chi,\psi)&=
 \begin{cases}
 \chi(\varpi)^b q^{b(1/2-s)}&a=0,\\[2pt]
 \displaystyle\int_{v(y)=-a-b}\chi_s(y)^{-1}\psi(y)\dd y&a>0.
 \end{cases}\label{eq:gauss}
\end{align}
The second integral is nonzero. For $\psi_c(x)=\psi(cx)$, using its own
self-dual measure, the multiplier changes by $\chi(c)|c|^{s-1/2}$.
\end{proposition}
\begin{proof}
Project $f$ to $Pf(x)=\int_U f(ux)\chi(u)\dd^\times u$. This leaves $Z$
unchanged. Its Fourier transform is the corresponding projection of
$\widehat f$ with character $\chi^{-1}$ by the substitution $x\mapsto ux$.
If $a=0$, $Pf$ is a finite linear combination of ball indicators
$\mathbf1_{\pp^j}$ because it is radial and constant near zero. If $a>0$,
$Pf$ vanishes near zero and is a finite sum of dilates of
$f_0(x)=\mathbf1_U(x)\chi(x)^{-1}$, extended by zero. Dilation
$f(x)\mapsto f(tx)$ multiplies both sides of \eqref{eq:tate} without
the epsilon multiplier by $\chi_s(t)^{-1}$, using
$\widehat{f(t\,\cdot)}(y)=|t|^{-1}\widehat f(y/t)$.

For $a=0$, use $f=\mathbf1_\OO$. The shells $\varpi^jU$ contribute
$(\chi(\varpi)q^{-s})^j$ for $j\ge0$, giving the stated geometric
series. Formula \eqref{eq:sd} starts the dual sum at $j=-b$ with
coefficient $q^{-b/2}$. After division by the dual factor it gives
$q^{-b/2}(\chi(\varpi)^{-1}q^{s-1})^{-b}$, as asserted.

For $a>0$, $Z(f_0,\chi,s)=1$. The Fourier transform of $f_0$ vanishes
for $v(y)<-a-b$ by constancy on cosets of $\pp^a$. If $v(y)>-a-b$,
choose $u\in U$ with $u-1\in\pp^{a-1}$ and $\chi(u)\ne1$, possible
also for $a=1$. Replacing $x$ by $ux$ in the transform preserves the
additive phase and forces vanishing. On the remaining shell choose $y_0$
of valuation $-a-b$. There
$\widehat f_0(y_0u)=\chi(u)\widehat f_0(y_0)$. Inversion shows that
$\widehat f_0(y_0)\ne0$. The dual integral is thus
$\chi(y_0)^{-1}|y_0|^{1-s}\widehat f_0(y_0)$.
Substitution $y=y_0x$ in \eqref{eq:gauss} gives precisely this expression.

In either case dilating the test function gives all Laurent monomials
times the generator. Finally the new measure is $|c|^{1/2}dx$, so the
new transform is $|c|^{1/2}\widehat f(cy)$. Changing variables in the
dual integral proves the last assertion.
\end{proof}
These conventions agree with \cite[(3.1.3), (3.2.1)--(3.2.6)]{Tate}.
For $b=0$ and unramified $\chi$ the local constant is one.

\section{Weil--Deligne parameters and local constants}\label{sec:wd}

\sectionopening{In this section, we extend the calculation of
Section~\ref{sec:char} to Weil--Deligne representations. The induction
formula in Proposition~\ref{prop:const} determines the local
constants.}

A parameter $D=(r,N)$ on $V$ consists of a representation of $W_K$
with open kernel, semisimple Frobenius, and a nilpotent endomorphism
satisfying
\[
 r(w)Nr(w)^{-1}=\nu(w)N .
\]
Parameters are identified up to simultaneous change of basis.
\begin{enumerate}
\item $r(I_K)$ is finite, so some $\Phi^h$ is central in $r(W_K)$; on each
eigenspace of $r(\Phi^h)$ an unramified twist gives $r(\Phi^h)=1$, and the
image becomes finite ($h$ cosets of $r(I_K)$). Averaging a Hermitian form
and untwisting, $r$ is completely reducible and every $r(w)$ is semisimple.
\item If $r$ is irreducible, then $\ker N$ is stable and nonzero, so $N=0$;
$r(\Phi^h)$ is scalar by Schur, and there is a unique $t\in\R$ with
$r\nu^{-t}$ bounded, namely $|\det r|=\nu^{t\dim V}$.
\item Operations:
\begin{align*}
 D\oplus D'&=(r\oplus r',N\oplus N'), & D^\vee&=({}^tr^{-1},-{}^tN),\\
 D\otimes D'&=(r\otimes r',N\otimes1+1\otimes N'), & D(u)&=(r\nu^u,N),
\end{align*}
forced by invariance of the evaluation pairing, the Leibniz rule and
twisting by $|\cdot|^u$; $N\otimes1$ and $1\otimes N'$ commute, so their sum
is nilpotent. Intertwining maps from summands (resp.\ a spanning bilinear
pairing) whose image has the total dimension exhibit a direct sum (resp.\ a
tensor product).
\end{enumerate}

\subsection{Induction inside a prescribed finite quotient}

\sectionopening{In this subsection, we prove the form of Brauer
induction needed for Proposition~\ref{prop:const}. The subgroups will
all belong to a fixed finite quotient.}

We give the finite argument underlying Brauer induction
in \cite[(2.3.1), p.~11]{Tate}. The choice of the
quotient will matter when we compare several fields
at once.

\begin{lemma}\label{lem:finite-brauer}
For a finite group $G$, every virtual complex character
of degree zero is an integral sum of characters
$\Ind_H^G(\chi-\chi')$ with $H\subset G$ and $\chi,\chi'$
linear. Every complex character is an integral combination
of inductions of linear characters.
\end{lemma}
\begin{proof}
Fix a prime $l$. For each conjugacy class of elements of
order prime to $l$ choose a representative $c$. Put
$C=\langle c\rangle$ and take a Sylow $l$-subgroup $P$
of $Z_G(c)$. Then $H_c=CP=C\times P$.

In the character
ring with coefficients in $\mathcal O=\Z[\zeta_{|G|}]$ put
\[
 b_c=\sum_{\lambda\in\widehat C}
          \lambda(c)^{-1}\Ind_{H_c}^G(\lambda\boxtimes 1).
\]
For $x\in G$ write $x=x'x_l$ for its commuting parts of
order prime to $l$ and of $l$-power order. In the coset
formula for induction the sum over $\lambda$ contributes
$|C|$ exactly when the conjugated prime-to-$l$ part is
$c$, by the geometric series formula. Thus $b_c(x)=0$
unless $x'$ is conjugate to $c$. After conjugating so
that $x'=c$ we get
\[
 b_c(x)=\frac{\#\{g\in Z_G(c):g^{-1}x_lg\in P\}}{|P|}
       =\#(Z_G(c)/P)^{\langle x_l\rangle}.
\]
Every nontrivial orbit of this $l$-group has size
divisible by $l$. Hence $b_c(x)$ in this case is
congruent to $[Z_G(c):P]\ne0\bmod l$.

Let $b=\sum_c b_c$. Its values are integers prime to
$l$. The ideal generated over the character ring with
coefficients in $\mathcal O$ by the displayed inductions
contains $b$, so contains $d_l=\prod_{x\in G} b(x)$
by expanding $\prod_{x\in G}(b-b(x)1)=0$. This last
identity is pointwise. In the ordinary integral character
ring we consequently have an expression
\[
                d_l 1=\sum_c\Ind_{H_c}^G Y_c
\]
for virtual characters $Y_c$ of $H_c$. Indeed products
with other characters pass inside induction by restricting
the other factor, as is seen in the coset formula.

Then project coefficients $\mathcal O\to\Z$ additively
with $1\mapsto1$ using the power basis of the cyclotomic
ring. This operation is on coefficients of characters,
not on their individual values. The irreducible
characters are independent over $\C$ by orthogonality
(obtained by averaging on homomorphism spaces), so
pointwise identities give identities in the ring with
extended coefficients. Since $d_l$ is prime to $l$ for
every choice of $l$, the ideal of $\Z$ generated by
all the $d_l$ is $\Z$. An integral linear combination
therefore gives $1$ as a sum of inductions of virtual
characters of groups $C\times P$ of this form.

Every irreducible of such a group is induced from a
line. It is enough to see this for $P$ since $C$ acts
by scalars. Induct on $|P|$, passing to the quotient
by the kernel for a nonfaithful representation and
pulling back its inducing subgroup and line. In the
faithful nonabelian case choose $a\notin Z(P)$ central
modulo $Z(P)$, using the class equation on the nontrivial
$l$-group $P/Z(P)$. The subgroup generated by $a$ and
$Z(P)$ is abelian and normal.

Its weight spaces form
one orbit by irreducibility, with more than one member
since $a$ cannot act by a scalar. A weight space is
irreducible under its proper stabilizer, for a proper
nonzero submodule and its translates would give a proper
nonzero submodule of the whole representation. Its
induction is the original representation by the direct
sum of translates. Apply induction on the group order
and transitivity of induction. The abelian case consists
of lines.

Inside $H=C\times P$ every subgroup $J$ admits a chain
to $H$ with successive inclusions normal of prime index.
Indeed the subgroup is the product of its intersections
with the factors, by taking powers of its elements.
For a proper subgroup of $P$ its normalizer is strictly
larger. To see this let the subgroup act on its coset
space. The number of fixed points is divisible by $l$
and includes the identity coset. Adjoin the preimage of
a subgroup of order $l$ in the normalizer quotient and
repeat. The cyclic factor can be treated by a chain
of divisors.

For a line $\eta$ of $J$, subtract the dimension of
$\Ind_J^H\eta$ times the trivial character. The result is
\[
   \Ind_J^H(\eta-1)+\Ind_J^H 1-[H:J]1.
\]
For a step $J\triangleleft J'$ of the chain, the regular
character of $J'/J$ minus its dimension is the sum of
$\xi-1$ over its characters. Induce to $H$ and add
$[J':J](\Ind_{J'}^H 1-[H:J']1)$ to obtain the last two
terms above. This proves the degree-zero assertion
inside $H$ by induction up the chain.

Finally multiply the expression for $1$ by any virtual
character $U$ of $G$. The terms inside induction become
$Y_c\operatorname{Res}_{H_c} U$, with the integral
coefficients of the linear combination understood.
If $U$ has degree zero, so does each term. Apply the
preceding argument there and induce to $G$. For
arbitrary degree subtract the requisite multiple of
$1$ first.
\end{proof}

By inflation, for a representation factoring through $\Gal(M/K)$ every field
in the formula lies in $M$ and every line over $E$ factors through
$\Gal(M/E)$. An irreducible smooth Weil class is $\nu^zA$ with $A$ of finite
image extending to $G_K$ \cite[(3.1.3)--(3.1.5)]{Wed}, and
\[
 \nu^zA-n1=\nu^z(A-n1)+n(\nu^z-1),
\]
where the twist passes through induction since $\nu_K|_{W_E}=\nu_E$.

\subsection{Normalization and uniqueness}

\sectionopening{In this subsection, we use Lemma~\ref{lem:finite-brauer}
to reduce uniqueness of the local constants to the character formula
of Proposition~\ref{prop:tate}.}

Set $V_0=(\ker N)^I$, $B=V^I/V_0$ and
\begin{align}
 P_D(T)&=\det(1-T r(\Phi)\mid V_0),&
 L(s,D)&=P_D(q^{-s})^{-1},\label{eq:l}\\
 \eps(s,D,\psi)&=\eps_K(r\nu^s,\psi)
        \det(-q^{-s}r(\Phi)\mid B).\label{eq:eps}
\end{align}
Both indicated spaces are stable, and changing $\Phi$ by inertia changes
neither action. Here $\eps_K$ is the local constant of a Weil
representation at $s=0$, with self-dual measure. The determinant in
\eqref{eq:eps} uses the twist on the \emph{whole} parameter
\cite[(4.1.2)--(4.1.6), pp.~20--21]{Tate}. Omitting $q^{-s}$ there
would lose $\dim B$ from the conductor. More precisely, we apply
(4.1.6) at zero to the twisted parameter $D(s)$. On the Weil part,
\cite[(3.4.5), p.~15]{Tate} reads
$\eps(V\omega_s,\psi,dx)=\eps(V,\psi,dx)f(V)^{-s}\delta(\psi)^{-s\dim V}$
with $f(V)=q^{a(V)}$ and $\delta(\psi)=q^{b}$, $a(V)$ as in
\eqref{eq:cond}. With \cite[(4.1.6), p.~21]{Tate} this gives
the stated dependence on $s$ for the given character and measure.

\begin{proposition}\label{prop:const}
There is a unique nonzero multiplicative rule $\eps_K(r,\psi)$ on
semisimple Weil characters over all finite extensions of $\Q_p$ agreeing
with Proposition~\ref{prop:tate} at $s=0$ on lines and satisfying, when
$\dim r_1=\dim r_2$ over $E/K$,
\begin{equation}\label{eq:indeps}
 \frac{\eps_K(\Ind_{W_E}^{W_K}r_1,\psi)}
      {\eps_K(\Ind_{W_E}^{W_K}r_2,\psi)}
 =
 \frac{\eps_E(r_1,\psi\circ\Tr_{E/K})}
      {\eps_E(r_2,\psi\circ\Tr_{E/K})}.
\end{equation}
Multiplicative here means that adding characters multiplies constants.
\end{proposition}
\begin{proof}
Existence follows from the local constant theorem of Langlands and
Deligne \cite[Thm.~4.1(1)--(4), p.~535]{DelConst}, \cite[(3.4.1)--(3.4.3), (3.4.8), pp.~14--15]{Tate}, also stated with all three properties in
\cite[pp.~37--38, (3.2.1)]{Wed}. We use only the statement for Weil representations there.

Our open kernel gives finite inertia,
and the trace of a finite separable extension is onto, so these data are
in its domain. The measure exponent cancels on virtual representations
of dimension zero. The theorem on exact sequences passes to characters.
Indeed a semisimple representation is determined by its trace. To see
this, let $V_i$ be all the distinct simple summands of two modules,
and $d_i=\dim V_i$. In $\bigoplus_i V_i^{d_i}$ take the tuple formed
from a basis of each $V_i$.

Its translates span. Otherwise projection
of the quotient onto a simple module would give a nonzero map to some
$V_i$ killing the tuple. By Schur's lemma that would be a nontrivial
dependence among its basis vectors. Thus a linear combination of group
operators can act as the identity on any one $V_i$ and zero on all the
others. Its trace recovers the multiplicity times $d_i$.

For uniqueness a nonzero multiplicative rule extends by division to
virtual characters. Subtract the appropriate multiple of the trivial
line. By Lemma~\ref{lem:finite-brauer} and the unramified twist
argument following it, the difference is an integral sum of
terms $\Ind_{E/K}(\chi-\chi')$ with $\chi,\chi'$ two characters of
the same $W_E$. Apply
\eqref{eq:indeps} term by term, then Proposition~\ref{prop:tate}. This
also proves uniqueness if only fields presented as completions are used,
by the approximation argument of Section~\ref{sec:art}. The
dimension-zero convention forces the empty representation to have
constant one.
\end{proof}

\proofstep{Other measures and ordinary characters}
For any smooth finite-dimensional Weil module $r$ and additive Haar
measure $\mu$, put
\[
 \eps_K(r,\psi,\mu)
   =\big(q^{b/2}\mu(\OO)\big)^{\dim r}\eps_K(r^{\rm ss},\psi).
\]
The trace is unchanged by passing to the sum of composition factors.
It determines the latter by the proof above. Thus the formula
depends only on the character, including when the character on
the local Weil group is extended by zero to a larger group.
Induction is exact by the finite coset decomposition.

Equal degrees
therefore give \eqref{eq:indeps} with independently chosen measures
upstairs and downstairs, since both measure powers cancel.
Additivity, nonvanishing and the factor $t^{\dim r}$ for $t\mu$
follow at once. On an unramified line the formula is
$(q\chi(\varpi))^b\mu(\OO)$ and on a ramified line it is
\eqref{eq:gauss} at $s=0$ with $\mu$. Conjugating the chosen prime
transports the character and the norm and trace data. The transported
rule satisfies the same axioms, hence agrees by uniqueness.
The uniqueness assertion concerns characters of Weil modules
and nontrivial continuous additive characters.

\subsection{Conductor and change of character}

\sectionopening{In this subsection, we prove the integrality of the
conductor in Lemma~\ref{lem:artin-exponent} and compute the change
of $\eps$ under $\psi(x)\mapsto\psi(tx)$. Compare
Proposition~\ref{prop:epsilon-scale} with Lemma~\ref{lem:scalejp}.}

Take a finite Galois extension $M/K$ through whose inertia $J=J_0$
the inertia action factors. Such an $M$ exists since the open kernel on
$I$ contains its intersection with an open normal subgroup of $G_K$.
Use lower numbering
$J_i=\{\sigma:v_M(\sigma x-x)\ge i+1\text{ for every }x\in\OO_M\}$
for $i\ge0$. Define
\begin{equation}\label{eq:cond}
 a(r)=\sum_{i\ge0}\frac{|J_i|}{|J_0|}\operatorname{codim}V^{J_i},
 \qquad a(D)=a(r)+\dim B .
\end{equation}

\begin{lemma}\label{lem:artin-exponent}
Both $a(r)$ and $a(D)$ in \eqref{eq:cond} are nonnegative
integers independent of $M$. Moreover
\[
           a(D)=0\quad\Longleftrightarrow\quad r|_I=1,\quad N=0.
\]
\end{lemma}
\begin{proof}
For the Artin character see Serre~\cite[Ch.~VI, \S2]{SerreLocal}
and \v Cesnavi\v cius~\cite[(2.8.1)--(2.9.2), p.~6]{Ces}.
We give the reduction to the one-dimensional conductor formula
of local class field theory in Deligne~\cite[(4.5.1)--(4.5.5),
pp.~537--538]{DelConst}, cf.~\cite[(3.4.5), p.~15]{Tate}.

Define the class function $A_J$ by
\[
 A_J(g)=-\#\{i\ge0:g\in J_i\}\quad(g\ne1),
 \qquad \sum_{g\in J}A_J(g)=0.
\]
Since averaging over $J_i$ projects onto $V^{J_i}$,
\[
 \langle A_J,V|_J\rangle_J
 =\frac1{|J|}\sum_{i\ge0}\sum_{g\in J_i}
                 (\dim V-\tr r(g))=a(r).
\]
Subtract $\dim V$ trivial characters from $V|_J$ and apply
Lemma~\ref{lem:finite-brauer}. For each resulting difference
$\Ind_H^J(\chi-\chi')$ put $E=M^H$. The extension $M/E$ is
totally ramified with lower groups $H\cap J_i$ by definition.
Thus $A_J|_H=A_H$ off the identity, whence
\[
 \langle A_J,\Ind_H^J(\chi-\chi')\rangle_J
 =\langle A_H,\chi-\chi'\rangle_H
 =a_E(\chi)-a_E(\chi').
\]
Here the last two conductors are the least depths at which the
corresponding characters of $E^\times$ are trivial on the unit
filtration, by the cited one-dimensional formula. This proves
integrality. Nonnegativity follows from \eqref{eq:cond}.

For a larger finite Galois extension $M'/K$ with inertia $J'$,
let $H'$ be the preimage of $H$ under $J'\twoheadrightarrow J$.
Inflation carries the induced difference to the corresponding
one for $H'$ since the coset spaces agree. Moreover
$(M')^{H'}=E(M')^{J'}$ is unramified over $E$. By reciprocity
the inflated characters correspond to composition with the norm.
This norm maps units onto units at every depth. Indeed on residue
units it is the finite field norm and on successive positive
quotients it is the residue trace, as follows by expanding the
product of conjugates with a common uniformizer. Both maps are
surjective and successive corrections converge by completeness.
Hence each difference is unchanged. A common compositum proves
independence of $M$.

One may in particular take the completion of a finite normal
extension of number fields by Section~\ref{sec:art}. The integers
of the global field are dense in the completed integer ring, by
reduction modulo prime powers. Thus the congruence tests on
global integers give precisely $J_i$. Counting each $g$ once for
each congruence it satisfies gives the alternative formula
\[
 \frac1{|J|}\sum_{1\ne g\in J}\#\{i\ge0:g\in J_i\}
             \big(\dim V-\tr r(g)\big)=a(r)
\]
by summing over $i$ first and averaging on $J_i$. The missing
identity term contributes zero at every level. In particular $a(D)=0$ exactly when
$I$ acts trivially and $N=0$.
\end{proof}

\begin{proposition}\label{prop:epsilon-scale}
For $n=\dim D$ and $b$ as in Section~\ref{sec:char} one has
\begin{align}
 \eps(s,D,\psi)&=\eps(1/2,D,\psi)\,
       q^{(a(D)+nb)(1/2-s)},\label{eq:power}\\
 \eps(s,D,\psi_c)&=\det r(\Art_K(c))\,
              |c|^{n(s-1/2)}\eps(s,D,\psi).\label{eq:scale}
\end{align}
\end{proposition}
\begin{proof}
Here and below a determinant on $W_K^{\ab}$ means its factored
character. For $r$ alone these are the unramified twist, measure and
character formulas \cite[(3.4.3)--(3.4.7), p.~15]{Tate}.
Indeed a fixed measure gives $|c|^{-n}$ at zero in addition to the
determinant. Self-duality contributes $|c|^{n/2}$, and twisting
contributes $|c|^{ns}$. The correction in \eqref{eq:eps} is independent
of $\psi$ and contributes $q^{(1/2-s)\dim B}$ relative to $1/2$.
Equations \eqref{eq:l}--\eqref{eq:eps} give multiplicativity on direct
sums and the shift $s\mapsto s+u$ for $D(u)$.
\end{proof}

\section{Transfer to higher rank at a finite place}\label{sec:llc}

\sectionopening{In this section, we pass from supercuspidal
representations to all irreducible smooth representations of
$\GL_n(K)$. Lemma~\ref{lem:primitive-traces} recovers the
Weil--Deligne blocks. Proposition~\ref{prop:pair-blocks} computes
their pair factors in the normalization of Section~\ref{sec:wd}.
We use these formulas in Theorem~\ref{th:llc}.}

For $d\ge1$ write $S_d$ for the string of lines $e_j$ with actions
$\nu^{j-(d-1)/2}$, $0\le j<d$, and $Ne_j=e_{j+1}$, ending in zero.
By the classification of semisimple Weil--Deligne modules
\cite[(4.1.2)--(4.1.5)]{Tate}, \cite[\S\S2.2--2.4, pp.~593--594]{Hen},
every $D$ is uniquely a multiset of blocks $R\otimes S_d$ with $R$
irreducible on the Weil group. The uncentered convention starting at
$1$ instead of $\nu^{-(d-1)/2}$ requires replacing $R$ there by
$R\nu^{-(d-1)/2}$. The central exponent is the exponent of $R$ since
the string exponents sum to zero.

Equivalently a block of this type is
generated by an initial copy of $R\nu^{-(d-1)/2}$ under $N$ in dimension
$d\dim R$. Indeed the successive nonzero images are irreducible of
distinct exponents, so the sum is direct and there are exactly $d$ of
them. Such a block is called essentially discrete. A parameter is
tempered when its blocks all have exponent zero.

\begin{equation}\label{eq:string}
 L(s,R\otimes S_d)=L(s+(d-1)/2,R).
\end{equation}
Only the last line survives $N$, proving the formula. For example an
unramified unitary $R$ of degree one with root $\beta$ gives the single
root $\beta q^{-(d-1)/2}$ and conductor $d-1$. For $d=2$ and $b=0$
the epsilon multiplier is $-\beta q^{1/2-s}$. Thus a tempered special
block can have an Euler root strictly inside the unit circle.

\begin{lemma}\label{lem:primitive-traces}
Let $D=(r,N)$ satisfy the conditions of Section~\ref{sec:wd}, except
that $r(\Phi)$ need not be semisimple. Put $K_j=\ker N\cap\operatorname{im}N^j$.
The Frobenius semisimplification $D^{\rm ss}$ is independent of the
geometric Frobenius lift and has the same $L$-factor, local constant
and conductor as $D$. For
$D^{\rm ss}=\bigoplus_\alpha R_\alpha\otimes S_{d_\alpha}$ we have
\[ \bigoplus_{\alpha:\,d_\alpha=j+1}R_\alpha
  \simeq (K_j/K_{j+1})^{\rm ss}\otimes\nu^{-j/2} . \]
\end{lemma}
\begin{proof}
Write $r(\Phi)=SU$ with $S$ semisimple, $U$ unipotent and $SU=US$.
A positive power $r(\Phi)^h$ centralizes inertia. Its unipotent
part $U^h$ does too, being a polynomial in that power.

The finite binomial series for the unipotent $h$-th root shows
that $U$ centralizes inertia. Moreover conjugation by $r(\Phi)$
has $N$ as an eigenvector when $N\ne0$. Its unipotent part,
conjugation by $U$, fixes $N$. Thus $U$ commutes with the entire
Weil action and with $N$. Replace $r(w)$ by $r(w)U^{d(w)}$,
which changes $r(\Phi)$ to $S$ since $d(\Phi)=-1$.
This is a representation with the same inertia and monodromy.

On every stable subquotient preserved by $U$ the traces and
characteristic polynomials are unchanged, by triangularizing
$r(w)$ and $U$ simultaneously for each $w$. Apply this to
$(\ker N)^I$ and $B$ in \eqref{eq:l}--\eqref{eq:eps}. The Weil
constant is unchanged by multiplicativity on exact sequences,
as in Proposition~\ref{prop:const}. The groups $J_i$ in
\eqref{eq:cond} act as before, so the conductors agree.

The terminal copy of $R$ in a block of length $d$ lies in $K_j$
precisely when $j<d$. Thus only the blocks of length $j+1$
contribute to $K_j/K_{j+1}$, each with twist $\nu^{j/2}$. The
primitive traces
\[ \nu(w)^{-j/2}\bigl(\tr(r(w)\mid K_j)-\tr(r(w)\mid K_{j+1})\bigr) \]
therefore recover all the centered blocks with multiplicity,
by the character argument of Proposition~\ref{prop:const}.
Conversely these blocks give a
Frobenius-semisimple representative. All smooth representatives
with these data give the same conductor and factors. For an
irreducible Weil core $R$, inertia invariants are zero unless
$R$ is an unramified line, since inertia is normal and the
unramified quotient is cyclic. In the line case $B$ in
\eqref{eq:eps} consists of all but the terminal copy.

This semisimplification is independent of the geometric lift.
Indeed another lift is $\Phi\tau$ with $\tau\in I$. The product
$Sr(\tau)$ is semisimple since some positive power equals the
same power of $S$ (in the group generated by the finite inertia
image and $S$ first take a power centralizing inertia, then kill
the remaining inertia factor). Hence the unipotent part of
$r(\Phi\tau)=Sr(\tau)U$ is still $U$. Any commuting unipotent
correction giving a semisimple lift must use this $U$ by uniqueness
of Jordan decomposition. Semisimplification commutes with direct
sum, tensor and dual, by applying those operations to the commuting
semisimple and unipotent factors.
\end{proof}

In a single unramified string, reversing the basis puts $N$ on
the superdiagonal with the $j$-th diagonal action
$\alpha^{-d(w)}q^{-j d(w)}$ for $0\le j<d$ and some
$\alpha\ne0$. Conversely these matrices give precisely such a
string, by reversing again and centering.

\begin{lemma}\label{lem:gamma-monodromy}
For $D=(r,N)$ and $D^0=(r,0)$ we have
\[ \gamma(s,D,\psi):=\eps(s,D,\psi)\frac{L(1-s,D^\vee)}{L(s,D)}
      =\gamma(s,D^0,\psi) . \]
\end{lemma}
\begin{proof}
Put $B=V^I/(\ker N)^I$ and let $A$ denote the action of $\Phi$
on $B$. The corresponding
quotient for the dual is dual to $(\operatorname{im}N)^I$ by
the perfect pairing on inertia invariants. Taking invariants is
exact here by finite averaging. Since $N$ identifies $B$ with
that image and multiplies the Frobenius action by $q^{-1}$,
the dual quotient has action conjugate to $q\,{}^tA^{-1}$.
For $X=q^{-s}$ the identity
\[
 \det(-XA)\det(1-X^{-1}A^{-1})=\det(1-XA)
\]
gives
\[ \frac{\gamma(s,D,\psi)}{\gamma(s,D^0,\psi)}
 =\frac{\det(-XA)\det(1-X^{-1}A^{-1})}{\det(1-XA)}=1 . \]
The identity holds meromorphically, including at singular points.
\end{proof}

\begin{proposition}\label{prop:pair-blocks}
Let $a,b$ be positive integers and let $R,U$ be irreducible Weil
representations. Put
\[ W=R\otimes U,\quad D=(R\otimes S_a)\otimes (U\otimes S_b),
 \quad h=\min(a,b),\quad t=(a+b-2)/2 .\]
Then
\begin{align*}
 S_a\otimes S_b&\simeq\bigoplus_{j=0}^{h-1}S_{a+b-1-2j},\\
 L(s,D)&=\prod_{j=0}^{h-1} L(s+t-j,W),\\
 \gamma(s,D,\psi)&=\prod_{i=0}^{a-1}\prod_{j=0}^{b-1}
                    \gamma(s+i+j-t,W,\psi),\\
 a(D)&=ab\,a(W)+(ab-h)\dim W^I .
\end{align*}
\end{proposition}
\begin{proof}
These are the centered forms of the tensor and factor formulas of
Henniart~\cite[\S\S2.3--2.4, p.~594]{Hen}, with the conductor
computed from \eqref{eq:cond}. We give the calculation.
Realize the tensor on polynomials of separate degrees $a-1,b-1$
in two pairs $(x_i,y_i)$, giving $x_i,y_i$ weights $1,-1$,
with weight $m$ acted on by $\nu^{m/2}$.

The operator
$E=\sum_i x_i\partial_{y_i}$ represents monodromy after rescaling
the monomial bases. Put $F_0=\sum_i y_i\partial_{x_i}$. Then
$[E,F_0]$ acts by the weight. For the indicated $j$,
\[
 v_j=(x_1y_2-x_2y_1)^j x_1^{a-1-j}x_2^{b-1-j}
\]
has weight $m=a+b-2-2j$ and $Ev_j=0$. The commutator gives
$EF_0^k v_j=k(m-k+1)F_0^{k-1}v_j$ by induction.
Both operators kill the determinant factor, hence
$F_0^{m+1}v_j=0$. The preceding vectors are nonzero and span
a simple module for $E,F_0$, since the separate weights can be
projected out by polynomials in the commutator and the two
operators connect them. The modules are pairwise nonisomorphic
by dimension, hence sum directly, and their dimensions sum to
$ab$. Reversing and rescaling each chain proves the decomposition.

The terminal exponents are $t-j$ for $0\le j<h$. Thus
\eqref{eq:string} gives the $L$-factor. On forgetting $N$ the Weil
representation is
\[ \bigoplus_{i=0}^{a-1}\bigoplus_{j=0}^{b-1}W\nu^{i+j-t} . \]
Lemma~\ref{lem:gamma-monodromy} and multiplicativity give the gamma
formula. The displayed sum has Artin conductor $ab\,a(W)$, and
\[ \dim V^I=ab\dim W^I,\qquad \dim(\ker N)^I=h\dim W^I . \]
Subtracting these dimensions gives the monodromy term in
\eqref{eq:cond}.
\end{proof}

For arbitrary blocks, tensor the bounded Weil representations, decompose into
irreducibles and add the real exponents. The multiset operations are then
associative, symmetric, unital and compatible with duality; string lengths lie
in $[1,\dim]$; forgetting $N$ commutes with products and duals; and
\[
 c\subset a\otimes b\iff b\subset a^\vee\otimes c ,
\]
by the tensor--Hom identity on bounded cores, the condition on lengths being
that $a-1,b-1,c-1$ satisfy the triangle inequalities with even sum, and the
exponents adding and changing sign under duality (for unramified bounded
lines the roots, of modulus one, multiply and invert).

Write $G_n=\GL_n(K)$ and $\nu(g)=|\det g|$ on this group.
All inductions $\sigma_1\times\cdots\times\sigma_h$ use the
\emph{upper} block parabolic $P$, right translation and the rule
$f(mu g)=\delta_P(m)^{1/2}(\bigotimes_i\sigma_i(m_i))f(g)$ for a Levi
element $m$ and unipotent $u$. Here
$\delta_P(m)=\prod_{i<j}|\det m_i|^{n_j}|\det m_j|^{-n_i}$
by the action on the off-diagonal rectangles. Smooth irreducible
representations are admissible.
\begin{itemize}
\item \emph{Supercuspidal}: $V=\langle uv-v:u\in U_P,v\in V\rangle$ for every
proper standard $P$ \cite[\S1.10, pp.~174--175]{Zel}; it suffices to take
$P$ maximal (finer radicals contain coarser ones). By the support
proposition there, this agrees with ``not a subquotient of a proper
induction'' \cite[(2.2.2)]{Wed}, and matrix coefficients are compactly
supported modulo the center \cite[(2.2.7)]{Wed}.
\item A nonzero invariant pairing $V\times V'\to\C$ of irreducibles gives
$V'\simeq V^\vee$: the map $V'\to V^*$ has smooth image and $V^\vee$ is
irreducible \cite[(2.1.22)]{Wed}.
\end{itemize}

\subsection{Rankin--Selberg integrals and the test equations}\label{sec:test}

\sectionopening{In this subsection, we fix the Rankin--Selberg
integrals and the sign in their functional equation. We then compare
the change of character with Proposition~\ref{prop:epsilon-scale},
in particular \eqref{eq:scale}.}

Write $U_n$ for the upper unitriangular group. Generic means admitting a
Whittaker model with
$W(ug)=\psi(\sum_{i<n}u_{i,i+1})W(g)$. A nonzero equivariant
map into this function space is injective by irreducibility.
Existence for one nontrivial additive character gives every
other by left translating the argument by a diagonal matrix
whose successive ratios are the desired dilation
\cite[Thm.~4.4, pp.~14--15]{Poonen}. Take $W$ for $\sigma$ on $G_n$
with this character and $W'$ for $\tau$ on $G_m$ with the opposite
character, $1\le m\le n$.

For $n=m$ use a locally constant compactly
supported $\phi$ on $K^n$ and the integral
\[
 Z(s)=\int_{U_n\backslash G_n}
        W(g)W'(g)\phi(e_n g)|\det g|^s\dd g
\]
where $e_n=(0,\ldots,0,1)$. For $n>m$ and
$0\le j<n-m$ use
\[
 Z_j(s)=\int_{U_m\backslash G_m}\int_{K^{j\times m}}
 W\left(\begin{smallmatrix}g&0&0\\ X&1_j&0\\0&0&1_{n-m-j}\end{smallmatrix}\right)
 W'(g)|\det g|^{s-(n-m)/2}\dd X\dd g .
\]
The inner measure and the transform of $\phi$ use the product of the
self-dual measures of Section~\ref{sec:char}. In Iwasawa coordinates
$g=\diag(\varpi^{a_i})k$ on the quotient the measure is the sum over
$a\in\Z^m$ of $q^{\sum_i(m+1-2i)a_i}dk$, up to a common scalar.

Indeed the inverse Borel modulus multiplies the torus measure
\cite[\S2.4, p.~387, and \S2.7, (3), p.~391]{JPSS}, and the torus units are absorbed in
the compact measure. Use the same quotient measure in the dual integral.
Changing the uniformizer inserts a diagonal unit into $k$ on each
shell, leaving the integral unchanged. Any compact Haar measure
is allowed, since it rescales both test families by the same
positive number.

Let $w_n$ be the antidiagonal permutation and
$\wt W(g)=W(w_n{}^tg^{-1})$. The dual integral $Z^*$ uses
$\wt W,\wt W',\widehat\phi$ in equal rank. In unequal rank replace
$j$ by $n-m-1-j$ and use $\wt W(\,\cdot\,\diag(1_m,w_{n-m}))$ and
$\wt W'$. For the generic representations just specified, the local
Rankin--Selberg theorem \cite[Thm.~2.7(i)--(iii), pp.~390--392]{JPSS}
gives convergence on a right half-plane, rational continuation, the
fractional ideal generated by $L(s,\sigma\times\tau)$ over
$\C[q^s,q^{-s}]$, and the equation
\begin{equation}\label{eq:jp}
 \frac{Z^*(1-s)}{L(1-s,\sigma^\vee\times\tau^\vee)}
 =\omega_\tau(-1)^{n-1}\eps(s,\sigma\times\tau,\psi)
       \frac{Z(s)}{L(s,\sigma\times\tau)} .
\end{equation}
Here $\omega_\tau$ is the central character. The sign has exponent
$n-1$ also in equal rank. For $n=m=1$ this is exactly \eqref{eq:tate}
for the product character.

\proofstep{Uniqueness from the integrals}
For the tests $j=0$ (or the equal-rank tests), the dual family ranges
over the full indicated tests on the dual models by Fourier inversion
and the invertible translations. Laurent multiples are available in the
complex span. For $h\in G_m$ translate $W'$ on the right by $h$
and $W$ by $\diag(h,1_{n-m})$. In equal rank also replace $\phi(x)$
by $\phi(xh)$. Change variables from $g$ to $gh$ and in unequal
rank from $X$ to $Xh$.

The result is the original test times
$|\det h|^{-s}$ and a nonzero scalar independent of $s$. Taking all
determinant valuations proves the assertion on both sides. Thus the
normalized tests span a $\C[q^{s},q^{-s}]$-module, and by the ideal
statement of Jacquet, Piatetski-Shapiro and Shalika quoted above it
contains $1$. Conversely if a polynomial
$P$ with $P(0)=1$ clears all tests and their normalized span contains
$1$, the ideal is exactly $P(q^{-s})^{-1}\C[q^s,q^{-s}]$. Two such
generators differ by a unit $c q^{ks}$, and regularity and value one
of their inverses at $q^{-s}=0$ force $k=0,c=1$.

The same applies to
the dual. Equation \eqref{eq:jp} now determines the epsilon factor
pointwise, even for an initially unrestricted candidate function.
Write $e_i,e_i'$ for the Laurent polynomials of paired normalized
tests and choose a finite combination $\sum_i c_i e_i=1$.
Then on the entire plane
\[
 \eps(s,\sigma\times\tau,\psi)
     =\omega_\tau(-1)^{1-n}\sum_i c_i e_i'(1-s).
\]
No division by a polynomial that could vanish at the point is needed.
The reverse argument also gives a Laurent polynomial for
$\eps^{-1}$.

Indeed finite linear combinations of the dual
normalized integrals include $1$, and the corresponding
forward combination times $\omega_\tau(-1)^{n-1}\eps$ is $1$
by \eqref{eq:jp}. Thus $\eps$ is a Laurent unit.
In rank one, pairing a character with the trivial
line gives exactly Proposition~\ref{prop:tate} by absorbing the
common quotient measure scalar. Thus the test condition for
lines forces the starting value used in Proposition~\ref{prop:const}.

\begin{lemma}\label{lem:scalejp}
Write $\gamma$ for the multiplier $\eps\, L(1-s,\mathrm{dual})/L(s)$
in the unnormalized functional equation, excluding the sign in
\eqref{eq:jp}. For $t\in K^\times$ the change from $\psi$ to $\psi_t$
multiplies it by
\[
  \omega_\sigma(t)^m\omega_\tau(t)^n |t|^{mn(s-1/2)} .
\]
\end{lemma}
\begin{proof}
Take $j=0$ for unequal ranks. Write $d=n-m$ and use the two matrices
\[
 D_l=\diag(t^{m-1},t^{m-2},\ldots,t^{m-l}),\qquad l=n,m .
\]
Replace $W_l(g)$ by $W_l(D_l gD_l^{-1})$, writing $W_n,W_m$ for
the two functions even when their ranks agree. These have the new
characters since adjacent diagonal entries have ratio $t$.

On dual functions this substitution becomes
\[
 \omega_l(t^{2m-l-1})\wt W_l(D_l gD_l)
\]
by reversing $D_l$ through $w_l$. Both quotient integrals acquire a
common measure factor from $g\mapsto D_m g D_m^{-1}$. This map
normalizes $U_m$ and transforms the quotient measure by a constant.
Any additional right translations preserve it. In the forward
integral the determinant is unchanged.

In unequal rank the lower block of $D_n$ is
$S=\diag(t^{-1},\ldots,t^{-d})$, and $Sw_dS=t^{-d-1}w_d$.
In the dual integral with $j=d-1$ remove this common scalar in both
functions. The new variables are
\[
 y=t^{d+1}D_m gD_m,\qquad
 Y=t^{d+1}\diag(t^{-1},\ldots,t^{-(d-1)})X D_m .
\]
The central characters of the dual functions are inverse, so the
net character factor is $\omega_\sigma(t)^m\omega_\tau(t)^n$.
The determinant changes by $|\det y/\det g|=|t|^{mn}$. The linear
map on $X$ has absolute determinant $|t|^{m(d-1)(n+1)/2}$ by
multiplying the factors attached to the two matrix indices. Including the change of
self-dual measure leaves the power
\[
 mn(s-1+d/2)-m(d-1)(n+1)/2+m(d-1)/2=mn(s-1/2).
\]

For equal ranks also set $\phi_t(x)=\phi(xD_m^{-1})$. This gives
the original test in the forward variable, and the transform for
$\psi_t$ equals $|t|^{n/2}|\det D_m|\widehat\phi(t xD_m)$.
Use $y=tD_m gD_m$ in the dual integral. Again the character powers
are both $n$, and the Fourier and determinant powers sum to
$n^2/2+n^2(s-1)$. The sign in \eqref{eq:jp} stays fixed. Comparing
a nonzero test proves the lemma.
\end{proof}

\begin{corollary}\label{cor:local-symmetry}
For generic pairs, $L$ and $\eps$ are symmetric in the two
representations. Here, as in \eqref{eq:jp}, for unequal
ranks we put the larger rank first.
\end{corollary}
\begin{proof}
It remains to check equal ranks. Write $a=\omega_\sigma(-1)$,
$b=\omega_\tau(-1)$, so $a^2=b^2=1$. Interchange the two
Whittaker functions and use $\psi_{-1}$. The forward test is
unchanged. The self-dual measure is unchanged and the new
transform at $x$ is the old one at $-x$. Thus the dual test
is multiplied by $ab$, by replacing $g$ by $-g$ and using
the dual central characters.

These substitutions are bijective
on the test spaces. Also the change of character alone preserves
the forward ideal by the substitutions in
Lemma~\ref{lem:scalejp}, and likewise for the dual ideal.
The normalized $L$-factors are therefore symmetric. For
the multipliers in the functional equation we have
\[
 a^{n-1}(ab)^n\gamma(s,\tau\times\sigma,\psi)
       =ab\,b^{n-1}\gamma(s,\sigma\times\tau,\psi).
\]
Here $(ab)^n$ comes from Lemma~\ref{lem:scalejp}. Both
prefactors equal $ab^n$, giving the assertion for $\eps$.
\end{proof}

\subsection{A converse with a scalar ambiguity}
\label{sec:local-converse}

\sectionopening{In this subsection, we allow the gamma factors for
twists of rank $r$ to differ by $c^r$. Proposition~\ref{prop:scalar-converse}
shows that $c=1$ and gives the uniqueness used in
Theorem~\ref{th:llc}.}

We use the local converse for supercuspidals of
Henniart \cite[\S1.4, p.~589]{Hen} and the half-rank
bound of Jacquet and Liu \cite[Thm.~1.3, Prop.~3.6 and
Lemma~4.1, pp.~1--3,8--23]{JacLiu}. Here is a proof
in the form needed below, allowing a scalar in the
tests. We recover the central character from the first
cell and give a short version of the two Fourier
eliminations of Jacquet and Liu.

\begin{proposition}\label{prop:scalar-converse}
Let $\pi,\pi'$ be supercuspidals of $G_n$, $n>1$. Suppose
there is $c\in\C^\times$ such that for every supercuspidal
$\tau$ of finite-order central character and rank
$1\le r\le\lfloor n/2\rfloor$,
\begin{equation}\label{eq:scalar-converse}
 \gamma(1/2,\pi'\times\tau,\psi)
           =c^r\gamma(1/2,\pi\times\tau,\psi).
\end{equation}
Then $\pi'\simeq\pi$ and $c=1$. In particular $\pi$ is
determined by the values
\begin{equation}\label{eq:central-ratios}
 \mathcal E_\pi(\tau)=
   \frac{\eps(1/2,\pi\times\tau,\psi)}
        {\eps(1/2,\pi\times\mathbf1,\psi)^r}
\end{equation}
for these tests and the fixed $\psi$, with $\mathbf1$ the
trivial line. No equality of central characters is assumed.
\end{proposition}
\begin{proof}
For these pairs, the two $L$-factors are one
\cite[\S1.4, p.~589]{Hen}, so gamma equals epsilon
and is a Laurent unit as proved after \eqref{eq:jp}.

Equality of \eqref{eq:central-ratios} gives
\eqref{eq:scalar-converse} by taking $c$ to be the
ratio of the factors against the trivial line.
For any supercuspidal test in these ranks, twist by
the unramified character with value $z$ on $\varpi$.
Its central character at $\varpi$ becomes
$z^r\omega_\tau(\varpi)$. Taking a root to make this
value one, and then multiplying $z$ by arbitrary roots
of unity, gives infinitely many tests with finite-order
central character, since the unit restriction has finite
order.

Both gamma factors at $1/2$ are Laurent monomials
in $z$, by the unit property and the translation of $s$
in the integrals. Thus \eqref{eq:scalar-converse} holds
without restricting the order of the central character. By
\cite[\S\S2.6 and 2.8, pp.~595--596]{Hen} the gamma
factor against any irreducible generic test is the
product over its supercuspidal support, including
twists in every segment. This group-side result
extends the identity to all irreducible generic tests
in these ranks. In particular all gamma factors used
below are finite and nonzero at $1/2$.

\proofstep{A common restriction}
Write $e_i$ for the $i$th element of the dual basis and
$P_k=\{g\in G_k:e_k g=e_k\}$. We pair
Whittaker functions $W,W'$ for $\pi,\pi'$ with common
character $\psi$ whenever they agree on $P_n$. Right translation by the same $p\in P_n$
preserves this condition. There is such a pair with
$W(1)=W'(1)=1$. Indeed supercuspidals are generic by
\cite[Thm.~4.4, p.~454]{BZfirst}. Indeed the top derivative
is the quotient by the relations $uv-\psi(u)v$ for $u\in U_n$,
taken successively along the last columns. A nonzero linear form
on this one-dimensional quotient gives a Whittaker functional.
Start with functions with these values. For $k=1,\ldots,n-1$
make them agree on $\diag(G_k,1_{n-k})$, assuming
agreement in the preceding size.

Choose $d\ge1$
so that both functions are fixed on the right by
$1_k+\pp^d M_k(\OO)$ in this block. Average their
right translates by
\[
       1_n+\sum_{i=1}^k x_i E_{i,k+1}
\]
against $\psi(-x_k)$ on $(\pp^{-d-b})^k$ with Haar
probability, using matrix units $E_{ij}$. On
$\diag(g,1_{n-k})$ the phase in the average is
$\psi((e_k g-e_k)x)$ by upper unipotent equivariance.
By \eqref{eq:sd} the operation multiplies the original
values by the indicator of $e_k g\equiv e_k\bmod\pp^d$.
On this set put $t=1_k+{}^te_k(e_k g-e_k)$. Then $gt^{-1}\in P_k$, so the two
original values agree by right invariance under $t$
and agreement on $P_k=U_k\diag(G_{k-1},1)$ in this
block. The value at one remains one. At the last step
the same description of $P_n$ gives a paired vector.

\proofstep{Compactness}
The restriction of any Whittaker function of either
representation to $P_n$ has compact support modulo
$U_n$. Set $m=n-1$ and restrict to $\diag(G_m,1)$.
To verify this, use Iwasawa decomposition to reduce to
$D=\diag(a_1,\ldots,a_m,1)$ and finitely many right
compact translates of a fixed vector $v$. Write
$a_n=1$. For each $i<n$ the simple root subgroups
at some common integral depth fix all these vectors.
If the Whittaker value at $D$ is nonzero then
$\psi(xa_i/a_{i+1})=1$ for every $x$ at that depth.
This bounds $|a_i/a_{i+1}|$ above.

For the lower bound
consider the upper radical of type $(i,n-i)$. The
ordinary Jacquet module is zero, so averaging over
some compact open subgroup of this radical kills all
the indicated vectors. Indeed write them as finite
sums of differences for the radical and take a
compact open subgroup containing the finitely many
translations. On that subgroup the only simple
root coordinate is $(i,i+1)$. If $|a_i/a_{i+1}|$
were sufficiently small, conjugation by $D$ would
put this coordinate in the kernel of $\psi$ for
the entire subgroup. Averaging would leave the
Whittaker value unchanged, forcing it to be zero.
The bounds and $a_n=1$ leave finitely many diagonal
valuation lists. The dual argument is identical.

Write
\[
 Y_j(g,X)=\begin{pmatrix}
      g&0&0\\ X&1_j&0\\0&0&1_{n-r-j}
   \end{pmatrix},
 \qquad g\in G_r,\quad X\in K^{j\times r},
               \quad 0\le j<n-r .
\]
For any Whittaker function of either representation,
its values here have compact support in
$(U_r\backslash G_r)\times K^{j\times r}$ modulo
the Whittaker character. Indeed write $uY_j(g,X)$
in a fixed compact set for some $u\in U_n$, by the
compactness on $P_n$ proved above. In the middle
column block, $u_{12}$ and $u_{22}$ are bounded.

Since $u_{22}$ is upper unitriangular its inverse
is bounded. From the lower left blocks we obtain
boundedness of $u_{22}X$, hence of $X$. Then
$u_{11}g$ is bounded and its determinant is bounded
away from zero, as required. For $j=0$ the same
argument just omits the middle block. This reasoning
also applies after any fixed right translation and
to the duals.

\proofstep{The first cells}
For $0\le h<n$ put
\[
 A_h=\begin{pmatrix}0&1_{n-h}\\1_h&0\end{pmatrix}.
\]
We say $g$ has height $h$ if the first nonzero entry
of $e_ng^{-1}$ has index $n-h$. If that entry is $a$,
then $g=uA_h a^{-1}p$ with $u\in U_n$, $p\in P_n$,
writing $a^{-1}$ for the scalar. Indeed
$e_n A_h^{-1}=e_{n-h}$, and a unitriangular column
operation on $e_ng^{-1}$ clears all later entries.
This also verifies the converse.

For a tested rank $r$, take $j=n-r-1$ in
\eqref{eq:jp}. The forward Whittaker arguments belong
to $P_n$. The dual index is zero, and the two dual
integrals differ by the multiplier $c^r$. By separation
\cite[\S3.2, p.~325]{JS85}, applied with the common
nonvanishing weight $|\det g|^{(1-(n-r))/2}$ included,
the dual values satisfy the same relation pointwise.
Indeed the dual test functions range over the Whittaker
models with character $\psi$ of all irreducible
generic representations of $G_r$, by inverse transpose
\cite[(2.1.22)(3), p.~21]{Wed}.

The separation lemma
at conductor zero implies the same statement for any
$\psi$ by translating both functions on the left by a
diagonal matrix changing the character. This rescales
the quotient measure by a constant. At $g=1_r$ the
original arguments of $W,W'$ are
\[
       w_n\diag(1_r,w_{n-r})
              = A_r\diag(w_r,1_{n-r}).
\]
Right translation in $P_n$ now gives
$W'(A_r p)=c^r W(A_r p)$ for every $p\in P_n$.
For $r=1$ evaluate instead on
$g_x=1_n+xE_{n,n-1}$ with $x\ne0$. This has height one and $a=-x$.

By the factorization just proved,
\[
 W'(g_x)=c\,
 \frac{\omega_{\pi'}((-x)^{-1})}{\omega_\pi((-x)^{-1})}
 W(g_x).
\]
Take a pair with $W(1)=W'(1)=1$. Both functions
have value one for all sufficiently small
$x$. Thus the character ratio is constant on all
elements of sufficiently negative valuation. Comparing
at $z$ and $zy$ in this range, for arbitrary $y\in K^\times$,
shows that the ratio is trivial and $c=1$. We now have
$W=W'$ at every height through $\lfloor n/2\rfloor$
for every paired vector, including height zero.
If tests of every rank below $n$ are allowed, the
same proof already gives equality at every height
and proves the usual converse. With the smaller range
we continue as follows.

\proofstep{Increasing the height}
Let $\lfloor n/2\rfloor<h<n$, $r=n-h$, $k=h-r$,
$A=A_h$, and suppose equality holds at every smaller
height. Use the two functions translated on the right
by $A$ in the functional equation with test rank $r$
and forward index $r-1$. The dual index is $k$. The
dual integrand evaluates the original functions at
\[
       B=w_n\,{}^tY_k(g,X)^{-1}\diag(1_r,w_h)A .
\]
Since
$e_nB^{-1}=e_r{}^tY_k(g,X)w_n$ and column $r$
of $Y_k$ vanishes in positions $i>r+k=h$, the first
nonzero coordinate of $e_nB^{-1}$ has index at least $r+1$. Its height
is at most $h-1$.

Thus the dual integrals coincide.
The gamma factors agree, so the forward integrals
coincide as well. Apply the same separation lemma with
the opposite character, this time to the difference
integrated in $X$ with the determinant weight. The
compactness verified above permits this, and left
multiplication of $g$ by $U_r$ gives precisely its
Whittaker character. Evaluation at $g=1_r$ gives
\begin{equation}\label{eq:height-av}
       \int (W-W')((1_n+X)A)\,\dd X=0
\end{equation}
for every pair. Here and below $X$ denotes the matrix
supported on $\{r+1,\ldots,2r-1\}\times\{1,\ldots,r\}$,
with integration over the corresponding entries. When
$r=1$ this already proves equality at $A$.

\proofstep{Eliminating the rectangle}
The same integral identity holds with an arbitrary
$p$ satisfying $e_rp=e_r$ inserted between $1_n+X$
and $A$, since $A^{-1}pA\in P_n$. This observation
continues to hold for each restricted identity proved
for every pair. Denote the free block entries by
$x_{ab}=X_{r+a,b}$. First remove the part $b\le a$
in descending order of $a$. At the step $a=i$ suppose
$x_{ab}=0$ when $a>i$ and $b\le a$, and integrate
over the remaining entries. Let $y$ be a column
supported in the first $i$ positions,
$e=e_{r+i+1}$ and $R=eX$.

Then $R$ is supported in
columns $\ge i+2$ and $(Xy)_j=0$ for $j\notin\{r+1,\ldots,r+i\}$.
For $i=r-1$ we have $R=0$. Use $p=1_n+ye$.
Direct multiplication gives
\[
 \begin{aligned}
  X'&=X-(Xy)R,\\
  (1_n+X)p&=
     \big(1_n+y(e-R)+(Xy)e\big)(1_n+X').
 \end{aligned}
\]
The first factor on the right is upper unitriangular.
Only the entry $(r+i,r+i+1)$ can contribute to its
Whittaker character, which is
$\psi(\sum_{b\le i}x_{ib}y_b)$. The change $X\mapsto X'$
is a translation of a block of entries by functions
of unchanged entries, since $R$ and $Xy$ are unchanged.
It preserves the domain, the measure and that character.
Thus all Fourier integrals in $x_{i1},\ldots,x_{ii}$
of the partially integrated difference vanish. Fourier
inversion gives the identity with these entries zero.

Now only $a<b$ remains. Ascend through columns
$i=2,\ldots,r$, supposing all earlier columns zero.
Take a linear form $z$ supported in positions
$r+1,\ldots,r+i-1$ and the column $v={}^te_{i-1}$.
Then $Xv=0$ and
\[
        (1_n+X)(1_n+vz)
            =\big(1_n+v(z-zX)\big)(1_n+X).
\]
The inserted factor fixes $e_r$ on the right. The new left
factor is upper unitriangular with character
$\psi(-zX\,{}^te_i)$. Varying $z$ and applying
Fourier inversion sets all remaining entries of
column $i$ to zero.

Every inversion here concerns
a locally constant compactly supported function,
also after setting any subset of variables to zero.
We obtain $W(A)=W'(A)$ for all pairs. Translation
by $P_n$, the common central character and the
height factorization give equality throughout
height $h$. Induction proves equality everywhere,
and a common nonzero Whittaker function proves
isomorphism.
\end{proof}

\proofstep{An application to varying additive characters}
Suppose the supercuspidal bijections in the next theorem
are initially given for each nontrivial character $\psi$
separately, with just the character rule, duals and the
pair epsilon identity for that character. Write
$\pi_\psi(R)$ for the image of an irreducible Weil class
$R$. Then independence of $\psi$ and the determinant rule
follow together by induction from rank one. Suppose they
hold in all ranks less than $n=\dim R$. Fix $t\in K^\times$
and set $\pi=\pi_\psi(R)$, $\pi'=\pi_{\psi_t}(R)$.

Test against the common lower-rank images $\tau$, of rank
$r<n$. In the two dilation laws of Lemma~\ref{lem:scalejp}
and \eqref{eq:scale} the factors for the lower-rank
determinant and for the norm agree. The Euler factors and
their duals are one, also on the Weil side. Indeed any
inertia invariants in a tensor would contain a Frobenius
eigenline, making one irreducible an unramified twist of
the dual of the other, impossible in unequal ranks.

Consequently \eqref{eq:scalar-converse} holds with
\[
            c=\frac{\det R(\Art_K(t))}{\omega_{\pi'}(t)} .
\]
The tests exhaust the required classes by bijectivity.
Proposition~\ref{prop:scalar-converse} gives $\pi'\simeq\pi$
and $c=1$ for every $t$, proving both assertions. The proof
below requires only one nontrivial $\psi$, since we can
apply stability under highly ramified twists.

\subsection{The correspondence and its characterization}

\sectionopening{In this subsection, we state the local correspondence
with the normalizations of Sections~\ref{sec:char} and~\ref{sec:test},
and prove that the stated properties characterize
it.}

\begin{lemma}[Poles of supercuspidal pairs]\label{lem:super-pair-pole}
For supercuspidals $\sigma,\tau$ of ranks $n,m$, respectively,
$L(s,\sigma\times\tau)=1$ if $n\ne m$. For $n=m$ its poles
are simple and occur exactly at the $s_0$ satisfying
$\sigma\nu^{s_0}\simeq\tau^\vee$.
\end{lemma}
\begin{proof}
We supply the equal-rank argument omitted in
\cite[\S8.1, Prop.~(ii), p.~443]{JPSS}.
For $n>m$ take $j=0$ in the local integral. The restriction
of $W$ to $\diag(G_m,1_{n-m})$ has compact support modulo
$U_m$ by the adjacent-ratio bounds in the proof of
Proposition~\ref{prop:scalar-converse}. Thus every such
integral is Laurent polynomial in $q^{-s}$, so the
fractional ideal theorem gives $L=1$. Interchange the
representations if $m>n$.

Let $n=m$, $z=\varpi I_n$ and
\[
 \mathcal S=\{g\in U_n\backslash G_n:0\le\ord\det g<n\},
 \qquad b(s)=\omega_\sigma(\varpi)\omega_\tau(\varpi)q^{-ns}.
\]
The product $W(g)W'(g)$ is supported on a compact subset of
$\mathcal S$ when restricted to this set. Indeed the same
bounds control the adjacent ratios in Iwasawa coordinates
after division by the last diagonal entry. The determinant
condition then bounds every diagonal valuation. For $n=1$
the strip consists of the units.

Decompose the integral into $z^k\mathcal S$, $k\in\Z$.
On the indicated compact support the last row $e_ng$ ranges
over a compact set disjoint from zero. Thus
$\phi(\varpi^k e_ng)$ vanishes uniformly for $k\ll0$ and
equals $\phi(0)$ for $k\ge k_0$. Summing the geometric series,
we obtain, modulo Laurent polynomials,
\[
 Z(s)\equiv
 \frac{b(s)^{k_0}\phi(0)}{1-b(s)}
 \int_{\mathcal S} W(g)W'(g)|\det g|^s\,dg .
\]
Every possible pole is simple. If $b(s_0)=1$, the last
integral at $s_0$ is an integral on
$U_n\langle z\rangle\backslash G_n$ and defines an invariant
pairing of $\sigma\nu^{s_0}$ with $\tau$. Hence it vanishes
unless these are dual.

Conversely, for a dual pair choose $t\in\R$ making
$\rho=\sigma\nu^{s_0+t}$ have unitary central character.
Then $\tau\nu^{-t}\simeq\rho^\vee$. The representation $\rho$
is unitarizable, since integration of the squared modulus of
a matrix coefficient over the quotient by the center defines
an invariant norm for a fixed nonzero smooth dual vector. The integral
is finite by supercuspidality and its kernel is zero by
irreducibility. Thus conjugation identifies its Whittaker
model with the dual model for the inverse character. Taking
a nonzero function in this model and its conjugate, then
undoing the twists, makes the integrand at $s_0$ an absolute
square with positive integral. Choose $\phi(0)=1$. This test
has a pole, and the fractional ideal theorem gives the same
pole for the generator. Since that generator is a finite
Laurent combination of tests it has no other poles.
\end{proof}

\begin{theorem}\label{th:llc}
For each $n>0$ there is a bijection $\rec_K$ from irreducible smooth
representations of $G_n$ up to isomorphism to $n$-dimensional
parameters up to isomorphism. It has the following properties.
\begin{enumerate}
\item Supercuspidals correspond to irreducible Weil representations,
and in rank one characters correspond by $\chi\mapsto\chi\circ a_K$.
Determinants correspond to central characters:
$\det\rec_K(\pi)=\omega_\pi\circ a_K$. Twisting by
$\chi\circ\det$ and taking contragredients correspond to tensoring by
$\chi\circ a_K$ and taking duals.
\item For supercuspidal $\sigma$, the unique irreducible quotient
$\St_d(\sigma)$ of the \emph{increasing} induction
\[
  \sigma\nu^{-(d-1)/2}\times\cdots\times\sigma\nu^{(d-1)/2}
\]
has parameter $\rec_K(\sigma)\otimes S_d$.

The unique irreducible quotient of a product of essentially discrete
blocks in \emph{decreasing} order of their real exponents (ties allowed)
has the direct sum of their parameters.
\item For generic test pairs the factors in \eqref{eq:jp} are
\eqref{eq:l} and \eqref{eq:eps} of
$\rec_K(\sigma)\otimes\rec_K(\tau)$, with the dual tensor for the
dual $L$-factor.
\end{enumerate}
The supercuspidal rule is forced by the character rule, irreducibility
and the test equations with smaller supercuspidals including the
normalized span condition. The quotient rules force the rest. All
statements commute with isomorphisms of local fields.
The bijection extends to rank zero by pairing the sole irreducible
of the trivial group with the zero parameter.
\end{theorem}

\begin{proof}
We separate the existence of the supercuspidal correspondence
from its extension to all irreducibles. The classical theorem is due to
Harris and Taylor~\cite[Thm.~A, pp.~1--2]{HT99}, \cite{HT01}
and Henniart~\cite[\S\S1.1--1.3, pp.~439--440]{Hen00}. For its use here one may take
Scholze~\cite[Thms.~1.2(c)--(d), 12.3, 14.1(i)--(v),
pp.~3, 31--32, 35--36]{Sch}. We take his normalized $\sigma(\pi)$
on supercuspidals. Theorem~12.3 gives bijectivity and
Theorem~14.1 gives duality and the pair identities.
As explained in his footnote~9, evaluating factors on a formal
sum of supercuspidal supports would in general give incorrect
factors for an irreducible quotient.
Alternatively, take $\pi^0$ from Theorem~\ref{th:sim}
or Theorem~\ref{th:tower}, or put $\pi^0=\mathcal W_K^{-1}$
by Theorem~\ref{th:point-correspondence}.
Section~\ref{sec:comparison-cyclic} specifies the inputs.
All three constructions already give the twist and central
character identities. We derive these identities below also
from the following weaker assumptions. We require a
family of rank-preserving bijections $\pi^0$ from irreducible
Weil classes to supercuspidal classes, agreeing with class field
theory in rank one, preserving duals and satisfying
\begin{equation}\label{eq:fixed-super}
 \eps(s,\pi^0(R)\times\pi^0(U),\psi)
     =\eps(s,R\otimes U,\psi)
\end{equation}
for one fixed nontrivial $\psi$. Henniart~\cite[\S1.1, p.~588]{Hen}
sends geometric Frobenius to a uniformizer, as in \eqref{eq:art}.
For the conventions on the two sides see
\cite[\S1.3, pp.~168--169]{Hen01} and \cite[\S1.2, pp.~588--589]{Hen}.
The constants are those of
Propositions~\ref{prop:tate} and~\ref{prop:const} on the Weil
side and of \eqref{eq:jp} on the group side. Our field has
characteristic zero and finite residue field.

\proofstep{Twists}
Let $\chi$ be a character of $K^\times$ and denote also by
$\chi$ its pullbacks by $\det$ and $a_K$. For ranks $n>m$
of two supercuspidals $\pi,\tau$, the two ways of twisting
the pair give the same epsilon function. Indeed replace
$W$ by $(\chi\circ\det)W$ or $W'$ by $(\chi\circ\det)W'$.
The forward integrands acquire the same factor
$\chi(\det g)$. The ratio of the two factors on the dual
integrands is
\[
  \chi\big(\det w_n/(\det w_{n-m}\det w_m)\big)
        =\chi(-1)^{m(n-m)} .
\]
This equals $\chi(-1)^{m(n-1)}$ since $m(m-1)$ is even.

It cancels the change of sign in \eqref{eq:jp}.
Both $L$-factors are $1$ by \cite[\S1.4, p.~589]{Hen}.
Induct on $n$ from the character rule. For every $U$ of
smaller dimension, the twist identity, the induction
hypothesis and \eqref{eq:fixed-super} give
\[
 \begin{aligned}
  \eps(s,\pi^0(R)\chi\times\pi^0(U),\psi)
   &=\eps(s,\pi^0(R)\times\pi^0(U\chi),\psi)\\
   &=\eps(s,R\otimes U\chi,\psi)\\
   &=\eps(s,\pi^0(R\chi)\times\pi^0(U),\psi).
 \end{aligned}
\]
The smaller tests run over all supercuspidals by bijectivity.
Proposition~\ref{prop:scalar-converse} with $c=1$ gives
$\pi^0(R)\chi\simeq\pi^0(R\chi)$.

\proofstep{Euler factors}
For arbitrary irreducibles $R,U$ the order of the pole at
$s$ of the group factor of $\pi^0(R),\pi^0(U)$ is
\[
 \dim\operatorname{Hom}_{G_n}
       \big(\pi^0(U)^\vee,\pi^0(R)\nu^s\big)
\]
in equal rank $n$, and zero in unequal ranks. Indeed
each unramified $\lambda$ with
$\pi^0(R)\simeq\pi^0(U)^\vee\lambda$ contributes
$(1-\lambda(\varpi)q^{-s})^{-1}$ by
Lemma~\ref{lem:super-pair-pole} and normalization at $q^{-s}=0$,
as in \cite[(2.5.1.1), p.~32]{Wed}. It contributes a pole precisely
for $\lambda=\nu^{-s}$. By twists, duals and bijectivity
the multiplicity equals
$\dim\operatorname{Hom}_{W_K}(U^\vee,R\nu^s)$ in all ranks.
This is the dimension of the Frobenius-fixed space of
$(R\nu^s\otimes U)^{I_K}$, hence the pole order of the
Weil factor by semisimplicity of Frobenius. The two
reciprocal polynomials in $q^{-s}$ have constant term $1$
and every nonzero complex number occurs as $q^{-s}$.
The factors therefore agree, also for the dual pair.

\proofstep{Central characters}
For $n=\dim R>1$, put $\Delta_R=\det R\circ\Art_K$.
Take $c$ of sufficiently large valuation, and a character
$\mu$ of conductor $a=v(c)-b$ with
$\mu(1+x)=\psi(x/c)$ for $x\in\pp^{\lceil a/2\rceil}$,
as constructed before Proposition~\ref{prop:stable}.
Apply \eqref{eq:fixed-super} to $R\mu$ and the trivial
line. We have just proved twist compatibility, and both
pairs and their duals have $L$-factor one. Thus the gamma
factors agree. By Propositions~\ref{prop:stable}
and~\ref{prop:autstab}, proved below independently of
this theorem, this says
\[
  \Delta_R(c)\gamma(s,\mu)^n
      =\omega_{\pi^0(R)}(c)\gamma(s,\mu)^n .
\]
Cancel the nonzero Tate factor.

For any $y\in K^\times$
apply the conclusion at $c$ and $yc$ with both valuations
sufficiently large and divide. This gives
$\Delta_R(y)=\omega_{\pi^0(R)}(y)$. In rank one it is
already the character rule. Now Lemma~\ref{lem:scalejp}
and \eqref{eq:scale} give \eqref{eq:fixed-super} for
every nontrivial additive character. These deductions use
no further compatibility theorem for supercuspidals.

The segment and Langlands classifications
\cite[(2.2.9), (2.3.6)--(2.3.9)]{Wed},
\cite[\S\S2.5--2.9, pp.~594--596]{Hen}
give the stated quotients and a unique multiset of essentially discrete
blocks for every irreducible representation. The segment in the latter
reference starts at the supercuspidal $\sigma\nu^{-(d-1)/2}$ and takes
$d-1$ successive steps by $\nu$. Its string is therefore precisely
$\rec_K(\sigma)\otimes S_d$. Comparing the two multiset classifications
proves bijectivity. On the induced module the center acts by the
product of the central characters because $\delta_P$ is trivial there.

For a segment the twisting exponents sum to zero, so this agrees with
the determinant. A common twist changes all exponents by the same real
amount and respects the ordering. Duality replaces each block by its
dual and reverses the order. Indeed pull back by
$g\mapsto w_n\,{}^tg^{-1}w_n^{-1}$ with $w_n$ the antidiagonal
permutation matrix. This exact operation gives the contragredient
on irreducibles by the theorem of Gelfand and Kazhdan, as recalled
in \cite[(2.1.22)(3), p.~21]{Wed}.

It takes
the upper parabolic to the upper parabolic in reversed block
order, carrying the normalizing modulus along with it by
transport on the radical. On each diagonal block it induces
the same operation of that size. Thus it takes the unique
quotient to the unique quotient of the reversed dual data,
which remain ordered since real exponents change sign. Applying
it first to the segment induction dualizes the supercuspidal
as well as reversing the string. On strings
the dual is identified by reversing the basis with alternating signs.
Thus a segment starting at $\sigma$ of length $a$ has dual
starting at $\sigma^\vee\nu^{1-a}$, with the contragredient
on $\sigma$ understood in \cite[\S2.6, p.~595]{Hen}.

For the two segments of lengths $a,b$ attached to $R,U$, put
$t=(a+b-2)/2$. In the notation of Henniart~\cite[\S2.6, p.~595]{Hen}
the initial supercuspidals are
\[ \pi^0(R)\nu^{-(a-1)/2},\qquad \pi^0(U)\nu^{-(b-1)/2} .\]
In the $L$-product his exponent $a+b-1-j$ becomes $t-(j-1)$,
and in the gamma product $i+j-2$ becomes $(i-1)+(j-1)-t$.
For the automorphic segment formula see
\cite[Thm.~8.2(5), pp.~444--445]{JPSS}.
The supercuspidal comparison and Proposition~\ref{prop:pair-blocks}
therefore give both factors for the tensor parameter. Applying
the $L$-identity also to the two dual segments gives the epsilon
identity by the definition of $\gamma$. This is the extension
in \cite[\S2.7, p.~595]{Hen}.

For Langlands quotients, multiply over all pairs of segments
as in \cite[\S\S2.8--2.9, p.~596]{Hen}. The parameter tensor
distributes over direct sums, and \eqref{eq:l}--\eqref{eq:eps}
multiply. In the generic case the standard induction is irreducible
by~\cite[(2.4.3)--(2.4.5)]{Wed}, so by
\cite[Thm.~9.5, pp.~462--463]{JPSS} we obtain the integral factors
of \eqref{eq:jp}. For nongeneric pairs we use the multiplicative
extension as the definition.

The same quotient rule holds for every order in which no earlier segment
precedes a later one \cite[(2.2.8)--(2.2.9)]{Wed}. Write a segment by its
bounded core, length $d$ and initial exponent $h=t-(d-1)/2$. Then
\[
 \Delta\ \text{precedes}\ \Delta'\iff
 \text{equal cores},\ h'=h+k,\ k\in\Z,\ 1\le k\le d<k+d',
\]
i.e.\ $\Delta\cup\Delta'$ is a segment, neither contains the other, and
$\Delta'$ ends further along; in particular $t<t'$. Sorting a nonpreceding
list by decreasing centers uses only swaps of neighboring inversions.
Each inverted pair is unlinked, so its two orders give irreducible
isomorphic inductions. Induction in stages identifies the full
induced modules and hence their quotients, without requiring
irreducibility of the full induction. This also holds when the inducing
supercuspidals are only isomorphic to one class, with exponents
$i-(d-1)/2$, $0\le i<d$.

In rank zero central characters and determinants are trivial, twists and
duals act trivially, and the empty induction is the trivial line;
zero-dimensional factors may be omitted. Integral tests have $0<m\le n$; for
$n<m$ interchange the entries in the symmetric factor formula.

Now let a proposed map on individual supercuspidals satisfy
the test conditions. We do not assume even that it is constant on
isomorphism classes. In rank one it agrees with the bijection. Suppose agreement
holds below $n$ and let $\sigma$ be supercuspidal of rank $n$. Take
the preimage $\sigma_0$ of its proposed parameter under the bijection.
By hypothesis the proposed parameter of a supercuspidal is an
irreducible Weil representation, so $\sigma_0$ is supercuspidal by
the first part of the theorem.

For every supercuspidal $\tau$
of rank $m<n$, the parameter prescribed for the pair is therefore
the reference tensor of $\sigma_0,\tau$. The uniqueness argument after
\eqref{eq:jp} identifies the factors for $\sigma,\tau$ with those for
$\sigma_0,\tau$. In particular the two functions
\[
 \gamma(s,\sigma\times\tau,\psi)=
 \eps(s,\sigma\times\tau,\psi)
 \frac{L(1-s,\sigma^\vee\times\tau^\vee)}{L(s,\sigma\times\tau)}
\]
agree. In fact both $L$-factors here are one. If the tensor of two
irreducible Weil representations has inertia invariants, that subspace
contains a Frobenius eigenline, hence an unramified character.

By
tensor adjunction one representation must be an unramified twist of
the dual of the other, impossible in unequal ranks. Applying
Proposition~\ref{prop:scalar-converse} to these tests at
$s=1/2$ gives $\sigma\simeq\sigma_0$. This is the case
$c=1$ of the argument, recovering the converse theorem
of Henniart recalled in \cite[\S1.4, p.~589]{Hen}.
This induction uses no surjectivity of the proposed
map. Successively applying the two quotient rules proves
uniqueness in every rank.

Finally, a topological field isomorphism preserves degrees, norm subgroups
and traces; it transports the reciprocity map (Lemma~\ref{lem:art}), the
constants (Proposition~\ref{prop:const}, on every finite extension),
self-dual measures \eqref{eq:sd}, Whittaker models, test integrals and
ordered inductions, so uniqueness identifies the transported parameter.
Changing the isomorphism of closures conjugates the construction, and
conjugation by $G_K\smallsetminus W_K$ preserves classes: each irreducible
Weil factor is an unramified twist of a finite-image representation
extending to $G_K$ \cite[(3.1.3)--(3.1.5)]{Wed}; conjugate that and keep the
twist and string.
\end{proof}

\proofstep{Compatibility of the two descriptions}
A finite indexing set for matrices can be identified with
$\{1,\ldots,n\}$ in any order. Two such identifications differ
by inner conjugation by a permutation, which is intertwined by
the representing operator. By Lemma~\ref{lem:primitive-traces} the
primitive traces determine the centered blocks. Summing the string
characters recovers the dimension and trace of the underlying Weil
action. Thus the
determinant comparison holds for every smooth matrix action with
that trace, since the determinant is unchanged on composition
factors taken in direct sum.

Conversely the multiset version
which requires equality for every triple of factors satisfying
the generic integrals determines the same correspondence. Such
triples exist by the integral theorem. It makes no difference if
one uses the dual integrals with $j=0$ to define the dual ideal
in unequal ranks, since all the allowed $j$ have the same
generator by \cite[Thm.~2.7]{JPSS}. In equal rank the Fourier
transform is bijective. Thus the same smaller-rank argument
forces the same supercuspidal values, and the preceding segment
and quotient rules force every other value.

Hence the classes are unique over all finite extensions and bases. Changing
the chosen prime by $s$ (or any isomorphism of valued fields with compatible
closures) sends the bounded core to $w\mapsto R(s^{-1}ws)$ and keeps the
string length and real exponent. Representatives and intertwiners may be
chosen freely within classes, and no condition outside the irreducible
domain is needed.

\subsection{The spherical Hecke polynomial}\label{sec:sat}

\sectionopening{In this subsection, we express the spherical Hecke
polynomial in terms of the inducing characters. We use
Proposition~\ref{prop:spherical-normalization} in
Section~\ref{sec:strong}.}

Put $C=\GL_n(\OO)$, with Haar measure normalized by $\vol(C)=1$.

\begin{proposition}\label{prop:spherical-normalization}
An irreducible representation of $\GL_n(K)$ is spherical if and
only if it is the Langlands quotient of unramified characters.
Its unramified characters, with multiplicities, are determined by
the eigenvalues in \eqref{eq:sat}.
\end{proposition}
\begin{proof}
We prove the group assertion of
\cite[(4.1.3)--(4.1.8), pp.~40--41]{Wed} directly.
First, a supercuspidal with $C$-fixed vectors has rank one.
Suppose otherwise. Choose a nonzero fixed vector $v$
and a linear form taking value one on $v$.

Averaging
the form over $C$ gives a smooth form $\ell$ with that
same value. The bi-$C$-invariant matrix coefficient
$f(g)=\ell(gv)$ is compactly supported modulo the center
by \cite[(2.2.7), p.~23]{Wed}. Its support on the shell
$\ord\det g=0$ is compact, since the determinant
valuation bounds the central power of $\varpi$ on
any compact set of representatives. The shell contains
the identity.

Diagonal reduction over the discrete valuation ring
gives double coset representatives
$D=\diag(\varpi^{a_1},\ldots,\varpi^{a_n})$ with
$a_1\le\cdots\le a_n$. Write $s_j=a_1+\cdots+a_j$.
This is the least valuation of a nonzero minor of size
$j$, since left and right multiplication by integral invertible matrices preserve
the ideal of such minors. Among the finitely many cosets
on that shell with $f(D)\ne0$ choose one minimizing
$\sum_{j<n}s_j$. For $u\in U_n$ the leading minors of
$Du$ show that none of these partial sums can increase.
If $u_{ij}\notin\OO$ with $i<j$, take the minor with index sets
$\{1,\ldots,i\}$ and $\{1,\ldots,i-1,j\}$.

It is
$\varpi^{s_i}u_{ij}$, so the $i$th sum strictly decreases.
It follows that
\[
        f(Du)=f(D)\mathbf1_{U_n(\OO)}(u).
\]
On the other hand the zero Jacquet module permits a
compact open subgroup of $U_n$ containing $U_n(\OO)$
over which the average of $v$ vanishes. Indeed the
conjugates of $U_n(\OO)$ by the powers of
$\diag(1,\varpi,\ldots,\varpi^{n-1})$ exhaust $U_n$
in increasing order. Take one containing all translations
in a finite expression of $v$ as a sum of differences.
Integrating the displayed equality over it gives the
contradiction $0=f(D)\operatorname{vol}(U_n(\OO))$.

Fixed vectors under a compact open subgroup are an exact
functor by averaging. In normalized parabolic induction,
evaluation at one identifies the $C$-fixed space with
the space fixed by the integral Levi, by Iwasawa
decomposition and triviality of the modulus on integral
points. Thus if an irreducible has fixed vectors, every
member of its supercuspidal support must have fixed
vectors and so must be an unramified line. Moreover, no
segment of length $d>1$ can occur in its Langlands
quotient description.

For an unramified character $\chi$
the increasing induction defining $\St_d(\chi)$ has just
one fixed line. This is the subrepresentation
$\chi\circ\det$, by cancellation of the Borel modulus.
Its image in the quotient is zero, since the quotient
is essentially square integrable and $\chi\circ\det$
is not. Indeed the latter has
constant absolute value on the shell
$\ord\det g=0$, which has infinite volume for $d>1$ by the
infinitely many distinct translates of the integral group.
Here we use \cite[(2.2.3), (2.2.8)--(2.2.9), (2.3.6)--(2.3.9)]{Wed}.

Conversely the induction from any list of unramified
lines $\chi_i$ has just one fixed line, hence exactly
one spherical constituent with multiplicity one. All
its constituents have that same supercuspidal support
by \cite[\S1.10, pp.~174--175]{Zel}. By the preceding
argument the spherical one must be the decreasing
quotient with singleton segments. This proves the
classification. Put $\alpha_i=\chi_i(\varpi)$. For the parameter $D$
defined by the diagonal action with these Frobenius
eigenvalues, trivial inertia and $N=0$, we have
\begin{equation}\label{eq:sat}
 P_D(T)=\prod_i(1-\alpha_iT),\qquad
 \lambda(\mathbf1_{C\diag(\varpi 1_j,1_{n-j})C})
 =q^{j(n-j)/2} e_j(\alpha_1,\ldots,\alpha_n)
\end{equation}
where $C=\GL_n(\OO)$ has volume one and $e_j$ is elementary symmetric.

To prove the second equality use right cosets $gC$. They classify
lattices between $\varpi\OO^n$ and $\OO^n$ of index $q^j$, or
codimension-$j$ subspaces modulo $\varpi$. Eliminate in descending
order of the coordinates, using the last nonzero coordinate of each
independent column as pivot. For a set $S$ of $j$ nonpivot indices the upper triangular
representatives have diagonal $\varpi$ on $S$ and $1$ elsewhere, with
free residue entries precisely at $(a,b)$ with $a\in S$, $b\notin S$,
$a<b$. The number of free entries is
$\sum_{a\in S}(n-a)-j(j-1)/2$.

The spherical function in the induced
model with value one at the identity evaluates there as
$q^{-\sum_{a\in S}(n+1-2a)/2}\prod_{a\in S}\alpha_a$.
Multiplying by the number of representatives gives the exponent
$j(n-j)/2$, independently of $S$. Summing and passing to the
spherical quotient gives \eqref{eq:sat}. Exactness on fixed vectors
follows by compact averaging. In particular the $j=n$ eigenvalue is
$\omega_\sigma(\varpi)$, detecting the determinant of the
spherical class. Taken together, all the eigenvalues recover
the unordered list $\{\alpha_i\}$ by the polynomial in
\eqref{eq:sat}. Thus the argument needs no supercuspidal
correspondence. Once Theorem~\ref{th:llc} is applied, these
are precisely its parameters with trivial inertia and
$N=0$, since every such parameter is a sum of unramified
lines.
\end{proof}

\section{Infinite places and the global additive character}\label{sec:arch}

\sectionopening{In this section, we compute the archimedean factors
in Lemma~\ref{lem:arch-factors} and give the corresponding real
induced module in Proposition~\ref{prop:real-block}.
Proposition~\ref{prop:globalpsi} fixes the additive characters
used for the root number in Section~\ref{sec:completed}.}

At $\R$ put $|x|_\R=|x|$, and at $\C$ put $|z|_\C=z\bar z$.
The additive characters are $e^{2\pi\ii x}$ and
$e^{2\pi\ii\Tr_{\C/\R}z}$. Write
\[
 \Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s).
\]
At an infinite place a parameter is a continuous semisimple
representation of the Weil group. Here $W_\C=\C^\times$ and
$W_\R=\C^\times\sqcup j\C^\times$, where $j^2=-1$ and
$jzj^{-1}=\bar z$. The abelianization map to $\R^\times$ sends
$z$ to $z\bar z$ and $j$ to $-1$. For $u\in\C$ put
$\chi_{\ell,u}(z)=(z/|z|)^\ell |z|_\C^u$, $\ell\in\Z$,
where $|z|$ in the angular part denotes ordinary modulus.
Write $\lambda_{e,u}=\sgn^e|\cdot|_\R^u$ pulled back by abelianization,
$e=0,1$, and
$D_{\ell,u}=\Ind_{W_\C}^{W_\R}\chi_{\ell,u}$ for $\ell>0$.

\begin{lemma}\label{lem:arch-factors}
For the above characters the irreducible parameters and their
local factors are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}llll@{}}
\toprule
Field & Irreducible parameter & $L$-factor & $\eps$-factor\\
\midrule
$\R$ & $\lambda_{e,u}$ & $\Gamma_\R(s+u+e)$ & $\ii^e$\\
$\R$ & $D_{\ell,u}$ & $\Gamma_\C(s+u+\ell/2)$ & $\ii^{\ell+1}$\\
$\C$ & $\chi_{\ell,u}$ & $\Gamma_\C(s+u+|\ell|/2)$ & $\ii^{|\ell|}$\\
\bottomrule
\end{tabular}
\end{center}
Moreover, for positive integers $a,b$,
\[ D_{a,u}\otimes D_{b,v}\simeq
 D_{a+b,u+v}\oplus D_{|a-b|,u+v},\qquad
 D_{0,w}:=\lambda_{0,w}\oplus\lambda_{1,w} .\]
\end{lemma}
\begin{proof}
To see exhaustiveness, a character line for the normal abelian subgroup
$\C^\times$ generates together with its $j$-translate an invariant
space. Its characters have indices $\ell,-\ell$. For $\ell=0$ the
operator $j$ squares to one and splits this space into signs.
For $\ell\ne0$ the two characters are distinct and $j$ exchanges them.
In a suitable basis $j$ sends the first vector to the second and the
second to $(-1)^\ell$ times the first. This proves the list and gives
$\det D_{\ell,u}=\lambda_{\ell+1\bmod 2,2u}$.

For the archimedean correspondence of Langlands and the factors
in the table we use Knapp~\cite[(1.5), p.~396, Thms.~2--3, 5--6,
(3.2)--(3.8), (4.1)--(4.8), pp.~402--406]{Kn}.
For a real line the restriction to $\C^\times$ is $r^{2u}$ with
$r$ the ordinary modulus. Thus the exponent on $r$ in (3.2) is $2u$,
whereas the exponent on $\R^\times$ in (3.4) and the shift in (3.6) are $u$.
Thus $t$ denotes $2u$ in (3.2) and $u$ in (3.4) and (3.6).
Knapp attributes Theorems~3 and~6 to Jacquet.

In these formulas the plane is the discrete series of lowest absolute
weight $\ell+1$ twisted by $\nu^u$. The real parts of $u$ order the
normalized induction, and a sum gives the Langlands quotient. Lines
are the indicated characters of the local multiplicative group.
These descriptions give the same determinant, twist and dual rules as
in Theorem~\ref{th:llc}. They also give \eqref{eq:scale} with local
absolute values, by the character change formula of
\cite[(3.4.4)--(3.4.6)]{Tate}. The base additive characters in the table
are essential to its phases.

For the tensor product we have
\begin{align*}
 \chi_{a,u}\chi_{b,v}&=\chi_{a+b,u+v}, &
 \lambda_{e,u}\lambda_{f,v}&=\lambda_{e+f\bmod 2,u+v},\\
 \lambda_{e,u}\otimes D_{b,v}&\simeq D_{b,u+v}, &
 D_{a,u}\big|_{\C^\times}&=\chi_{a,u}\oplus\chi_{-a,u}.
\end{align*}
A change in the sign of the second basis vector absorbs the
sign twist of a plane. The four lines in the restriction of
$D_{a,u}\otimes D_{b,v}$ have angular indices $\pm(a+b)$ and
$\pm(a-b)$. The action of $j$ exchanges the two lines in each
pair. If $a=b$, the two lines of index zero thus contribute
one copy of each sign. This proves the tensor identity.
\end{proof}

Duality and conjugation of the complex embedding act by
\[
 (\cdot)^\vee:\ u\mapsto-u,\ \ell\mapsto-\ell\ (\text{over }\C);\qquad
 \bar{(\cdot)}:\ \ell\mapsto-\ell,
\]
with the formulas evaluated at the new indices. Conjugation also conjugates $c$, and
$\chi_{-\ell,u}(\bar c)=\chi_{\ell,u}(c)$. Conversely, the weights on
$\C^\times$ together with the formulas for $j$ split any continuous
semisimple action into the listed blocks, and the trace determines it
(Proposition~\ref{prop:const}). So tensor and dual families exist at all
embeddings, compatibly with conjugation (by linear algebra, with $0$
allowed). The table and the analytic conclusions concern these parameters;
for an automorphic family all embeddings are tested, those over a complex
place being conjugate.

\proofstep{The scalar realization at a real place}
For ordering we use precisely the exponent $e(\delta)$ in
\cite[Def.~3.2, Thms.~3.1,3.3, pp.~1124--1125]{BR}. For a
block of rank $d$ the absolute central character is
$|z|^{d\Rea u}$, so division of the \emph{central} exponent
by $d$ gives $\Rea u$. In particular when using a determinant
twist as in \cite[(2.2b), (3.4)]{Kn} no further division of
its exponent is made. Equal real exponents may be grouped by
tempered induction.

\begin{proposition}\label{prop:real-block}
For each plane $D_{\ell,u}$ in Lemma~\ref{lem:arch-factors}
take the consecutive inducing characters
\[ \sgn^{e_1}|\cdot|^{u+\ell/2},\qquad
 \sgn^{e_2}|\cdot|^{u-\ell/2},\qquad
 e_1+e_2\equiv\ell+1\pmod 2 . \]
In the normalized upper triangular principal series impose the
vanishing of the rotation Fourier coefficients of orders
$|m|\le\ell$ in these two coordinates on every right translate.
These conditions, imposed for each plane, give the standard module
induced from the discrete series blocks and the prescribed lines.
For decreasing real exponents its Langlands quotient corresponds
to the direct sum of the given parameters.
\end{proposition}
\begin{proof}

First work in the two by two group. On rotations
$r_\theta=\left(\begin{smallmatrix}\cos\theta&\sin\theta\\
-\sin\theta&\cos\theta\end{smallmatrix}\right)$
the compact-finite functions are finite sums of
$f_m(r_\theta)=e^{\ii m\theta}$ with $m\equiv\ell+1\bmod 2$,
by the central element $-1$. Reflections determine the other
component from this one by the prescribed signs. For
$H=\diag(1,-1)$ and $A=E_{12}+E_{21}$ one has
\[
 (H\pm\ii A) f_m=(\ell+1\pm m)f_{m\pm2}.
\]
Indeed conjugating $H\pm\ii A$ by $r_\theta$ multiplies it by
$e^{\pm2\ii\theta}$.

In the upper triangular plus rotation
decomposition at the identity the diagonal part is $H$, acting
by $\ell+1$, and the rotation coefficient is $\mp\ii$.
Thus the spaces of weights $m\ge\ell+1$ and $m\le-\ell-1$ are
stable under the Lie algebra and are interchanged by reflection.
On either space the two operators connect adjacent weights with
nonzero coefficients. Every nonzero submodule therefore contains
a weight vector and then both spaces.

To identify the module use the holomorphic realization
\cite[(2.1a)--(2.2b), pp.~399--400]{Kn}. In the upper half-plane the
functions $(z-\ii)^h/(z+\ii)^{\ell+1+h}$, $h\ge0$, have rotation
weights $-\ell-1-2h$ by substitution. They are square integrable
in the stated weight, since the change $w=(z-\ii)/(z+\ii)$
gives the monomials with measure proportional to
$(1-|w|^2)^{\ell-1}\dd\Rea w\,\dd\operatorname{Im}w$ on the disk.
The Taylor expansion there shows that each weight occurs once
and gives all compact-finite vectors. Induction across the two
components adds the reflected tail.

A highest weight vector
determines the module on its tail, since successive applications
of the lowering operator give a basis and commuting the raising
operator through them determines its action from the weight.
In detail, with $X_\pm=H\pm\ii A$ one has
$[X_+,X_-]=-4\ii(E_{12}-E_{21})$, acting by $4m$ on weight $m$.
Starting at $m=-\ell-1$ the coefficient of
$X_-^{k-1}f_m$ in $X_+X_-^kf_m$ is $4k(m-k+1)\ne0$
for $k>0$. Reflection determines the isomorphism on the other
tail, and the positive scalars act by the prescribed twist.
This proves the identification.

The translated Fourier conditions
follow as well. The excluded finite set of modes defines the kernel
of a finite-dimensional quotient action. More explicitly, along
a right one-parameter subgroup their coefficients solve a closed
linear system because the coefficients at the two extremal weights
vanish in the directions of the excluded modes. Zero initial values
remain zero, and reflections preserve the exclusion.

For several planes use induction in stages. At each compact representative $k$, the restriction of a scalar
section to the Levi slice through $k$, divided by the outer
half-modulus, is compact-finite in the Levi variables since
the Levi compact acts on the right through its conjugate by $k$.
Thus it belongs to the algebraic tensor of the inner principal
series. For $g=m_0u_0 k$ the corresponding slice is a scalar
times its smooth right translate by $m_0$.

The translation
invariance of the Fourier exclusions proved above applies here,
even though this translate need not be compact-finite.
The half-moduli multiply by splitting the upper matrix entries into
the inner and outer blocks. Applying the Fourier exclusions in
each pair of coordinates therefore takes exactly the tensor of
the discrete submodules on the slices. Evaluating a vector-valued
section at the Levi identity recovers the scalar section. Thus the
ordered module has the asserted quotient by the real correspondence
of Lemma~\ref{lem:arch-factors}.
\end{proof}

At a complex place one uses only the ordered scalar induction.

\subsection{Triviality on the diagonal}\label{sec:psi}

\sectionopening{In this subsection, we determine which collections of
local additive characters are trivial on $F$. We then compare the
character calculation of Section~\ref{sec:char} with the Hecke Euler
product.}

Recall the characters of Section~\ref{sec:not-places}. At a finite place
\begin{equation}\label{eq:psi}
 \psi_v^0(x)=\exp\big(-2\pi\ii\{\Tr_{F_v/\Q_p}(x)\}_p\big),
 \qquad
 \psi_v^c(x)=\psi_v^0(c x),\quad c\in F^\times ,
\end{equation}
and at infinity we use the same dilation. Surjectivity of the traces
gives nontriviality. At a finite place let
$\different_v^{-1}=\{y:\Tr(y\OO_v)\subset\Z_p\}=\pp_v^{-d_v}$.

\begin{proposition}\label{prop:globalpsi}
The product of the $\psi_v^c$ is trivial on diagonal $F$. The infinite
characters so specified force the finite components of any continuous
adelic character trivial on $F$. At a finite place $b_v=d_v+v(c)$,
and $\prod_{v<\infty}q_v^{d_v}=|\operatorname{disc}F|$.
\end{proposition}
\begin{proof}
For rational $t$, $t-\sum_p\{t\}_p$ is integral at every prime and
therefore an integer. Apply this to $\Tr_{F/\Q}(c x)$, using
$F\otimes_\Q\Q_p=\prod_{v\mid p}F_v$ and additivity of the trace over
products \cite[Prop.~8.2]{Milne}. The same calculation at infinity
proves the diagonal assertion.

Two choices with the same infinite
components have quotient a continuous character of the finite adeles
trivial on $F$. This subgroup is dense. Given prescribed small balls
at finitely many places, clear the denominators by a positive integer,
enlarge the set by its prime divisors, and impose divisibility by that
integer at all newly added places. Apply the Chinese remainder theorem
in $\OO_F$ to the resulting integral congruences and divide back.
Thus the quotient is trivial.

A tuple of continuous characters
trivial on $\OO_v$ almost everywhere defines a continuous
restricted product, so the argument applies to every such tuple.
At $c=1$ even the individual local prescription is unique, in the
following sense. Suppose all components other than the one at $v$
are the standard characters $\psi_w^0$ and the competing component
at $v$ is trivial on $\OO_v$.
Every coset of $\OO_v$ contains an element $a\in F$
integral at all other finite places, by the same approximation.
Triviality on $\OO_v$ forces continuity and the value on that
coset must be $\exp(-2\pi\ii\Tr_{F/\Q}a)$ by the diagonal formula.
This also explains why reversing both
signs in the construction of \cite[\S\S4.3,4.5,5.2, pp.~15--16,26]{Poonen} gives our
convention.

The annihilator of $\OO_v$ is $c^{-1}\different_v^{-1}$, giving $b_v$.
In an integral basis the dual of $\OO_F$ under trace is the inverse
trace matrix applied to $\Z^{[F:\Q]}$. Its index over $\OO_F$ is the
absolute determinant of the trace matrix. Tensoring the two lattices
with $\Z_p$ decomposes the inclusion into $\OO_v\subset\different_v^{-1}$
for $v\mid p$ by the integral completion decomposition
obtained by taking inverse limits of the Chinese remainder
decompositions of $\OO_F/p^m\OO_F$ as $m$ tends to infinity.
Each index is $q_v^{d_v}$,
proving the product assertion.
\end{proof}

\proofstep{A global character as a test}
For a Hecke character $\chi$ of $F^\times\backslash\A_F^\times$ the
coefficient at $\pp_v$ coprime to its finite conductor is
$\chi_v(\varpi_v)$, obtained by evaluating on the idèle with that
uniformizer at $v$ and $1$ elsewhere. Changing the generator by a unit
has no effect. Multiplicativity and unique ideal factorization give
\[
 \sum_{(\mathfrak a,\mathfrak f)=1}
       \chi(\mathfrak a)(N\mathfrak a)^{-s}
 =\prod_{v\nmid\mathfrak f,\ v<\infty}
       (1-\chi_v(\varpi_v)q_v^{-s})^{-1}
 =\prod_{v<\infty}L(s,\chi_v).
\]
The sum runs over nonzero integral ideals.

For a unitary character
absolute convergence for $\Rea s>1$ follows by bounding each rational
prime's product by $(1-p^{-\Rea s})^{-[F:\Q]}$. A norm twist translates
$s$. In particular $\chi=|\cdot|_\A^u$ gives $\zeta_F(s+u)$.
Evaluating the same Weil character on arithmetic Frobenius would give
$q_v^u$ at a good prime and reverse this shift. The additive character
affects the completion through epsilon, never through the Euler roots.

\proofstep{A test distinguishing a character from its inverse}
Over $\Q$ let $\xi$ be the character modulo $5$ with $\xi(2)=\ii$.
Use $\chi_p(p)=\xi(p)$ unramified for $p\ne5$,
$\chi_5(5)=1$, $\chi_5(u)=\xi(u)^{-1}$ on units and
$\chi_\infty=\sgn$. On the generators $-1$ and the positive primes
of $\Q^\times$ the product is one, so this is a Hecke character.
Its polynomial at $2$ is $1-\ii T$ and its polynomial at $5$ is $1$.
The four cosets $j/5+\Z_5$, $1\le j\le4$, have additive measure one.

With $\tau(\xi)=\sum_{j=1}^4\xi(j)e^{2\pi\ii j/5}$ they give
\[
 \eps(s,\chi_5,\psi_5^0)=
 5^{-s}\sum_{j=1}^4\xi(j)e^{-2\pi\ii j/5}
 =-5^{-s}\tau(\xi).
\]
The real phase $\ii$ makes the global multiplier
$-\ii\,\tau(\xi)5^{-s}$. Indeed $|\tau(\xi)|^2=5$ by writing the
two unit indices as $ab,b$ in the squared sum. The inner sum over
$b$ is $4$ for $a=1$ and $-1$ otherwise. Thus this example detects
the choice of Frobenius at $2$, the additive sign at $5$ and the
archimedean phase.

\proofstep{The global reciprocity convention}
For reference let $\Art_F^{\rm ar}$ be the arithmetic global Artin
map on idèles. We use \cite[Ch.~V, Prop.~5.2, Thms.~5.3,5.5,
pp.~178--179]{CFT}. It is continuous and restricts at a finite
place to arithmetic local reciprocity followed by inclusion and
abelianization. A negative real component contributes complex
conjugation at that embedding, and positive real or arbitrary
complex components contribute the identity. These restrictions
determine it, since idèles with finite support are dense by the
restricted product topology. In each finite abelian extension
$L/F$ its projection is onto with kernel
$F^\times N_{L/F}\A_L^\times$. In particular principal idèles
are killed and norms correspond to restriction of the Galois
action.

If $\eta:G_F\to A$ is a continuous character with values in any
Hausdorff abelian topological group, it kills the closure of the
commutator group. Compose its induced map with the inverse of
$\Art_F^{\rm ar}$ in the sense of taking the inverse \emph{value}
in $G_F^{\ab}$. The resulting character of idèle classes has value
$\eta(w)$ on the local idèle $a_{F_v}(w)$ by \eqref{eq:artnorm}
and local compatibility.

Conversely a homomorphism of idèles
trivial on principal idèles with open kernel of finite index
factors through a finite abelian Galois quotient by the existence
theorem in that reference. Inverting on that quotient gives
exactly the preceding convention, also for abstract abelian
targets. This explains the direction of Frobenius for global
characters. By transitivity of trace, $\psi^0$ pulls back by
local trace in every finite extension.

\paperpart{Automorphic representations and isobaric sums}\label{part:autom}

\section{From cusp forms to families}\label{sec:forms}

\sectionopening{In this section, we pass from automorphic forms to
their local representations and parameters. Lemma~\ref{lem:central-generators}
describes central finiteness, and Proposition~\ref{prop:flath}
gives the factorization used in Section~\ref{sec:sum}.}

A \emph{finite-vector automorphic form} on $G=\GL_n$ is a function $f$ on
$G(F)\backslash G(\A_F)$ that is smooth at infinity, right invariant under an
open compact subgroup of $G(\A_{F,f})$, $K_\infty$-finite and
$\mathfrak Z(\mathfrak g_\infty)$-finite, with $|f(g)|\le C\|g\|^N$ for
\[
 \|g\|=\prod_v\max_{i,j}\bigl(1,|g_{ij}|_v,|(g^{-1})_{ij}|_v\bigr).
\]
$G(\A_{F,f})$ acts by right translation and $(\mathfrak g_\infty,K_\infty)$
by derivation. An \emph{automorphic representation} is an irreducible
subquotient, up to isomorphism; central characters of arbitrary real
exponent are allowed. A \emph{cusp form} satisfies
\[
 \int_{U(F)\backslash U(\A_F)} f(ug)\dd u=0\qquad(g\in G(\A_F))
\]
for the unipotent radical $U$ of every proper parabolic. For $n>0$ the
irreducible constituents of the cuspidal space are \emph{cuspidal}. Here:
\begin{enumerate}
\item $U(F)\backslash U(\A_F)$ is compact: filter by superdiagonals and use
compactness of $F\backslash\A_F$ \cite[\S5.1, p.~25]{Poonen};
\item standard maximal parabolics suffice: for a rational flag refining $P$,
$U_P\lhd U$ with a complement in $M_P$ of determinant one, defined over $F$,
so iterated quotient integration over $U_P$ first gives zero;
\item the vanishing is independent of the measurable fundamental domain and
of the Haar measure: partition one domain by translates of the other, using
absolute integrability on relatively compact domains.
\end{enumerate}

\begin{lemma}[Two equivalent growth tests]\label{lem:growth-tests}
Let $f$ be a function on $\GL_n(F)\backslash\GL_n(\A_F)$ invariant
by a compact open subgroup of $\GL_n(\A_{F,f})$, and let $c$ run
through representatives of the finite double coset set
\cite[Prop.~2.3]{GZ}. For every $N\ge0$ there is $C$ with
\[
 \sup_g\frac{|f(g)|}{\|g\|^N}\ \le\ C\max_c\sup_{g_\infty}
   \frac{|f(g_\infty c)|}{\|g_\infty c\|^N},
\]
and the reverse inequality holds with $C=1$. In particular moderate
growth may be tested with constants and powers depending on the
finite-adelic argument.
\end{lemma}
\begin{proof}
Use $g\mapsto\operatorname{diag}(g,1)$ in \cite[\S1.3.2, p.~4]{GZ}.
The local maxima then include $1$, so the adelic norm is exactly
$\|g\|$ and the exponent $N$ is unchanged. The reduction estimate of
\cite[Prop.~2.3 and proof, pp.~8--9]{GZ} (p.~9, differential operator
$1$) gives the first inequality, since on a Siegel set only finitely many rational left translates of the
slices occur, changing heights by bounded factors. The reverse inequality
is immediate.
\end{proof}

The estimate of Lemma~\ref{lem:growth-tests} has order zero. For smooth vectors of uniform
moderate growth we use instead \cite[\S2.4, pp.~13--14]{GZ}, for
$K$-finite, $\mathfrak Z$-finite forms with a fixed cofinite central ideal.

\begin{lemma}\label{lem:central-generators}
For $\mathfrak{gl}_n(\C)$ the coefficients in $u$ of the shifted
column determinant
\[
  C(u)=\sum_{\sigma\in S_n}\sgn(\sigma)
       \prod_{j=1}^n\big(E_{\sigma(j),j}
        +\delta_{\sigma(j),j}(u+(n+1)/2-j)\big)
\]
generate the center of the enveloping algebra. The product is
taken in increasing order of $j$. For a product of archimedean
groups, central finiteness is equivalent to finiteness under these
coefficients for the separate complex Lie algebra factors.
\end{lemma}
\begin{proof}
At a complex place the two factors correspond to the two embeddings,
with derivatives $(\partial_X-\ii\partial_{\ii X})/2$ and
$(\partial_X+\ii\partial_{\ii X})/2$. It suffices to treat one factor.

Take exterior generators $e_i$ of the dual standard space and set
$\eta_j(u)=\sum_i e_i E_{ij}+u e_j$ in its exterior algebra
tensored with the enveloping algebra. The identity
$[E_{ij},E_{hk}]=\delta_{jh}E_{ik}-\delta_{ik}E_{hj}$ gives
\[
 \eta_j(u)\eta_k(u-1)+\eta_k(u)\eta_j(u-1)=0 .
\]
Indeed the terms with two matrix units give
$-e_j\eta_k(0)-e_k\eta_j(0)$, cancelled by the linear terms.
Under the dual action on the exterior factor and conjugation on
the other, the indexed elements transform as the dual basis,
since the contraction $\sum_i e_i\otimes e_i^{\rm std}$ is
invariant. Their product with successively decreasing arguments
is alternating in the column indices. Hence it transforms by the
inverse determinant, as does $e_1\cdots e_n$. Its coefficient
$C(u)$ is invariant, hence central by differentiation.

For generation, ordering words in the $E_{ij}$ by commuting
adjacent letters spans the enveloping algebra, since corrections
shorten the words. The ordered words are independent by their
top symbols as invariant differential operators at the identity
in matrix coordinates, where these symbols are distinct monomials.
Consequently the top symbol of a central element is a polynomial
invariant under conjugation. Indeed the infinitesimal action
vanishes and elementary matrices and nonzero diagonal matrices
are products of exponentials. Via the trace pairing the invariant
polynomials are generated by the characteristic coefficients.

Restriction to diagonal matrices is injective by density of the
distinct-eigenvalue set and gives symmetric polynomials there.
Successively subtracting products of elementary symmetric functions
with the same leading monomial proves generation. These generators
are the top symbols of the coefficients of $C(u)$. Subtracting
a polynomial in those coefficients lowers the filtration degree
and proves the assertion by induction. At several factors the
argument applies in separate variables. Interpolation in $u$
shows that finiteness under all $C(u)$ on a common finite space
is exactly central finiteness.
\end{proof}

\subsection{Restricted tensors and finite vectors}

\sectionopening{In this subsection, we prove the factorization
assertion of Proposition~\ref{prop:flath}, including the dependence on
the spherical vectors at almost all finite places.}

For complex vector spaces $Y_v$ with $e_v\in Y_v$ put
\[
 \textstyle\bigotimes'_v(Y_v,e_v)=\varinjlim_S\bigotimes_{v\in S}Y_v,
 \qquad y_S\longmapsto y_S\otimes\bigotimes_{v\in S'\setminus S}e_v ,
\]
over finite $S\subset S'$; equivalently, the span of pure tensors with
$y_v=e_v$ for almost all $v$, modulo multilinearity. A rule on such tuples,
multilinear in each variable, induces a unique linear map: its restrictions
to the stages are compatible. In the second model extend the rule by zero
outside the given class, which is preserved by changing one entry. If
$e_v=0$ for infinitely many $v$, the space is zero. Otherwise, once $S$
contains every $v$ with $e_v=0$, the transition maps are injective (apply
functionals equal to $1$ on the new $e_v$).

\begin{proposition}\label{prop:flath}
An automorphic representation $\pi$ is admissible and has a factorization
\[
 \pi\simeq\bigotimes_{v\mid\infty}\pi_v
             \ \otimes\ \bigotimes_{v<\infty}'(\pi_v,e_v)
\]
into irreducible local modules, with $e_v$ spanning the integral
compact fixed line almost everywhere. Its local modules, or equivalently
its full family $D(\pi)_v=\rec_{F_v}(\pi_v)$, determine its isomorphism
class. At infinity we use the correspondence of Section~\ref{sec:arch}.
\end{proposition}
\begin{proof}
\proofstep{Existence}
We prove the restricted tensor theorem of Flath~\cite{Flath}.
For the admissibility argument compare Borel and Jacquet~\cite{BJ}
and Grobner and \v Zunar~\cite[Cor.~3.10, proofs of Thms.~3.12
and~3.15, pp.~17--19]{GZ}. For the finite adelic Hecke algebra
see \cite[Thm.~7.5, p.~36]{Getz}. The positive split center
$A^+$ acts on irreducible $\pi$ by a character: $\pi$ has countable
dimension (cyclicity, a countable basis of $U(\mathfrak g)$, $K$-finiteness,
second countability), and a nonscalar commuting $T$ would make
$\{(T-z)^{-1}v\}_{z\in\C}$ an uncountable independent set. For the lift, first project to the generalized
eigenspace of the central derivative $Z$ with eigenvalue $c$
on the simple quotient. On the cyclic module of the projected
lift, $N=Z-c$ is nilpotent. Choose the least $j$ for which
$\ker N^{j+1}$ maps nontrivially to the quotient. Then
\[
 \ker N^{j+1}/\ker N^j\ \xrightarrow{\ N^j\ }\ \ker N
\]
is injective and its source surjects onto the simple quotient.
Twist this ordinary eigenspace by the power of $|\det|$ making
$A^+$ act trivially. Choose a cyclic lift there and let $J$
be a cofinite ideal of the enveloping algebra center killing it.
It kills the generated module. At a fixed compact open level $H$
and a fixed finite set of infinite compact types, restriction
to representatives $c$ of the finite set
$G(F)\backslash G(\A_{F,f})/H$ \cite[\S2.1, p.~8]{GZ}
embeds this space of forms into a finite sum of spaces on
\[
 \Gamma_c\backslash G(F_\infty),\qquad
 \Gamma_c=G(F)\cap cHc^{-1}.
\]
Each $\Gamma_c$ is arithmetic by commensurability with
$\GL_n(\OO_F)$. On each slice the adelic growth estimate
gives moderate growth in the archimedean matrix norm including
the inverse. Harish-Chandra's finiteness theorem for
$\operatorname{Res}_{F/\Q}\GL_n$
\cite[\S6.1, Thm.~8.4, pp.~23--24]{BorelFin}
gives finite dimension for the specified types and $J$.
Compact averaging is exact, so the quotient is admissible.
Undo the twist.

Write $V$ for the simple module. At finite $v$ let $A_v$ be
the algebra of operators generated by translations and averages
over compact open subgroups. At infinity take the enveloping
algebra, compact translations and compact type projections.
Averages preserve invariant subspaces since each compact orbit
spans a finite-dimensional space. The $A_v$ commute at distinct
places and generate an algebra $A$ acting simply on $V$.
Indeed on any one vector a finite adelic translation agrees
with a translation supported at finitely many places.

Choose local projections $e_v$ onto compact open invariants
or finite sets of compact types, standard spherical outside
a finite set, with $E=eV\ne0$ for $e=\prod_v e_v$. The product
is finite on each vector and $\dim E<\infty$. Put
$B_v=(e_vA_ve_v)|_E$. For $0\ne x\in E$ we have $E=eAx$,
so the $B_v$ act jointly irreducibly. A finite number generate
their joint image by finite dimensionality. All others act by
scalars by Schur's lemma.

Choose a simple submodule $L$ for the first of these finitely
many algebras. Its translates by the remaining algebras span
$E$, so $E$ is a sum of copies of $L$ and
\[
 L\otimes\operatorname{Hom}_{B_v}(L,E)\simeq E.
\]
The remaining algebras act jointly irreducibly on the second
factor. Iterating, choose a nonzero decomposable $x$ so that
$B_vx$ is simple for every $v$.

Set $V_v=A_vx$. If $0\ne y\in V_v$, then $e_vA_v y\ne0$,
since otherwise commutation would give $eAy=0$ despite $Ay=V$.
Thus $e_v A_v y=B_v x$, so $V_v$ is simple. It is admissible
by varying only the projection at $v$. Its endomorphisms
preserve $e_vV_v$, hence have an eigenvalue and are scalar.
Almost everywhere $e_vV_v=\C x$. Commutation gives a well-defined
surjection
\[
 \bigotimes_v'(V_v,x)\longrightarrow V,\qquad
 \bigotimes_v a_v x\longmapsto\left(\prod_v a_v\right)x .
\]
It is injective on each finite stage. Indeed for independent
$v_1,\ldots,v_r\in V_v$ the tuple generates $V_v^r$, since a
proper submodule would be killed by some nonzero map to $V_v$,
giving a scalar relation. Thus one can isolate any one term
with independent first factors, and induction gives simplicity
of each finite tensor. Smoothness extends equivariance to the
full finite adelic group.

\proofstep{Uniqueness}
Write $\mathcal C_v$ for the category of smooth $G(F_v)$-modules at
finite $v$ and of $(\mathfrak g_v,K_v)$-modules at infinite $v$.
In $\mathcal C_v$ we have $\pi\simeq\pi_v\otimes\bigotimes'_{w\ne v}\pi_w
\simeq\pi_v^{\oplus J}$. Hence for irreducible $\sigma$
\[
 \operatorname{Hom}_{\mathcal C_v}(\sigma,\pi)\ne0
   \iff\sigma\simeq\pi_v
   \iff\operatorname{Hom}_{\mathcal C_v}(\pi,\sigma)\ne0 :
\]
project to a nonzero coordinate, or insert into a fixed nonzero pure tensor.
For an archimedean standard module the same projection gives a nonzero map
onto its unique irreducible quotient $\pi_v$. Local isomorphisms
$\pi_v\simeq\pi'_v$, rescaled at almost all $v$ to match the $e_v$, tensor to
a global isomorphism. For $\pi=V/W$ lift maps linearly to $V$; equivariance
holds modulo $W$. The tensor formula holds for $G(\A_{F,f})$, since an
element fixes $e_v$ for almost all $v$, and for $K_\infty$ and the Lie
derivatives. Conversely, a realization $\bigotimes'(\pi_v,e_v)\to V/W$ has a pure tensor
with nonzero image, and varying one factor gives a nonzero local map.

\proofstep{Compact types}
Let $Y$ be a finite-dimensional representation of $K=\prod_vK_v$, as an
abstract group. The common kernel of all $K$-maps $Y\to V/W$ is an
intersection of finitely many kernels, so its quotient embeds in
$(V/W)^{\oplus m}$ and is continuous with finitely many $K$-types:
generators are $K$-finite with open stabilizers at the finite places, and an
averaged Hermitian form splits them. All images lie in one finite isotypic
sum, finite dimensional by admissibility, which lifts to a
finite-dimensional subspace of $V$.

Local bijectivity of $\rec$ identifies equality of parameters with
isomorphism at every place.
\end{proof}

\subsection{Cuspidal normalizations and transport}

\sectionopening{In this subsection, we determine the real twist which
makes a cuspidal representation unitary in Proposition~\ref{prop:cusp-twist}
and describe transport under isomorphisms of $F$.}

\begin{proposition}\label{prop:cusp-twist}
For an irreducible cuspidal representation $\pi$ of
$\GL_n(\A_F)$, $n>0$, there is a unique $x\in\R$ such that
$\rho=\pi|\det|^{-x}$ is unitary. Every $\rho_v$ is generic
and unitarizable, and $\pi$ has multiplicity one in the
cuspidal space with its central character.
\end{proposition}
\begin{proof}
The center acts by a continuous character $\omega_\pi$ of
$F^\times\backslash\A_F^\times$. This follows from the scalar action
above, smoothness and triviality on the rational center. Its modulus is
trivial on the compact norm-one idèle classes
\cite[pp.~33,35--36]{Poonen}. The norm maps onto $\R_{>0}$ with a
continuous section at infinity.

A continuous positive character of
this group is a real power, so for $n>0$ there is a unique $x=x(\pi)$ with
\begin{equation}\label{eq:ex}
 |\omega_\pi(z)|=|z|_\A^{n x}.
\end{equation}
For a cuspidal representation write $\pi=\rho\nu^x$, now with
$\nu(g)=|\det g|_\A$. Then $\rho$ is unitary. Indeed remove also the
unitary character of the split center. The cuspidal decomposition and
finite-vector comparison \cite[Cor.~4.27, Thm.~4.30, pp.~25--26,
and Thms.~3.7,3.12]{GZ} identify the resulting module with the finite
vectors of a unitary cuspidal summand on the split-center quotient.

Reinserting the imaginary power preserves unitarity. Conversely a
unitary realization has unitary center, proving that $\pi\nu^{-y}$
is unitary for real $y$ exactly when $y=x$. Each $\rho_v$ is unitarizable,
by fixing nonzero vectors at the other factors in the invariant
positive form.

\proofstep{Whittaker coefficients and multiplicity one}
We give the argument for the multiplicity theorem of
Shalika~\cite{Shalika} and Piatetski-Shapiro~\cite{PSone}.
Work on smooth cuspidal vectors. Write $[U]=U(F)\backslash U(\A_F)$
and give each unipotent quotient volume one. For the radical
$U_r$ of the standard parabolic of type $(r,1,\ldots,1)$ put
\[
 W_r f(g)=\int_{[U_r]}f(ug)
     \psi\left(-\sum_{i=r}^{n-1}u_{i,i+1}\right)\,du .
\]
Thus $W_n f=f$ and $W_1 f$ is the Whittaker coefficient.
We prove that $W_1$ is injective, which is immediate for $n=1$.

For $2\le r\le n$ put $x(b)=1+\sum_{i<r}b_i E_{ir}$.
The upper left $\GL_{r-1}(F)$ and the $x(F^{r-1})$
normalize $U_r$ and preserve its character. Hence
$b\mapsto W_rf(x(b)g)$ is a continuous function on
$(F\backslash\A_F)^{r-1}$. Its characters are indexed by
$F^{r-1}$ by \cite[Cor.~5.4, p.~27]{Poonen}. Since
$U_{r-1}=U_r\rtimes x$, its coefficient at the last coordinate
covector is $W_{r-1}f(g)$. The constant coefficient is the
integral over $[U_{r-1}]$ with the character beginning at $i=r$.
This character is trivial on the radical of type $(r-1,n-r+1)$.
Integrating first along that normal subgroup gives zero by
cuspidality. Both integrations use compact quotients.

The rational block $\GL_{r-1}(F)$ acts transitively on
nonzero covectors. Changing variables by this block expresses
each remaining coefficient as $W_{r-1}f$ at a rational left
translate of $g$. Thus $W_{r-1}f=0$ implies $W_rf=0$ by
Fourier uniqueness on the compact quotient. Induction proves
injectivity.

Pull back $f\mapsto W_1f(1)$ along a smooth cuspidal embedding.
The functional is continuous by integration over a compact
quotient and nonzero by injectivity and right translation.
For two embeddings choose a pure tensor on which the first
functional is nonzero, by density at fixed finite level
\cite[Thms.~3.15, 4.30]{GZ}. Varying one factor gives a nonzero
local Whittaker functional. Its space has dimension one by
\cite[Thm.~8.1 and proof of Cor.~8.3, pp.~195--196]{Zel}
at finite places, since the nonzero top derivative is irreducible
in rank zero, and by \cite[Cor.~8.3, Thm.~9.2, pp.~183--185]{CHM}
on the smooth globalizations at infinity. Thus each component
is generic. On any finite set of varying factors, both forms
are multiples of the product of the local forms by successive
local uniqueness. Their ratio is fixed by the original tensor.
Density gives proportionality on all smooth vectors, as in
\cite[Thm.~4.1, Cors.~4.1.1--4.1.2, pp.~32--33]{CogFields}. Translating by every $g$ gives
proportional Whittaker coefficients, hence proportional embeddings.
This is the smooth multiplicity argument of
\cite[Thm.~4.2, pp.~33--34]{CogFields}. Taking Hilbert closures
and then finite vectors gives the algebraic assertion by
\cite[Thm.~4.30, Lemma~4.32]{GZ}. Twist back by $|\det|^x$.
\end{proof}

\proofstep{Subquotients, actual copies and the Hilbert space}
Let $n>0$.
\begin{enumerate}
\item \emph{Split center.} The scalar $e^tI_n$ at infinity has
$|\det|_\A=e^{n[F:\Q]t}$, $G(\A_F)=\{e^tI_n\}\times G(\A_F)^1$ with
$G(F)\subset G(\A_F)^1$, and a character $e^{st}$ of the line has
$\Rea s=n[F:\Q]x$. Twist so that the line acts trivially.
\item \emph{Subquotients are submodules.} For an irreducible subquotient of
the cuspidal space, project a cyclic lift onto the generalized eigenspace of the
central derivative $Z$, by interpolation on its finite-dimensional central
span. $Z$ commutes with all actions and preserves cuspidality, so
$(Z-c)^k$ kills the generated module, and $(Z-c)^j$ embeds
$\ker(Z-c)^{j+1}/\ker(Z-c)^j$ into $\ker(Z-c)$. Hence the simple occurs as
a subquotient of the eigenspace. With a cofinite central ideal fixed,
\cite[(4.28)--(4.29), Thm.~4.30, pp.~25--26, and Thms.~3.12, 3.15]{GZ}
identify the cuspidal finite vectors with an algebraic direct sum of
irreducibles coming from Hilbert summands; so it occurs as a submodule. By
\cite[Lemma~4.32, p.~27]{GZ} isomorphism of these modules is unitary
equivalence of the summands, and Hilbert multiplicity one singles out the
concrete copy. (A concrete cuspidal copy in $V/W$ means $W=0$ and cuspidal
functions.)
\item \emph{Continuous $L^2$ model.} Fix the action $\chi$ of the positive split center $A$.
Use $G(\A_F)=A\times G(\A_F)^1$ and extend functions by
$f(ag)=\chi(a)f(g)$ for $a\in A$, $g\in G(\A_F)^1$.
Thus, if $h=a_h h^1$, right translation acts on the restriction by
$\chi(a_h)R(h^1)$. We take the relative $L^2$ topology on the
restrictions throughout. Continuous square-integrable cuspidal
functions on $G(F)\backslash G(\A_F)^1$ embed in $L^2$, Haar measure being
positive on open sets, and a relatively closed invariant subspace is its
Hilbert closure intersected with them. By (4.28) and multiplicity one,
invariant orthogonal projections are diagonal with entries $0,1$ (Schur).
Each summand has dense finite smooth vectors with continuous cuspidal
representatives ((4.29), Thm.~4.30; convolve with approximate identities at
infinity, average over shrinking open compact subgroups). Hence irreducible
relatively closed spaces and irreducible Hilbert summands correspond, with
the same finite vectors; each finite-level $K$-type of a summand is finite
dimensional and consists of smooth vectors.
\item \emph{Local occurrence at finite $v$.} A nonzero $G(F_v)$-map from a
smooth simple into the continuous copy, followed by a projection to a level
away from $v$ and a $K_\infty$-type not killing the image, lands in the
finite vectors. Conversely the finite vectors embed.
\item \emph{Local occurrence at infinite $w$.} Let $T$ be a nonzero linear
map from a $K_w$-finite standard module to the continuous cuspidal copy,
intertwining $K_w$ and pointwise derivatives, and $Tf\ne0$. Choose a compact
average $P$ at the other places with $PTf\ne0$. It preserves continuity,
cuspidality (Fubini on each $U(F)\backslash U(\A_F)$) and the summand, and
commutes with $K_w$. No continuity of $T$ is needed: for $X\in\mathfrak g_w$,
\[
 (Th)(g\exp(tX))-(Th)(g)
   =\int_0^t (T(Xh))(g\exp(uX))\,du ,
\]
so $PT$ intertwines $\mathfrak g_w$, with image in the finite vectors. A
functional on the other factors detecting $PTf$ gives a surjection onto the
local simple, which is the Langlands quotient. Conversely, compose the
quotient map with insertion into a pure tensor.
\item \emph{Transport.} A field isomorphism $F\simeq F'$ matches integers,
primes and completions, with normalized absolute values, hence adeles,
rational points, radicals, compact subgroups and heights. Pullback identifies
the form spaces, the cuspidal conditions (Haar measures change by scalars), the
finite vectors, the central exponents, and the local factors
(Theorem~\ref{th:llc} and conjugation at infinity). Pullbacks compose.
For these componentwise maps the action on rational matrices
determines each local map. Indeed $F$ is dense in each completion
and invertibility is open, so every invertible local matrix is a
limit of invertible rational matrices at that place. The local maps
preserve the integral subgroups at finite places and determine
their restricted product. For the fixed split central character,
irreducible relatively closed continuous cuspidal copies thus correspond
bijectively to irreducible cuspidal finite-vector subspaces. Two presentations have the
same image if and only if one is the pullback of the other; and the
occurrence criterion is invariant.
\item \emph{Satake parameters.} A global module has a simultaneous spherical
eigenvector at $v$ if and only if $\pi_v$ is spherical (project to a
coordinate; insert in a pure tensor). Then \eqref{eq:sat} gives all
elementary symmetric functions of the Satake multiset, including the
determinant. So local quotients and parameters agree at every embedding,
and one representative of each complex place suffices.
\end{enumerate}

\proofstep{Twists and duals}
\begin{enumerate}
\item For a continuous Hecke character $\chi$, $f\mapsto f\cdot\chi(\det)$
realizes $\pi\otimes\chi$ on actual copies. It preserves rational invariance
and cuspidality ($\det|_U=1$), is isometric on $G(\A_F)^1$ ($|\chi|$ is a
norm power), and induces $\pi_v\otimes\chi_v\circ\det$, where $\chi_v$ is the
restriction to $F_v^\times$; similarly for central characters. In rank one
$\nu^z$ is spanned by $g\mapsto|g|_\A^z$, and $\nu^{-\ii t}$ is unitary.
\item Pullback by $g\mapsto{}^tg^{-1}$ preserves the cuspidal spaces (radicals go
to opposite radicals, rationally conjugate to standard ones; quotient
measures change by scalars), preserves $G(\A_F)^1$, inverts the central line,
and gives the smooth contragredient at finite places \cite[(2.1.22)]{Wed}. On
a unitary copy, complex conjugation gives the same finite local classes,
since the invariant Hermitian form pairs $\pi$ with $\bar\pi$. So the two cuspidal
copies agree by \cite[Thm.~4.4, p.~809]{JS} and multiplicity one, and
twisting by real norm powers identifies the general pullback with
$\pi^\vee$. At infinity, complex conjugation of $\rho\nu^x$ dualizes $\rho$
and keeps $x$; in the real table it keeps the sign or plane index and
negates the imaginary part of the exponent. Determinant and sign formulas
follow blockwise.
\end{enumerate}

\section{The isobaric quotient at every place}\label{sec:sum}

\sectionopening{In this section, we construct the quotient attached to
a multiset of cuspidal representations. The local comparison of
Section~\ref{sec:llc} identifies its parameter at each finite
place.}

Let $A$ be a finite multiset of cuspidal classes $\sigma_i=\rho_i\nu^{x_i}$
of ranks $n_i>0$. Here $\rho_i$ is unitary and $x_i$ is given by
\eqref{eq:ex}. Write $n=\sum_i n_i$ and define
\begin{equation}\label{eq:family}
 D_v(A)=\bigoplus_i D_v(\rho_i)(x_i).
\end{equation}
This is a family of rank $n$, unramified almost everywhere.
We call $A$ unitary when all $x_i=0$; this is stronger than
unitarizability of each local quotient. The empty sum has rank zero, zero
parameter and factors one; in rank zero the group is trivial, the quotient
is the constants, every real exponent passes the central test, and the
empty multiset satisfies every exponent condition.

\subsection{Order of the inducing factors}

\sectionopening{In this subsection, we prove the irreducibility needed
to interchange adjacent factors in Theorem~\ref{th:sum}. The bound on
real exponents comes from generic unitarity.}

Call an irreducible unitary representation square integrable modulo center a
discrete block $\delta$. In the following local lemma the field can be
any completion of $F$. The exponent of $\delta\nu^t$, for $t$ real, is
$t$. We use finite-length modules and normalized induction, taking
compact-finite vectors at infinity.

\begin{lemma}\label{lem:swap}
\leavevmode
\begin{enumerate}
\item A generic unitarizable irreducible representation is the full
induction of its Langlands blocks $\delta_k\nu^{t_k}$, with
$-1/2<t_k<1/2$.
\item For any two discrete blocks $\delta,\eta$, the induction
$\delta\nu^t\times\eta\nu^{t'}$ is irreducible and isomorphic to the
reversed product whenever $|t-t'|<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Commutativity in a Grothendieck group alone would not give an isomorphism,
so we use the classification. By \cite[Prop.~2.4, Thms.~3.1,3.3,
\S\S7.1--7.2, Thm.~7.2, pp.~1123--1125,1129--1131]{BR}, for split general
linear groups:
\begin{itemize}
\item normalized induction induces an associative commutative product on
classes with nonnegative multiplicities; the product of the Langlands
quotients with data $a,b$ contains the quotient with data $a+b$ (U(4)); so
the product of nonzero positive classes is nonzero and does not decrease
length;
\item products of irreducible unitary representations are irreducible
unitary (U(0));
\item the unitary dual consists of products of
\[
 u(\delta,r)=J\big(\delta\nu^{(r-1)/2},\ldots,\delta\nu^{-(r-1)/2}\big),
 \qquad
 u(\delta,r)\nu^\alpha\times u(\delta,r)\nu^{-\alpha}\quad(0<\alpha<1/2).
\]
\end{itemize}
The reducibility step is one: the segments of $\delta$ and $\delta\nu$ are
linked and neither contains the other \cite[(2.2.9), (2.4.4)]{Wed}, and at
infinity \cite[Props.~9.1,9.4]{BR}; a translate by less than one does not lie
on the same integral segment line. All our places have characteristic zero,
and no inner form occurs.

\emph{Part 1.} By U(4) the Langlands data are the union of the listed data,
also after complementary twists. By genericity the standard module is
irreducible: \cite[(2.4.4)]{Wed} at finite places, and at infinity
\cite[Thm.~8.1 and the following paragraph, p.~1131]{BR}, which combines
Vogan's classification of large representations, Kostant's identification of
large and generic ones, and Knapp--Zuckerman's full induction from limits of
discrete series. Expanding by \cite[Thm.~3.1]{BR} and reordering, the class
has length one, so by \cite[Thm.~3.3]{BR} its data are those of the standard
module; compare \cite[Props.~2.6,3.5, pp.~4,12]{AT}. (Two opposite real signs
with the same exponent may be grouped as a tempered induction of two lines,
by induction in stages.) If some $r\ge2$ occurred, two translates of one
$\delta$ one step apart would appear; their product has length $\ge2$, which
multiplication by the other blocks cannot decrease, contradicting
irreducibility. So $r=1$, and $|t_k|<1/2$.

\emph{Part 2.} Twist so that the exponents are centered at $0$. If both are
$0$, apply \cite[Thm.~3.1]{BR}. Otherwise they are $\pm a$, $0<a<1/2$, and
\[
  (\delta\nu^a\times\delta\nu^{-a})\times(\eta\nu^a\times\eta\nu^{-a})
\]
is irreducible by U(2) and U(0). Grouping the two given factors first, length
$>1$ for either order would give length $>1$ for the fourfold product. So both
orders are irreducible with equal classes, hence isomorphic. Twist back.
\end{proof}

\begin{theorem}\label{th:sum}
Choose the order $x_1\ge\cdots\ge x_h$. The normalized parabolic
induction of $\sigma_1,\ldots,\sigma_h$ has an irreducible automorphic
quotient $\boxplus_i\sigma_i$ whose parameter at every place is
\eqref{eq:family}. Its isomorphism class is independent of tie choices.
For every $B\subset\R$, a family is a formal sum with exponents in
$B$ if and only if it occurs as such an ordered quotient with the
specified direct-sum parameter and exponents in $B$.
\end{theorem}
\begin{proof}
\proofstep{Local reordering}
At $v$ apply Lemma~\ref{lem:swap} to each $\rho_{i,v}$, generic and
unitarizable by Section~\ref{sec:forms}, and replace $\sigma_{i,v}$ by the full
induction with exponents $x_i+t_{i,k}$ in decreasing order; induction in
stages concatenates the lists. Sort by adjacent inversions, keeping ties in
order. Blocks of one list are never interchanged, and if a block of list $j$
passes one of list $i<j$, then
\[
 0<(x_j+t_{j,l})-(x_i+t_{i,k})\le t_{j,l}-t_{i,k}<1 .
\]
By Lemma~\ref{lem:swap}(2) each interchange is an isomorphism, so the induced
representation is the ordered standard module, and its irreducible quotient
$Q_v$ has parameter \eqref{eq:family} by Theorem~\ref{th:llc} and
Section~\ref{sec:arch}. (A bound only on the average of the exponents would
not suffice.)

\proofstep{The global induced space}
Let $P=MU$ and use the actual cuspidal copies on $M$ (Section~\ref{sec:forms}).
A scalar finite-vector section satisfies
\[
 f(yuk)=\delta_P(y)^{1/2}\Phi_k(y),\qquad \Phi_k\in\textstyle\bigotimes_i(\text{cuspidal copy of }\sigma_i),
\]
for every compact representative $k$, where the power of $|\det|$ at block
$i$ is half the sum of the ranks to its right minus half the sum to its
left. The compact picture $k\mapsto[y\mapsto\delta_P(y)^{-1/2}f(yk)]$ has
finite-dimensional span (finite level, $K$-finiteness), satisfies compact
induction covariance for $p\in P\cap K$, and is inverted by Iwasawa
extension and evaluation at $1$. For $g=m_0u_0k$,
\[
 \delta_P(y)^{-1/2}f(yg)=\delta_P(m_0)^{1/2}\Phi_k(ym_0),
\]
which on the compact picture intertwines finite adelic and compact
translations. Differentiating the factorization of $k\exp(tX)$ intertwines
the Lie actions: the Levi variable uses the Lie action on cusp forms, the
half-modulus gives a scalar, and the compact direction stays in the
finite-dimensional span of compact translates of $f$ and the adjoint orbit
of $X$. So the global induction is the restricted tensor of the local ones
\cite[\S4.3, pp.~807--808]{JS}, ordered by central exponent divided by rank.

\proofstep{The quotient}
At almost all finite $v$ the inducing data are spherical, evaluation at $1$
identifies $\bigl(\Ind\bigr)^{K_v}$ with the tensor of the spherical lines
(Iwasawa decomposition), $Q_v$ is spherical, and averaging makes the quotient
map onto on fixed vectors. Normalize the local quotient maps on reference
vectors. The restricted tensor map is surjective (each pure tensor needs
preimages at finitely many places) and the target is irreducible: a nonzero
vector lies in a finite stage, whose external tensor is irreducible. For the
latter, if $V$ is irreducible with scalar endomorphisms and
$v_1,\dots,v_r\in V$ are independent, then $(v_1,\dots,v_r)$ generates $V^r$,
since otherwise a nonzero map $V^r\to V$ would kill it, giving a linear
relation; induct on the number of factors. Hence the tensor is an
irreducible quotient of the induction from a cuspidal representation of
$M$, and is automorphic by \cite[Prop.~2]{LangAut}; compare
\cite[\S1, Remark~(1), pp.~1--2]{BK} for terminology.

Uniqueness follows from Proposition~\ref{prop:flath}. Sorting the multiset
does not change exponents or sums, which gives the assertion for $B$; the
converse is immediate.
\end{proof}

\section{Strong multiplicity one for sums}\label{sec:strong}

\sectionopening{In this section, we apply the boundary theorem for
Rankin--Selberg products to recover the cuspidal multiset of
Section~\ref{sec:sum}, with all real exponents and
multiplicities.}

For unitary cuspidal representations $\rho,\eta$ and finite $S$
containing the infinite and ramified places put
\[
 L^S(s,\rho\times\eta)=
 \prod_{v\notin S}\prod_{\alpha\in s_v(\rho),\,\beta\in s_v(\eta)}
                 (1-\alpha\beta q_v^{-s})^{-1}.
\]
For $\Rea s>1$ this product converges absolutely. For $t\in\R$,
\[
 \lim_{h\downarrow0} h^{e(t)} L^S(1+\ii t+h,\rho\times\eta)
   \in\C^\times,\qquad
 e(t)=\begin{cases}
  1,&\eta\simeq\rho^\vee\nu^{-\ii t},\\
  0,&\text{otherwise}.
 \end{cases}
\]
Indeed, apply the boundary theorem in the proof of
Proposition~\ref{prop:outline-pole} to $\rho\nu^{\ii t}$ and
$\eta$. Jacquet and Shalika~\cite[\S3.2, Props.~3.3,3.6,
pp.~794--795,802--804]{JS} give continuity off the exceptional
locus and the scaled limit there. For nonvanishing we use
\cite[Thm.~3.7]{JS} and Shahidi~\cite[Thm.~5.2, p.~353]{Sha81}.
Section~\ref{sec:completed} supplies meromorphic continuation.
The boundary limits alone suffice for Theorem~\ref{th:strong}.
Its proof uses Satake multisets and incomplete automorphic
products without the interpretation by Weil parameters.

\begin{theorem}\label{th:strong}
For two multisets $A,A'$ of cuspidal classes of arbitrary real
exponents, equality of their unramified Euler polynomials almost
everywhere implies $A=A'$, with multiplicities.
\end{theorem}
\begin{proof}
Suppose $A\ne A'$. In the notation of
Proposition~\ref{prop:outline-pole} take $B=A'$ and choose
\[
 x_0=\min\{x:m(\rho,x)\ne0\text{ for some }\rho\},
 \qquad m(\tau,x_0)\ne0 .
\]
Enlarge $S$ to include the exceptional places. For $v\notin S$,
\eqref{eq:sat} gives $s_v(A)=s_v(A')$. Tensoring with the
multiset $s_v(\tau^\vee)$ preserves this equality by
Lemma~\ref{lem:not-twists}. After cancellation, the quotient in
\eqref{eq:outline-pole} is therefore $1$ for all $h>0$. Hence
\[
  \lim_{h\downarrow0}h^{m(\tau,x_0)}\in\C^\times ,
  \qquad\text{so}\qquad m(\tau,x_0)=0,
\]
a contradiction.
\end{proof}

\begin{corollary}\label{cor:dictionary}
A family of isobaric type determines the multiset, its rank, and the
allowed-exponent condition for any $B\subset\R$. It is cuspidal
precisely when the multiset has one member. The dual family corresponds
precisely to the multiset of contragredients.
For two given multisets $A,B$, at most one multiset $Y$ realizes their
placewise tensor, and the tensor identity is equivalent to the finite,
real and complex parameter identities of Sections~\ref{sec:wd}
and~\ref{sec:arch}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:strong} at the common good places, using
\eqref{eq:sat}.

For cuspidality compare to the singleton consisting of
the cuspidal class. For duality take the smooth contragredients and reverse
all twists. The contragredient of a unitary cuspidal class is realized by
complex conjugation of its functions, which preserves the cuspidal
integrals, and real twisting gives the general case. Local duality
commutes with direct sums. The tensor criterion follows by the
explicit actions on the component spaces. A match just at good
places suffices for uniqueness of $Y$. To verify that a proposed
$Y$ realizes the full tensor one must still compare its remaining
local parameters.
\end{proof}

\section{Completed products and boundary poles}\label{sec:completed}

\sectionopening{In this section, we complete the products considered
in Section~\ref{sec:strong} and determine the polynomial that cancels
their poles. We keep the conductor separate from the completed
product.}

For unitary multisets $A,B$ take $\mathcal D_v=D_v(A)$ in the standard
case, or $\mathcal D_v=D_v(A)\otimes D_v(B)$ in the pair case. A standard
product is the pair with the trivial character. Let $d$ be the rank
of the resulting parameter. Put
\begin{align}
 \Lambda(s,\mathcal D)&=\prod_v L(s,\mathcal D_v),
 & C(\mathcal D)&=|\operatorname{disc} F|^d
                     \prod_{v<\infty}q_v^{a(\mathcal D_v)},\label{eq:complete}\\
 \eps(s,\mathcal D)&=\prod_v\eps(s,\mathcal D_v,\psi_v^c).
 \label{eq:globalroot}
\end{align}
The conductor power is kept out of $\Lambda$. For a pair we take inertia invariants \emph{after} tensoring. See the character example following Lemma~\ref{lem:not-twists}.

\begin{lemma}\label{lem:nobad}
For the above families every individual local $L$-factor is regular
and nonzero for $\Rea s\ge1$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:swap} the real parts of the inducing exponents of
each summand are strictly between $-1/2$ and $1/2$. At infinity the
arguments of both gamma functions in the table have positive real
part, even for pairs, since the extra angular and parity terms are
nonnegative. The gamma function has no zeros there, for example by
Euler's product for its reciprocal.

At a finite place take two centered strings of lengths $a,b$ with
bounded cores and real twists $t,t'$. On the strings identify the
tensor with $\C[X,Y]/(X^a,Y^b)$, with monodromy multiplication by
$X+Y$. In degree $h$ the exponents of $X$ range from
$\max(0,h-b+1)$ to $\min(a-1,h)$. If $h<a-1$, the term of largest
$X$-exponent in a nonzero homogeneous polynomial survives
multiplication by $X$ and cannot be canceled by a $Y$-term. The
analogous statement holds for $h<b-1$. Hence any degree meeting the
kernel has $h\ge\max(a-1,b-1)\ge(a+b-2)/2$. The Frobenius eigenvalues
there have modulus
$q^{-(t+t'+h-(a+b-2)/2)}<q$, also after taking inertia invariants.
The bounded cores have unit-modulus eigenvalues and zero monodromy.
This proves the assertion by \eqref{eq:l}.
\end{proof}

Define a multiset $T$ by taking one $t\in\R$ for each ordered pair
of occurrences $(\rho,\eta)$ in $A,B$ satisfying
$\eta\simeq\rho^\vee\nu^{-\ii t}$. Such $t$ is unique for a fixed
pair, by evaluating the central characters on the positive split
center. In the standard case the contributing occurrences are exactly
the rank-one characters $\nu^{-\ii t}$ in $A$. Write
\begin{equation}\label{eq:edge}
 p_T(s)=\prod_{t\in T}(s-\ii t)(s-1-\ii t).
\end{equation}

\begin{theorem}\label{th:complete}
The product in \eqref{eq:complete} converges for $\Rea s>1$. Its
meromorphic continuation satisfies
\begin{equation}\label{eq:fe}
 \Lambda(s,\mathcal D)=W C(\mathcal D)^{1/2-s}
                  \Lambda(1-s,\mathcal D^\vee),
 \qquad
 \eps(s,\mathcal D)= W C(\mathcal D)^{1/2-s},\quad |W|=1 .
\end{equation}
The multiplier is independent of $c\in F^\times$. The functions
\[
 E(s)=p_T(s)\Lambda(s,\mathcal D),\qquad
 E^\vee(s)=p_T(1-s)\Lambda(s,\mathcal D^\vee)
\]
are entire and bounded on every closed vertical strip of finite
width. They do not vanish on $\Rea s\ge1$ or $\Rea s\le0$, and
$E(s)=\eps(s,\mathcal D)E^\vee(1-s)$. The multiset $T$ is uniquely
determined by entireness and nonvanishing on the right boundary.
\end{theorem}

\begin{proof}
At almost every place the parameter is unramified and $b_v=0$, so
the epsilon factor is one by the line computation and multiplicativity.
For $c=1$, \eqref{eq:power} and Proposition~\ref{prop:globalpsi}
give the second formula in \eqref{eq:fe} with
$W=\eps(1/2,\mathcal D)$. At infinity the table is independent of
$s$. For general $c$, by \eqref{eq:scale} the extra factors multiply
to one. The absolute values cancel by the product formula
\cite[Thm.~8.8]{Milne}, and the determinants are central characters
trivial on $F^\times$. For a tensor the determinant identity
$\det(r\otimes r')=(\det r)^{\dim r'}(\det r')^{\dim r}$ gives the
same cancellation. Thus the computation of the conductor uses only
local data. In particular $C=\eps(-1/2,\mathcal D)/\eps(1/2,\mathcal D)$.

For $\Rea s>1$ the product converges absolutely away from a finite set
\cite[\S3.2]{JS}, and the omitted factors are regular and nonzero by
Lemma~\ref{lem:nobad}. Since inverse local factors multiply as polynomials
at finite places \eqref{eq:l} and by the table at infinity,
\[
 \Lambda(s,\mathcal D)=\prod_v L(s,\mathcal D_v)
   =\prod_{(\rho,\eta)}\Lambda(s,\rho\times\eta),
\]
the product over constituent pairs.

For a pair of unitary Hecke characters these are the functional
equations of Hecke and Tate \cite[Thm.~5.22, pp.~38--39]{Poonen}.
For boundedness away from the poles apply also
\cite[Thm.~9.2(ii), p.~74]{CogFields} in rank one to their
product paired with the trivial character.
For any other single pair of unitary cuspidals we invoke the global
Rankin--Selberg theorem \cite[\S\S2.2,2.5, pp.~9,11, Thm.~2.1]{Cog},
\cite[Thms.~9.1--9.2, p.~74]{CogFields}. These give
meromorphic continuation, boundedness in finite-width vertical strips
away from poles, the first equality of \eqref{eq:fe} with product
of local constants. The finite
generic factors are those of \eqref{eq:jp}. At infinity we use
\cite[p.~9]{Cog} for $L$ and
\cite[Thm.~2.1(iii), pp.~5--7, Appendix, pp.~109--111]{Jac}
for the functional equation on the generic induced models.
Here and below the page numbers for \cite{Jac} are those in the
linked author's text.

We check the sign. Write $A=\omega_\rho(-1)$ and $B=\omega_\eta(-1)$
locally, with ranks $n\ge m$. Jacquet's Fourier kernel is
$\psi(-xy)$. His Weil gamma equals ours times $A^m B^n$ by
\eqref{eq:scale} for the tensor determinant, as one can also see
from his phase $-\ii$ on the real sign. For $n>m$ his prefactor
$A^m B$ thus becomes $B^{n-1}$. For $n=m$ the prefactor is
$A^{n-1}$. In this case the Fourier transform occurs also inside
the dual integral. Replacing its argument by its negative by
$g\mapsto-g$ contributes $AB$.

Thus $A^{n-1}A^n B^n AB=B^{n-1}$
again. The resulting signs in \eqref{eq:jp} multiply to one by the
global central character on $-1$. Simultaneously reversing all
additive characters is covered separately by the case $c=-1$.

For a unitary pair write $\Lambda^\vee$ for the completed
function of the contragredient pair. Then
\[
   \Lambda^\vee(s)=\overline{\Lambda(\bar s)}.
\]
Indeed complex conjugation gives the contragredient of each
unitary representation. At a finite place conjugation carries
the full family of Whittaker integrals at $\bar s$ onto the
family at $s$ for the conjugate pair with $\psi$ replaced by
$\psi^{-1}$. This includes conjugating the Schwartz function
in equal ranks. The normalized denominator has constant term
one and is independent of the additive character. At infinity
the assertion follows from the gamma factors. The Euler products
therefore agree by conjugation in a right half-plane, hence
everywhere by continuation. Conjugating the functional equation
at $1-\bar s$ gives
\[
 \Lambda^\vee(1-s)=\overline W C^{s-1/2}\Lambda(s),
 \qquad \Lambda(s)=|W|^2\Lambda(s).
\]
The Euler product is nonzero sufficiently far to the right,
so $|W|=1$.

To compare with the normalization of \cite[\S1, p.~6]{Br},
write $\rho=\rho_0\nu^{\ii a}$,
$\eta=\eta_0\nu^{\ii b}$ with the subscripted central characters
trivial on the positive split center. The factors then translate
$s$ to $s+\ii(a+b)$, and the conductor power changes its constant
by a scalar of modulus one. Thus the only possible poles are simple
at $-\ii(a+b),1-\ii(a+b)$ when $\eta_0\simeq\rho_0^\vee$.
These are exactly the stipulated $t$ and the two points in
\eqref{eq:edge}. Products of these functional equations prove
\eqref{eq:fe} with $|W|=1$.

By \cite[Props.~3.3,3.6 and Thm.~3.7, pp.~795,802--804]{JS} and
Lemma~\ref{lem:nobad}, every indicated right pole is genuine and
there are no right boundary zeros to cancel poles of other factors.
Consequently the right pole order at $1+\ii t$ is its multiplicity
in $T$. For the dual pair list the multiset is $-T$ and
$p_{-T}(s)=p_T(1-s)$. The functional equation therefore proves the
same assertions at the left boundary. This gives entireness, the
stated nonvanishing and the identity for $E,E^\vee$. Any other
multiset giving an entire continuation agreeing with the same product
after clearing its indicated poles must cancel exactly those orders
at $1+\ii t$ to be nonzero there. This proves uniqueness by the
identity theorem.

Finally, boundedness in strips. On $\Rea s=\sigma_0>1$ the finite product
is bounded by absolute convergence \cite{JS}, and each gamma factor is
$O(|\Im s|^{-M})$ for every $M$, since for $\sigma>0$
\[
 \Gamma(\sigma+\ii y)=\int_\R e^{\sigma x-e^x}e^{\ii xy}\dd x
\]
and the integrand has integrable derivatives of all orders; a positive-rank
family has at least one gamma factor. The functional equation bounds the
line $\Rea s=1-\sigma_0$. On the strip between, apply the maximum principle
to $E(s)e^{\delta s^2}$ on growing rectangles ($\delta>0$): the horizontal
bounds tend to $0$ and the vertical ones are $\le Ce^{\delta\max|\Rea s|^2}$;
let $\delta\to0$. The same proof works for $E^\vee$. In rank zero
$E=E^\vee=1$.
\end{proof}

For nonunitary isobaric sums the standard factors have arguments $s+x_i$ and
the pairs have arguments $s+x_i+y_j$. This gives continuation by
finite products. The assertions on nonvanishing in the fixed half-planes
of Theorem~\ref{th:complete} require the unitary hypothesis.

\section{Restriction, induction and finite-image comparison}\label{sec:gal}

\sectionopening{In this section, we compare restriction and induction
of parameters, using the norm and trace conventions of
Section~\ref{sec:art}. We then relate the finite-image case to the
Euler polynomial of Section~\ref{sec:sat}.}

Let $E/K$ be a finite local extension, with embeddings of closures fixed.
Restriction preserves the monodromy relation since $\nu_K|_{W_E}=\nu_E$.
For induction put
\begin{equation}\label{eq:ind}
 N_{\rm ind}(g\otimes v)=\nu_K(g)^{-1}g\otimes Nv
 \quad\text{on }\C[W_K]\otimes_{\C[W_E]}V .
\end{equation}
\begin{enumerate}
\item \emph{Well defined.} For $h\in W_E$, $gh\otimes v=g\otimes r(h)v$ and
$\nu_E(h)^{-1}r(h)N=Nr(h)$, so both representatives give
$\nu_K(g)^{-1}g\otimes Nr(h)v$. Left translation gives
$r_*(w)N_{\rm ind}=\nu_K(w)N_{\rm ind}r_*(w)$, and $N_{\rm ind}$ is nilpotent
on each coset summand. Formula \eqref{eq:ind} is forced by the inclusion of
$1\otimes V$. If translates of the inducing module span a target of the
induced dimension, the induced map is an isomorphism.
\item \emph{Cosets.} $W_K$ acts transitively on $G_K/G_E$ (density) with
stabilizer $W_E$ (since $d_K=f(E/K)d_E$), so
\[
 \dim\Ind V=[E:K]\dim V,\qquad
 [W_K:W_E]=f(E/K)[I_K:I_E],\qquad [I_K:I_E]=e(E/K)
\]
by \cite[Cor.~7.42]{Milne}. The induced representation has open kernel (the
intersection of finitely many conjugate kernels), and a power of Frobenius
stabilizes each coset and acts semisimply; an invertible matrix with a
semisimple power is semisimple over $\C$.
\item \emph{Multisets.} These rules match the rules on centered multisets.
Restriction and induction preserve bounded cores (a bounded matrix on each
coset block); split the cores into irreducibles. Norm twists and strings $Z$
pass through by the projection formula
\[
 g\otimes(v\otimes z)\longmapsto(g\otimes v)\otimes gz,
 \qquad \nu_K(g)^{-1}gN_Z=N_Zg,
\]
a bijection coset by coset matching \eqref{eq:ind}. So real exponents and
lengths are retained.
\item \emph{Number fields.} For $L/F$, base change is restriction at each
$w\mid v$, and induction is $\bigoplus_{w\mid v}\Ind_{W_{L_w}}^{W_{F_v}}$.
At a complex $v$, fix an embedding representing $v$. Each $w\mid v$
has a unique representative extending it, and the Weil map is the
identity on $\C^\times$. At a real $v$ each real prolongation
contributes its data once. For a complex prolongation, restriction
splits a real plane into two characters, and induction of angular
index zero gives both real signs (Section~\ref{sec:arch}). Either
embedding gives the same induced class by conjugation by $j$. For
finite-index $H$, $g\otimes v\mapsto[gh\mapsto h^{-1}v\text{ on }gH]$
identifies coset tensors with functions. Compatible presentations exist
(embed the upper field in $\overline\Q$), and changes of closures conjugate
the actions as in Section~\ref{sec:llc}.
\item \emph{Scope.} These are rules for families of local parameters; that a
restricted or induced family is automorphic needs a separate argument. For
given multisets the entrywise identities are necessary (by the
decompositions) and sufficient (uniqueness of finite primitive blocks and of
the infinite character and plane lists) for equality with the restricted or
induced family. At finite places unramified for the extension and the
parameters, with $f_w=f(w/v)$,
\begin{equation}\label{eq:bc}
 \{\alpha_j\}_v\longmapsto\{\alpha_j^{f_w}\}_w,\qquad
 P_{{\rm ind},v}(T)=\prod_{w\mid v}\prod_j(1-\beta_{w,j}T^{f_w}),
\end{equation}
since a geometric Frobenius upstairs is $\Phi_v^{f_w}$ modulo inertia,
downstairs Frobenius cycles the $f_w$ cosets with characteristic polynomial
$X^{f_w}-\beta$ on a line of eigenvalue $\beta$, and $q_w=q_v^{f_w}$.
Lemma~\ref{lem:art} gives the norm pullback on lines at ramified places
too. By Theorem~\ref{th:strong}, an isobaric realization of either sum is
unique if it exists.
\end{enumerate}

\subsection{Induction at a ramified place}\label{sec:ind-ram}

\sectionopening{In this subsection, we compute the Euler polynomial
and the conductor of an induced parameter. The different enters
through the change of additive character in Proposition~\ref{prop:ramind}.}

\begin{proposition}\label{prop:ramind}
Let $E/K$ be a finite extension with ramification index $e$, residue degree $f$, and
different exponent $\delta=v_E(\mathfrak D_{E/K})$, the valuation
being normalized on $E$. Let $D$ have dimension $n$ over $E$,
$D_*=\Ind D$ as in \eqref{eq:ind}, $\psi_E=\psi\circ\Tr_{E/K}$ and
\[
 \lambda_{E/K}(\psi)=
 \frac{\eps_K(0,\Ind 1,\psi)}{\eps_E(0,1,\psi_E)} .
\]
Then
\begin{align}
 P_{D_*}(X)&=P_D(X^f),&
 a(D_*)&=f\big(a(D)+n\delta\big),\label{eq:ind-cond}\\
 \eps_K(s,D_*,\psi)&=\lambda_{E/K}(\psi)^n\eps_E(s,D,\psi_E).
 &&\label{eq:ind-eps}
\end{align}
Over the same field, parameters $D,D'$ of dimensions $n,n'$ satisfy
\[
 a(D\otimes D')\le n'a(D)+na(D').
\]
\end{proposition}
\begin{proof}
For $U=V$ or $\ker N$ consider the induced Weil module.

In the
second case this is exactly the kernel of the induced monodromy by
\eqref{eq:ind}. The image of $W_E$ in $W_K/I_K$ has index $f$.
Thus inertia has $f$ orbits on the cosets. In the orbit of $W_E$
an invariant vector is determined by its component at this coset,
which must lie in $U^{I_E}$. Conversely any such component extends
by translation over the orbit, since the stabilizer is $I_E$.
The other orbits are its Frobenius translates. The return after
$f$ steps acts by $\Phi_E$ on the starting component, since
$\Phi_K^f$ differs from a geometric Frobenius in $W_E$ by inertia.
This description is compatible with inclusion, so it holds on
the quotient $B=V^{I_E}/(\ker N)^{I_E}$ as well.

In all three spaces the downstairs operator cyclically permutes
$f$ copies, with this return operator. Each eigenvalue $\beta$ of
the return contributes $1-\beta X^f$ to the inverse polynomial,
by using the translated eigenvector basis. On $(\ker N)^{I_E}$ this gives
the first formula. On $B$, taking leading coefficients gives
\[
  \det(-X r_*(\Phi_K)\mid B_*)
      =\det(-X^f r(\Phi_E)\mid B).
\]
In particular there is no further sign in the monodromy correction.
Apply \eqref{eq:indeps} to $r\nu_E^s$ and $n$ trivial lines.
Moving $\nu_K^s$ through induction proves \eqref{eq:ind-eps}.
If $E/K$ is unramified and $b=0$, the constant $\lambda$ equals
one since $\Ind 1$ is a sum of unramified lines and the residue
trace is onto.

The exponent $b_E$ of $\psi_E$ is $eb+\delta$. Indeed the
annihilator of $\OO_E$ consists of $y$ with
$\Tr(y\OO_E)\subset\pp_K^{-b}$, precisely
$\varpi_K^{-b}\different_{E/K}^{-1}$. Since $q_E=q_K^f$,
comparison of \eqref{eq:power} in \eqref{eq:ind-eps} gives
$a(D_*)+efnb=f(a(D)+nb_E)$ and hence \eqref{eq:ind-cond}.
Finally combine the inertia and monodromy terms of
\eqref{eq:cond} into $n-\dim(\ker N)^I$. The tensor of the
two fixed kernels lies in the fixed kernel of the tensor
monodromy. At every positive index use
$V^{J_i}\otimes V'^{J_i}\subseteq(V\otimes V')^{J_i}$ in a
common finite quotient. At each index the codimension is at most
$n'$ times the first codimension plus $n$ times the second, giving
the stated bound.
\end{proof}

For example, for the sum of inductions of a Hecke character $\theta$
from $L/F$, write $\theta_u(\varpi_u)=\beta_u$ at each place $u$
where it is unramified, and $f_u=f(u/v)$. At any finite $v$,
including the ramified places of $L/F$, the trace of $\Phi_v^j$
on inertia invariants, $j\ge1$, is
\[
  \sum_{\substack{u\mid v,\ \theta_u\ \mathrm{unramified}\\ f_u\mid j}}
       f_u\beta_u^{j/f_u}.
\]
Indeed a cycle contributes zero unless its length divides $j$.
For unitary $\theta$ the sum has absolute value at most $[L:F]$
by the local degree formula. A place where $\theta_u$ is ramified
contributes no line to this sum.

\subsection{Attachment away from the coefficient prime}
\label{sec:monodromy}

\sectionopening{In this subsection, we construct the Weil--Deligne
representation attached to an $\ell$-adic representation at a place of
residue characteristic different from $\ell$. Proposition~\ref{prop:monodromy}
proves independence of the auxiliary choices.}

The normalization of Frobenius also gives a direct form of
Grothendieck's local monodromy argument. Let $\ell\ne p$ be
prime, let $D$ be the local absolute Galois group and take
a continuous action $r:D\to\GL_n(\overline{\Q}_\ell)$ with
the $\ell$-adic topology. In this subsection retain the full
Frobenius action, prior to semisimplification.

\begin{proposition}\label{prop:monodromy}
For any geometric lift $\Phi$ and any nonzero continuous additive
homomorphism $t:I\to\overline{\Q}_\ell$ there is a unique smooth
Weil action $R$ and nilpotent $N$ satisfying the monodromy relation
and
\[
 r(\Phi^a\sigma)=R(\Phi^a\sigma)\exp(t(\sigma)N)
       \qquad (a\in\Z,\ \sigma\in I).
\]
Such $t$ exist. Changing either choice preserves the simultaneous
isomorphism class of $(R,N)$.
\end{proposition}
\begin{proof}
Choose compatible $\ell^j$-th roots of a uniformizer and compatible
primitive $\ell^j$-th roots of unity. Dividing the transform of the
first root by itself for $\sigma\in I$ and taking its exponent
relative to the second gives a homomorphism
$t_0:I\to\Z_\ell$ in the limit.

The roots of unity are unramified
by separable reduction and Hensel lifting. Each finite projection
is onto since $X^{\ell^j}-\varpi$ stays Eisenstein over every
finite unramified extension and hence irreducible over their
union. Compactness gives surjectivity in the limit.
For $w\in W_K$ conjugation multiplies $t_0$ by $q^{d(w)}$,
since changing the chosen radical by a root of unity has no
effect on inertia and $w$ raises roots of unity to that power.

Every finite continuous quotient $J$ of $I$ has cyclic
$\ell$-Sylow subgroups. Indeed it factors through the inertia
of some finite Galois extension. That inertia has a normal
$p$-subgroup with cyclic quotient by
\cite[Cor.~7.59]{Milne}, and the same holds in every quotient.
Put $\ell^a$ equal to the $\ell$-part of $|J|$. In the image
of $I$ in $J\times\Z/\ell^a$ using $t_0$ in the second component,
a cyclic $\ell$-Sylow has order at most $\ell^a$ by the exponent
of the product, and at least that by surjectivity.

Hence the
image in $J$ of $\ker t_0$ has order prime to $\ell$. This
also applies to every finite continuous quotient of $\ker t_0$,
since intersections with open normal subgroups give a neighborhood
basis. The same property is inherited by closed subgroups.

In any group with this property and for any element $\sigma$,
one can choose positive integers $b_i\equiv1\bmod\ell$ with
$\sigma^{b_i}\to1$, using a neighborhood basis of finite
quotients and taking their orders times suitable units modulo
$\ell$. Equivalently use the directed set of finite intersections
of open normal subgroups for this limit. It follows that any
continuous additive map to $\overline{\Q}_\ell$ kills $\ker t_0$,
since multiplying a nonzero value by $b_i$ preserves its norm.
The quotient map from compact $I$ to $\Z_\ell$ identifies the
quotient topology. By density of $\Z$, every allowed $t$ is
therefore $\alpha t_0$ for $\alpha\ne0$.

Take $H\subset I$ open and normal under $D$, small enough that
$\|r(h)-1\|<\ell^{-1/(\ell-1)}$ for $h\in H$, using the maximum
entry norm. Such $H$ exists: $r(D)$ is compact, so $\|r(w)\|$ and
$\|r(w)^{-1}\|$ are bounded by some $C$ on $D$, and
$\{h\in I:\|r(whw^{-1})-1\|<\epsilon\ \forall w\in D\}$ is a
$D$-normal subgroup containing the subgroup where
$\|r(h)-1\|<\epsilon/C^2$, hence open. On $H\cap\ker t_0$ use the preceding integers again.
If $\|A\|<1$ and $\ell\nmid b$, the binomial expansion gives
$\|(1+A)^b-1\|=\|A\|$ for $b>0$. Thus $r$ is trivial on this
intersection and on $H$ factors continuously through $t_0(H)$.

For an arithmetic Frobenius lift conjugation on this quotient
is multiplication by $q$. Therefore $r(h)$ is conjugate to
$r(h)^q$. The finite set of eigenvalues is permuted by the
$q$-power map, so each is a root of unity. Its distance to one
is at most $\|r(h)-1\|$, by applying the maximum norm to an
eigenvector. In this ball the only root of unity is one. Indeed
powers prime to $\ell$ preserve the distance, and for
$0<|z|_\ell<\ell^{-1/(\ell-1)}$ one has
$|(1+z)^\ell-1|_\ell=|\ell z|_\ell$ by strict dominance of the
linear term. Hence $r(h)$ is unipotent.

Take $h_0\in H$ mapping to a topological generator of $t_0(H)$,
an open subgroup of $\Z_\ell$. Put
$N=\log r(h_0)/t(h_0)$, using the finite nilpotent logarithm.
The finite exponential is inverse by the polynomial identities
modulo a high enough power. Density of powers in the quotient
gives $r(h)=\exp(t(h)N)$ on $H$. Applying conjugation and taking
the finite logarithm gives $r(w)Nr(w)^{-1}=\nu(w)N$. Define
$R(w)$ by the asserted formula. For $w_i=\Phi^{a_i}\sigma_i$
the inertia coordinate of $w_1w_2$ has $t$-value
$\nu(w_2)^{-1}t(\sigma_1)+t(\sigma_2)$.

This is exactly the relation needed for $R$ to be multiplicative
on moving the first exponential past $r(w_2)$. The action kills
$H$, so is smooth. It satisfies the same monodromy relation.
For another solution restrict to an open subgroup of $H$ in
the kernel of its smooth action. The subgroup contains an element
with nonzero $t$, so its logarithm forces the same $N$, then the
same $R$.

For $\Phi'=\Phi\tau$, $\tau\in I$, the new smooth action agrees
on $I$ with the old one and takes $\Phi'$ to
$R(\Phi')\exp(t(\tau)N)$. Conjugating by
$\exp(t(\tau)N/(q-1))$ does just this, since
$\nu(\Phi')^{-1}=q$. Replacing $t$ by $c t$ keeps $R$ and
replaces $N$ by $c^{-1}N$. To intertwine these two pairs, take
$h>0$ such that $R(\Phi)^h$ commutes with the finite inertia
image. Its generalized eigenspaces are Weil invariant, and
$N$ sends the space for $\lambda$ to that for $q^{-h}\lambda$.

Assign nonzero scalars to these spaces in the ratio $c^{-1}$
on every such step. This is consistent since multiplication by
$q^{-h}$ has no finite orbit in nonzero scalars. The resulting
diagonal operator commutes with $R$ and conjugates $N$ to
$c^{-1}N$. No finite coefficient field for the image was needed.
\end{proof}

\subsection{When Frobenius must be inverted}

\sectionopening{In this subsection, we compare the two Frobenius
conventions for a continuous complex Galois representation. We
use Section~\ref{sec:art} at the unramified places and give the
criterion for agreement at all places in Proposition~\ref{prop:gal}.}

Let $r:G_F=\Gal(\overline F/F)\to\GL_n(\C)$ be continuous for the
ordinary topology of $\C$. Its image is finite. Indeed the open unit
ball about $1$ in operator norm contains no nontrivial subgroup.
For a matrix all of whose integer powers lie in that ball, the
eigenvalues have modulus one by boundedness in both directions.
An eigenvalue different from one has a power at distance at least one
from one, by taking successive multiples of its least absolute argument
until reaching $\pi/3$.

Nontrivial unipotent Jordan blocks have
unbounded powers. Hence an open subgroup of the profinite domain maps
trivially, proving finiteness. Conversely an action through a finite
Galois extension is continuous. Averaging a positive Hermitian form
and choosing an orthonormal basis conjugates any such representation
to a unitary one.

Choose a prime over $v$ by an embedding into $\overline{F_v}$.
At a finite place take the restriction to $W_{F_v}$ with $N=0$.
The local Galois group maps onto the decomposition group at every
finite Galois level \cite[Prop.~8.10]{Milne}. A change of prime gives
a conjugate action. On this finite image, for arithmetic Frobenius
$g$ one obtains
\begin{align}
 P_{r,v}(T)&=\det(1-T r(g^{-1})\mid V^{I_v}),\label{eq:ar}\\
 \det(1-T r(g)\mid V^{I_v})&=P_{r^\vee,v}(T).
\end{align}
The second identity uses the inertia-averaging projection to identify
$(V^\vee)^{I_v}$ with $(V^{I_v})^\vee$. Thus an arithmetic-Frobenius
determinant for $r$ compares with the geometric convention for the
dual.

For rank one and a good root of order three the two polynomials
are different. At a real place the parameter is the sum of the trivial
and sign lines with multiplicities the $+1,-1$ dimensions of complex
conjugation. At a complex place it is $n$ trivial lines. These follow
by restriction through the respective local Galois groups. Changing
the presentation of the number field and extending the isomorphism
to algebraic closures only conjugates the transported action.

In the converse direction any unitary action through
a finite Galois quotient, equivalently with kernel containing
the subgroup fixing some finite extension, pulls back along the
same isomorphism to a continuous action. Conversely a continuous
finite-image action has open kernel by discreteness of its image. These observations include
rank zero. In particular changing the orthonormal basis or the
isomorphism of closures does not alter any local comparison.

\begin{proposition}\label{prop:gal}
Suppose a given multiset $A$ matches $r$ at almost every finite place
in the sense of \eqref{eq:ar}. Then each of its cuspidal summands is
unitary. Agreement with the full family of $r$ is equivalent to
agreement of the finite restrictions including monodromy and of the
signs and complex lines just described.
\end{proposition}
\begin{proof}
At any common good place every root for every summand has modulus
one, because the combined list is the spectrum of a finite-order
matrix.

For a member of rank $n_i$ its determinant has modulus
$q_v^{-n_i x_i}$ by \eqref{eq:ex} and \eqref{eq:sat}. Hence $x_i=0$.
Equality of the primitive multisets at one chosen prime per
place implies equality of the actual finite restrictions with
$N=0$ by Section~\ref{sec:llc}. Conjugating a prime transports
the same traces, so this also gives the equality at every prime
and for every embedding of closures. At each real place every
extension of the embedding to the algebraic closure gives a
conjugate involution, with the same two eigenspace dimensions.

In the quaternion realization $z$ commutes with $\C$ and $j$
conjugates $\C$, giving respectively the identity and complex
conjugation. At complex places only the first case occurs. Thus
the infinite lists are equivalent to the intertwining conditions
for every extension of the embeddings. The reverse implication
is immediate by taking restrictions and eigenspaces. This proves the unitary assertion without having
to construct any automorphic representation from $r$.
\end{proof}

\begin{lemma}[Multiplicity without semisimplicity]\label{lem:jh-mult}
Let $V$ be a finite-dimensional representation of a group $\Gamma$
over a field. The simple composition factors of $V$ form a well-defined
multiset. In particular, for $\chi:\Gamma\to\overline{\Q}_\ell^\times$
or any map to the field, the number of composition factors on which
every $g$ acts by $\chi(g)$ is well defined, and it is zero unless
$\chi$ is a character.
\end{lemma}
\begin{proof}
A composition series exists. At each step choose a nonzero
invariant subspace of least dimension in the quotient. The
simple factors are unique as a multiset. Indeed if two first
simple submodules $A,B$ agree, pass to the quotient. Otherwise
$A\cap B=0$, so in the quotient by $A$ one may start with a
copy of $B$ and conversely. By induction on dimension both lists
are the factors of the quotient by $A+B$ together with $A,B$.

Consequently the number of steps on which every $g$ acts by a
prescribed scalar $\chi(g)$ is well defined, since a simple
module with scalar action is one dimensional. It is zero if
$\chi$ is not a character.
\end{proof}

For an $\ell$-adic Galois action
and integer weight $w$, assigning zero at odd weight and this
multiplicity for $\chi_{\rm cyc}^{-j}$ at $w=2j$ is therefore
unambiguous. At nonnegative weights the definitions using
nonnegative or integral $j$ agree since $2j=w$ forces $j\ge0$.

\proofstep{Algebraic shift}
If the chosen algebraic normalization uses
$\rec_{F_v}(\pi_v\nu^{(1-n)/2})$, the roots in \eqref{eq:sat}
must be multiplied by $q_v^{(n-1)/2}$ exactly once. This follows
directly by twisting. A comparison in the original normalization has
no such factor. Inverting Frobenius and changing the real exponent
are distinct operations.

\paperpart{Supercuspidal representations and global tests}\label{part:cyclic}

\section{Determination of the local correspondence by a global comparison}\label{sec:recognition}

\sectionopening{In this section, we recover a local correspondence
from global pairs with matching unramified factors. We state the
precise comparison in Theorem~\ref{th:recognition} and construct the
pairs in Section~\ref{sec:sim}.}

This is a second argument for the difficult step of Theorem~\ref{th:llc},
whose proof above uses the published supercuspidal theorem directly. Global
induction, virtual differences and highly ramified twists follow Harris and
Henniart as discussed in \cite[pp.~5--6,35--36]{Sch}; the organization into
support pairs, descent and constant determination, and the endpoint argument,
are indebted to \textit{constantterm} \cite{CT}. We state the comparison data and their
consequences here; Section~\ref{sec:sim} produces them from weak automorphic
induction.

\subsection{Separating one bad place}

\sectionopening{In this subsection, we extend prescribed local
characters to a single Hecke character. This allows us to isolate the
local factor in Lemma~\ref{lem:common}.}

\begin{lemma}\label{lem:char}
Let $S$ be a finite set of finite places of $F$. Any continuous
finite-order characters on the groups $F_v^\times$, $v\in S$, are
simultaneously the restrictions of a finite-order Hecke character
trivial at infinity. Neither its order nor its ramification outside $S$
is prescribed.
\end{lemma}
\begin{proof}
We give the $S$-unit version of the congruence argument of Chevalley
\cite[Lemmas~2--4, pp.~1--2]{Con}. Let $U_S$ be the group of elements
of $F^\times$ of valuation zero outside $S$ at finite places.

It is
finitely generated \cite[Thm.~5.11]{Milne}. Given a positive integer
$m$, congruences at finitely many places outside $S$ force an $S$-unit
to belong to $U_S^m$. It suffices to prove this for prime powers $m$
since subgroups of relatively prime powers intersect in the subgroup
of product powers by B\'ezout.

We give the cyclotomic step explicitly. For $m=\ell^a$,
$a\ge1$, we need a multiple $n$ of $m$ with
\[
 F^\times\cap F(\zeta_n)^{\times n}\subset F^{\times m}.
\]
Suppose first that $\ell$ is odd or $\ii\in F$. Take $n=m$.
The group $\Gal(F(\zeta_m)/F)$ is cyclic, being a subgroup of
$(\Z/m\Z)^\times$ and, for $\ell=2$ and $a\ge2$, acting through
$1+4\Z$ modulo $m$. In the nontrivial case let a generator
$\sigma$ of order $d$ act by $u$ on $\mu_m$. If
$b\in F(\zeta_m)^\times$ and $b^m\in F^\times$, write
$\sigma b/b=\zeta_m^j$. Then
\[
 j(1+u+\cdots+u^{d-1})\equiv0\pmod m .
\]
We claim $j\in(u-1)(\Z/m\Z)$. This is immediate for
$\ell\nmid u-1$. Otherwise let $s=v_\ell(u-1)<a$.
The binomial formula gives $v_\ell(u^{\ell^r}-1)=s+r$
by induction, since $s\ge2$ at two. Thus $d=\ell^{a-s}$
and the geometric sum has valuation $a-s$, so $\ell^s\mid j$.
Writing $j\equiv(u-1)t\bmod m$, we obtain $b/\zeta_m^t\in F$.

If $\ell=2$ and $\ii\notin F$, let $2^k$ be the order of
the group of roots of unity of $2$-power order in $F(\ii)$.
Take $n=2^km$. The preceding case over $F(\ii)$ gives,
for every element of the intersection, an $n$-th root
$b\in F(\ii)$. Its conjugate divided by $b$ is an $n$-th
root of unity, so $b^{2^k}\in F$ is the required $m$-th root.
Consequently $a_0\in U_S\setminus U_S^m$ has no $n$-th root in
$H=F(\zeta_n)$, since each $m$-th root in $F$ would be an
$S$-unit. Write $a=a_0$ below.

The nontrivial splitting extension $H(a^{1/n})/H$ has
infinitely many nonsplit primes by Chebotarev \cite[Thm.~8.31]{Milne}. Choose one
outside $S$, away from $n$ and unramified. At its underlying prime
of $F$ the residue of $a$ cannot be an $n$-th power. Otherwise Hensel
lifting and the presence of $\mu_n$ split the polynomial completely.
Take one such prime for each class modulo $U_S^n$ outside $U_S^m$.
This is a finite list and its simultaneous congruence to one forces
the claim.

Now take $m$ a common multiple of the given character orders.
Quotient the idèles by $F^\times$, all infinite components and the
product of the following compact open groups. At $S$ use the units
in the local kernels. At the auxiliary primes impose congruence to
one and elsewhere use all units. This quotient is finite since
the ideal class group is finite \cite[Thm.~4.4]{Milne} and the
unit restrictions have finite index. The product character on
$\prod_{v\in S}F_v^\times$ descends to its image.

Indeed any relation
comes from a principal $S$-unit satisfying the auxiliary congruences,
hence from an $m$-th power up to elements of the kernels. Extend the
character to the finite abelian quotient by adjoining one generator
at a time, choosing a root of its first power lying in the previous
subgroup. Pullback proves the lemma.
\end{proof}

Suppose two global functional equations, divided and canceled away
from $S$, give
\begin{equation}\label{eq:sep}
 \prod_{v\in S} R_v(s,\xi_v)=H(s)
\end{equation}
for every finite-order Hecke twist $\xi$ trivial at infinity, with $H\ne0$
fixed meromorphic, each $R_v(\cdot,\xi)$ a nonzero rational function of
$q_v^{-s}$, and $R_v(s,\xi|\cdot|^z)=R_v(s+z,\xi)$ (cancellation is assumed
also at auxiliary primes where twists ramify). By Lemma~\ref{lem:char},
$R_v(s,\xi)=R_v(s,1)$ for every finite-order local $\xi$. With
$T=q_v^{-s}$, unramified twists give $R_v(\zeta T,1)=R_v(T,1)$ for all roots
of unity $\zeta$, so $R_v(\cdot,1)$ is constant; and every smooth character is
finite order times $|\cdot|^z$. Hence
\[
 R_v(s,\xi)=c_v\in\C^\times\quad\text{for all }s,\xi .
\]
Separation thus leaves exactly one constant to determine.

\subsection{The integral isometry}

\sectionopening{In this subsection, we compute the multiplicities of
the irreducible summands by taking orders of gamma factors. The
resulting isometry is the basis of Theorem~\ref{th:sim}.}

A support $P$ is a finite multiset of supercuspidal classes of possibly
different ranks at $K$. Its degree is the sum of the ranks. Use
multiplicative pair factors on supports, formed by taking all ordered
pairs. On the Weil side use semisimple Weil representations with
$N=0$. Write $\gamma(s,V)=\eps(s,V,\psi)L(1-s,V^\vee)/L(s,V)$ and
use the analogous convention on supports, with a fixed nontrivial $\psi$.

\begin{theorem}[Recognition from support pairs]\label{th:recognition}
Suppose a collection of pairs $(P,V)$ of equal degree is closed under
addition, simultaneous duality and character twists. Assume it admits
positive cancellation, meaning that the difference of two pairs belongs
to it whenever both differences are genuine. Suppose that for any two
pairs $(P,V),(Q,U)$ and all twists $\mu$,
\begin{equation}\label{eq:compare}
 \gamma(s,(P\times Q)\otimes\mu)
     =c_{P,Q}\,\gamma(s,V\otimes U\otimes(\mu\circ a_K))
\end{equation}
for some nonzero constant independent of $s,\mu$. The twist on the
left acts on one variable only.

Then
\[
 \sum_\pi [P:\pi][Q:\pi]=\dim\operatorname{Hom}_{W_K}(U,V).
\]
If every irreducible Weil class occurs as a virtual difference of
second entries, each is paired with a unique singleton. If in addition
every supercuspidal occurs in a first entry, this pairing is bijective.
\end{theorem}
\begin{proof}
For $P,Q$ let $m_A(s)$ count matches $\pi\nu^s\simeq\tau$ for
$\pi\in P,\tau\in Q$ with multiplicity. Similarly let
$m_W(s)=\dim\operatorname{Hom}_{W_K}(U,V\nu^s)$. The pole multiplicity
of $L(s,P\times Q^\vee)$ at $s$ is $m_A(s)$ by the supercuspidal
formula of Lemma~\ref{lem:super-pair-pole} (cf.~\cite[(2.5.1.1), p.~32]{Wed}). In detail the terms are the
unramified $\lambda$ with $\pi\simeq\tau\lambda$, each contributing
$(1-\lambda(\varpi)q^{-s})^{-1}$.

A pole means
$\lambda=\nu^{-s}$. On the Weil side the pole multiplicity is $m_W(s)$
because a Frobenius fixed vector after the twist in the inertia
invariants is precisely a Weil intertwiner. Frobenius is semisimple.
The dual factor at $1-s$ gives respectively $m_A(s-1)$ and
$m_W(s-1)$ by reversing the roles of the two entries. The epsilon
monomials have no divisors. Comparing orders of the two gamma factors
in \eqref{eq:compare} for $Q^\vee,U^\vee$ shows that
$m_A(s)-m_W(s)$ is invariant under translation by one. Both vanish
for sufficiently large real part, since the finite lists of exponents
must match. Consequently they agree everywhere. At zero this gives
the isometry.

If $[V]-[U]=[R]$ is irreducible, bilinearity gives
\[
 \sum_\pi\big([P:\pi]-[Q:\pi]\big)^2
    =\dim\operatorname{End}_{W_K} R=1 .
\]
Exactly one difference is $\pm1$. Comparing total degrees makes its
sign positive. Cancellation gives the singleton paired with $R$.
Here the difference of Weil representations is genuine because
$V$ and $U$ are semisimple, so $[V]-[U]=[R]$ means $V\simeq U\oplus R$.
Applying the isometry to two singletons proves uniqueness in both
directions. For any constituent of $V$, its singleton has the same
multiplicity in $P$ by the isometry. These exhaust the degree, so
every supercuspidal occurring in any $P$ is paired. This proves the
last assertion.
\end{proof}

\begin{corollary}[A shorter surjectivity argument]\label{cor:numeric}
In Theorem~\ref{th:recognition} suppose the trivial lines are paired.
Then virtual spanning alone suffices for bijectivity.
\end{corollary}
\begin{proof}
In rank $n$ take the injection from irreducible Weil classes into
supercuspidals provided by the theorem. Uniqueness on singletons and
twist closure give equivariance for every unramified character.
The comparison with the trivial line preserves conductors, even
before the unknown constant has been evaluated. Indeed the proof
above gives equality of pole multiplicities everywhere for both
$L$-factors.

The inverse polynomials have constant term one and
$q^{-s}$ ranges over $\C^\times$, so the factors agree. The epsilon
monomials thus differ by a nonzero constant independent of $s$.
Their exponents are $a+nb$ on both sides with the respective
conductors $a$, by \eqref{eq:power} and the standard-factor formula
\cite[(2.5.3)--(2.5.4), p.~33]{Wed}, \cite[\S2.5, pp.~504--505]{Num}.
Hence the conductors agree. Apply Henniart's numerical theorem
\cite[Thm.~1.2, p.~498]{Num}. It concerns precisely an injection
in this direction in fixed rank, preserving the conductor and
commuting with unramified twists, over a nonarchimedean local field
with finite residue field. It says every such injection is surjective.
\end{proof}

\subsection{The spanning and descent requirements}

\sectionopening{In this subsection, we describe the virtual classes
needed for Theorem~\ref{th:recognition}. We then prove the cyclic
descent assertion in Lemma~\ref{lem:reverse-coverage}.}

Suppose a Hecke character $\theta$ over a finite extension $L/F$ has a weakly
matched isobaric representation. At $v$ the local pair is
\[
 \Bigl(\text{supercuspidal support},\ 
 \textstyle\bigoplus_{w\mid v}\Ind_{W_{L_w}}^{W_{F_v}}\theta_w\Bigr),
\]
the support of a segment being all its supercuspidal terms. Passing to
supports forgets $N$; $\gamma$ is unchanged (Lemma~\ref{lem:gamma-monodromy},
\cite[\S\S2.4, 2.6, pp.~594--595]{Hen}), though individual $L$-factors can
change \eqref{eq:string}.

\emph{Virtual generators.} If such pairs exist for $\theta$ and $\theta\xi$,
with $\xi$ trivial at the other $w'\mid v$, $L_w=E$ and $\theta_w=\nu_E^z$,
then subtracting and twisting by $\nu_K^{-z}$ gives the Weil difference
\[
 \Ind_{W_E}^{W_K}(\xi_w-1)
\]
(projection formula). With the trivial line these span \cite[(2.3.1)]{Tate}.
Finite-order $\xi_w$ suffice if all unramified twists are available and the
missing unramified induced terms are supplied: split off the unramified twist
and apply the dimension-zero Brauer formula, which uses finite-order lines
(Section~\ref{sec:wd}).

\begin{lemma}\label{lem:reverse-coverage}
Let $E/K$ be cyclic of prime degree and assume
a map $B$ sends each downstairs supercuspidal to a nonempty upstairs
support, extended additively. Assume matched pairs lift to matched pairs
under $B$ and restriction, and that intersection of two such supports
implies that their original classes differ by a character twist.
At both levels assume the isometry of Theorem~\ref{th:recognition}
and closure under addition, positive cancellation and character
twists. Assume every irreducible Weil class downstairs occurs as a
virtual difference of Weil components of matched pairs.
If $\tau\in B(\pi)$ is paired upstairs with an irreducible $R$,
then $\pi$ is paired downstairs.
\end{lemma}

\begin{proof}
Choose an irreducible constituent $V$ of
$\Ind_{W_E}^{W_K}R$. Its restriction contains $R$.
Indeed a projection to $V$ is determined by its restriction to
$1\otimes R$ since the translates span. Write $V=V_1-V_2$
with matched supports $P_1,P_2$. By the isometry
$\|P_1-P_2\|^2=\dim\operatorname{End}_{W_K}(V)=1$.
The integral difference is a signed singleton, and its degree
$\dim V>0$ fixes the positive sign. Positive cancellation gives a
matched pair $(\{\pi_0\},V)$. The isometry upstairs applied to
the lifted pair and $(\{\tau\},R)$ gives $\tau\in B(\pi_0)$.
The intersection hypothesis and twist closure now pair $\pi$.
\end{proof}
Iteration reduces surjectivity to reaching paired lines or other known
classes after a tower. In this argument one must prove that the
required tower and lifting maps exist for the starting support.

\subsection{Removing the scalar by highly ramified twists}

\sectionopening{In this subsection, we compare highly ramified twists
on the Weil group and on $\GL_n(K)$. The stability formulas below
determine the central character in Theorem~\ref{th:llc}.}

For a matched
singleton $(\pi,R)$ write $\omega_\pi$ for the central character and
$\Delta_R=\det R\circ\Art_K$ for the character of $K^\times$.
Fix $v(c)=a+b$ for an integer $a\ge2$. Choose $\mu$ of conductor $a$ with
\[
 \mu(1+x)=\psi(x/c),\qquad x\in\pp^{\lceil a/2\rceil}.
\]
The phase is multiplicative ($xy/c\in\pp^{-b}$), trivial on $1+\pp^a$ and
nontrivial on $1+\pp^{a-1}$; extend it to $U/(1+\pp^a)$ and choose
$\mu(\varpi)$ freely. Conversely every $\mu$ of conductor $a$ arises: with
$h=\lceil a/2\rceil$, $\mu|_{1+\pp^h}$ is a character of $\pp^h/\pp^a$, the
pairing $\psi(xy)$ with $\pp^{-a-b}/\pp^{-h-b}$ is perfect, and nontriviality
on $\pp^{a-1}$ forces $v(y)=-a-b$; take $c=y^{-1}$.

If $\chi$ is fixed and
$\lfloor a/2\rfloor\ge a(\chi)$, average the Gauss integral for
$\chi\mu$ under $y\mapsto y(1+x)$ over that subgroup. The phase is
$\psi(x(y-1/c))$. Only
$v(y-1/c)\ge-b-\lceil a/2\rceil$ survives. Thus
$cy\in1+\pp^{\lfloor a/2\rfloor}$, where $\chi$ is trivial.
On this support $\chi^{-1}(y)=\chi(c)$, so comparison with the same
average for $\mu$ proves the formula for a line. Both twisted
$L$-factors are one.

\begin{proposition}\label{prop:stable}
For a fixed semisimple Weil representation $V$, with zero monodromy,
and every such $\mu,c$ of sufficiently large conductor,
\[
 \gamma(s,V\otimes(\mu\circ a_K))
  =\Delta_V(c)\gamma(s,\mu)^{\dim V}.
\]
\end{proposition}
\begin{proof}
In the Weil character group subtract $\dim V$ trivial lines.
By Lemma~\ref{lem:finite-brauer} and the unramified twist
calculation following it, the difference is a sum of induced
differences of characters, as in \cite[(2.3.1)]{Tate}.
Write $\chi-\chi'=(\chi-1)-(\chi'-1)$ to reduce to
$\Ind_{W_E}^{W_K}(\chi-1)$. For each term put $e=e(E/K)$, and let
$\pp_E^{-d}$ be the trace-dual lattice of $\OO_E$ over $\OO$.
Then $b_E=e b+d$ for $\psi_E=\psi\circ\Tr_{E/K}$ by the trace
definition of the annihilator. Also $d\ge e-1$. Multiplication
by any element of $\pp_E$ is nilpotent modulo $\varpi\OO_E$, so its
trace lies in $\pp$. Dividing by $\varpi$ gives
$\pp_E^{1-e}\subset\pp_E^{-d}$.

Set $j=\lceil ea/2\rceil$ and $\mu_E=\mu\circ N_{E/K}$.
For $x\in\pp_E^j$ one has
\[
 N_{E/K}(1+x)\equiv1+\Tr_{E/K}x \pmod{\pp^a},
 \qquad v_K(\Tr_{E/K}x)\ge\lfloor(j+d)/e\rfloor\ge\lceil a/2\rceil.
\]
Indeed each product of at least two conjugates has $K$-valuation
at least $2j/e$, and the trace bound follows by scaling into the
dual lattice. For the last inequality use $d\ge e-1$.
Consequently $\mu_E(1+x)=\psi_E(x/c)$ on this group. Write
$a'=v_E(c)-b_E=ea-d$. For large $a$ we have
$a'-j\ge\max(1,a(\chi))$ and $j\ge a(\chi)$. The phase formula
shows that the conductor of $\mu_E$ is $a'$ by testing depths
$a'$ and $a'-1$. The preceding Gauss averaging proof, now at depth
$j$, confines both integrals to $cy\in1+\pp_E^{a'-j}$, so their
ratio is $\chi(c)$.

The twisted induced lines have zero inertia invariants. In the coset
of the identity this follows from the ramification of both inducing
characters, and on the other cosets by conjugating their inertia
stabilizers. The same holds for the duals. Thus by
\eqref{eq:indeps}, applied after the common norm twist, their
gamma ratio is $\chi(c)$. This is also the determinant ratio of
the original induced lines at $\Art_K(c)$. Indeed the coset
permutation signs cancel in the two determinants, leaving $\chi$
evaluated on the product of the subgroup elements in the coset
permutation, namely group transfer. Local reciprocity carries transfer
to the inclusion $K^\times\hookrightarrow E^\times$ by
\cite[(W3), p.~4, and (2.3.4), p.~12]{Tate}. Multiplying the ratios proves the proposition.
\end{proof}

\begin{proposition}\label{prop:autstab}
For supercuspidals $\pi,\tau$ of ranks $n,m$, for the twists above
of sufficiently large conductor,
\begin{equation}\label{eq:automstable}
 \gamma(s,(\pi\times\tau)\otimes\mu)
   =\big(\omega_\pi^m\omega_\tau^n\big)(c)\,\gamma(s,\mu)^{nm}.
\end{equation}
\end{proposition}
\begin{proof}
Jacquet and Shalika's stability theorem
\cite[Prop.~4.1 and \S4.2, eq.~(1), pp.~326--327]{JS85} applies since both
representations are irreducible generic over a nonarchimedean local
field. Proposition~4.1 allows replacement in the first variable
at fixed rank and central character for sufficiently ramified twists.
Equation~(1) of their \S4.2 gives the factorization into two lists
of characters used below. Their initial assumption $b=0$ is harmless.

Scale the
character to reach $b=0$ and use Lemma~\ref{lem:scalejp} on the two
sides. The central characters, including the twist, are the same,
so the multipliers cancel. As in their \S4.2, replace $\pi$ by the
principal series induced from a list of characters with product
$\omega_\pi$, and similarly for $\tau$. To keep that principal series
irreducible and generic, use $\omega_\pi\eta^{1-n},\eta,\ldots,\eta$
with $\eta=\nu^u$ for a real $u$ such that
$|\omega_\pi\eta^{-n}|\neq\nu^{\pm1}$. This excludes at most two
values of $u$.

Then no two characters of the list differ by
$\nu^{\pm1}$, and the same applies to $\tau$. Use multiplicativity
of gamma on supercuspidal support \cite[\S\S2.6,2.8]{Hen}. The
result is a product of $nm$ twisted line factors. The line
calculation above multiplies their untwisted characters evaluated
at $c$. That product is $\prod_{i,j}(\alpha_i\beta_j)(c)
=\big(\omega_\pi^m\omega_\tau^n\big)(c)$ for the two lists
$(\alpha_i)$ and $(\beta_j)$, giving exactly \eqref{eq:automstable}.
This proof uses no correspondence in higher rank.
\end{proof}

\proofstep{Normalization of a comparison}
Assume the trivial lines are paired.
By the tensor determinant identity, Proposition~\ref{prop:stable}
proves the Weil counterpart of \eqref{eq:automstable} with
$\Delta_R^m\Delta_U^n$.

Apply \eqref{eq:compare} against the trivial line. The ratio
$\omega_\pi(c)/\Delta_R(c)$ is constant for all $c$ of sufficiently
large valuation. For arbitrary $x\in K^\times$ choose $c$ with both
$v(c),v(xc)$ sufficiently large and divide the two identities.
This proves $\omega_\pi(x)=\Delta_R(x)$ on all of $K^\times$.
For two arbitrary singletons the two stability formulas now coincide
for one sufficiently ramified twist. The Tate factor is nonzero,
so $c_{P,Q}=1$ by twist independence. The isometry proof gave equal
pole multiplicities for all $s$. Since the inverse $L$-polynomials
are normalized at zero, and every nonzero $T$ is some $q^{-s}$, they
are identical. Equality of gamma factors now gives equality of epsilon
factors. This completes the conditional deduction.

\proofstep{Existence hypotheses}
Lemma~\ref{lem:char} gives neither the matched inductions nor cancellation
at new primes. Section~\ref{sec:sim} proves the comparison for a
simultaneous construction with one completion above the test place, with
surjectivity from the numerical theorem; Section~\ref{sec:towers} proves
lifting, intersection and termination, giving a second proof.

\section{Stability of local constants under ramified twists}\label{sec:grp0}

\sectionopening{In this section, we compare highly ramified twists of a fixed pair directly and uniformly, and treat the Langlands quotient at a real place.}

\subsection{Direct stability for a fixed pair at both conductor parities}
\label{sec:howe}

\sectionopening{In this subsection, we prove stability for a fixed
pair by comparing the Rankin--Selberg integrals of
Section~\ref{sec:test}. We treat both parities of the
conductor.}

This gives Proposition~\ref{prop:autstab} for fixed representations without
the general stability theorem, by an explicit test with Howe vectors and
powers of a shift matrix, following \textit{constantterm} \cite{CT}. Odd conductors use
two congruence levels $J_l\supseteq K_l$ and one more projection on an upper
unipotent subgroup. Section~\ref{sec:uniform} gives two uniform versions.

\begin{lemma}\label{lem:howe}
Let $\pi_1,\pi_2$ be irreducible generic representations of $G_{m+1}$
with the same central character, and let $\tau_1,\tau_2$ be such a pair
on $G_m$, $m\ge1$, also with a common central character. Then the
gamma factors for $(\pi_i\otimes(\mu\circ\det),\tau_i)$ are equal for
all $\mu$ of sufficiently large conductor $a$.
\end{lemma}
\begin{proof}
Set $n=m+1$, $r=\lfloor a/2\rfloor$, $d=\lceil a/2\rceil$,
$\chi(x)=\psi(x/c)$ with $v(c)=a+b$ as above. Thus $\chi$ is
trivial on $\pp^{a}$ and nontrivial on $\pp^{a-1}$. By
Lemma~\ref{lem:scalejp} we can work with $\chi$.

Let $F_l$ be the
$l$ by $l$ matrix with ones immediately below the diagonal and zeros
elsewhere. Write
\[
 C_l=\GL_l(\OO),\qquad J_l=1+\pp^r M_l(\OO),
 \qquad K_l=1+\pp^d M_l(\OO).
\]
The last two groups are normal in $C_l$ and agree for even $a$.
Call a matrix $H$ normalized upper Hessenberg if its strictly lower
part coincides with that of $F_l$. For integral $H$ put
\[
 \theta_H(k)=\chi\big(\tr(H(k-1))\big),\qquad k\in K_l .
\]
It is a character, since the quadratic term has entries in
$\pp^{2d}\subseteq\pp^a$.

Every element of $J_l$ preserves this
character by conjugation, since $[J_l,K_l]\subseteq 1+\pp^{d+r}M_l(\OO)$
and $d+r=a$. In particular
$\mu(\det k)=\theta_1(k)$ by the determinant expansion and the
linearization at depth $d$. For a unipotent upper triangular $u$ put
$\chi_U(u)=\chi(\sum u_{i,i+1})$. For normalized $H$ the restriction
of $\theta_H$ to $U_l\cap K_l$ is $\chi_U$.

\proofstep{Construction of the vector}
In either larger representation choose a $\chi$-Whittaker function
$W$ satisfying
\[
 W(1)=1,\qquad W(gk)=\theta_{F_l}(k)W(g),\qquad
 W(gT)=\omega(z)W(g)
\]
for $T\in C_l$ commuting with $F_l$ and having diagonal $z$.
Here $l=n$ and $\omega$ is the common central character. In either
smaller representation take $l=m$ and replace $\chi$ throughout by
$\chi^{-1}$. We justify existence. Start with a Whittaker function
$W^0$ for $\psi$ in rank $n$ and $\psi^{-1}$ in rank $m$, with $W^0(1)=1$ and a fixed congruence subgroup of level
$k_0$ fixing it on the right.

Take a common $k_0$ for the four
functions. Such normalization follows by translating
a nonzero value to the identity and rescaling. In particular
$a\ge\max(2,2k_0,k_0-b)$ suffices for the two level conditions below
and for $a-1\ge d$, which is used for the support bounds. Replace its argument $g$ by
$D gD^{-1}$, $D=\diag(1,c,\ldots,c^{l-1})$. This changes the
Whittaker character to $\chi$ or $\chi^{-1}$, respectively.

For $r,v(c)\ge k_0$ the resulting
function is invariant on the right under lower triangular elements
of $J_l$, since conjugation multiplies entry $(i,j)$ by $c^{i-j}$.
Any matrix commuting with $F_l$ is a polynomial in $F_l$, as its
values on $F_l^i e_1$ are determined by the first column. Thus
$T$ is lower triangular with constant unit diagonal $z$.
The same conjugation sends $z^{-1}T$ into level $k_0$.

Project the function by averaging right translates by $K_l$ against
$\theta_{F_l}^{-1}$ with probability measure. At the identity every
integrand equals one. Indeed every $k\in K_l$ factors as upper
unitriangular times lower triangular in $K_l$, by eliminating entries
above the diagonal starting from the last column using unit diagonal
pivots. On the first factor the character is the Whittaker character,
and on the second it is trivial. The projection commutes with right
translation by $T$, since $T$ normalizes $K_l$ and preserves
$\theta_{F_l}$ under conjugation.

This proves the construction.
The projection likewise commutes with every right translation by
$J_l$, so the lower triangular subgroup of $J_l$ still fixes $W$.
For any $j\in J_l$ perform the same elimination inside $J_l$ to
write $j=ub$ with $u$ upper unitriangular and $b$ lower triangular.
Then $W(j)=\chi_U(u)$, or its inverse in the smaller rank. These
values are independent of the representation.

\proofstep{Two consequences}
First, if $g\in C_l$ and $H=gF_l g^{-1}$ is normalized upper Hessenberg,
$W(g)$ depends only on the rank $l$, $g$, the chosen additive
character ($\chi$ in rank $n$, $\chi^{-1}$ in rank $m$), the
levels and the central character $\omega$ in that rank. Indeed the
matrix $U$ with columns $e_1,H e_1,\ldots,H^{l-1}e_1$ is upper
unitriangular by the prescribed lower entries. We have $HU=UF_l$
since $H^l=0$. Thus $g^{-1}U$ centralizes $F_l$, and writing
$g=U(g^{-1}U)^{-1}$ proves the claim. In fact $W(gj)$ is
determined by the same data and $j$ for every $j\in J_l$.
Writing $T=g^{-1}U$, one has
$gj=U(T^{-1}jT)T^{-1}$ with $T^{-1}jT\in J_l$, so this follows
from the preceding average and the two transformation laws.

Second, write $\iota(g)=\diag(g,1)$ for $g\in G_m$.
Let $V$ be a $\chi$-Whittaker function on $G_n$ with right $K_n$
character $\theta_H$ for an integral normalized upper Hessenberg
matrix $H$. There are two support bounds
\begin{equation}\label{eq:mir}
 V(\iota(g))\ne0\ \Longrightarrow\
 \begin{cases}
 g\in U_m J_m &\text{always},\\
 g\in U_m K_m &\text{if also }V(\,\cdot\, u)=\chi_U(u)V
                         \text{ for }u\in U_n\cap J_n .
 \end{cases}
\end{equation}
Both hold with inverse characters too. In the first case test right
translation by upper unipotents with last column above its diagonal
equal to $x\in(\pp^d)^m$. Comparing left and right characters gives
$\chi(e_m(g-1)x)=1$ for all such $x$, where $e_m=(0,\ldots,0,1)$.
Thus $e_mg\equiv e_m$
modulo $\pp^{a-d}=\pp^r$. In the second case use
$x\in(\pp^r)^m$ to get congruence modulo $\pp^d$.

To iterate, put $j=1_m+{}^te_m(e_mg-e_m)$. Then $e_mgj^{-1}=e_m$.
In the second case $j\in K_m$ and nonvanishing is preserved.
In the first $j\in J_m$, so at this step replace $V$ by the function
$V(\,\cdot\,\iota(j))$ when evaluating at $\iota(gj^{-1})$.
This preserves nonvanishing and the right $K_n$ character by
conjugation invariance under $J_n$. Left upper unipotent operations
now clear the remainder of the last column of $gj^{-1}$. Repeat
on the upper-left block, testing in the next column with entries
strictly above its diagonal. The normalized lower part of $H$
gives the same last-coordinate comparison in each such block.
All left operations are in $U_m$, all right operations in $J_m$
or respectively $K_m$. Reaching the identity proves \eqref{eq:mir}.

\proofstep{One choice of translating matrices}
Let $P_0$ have columns $(1+F_n)^i e_1$, $0\le i\le m$, where $e_1$
is the first coordinate column, and put
\[
 P=P_0^{-1},\qquad A=P F_nP^{-1},\qquad B=(1+F_n)^{-m}P_0 .
\]
Both $P_0,P$ are integral upper unitriangular. The first $m$ columns
of $A+1$ are $e_2,\ldots,e_n$ by construction. Thus $A$ is normalized
upper Hessenberg and its upper-left block is $F_m-1$.
We have $e_n^tw_n B^{-t}=e_n^t$, since
$B^{-1}e_1=e_n$ in column notation.

Consequently $w_n B^{-t}$ is
$u\iota(h)$ with $u$ upper unitriangular and $h\in C_m$.
Now $A=B^{-1}F_n B$, whence
\[
 \iota(h)A^t\iota(h)^{-1}=u^{-1}F_nu .
\]
Here $-t$ denotes inverse transpose. Upper unitriangular conjugation
preserves the prescribed lower entries, by multiplication of
triangular matrices. Thus the last matrix is normalized upper
Hessenberg, and so is $h F_m^t h^{-1}$ by taking the upper-left
block and adding one.

\proofstep{Comparing both integrals}
For each pair use the following vectors, taking probability measure
on $U_n\cap J_n$,
\[
 V(g)=\int_{U_n\cap J_n} W_n(gjP)\chi_U(j)^{-1}\dd j,
 \qquad V'(g)=W_m(g).
\]
These averages remain in the model by smoothness and compactness.
Before averaging the right $K_n$ character is $\theta_A$. Each
$j\in J_n$ preserves it, and averaging gives the extra right
$U_n\cap J_n$ character $\chi_U$. Since $jP$ is upper unitriangular,
$V(1)=\chi_U(P)$ for either pair. The right $K_m$ character of $V'$
is $\theta_{F_m}^{-1}$.

By the stronger bound of \eqref{eq:mir}
the integrand before the determinant power in the
forward test, including $\mu(\det g)$, is zero off $U_m K_m$ and
equals $\chi_U(P)$ on that set. Indeed for $k\in K_m$ its three
right factors are $\theta_{F_m-1}(k),\theta_{F_m}(k)^{-1},\theta_1(k)$.
The determinant has absolute value one on the support. The two
forward integrals thus coincide and are nonzero because the projection
of $K_m$ to the quotient is compact open of positive measure.

Consider the dual functions before the common determinant twist,
right translated by $\iota(h)$ and $h$, respectively. Relative to the
reversed additive character their right matrices are
$\iota(h)A^t\iota(h)^{-1}$ and $h F_m^t h^{-1}$. This follows from
$k^{-t}\equiv1-(k-1)^t\bmod\pp^{2d}$. Both matrices have the
required shape. Put $g_n=w_n\iota(h)^{-t}P$ and $g_m=w_m h^{-t}$.
Conjugating $F_l$ by $g_l$ gives the corresponding right matrix
transposed and reversed in both coordinates. That operation preserves
the prescribed lower entries.

The weaker bound of \eqref{eq:mir} confines the translated dual
product to $U_m J_m$. By cancellation of the left characters we
need only evaluate it on $y\in J_m$. The arguments of the original
functions in the dual average there are
\[
 w_n\iota(y)^{-t}\iota(h)^{-t}jP\in g_n J_n,\qquad
 w_m y^{-t}h^{-t}\in g_m J_m ,
\]
by normality in the integral groups. The first consequence above
therefore gives equal values for the two pairs at every point of
the averaging subgroup.

This proves equality of the full products
on $G_m$, first with the common right translations, then without
by substituting $gh^{-1}$. Twisting contributes the same
$\mu(\det w_n)\mu(\det g)^{-1}$ in both tests. In these adjacent ranks
there is no extra integration variable and $w_{n-m}=1$. Therefore the
dual integrals agree. Dividing \eqref{eq:jp} by the nonzero forward
integral and the common sign proves the lemma.
\end{proof}

\proofstep{Reduction to adjacent ranks}
For fixed supports $P,P_0$ of the same degree and central character
and any fixed nonempty support $Q$ of degree $m$ with
$\deg P\le m+1$, append the same trivial lines to $P,P_0$ to reach
degree $m+1$. Each support occurs in an irreducible generic
representation. For example start with singleton segments, replacing
each linked pair by its union and intersection, omitting an empty
intersection. This preserves the support and strictly increases the sum
of the squares of the lengths, bounded by the square of the total
length.

The final unlinked collection works by
\cite[(2.2.9),(2.4.4)]{Wed}. Apply Lemma~\ref{lem:howe} and cancel the
common factors of the appended lines by gamma multiplicativity. For
arbitrary $m$ adjoin a list $Q_0$ of $\deg P+1$ trivial lines to $Q$.
Apply the just proved result against $Q+Q_0$ and against $Q_0$ and
divide. Only finitely many representations are involved, so one
threshold suffices.

For replacement of $Q$ by $Q'$ of the same degree and central character
hold the twisted first support fixed. If $n=\deg P\ge m+1$, append the
same trivial lines to $Q,Q'$ to reach $n-1$ and cancel their factors
after applying the adjacent-rank lemma. In general take $L$ to consist
of $m+1$ trivial lines. Use the comparison for $P+L$ and $L$, twisting
each entire first support by $\mu$, and divide. Replacing both supports by the lists of
lines in Proposition~\ref{prop:autstab} and applying the line
calculation proves \eqref{eq:automstable} at both parities.

\subsection{A uniform bound from a single standard gamma factor}
\label{sec:uniform}

\sectionopening{In this subsection, we obtain a common conductor bound
in the stability formula of Proposition~\ref{prop:autstab} by fixing a
standard gamma factor.}

For a support $T$ let $A(T)$ be the sum of the standard conductors
of its supercuspidal terms, $\omega_T$ the product of their central
characters and $\Gamma_T(s)=\gamma(s,T\times\{1\},\psi)$.
These definitions use only the automorphic factors.
Write $X=q^{-s}$. If $m=\deg T$ and $u$ counts the unramified
lines in $T$, including multiplicities, then
\begin{equation}\label{eq:ordzero}
 \ord_{X=0}\Gamma_T=A(T)+bm+u .
\end{equation}
Indeed the standard Euler polynomial $P$ of the support is the
product of the $u$ linear factors by
\cite[(2.5.1.1), p.~32]{Wed} and
\cite[\S2.8, p.~596]{Hen}, and
\cite[(2.5.3)--(2.5.4), p.~33]{Wed} gives the exponent of epsilon,
with the conductor formula credited there to
Jacquet--Piatetski-Shapiro--Shalika. We use this identity on each generic
term separately. We do not identify $A(T)$ with the conductor
of a possibly nongeneric quotient.

Thus for some $C\ne0$ we have
\[
  \Gamma_T=CX^{A(T)+bm}\frac{P(X)}{P^\vee(q^{-1}/X)}.
\]
The numerator polynomial has constant term one and
the denominator has a pole of order $u$ at zero if $u>0$.
This order at zero is a valuation of a rational function and
requires no choice of a logarithm of $X$.

\begin{proposition}\label{prop:uniform}
Fix $K,\psi$, a rank bound $M$ and a function $g$ of $s$. Consider
all supports $T$ of degree at most $M$ for which
\[
     \Gamma_T(s)=c_T g(s+z_T),\qquad
              c_T\ne0,\quad z_T\in\C
\]
off a discrete exceptional set, which may depend on $T$.
Let $S,S_0$ be fixed supports of equal
degree $n$ and equal central character. For all characters $\mu$
of sufficiently large conductor, with a threshold independent
of $T$, one has for $m=\deg T$
\begin{align*}
 \gamma(s,(S\times T)\otimes\mu)
 &=\gamma(s,(S_0\times T)\otimes\mu)\\
 &=(\omega_S^m\omega_T^n)(c)\,\gamma(s,\mu)^{nm}
\end{align*}
with $c$ as in the linearization of $\mu$.

Moreover no term of
$S\otimes\mu$ is an unramified twist of the dual of a term of $T$.
The same conclusions hold if the condition on $\Gamma_T$ is
replaced by any fixed upper bound on $A(T)$.
\end{proposition}
\begin{proof}
If the family is nonempty, eliminate $g$ using one member.
Translate the two equalities to the same argument of $g$ and
remove the union of the two translated exceptional sets.

This
removes at most countably many points, since $\C$ has a countable
basis. On the remaining set the rational functions in $X$ differ
by a dilation of $X$ and a nonzero scalar. Clearing denominators
gives equality at infinitely many $X$, hence an identity. Thus
their orders at zero have a common value $e$.
By \eqref{eq:ordzero}, $A(T)\le e+M|b|$.

In bounded rank and bounded conductor only finitely many
supercuspidals occur up to unramified twist. Indeed twist each one
to make the central character trivial on $\varpi$ by taking a
suitable root of its value there. The conductor is unchanged
as is seen by translating $s$. The finiteness now follows from
\cite[\S\S2.5--2.6, pp.~504--505]{Num}, over our field of
characteristic zero. There finiteness is stated on the division
algebra side, and the count on $\GL_n$ follows by the
Jacquet--Langlands correspondence of Deligne--Kazhdan--Vign\'eras
and Rogawski recalled in the same place.

In degree one it follows from the finite
unit quotient. Consequently it suffices to apply
\eqref{eq:automstable} to the finitely many pairs of a term of
$S$ or $S_0$ and a chosen representative of a possible term of
$T$. Indeed replacing the second term by its twist by $\nu^z$
translates $s$ by $z$. The line factor changes by
\[
 \frac{\gamma(s+z,\mu)}{\gamma(s,\mu)}
       =q^{-z(a+b)}=|c|^z ,
\]
exactly accounting, after raising to the product of the ranks,
for the change of central character.

Multiplying gives the two
identities. The resulting monomial has no finite zeros or poles.
By the divisor computation in Theorem~\ref{th:recognition}, now
on the automorphic side alone, the multiplicity of dual matches
after a twist by $\nu^s$ is periodic under $s\mapsto s+1$.
As it vanishes for large real part it vanishes identically.
\end{proof}

\proofstep{Uniform levels before taking supports}
There is also a bound directly on the vectors in
Lemma~\ref{lem:howe}. If a common initial principal congruence
level $k_0\ge1$ fixes initial Whittaker functions for all four
representations, each normalized to have value one at the identity
for $\psi$ in rank $n$ and $\psi^{-1}$ in rank $m$, its
proof works whenever $\lfloor a/2\rfloor\ge k_0$ and $a+b\ge k_0$.
The proof uses these inequalities only for diagonal conjugation.
In particular the threshold then works for all four representations
with that level.

To see how a standard monomial bounds the level, take any irreducible
generic $\rho$ of rank $m$ with
$\gamma(s,\rho\times1,\psi)=C X^f$, $C\ne0$. By support
multiplicativity and the divisor recurrence no unramified line
occurs in its support. The standard Euler factors of $\rho$ and
its dual are therefore one by the segment and quotient formulas
\cite[\S\S2.6,2.8]{Hen}. Thus $f=a(\rho)+bm\ge bm$ by
\cite[(2.5.4)]{Wed}. For an additive character of conductor zero
the essential vector theorem gives a Whittaker function taking
value one at the identity, fixed by principal congruence of level
$\max(1,a(\rho))$.

We use the essential-vector theorem of Jacquet, Piatetski-Shapiro
and Shalika~\cite[Thm.~5.1(i)--(iii), p.~211]{JPSScond} with
Jacquet's correction~\cite[Thm.~1, p.~517]{JacCorr}, in the
constructive form of \cite[pp.~1--3, Cors.~3.2--3.3, pp.~20--21]{Mat}.
Its newvector subgroup contains this principal congruence group,
and the displayed formula there for no unramified terms gives
the normalization at one. Rank one follows directly from the
character, and the spherical case uses the normalized spherical
function.

To change from $\psi_{\varpi^{-b}}$ to $\psi$ conjugate
the argument by the diagonal with successive ratios $\varpi^b$.
This requires at most $(m-1)|b|$ additional levels, by inspection of
each matrix entry. The same argument works for the inverse
character. Thus for fixed $m,f,\psi$ one may take
\[
 k_0=\max(1,f-bm)+(m-1)|b| .
\]
Proposition~\ref{prop:uniform} instead follows from finiteness
modulo unramified twists.

\subsection{The Langlands quotient at a real place}

\sectionopening{In this subsection, we recover a real parameter from
its endpoints in a strip of width one in Lemma~\ref{lem:real-short}.
We use the signs of Section~\ref{sec:arch}.}

\begin{lemma}\label{lem:real-short}
Suppose the blocks of a real parameter have $|\Rea u-c|<1/2$
for a fixed real $c$. The parameter is determined by the
multiset of endpoints $u$ for lines and $u\pm\ell/2$ for
planes, together with the multiset of classes $u+e$ modulo
$2\Z$ for lines.
\end{lemma}
\begin{proof}
If a plane remains, an endpoint $z$ farthest
in real part from $c$ has distance $d\ge1/2$, so cannot be a line.
Put $\sigma=\sgn(\Rea z-c)$. The other endpoint of its plane is no
farther away. Thus $z=u+\sigma\ell/2$ and
$0\le\sigma(\Rea u-c)<1/2$.

It follows that
$\ell=\lfloor2d\rfloor$ and $u=z-\sigma\ell/2$. Remove the two
endpoints and repeat. Ties do not affect the recovered block for a
chosen $z$. Once only lines remain, equality of classes
$u+e=u'+e'\bmod 2\Z$ forces $u-u'$ to be an integer of absolute
value less than one, hence zero, and then $e=e'$. This proves
uniqueness. In particular a common recentering is legitimate in an
open strip. The strict inequality is necessary for this argument.
\end{proof}

\section{Simultaneous global tests and the supercuspidal theorem}
\label{sec:sim}

\sectionopening{In this section, we give the alternative
construction of Theorem~\ref{th:intro-tests}. We apply
Theorem~\ref{th:recognition} to simultaneous global realizations.
Henniart's numerical theorem~\cite[Thm.~1.2]{Num} supplies
surjectivity in Theorem~\ref{th:sim}.}

The number field may depend on a \emph{finite} family of tests.
For a finite extension $L/F$ and a unitary Hecke character $\theta$ of
$L$, set at each finite place $w$ of $F$
\[
 V_w(L,\theta)=
 \bigoplus_{u\mid w}\Ind_{W_{L_u}}^{W_{F_w}}(\theta_u\circ a_{L_u}).
\]
A weak match is a cuspidal representation $\Pi$ on
$\GL_{[L:F]}(\A_F)$ whose spherical roots agree with the eigenvalues
of geometric Frobenius on $V_w(L,\theta)$ at almost all $w$.
By \eqref{eq:bc} these roots have absolute value one, so $\Pi$ is unitary:
the real norm power $|\omega_\Pi|$ in \eqref{eq:ex} takes the value
one at a good uniformizer, forcing its exponent to vanish.
More generally a unitary isobaric sum is matched with
$(L_i,\theta_i)_i$ if the full multisets of good roots agree with those of
$V_w=\bigoplus_iV_w(L_i,\theta_i)$; no summand-by-summand match is required.
The results below give single cuspidal matches unless stated otherwise.

\begin{lemma}\label{lem:weak-det}
For a weak match with field list $(L_i,\theta_i)$, let
$\delta_{L_i/F}$ be the sign of the permutation action
on the $F$-embeddings of $L_i$, viewed as an idèle
class character by global reciprocity. Then
\[
 \omega_\Pi=\prod_i\delta_{L_i/F}
                   \big(\theta_i|_{\A_F^\times}\big).
\]
At every finite $w$ the product of the central
characters of the supercuspidal support of $\Pi_w$
is $\det V_w\circ\Art_{F_w}$.
\end{lemma}
\begin{proof}
For a finite extension $E/K$ and a character $\chi$
of $E^\times$ compute in a coset basis. An element
$g\in W_K$ permutes the lines indexed by $W_K/W_E$.

Writing $g t_j=t_{\sigma(j)}h_j$ for coset representatives
$t_j$ gives determinant
$\sgn(\sigma)\prod_j\chi(a_E(h_j))$. The product of the
$h_j$ in $W_E^{\ab}$ is the transfer of $[g]$.
Under reciprocity transfer is the inclusion of $K^\times$
in $E^\times$ by \cite[(W3), p.~4 and (2.3.4), p.~12]{Tate}.
Thus for $x\in K^\times$
\[
 \det\!\left(\Ind_{W_E}^{W_K}(\chi\circ a_E)\right)
                 (\Art_K(x))=\delta_{E/K}(x)\chi(x),
\]
using the local permutation sign. In particular an
unramified orbit of length $f$ contributes the sign
$(-1)^{f-1}$ on a uniformizer.

Restriction to a decomposition group partitions the
embeddings into the orbits for the completions $E=L_{i,u}$
over $K=F_w$, by \cite[Prop.~8.2, p.~136]{Milne}. The sign
character is compatible with localization by
\cite[Ch.~V, Prop.~5.2 and Thm.~5.3, pp.~178--179]{CFT}.
Inverting the Artin map there does not change a sign.
The product on the right of the asserted global identity
therefore has component $\det V_w\circ\Art_{F_w}$ at every
finite place. On the group side the center acts on any
parabolic induction by the product of the inducing central
characters, since the modulus is trivial on scalars.

At
good places the central character is unramified and its
value on the uniformizer is the product of the spherical
roots by \eqref{eq:sat}. Hence the quotient of the two
global characters is supported on a finite set of places
including infinity. Its restriction to their product is
trivial on the diagonal $F^\times$ and therefore everywhere
by weak approximation \cite[Thm.~7.20, p.~114]{Milne}.
This also proves the assertion about supports.

The local identity persists under sums, duals and
genuine differences. Under a simultaneous character twist
both sides acquire its power given by the common degree.
In particular if $\chi/\theta_v=|\cdot|_E^z$ for a single
completion $E$ above $K$, restriction to $K^\times$
gives $|\cdot|_K^{[E:K]z}$ as required.
\end{proof}

\proofstep{Public induction theorem}
Let $F_3^+\supset F_2^+\supset F_1^+$ be totally real of even degrees
over $\Q$ with $F_3^+/F_1^+$ solvable Galois. Put $F_i=F_i^+ B$
for one imaginary quadratic field $B$ and denote complex conjugation
by $c$. Suppose $x$ is a finite place of $F_1$ split over $F_1^+$
with a unique prolongation to $F_3$. Suppose that
\begin{enumerate}
\item $\theta$ is a unitary Hecke character of $F_2$,
$\theta^c=\theta^{-1}$,
\item its components at infinity are $z^{p_\tau}\bar z^{-p_\tau}$
with distinct integers $p_\tau$ in embeddings extending one fixed
embedding of $B$, and

\item the stabilizer of $\theta_x\circ N_{(F_3)_x/(F_2)_x}$
in $\Gal(F_3/F_1)$ is exactly $\Gal(F_3/F_2)$.
\end{enumerate}
Then $(F_2/F_1,\theta)$ has a weak match. For comparison, a
stronger conclusion occurs in the non-Galois automorphic
induction theorem \cite[Thm.~13.6, pp.~34--35]{Sch}.
Here the term \emph{inert} for $x$ in this argument means one place
above $x$, allowing ramification, as in \cite[\S1.4, pp.~30--34]{Har}.
In particular the decomposition group at $x$ is the entire group.
For the induction in that reference regularity means distinctness
over \emph{each} embedding of the current base, as explained in
\cite[p.~34]{Har}.

Absolute distinctness suffices initially. In a
disjoint cyclic base extension each new embedding of the base has
the old fiber of extending embeddings, with the same distinct
weights. In the contained-field case it has a subset of the old
fiber. This distinction matters because a norm pullback can repeat
weights across different fibers.
The stabilizer condition makes the induced representation irreducible
there. On restriction to $W_{(F_3)_x}$ its distinct lines are
indexed by cosets of the stabilizer. Any invariant subspace must be a
sum of those lines and the group acts transitively on them.

Association in \cite[Def.~13.1, p.~33]{Sch} uses the normalized $\sigma$,
whose rule on a spherical quotient is the sum of the inducing characters
\cite[Thm.~12.1(i),(ii)]{Sch}; so the polynomial is \eqref{eq:bc}. That
induction theorem uses earlier local results (Theorem~13.5(ii) and the
descent on pp.~34--35), so we prove the needed weak assertion separately,
using Proposition~\ref{prop:multiple} with the extra splitting of the
rational prime in $B$.

\subsection{A proof of weak induction by cyclic descent}\label{sec:descent}

\sectionopening{In this subsection, we use cyclic descent to realize
induced characters at the unramified places. We compare this
construction with Proposition~\ref{prop:multiple}.}

For completeness we give another way to supply exactly the weak
matches used below. It dispenses with the hypotheses on the
auxiliary place $x$. The two global results used here are cyclic base change
and Galois attachment at good places. This also explains the role
of global Galois representations in distinguishing descents that
are locally indistinguishable after a cyclic extension.

\begin{proposition}\label{prop:cyc}
Let $D/F$ be a solvable Galois extension of CM fields obtained
from a totally real extension by adjoining a common imaginary
quadratic field. Let $F\subset L\subset D$ and let $\theta$ be a
unitary Hecke character of $L$ whose components at infinity are
$z^{p_\tau}\bar z^{-p_\tau}$, $p_\tau\in\Z$, distinct over each
embedding of $F$. There is a weak match over $F$ with the prescribed
direct sum of these characters at each complex place of $F$.
\end{proposition}

\begin{proof}
We use the following three results.

\emph{Cyclic transfer.} For a cyclic extension $F'/F$ of prime
degree $l$ we use Arthur and Clozel
\cite[Ch.~3, (1.1), Thms.~4.2(d),(e), 5.1, pp.~199,202,212--213]{AC}.
Here and throughout we use the correction by Arthur
\cite[\S8, Lemma~8.2 and its application, pp.~862--864]{ArStable}
to the approximation argument in \cite[Ch.~2, \S17, p.~196]{AC}.
The descent invoked at each step is for a prime degree.
An invariant unitary cuspidal representation upstairs has a
unitary cuspidal descent. If a unitary cuspidal representation
upstairs has $l$ distinct conjugates, the normalized product of
its conjugates descends to a unitary cuspidal representation
downstairs invariant under the order-$l$ twist for $F'/F$.
At good places the rule for lifting is the $f$-th power on roots
in \eqref{eq:bc}.

At a split infinite place the component of
the lift at each place above it is the downstairs component by
strong lifting. All infinite places here are complex and split.
In this setting Proposition~\ref{prop:lab-up} and
Corollary~\ref{cor:lab-free} below also give all these transfer
assertions from the noninvariant comparison of Labesse.
The characters of $\Gal(F'/F)$ give precisely the required twists
by global reciprocity \cite[Thm.~5.3, pp.~178--179]{CFT}.
We invert the arithmetic map there, so the value of the Hecke
character on a good uniformizer is its Galois value on geometric
Frobenius. The norm kernel is unchanged.

\emph{Weak attachment.} Fix a rational prime $\ell$ and an
abstract field isomorphism $\iota:\overline{\Q}_\ell\simeq\C$.
Such an isomorphism exists since both algebraically closed fields
have characteristic zero and cardinality the continuum. Each
has a transcendence basis of that cardinality, as an algebraic
extension of a field generated by an infinite set over $\Q$ has
cardinality at most the maximum of its size and $\aleph_0$.
Match bases and extend over algebraic closures. For a cusp form
$\pi$ of rank $n$ over a CM field with the stated kind of infinity
type, let $t=(n-1)/2$.

Apply Harris, Lan, Taylor and Thorne
\cite[Thm.~A, p.~1 and Cor.~7.14, p.~216]{HLTT} to
$\pi|\det|^t$. This gives a continuous semisimple $\ell$-adic
representation $r_\ell(\pi)$ of the absolute Galois group.
At rational primes away from $\ell$ where the field and the
representation are unramified its geometric Frobenius eigenvalues
transport under $\iota$ to the spherical roots of $\pi$. Indeed
the twist in that theorem is $(1-n)/2$, canceling $t$ exactly.
Only the spherical rule for the local correspondence is needed
in this statement. No conjugate self-duality assumption is required.

The \emph{proof} of that theorem is not independent of the local
correspondence. It passes through \cite[Prop.~1.2 and Cor.~1.3,
pp.~25--26]{HLTT}. The corollary only requires compatibility
at the specified primes. Its proof on p.~26 invokes, in
particular, \cite[Thm.~1.2 and proof, pp.~38--39]{BLGHT}
for the Galois representations of conjugate self-dual forms,
with local compatibility expressed through the local
correspondence. That construction uses the local
correspondence for supercuspidals. Hence Proposition~\ref{prop:cyc} in this form cannot
serve an independent derivation. The independent arguments below
use Proposition~\ref{prop:multiple} instead. Its good-place
input is Clozel's theorem with the corrected comparison of
\cite{CL,CLcorr,LabCM}.

Here is a direct check of the infinitesimal-character hypothesis
of that theorem. Locally the unitary induction of the given $n$
characters is irreducible and independent of order by U(0) and
Lemma~\ref{lem:swap}. The complexified Lie algebra at a complex
place has two $\mathfrak{gl}_n$ factors for $z,\bar z$. In either
factor order the exponents $a_i$ of that factor increasingly, using
respectively the lists $p_\tau$ or $-p_\tau$. Use the full algebraic dual
of the compact-finite module of the twisted normalized induction,
with $(X\lambda)(f)=-\lambda(d\pi_t(X)f)$ for the twisted action
$\pi_t$.

Point evaluation need not itself be compact-finite.
Evaluation at one is an upper triangular highest weight vector
for this factor of weight
\[
   \lambda_i=-a_i-t-\frac{n+1-2i}{2}=-a_i-(n-i).
\]
Indeed upper unipotents on the left act trivially there, the modulus
to the power $1/2$ contributes $(n+1-2i)/2$ in each factor, and the
dual negates the derivative. This weight is dominant integral,
since $\lambda_i-\lambda_{i+1}=a_{i+1}-a_i-1\ge0$.
The center acts there as on an algebraic highest weight vector
of weight $\lambda$. To verify this, reorder monomials using
$XY=YX+[X,Y]$ with lower generators first and upper ones last.

A central element has diagonal weight zero, so after discarding
terms ending in upper generators only a polynomial in diagonal
generators remains. Its value depends only on the highest weight.
Such an algebraic vector is the tensor of the first $i$ coordinate
wedges in powers $\lambda_i-\lambda_{i+1}$, $i<n$, times
$\det^{\lambda_n}$. Its cyclic finite-dimensional module admits an
irreducible quotient in which this generator survives.
The evaluation functional is nonzero and the center acts by scalars
on the irreducible induction, so this computation determines the
dual central character.

The two factors can be treated with different
orderings since the induction is unchanged. The centers generate the
center of the tensor product, as follows by expanding in linearly
independent coefficients in one factor and then the other. Taking
duals of the algebraic modules and the product over all embeddings
now gives exactly the infinitesimal character required for
$\pi|\det|^t$.

\emph{Comparison by Frobenius.} Two such semisimple Galois
representations with equal Frobenius lists almost everywhere
are isomorphic. Chebotarev \cite[Thm.~8.31]{Milne} applied to
every finite Galois quotient gives density of the union of the
good Frobenius conjugacy classes, also after inversion. Continuity
gives equality of traces everywhere. The trace argument of
Proposition~\ref{prop:const} works over $\overline\Q_\ell$.
Restriction to an open normal subgroup preserves semisimplicity.
In each irreducible module take a simple submodule for the subgroup.
Its finitely many translates are again simple for that subgroup
and span by irreducibility.

Apply weak attachment in rank one to $\theta$ and form
\[
    S=\Ind_{G_L}^{G_F} r_\ell(\theta)
\]
with $G_J=\Gal(\overline F/J)$ for intermediate fields $J$.
At a good place its Frobenius polynomial is that of
$V_w(L,\theta)$ under $\iota$. Indeed the Frobenius permutation
of the embeddings has one cycle of length $f$ for each place of
residue degree $f$, and the product on each cycle is the value
at the upstairs geometric Frobenius. This is the computation in
\eqref{eq:bc}.

At $G_D$ the summands of $S$ are distinct characters
indexed by embeddings $L\hookrightarrow D$ over $F$. In detail,
on a summand the values on good Frobenius elements correspond to
the Hecke character pulled back by the norm along that embedding.
Two such Hecke characters with the same values almost everywhere
would agree. Their quotient would be trivial away from finitely many
places, hence everywhere by weak approximation on $D^\times$ and
triviality on the diagonal.

But at a fixed embedding of $D$ the
infinity exponents for two different embeddings of $L$ are distinct.
Thus the Galois characters are distinct as asserted. In particular
$S$ is irreducible. A submodule for $G_D$ is a sum of distinct
lines and $G_F$ is transitive on them. The same proof applies to
a subgroup containing $G_D$ and acting transitively on this set
of embeddings.

We induct on $[D:F]$. For $L=F$ take $\theta$ itself. Otherwise
there exists $F'/F$ cyclic of prime degree in $D$ by solvability,
using a prime quotient of the nontrivial abelianization. All
intermediate fields are CM of the same form since the Galois action
comes from the totally real extension.

If $F'\subset L$, use induction to obtain $\pi'$ over $F'$.
Its $l$ conjugates are distinct. At a fixed complex place over $F$
their lists of exponents are disjoint nonempty subsets indexed by
different extensions to $F'$ of the chosen embedding of $F$.
Cyclic transfer gives a cuspidal $\pi$ over $F$ lifting to their
product and invariant under the cyclic twist. This has the required
infinity type by split lifting. At good split places the Frobenius
lists concatenate, giving the required weak match.

At a good
nonsplit place write $A$ for the roots of $\pi$ there and $B$ for
those of $\pi'$ upstairs. The multiset of $l$-th powers of $A$
is $l$ copies of $B$, since there is one place upstairs and all
conjugates have the same unramified polynomial there. The cyclic
twist multiplies $A$ by a primitive $l$-th root of unity. Hence for
each root in $B$ all its $l$-th roots occur in $A$ with the
multiplicity of that root in $B$. This is precisely the induction
polynomial by \eqref{eq:bc} applied in stages.

If $F'\not\subset L$, put $L'=LF'$. Since $F'/F$ is Galois of
prime degree, the image of $G_L$ in $\Gal(F'/F)$ is nontrivial
and therefore full. In particular $L\otimes_F F'=L'$ and the
$G_{F'}$-action on the embeddings of $L$ over $F$ is transitive.
The character $\theta'=\theta\circ N_{L'/L}$ has distinct exponents
over each embedding of $F'$ because the embedding fibers are
unchanged. Induction gives a cuspidal $\pi'$ over $F'$.

It is invariant under $\Gal(F'/F)$ by equality of the good
polynomials and cuspidal strong multiplicity one
\cite[Thm.~4.4, p.~809]{JS}, with both parabolics the full group.
This application is independent of Section~\ref{sec:strong}.
Indeed $L'/F'$ and $\theta'$ are carried to themselves by the
automorphisms fixing $L$. Cyclic transfer gives a cuspidal
descent $\pi$ of the desired infinity type. It supplies no choice
of one distinguished descent yet.

Attach $r_\ell(\pi)$. Its restriction to $G_{F'}$ has the same
good Frobenius lists as $S|_{G_{F'}}$. For the former this is
the power rule for cyclic lifting. For the latter, transitivity
identifies the restriction with the induction from $G_{L'}$ of
$r_\ell(\theta)|_{G_{L'}}$, whose good Frobenius values correspond
to $\theta'$ by the norm rule. The comparison above gives an
isomorphism of these restrictions, which are irreducible by the
distinct-line calculation. Consequently
$\operatorname{Hom}_{G_{F'}}(r_\ell(\pi),S)$ is one-dimensional.

Acting on this line by $T\mapsto S(g)T r_\ell(\pi)(g)^{-1}$
gives a character $\eta$ of $\Gal(F'/F)$ and
$S\simeq r_\ell(\pi)\otimes\eta$. Twist $\pi$ by the finite-order
Hecke character corresponding to $\iota\eta$ through geometric
reciprocity. It is trivial at every complex place. Its values at
good uniformizers correct exactly the remaining scalar on each
Frobenius list. The resulting representation is the required weak
match. This completes the induction.
\end{proof}

This proof uses no comparison of a supercuspidal pair at a bad
place. It is relative to the stated public cyclic and Galois
theorems. In particular it does not assert that the geometric proof
of weak Galois attachment has been reconstructed here. With
Proposition~\ref{prop:cyc} the second place $x$ and its character
in Lemma~\ref{lem:globalize} may be omitted. They have been included
to verify the more restrictive formulation of induction as well.

\subsection{Descent from a multiple of the Frobenius data}
\label{sec:multiple}

\sectionopening{In this subsection, we remove a common multiplicity
from the Frobenius polynomials by descending through a cyclic tower.
The result supplies the global representations for
Lemma~\ref{lem:globalize}.}

There is a way to avoid the general attachment theorem in
Proposition~\ref{prop:cyc} for every test in the simultaneous
construction. Clozel's 1991 theorem gives the roots of a regular conjugate
self-dual cusp form up to an unspecified positive multiplicity; one good
Frobenius resolves this in a cyclic descent, with no comparison of Galois
actions at a supercuspidal place. The second place and the conjugate
self-dual twist follow Harris
\cite[Lemma~1.6, pp.~11--12]{Har96} and
\cite[\S1.4, pp.~30--35]{Har}. We treat an arbitrary solvable
normal closure, keeping the multiplicity throughout.

\begin{proposition}\label{prop:multiple}
Use the hypotheses of Proposition~\ref{prop:cyc}. Write
$F=F^+ B$ with $F^+$ totally real of even degree over $\Q$ and
$B$ imaginary quadratic. Suppose also that
$\theta^c=\theta^{-1}$ and there is a finite place $x$ of $F$
above a rational prime split in $B$, with a unique prolongation
to $D$, such that
\[
  \operatorname{Stab}_{\Gal(D/F)}(\theta_x\circ N_{D_x/L_x})
   =\Gal(D/L).
\]
The conclusion of Proposition~\ref{prop:cyc} holds with
$\pi_x$ supercuspidal, using the good-place attachment of
\cite[Thms.~5.3, 5.7]{Clo} for conjugate self-dual cuspidal
representations, class field theory, cyclic transfer
and the automorphic classification and factor results specified
below.
\end{proposition}

\begin{proof}
We first describe the two Galois theorems and the argument for
multiplicities. For a second proof of the good-place attachment
itself, see Lemma~\ref{lem:point-good}.

\proofstep{Rank one}
For any CM field $J$ and algebraic Hecke character $\rho$ of $J$
there is a continuous character $r_\ell(\rho)$ of $G_J$ with the
prescribed good geometric Frobenius values. Use the isomorphism
$\iota$ in Proposition~\ref{prop:cyc}. Write
$\rho_\infty(y)=\prod_\tau \tau(y)^{m_\tau}$ on $J^\times$,
with all complex embeddings in the product. For a finite idèle
$y$ put
\[
   \iota^{-1}\big(\rho_f(y)\big)
   \prod_{\tau:J\hookrightarrow\C}
      (\iota^{-1}\tau)(y_{w(\tau)})^{m_\tau},
\]
where $w(\tau)$ is the place over $\ell$ given by the indicated
embedding, extended continuously to that completion. This is
trivial on $J^\times$.

It is continuous since $\rho_f$ has open
kernel on the finite units. Indeed a sufficiently small open
subgroup maps inside a neighborhood of $1$ in $\C^\times$
containing no nontrivial subgroup. The image lies in a finite
extension of $\Q_\ell$, generated by the finitely many conjugate
completions, values on finite units and values on a finite set of
ideal class representatives. Finiteness of the ideal class group
also shows that the image is compact, as it is a finite union of
translates of the image of the finite units.

Reducing this compact
group of units modulo successive powers of the maximal ideal
gives finite continuous quotients. Global reciprocity and existence
\cite[Ch.~V, Thms.~5.3, 5.5, pp.~178--180]{CFT} give compatible
characters of $G_J$ at each level, using inverse arithmetic
reciprocity. Taking the inverse limit proves the claim. At good
places away from $\ell$ the correction product is one on a local
uniformizer.

Form $S=\Ind_{G_L}^{G_F} r_\ell(\theta)$. As in the elementary
Frobenius calculation of Proposition~\ref{prop:cyc}, its restriction
to $G_D$ is a sum of distinct lines $\omega_i$ indexed by
$i:L\hookrightarrow D$ over $F$. At a fixed embedding of $D$
their infinity exponents $p_i$ are distinct. More precisely, the
Hecke characters belonging to the lines by the good-prime rule
have those exponents. For any integers $b_i$,
\begin{equation}\label{eq:infinite-image}
 \sum_i b_i p_i\ne0 \quad\Longrightarrow\quad
     \prod_i\omega_i^{b_i}\ \text{has infinite image}.
\end{equation}
Otherwise a positive power would give a Hecke character trivial at
all good places and thus everywhere by weak approximation, which
contradicts the exponent.

\proofstep{A conjugate self-dual twist}
Suppose a unitary cuspidal automorphic representation $\pi$ of rank $n$ has the required
complex components, is supercuspidal at $x$, and satisfies
\[
 \pi^\vee\simeq\pi^c\otimes(\eta_0\circ N_{F/F^+})
\]
for a finite-order Hecke character $\eta_0$ trivial at infinity.
Put $t=(n-1)/2$. We claim, for $n=1$ and for $n\ge3$, that there is
an integer $a>0$ and a continuous semisimple representation $R$ of
$G_F$ with
\begin{equation}\label{eq:multi-roots}
 \iota\det(1-R(\Frob_w)T)=
     \prod_{j=1}^n(1-\alpha_{wj}T)^a
\end{equation}
at all good places, with $\alpha_{wj}$ the spherical roots of $\pi$.
We may take $a=1$ in rank one by the preceding construction.

Let $\delta$ be the quadratic Hecke character of $F^+$ associated
to $F/F^+$. At real places it is the sign, since the norms from
$\C$ form $\R_{>0}$. We construct a unitary character $\lambda$
of the idèle classes of $F$ restricting to
$\eta_0\delta^{n-1}$ on $\A_{F^+}^\times$ and with components
$(z/|z|_{\rm usual})^{n-1}$ at infinity, using the embeddings
extending a fixed embedding of $B$. The two prescriptions agree
at infinity over $F^+$.

To see that they extend, take a conjugation-stable open subgroup
$U$ of the finite units of $F$ small enough to contain no
nonidentity root of unity of $F$, with $U\cap\A_{F^+,f}^\times$
in the kernel of the finite part of $\eta_0\delta^{n-1}$. On
$U$ prescribe the trivial character. If $y\in\A_{F^+,f}^\times$
is of the form $bu$ with $b\in F^\times$ and $u\in U$, then
$b/b^c=u^c/u$ is a global unit with all complex absolute values
one, hence a root of unity \cite[Prop.~5.12, proof]{Milne}.
Thus $b=b^c$ and $u$ lies in the indicated intersection.

It
follows that the two prescriptions together with triviality on
$F^\times U$ respect all relations. Indeed, for such a relation
the finite part of the real idèle agrees modulo $U$ with
a real principal element, and its infinite contribution cancels
by the character law over $F^+$. The subgroup so obtained is
open of finite index by finiteness of the ideal class group.
Extend its character by successively adjoining coset generators
and taking roots in the circle.

Now $\lambda\lambda^c=\eta_0\circ N_{F/F^+}$, so
$\Pi=\pi\otimes\lambda$ is conjugate self-dual. It is still
supercuspidal at $x$ and by conjugate self-duality at $x^c$.
The two components are square-integrable modulo center by
unitarity. The complex exponents of $\Pi$ after multiplying by
$|\det|^{-t}$ are
\[
      (p_i,-p_i-(n-1)).
\]
They are integral and separately distinct, exactly the convention
of \cite[(3.1)--(3.2), p.~106 and \S5.3, pp.~142--144]{Clo}.

\proofstep{The good-place theorem}
Use \cite[Def.~5.2, Thms.~5.3, 5.7, pp.~131--132,142--144]{Clo}.
For the CM type consisting of the embeddings above one embedding
of $B$ the partial traces are the traces to $B$ in that embedding.
Their field is exactly $B$, since on $B$ this trace is
multiplication by $[F:B]$. Thus the reflex field of the
CM type is $R=B$ in the notation of that source. The reflex
field of the full datum in Definition~5.2 is $E=FR=F$,
identifying $F$ with its image at the distinguished embedding.

The Galois group in Theorem~5.7 is consequently $G_F$.
The single split discrete-series place suffices
because $[F^+:\Q]$ is even. Use a coefficient place determined
by $\iota^{-1}$ on the field of coefficients. By (5.2)--(5.3)
there, geometric Frobenius has normalized matrix
$q_w^{-t}t_{\Pi,w}$ in the notation $r^T$ of that paper. The
additional factor in the trace for the $m$-th power is
$q_w^{m(n-1)}$. Consequently the trace is
\[
        a\sum_{j=1}^n
       \big(q_w^t\lambda_w(\varpi_w)\alpha_{wj}\big)^m,
       \qquad m\ge0,\qquad a\in\Z_{>0}.
\]
The character $\lambda|\cdot|_F^{-t}$ is algebraic, with exponents
$(0,1-n)$. Tensor by the inverse of its rank-one representation.
This removes the whole multiplier inside the power. The term
$m=0$ gives dimension $an$, and the Newton identities now give
\eqref{eq:multi-roots} after semisimplification.

There is a correction to the trace comparison underlying this
theorem. For the descent in \cite[Prop.~4.11, (4.17)--(4.21),
pp.~129--130]{Clo} use the identity for associated functions with
constant $1$ in \cite[Thm.~A.3.1(b) and remark, pp.~126--127]{CL}.
The unitary group comes from a division algebra at the specified
split place by \cite[Prop.~2.3 and \S3.1, pp.~105--106]{Clo}.
The archimedean Lefschetz function is associated to a positive
multiple of the Euler--Poincar\'e function by
\cite[Cor.~A.1.2, p.~123]{CL}, with the corrected
singular orbital integrals of \cite[\S\S4--5,
Thm.~5.1]{CLcorr}.

In the measures of \cite[Thm.~5.1(iii)--(iv), pp.~113--114]{CLcorr},
for a matching norm $\gamma$ and a discrete series centralizer
$I_\delta$ the twisted stable integral in rank $n$ is
\[
 SO_\delta(\phi_{V\boxtimes V})
    =e(\overline I_\delta)\,2^n\tr V(\gamma).
\]
It vanishes for a centralizer without discrete series.
The same sign occurs on the matching side. Put $d=[F^+:\Q]$
and let $b$ be the cardinality of the discrete series packet
of the chosen inner form at infinity. By
\cite[Lemmas~4.4 and 4.6, pp.~31--32]{LabCM}, division by
$2^{nd}$ on the twisted side and by $b$ on the ordinary
side gives the same stable transfer to the quasi-split form.
Thus the multiplier of the ordinary function is $2^{nd}/b$.

\proofstep{Algebraic coefficients}\phantomsection\label{step:coeff-multiplier}
For a
finite-dimensional algebraic coefficient module $V$ multiply
the ordinary function at $h$ by $\tr V(h)$. In the two factors
of the complexification of the restriction of scalars, choose
coordinates in which the involution interchanges the factors.
Multiply the twisted function at $(g_1,g_2)$ by
\[
 \tr\big((V(g_1)\otimes V(g_2))\,\mathrm{swap}\big)
       =\tr V(g_1g_2).
\]
The equality follows by taking matrix entries on a tensor basis.
On each matching pair the two multipliers agree, since $g_1g_2$
represents the norm up to conjugacy over the algebraic closure.

They are constant on the corresponding stable classes. Hence
they preserve association and the vanishing of the other weighted
orbital integrals. The geometric comparison in the proof on
p.~127 of \cite{CL} applies unchanged, with the same scalar.
On the spectral side the defining identities on p.~120 of
\cite{CL}, applied to the tensor products with $V$ and with
$V\otimes V$ carrying the interchange, give exactly the
cohomology with those coefficients. This multiplication argument
also applies to the dual coefficient module when that convention
is used.

Selection of the spherical Hecke character in
\cite[pp.~129--130]{Clo} only requires a nonzero scalar. For the cohomological statement
with coefficients and the good-prime formulation see also
\cite[(1.2.6), (1.3.1)--(1.3.5), pp.~27--29]{Har}.
One can alternatively invoke \cite[Cor.~13.2, p.~33]{Sch} directly
on $\pi$ twisted by a character with the same restriction construction
using $\eta_0$ in place of $\eta_0\delta^{n-1}$ and trivial infinity
type. This twist is finite order, since it is trivial on $U$ and at
infinity. The resulting cuspidal representation is conjugate self-dual, still
square-integrable at $x$, and regular $L$-algebraic by the
infinitesimal-character computation of Proposition~\ref{prop:cyc}.

In this formulation $\sigma$ on a spherical quotient already gives
the unshifted roots by \cite[Thm.~12.1(i),(ii)]{Sch}. Undoing the
finite twist gives \eqref{eq:multi-roots}. Here we use the
statement of the corollary. In the direct cohomological argument
below we descend the dual representation, so the effective
cohomology with the character twist gives the required positive
power of the residue cardinality without dualizing that cohomology.
The use of the corollary here requires
neither the bijection in Theorem~12.3 nor the induction theorem
in Section~13 of that paper. The proof of Proposition~\ref{prop:multiple}
from Clozel does not need this alternative.
Section~\ref{sec:comparison-cyclic} describes the uses of
Scholze's geometry for termination and for the construction
by unaveraged traces.

\proofstep{A single cyclic twist}
Let $F'/F$ be cyclic of prime degree $l$ inside $D$, with
$F'\not\subset L$. Suppose the restriction of $R$ to $G_{F'}$
is $a$ copies of $S|_{G_{F'}}$. This last representation is
irreducible by transitivity on the distinct lines. The space
$\operatorname{Hom}_{G_{F'}}(S,R)$ has dimension $a$. The action
$T\mapsto R(g)TS(g)^{-1}$ factors through $\Gal(F'/F)$.
Evaluation from the tensor product of $S$ and the Hom space
to $R$ is an isomorphism, as one sees on restriction to $G_{F'}$
by Schur's lemma. Thus
\[
           R=\bigoplus_\xi (S\otimes\xi)^{\oplus m_\xi},
       \qquad \sum_\xi m_\xi=a,\qquad m_\xi\ge0,
\]
where $\xi$ ranges over the characters of $\Gal(F'/F)$.

Choose $i$ with $p_i$ maximal. Its stabilizer in $G_F$ is a
conjugate of $G_L$, hence maps onto $\Gal(F'/F)$. Choose $g$
in this stabilizer mapping to a generator. Write $c_i$ for the
scalar on line $i$. For $h\in G_D$ the eigenvalue on that line
of $S(gh)$ is $\beta=c_i\omega_i(h)$. On any other cycle $C$
of the permutation by $g$, of length $d$, the characteristic
polynomial is
\[
              X^d-c_C\prod_{j\in C}\omega_j(h)
\]
with $c_C$ the nonzero product of transition scalars for $S(g)$.

A collision with $\zeta\beta$, $\zeta^l=1$, would prescribe a
single value of $\omega_i^d/\prod_{j\in C}\omega_j$ on $h$.
This character has infinite image by \eqref{eq:infinite-image}
since $d p_i>\sum_{j\in C}p_j$. Each fiber is closed with empty
interior, since an open kernel in a compact group has finite
index. Avoid the finitely many fibers. The avoidance conditions
define a nonempty open subset of $gG_D$. Chebotarev as used
above gives a representative of a good geometric Frobenius class
in this subset.

At this prime $\beta$ occurs once, and no other eigenvalue in
$S$ is an $l$-th root of unity times $\beta$. Consequently
$\xi(g)\beta$ has multiplicity exactly $m_\xi$ in $R$. By
\eqref{eq:multi-roots} every such multiplicity is divisible by $a$.
There is just one nonzero $m_\xi$, equal to $a$. In particular
twisting $\pi$ by the character attached to $\xi^{-1}$ corrects
all good polynomials at once. Here the inverse occurs because
the Hom space was taken from $S$ to $R$. The implication from
$a$ identical copies to a single polynomial is valid with
multiplicities, by dividing the root counts by $a$.

\proofstep{Induction with control at the second place}
Proceed as in the last two cases of Proposition~\ref{prop:cyc},
retaining only its cyclic transfer and elementary arguments.
The base $L=F$ is rank one. In the induction choose $F'/F$ as
there, with one restriction: if $[L:F]=2$, take $F'=L$. This is
allowed, since $L/F$ is then cyclic of prime degree inside $D$.
Hence the case $F'\not\subset L$ below, the only place where the
good-place theorem of \cite{Clo} is applied, occurs only with
$n=[L:F]\ge3$.

This matters because \S5 of \cite{Clo} assumes
$n>2$ in the computation of the reflex field
\cite[p.~101 and \S5.2, p.~134]{Clo}. Put $L'=LF'$ and $\theta'=\theta\circ N_{L'/L}$. The new
real base has even degree, $x$ is still unique over the chosen
place of $F$, and the equality of stabilizers restricts to
$\Gal(D/F')$ by transitivity of norms. The conjugation and
regularity hypotheses persist. Thus induction gives a cuspidal representation
$\pi'$ over $F'$ with $\pi'_x$ supercuspidal. Every weak match
here is conjugate self-dual by the good polynomials and cuspidal
strong multiplicity one \cite[Thm.~4.4, p.~809]{JS}.

If $F'\subset L$, the calculation with the cyclic self-twist
already gives the desired good roots and infinite types. We must
show that the $l$ conjugates of $\pi'_x$ are pairwise distinct.
Lift the $l$ global conjugates by strong cyclic lifting along one
fixed tower of prime steps from $F'$ to $D$. This is possible by
solvability, lifting unitary isobaric sums constituent by constituent.
The power rule shows at good places that these lifts are the sums
of the Hecke characters of $D$ attached to the $l$ respective
fibers of embeddings $L\hookrightarrow D$ over the embeddings
of $F'$ over $F$.

Indeed at $G_D$ the induced representation
splits into precisely these lines, with the fibers permuted
by conjugation. The identification holds globally by unitary
isobaric multiplicity one, which follows from the unshifted
cuspidal product argument of Section~\ref{sec:strong} using the
generic Rankin--Selberg theorem alone. At $x$ the resulting
lists are disjoint by the exact stabilizer. Equal starting
components would give equal local lifts along the fixed tower,
a contradiction.

By strong lifting the lift of $\pi_x$ is the
product of this single orbit of distinct unitary
supercuspidals. In both cases of the induction one can use
the separate local proof of Lemma~\ref{lem:point-orbit}, part~2,
from \cite[Ch.~1, Thm.~6.2 and Lemma~6.10]{AC}. Thus
$\pi_x$ itself is a product of unitary supercuspidals.
Alternatively use the segment construction in
Theorem~\ref{th:lab-local}. Every segment upstairs
has length one and unitary center, so the same is
true downstairs since each original segment gives
at least one segment of unchanged length and
real exponent.
Each factor gives a nonempty invariant submultiset
upstairs, so transitivity and multiplicity one force
there to be just one factor. Thus $\pi_x$ is supercuspidal.
The alternative through Theorem~\ref{th:lab-local} uses
the global comparison and functional equations.

If $F'\not\subset L$, choose any cyclic descent $\pi$ of $\pi'$.
Its component at $x$ has singleton support by the same argument,
since the lift already has singleton support. The representations
$\pi^\vee$ and $\pi^c$ lift to the same cuspidal representation by the power rule
and strong multiplicity one. By \cite[Ch.~3, Thm.~4.2(d),
p.~202]{AC}, or by the uniqueness of descent in
Proposition~\ref{prop:lab-up}, they differ by
a character of $\Gal(F'/F)$. This
group identifies by restriction with the Galois group of the
corresponding totally real extension.

Hence the character is
$\eta_0\circ N_{F/F^+}$ as above by the norm--restriction
diagram \cite[Ch.~V, proof of Prop.~5.2, p.~178]{CFT}.
Indeed $F'/F^+$ is the compositum of the cyclic totally real
extension and the quadratic extension $F/F^+$, hence abelian.
The character $\eta_0$ is trivial at the real places downstairs
since they split in the totally real extension.

We now have \eqref{eq:multi-roots}. On restriction to $G_{F'}$
its Frobenius lists are $a$ copies of those of $S|_{G_{F'}}$
by the good-prime power rule and the match for $\pi'$. The
semisimplification and density argument in
Proposition~\ref{prop:cyc} gives exactly the restriction used in
the single-twist argument. The correcting twist preserves
supercuspidality and has trivial complex components. This finishes
the induction.
\end{proof}

\subsection{One ground field for a finite list}

\sectionopening{In this subsection, we realize finitely many local
characters over a common number field. The prescribed completions
allow the pairwise comparisons of Lemma~\ref{lem:common}.}

\begin{lemma}\label{lem:globalize}
Given finitely many pairs $(E,\chi)$ of finite extensions $E/K$
and smooth characters of $E^\times$, there exist one number field
$F$ and one place $v$ identified with $K$, and for each pair
an extension $L/F$, unitary $\theta$ and weak match as above, with
one place over $v$, $L_v=E$, and
\[
 V_v(L,\theta)\otimes\nu^z\simeq
      \Ind_{W_E}^{W_K}(\chi\circ a_E)
 \quad\text{for some }z\in\C .
\]
Here $L_v$ denotes the single completion above $v$.
\end{lemma}
\begin{proof}
Take $M/K$ a finite Galois extension containing all the chosen
$E$. Its group $G$ is solvable by the higher ramification filtration
\cite[Cor.~7.59]{Milne} since the residue field is finite.
Write $D=|G|$, $d=[K:\Q_p]$.

Choose a totally real field $T_0$ of degree $d$ with a completion
$K$. By weak approximation on coefficients \cite[Thm.~7.20]{Milne}
choose a monic rational polynomial of degree $d$ close to the minimal
polynomial of an integral generator of $K$ at $p$ and to one with
distinct real roots at infinity. The first condition suffices
for irreducibility and the prescribed completion by
\cite[Prop.~7.61]{Milne}. The second preserves total reality by sign
changes on disjoint intervals.

Take $T=T_0(\sqrt a)$ with $a$ totally
positive, sufficiently close to $1$ at the chosen place and of
valuation one at a different finite place, again by weak approximation.
Squares contain a neighborhood of $1$ even above $2$. Indeed for
$v(t)>2v(2)$ one solves $2y+y^2=t$ by iterating
$y\mapsto(t-y^2)/2$ on $v(y)\ge v(2)+1$, where distances contract
by at least $|\varpi|$. Hence $T$ is totally real of degree $2d$
and has two places giving $K$.

Choose a monic polynomial of degree $D$ over $T$ with splitting
field $F_3^+$, split with simple roots at every real place, and
close at both chosen places to the minimal polynomial of an integral
generator of $M/K$. By the same approximation and normality of $M$,
the two local splitting fields are $M$ and the actions on the roots
are regular. We can impose full symmetric group over $T$. For $D\ge3$
prescribe squarefree reductions of types
\[
 (D),\qquad(D-1,1),\qquad(2,1^{D-2})
\]
at three further places with large residue fields.

The irreducible
factors come from generators of the corresponding finite fields.
For $D=2$ the first type suffices, and for $D=1$ take $F_3^+=T$.
To apply the integral version of Dedekind's theorem clear denominators
by $b^D f(X/b)$ with $b$ integral and a unit at the selected finite
places. Use the Chinese remainder theorem to impose sufficiently
high valuations at the denominator primes. This only rescales the
roots. Dedekind's theorem and the permutation criterion
\cite[Thm.~8.23, Lemma~8.26]{Milne} give $S_D$.

The two embeddings $G\to S_D$ are conjugate by a single permutation.
Choose a base root in each regular set and match its translates
by the same $g\in G$. This permutation is realized globally.
Conjugate the second choice of place and identification accordingly.
Now put
\[
 F_1^+=(F_3^+)^G,\qquad F_2^+=(F_3^+)^H,\qquad H=\Gal(M/E).
\]
The decomposition groups over $T$ at the two places upstairs are
both $G$. Over $F_1^+$ they are still $G$, and over $F_2^+$ they are
$H$. Thus the indicated completions of the three fields are $K,E,M$.

Indeed for $J\subset G$ the image of the fixed field lies in
$M^{J}$, and the local degree upstairs is at most the global degree
$|J|$, forcing equality. In both cases the local degrees exhaust the
global degrees over $F_1^+$, so prolongations are unique. The three
degrees over $\Q$ are even since all fields contain $T$.

Adjoin an imaginary quadratic field $B$ split at $p$, taking the
square root of a negative rational sufficiently close to $1$ at $p$.
The totally real fields are disjoint from $B$ and both chosen places
split without changing completions.
Set $F=F_1$, $L=F_2$. Denote the selected places of $F$ by $v,x$
and use the same notation for their unique extensions to $L,F_3$.

\proofstep{The auxiliary character}
Choose integral $\lambda$ generating $E/K$, and take a character
$\psi_*$ of $K$ of conductor zero. On the units of $E$ at $x$
prescribe, for $r$ large,
\[
  1+\varpi_K^r y\longmapsto
        \psi_*\big(\varpi_K^{-r}\Tr_{E/K}(\lambda y)\big),
        \qquad y\in\OO_E .
\]
This is multiplicative by the integrality of traces, is trivial on
$1+\varpi_K^{2r}\OO_E$ and extends to the finite quotient of the units
by this subgroup. On $1+\varpi_K^r z$ for $z\in\OO_M$ the norm pullback
has phase $\psi_*(\varpi_K^{-r}\Tr_{M/K}(\lambda z))$ since the norm
is $1+\varpi_K^r\Tr_{M/E}z$ modulo $\varpi_K^{2r}\OO_E$.

For $g\notin H$, $\Tr_{M/K}((g\lambda-\lambda)\OO_M)$ is a
nonzero ideal of $\OO_K$ by nondegeneracy of trace. For all large
$r$ its dilation by $\varpi_K^{-r}$ escapes the kernel of $\psi_*$,
simultaneously for the finite set of such $g$. This distinguishes all
the required conjugates. $H$ fixes the norm pullback, so the
stabilizer is exact, independently of the value on a uniformizer.

\proofstep{The global character}
Represent the complex places by the embeddings $\tau$ extending
one fixed embedding $B\hookrightarrow\C$.
Choose distinct positive multiples $k_\tau$ of $2|\mu(L)|$ at the
infinite places of $L$, where $\mu(L)$ is the group of roots of unity.
The character $\prod_\tau(z_\tau/|z_\tau|_{\rm usual})^{k_\tau}$
is trivial on the diagonal global units. Indeed for a unit $u$,
$u/u^c$ is an algebraic unit with every conjugate of absolute value
one and hence a root of unity \cite[Prop.~5.12, proof]{Milne}.

Consequently the indicated character extends by triviality on all
finite local units and on $L^\times$ to their product with the
infinite idèles. Extend it to a unitary character of the idèles
by taking roots in the circle, since the remaining quotient is
the finite ideal class group. The extension is continuous on an
open subgroup and hence everywhere.

By Lemma~\ref{lem:char} over $L$, multiply this character by a finite-order
Hecke character with unit components $\chi|_{\OO_E^\times}$ at $v$, the
auxiliary character at $x$ (both extended trivially on uniformizers; finite
image by compactness), and trivial at $v^c,x^c$. For the result $\kappa$ put
$\theta=\kappa/\kappa^c$: then $\theta^c=\theta^{-1}$, $p_\tau=k_\tau$, and
the two unit restrictions are unchanged, which meets all induction
hypotheses. Proposition~\ref{prop:multiple} now supplies
each weak match, with a supercuspidal component at $x$. Finally $\chi/\theta_v$ is unramified, hence
$|\cdot|_E^z$ for some $z$. Lemma~\ref{lem:art} and the projection
formula give the displayed isomorphism.
\end{proof}

\subsection{Comparing products with ramification at new places}

\sectionopening{In this subsection, we compare the functional
equations for the representations obtained in Lemma~\ref{lem:globalize}.
We allow additional ramification of the twisting character outside the
prescribed places.}

\begin{lemma}\label{lem:common}
Take a finite list of weak matches over the same $F$, including
the trivial pair over $F$ itself, and fix a finite $v$ with
$F_v=K$. For each match pair the supercuspidal support of $\Pi_v$
with $V_v$. These pairs generate a collection as in
Theorem~\ref{th:recognition} for $\psi=\psi_v^0$, the trace
character of \eqref{eq:psi}. In fact every constant in
\eqref{eq:compare} is one. The normalization requires
just one sufficiently ramified auxiliary twist for the list.
\end{lemma}

\begin{proof}
Adjoin duals to the list by complex conjugation of the unitary
cuspidal summands and inversion of the characters. Fix two entries
$\Pi,\Pi'$. For a finite-order Hecke character $\xi$ of $F$ trivial
at infinity take the product over all ordered cuspidal pairs from
$(\Pi\otimes\xi,\Pi')$, where $\xi$ acts through the determinant.
On the other side take the product over all pairs of field entries
$(L,\theta),(L',\theta')$, counted with multiplicity. Below
\eqref{eq:mackey} is written for one pair of fields.

Sum that formula
over all pairs, and let $C$ in products run over this entire list.
On the automorphic side local supports add by irreducibility of
normalized products of unitary representations. Outside the exceptional
set the two full lists of roots agree with their respective Frobenius
lists, so tensoring multiplies all roots with the right multiplicities.

Write $L\otimes_F L'=\prod C$ as a product of fields with the two
structural embeddings understood. Over each $C$ use the Hecke
character
\[
 \eta_C=(\theta\circ N_{C/L})(\theta'\circ N_{C/L'})
                        (\xi\circ N_{C/F}).
\]
Indeed the tensor algebra is a product of fields by factoring a
separable primitive polynomial over $L'$. At any finite $w$ put
$k=F_w$ for the duration of this proof. We claim
\begin{equation}\label{eq:mackey}
 V_w(L,\theta)\otimes V_w(L',\theta')\otimes(\xi_w\circ a_k)
 \simeq\bigoplus_C\ \bigoplus_{z\mid w}
       \Ind_{W_{C_z}}^{W_k}(\eta_{C,z}\circ a_{C_z}).
\end{equation}
To see it, index the coset lines of each sum of inductions by the
embeddings of the respective algebra over $k$ into $\bar k$.

Pairs
of embeddings are embeddings of a field factor of the tensor product.
After completing, these factors are the $C_z$ by
\cite[Prop.~8.2]{Milne}. Each gives one orbit, since the dense
$W_k$ has the same orbits as $G_k$ on finite sets of embeddings.
For a chosen embedding the stabilizer is $W_{C_z}$. On its tensor
line the characters restrict via the corresponding norms by
Lemma~\ref{lem:art}. The sum over that orbit is induced from the
line by translating a basis. This proves \eqref{eq:mackey}.

For a finite extension $E/k$, character $\eta$ of $E^\times$ and
$\psi=\psi_w^0$, set $\psi_E=\psi\circ\Tr_{E/k}$. Proposition~\ref{prop:ramind} applied to the line and its
dual gives, with reciprocity implicit,
\begin{equation}\label{eq:lambda}
 L_k(s,\Ind\eta)=L_E(s,\eta),\qquad
 \gamma_k(s,\Ind\eta,\psi)
 =\lambda_{E/k}(\psi)\,\gamma_E(s,\eta,\psi_E) .
\end{equation}
In particular the multiplier is independent of both the character
and $s$.

Let $S$ contain $v$ and all finite places with ramification in
the fixed fields, fixed representations or characters, nonzero
$b_w$, or a failure of either weak match. Crucially $S$ is fixed
\emph{before} varying $\xi$. Outside $S$ the two spherical
representations are generic. Their inducing lists consist of the
unramified characters prescribed by the two Frobenius lists.
Twisting the first list by $\xi_w$ still gives the corresponding
Langlands quotient, since the twist is unitary.

The product formulas
for the quotient of singleton segments
\cite[\S2.8, p.~596]{Hen} give $L$, its dual and $\eps$ as
products of the pair factors of the lines. Those agree with the
line factors of the tensor in \eqref{eq:mackey}, by the character
calculation. Hence \eqref{eq:lambda} gives equality of all three
factors with the product for $\eta_C$ even where $\xi_w$ has become
ramified.

Here $\psi_E$ is the trace character for $E$, and $b=0$
is preserved under unramified extension since the residue trace
is surjective and integral traces are integral. In particular
$\lambda_{E/k}(\psi)=1$ here. The induction of the trivial line is
the sum of unramified characters with the successive roots of unity
as Frobenius eigenvalues. Every such line and the upstairs trivial
line have epsilon factor one by Proposition~\ref{prop:tate}.

Use the global cuspidal functional equation
\cite[Thm.~2.1, pp.~9--11]{Cog} with the sign conversion checked
at the end of Section~\ref{sec:completed}, which uses no local
correspondence, and the product of the Hecke functional
equations \cite[Thm.~5.22, pp.~38--39]{Poonen} over the fields $C$.
The latter source \cite[pp.~15--16, Def.~4.7]{Poonen} reverses our standard additive characters at
\emph{all} places. The central-character and absolute-value products
for $-1$ are one. Only the global theorems for the actual generic
factors and lines are used here.

For clarity, write $T$ for $S$
together with infinity, $L^T$ for the outside product and
$\eps^T$ for the outside product of constants. Each functional
equation gives
\[
   \prod_{w\in T}\gamma_w(s)=
        \frac{L^T(s)}{\eps^T(s)\,L^{T,\vee}(1-s)} .
\]
On the Hecke side this notation groups all places over $w$.
The outside $L$-products agree first in a right half-plane and
then by continuation, likewise the dual products. The outside
epsilon products are finite and agree by the preceding calculation.

Thus division and \eqref{eq:lambda} give \eqref{eq:sep} with
$R_w$ the ratio of the automorphic gamma to the gamma of the
left side of \eqref{eq:mackey}. Explicitly the remaining product is
\[
 H(s)=\frac{\prod_{w\mid\infty}\gamma_{\rm Hecke,w}(s)}
            {\prod_{w\mid\infty}\gamma_{\rm aut,w}(s)}
       \prod_{w\in S}\ \prod_{C,z\mid w}
             \lambda_{C_z/F_w}(\psi_w^0)^{-1}.
\]
It is independent of $\xi$ since $\xi_\infty=1$. At $S$ we may take supercuspidal supports
for the automorphic gammas by \cite[\S\S2.6,2.8]{Hen}.
The finite-place ratios are nonzero rational functions of
$q_w^{-s}$ and twisting by a norm power translates $s$ by its
exponent.

This follows from the local test integrals and from
\eqref{eq:l}--\eqref{eq:eps}. 
We now normalize at $v$ for all these comparisons at
once. Enlarge $S$ at the outset to work for every ordered
pair from the finite list including its duals. If only
\eqref{eq:compare} is sought, separation following
\eqref{eq:sep} already gives it, without stability.
To find the constants, write $(P,V),(Q,U)$ for the
two local pairs, of degrees $n,m$, and $\omega_P,\omega_Q$
for their products of central characters. Choose a single
sufficiently large even conductor $a$ and put
$c=\varpi_K^{a+b}$.

Take $\mu$ trivial on $\varpi_K$,
with $\mu(1+x)=\psi_v^0(x/c)$ for every
$x\in\pp^{a/2}$. The construction before
Proposition~\ref{prop:stable} gives a finite-order
character of conductor $a$. There are only finitely
many thresholds to meet for that proposition on
$V\otimes U$ and Proposition~\ref{prop:autstab} on
the individual pairs of support entries. Both gamma
factors for this twist equal
\[
     \omega_P(c)^m\omega_Q(c)^n\gamma(s,\mu)^{nm}
\]
by Lemma~\ref{lem:weak-det} and the tensor determinant
identity. Thus $R_v(s,\mu)=1$.

For any finite-order local $\xi_v$, use Lemma~\ref{lem:char}
twice with this character and with $\mu$, prescribing
the trivial character everywhere else in $S$. The two
forms of \eqref{eq:sep} have identical right sides and
identical factors in $S\setminus\{v\}$. Cancellation of
nonzero meromorphic functions gives
$R_v(s,\xi_v)=R_v(s,\mu)=1$. For arbitrary smooth twists
use translation of $s$ by the remaining norm exponent.
In particular this argument requires no bounds uniform
over the twists being compared. The only auxiliary high
twist is fixed for the finite list of generators.

Finally, moving the same twist $\chi$ from the first support to
the second leaves gamma unchanged. This follows also directly in the test
equation. A twist multiplies $W_l(g)$ by the character of
$\det g$ and $\wt W_l(g)$ by the inverse character of $\det g$
times its value on $\det w_l$. In equal ranks the latter signs
agree and the prefactor in \eqref{eq:jp} is unchanged, since
$n(n-1)$ is even. In unequal
ranks the additional right translation contributes the character
of $\det w_{n-m}$.

The parity identity
\[
 \binom{n}{2}+\binom{n-m}{2}-\binom{m}{2}\equiv m(n-m)\pmod 2
\]
makes the ratio of these signs $\chi(-1)^{m(n-m)}
=\chi(-1)^{m(n-1)}$, exactly the change of the prefactor.
Thus individual twists enter only through their product. The exact comparison
persists for all twists of the entries. Multiplication and division
extend it to sums and positive differences. These operations
preserve closure under duality, proving the lemma.
\end{proof}

\subsection{From finite lists to a single correspondence}

\sectionopening{In this subsection, we pass from the finite
simultaneous comparisons of Lemma~\ref{lem:common} to a single
bijection in every rank.}

\begin{theorem}\label{th:sim}
Over a finite extension $K/\Q_p$, the weak induction of
Proposition~\ref{prop:multiple},
the numerical theorem and the local and global factor theorems
used in Sections~\ref{sec:recognition}--\ref{sec:sim} give a
bijection of irreducible Weil classes with supercuspidal classes
preserving dimension, central character, twists, duality and the
$L$- and epsilon factors of every pair. In degree one it is inverse
to $\chi\mapsto\chi\circ a_K$.
\end{theorem}
\begin{proof}
Fix the trace character of $K$ given by \eqref{eq:psi}. Take any
finite set $\mathcal R$ of irreducible Weil classes, including the
trivial character.

For each $R$ express $[R]-(\dim R)[1]$ by
\cite[(2.3.1)]{Tate} as an integral sum of induced differences of
characters over finite extensions of $K$. Equivalently one can
first make an unramified twist to finite image and untwist the
resulting Brauer expression, including its trivial terms. Apply
Lemma~\ref{lem:globalize} simultaneously to all inducing characters
in these finitely many expressions, including both characters
of each induced difference, even when one is trivial. Include
also the trivial weak match over $K$.
By Lemma~\ref{lem:common} the resulting local pairs admit the
comparison, also after undoing all unramified twists.

The isometry of Theorem~\ref{th:recognition} applies whether or
not the second entries span the entire group. For each $R$ above,
group the positive and negative terms separately as second entries
$V,U$ of two pairs. The squared norm of the corresponding support
difference is one and the degree positive. Hence the proof there
gives a unique singleton paired with $R$ in this collection.
The singletons for distinct $R$ are distinct. Twist and dual closure
give the required identities whenever both arguments occur in
$\mathcal R$, including self-twists.

The trivial pair and twists
give the asserted rule for lines. Lemma~\ref{lem:weak-det}
gives central character $\Delta_R$ before any use of stability.
The proof of the isometry identifies both normalized $L$-factors.
The exact gamma identity of Lemma~\ref{lem:common} thus identifies
the epsilon factors for every pair in $\mathcal R$. Conductors
agree by the argument of Corollary~\ref{cor:numeric}.

We supply the compatibility argument because weak matches constructed
over different number fields have not been identified locally.
For each $R$ of dimension $n$, let $X_R$ consist of all rank $n$
supercuspidal classes $\pi$ with
\[
 a(\pi)=a(R),\qquad \omega_\pi=\Delta_R .
\]
It is nonempty by the preceding finite construction and finite by
\cite[\S\S2.5--2.6, pp.~504--505]{Num}. Explicitly, twist all its
members by one unramified $\chi$ with
$\chi(\varpi)^n=\Delta_R(\varpi)^{-1}$.

This injects the set into
the classes with central character trivial on $\varpi$ and Swan
exponent bounded by $\max(0,a(R)-n)$. Unramified twist does not
change the conductor since it translates $s$ in the standard
epsilon factor. For $n>1$ the correspondence used in
\cite[\S2.6, p.~505]{Num} is local Jacquet--Langlands for
the division algebra $D$ of invariant $1/n$. It preserves
central characters and conductors, and $a(\pi)\ge n$.
Writing $\mathfrak P_D$ for the maximal ideal and
$j=a(\pi)+1-n$, the transferred class factors through
\[
 D^\times\big/\bigl(\langle\varpi\rangle
                  (1+\mathfrak P_D^{\,j})\bigr).
\]
This quotient is finite, since the valuation of $\varpi$ in
$D$ is $n$ and $1+\mathfrak P_D^{\,j}$ is open in the compact
unit group. In rank one the central character determines the
class. This proves finiteness before the numerical comparison.

Injectivity, the line rule, twist and dual compatibility and equality of pair
factors are conditions on the choices $(x_R)\in\prod_RX_R$, each involving at
most two coordinates. For a finite set $\Sigma$ of indices let
$Y_\Sigma\subset\prod_{R\in\Sigma}X_R$ be the set of choices satisfying all
conditions among the indices in $\Sigma$. By the construction above each
$Y_\Sigma$ is nonempty, and it is finite since each $X_R$ is finite. The
restriction maps make $(Y_\Sigma)_\Sigma$ an inverse system of nonempty finite
sets, so $\varprojlim_\Sigma Y_\Sigma\neq\emptyset$ (Tychonoff's theorem for
$\prod_RX_R$). An element of the limit satisfies all conditions.

This gives a rankwise injection preserving conductors and commuting
with unramified twists. Henniart's theorem as in
Corollary~\ref{cor:numeric} makes each injection bijective. Finally
every nontrivial additive character is a dilation of the fixed one
\cite[Thm.~4.4, pp.~14--15]{Poonen}. The equality for all of them
follows from Lemma~\ref{lem:scalejp}, \eqref{eq:scale} and
$\det(R\otimes U)=(\det R)^{\dim U}(\det U)^{\dim R}$.
For uniqueness, two such bijections agree in rank one.
Suppose they agree below rank $n>1$. Every supercuspidal
test of rank $r\le\lfloor n/2\rfloor$ has the same preimage
under both bijections. Thus the two images of a rank-$n$
Weil class have equal gamma factors against every such test.
Proposition~\ref{prop:scalar-converse} with $c=1$ gives equality.
\end{proof}

\subsection{Determination by prescribed Euler polynomials}
\label{sec:finite-tests}

\sectionopening{In this subsection, we show what a finite set of Euler
polynomials can prescribe. We compare the resulting local conditions
with the almost-everywhere hypothesis of Theorem~\ref{th:strong}.}

The following example illustrates the role of the set of places in
Theorem~\ref{th:strong}. The polynomials may have degree less
than the rank.

\begin{proposition}\label{prop:split-test}
Fix $n\ge1$, a number field $F$, and a finite set $S$ of finite places.
At each $v\in S$ prescribe
\[
 P_v(X)=\prod_{i=1}^{d_v}(1-\beta_{vi}X),\qquad
 0\le d_v\le n,\qquad \beta_{vi}\text{ roots of unity}.
\]
There are infinitely many inequivalent unitary cuspidals on
$\GL_n(\A_F)$ with these standard Euler polynomials. Each can
be chosen with a weakly matching irreducible finite-image Galois
representation in the geometric convention. At the prescribed
places the parameters on both sides are the same sums of
finite-order lines. One may prescribe any such lists of $n$ lines.
\end{proposition}

\begin{proof}
Choose a cyclic extension $E/F$ of degree $n$ split at $S$.
For $n=1$ use $F$. Otherwise let $\mathcal P$ be the rational
primes below $S$. By Chebotarev \cite[Thm.~8.31]{Milne} choose
a rational prime $p$ outside $\mathcal P$, prime to $2n$,
unramified in $F$ and split completely in the splitting field of
\[
 (X^{2n}-1)\prod_{l\in\mathcal P}(X^n-l).
\]
Thus $2n\mid p-1$ and all $l\in\mathcal P$ are $n$-th powers
modulo $p$, by reduction of the separate separable factors.

The $p$-th cyclotomic polynomial translated by $1$ is Eisenstein
at $p$, so the Galois group of $\Q(\zeta_p)$ is the full cyclic
$\mathbf F_p^\times$ and $p$ is totally ramified. Its subgroup of
$n$-th powers cuts out a field $E_0$ of degree $n$.
Since $-1$ is an $n$-th power, $E_0$ is totally real.
Thus all infinite places split in $FE_0/F$. At $l\ne p$
the $p$-th roots of unity lift uniquely from the residue field
of an unramified extension, so arithmetic Frobenius acts by
$l$-th powers. Hence each $l\in\mathcal P$ splits in $E_0$.
Every nontrivial subfield of $E_0$ is ramified at $p$, giving
$E_0\cap F=\Q$. Now $E=FE_0$ works.

On the $n$ places of $E$ over $v\in S$ prescribe unramified
characters taking the $d_v$ given values on a uniformizer and
$n-d_v$ ramified finite-order characters. The latter exist even
when the residue field has order two, by extending a nontrivial
character of $(1+\pp)/(1+\pp^2)$ to the units, then trivially
on a uniformizer. Alternatively prescribe the given lists of
local lines. At one further place $v_0$ split in $E$ of large
norm prescribe $n$ distinct nontrivial characters on residue
units, extended trivially on uniformizers.

Such places exist by
Chebotarev. Lemma~\ref{lem:char} over $E$ supplies a finite-order
Hecke character $\theta$ with all these components. Its Galois
character $\vartheta$ exists by
\cite[Ch.~V, Prop.~5.2, Thms.~5.3,5.5, pp.~178--179]{CFT}
applied to the open finite-index kernel. Explicitly we use
$\vartheta(\Art_E^{\rm geom}(x))=\theta(x)$ on idèles, where
$\Art_E^{\rm geom}$ is the inverse of the arithmetic Artin map
in that reference. Local compatibility thus gives the prescribed
values on geometric Frobenius for the unramified lines.
The conjugates
are distinct on inertia at a fixed place over $v_0$. Thus
$\Ind_{G_E}^{G_F}\vartheta$ is irreducible by the transitive
distinct-line argument, and its image is finite by taking the
intersection of the conjugate kernels.

Descend from $E$ through a tower of prime cyclic steps. Maintain
a unitary cuspidal representation with the good polynomials of
the corresponding induced character and the normalized product
of the prescribed characters at each place over $S\cup\{v_0\}$.
Initially use $\theta$. The conjugates in each step are distinct
since over $v_0$ their lists are disjoint nonempty sets of
distinct characters. The normalized products at these split places
are irreducible by U(0), with their lists recovered by the quotient
classification. Apply
\cite[Ch.~3, Def.~1.2, Thms.~4.2(e),5.1, pp.~199,202,212--213]{AC}.

Equivalently use Corollary~\ref{cor:lab-free} at
each step since all infinite places split.
Strong lifting concatenates the desired lists at every split place,
including places of ramification of the representations. The cyclic self-twist
calculation in the contained-field case of
Proposition~\ref{prop:cyc} gives the good polynomials also at
nonsplit places. That calculation uses no CM assumption. At the
prescribed places the Galois restriction is the sum of the same
lines by the split coset decomposition and reciprocity.

The Euler
polynomials multiply as required by Proposition~\ref{prop:tate}.
To repeat, choose $v_0$ away from all ramified places of earlier
representations. Every new line at $v_0$ is ramified, so the polynomial
is one. A spherical representation there has polynomial of
degree $n$. This proves inequivalence.
\end{proof}

Thus even finite-image data can be interpolated on any finite set
at the level of Euler polynomials. At an unramified place a
semisimple Frobenius is recovered. At a ramified place all ramified
lines have polynomial one. The construction supplies no single
match for an increasing exhaustion by finite sets.

\paperpart{Cyclic base change and surjectivity}\label{part:cyclicbc}

\section{Surjectivity by cyclic base change}\label{sec:towers}

\sectionopening{In this section, we replace the counting step
in Theorem~\ref{th:sim} by cyclic descent. Lemma~\ref{lem:B}
and the regular representation of a finite Galois group give
Theorem~\ref{th:tower}. Whether this also avoids the numerical
theorem depends on the proof of Lemma~\ref{lem:stop}.}

Here we prove the lifting, intersection and termination assertions needed in
Section~\ref{sec:recognition}, and give an alternative to the numerical
argument in Theorem~\ref{th:sim}: one global test per tower of prime cyclic
steps with Galois top field. Inducing the trivial character down the tower,
\[
 [\text{local support}:\sigma]
   =[\text{lift of }\sigma\text{ to the top}:\mathbf 1].
\]
The ingredients are weak induction (Proposition~\ref{prop:multiple}), cyclic
transfer of Arthur and Clozel with their local cyclic product theorem
\cite[Ch.~1, Prop.~6.9(i)]{AC} (Lemma~\ref{lem:B}; derived directly from the
tempered lifting identity in Section~\ref{sec:ell-cyclic}), and termination,
for which we give these proofs:
\begin{enumerate}
\item from three properties of Scholze's semisimple construction, without its
bijectivity or pair-factor theorem;
\item from Henniart's cyclic base change \cite[\S3.2, p.~545]{BHK} and
transitivity \cite[Prop.~6.6, p.~519]{Num}, which reinstates the numerical
theorem (we do not claim \cite{Sch} and \cite{Num} are independent);
\item for rank prime to the residue characteristic, from Jacquet--Langlands
and \cite[Ch.~1]{AC} (Corollary~\ref{cor:tower-tame});
\item from the global cohomology trace formula, also in wild rank
(Section~\ref{sec:direct-stop});
\item from weak tensor products for two enlarged test families
(Theorem~\ref{th:wt-stop}, Proposition~\ref{prop:wt-no-stop}).
\end{enumerate}

\subsection{The local product and the intersection calculation}

\sectionopening{In this subsection, we compute the multiplicities in
the support of a cyclic lift. Lemma~\ref{lem:B} gives the intersection
formula used in Theorem~\ref{th:tower}.}

Write $[P,Q]=\sum_\sigma[P:\sigma][Q:\sigma]$ on supports and
$\deg P=\sum_\sigma[P:\sigma]\operatorname{rank}\sigma$.
Every nonempty support is realized by an irreducible representation,
for example by taking an irreducible constituent of its normalized
induction. Let $E/K$ be cyclic of prime degree $l$ and let
$X_{E/K}$ be the group of characters of $K^\times/N_{E/K}E^\times$.
It has order $l$ by reciprocity. For an irreducible $\pi$ put
$P(\pi)$ equal to its supercuspidal support. Denote its local cyclic
lift by $\pi_E$. We use the construction of
\cite[Ch.~1, Thm.~6.2, Prop.~6.8 and pp.~59--60]{AC}, including
the extension by Langlands quotients from tempered representations.

\begin{lemma}\label{lem:B}
There is a well-defined additive map $B_{E/K}$ on supports, preserving
degree, with $B_{E/K}P(\pi)=P(\pi_E)$. Its values are invariant under
$\Gal(E/K)$. It commutes with duals and intertwines twists by $\mu$
with twists by $\mu\circ N_{E/K}$. For all $P,Q$,
\begin{equation}\label{eq:gram}
   [B_{E/K}P,B_{E/K}Q]=\sum_{\xi\in X_{E/K}}[P,Q\otimes\xi] .
\end{equation}
In particular two singleton lifts have a common term precisely
when the two original classes differ by a twist in $X_{E/K}$.
\end{lemma}
\begin{proof}
Initially choose any irreducibles $\pi,\tau$ with nonempty supports
$P,Q$. We use \cite[Ch.~1, Prop.~6.9(i), pp.~60--61]{AC} for
$\pi,\tau^\vee$ and for their duals.

That proposition is stated
for arbitrary irreducible representations and a cyclic extension.
We use only prime degree here. Arthur and Clozel prove it by a global argument with
$L$-functions of cuspidal representations, without any local
correspondence. (The Dependencies paragraph after
Corollary~\ref{cor:tower-tame} concerns deriving this local theorem
from the global theory of their Chapter~3, a different matter.) It
asserts
\[
 L_E(s,\pi_E\times\tau_E^\vee)
   =\prod_{\xi\in X_{E/K}} L_K(s,\pi\times(\tau\otimes\xi)^\vee),
\]
since inversion permutes $X_{E/K}$. The products use the same
complex variable, with $q_E=q_K^{f(E/K)}$, and the multiplicative
quotient convention.

Thus the orders of the gamma functions agree after
taking the product on the right. Indeed the epsilon factors are
nonvanishing monomials. By \cite[\S\S2.6,2.8]{Hen} gamma is
multiplicative on supports, including for a segment. Applying
the divisor argument of Theorem~\ref{th:recognition} over the
two fields, the difference
\[
  [P(\pi_E)\otimes\nu_E^s,P(\tau_E)]
   -\sum_{\xi\in X_{E/K}}[P\otimes\nu_K^s,Q\otimes\xi]
\]
is periodic under $s\mapsto s+1$. It vanishes for large real part,
so is zero. At $s=0$ this is \eqref{eq:gram} for the chosen lifts.

Two choices for $P$ give images at squared distance zero,
as one sees by expanding the square and applying this identity.
Thus the map is well defined. The squared distance between the image
of $P+Q$ and the sum of the images of $P$ and $Q$ vanishes for the same
reason, by bilinearity of the right side. Set $B_{E/K}(0)=0$.
Degree is preserved by the definition of local lifting. Galois
invariance and compatibility with duality and twisting follow
from the cited cyclic lift theorem and Proposition~6.8 there.
The intersection assertion is the specialization to singletons.
\end{proof}

\subsection{A local derivation from the twisted character identity}
\label{sec:ell-cyclic}

\sectionopening{In this subsection, we derive the support formula in
Lemma~\ref{lem:B} from the twisted character identity. We first
separate the elliptic terms and then pass to induced
representations.}

We give another proof of Lemma~\ref{lem:B}. It also
recovers the cyclic product formula for the local
$L$-functions used there. We start with the existence
and character identity for tempered cyclic lifting
\cite[Ch.~1, Def.~6.1 and Thm.~6.2, pp.~51--53,
56--57]{AC}, and its extension by Langlands quotients
on pp.~59--60. We derive $\theta$-discreteness of
the lift of a discrete series for arbitrary unitary
central character below. Here $E/K$ is cyclic
of prime degree $l$ and $\theta$ generates its Galois
group.

The proof of existence of the lift itself uses
global arguments in \cite{AC}. The point of the
following calculation is to deduce the support and
local $L$-function assertions from the character
identity by local arguments. In particular we can
count the stabilizer without the global construction
in the proof of \cite[Ch.~1, Prop.~6.6(i), p.~58]{AC}.

\proofstep{The elliptic product}
Put $G=\GL_n$ over $K$, $G'=\operatorname{Res}_{E/K}\GL_n$
and $\widetilde G=G'\theta$. On both $G$ and
$\widetilde G$ take the elliptic product with central
character of \cite[\S\S6.7, 7.3--7.4, pp.~148--152,
156--159]{WaldTw}, with trivial twisting character.
We use a Hermitian product conjugate-linear in the
first variable. In this argument a discrete series
is unitary. Write $\Theta_\pi$ for its character and
$\widetilde\Theta_\Pi$ for the twisted character of
its lift $\Pi$, with the Whittaker normalization
of \cite[Ch.~1, \S2 and p.~56]{AC}. Thus for
$g\in\GL_n(E)$ of regular norm,
\begin{equation}\label{eq:ell-char}
        \widetilde\Theta_\Pi(g\theta)=\Theta_\pi(Ng)
\end{equation}
with $Ng$ the rational conjugacy class of the
product $g\theta(g)\cdots\theta^{l-1}(g)$.

We specify the spectral calculation. The spaces
satisfy \cite[\S2.1, pp.~30--31]{WaldTw}, since
$G'$ is connected reductive, the coset has a
rational point and $\theta$ has finite order on
the center. The split central torus to be divided
out has group of $K$-points $K^\times$ in each
case. Suppose for this spectral calculation that
$\Pi$ is $\theta$-discrete. Then by
\cite[Ch.~1, Lemma~2.8, p.~17]{AC},
$\Pi$ is the normalized induction of the distinct
members of a single orbit of $m$ discrete series.
Their block ranks are equal.

The ordinary Weyl
stabilizer of this inducing datum is trivial,
since no nonidentity permutation preserves the
ordered list of inequivalent members. Thus both
its reflection subgroup and its $R$-group are
trivial. In the notation of
\cite[\S2.8, pp.~40--42]{WaldTw} the twisted
Weyl set for this datum has just one element,
acting on the split block coordinates by an
$m$-cycle. On $\R^m$ modulo the diagonal, one
minus this cycle has determinant $m$ by evaluation
of $(X^m-1)/(X-1)$ at one.

The representation
of the twisted $R$-group contributes the squared
modulus of a scalar of modulus one. Indeed the
intertwiner in \eqref{eq:ell-char} is unitary.
It preserves a nonzero Whittaker functional, so
its $l$-th power is one by irreducibility. Its
effect on an invariant positive Hermitian form
is multiplication by a positive scalar, necessarily
one by the same power identity.

Consequently the corollary of \cite[\S7.4,
pp.~158--159]{WaldTw} gives
\begin{equation}\label{eq:ell-W}
          (\widetilde\Theta_\Pi,\widetilde\Theta_\Pi)
                      _{\rm ell}=m .
\end{equation}
Two such twisted characters with the same split
central character have elliptic product zero
unless the underlying representations are
isomorphic, since conjugacy of inducing data
would identify those representations. The same
calculation for the untwisted group with a
single block gives orthonormality for the
discrete series with fixed central character.
In particular the nonzero elliptic norms here
do not presuppose a global count of lifts.

\proofstep{The central quotient in the norm map}
Let $\pi,\pi'$ be two discrete series of $G(K)$
with the same central character. We claim
\begin{equation}\label{eq:ell-gram}
 (\widetilde\Theta_\Pi,\widetilde\Theta_{\Pi'})_{\rm ell}
       =\sum_{\substack{\xi\in X_{E/K}\\\xi^n=1}}
                      (\Theta_\pi,\Theta_{\pi'\otimes\xi})_{\rm ell}.
\end{equation}
The twisted characters have the same split central
character by \cite[Ch.~1, Thm.~6.2(d)]{AC}.
The calculation of this identity does not require
$\theta$-discreteness. We verify the
normalizing constants since the product in
\eqref{eq:ell-W} uses the central quotient in
\cite[\S7.3]{WaldTw}.

Fix an elliptic field torus with $K$-points
$L^\times$, $[L:K]=n$, acting on $L$ by multiplication.
Write $S(K)=(L\otimes_K E)^\times$, with $\theta$
acting on the second factor. The corresponding
twisted torus is $S\theta$. Indeed a regular
elliptic norm can be placed in $L^\times$ by
conjugating the product norm over $E$, which
amounts to twisted conjugacy on $g$. Once this
is done, $g\theta$ centralizes the product norm
and $g\in S(K)$. Conversely the centralizer
of such a regular $g\theta$ has points $L^\times$,
since it centralizes the product norm and then
must be fixed by $\theta$.

More generally a
regular semisimple norm gives the units of an
\'etale algebra of degree $n$ in this description.
Its split rank is the number of field factors,
so ellipticity is exactly the field case.
Regularity here agrees with regularity of the norm
by \cite[Ch.~1, Prop.~2.2, pp.~11--12]{AC}.
The rational Weyl group of $S\theta$ is
$\operatorname{Aut}_K L$, the same as downstairs.
In fact a normalizer of $S$ over $E$ acts, modulo
$S(K)$, by an $E$-algebra automorphism of
$L\otimes_K E$, and every such automorphism
acts by an invertible linear map in the regular
representation. Normalizing the twisted torus
requires this automorphism to commute with
$\theta$. These are precisely the automorphisms
obtained by extension from $L$.

Put $\underline S=S/\mathbf G_m$, with the
diagonal $K$-split central torus in the denominator.
Then $\underline S(K)=S(K)/K^\times$.
Normalizing the Haar measure of
$L^\times/K^\times$ to have mass one, we have
\begin{equation}\label{eq:ell-C}
 \vol(\underline S^\theta(K))=h,\qquad
 \underline S(K)/(1-\theta)\underline S(K)
      \simeq N S(K)/(K^\times)^l,\qquad
                  h=|\mu_l(K)|.
\end{equation}
For the volume, a fixed coset represented by $s$
has $\theta(s)/s\in K^\times$, necessarily in
$\mu_l(K)$. The kernel is $L^\times/K^\times$
and each such root of unity occurs by Hilbert 90.

For the second, the product norm has kernel $(1-\theta)S(K)$ on $S(K)$ and
restricts to $z\mapsto z^l$ on scalars. Here Hilbert 90 holds also for the
split algebra: for $a$ of norm one put $T(v)=a\theta(v)$; then
\[
 a=v/\theta(v),\qquad v=\textstyle\sum_{i=0}^{l-1}T^i(x)\ne0
\]
for some $x$ in the field case (Dedekind independence of embeddings: take a
shortest relation and compare its values at $xy$ and $x$), and in the split
case solve $T(v)=v$ coordinatewise, the norm-one condition closing the cycle.

Give $B=L^\times/(K^\times)^l$ the measure $db$
locally pulled back from $L^\times/K^\times$.
The map is a finite covering, with the index
computed below. In
\cite[\S\S4.1, 6.7, 7.3, pp.~102--103, 148--152,
156--157]{WaldTw} the geometric contribution of
this twisted torus is the integral on the quotient
in \eqref{eq:ell-C}, divided by
$|\operatorname{Aut}_K L|\vol(\underline S^\theta(K))$.
Its integrand is the product of the two twisted
characters, the first conjugated, times the
twisted discriminant. Its measure is given
locally by multiplying the twisted element by
$x$ near one in $L^\times/K^\times$. Under
the norm chart this multiplication becomes
multiplication by $x^l$ in $B$. Its derivative
on the $n-1$ dimensional tangent space is
multiplication by $l$, so on the norm image
the measure is $|l|_K^{1-n}db$.

For the discriminant, after extending scalars
the operator $\operatorname{Ad}(g)\theta$ on
$\operatorname{Lie}(G')$ permutes $l$ matrix
spaces cyclically, with product around the cycle
conjugate to $\operatorname{Ad}(Ng)$. Thus
\[
  \det(1-t\operatorname{Ad}(g)\theta)
       =\det(1-t^l\operatorname{Ad}(Ng)).
\]
Indeed one can change bases along the cycle
to make all maps but the last identities and
then eliminate the first $l-1$ blocks. On the
regular semisimple set these operators are
semisimple, as the $l$-th power of the first
is semisimple and invertible in characteristic
zero. Dividing by $(1-t)^n$ and setting $t=1$
therefore gives
\[
        D^{\widetilde G}(g\theta)
                  =|l|_K^n D^G(Ng).
\]
Here each discriminant is the absolute determinant
of one minus the operator on the Lie algebra
modulo its fixed space.

For $b\in L^\times$ the norm-image condition is
\[
 b\in N S(K)\quad\Longleftrightarrow\quad
 \det b=N_{L/K}b\in N_{E/K}E^\times
 .
\]
See \cite[Ch.~1, Lemmas~1.3--1.4, pp.~8--9]{AC}.
Indeed in the field case the reciprocity image of
$N_{L/K}b$ in $\Gal(E/K)$ is the restriction of
that of $b$ in $\Gal(LE/L)$, with restriction an
isomorphism. In the split case the product norm
is onto and $N_{L/K}$ factors through $N_{E/K}$.

The ordinary geometric product uses the same
Weyl denominator and mass one on
$L^\times/K^\times$. Thus by \eqref{eq:ell-char}
the twisted integral multiplies the ordinary
integrand at $bK^\times$ by
\begin{align*}
 \frac{|l|_K}{h}
 \sum_{z\in K^\times/(K^\times)^l}
       {\bf1}_{N_{E/K}E^\times}(z^n\det b)
 &=\frac{|l|_K[K^\times:(K^\times)^l]}{hl}
    \sum_{\substack{\xi\in X_{E/K}\\\xi^n=1}}
                  \xi(\det b)\\
 &=\sum_{\substack{\xi\in X_{E/K}\\\xi^n=1}}\xi(\det b).
\end{align*}
In the first equality expand the indicator by
character orthogonality and sum over the sheets.
For the second, the valuation gives index $l$.

On units $x\mapsto x^l$ has open image, kernel of order $h$ and Jacobian
$|l|_K$; covering by small cosets on which it is injective gives
$[\OO^\times:(\OO^\times)^l]=h/|l|_K$, also when the residue characteristic
divides $l$. Integrating proves \eqref{eq:ell-gram}.

\begin{proposition}\label{prop:ell-cyclic}
For a discrete series $\pi$, the orbit size $m$
of its lift is the number of $\xi\in X_{E/K}$ with
$\pi\otimes\xi\simeq\pi$. Two discrete series have
the same lift if and only if they differ by a twist
in $X_{E/K}$. Furthermore, for unitary supercuspidal
$\sigma$ of rank $a$ its lift is a product of
distinct unitary supercuspidals $\tau_i$ in a single
orbit, and
\begin{equation}\label{eq:ell-transport}
        \St_d(\sigma)_E=\prod_i\St_d(\tau_i)
               \qquad(d\ge1).
\end{equation}
Products of representations here are normalized
parabolic inductions.
\end{proposition}

\begin{proof}
Apply \eqref{eq:ell-gram} with $\pi'=\pi$.
By ordinary orthogonality its right side is at
least one, since the trivial twist contributes.
Thus the twisted character is nonzero somewhere
on the regular elliptic set. The lift is tempered,
hence generic by the discrete block description
\cite[Thm.~9.7, p.~199]{Zel}. Consequently it is
$\theta$-discrete by \cite[Ch.~1, Lemma~2.11,
pp.~18--19]{AC}, the qualification up to a
character there being harmless for a tempered
representation. Now \eqref{eq:ell-W} identifies
the left side with $m$.
Any stabilizing twist satisfies $\xi^n=1$ by
central characters.

Twists in $X_{E/K}$ leave
the lift unchanged by \eqref{eq:ell-char} and
uniqueness in \cite[Ch.~1, Thm.~6.2]{AC}.
Conversely, suppose the lifts coincide. The
ratio of the central characters belongs to
$X_{E/K}$ by part (d) there. If $l\nmid n$,
raising to the $n$-th power permutes $X_{E/K}$,
so twisting one representation in that group
makes their central characters agree. If $l\mid n$,
choose a regular elliptic norm where the common
lift has nonzero twisted character, possible by
\eqref{eq:ell-W}. Every $K^\times$-multiple of
the norm is again a norm by the determinant
criterion. Evaluating the two ordinary characters
there shows equality of the central characters
directly. Now the left side of
\eqref{eq:ell-gram} is nonzero, which gives
the asserted twist by ordinary orthogonality.

For the last assertion we use two Jacquet modules,
as in the arguments of \cite[Ch.~1, Lemmas~6.10
and 6.12, pp.~62--64, 66--68]{AC}. Write
\[
     \pi=\St_d(\sigma),\qquad
     \Pi=\prod_{i=1}^m\St_e(\tau_i),\qquad
     b=mr,\quad ad=be,\qquad S_0=\prod_{i=1}^m\tau_i .
\]
Here $\tau_i$ are distinct unitary supercuspidals
of rank $r$ in a single orbit, by the segment
classification \cite[\S\S9.1--9.3, 9.7, pp.~197--199]{Zel}.
Indeed the discrete
inducing blocks of $\Pi$ are a single orbit, and
the segment description of each block is unique
and commutes with field automorphisms. Thus all
lengths and all supercuspidal ranks are equal.
The product $S_0$ is itself irreducible and
$\theta$-discrete by \cite[Ch.~1, Lemma~2.8]{AC}.
Its twisted character with a unitary intertwiner
is nonzero on some regular elliptic element by
the calculation giving \eqref{eq:ell-W}.

We give the details of the cuts. Take a standard
upper block parabolic $P$ for a composition
$(n_1,\ldots,n_t)$ and let $r_P$ be the Jacquet
functor normalized by $\delta_P^{-1/2}$ as in
\cite[\S\S1.7--1.8, 2.2--2.3, pp.~444,446]{BZfirst}.
Then $r_P(\pi)=0$ unless $n_j=ad_j$ for every
$j$, and otherwise, with $D_j=\sum_{k\le j}d_k$
and $D_0=0$,
\begin{equation}\label{eq:ell-cut}
 r_P(\pi)\simeq\boxtimes_{j=1}^t
    \St_{d_j}(\sigma)\nu_K^{(d-D_{j-1}-D_j)/2}.
\end{equation}
Here $\nu_K$ on a matrix denotes the absolute
value of its determinant. Use the dual segment
$\langle\Delta\rangle^t$ of \cite[\S9.1 and
Prop.~9.5, pp.~197--198]{Zel}. The two-block
formula removes the first $d_1$ entries in
decreasing exponent order from
$(d-1)/2,\ldots,-(d-1)/2$. Transitivity
\cite[\S\S1.1--1.7, pp.~170--173]{Zel} repeats
this on the remainder, giving precisely the
midpoints displayed in \eqref{eq:ell-cut}.

For $r_P(\Pi)$ over $E$ the geometric lemma
in \cite[\S1.6, pp.~171--172]{Zel} distributes
the $m$ inducing segments among the $t$
columns of the Levi. By \eqref{eq:ell-cut} over
$E$ each segment is cut consecutively, with possible
empty entries, then in each column one induces
the nonempty pieces. Each irreducible constituent
has as support in that column the multiset of
the corresponding supercuspidal terms. For a
$\theta$-stable constituent the support in each
column must be $\theta$-invariant.

The terms
$\tau_i\nu_E^u$ from distinct segments or distinct
real exponents are inequivalent, since central
absolute values determine $u$ and the $\tau_i$
are distinct. Thus a column must receive each
of its exponents from all $m$ segments. In particular
$b\mid n_j$ in every column. For $e$ columns all
of size $b$ the only possible matrix has every
entry of size $r$. Its contribution is
\begin{equation}\label{eq:ell-unique}
      \boxtimes_{j=1}^e S_0\nu_E^{(e+1-2j)/2}.
\end{equation}
This is irreducible and stable, with multiplicity
one. In fact the first column takes the first
term of every segment, then each succeeding column
takes the next term.

For clarity, in computing twisted traces this
argument needs no splitting of the geometric
filtration. The successive socles of a
finite-length Jacquet module and its quotients
are preserved by the intertwiner. In each
semisimple layer every nonstable isotypic space
is carried into a different isotypic space, so
contributes zero to the twisted trace of every
test function.

Additivity follows by taking
fixed vectors for a sufficiently small compact
open subgroup stable by $\theta$, since averaging
gives exactness and the fixed spaces are finite
dimensional. If \eqref{eq:ell-unique} occurs, the
intertwiner on its unique copy is a fixed nonzero
scalar times the exterior product of the chosen
intertwiners by irreducibility. These distribution
calculations give equalities of character values
on the regular set by local constancy there.

We apply the ordinary and twisted Casselman
formulas \cite[Ch.~1, Prop.~2.3, p.~12]{AC},
proved in \cite[\S5.10, pp.~82--84]{LemTwist}.
Take the connected reductive groups $G$ and
$G'$ with automorphisms $1$ and $\theta$ and
trivial twisting character. The representations
are admissible of finite length. For each block
choose $g_j$ with regular elliptic norm $b_j$,
conjugating the product norm to $b_j$ itself.
Use block diagonal elements with blocks
\[
 \varpi_K^{s_j}g_j\quad\text{and}\quad
 \varpi_K^{l s_j}b_j,\qquad
 s_j=M(t+1-2j)
\]
respectively upstairs and downstairs, with
$M$ a sufficiently large positive integer.

Each $b_j$ has eigenvalues of a single absolute
value. Their absolute values after these
translations are strictly increasing between
successive blocks. Thus the total norm is regular
and the elements are regular, hence quasi-regular,
by \cite[Ch.~1, Prop.~2.2]{AC} and
\cite[\S5.4, p.~68]{LemTwist}. The contracting
parabolic is precisely $P$ on each side, since
the $l$-th power of the twisted adjoint operator
is the adjoint operator of the product norm,
and contraction on off-diagonal blocks is given
by the ratios of these absolute values
\cite[\S5.6, pp.~71--74]{LemTwist}.

For the
inverse these ratios give the opposite parabolic.
Thus the common Levi is the block diagonal
one, and its split center gives exactly the
torus required by the formula. The two
formulas therefore evaluate \eqref{eq:ell-char}
using these Jacquet modules. They multiply the
normalized characters by the respective
$\delta_P^{1/2}$, which agree since
$|\det g_j|_E=|\det b_j|_K$, including after
translation. In particular for the composition
$(a,\ldots,a)$ the exponent in block $j$ of the
\emph{unnormalized} module downstairs is
$(a+1)(d+1-2j)/2$.

First take $d$ equal blocks of size $a$.
Choose a regular elliptic norm on which
$\Theta_\sigma$ is nonzero and repeat it before
the translations. Such a norm exists by
\eqref{eq:ell-char} and \eqref{eq:ell-W} for
the discrete series $\sigma$. The character
downstairs is nonzero by \eqref{eq:ell-cut}.
The twisted Jacquet module must have a stable
constituent, forcing $b\mid a$.

Next take $e$
equal blocks of size $b$ and use the same procedure
starting with a regular twisted elliptic element
where the twisted character of $S_0$ is nonzero.
By \eqref{eq:ell-unique} the character upstairs
is nonzero. Thus $a\mid b$ by \eqref{eq:ell-cut}.
For a single block the Jacquet functor here is
the identity and the corresponding divisibility
is automatic. We have $a=b$ and $d=e$.

Finally take arbitrary regular elliptic norms
in the $d$ equal blocks. The translations
contribute no total central factor on either
side since $\sum s_j=0$. The equal exponents
in \eqref{eq:ell-cut} and \eqref{eq:ell-unique}
cancel block by block under the norm. Hence
for some $c\ne0$, independent of the blocks,
\[
    \prod_{j=1}^d\Theta_\sigma(b_j)
       =c\prod_{j=1}^d
                  \widetilde\Theta_{S_0}(g_j\theta).
\]
The scalar is the one on the unique stable
constituent, independent also of the size
of the translations. Repeating a block with
nonzero left side gives a common nonzero
test.

Fix all but the first block at this test.
By \eqref{eq:ell-char} the twisted characters
of $\sigma_E$ and $S_0$ are now proportional
on the whole regular elliptic set. Multiplying
the nonzero test by split central elements shows
that their split central characters agree. Their
elliptic product is nonzero by \eqref{eq:ell-W}.
Orthogonality therefore gives $\sigma_E\simeq S_0$,
proving \eqref{eq:ell-transport}.
\end{proof}

\begin{corollary}\label{cor:ell-product}
The support map and \eqref{eq:gram} of
Lemma~\ref{lem:B} follow from the above theorems.
For arbitrary irreducible representations $\pi$
and $\tau$ of possibly different ranks one has
\begin{equation}\label{eq:ell-product}
 L_E(s,\pi_E\times\tau_E^\vee)=
    \prod_{\xi\in X_{E/K}}
         L_K(s,\pi\times(\tau\otimes\xi)^\vee).
\end{equation}
\end{corollary}
\begin{proof}
On a singleton put $B\sigma=P(\sigma_E)$ and
extend additively. Twisting and duality commute
with lifting in the sense of Lemma~\ref{lem:B}
by \cite[Ch.~1, Prop.~6.8 and pp.~59--60]{AC}.
In particular every assertion for supercuspidals
extends by real twists from the unitary case.

For an essentially square-integrable representation
the support is the string of supercuspidals about
its center, so \eqref{eq:ell-transport} takes each
term to exactly its image under $B$. For a tempered
induction, lifting acts on each block by
\cite[Ch.~1, \S6.2, pp.~52--53, after Lemma~6.4]{AC}.
For any Langlands quotient, lifting acts on the
essentially tempered data by definition, and
the quotient retains the support. This proves
$P(\pi_E)=BP(\pi)$, including invariance under the
field group and preservation of degree.

Two images of singletons with a common term must
be the very same orbit with multiplicity one.
Their total ranks therefore agree. The real twists
used to make the two original classes unitary
agree too, since an entry of either orbit determines
that real twist by its central character. After
removing it, the two tempered products agree
and Proposition~\ref{prop:ell-cyclic} gives the
twist relating the originals. Conversely, whenever
there is such a twist, their lifts coincide and
the set of all such twists is a coset of the
stabilizer. Its cardinality is the orbit size
by the same proposition. This proves
\eqref{eq:gram} on singletons, hence by additivity
on all supports.

For supercuspidal $\pi,\tau$ apply this equality
to $\pi\nu_K^s$ and $\tau$ for each $s\in\C$.
By the supercuspidal calculation in
Theorem~\ref{th:recognition} the resulting equality
is exactly equality of the pole orders on the
two sides of \eqref{eq:ell-product}. On the left
we use the product over the two orbits. Both
sides are reciprocals of polynomials with constant
term one in $q_K^{-s}$, using
$q_E=q_K^{f(E/K)}$. Since the exponential takes
every nonzero complex value with nonzero derivative,
these orders determine both polynomials.

For pairs of segments of lengths $d,d'$ one uses
the product for the centers at the arguments
\[
       s+(d+d'-2)/2-j,\qquad 0\le j<\min(d,d').
\]
Indeed \cite[\S2.6, p.~595]{Hen} starts the two
segments at the centers shifted by $(1-d)/2$
and $(1-d')/2$, and adds $d+d'-1-(j+1)$.
Thus the same list of shifts occurs for each
pair of lifted segments by \eqref{eq:ell-transport}.
Multiplying the supercuspidal identities proves
the assertion for segments, and multiplication
over the Langlands data
\cite[\S2.8, p.~596]{Hen} proves it in general.
\end{proof}

This derivation supplies the $L$-factor part of
\cite[Ch.~1, Prop.~6.9]{AC} given the tempered
lifting theorem. Equality of finite pole orders
does not determine an epsilon monomial. We keep
the use of the epsilon assertion, and that of
global cyclic transfer, separate from this proof.

\subsection{Cyclic transfer when the infinite places split}
\label{sec:ell-global}

\sectionopening{In this subsection, we prove the global comparison for
cyclic extensions split at every infinite place. We determine the
cuspidal orbits in Proposition~\ref{prop:lab-up}.}

The tower arguments over CM fields use extensions
split at every infinite place. We give a second
derivation of the transfer assertions for this
setting, to separate the local factor calculation
from the global normalization of intertwining
operators. We use the noninvariant trace identity
of Labesse \cite[Prop.~VI.1.4(b), p.~99]{LabBC}.
The underlying ordinary and twisted trace formulas
are external theorems. We keep the notation $E/K$
for the local extension and write $k'/k$ for a
cyclic extension of number fields of prime degree
$l$ with generator $\theta$.

Assume throughout
this subsection that every infinite place of $k$
splits in $k'$. Put
\[
  X=\big(k^\times\backslash\A_k^\times/
                   N_{k'/k}\A_{k'}^\times\big)^\wedge .
\]
At a finite unramified place $v$ the values of
these $l$ characters on a uniformizer run over
the $f_v$-th roots of unity, each $l/f_v$ times,
for the residue degree $f_v$, by reciprocity.

\proofstep{Hypotheses for the trace comparison}
Use the split group $H=\GL_n$ and the twisted
space $(\operatorname{Res}_{k'/k}\GL_n)\theta$,
with no inner form. We recall what it means for a
representation to occur in the discrete part of
the trace formula \cite[\S II.2, pp.~31--33,
\S VI.2, pp.~101--102]{LabBC}. First make
the action of the connected positive split center
trivial. For a unitary cuspidal representation
this takes a single imaginary twist. The absolute
value on id\`eles upstairs is the pullback by the
norm of the one downstairs, so the normalization
can be reversed by corresponding twists.

The real
split centers are carried onto one another under
the norm. On the twisted side we record the
restriction to the connected group, together
with an intertwining operator for $\theta$,
defined up to a scalar of modulus one. For extensions to the semidirect
product impose $T_\theta^l=1$, leaving only an $l$-th root of unity.
Occurrence
means a nonzero coefficient in the discrete
distribution. This permits more representations
than the discrete spectrum of the connected group.

Here are the precise features of the comparison
we use. For $S$ containing infinity and the
ramification, prescribe an unramified Hecke
character outside $S$ upstairs. On the ordinary
side select the representations whose Satake
lists raised to the powers $f_v$ give the
prescribed lists at each place over $v\notin S$.
On the twisted side select those with these very
lists. For strongly associated regular test
functions on $S$, compact-type finite and compatible
with the archimedean multipliers, the sum of the
ordinary traces with their discrete coefficients
equals the sum of the twisted traces with their
discrete coefficients times $l$.

This is \cite[IV.5, p.~73, VI.1.1 and VI.1.4(b),
pp.~96,99]{LabBC}, with split center of dimension
one. Strong association requires matching of
weighted orbital integrals including vanishing
on the specified nonnorm classes
\cite[III.3.2--3, p.~52]{LabBC}. In particular
ordinary orbital integrals vanish off norms.
A component supported on regular elements at
one finite place suffices for regularity
\cite[II.1.1, p.~30]{LabBC}.

The proof of this version first separates
infinitesimal characters by
\cite[V.3.1, pp.~82--84]{LabBC}. At fixed
finite level only finitely many terms then
remain, and elementary unramified functions
separate their Hecke systems. The compatibility
with multipliers needed here holds at split
infinite places by \cite[III.5.4--5, pp.~58--59]{LabBC}.
Consequently the induction through
\cite[VI.3.1 and VI.5.2, pp.~104,108]{LabBC}
is unnecessary, as observed on p.~105 there.
This distinction matters since the latter
proposition refers to the cyclic local factor
theorem. We use neither compatibility of mixed
normalizing factors nor an assertion of absolute
convergence of the full spectral expansion.

\proofstep{The ordinary and twisted spectral data}
By the spectral description just cited, on either
side the underlying representation is induced
from $m$ discrete factors on equal blocks.
Indeed the relevant Weyl permutation has no
fixed vector on the space of block coordinates
modulo the diagonal, so it has just one cycle.
The block factors are Speh representations by
\cite[pp.~605--606, \S I.11 and \S II.3]{MWres}.
The permutation combined with the field action
preserves the ordered data.

Consequently these
factors all have the same length $r$ and their
unitary cuspidal bases $\rho_i$ are identical
downstairs, or run through a single Galois orbit
with a common multiplicity upstairs. Their list
of cuspidal classes for computing all good roots is
\begin{equation}\label{eq:lab-list}
       \big[\,\rho_i\nu^{(r-1)/2-j}:
                    1\le i\le m,\ 0\le j<r\,\big].
\end{equation}
Here $\nu$ is the adelic absolute value of the
determinant. These are actual inducing data
before taking the Speh quotients. At spherical
places the quotient has the indicated roots.

Conversely the multisets of bases and the length
determine the representation, since unitary
induction is irreducible and independent of
order \cite[\S7.2, U(0) and Thm.~7.2, pp.~1130--1131]{BR}. In particular
a unitary cuspidal representation occurs, with a chosen extension
on the twisted side when the cuspidal representation is invariant.
Its discrete multiplicity is one, and proper
Levi terms cannot supply the same representation
since the lists \eqref{eq:lab-list} would disagree
by Theorem~\ref{th:strong}.

We give a multiplicity check on the rigidity in
\cite[VI.2.2, pp.~102--103]{LabBC}. Equal lists of
good powers downstairs imply equality of the good
roots of the two sums obtained by adding all their
twists by $X$. Indeed at $v$ a single root $\alpha$
contributes the polynomial
$(1-\alpha^{f_v}T^{f_v})^{l/f_v}$.
Theorem~\ref{th:strong} identifies the two enlarged
sums of cuspidal classes. Their largest real
exponent $(r-1)/2$ gives $r$, its multiplicity
$lm$ gives $m$, and a single term there gives
the base up to a twist by $X$.

This identifies
the two representations up to such a twist.
It avoids dropping a self-twist multiplicity in
a pole count. For example, at the largest shifted
boundary in a comparison of \eqref{eq:lab-list}
downstairs against the dual of its unitary base
$\rho$ with all $X$-twists, the order is
$m|\{\xi\in X:\rho\xi\simeq\rho\}|$ by the
partial-product theorem before
Theorem~\ref{th:strong}. Upstairs equality of
the good roots identifies the sums themselves
by the same theorem on multisets, hence the
length and the multiset of bases. This determines
the representation on the connected group.
Extensions of that representation only change the
twining operator by a scalar, and we fix one
operator in defining the discrete coefficient.

\begin{lemma}\label{lem:lab-match}
Every ordinary representation occurring in the
discrete distribution has a match upstairs
occurring in the twisted discrete distribution,
unique on the connected group. Conversely a
representation occurring upstairs has such a
match downstairs, unique up to $X$. The match
has the prescribed power relation almost everywhere
and is strict at every place. Strict means that
the twisted character on elements of regular norm
is a nonzero scalar multiple of the ordinary
character evaluated at the norm.
\end{lemma}

\begin{proof}
This is the split-at-infinity case of
\cite[VI.4.1, pp.~105--106]{LabBC}. We detail the
separation, to specify the exact part of the trace
comparison used here. Start downstairs, fix the
powered system outside a sufficiently large $S$,
and include at least one finite place in $S$.
Every contributing term downstairs is one of
the twists just found. Each such twist has the
same discrete coefficient
\cite[\S VI.2, p.~103]{LabBC}.

Indeed twisting
the automorphic spaces by a character of the
determinant commutes with the global intertwiners
under the induced identifications, since the
unipotents have determinant one and rational
permutation matrices have trivial global character.
All these twists have identical traces on
the selected functions by ordinary association
and the Weyl integration formula. The determinant
of a norm is a norm, and the local characters
of $X$ are trivial on these determinants. Thus
the ordinary sum is a nonzero multiple of a
single trace, provided the tests detect that trace.

At each finite place in $S$ choose a regular
norm with nonzero ordinary character. All elements
near one are norms by the power map on a small
neighborhood of one. The average over a small
compact open subgroup there has positive trace,
the dimension of the fixed space. The character
is locally integrable and the singular set has
measure zero, so such a norm exists
\cite[III.1.6--7, p.~48]{LabBC}. A sufficiently
small regular neighborhood of that point consists
of norms.

Indeed, on its torus the norm image is
open since it contains the $l$-th powers, and
conjugation of the regular torus is submersive
by the decomposition into the torus and the
nonfixed eigenspaces of the adjoint action.
Choose a test supported there with nonzero
trace and use \cite[I.7.1, III.4.1,
pp.~21--23,54--55]{LabBC}
to replace it by an equivalent test in a strongly
associated pair with regular support. Equivalence
keeps the ordinary orbital integrals and hence
the trace.

We specify the normalization in this construction. In the
notation of \cite[I.3, I.7.1, pp.~13, 22--23]{LabBC}, let
$J_L(\gamma,f)$ denote the normalized orbital integral.
On a regular torus chart use
\[
 f'(x^{-1}\gamma x)=\alpha_T(x)
     |\widetilde D^L(\gamma)|^{-1/2}J_L(\gamma,f).
\]
Thus the factor multiplying $\alpha_T$ in the formula on
p.~23 is the \emph{unnormalized} orbital integral.
The discriminant factor is smooth on the regular support.
For the Levi $M$ in which $T$ is elliptic, choose $\alpha_T$
of integral one on $T^0\backslash L^0$, supported in the
image of $M^0K$ and invariant under the finite Weyl group
of the chart. Indeed, in standard block coordinates the
normalizer acts modulo $M^0$ by permutations of equal blocks
represented in $K$, diagonally in the twisted case. Hence
averaging a compactly supported locally constant function
of integral one on this open set preserves its support
condition and integral. The formula descends to the chart.
Integration recovers $J_L(\gamma,f)$, while each nontrivial
primitive weight vanishes on $M^0K$ by \cite[I.3.1]{LabBC}.
Descent \cite[I.6.2]{LabBC} gives the other weighted identities.

At split infinite places choose
compact-type finite smooth tests of nonzero
trace, using a compact-type projection and a
smooth approximate identity. For instance,
sandwich the approximate identity between two
copies of the projection to an occurring type.
On its finite-dimensional image the resulting
operators approach the identity. Convolution
at a split place and
\cite[III.5.2--5, pp.~57--59]{LabBC} give
equivalent strongly associated tests compatible
with multipliers. Here the passage to smooth
tests in III.5.4--5 is needed, since a compact
type projection is initially a measure.

Thus a term with the prescribed Hecke eigenvalues
occurs upstairs. By rigidity it is unique on the
connected group. Starting upstairs instead,
a nonzero twisted character is detected on
the regular set at each finite place. To see
nonvanishing of the distribution, take a
nonzero finite-dimensional fixed space for a
small $\theta$-stable compact open subgroup.
The intertwiner is invertible on that space.
The Hecke algebra acts on it as the full matrix
algebra by irreducibility, so the trace pairing
with the intertwiner is nonzero
\cite[Ch.~1, Lemma~6.3, p.~52]{AC}.

Local
integrability \cite[Ch.~1, Prop.~2.2, pp.~11--12]{AC}
gives the assertion on the regular set. Use the
other direction of \cite[III.4.1]{LabBC} with
such a test. At split places the twisted trace is
proportional to the trace of a convolution on a
single factor, by the cyclic permutation of the
tensor factors. Thus the same construction at
infinity works. This gives a nonzero upstairs
term and hence a downstairs match.

\emph{Factoring the twisted trace.} On vectors fixed by the standard maximal
compacts outside $S$ (one-dimensional at each omitted place) the global
representation is the irreducible tensor of the factors over $S$, preserved
by the global operator. By Schur, any tensor of local intertwiners (one
permutation per split place) equals its restriction up to one scalar, which
can be put in one local operator, and has $l$-th power one if the operators
do.

\emph{Strictness.} Enlarge $S$ by any chosen place; rigidity gives no new
classes. Fixing nonzero matching traces elsewhere and varying the pair there
gives proportional traces on all strongly associated pairs of regular
support, hence strict lifting by \cite[III.2.1, III.4.2, pp.~50--51,55]{LabBC},
without identifying the scalar; at split places this is direct.
When varying the convolution pair at a split place, keep a pair
with regular support and nonzero traces at a different finite
place in $S$, enlarging $S$ if necessary. This retains the
regularity required in \cite[II.1.1]{LabBC}.

The upstairs component
is a tensor of $l$ copies of one irreducible
$\rho$, by invariance, with the cyclic permutation
as intertwiner up to scalar. Its twisted trace on
a decomposable test is proportional to
$\tr\rho(f_1*\cdots*f_l)$, by the finite matrix
identity for the trace of a tensor followed by
a cycle. Compact-type finite tests suffice for
this identity by admissibility. At infinity
the multiplier-compatible representatives above
allow the convolution test of
\cite[III.5.2--5]{LabBC} since both traces
depend only on ordinary or twisted orbital
integrals.

Equivalently the tensor is a strict
lift of $\rho$ by the convolution identity.
For precision, convolution with the other
$l-1$ factors approaching the identity gives
proportional traces on all compact-type finite
tests on one factor. One can sandwich those
approximate identities by the projection $e$ to
the finitely many types of the test and pass
to the limit on finite-dimensional spaces.

These traces identify the downstairs component
with $\rho$. Indeed for any finite sum of types
with projection $e$ the algebra $eC_c^\infty e$
acts irreducibly on each nonzero compressed space.
For a nonzero vector in it the span of group
translates is dense, and smoothing and projecting
back gives a dense subspace of a finite-dimensional
space. Choose a projection meeting both
representations. The image on the sum of the two
spaces is a finite-dimensional star algebra with
identity (use a compressed approximate identity).

Proportional nonzero traces force the same simple
summand to act, by the central idempotents, and
hence unitary equivalence on the compressed
spaces. Corresponding unit vectors have identical
matrix coefficients on the group by smoothing
point masses and compressing. Mapping their
translates to one another is isometric and
extends by density to a unitary equivalence.
\end{proof}

\begin{proposition}\label{prop:lab-up}
Each unitary cuspidal representation $\pi$ over $k$ has a unique
weak lift among unitary isobaric sums over $k'$.
It is a single orbit of distinct unitary cuspidal representations,
of size $|\{\xi\in X:\pi\xi\simeq\pi\}|$.
The components at split places are copies of
the original and at finite nonsplit places
satisfy the strict character identity of
Lemma~\ref{lem:lab-match}. Every invariant
unitary cuspidal representation upstairs descends to a unitary
cuspidal representation. More generally, if the product of an
orbit of $l$ distinct unitary cuspidal representations occurs
in the twisted discrete distribution, it
descends to a unitary cuspidal representation invariant under $X$.

The cuspidal descents in either case are unique
up to $X$.
\end{proposition}
\begin{proof}
For a match $P,Q$ in Lemma~\ref{lem:lab-match},
let $L^S$ denote products of partial functions
over \eqref{eq:lab-list}, and $S'$ the places over
$S$. Then
\begin{equation}\label{eq:lab-rs}
 L^{S'}(s,Q\times Q^\vee)
     =\prod_{\xi\in X}L^S(s,P\times(P\otimes\xi)^\vee).
\end{equation}
In fact a product $\alpha\beta^{-1}$ of a root and
an inverse root contributes the inverse polynomial
$(1-(\alpha\beta^{-1})^{f_v}T^{f_v})^{l/f_v}$ on
both sides. The rightmost real boundary of the
left product is $r_Q$, the Speh length upstairs.
The minimum shift is $1-r_Q$.

At this shift
each ordered pair of isomorphic unitary bases
contributes one pole and all remaining factors
have nonzero finite limits after the stated
normalization, by the result before
Theorem~\ref{th:strong}. The right side has
the corresponding boundary $r_P$ downstairs.
Taking real limits from the common half-plane
of convergence gives $r_Q=r_P$ and equality
of boundary orders
\begin{equation}\label{eq:lab-ord}
       \sum_\rho k_\rho^2=m_P^2 t,\qquad
       t=|\{\xi\in X:\rho_0\xi\simeq\rho_0\}|,
\end{equation}
where $k_\rho$ counts the upstairs blocks with
base $\rho$, and $\rho_0$ is the one downstairs
base. There are $m_P$ copies of it.

For $P=\pi$ cuspidal, $m_P=r_P=1$, so $r_Q=1$.
The left side of \eqref{eq:lab-ord} is the orbit
size times the square of the common multiplicity.
Since $t$ is one or prime, that multiplicity is
one and the orbit size is $t$. For the reverse
assertions the left side is one or $l$ and
$r_Q=1$, so $m_P=r_P=1$ and $t$ is respectively
one or $l$. The local assertions follow
directly from Lemma~\ref{lem:lab-match}.
Uniqueness follows from the rigidity argument
and, among arbitrary unitary isobaric sums upstairs, from
Theorem~\ref{th:strong}.
\end{proof}

\begin{corollary}\label{cor:lab-free}
Let $\Sigma$ be a unitary cuspidal representation of rank $d$ over
$k'$ with $l$ distinct conjugates. The product
of its conjugates occurs in the twisted discrete
distribution and descends to a unique unitary cuspidal representation
over $k$, fixed by $X$.
\end{corollary}
\begin{proof}
We give the noncancellation argument of
\cite[Ch.~3, pp.~207--209]{AC} using the global
intertwiners directly. Put $n=ld$. Remove the
common imaginary norm exponent on the connected
positive split center from all the conjugates.
They remain distinct on the determinant norm-one
group since they agree on the complementary
positive scalars.

In the discrete expansion of
\cite[\S II.2, p.~32]{LabBC} take the Levi
$M=\GL_d^l$ and its standard parabolic $P$.
For these cuspidal data a coarser discrete
factor would require repeated copies of the
same cuspidal base by \cite[pp.~605--606]{MWres}.
Thus only this Levi type occurs. Also
\eqref{eq:lab-list} and Theorem~\ref{th:strong}
exclude contributions to the same connected
representation from any other cuspidal data.

Write $A$ for an ordering of the $l$ conjugates,
$\mathcal H_A$ for its induced summand, and
$I_A$ for the representation on that space.
All $l!$ orderings occur once by cuspidal
multiplicity one. For the permutation $u$ put
\[
          U_u=M_{P\mid P}(u,0),\qquad
          (TF)(x)=F(\theta^{-1}x).
\]
We use Langlands' global functional equations
\cite[(7.2), Thm.~7.2(a), (7.4), pp.~34--35]{ArIntro}
for $\operatorname{Res}_{k'/\Q}\GL_n$.
The operators at parameter zero are regular and
unitary and satisfy $U_uU_v=U_{uv}$. They
intertwine $\mathcal H_A$ with
$\mathcal H_{uA}$ by the transport in
\cite[pp.~1292--1294, (1.1)--(1.5)]{ArDist}.

Moreover $TU_u=U_uT$. For parameters in the
domain of convergence, change variables by
$\theta$ in the global integral (7.2). The
rational block permutation, the parabolic and
height maps and the quotient measures on the
unipotents are preserved. Continue the identity
to zero. In this notation $\theta A$ denotes
the ordering obtained by transport by $T$.

For $s=w\theta$ the operator of
\cite[p.~32]{LabBC} at $g\theta$ is
$I(g)U_wT$. Indeed the left translation by the
inverse permutation representative transports
$P$ to $wP$, and its composition with
$M_{P\mid wP}(0)$ gives $M_{P\mid P}(w,0)$
by \cite[(1.4)--(1.5)]{ArDist}. Take permutation
matrices in the standard maximal compact at
every place. The height correction
$T_0-w^{-1}T_0$ is then zero, since the heights
of these matrices are zero.

In the trace, the
one term preserving $\mathcal H_A$ is the
unique $w_A$ with $w_A\theta A=A$, an $l$-cycle.
Put $D_A=U_{w_A}T$ on $\mathcal H_A$. It is a
unitary intertwiner with $D_A^l=1$ and
\[
     w_{uA}=uw_Au^{-1},\qquad
     D_{uA}=U_uD_AU_u^{-1}.
\]
Therefore the traces with test function inserted
agree for all orderings. Conjugating the Levi
by a permutation matrix gives the same trace
by the same transport formula.

There are $n!/((d!)^l l!)$ Levis containing
the diagonal torus of this type, with Weyl weight
$(d!)^l/n!$ each. The determinant of one minus
the cycle modulo the diagonal is $l$ as in
Section~\ref{sec:ell-cyclic}. Thus the combined
coefficient for the extension defined by $D_A$
is
\[
       \frac{n!}{(d!)^l l!}\frac{(d!)^l}{n!}
                \frac{l!}{l}=\frac1l .
\]
In particular it is nonzero. Proposition~\ref{prop:lab-up}
now gives the descent. Restoring the common
imaginary twist restores the original assertion.
Only same-field global functional equations of
the intertwiners entered the count.
\end{proof}

\section{Recovering the local transfer}\label{sec:grp1}

\sectionopening{In this section, we recover the local transfer from the global tests, fix the Whittaker normalization and prove an adjunction at a prescribed place.}

\subsection{Recovering the local transfer from the global tests}
\label{sec:ell-separate}

\sectionopening{In this subsection, we recover the local lift by
varying the global representations of Section~\ref{sec:ell-global} and
comparing their gamma factors.}

We now give a proof of the local support and
pair-factor rules which starts from the
\emph{global} comparison in
Lemma~\ref{lem:lab-match}. It does not require a
tempered local lifting theorem. The order is
important. Use the discrete terms of the trace
formula, their good roots, and the order comparison
\eqref{eq:lab-ord} to obtain a unitary isobaric sum upstairs. Keep strict character proportionality
at a marked supercuspidal place. All local
statements about general unitary isobaric sums will then
follow from the functional equations. We do not
use the elliptic product calculation in this proof.

\proofstep{Realizations}
Every prime cyclic $E/K$ occurs as $k'_w/k_v$
with $k'/k$ cyclic of the same degree, split at
infinity. For example take $T_0$ with completion
$K$ as at the start of Lemma~\ref{lem:globalize}
and adjoin a square root of an element negative
at all real places and close to one at this
finite place. This gives a totally imaginary
field $T$ with the same completion.

Over $T$
choose a monic polynomial close there to the
minimal polynomial of a generator of $E/K$.
Its local splitting field is $E$ by
\cite[Prop.~7.61]{Milne} and normality. In the
global splitting field $k'$ take the decomposition
group at one place $w$ above this place. It is
$\Gal(E/K)$, and its fixed field $k$ has completion
$K$ below $w$. Both fields are totally imaginary.

For any such marked extension, also for a given
one split at infinity, realize an arbitrary
unitary supercuspidal $\sigma$ of $\GL_n(K)$ as a
component at $v$ of a unitary cuspidal representation. Use the
Poincar\'e series argument in
Section~\ref{sec:global-two},
with just the Bernstein component of $(\GL_n,\sigma)$ at $v$.
Only the argument starting with the given local
representations is used, independently of the
preceding choice of auxiliary types.

The same determinant cut and the same shrinking
of the archimedean test prove nonvanishing, and
the factor at $v$ alone kills the constant terms.
Thus one obtains an unramified twist of $\sigma$.
It is unitary, so twisting by an imaginary power
of the global absolute value removes that twist.
For rank one one may also use
Lemma~\ref{lem:char} and an imaginary power.

By the global comparison the marked component
$\Pi$ upstairs is irreducible unitary and satisfies
\begin{equation}\label{eq:lab-strict}
         \widetilde\Theta_\Pi(g\theta)
                       =c_\sigma\Theta_\sigma(Ng),
                  \qquad c_\sigma\ne0
\end{equation}
for $g$ of regular norm. Here the global generator
restricts to the chosen local generator. For a
fixed local generator the underlying representation
is independent of all the choices of realizations,
by \cite[Ch.~1, Prop.~2.2 and Lemma~6.3,
pp.~11--12,52]{AC} on local integrability and
independence of twisted characters. It is also
independent of the generator.

In fact in a
fixed globalization the powered Hecke system
is unchanged and the upstairs unitary isobaric sum is
unique by Theorem~\ref{th:strong}. An isomorphism
of local field extensions transports the strict
identity, the norm and the chosen generator.
Independence of twisted characters and of the
generator therefore proves naturality of the
resulting representation for such isomorphisms.
Put $\mathcal B\sigma=P(\Pi)$ for now on unitary
supercuspidals. In rank one this is the norm
pullback by \eqref{eq:lab-strict}, evaluated
also at the identity to remove the scalar.

\proofstep{Separating the gamma factors}
At this stage allow \emph{any} two pairs of
nonempty unitary isobaric sums over the same marked
extension, each pair having the power relation
almost everywhere. Write $(P,T)$ and $(Q,U)$
for their local supercuspidal supports downstairs
and upstairs, of ranks $n$ and $m$ respectively.
For a local field $D$ let
\[
 G_D(s;A,C;\eta)
    =\prod_{\alpha\in A,\ \beta\in C}
                   \gamma_D(s,(\alpha\otimes\eta)\times\beta,\psi_D).
\]
Characters act on determinants. The additive
characters here are $\psi_K=\psi$ and
$\psi_E=\psi\circ\Tr_{E/K}$, with self-dual
measures. Multiplicativity on supercuspidal
support \cite[\S\S2.6,2.8, pp.~595--596]{Hen}
allows using sums throughout. For $\mu$ a
character of $K^\times$ put $\mu_E=\mu\circ N_{E/K}$.

\begin{proposition}\label{prop:lab-gamma}
For all such pairs and all $\mu$,
\begin{equation}\label{eq:lab-gamma}
  G_E(s;T,U;\mu_E)
   =\lambda_{E/K}(\psi)^{-nm}
       \prod_{\xi\in X_{E/K}}G_K(s;P,Q;\mu\xi).
\end{equation}
In particular for every $z\in\C$,
\begin{equation}\label{eq:lab-gram}
   [T\nu_E^z,U]=
           \sum_{\xi\in X_{E/K}}[P\nu_K^z,Q\xi].
\end{equation}
\end{proposition}

\begin{proof}
Start with the global trace character downstairs
and its composition with the trace upstairs.
Take the quotient of the following two products
of the global functional equations of
\cite[Thm.~2.1, pp.~9--11]{Cog}, in the convention
verified in Section~\ref{sec:completed}.
For every ordered pair of cuspidal summands of
the upstairs sums use the twist in the first
variable by $\chi\circ N_{k'/k}$. For every
ordered pair downstairs use in turn all the
twists $\chi\xi$ for $\xi\in X$. Here $\chi$
runs through finite-order Hecke characters of
$k$ trivial at infinity. The sums consist of
unitary cuspidal representations, so all the indicated functional
equations apply, including after twisting.

Fix the finite set of bad places \emph{before}
varying $\chi$. Include $v$, all finite places
of ramification of the extension or any of the sums,
failures of the good power relation, and places
of nonzero additive conductor. Outside this set
the two products of $L$-factors, of dual factors
and of epsilon factors agree separately, even
where $\chi$ ramifies. At split places we get
$l$ copies on both sides.

At a nonsplit good place the spherical characters upstairs are the norm
pullbacks of those downstairs, and the $l$ global characters give all of
$X_{E/K}$ locally. By reciprocity $\alpha\circ N$ corresponds to restriction,
so
\[
 \Ind_{W_E}^{W_K}\bigl(\alpha|_{W_E}\bigr)=\textstyle\bigoplus_{\xi\in X_{E/K}}\alpha\xi ,
\]
and \eqref{eq:lambda}, \eqref{eq:ind-cond}, \eqref{eq:ind-eps} for lines give
the comparison, the $\lambda$-factor being $1$ here by the unramified character formula for an additive character of conductor zero.

Group the local factors upstairs over each place
downstairs. The remaining finite gamma quotients
consequently have product independent of $\chi$
by the calculation of \eqref{eq:sep}. No
matching is used at the other bad places.
The infinite factors are fixed. At $v$ the
quotient is
\[
 \frac{G_E(s;T,U;\mu_E)}
      {\prod_{\xi\in X_{E/K}}G_K(s;P,Q;\mu\xi)}
       \qquad(\mu=\chi_v),
\]
since the decomposition group is the whole
cyclic group. It is rational in $q_K^{-s}$
and twisting by $\nu_K^z$ translates $s$ by
$z$ on both sides. Lemma~\ref{lem:char} and the
argument following it make this quotient
constant in $s$ and $\mu$.

To determine the constant, write $\omega_A$
for the product of the central characters of
a support $A$. We have
\[
 \omega_T=\omega_P\circ N_{E/K},\qquad
 \omega_U=\omega_Q\circ N_{E/K}.
\]
Indeed the corresponding global equalities
hold at all good places by multiplying the
roots. A Hecke character trivial outside
finitely many places is trivial everywhere,
by weak approximation and triviality on the
diagonal.

Take the two families of unitary characters
$(\alpha_1,\ldots,\alpha_n)=(\omega_P,1,\ldots,1)$
and $(\beta_1,\ldots,\beta_m)=(\omega_Q,1,\ldots,1)$
downstairs, and their norm pullbacks upstairs.
The original local products are generic by
unitary induction and the genericity of
cuspidal components. The replacements are
irreducible generic unitary principal series,
since no quotient of two unitary lines can
equal $\nu^{\pm1}$. They have the same ranks
and central characters as the originals.
For $\mu$ sufficiently ramified we may replace
the two original representations on each side
by these principal series in the gamma factors,
by \cite[Prop.~4.1 and \S4.2(1), pp.~326--327]{JS85}
as in Proposition~\ref{prop:autstab}.

There are
only finitely many twists $\xi$ to consider.
The conductor of $\mu_E$ tends to infinity with
that of $\mu$. For each fixed $h>0$ the norm of
$1+\mathfrak p_E^h$ contains the $l$-th powers
of all sufficiently deep units of $K$, hence an
open subgroup by the nonzero derivative of the
power map. One may choose $\mu$ of arbitrarily
large conductor by separating a nonidentity
element of a successive unit quotient by a
character and extending to $K^\times$.

For each $i,j$ apply the line induction formula
to $\alpha_i\beta_j\mu$. The quotient for this
pair is $\lambda_{E/K}(\psi)^{-1}$, including
at a ramified extension. Multiplication gives
the constant in \eqref{eq:lab-gamma}. This
calculation needs no comparison of linearizing
elements for ramified characters over different
fields.

Finally every nontrivial $\psi$ is obtained by
scaling the one used above by $a\in K^\times$.
By Lemma~\ref{lem:scalejp} the multiplier of the
displayed quotient is
$(\prod_{\xi\in X_{E/K}}\xi(a))^{-nm}$.
Indeed $|a|_E=|a|_K^l$ and $N_{E/K}a=a^l$,
so all the common central and absolute-value
factors cancel. The very same multiplier applies
to $\lambda_{E/K}(\psi)^{-nm}$ by its definition
and the line scaling law.

Apply \eqref{eq:lab-gamma} to the dual second sum with
$\mu=1$. Put
\[
 d(z)=[T\nu_E^z,U]-\sum_{\xi\in X_{E/K}}[P\nu_K^z,Q\xi].
\]
At $s=z$ the order of the quotient of the gamma products,
counting zeros positively, is $d(z)-d(z-1)$ by
Lemma~\ref{lem:super-pair-pole} (cf.~\cite[(2.5.1.1), p.~32]{Wed}). Indeed the inverse $L$-factors
give $d(z)$, the reflected factors give $-d(z-1)$ by duality,
and inversion permutes $X_{E/K}$. Epsilon factors have order
zero. The quotient is a nonzero constant, so $d$ has period
one. For $\Rea z$ sufficiently large all pairings vanish by
the real central exponents. This proves \eqref{eq:lab-gram}.
\end{proof}

\begin{theorem}\label{th:lab-single}
The support $\mathcal B\sigma$ of a unitary
supercuspidal consists of the distinct members
of one Galois orbit of unitary supercuspidals.
Their number is $|\{\xi\in X_{E/K}:\sigma\xi\simeq\sigma\}|$.
\end{theorem}
\begin{proof}
Put $T=\mathcal B\sigma$. For any nonzero
real $x$, \eqref{eq:lab-gram} gives
$[T\nu_E^x,T]=0$, since central absolute
values prevent a match downstairs. On the other
hand $T=\overline{T^\vee}$ by unitarity of the
upstairs representation. If $\tau\nu_E^u$ with
$\tau$ unitary and $u$ real occurs, so does
$\tau\nu_E^{-u}$. Taking $x=2u$ shows $u=0$.

Here every supercuspidal can be made unitary
by a real twist, since this makes its central
character unitary and the matrix coefficients
are compactly supported modulo the center.
In detail the coefficient map for a fixed
nonzero smooth linear form embeds the representation
in the square-integrable space with this central
character, giving the invariant positive form.
Thus $\Pi$ is the irreducible product of the
unitary summands of $T$. Indeed all inductions
of those constituents are irreducible by
\cite[Thm.~9.7]{Zel}.

Write $m_\tau$ for the multiplicities. The
same comparison at zero gives
\begin{equation}\label{eq:lab-squares}
       \sum_\tau m_\tau^2=
       |\{\xi\in X_{E/K}:\sigma\xi\simeq\sigma\}|
                     \in\{1,l\}.
\end{equation}
The multiset is $\theta$-invariant. A nonfixed
orbit has $l$ elements and so accounts for the
whole sum with multiplicity one. It remains to exclude a multiset of $h>1$
constituents counted with multiplicity, each fixed
individually by $\theta$.

\proofstep{The Jacquet trace cannot cancel}
Fix such a multiset and use the standard parabolic
$P_0$ with block sizes the ranks of the $h$
members, in some order. Choose intertwiners
$A_\tau$ implementing $\theta$ on each
distinct member, and $A$ on $\Pi$, all with
$l$-th power one. This is possible by
irreducibility and scalar rescaling, which
only changes the nonzero scalar in
\eqref{eq:lab-strict}. In the normalized
Jacquet module $r_{P_0}(\Pi)$ the geometric lemma cannot
split any supercuspidal factor.

There are $h$ factors and
$h$ nonempty blocks, hence one factor in each block.
Each distinct ordered choice
$C=(\tau_1,\ldots,\tau_h)$ respecting the ranks
gives the irreducible external product of these
entries, with multiplicity
\[
                    b=\prod_{\tau}m_\tau!.
\]
For each $\tau$, its occurrences can be assigned
to the prescribed blocks
in precisely $m_\tau!$ ways.

The resulting twisted Jacquet character is
\begin{equation}\label{eq:lab-socle}
       \sum_C c_C\prod_{j=1}^h
               \widetilde\Theta_{\tau_j}(g_j\theta).
\end{equation}
To calculate $c_C$, take the preserved successive
socles as in the proof of
Proposition~\ref{prop:ell-cyclic}. Each isotypic
space of type $C$ in a layer is now preserved.
There the operator is the tensor product of
the $A_{\tau_j}$ times an operator on the
multiplicity space, by Schur's lemma. The
latter has $l$-th power one since both the
full operator and the chosen tensor do.

Summing
the traces on these multiplicity spaces over
the layers, $c_C$ is a sum of exactly $b$
$l$-th roots of unity. By \eqref{eq:lab-squares}
every $m_\tau<l$, hence $l\nmid b$. A sum of
this many $l$-th roots cannot vanish. In fact,
writing the sum as a polynomial of degree at
most $l-1$ in a primitive root, vanishing would
make the polynomial a multiple of
$1+X+\cdots+X^{l-1}$, irreducible by Eisenstein
after $X\mapsto X+1$. Evaluation at one then
gives $l\mid b$. In particular every $c_C$
in \eqref{eq:lab-socle} is nonzero. This
argument uses no choice of signs in a filtration
by intertwining operators.

\proofstep{Separating the blocks}
For each rank in the multiset the twisted characters
of the distinct members are linearly independent
as functions on elements of regular norm whose
norm eigenvalues all have the same absolute value.
First, they are independent on the entire regular
set. For the finite family take a common small
$\theta$-stable compact open subgroup with
nonzero fixed spaces. The corresponding Hecke
modules are simple and pairwise inequivalent,
so the Hecke algebra acts onto the product of
their matrix algebras, as in the argument of
\cite[Ch.~1, Lemma~6.3, p.~52]{AC}.

Explicitly
its image is finite dimensional with a faithful
semisimple module, hence has zero radical,
with one simple factor per inequivalent module.
Testing against the nonzero intertwiners proves
distributional independence. The complement
of the regular set has measure zero, since it
is cut out by a nonzero discriminant polynomial
in $K$-coordinates. Use local integrability
\cite[Ch.~1, Prop.~2.2]{AC}.

Second, all these characters vanish when the
regular norm has eigenvalues of different
absolute values. Put the product norm into
$\GL_r(K)$ by twisted conjugation for the
rank $r$ being tested, and group the eigenvalues
in order of increasing absolute value. These
blocks are defined over $K$ by factoring the
characteristic polynomial into the corresponding
coprime factors. The twisted element commutes
with its $l$-th power, so the matrix part
preserves the blocks.

As in the ratio calculation
after \eqref{eq:ell-unique}, the contracting
parabolic is then proper with opposite obtained
from the inverse, and the associated Levi and
split center are those of the block decomposition.
The twisted Casselman formula
\cite[\S\S5.4,5.6,5.10, pp.~68,71--74,82--84]{LemTwist}
gives zero since a supercuspidal has zero proper
Jacquet modules. This proves the restricted
independence.

For each column choose a finite set of such
elements giving an invertible evaluation matrix
for the distinct characters of its rank. Such
a matrix exists since the evaluation vectors
span, by independence. In block $j$ multiply
every test element by $\varpi_K^{s_j}$ with
$s_1>\cdots>s_h$ sufficiently far apart.
The vector of values of each character in this matrix
is multiplied by its own nonzero central
character value at $\varpi_K^{s_j}$. Thus the
matrix stays invertible.

The gaps can be chosen
once for all the finitely many tests so that
the translated absolute values of the norm
eigenvalues are strictly increasing from block
to block for every tuple. The tensor product
of the evaluation matrices is invertible.
Consequently \eqref{eq:lab-socle}, whose
coefficient tensor is nonzero, is nonzero
at some translated tuple.

The whole block norm of this tuple is regular,
and the contracting parabolic is $P_0$, with
the prescribed Levi and split center on both
sides. The same character formula multiplies
\eqref{eq:lab-socle} by the nonzero modulus
factor, so the left side of \eqref{eq:lab-strict}
is nonzero. Its right side is zero by ordinary
Casselman, since $P_0$ is proper and $\sigma$
is supercuspidal. This excludes the last case
and proves the theorem.
\end{proof}

\proofstep{From singletons to arbitrary supports}
For a unitary character $\eta$ we have
$\mathcal B(\sigma\eta)=(\mathcal B\sigma)\eta_E$
by \eqref{eq:lab-strict} and twisted character
independence. Indeed the determinant of a
regular norm is the field norm of the determinant.
Duality holds by dualizing a global powered
match and using uniqueness of the upstairs sum.
Now extend to real powers by the twist rule
and to supports by addition. This commutes
with all smooth character twists since their
absolute values are real powers of the norm.
The map preserves degree and takes invariant
values. For every pair $(P,T)$ of supports
as in Proposition~\ref{prop:lab-gamma} we claim
\begin{equation}\label{eq:lab-recover}
                            T=\mathcal B P .
\end{equation}

To see this, \eqref{eq:lab-gram} can be used
with the first and second pairs separately
shifted by complex powers $\nu^a,\nu^b$,
by inserting $z+a-b$ in place of $z$. This
requires no extra globalization of nonunitary
data. Realize each supercuspidal entry of $P$
up to such a shift, \emph{over the very same
$k'/k$}, by the preceding Poincar\'e series
argument. Count repeated entries separately.
Add the resulting shifted comparisons. In the
squared norm of $T-\mathcal BP$ the three
pairings
\[
       [T,T],\qquad [T,\mathcal BP],\qquad
                   [\mathcal BP,\mathcal BP]
\]
each equal $\sum_{\xi\in X_{E/K}}[P,P\xi]$.

Thus the difference is zero. Applying the
same argument to arbitrary sums of shifted
singletons proves \eqref{eq:gram} for $\mathcal B$.
In particular the intersection criterion in
Lemma~\ref{lem:B} holds for it. These comparisons
work in every marked extension satisfying the
hypothesis at infinity because the singleton
values were proved independent of globalization.

\begin{theorem}\label{th:lab-local}
For any irreducible smooth representation $\pi$
over $K$ form $\mathcal L\pi$ as follows.
In its Langlands data replace each centered
segment $\St_d(\sigma)$, allowing any supercuspidal
center $\sigma$, by the list
$\St_d(\tau)$ for $\tau\in\mathcal B\sigma$,
retaining its length. Take the Langlands
quotient for the resulting data. Then
$P(\mathcal L\pi)=\mathcal B P(\pi)$.
In a global match of unitary isobaric sums as
above, if the downstairs component is $\pi$
the upstairs component is $\mathcal L\pi$.

For irreducibles $\pi,\pi'$ of ranks $n,m$
this map satisfies
\begin{align}
 L_E(s,\mathcal L\pi\times\mathcal L\pi')
   &=\prod_{\xi\in X_{E/K}}
                L_K(s,(\pi\otimes\xi)\times\pi'),
                    \label{eq:lab-L}\\
 \eps_E(s,\mathcal L\pi\times\mathcal L\pi',\psi_E)
   &=\lambda_{E/K}(\psi)^{-nm}
          \prod_{\xi\in X_{E/K}}
          \eps_K(s,(\pi\otimes\xi)\times\pi',\psi).
                    \label{eq:lab-eps}
\end{align}
\end{theorem}
\begin{proof}
Every term of a segment is a prescribed real
shift of its center. Hence the support formula
follows by the twist rule and the definition
on segments. Twists and contragredients commute
with the construction since these operations
act on the centers of the Langlands data.

In the global assertion the original component
is generic unitary. By Lemma~\ref{lem:swap}
the segment centers have real exponents in
$(-1/2,1/2)$, which are unchanged by the
replacement. No two new segments are linked.
Indeed on the same integral norm line their
center exponents differ by an integer if the
lengths have the same parity, and by a strict
half-integer otherwise. In the first case the
centers coincide and in the second case the
difference has absolute value $1/2$, with
length difference at least one.

The shorter
interval is contained in the longer in both
cases. Thus the lifted product is irreducible
generic by \cite[Thm.~9.7, p.~199]{Zel}.
The actual upstairs component is also generic
by the same theorem and irreducible unitary
induction from generic cuspidal components,
and has this support by \eqref{eq:lab-recover}.
A generic irreducible is determined by its
support.

Indeed on each integral norm line
the maximal intervals in a family of pairwise
unlinked segments are disjoint and nonadjacent
after identical intervals are identified.
They are therefore exactly the connected
components of the set with positive multiplicity
on that line. Subtract one copy of each such
interval and repeat to recover the whole
family. Apply \cite[Thm.~9.7(b)]{Zel}.
This proves the assertion at the marked place.

For supercuspidal pairs the proof of
\eqref{eq:ell-product} from the translated
support identity applies also to
$\mathcal B$. It uses only the pole formula for
supercuspidal pairs and the constant term one of the inverse
Euler polynomials. For segments of lengths $d,d'$ apply this
identity at
\[
 s+(d+d'-2)/2-j,\qquad 0\le j<\min(d,d'),
\]
and multiply, by \cite[\S2.6, p.~595]{Hen}. This gives
\eqref{eq:lab-L} for all irreducibles by the definition of
$\mathcal L$, independently of tempered lifting.
For gamma factors realize any two unitary
supercuspidals over the same marked extension.
Equation~\eqref{eq:lab-gamma} applies to them
and to their images. Translating $s$ gives
the same formula for arbitrary supercuspidals,
since the two real twists add.

Multiply this
identity over each pair of entries of
$P(\pi),P(\pi')$. The ranks multiply and
sum to $nm$, so multiplicativity on supports
gives the gamma identity with total power
$-nm$ of $\lambda_{E/K}(\psi)$. Divide by the
ratio of the reflected and forward $L$-functions
using \eqref{eq:lab-L} and its dual, obtaining
\eqref{eq:lab-eps}.
\end{proof}

\begin{corollary}\label{cor:lab-conductor}
Write $a_D(\alpha\times\beta)$ for the exponent
of $q_D^{-s}$ in the epsilon factor at additive
conductor zero. Put $f=f(E/K)$ and
$\delta=v_E(\mathfrak D_{E/K})$. Then
\begin{equation}\label{eq:lab-cond}
 f\,a_E(\mathcal L\pi\times\mathcal L\pi')+nm f\delta
       =\sum_{\xi\in X_{E/K}}
                        a_K((\pi\otimes\xi)\times\pi').
\end{equation}
For $E/K$ unramified the standard conductor is
unchanged. In this case $\mathcal L\pi$ is
spherical if and only if $\pi$ is spherical,
also for nongeneric quotients.
\end{corollary}
\begin{proof}
Take $\psi$ of conductor zero. The annihilator
of $\OO_E$ under the trace pairing for $\psi_E$
is the inverse different.

Thus the additive
exponent upstairs is $\delta$. By
Lemma~\ref{lem:scalejp} this adds $nm\delta$
to the epsilon exponent, also for Langlands
quotients by multiplication over their data.
Use $q_E=q_K^f$ and compare the monomials
in \eqref{eq:lab-eps}. If $E/K$ is unramified,
$f=l$, $\delta=0$, and all the $\xi$ are
unramified, so translate $s$ without changing
the exponents. Taking $\pi'=1$ proves the
standard conductor equality.

For the last statement, the spherical
classification \cite[(4.1.3), p.~40]{Wed}
requires exactly a list of length-one segments
with unramified character centers. Lengths
are preserved. An unramified character upstairs
is the norm pullback of an unramified character
downstairs, since one can take an $f$-th root
of its value on a uniformizer. If the image of
a singleton contains such a line, the intersection
criterion identifies that singleton with the
downstairs line up to an unramified character
in $X_{E/K}$. This proves necessity, and
sufficiency follows from the norm rule on lines.
\end{proof}

\proofstep{Scope of the construction}
The map $\mathcal L$ and formulas
\eqref{eq:lab-L}--\eqref{eq:lab-cond} have been
obtained without using a local lifting existence
theorem. For global applications of this
proof we need the infinite places to split.
The construction gives strict character
proportionality for the supercuspidals by
\eqref{eq:lab-strict}, and the actual local
components for the indicated global matches.
If one also uses the tempered lifting theorem
of Arthur and Clozel, then $\mathcal L\pi$ is
their cyclic lift for all $\pi$.

Indeed on
unitary supercuspidals the two lifts agree by
twisted character independence. The rest
follows from segment transport
\eqref{eq:ell-transport} and the definition by
Langlands quotients. This last identification
is separate from the preceding construction. We shall prove the
normalized identity itself in
Section~\ref{sec:lab-strict}. First we record
a separate interpolation argument for use when
starting with the tempered theorem.

\proofstep{Strict lifting and the standard modules}
At a finite nonsplit place the strict lift of a
generic unitarizable representation $\pi$ agrees
with $\pi_E$ as defined before Lemma~\ref{lem:B}.
This is the local step of \cite[Ch.~3, pp.~212--213]{AC}.
Here is a proof for the range in use, assuming only
the tempered lifting theorem with its compatibility
with induction. Write $\pi$ as its full induced
product of discrete series $\delta_i$ shifted by
real numbers $t_i$ of absolute value less than
$1/2$, by Lemma~\ref{lem:swap}. The tempered
lifts $(\delta_i)_E$ are products of discrete
series. After the same shifts all the resulting
blocks are pairwise unlinked by
Lemma~\ref{lem:swap}(2) and
\cite[Thm.~9.7, p.~199]{Zel}. Hence the whole
product is irreducible, and represents $\pi_E$.

To check the twisted character, vary the shifts
as independent unramified characters with values
$z_i$ on a uniformizer of $K$, and use their
pullbacks with values $z_i^{f(E/K)}$ upstairs.
Use the induced intertwiner, acting on each
$(\delta_i)_E$ by its Whittaker intertwiner.
When $|z_i|=1$ for all $i$ we have the character
identity by \cite[Ch.~1, Lemma~2.1, p.~11,
and \S6.2, pp.~52--53]{AC}.

Fix $g\theta$ of regular norm and the corresponding
ordinary representative $b$. Take sequences of
shrinking compact open neighborhoods of $g$ and
of $b$, and write $D_j(z)$ for the difference of
the two traces on their normalized indicators at
stage $j$. Each $D_j$ is a Laurent polynomial.
Indeed one may take each indicator bi-invariant
under a sufficiently small compact open group,
stable under the automorphism, and use its
fixed vectors in the compact model of induction.

The space is finite dimensional by admissibility
and independent of the parameters since all
unramified characters are trivial on compact
groups. The intertwiner is fixed in that model,
and the Iwasawa decompositions for translating
by a compact set involve only finitely many
determinant valuations, by local constancy.
Each gives a monomial. For every tuple on the
unit circles $D_j(z)=0$ for all sufficiently
large $j$ by local constancy of the characters
\cite[Ch.~1, Prop.~2.2, pp.~11--12]{AC}.
It follows that $D_j$ is the zero polynomial
for all sufficiently large $j$.

Indeed the
coefficients of all the polynomials generate
a countable field, and one can choose coordinates
on the circles successively transcendental over
that field and the previous coordinates. Evaluation
at this one tuple detects every nonzero polynomial.
Local constancy at the desired real shifts now
proves the character identity there. Thus this
irreducible induction and the strict lift have
proportional twisted characters on the regular
set. By local integrability and independence
\cite[Ch.~1, Prop.~2.2 and Lemma~6.3]{AC}
their underlying representations are isomorphic.

Under that same additional tempered lifting
theorem this also proves the local rule for base
change of a unitary isobaric sum. Lift each summand and
take the product. It is irreducible locally by
unitary induction. The same argument with
Lemma~\ref{lem:swap} groups the lifted blocks
in any order and identifies the product with the
local lift. Any other unitary isobaric sum with the prescribed
good roots agrees by Theorem~\ref{th:strong}.

\subsection{Fixing the Whittaker normalization}
\label{sec:lab-strict}

\sectionopening{In this subsection, we normalize the intertwining
operator by its action on Whittaker functionals and prove the
character identity of Theorem~\ref{th:lab-normal}.}

We give the scalar argument in the setting of
Sections~\ref{sec:ell-global}--\ref{sec:ell-separate}.
The strategy of using a cuspidal lift with
prescribed ramification and factoring its
global Whittaker operator comes from
Arthur and Clozel \cite[Ch.~1, \S6.3, pp.~54--56]{AC}.
Here the cuspidal representation will have spherical components at
\emph{all} other nonsplit places. We use a
nonzero spherical Hecke eigenvalue to ensure
cuspidality upstairs. The local central character
at the marked place can be arbitrary unitary.

\begin{lemma}\label{lem:lab-globalize}
Let $k'/k$ be as above, $v$ a finite nonsplit
place and $\delta$ a unitary discrete series of
$\GL_n(k_v)$. There is a unitary cuspidal representation $\pi$ over
$k$ with $\pi_v\simeq\delta$, spherical at every
other nonsplit place, and
$\pi\xi\not\simeq\pi$ for $1\ne\xi\in X$.
There is also such a cuspidal representation in the same rank with
$\pi_v$ spherical in place of the prescription
$\pi_v\simeq\delta$. Its spherical parameter
at $v$ need not be prescribed.
\end{lemma}
\begin{proof}
Choose distinct auxiliary finite places $u,y,t$
away from $v$, with $u$ unramified inert and
$y,t$ split, by Chebotarev \cite[Thm.~8.31]{Milne}.
Write $G=\GL_n$, $K_x=G(\OO_x)$ at finite places.
We use compactly supported smooth tests with
positive value at one, supported at finite places
where the determinant has valuation zero.

At $v$ use the generalized pseudo-coefficient of
Choiy \cite[Thm.~3.6 and Prop.~3.24, pp.~8--9,14]{Choiy}
for $\delta$ and the constant function one on its
unramified orbit. We recall the construction to
check the ordering of the induced classes and the
trace on generic representations. On the basis
of standard modules of the Grothendieck group
give the value one to each unramified twist
of $\delta$ and zero to every other basis
element. We allow complex unramified characters.
This functional kills every proper induction.

Indeed expand the data on each block into
standard modules, and write the tempered factors
as products of unitary discrete series. In the
Grothendieck group reorder all resulting factors
by decreasing real exponent
\cite[Thm.~1.9, p.~174]{Zel}. Grouping equal
exponents gives tempered factors by irreducibility
of tempered induction. Thus each product is the
class of a standard module with at least two
essentially discrete factors before grouping.
It cannot equal a single essentially discrete
basis element, by uniqueness of the Langlands
data and of the discrete data of tempered
induction \cite[(2.2.9), (2.3.6)--(2.3.9),
pp.~24--28]{Wed}.
The reordering is important since induction
in stages alone need not give standard order.

The functional is supported in the one
Bernstein component of $\delta$, since standard
modules and all their constituents lie in their
respective support components. On unramified
twists of a class for $G$ it is constant, and on
induction of unramified twists from a proper Levi
it is zero. Thus Bernstein--Deligne--Kazhdan
trace Paley--Wiener applies
\cite[Def.~3.1 and Props.~3.2,3.5, p.~8]{Choiy}.
The resulting function has positive value at one
by the cited Plancherel calculation, the formal
degree times the positive measure of the unitary
unramified orbit.

Cutting to determinant valuation
zero preserves this value and all the traces,
since the cut is the average of the unitary
unramified twists. Call the result $h_v$.
By \cite[(2.4.4), p.~29]{Wed}, on unitary
generic irreducibles its trace is one on the unitary
unramified orbit and zero elsewhere. Indeed a
unitarizable twist of a discrete series must have
unitary central character, which forces the real
shift to vanish. For the spherical version take
$h_v=\mathbf 1_{K_v}$.

At $u$ let
\[
 T=\mathbf 1_{K_u\diag(\varpi_u,1,\ldots,1)K_u},
 \qquad h_u=T^*\ast T,
 \qquad T^*(g)=\overline{T(g^{-1})}.
\]
Here $h_u(1)=\int |T|^2>0$. On unitary
irreducibles $h_u$ can be nonzero only for a
spherical component with nonzero $T$-eigenvalue.
The fixed line is one-dimensional. A nontrivial
$\xi\in X$ multiplies the eigenvalue by the
nontrivial root of unity $\xi_u(\varpi_u)$ since
Frobenius at $u$ generates the group. Such a
component precludes every nontrivial self-twist
in $X$.

At $y$ take $J=1+\varpi_y M_n(\OO_y)$, choose a
matrix $B$ with irreducible characteristic polynomial
over the residue field, for instance a companion
matrix, and take a nontrivial additive character
$\eta$ of that field. Put
\[
 \chi(1+\varpi_y A)=\eta(\tr(B\overline A)),
 \qquad h_y=\vol(J)^{-1}\mathbf 1_J\chi^{-1}.
\]
The reduction of $A$ adds under multiplication,
so this is the projector to the $\chi$-space.
For every proper parabolic radical $N$ and every
$g\in G(k_y)$,
\[
          \chi|_{J\cap g^{-1}Ng}\ne1.
\]
Indeed the flag defining $g^{-1}Ng$ admits an
adapted integral basis by taking its intersections
with $\OO_y^n$, which are saturated and split
successive direct summands.

In this basis
$\overline A$ can be any strictly upper block
matrix. If the character were trivial on them
all, the conjugate of $B$ would have zero blocks
below the diagonal by the trace pairing, since
a nonzero linear functional takes every value.
This contradicts irreducibility of its
characteristic polynomial. In rank one the
condition is empty.

Consequently $h_y$ kills every proper parabolic
induction as an operator. Evaluation of a
$\chi$-vector at $g$ would be unchanged by
right translations from $J\cap g^{-1}Ng$, which
act by that character. This also applies to the
adelic induced spaces, using the $y$-component
of the translating element. Moreover a smooth
automorphic form of this right type is cuspidal.
Its constant term along a proper radical is
left invariant by $N(\A_k)$, by integration on
$N(k)\backslash N(\A_k)$, and still of right
type $\chi$. The same evaluation proves that
this term is zero everywhere.

Let $S$ consist of $v,u,y$ and infinity. The
superscript $1$ on $G$ over a product of places
denotes the kernel of the product of determinant
absolute values. On $G(k_S)^1$ take $h_S$ to
be the product of our three tests with a smooth
compactly supported function positive at one
on $G(k_\infty)^1$, invariant on both sides
under a maximal compact subgroup, extended
by zero from the
open subgroup where each finite determinant
valuation is zero.

At $t$ use the indicator of
the principal congruence subgroup of level
$\pp_t^j$ and at all other places outside $S$
the maximal compact indicator. The geometric
limit of Finis, Lapid and M\"uller
\cite[\S3.1 and Cor.~3.3, pp.~9--11]{FLM} gives
\[
 \lim_{j\to\infty}
 J_{\rm tr}\big(h_S\otimes\mathbf 1_{K^S(\pp_t^j)}\big)
 =\vol\big(G(k)\backslash G(\A_k)^1\big)h_S(1)>0 .
\]
Here $J_{\rm tr}$ is Arthur's trace distribution,
the outside indicator is \emph{unnormalized}, and
the norm of the level tends to infinity through
ideals prime to $S$.

In the spectral expansion
\cite[\S\S4.2--4.3 and Thm.~4.1, pp.~18--20]{FLM} every
proper Levi term has the induced test operator
on the right of the intertwining operators.
This operator vanishes by the test at $y$.
Thus for each $j$ the distribution is exactly
the trace on the discrete spectrum. Only the
geometric limit and this trace class expansion
are needed here.

There is therefore a discrete summand with
nonzero trace. The smooth test gives a nonzero
smooth vector in that summand of right type
$\chi$, cuspidal by the constant term argument.
Its translates span a dense subspace of the
summand, so the summand lies in the closed
cuspidal subspace. Extend it trivially
across the connected positive split center.
On its restricted tensor product the tests
act separately. Indeed the archimedean group
of determinant norm one has direct complement
the common positive scalars, and our finite
supports have determinant norm one.

The local
traces at the three selected finite places must
be nonzero. To see this, the finite tests have
finite rank by admissibility, with one-dimensional
projections at almost all places up to Haar
normalization. A nonzero trace class tensor with
these factors has trace class remaining factor
by taking a nonzero matrix entry in the finite
factors, and its trace factors. All finite
components outside $S\cup\{t\}$ are spherical.
Since cuspidal components are generic, the
conditions follow up to a unitary unramified
twist at $v$. A global imaginary power of the
determinant norm removes this twist, preserving
sphericity elsewhere and the absence of
self-twists in $X$.
\end{proof}

\begin{lemma}\label{lem:lab-flag}
Let $P=MU$ be a standard parabolic over $K$.
Suppose admissible irreducible factors on the
blocks of $M(E)$ satisfy the twisted character
identity with factors on $M(K)$, with scalar one
and specified operators for $\theta$. Their full
normalized inductions satisfy the same identity
for the induced operator. If the inducing factors
upstairs are generic with Whittaker-normalized
operators and the induction upstairs is irreducible,
its operator is Whittaker-normalized.
\end{lemma}
\begin{proof}
We spell out the fixed flag argument used in
\cite[Ch.~1, Lemma~2.1 and \S6.2, pp.~11,53]{AC}.

Write $\tau$ for the tensor product on $M(E)$
and $A$ for the tensor of the intertwiners,
in the convention $A\tau(m)=\tau(\theta m)A$.
The induced operator is $f(x)\mapsto
A f(\theta^{-1}x)$. At $g\theta$ of regular norm
the twisted induced character is
\begin{equation}\label{eq:lab-flag}
 \sum_{x=F_g(x)}
 \frac{\delta_{P(E)}(m_x)^{1/2}
          \widetilde\Theta_{\tau}(m_x\theta)}
      {|\det_K(1-D_x F_g)|_K}.
\end{equation}
Here $x$ runs through the left cosets in
$P(E)\backslash\GL_n(E)$, written with local
sections $s_x$, $F_g(x)$ is the coset of
$\theta^{-1}(s_xg)$ and $m_x$ is the Levi
projection of $s_xg\theta(s_x)^{-1}$ at a
fixed point. The character in the numerator
uses $A$. The ordinary formula has $E=K$
and trivial field action.

To check the geometry, arrange by twisted
conjugation that $b=(g\theta)^l$ belongs to
$\GL_n(K)$. Indeed the product has characteristic
polynomial over $K$ by cyclic permutation, and
a regular semisimple matrix is conjugate to its
companion matrix. Now $g$ centralizes $b$, so
it preserves every $b$-stable flag over $E$.
This follows after splitting $b$, since all its
eigenlines are distinct. The fixed flags for
$F_g$ must be $b$-stable by taking the $l$-th
iterate, and hence must be $\theta$-stable.
Conversely these two conditions suffice.

They are exactly the scalar extensions of the
$b$-stable flags over $K$, as seen by writing
each subspace in reduced echelon form. There
are only finitely many. At such flags choose
$s_x$ over $K$. The block norms of $m_x$ are
then precisely the Levi blocks of $s_x b s_x^{-1}$.
In particular they are regular, and the modulus
in \eqref{eq:lab-flag} equals the ordinary
modulus by the determinant norm rule on the blocks.

After extension of scalars the tangent space of
the restriction of scalars of the flag variety
is a sum of $l$ tangent spaces. The derivative
cycles these spaces, with product around the
cycle the derivative of right translation by
$b$. As in the discriminant calculation before
Proposition~\ref{prop:ell-cyclic}, the determinant
of one minus this cycle is the determinant of
one minus the product on a single space.
The eigenvalues of the latter derivative are
ratios of distinct eigenvalues of $b$ in
different blocks, by the description of the
tangent space as the Lie algebra modulo the
parabolic. In particular the fixed points are
simple, and the denominators in the two formulas
are identical.

For completeness, compute \eqref{eq:lab-flag}
on a test supported sufficiently close to $g$.
Use finitely many disjoint compact open flag
charts with analytic sections, using the opposite
unipotent cells and their translates. For fixed
$x$ change the variable $h$ of integration to
$(p,x')$ by
\[
                 s_x h=p\theta(s_{x'}),\qquad
                 x'=F_h(x),\quad p\in P(E).
\]
Write $dh=\rho(x,p,x')\,dp\,dx'$ in local
coordinates with additive coordinate measures.
The resulting kernel from $x'$ to $x$ is the
integral in $p$ of the test times
$\rho\,\delta_{P(E)}(p)^{1/2}\tau(m)A$, where
$m$ is the Levi part of $p$.

The kernel is
locally constant with finite rank values.
Indeed the $p$-ranges lie in a common compact
set, and after integration in the radical the
smooth compact Levi tests are bi-invariant
under a common small open compact subgroup.
This follows by a finite partition into boxes
of local constancy. Admissibility gives finite
rank, so a further finite partition in the flag
variables gives the trace by integrating the
fiber traces on the diagonal. There the Levi
trace is evaluated by its character. Only
regular block norms occur for small enough
support by compactness of the flag variety
and the preceding description of the fixed
flags at $g$.

Near a diagonal point take $r=x'-x$ in flag
coordinates. In the variables $(x,h)$ the change
to $(r,h)$ has Jacobian $|\det_K(D_xF_h-1)|_K$.
In the variables $(x,p,x')$ the change to
$(x,p,r)$ has Jacobian one. Comparing the two
expressions for $dx\,dh$ at $r=0$ gives
\[
       \rho(x,p,x)\,dx\,dp
             =\frac{dh}{|\det_K(1-D_xF_h)|_K}
\]
on each branch of fixed points. These branches
exist by the inverse function theorem and
exhaust the fixed points for $h$ near $g$ by
compactness. This proves the formula, including
the ordinary version. The assumed block identities
now match the summands term by term.

Finally write $N$ for the upper unipotent group
and $\Psi$ for the character given by
$\psi\circ\Tr_{E/K}$ on the sum of the simple
entries. Choose the permutation $w$ for the
open cell $P w N$. Thus $w^{-1}$ is
increasing on each original Levi block, with
the blocks in reverse order. The stabilizer $N_0=N\cap w^{-1}Pw$
is carried onto the upper unipotent of the Levi,
and its character becomes the ordinary block
character. For functions supported on this cell
the integral
\[
 \int_{N_0(E)\backslash N(E)}
          \Lambda_M(f(wu))\Psi(u)^{-1}\,du
\]
uses the product Whittaker form $\Lambda_M$.

It has compact support on the quotient, is
nonzero by taking sections over a small open
set with nonzero fiber value, and is invariant
under the induced intertwiner since $\theta$
preserves the character, $w$ and the quotient
measure. This form extends equivariantly for
$(N,\Psi)$ to the whole induction. Indeed
twisted coinvariants are exact, being the
filtered limit of the character quotients for
compact open subgroups exhausting $N(E)$,
each exact by averaging.

One can take increasing
conjugates of the integral unipotent group by
powers of an expanding diagonal. Extend the
linear form from the resulting subspace of
coinvariants. By Whittaker uniqueness
\cite[\S1.4, p.~8]{Mat} the extended form
is invariant under the operator since its
restriction is nonzero and invariant. This is
the asserted normalization.
\end{proof}

\begin{theorem}\label{th:lab-normal}
For every prime cyclic $E/K$, every generator
$\theta$ and every generic unitarizable $\pi$
of $\GL_n(K)$,
\begin{equation}\label{eq:lab-whit}
 \widetilde\Theta_{\mathcal L\pi}(g\theta)
                  =\Theta_\pi(Ng)
 \quad\text{on the regular norm set},
\end{equation}
where the intertwiner upstairs preserves the
Whittaker form for $\psi\circ\Tr_{E/K}$.
In particular this holds for every tempered
$\pi$. For an arbitrary Langlands quotient the
corresponding identity holds on its full
standard modules, with the intertwiner induced
on the standard module upstairs.
\end{theorem}
\begin{proof}
On a $\theta$-invariant irreducible generic
representation the normalization is unique
by Schur's lemma and Whittaker uniqueness.
It has $l$-th power one. Changing $\psi$ by
$a\in K^\times$ transports the form by the
diagonal with entries $a^{n-1},\ldots,a,1$,
which commutes with the operator. This proves
independence of that choice.

First, for spherical generic unitary $\pi$
the equality holds even for a ramified extension.
All the cuspidal support entries are unramified
lines, so $\pi$ is their full induction by
genericity. Theorem~\ref{th:lab-local} and the
nonlinkage argument there give the full product
of their norm pullbacks upstairs. The identity
on lines and Lemma~\ref{lem:lab-flag} give
\eqref{eq:lab-whit}. The resulting operator acts
on functions in the compact picture by
$\theta^{-1}$ on the argument and fixes the
spherical vector, as is also clear by its value
at one.

Next let $\pi_v=\delta$ be a unitary discrete
series and realize $E/K$ as in
Section~\ref{sec:ell-separate}. Use the two
cuspidal representations $\pi,\pi^0$ in Lemma~\ref{lem:lab-globalize}
over this same $k$, writing a superscript zero
for the spherical comparison. Both lift to
cuspidal representations by Proposition~\ref{prop:lab-up}. Write
$\Pi,\Pi^0$ for these cuspidal representations. Theorem~\ref{th:lab-local}
identifies the nonsplit components and
Lemma~\ref{lem:lab-match} gives proportional
characters there. At split places the upstairs
components are copies of those downstairs.
We can make both split centers trivial by
imaginary twists for the discrete comparison.
Such twists leave all the character scalars
unchanged because the determinant absolute
value upstairs is the pullback of that
downstairs. They also preserve the normalized
operators.

The global operator on each lifted cuspidal representation is
$D\Phi(x)=\Phi(\theta^{-1}x)$, with coefficient
one in the discrete distribution for this
choice of extension. Indeed the cuspidal representation occurs
once and has no proper Levi contribution, and
the whole group term in the twisted trace
uses this action \cite[\S II.2 and VI.2,
pp.~31--33,101--102]{LabBC}. This operator
is the restricted tensor of the normalized
local ones. To see this, choose a nontrivial
additive character of $\A_k/k$ and use its
trace pullback.

The global Whittaker functional
at one is preserved by $D$ by change of variables
in the compact unipotent quotient. It is nonzero
by the injectivity of $W_1$ proved in
Proposition~\ref{prop:cusp-twist}. Applied to a nonzero
compact-finite pure tensor, this gives a right translate
on which the functional is nonzero. Such a translate is
still a pure smooth tensor.
It is continuous at fixed finite level by
\cite[Thms.~3.7,3.12,3.15,4.30]{GZ}.

Fixing
all but one variable, local uniqueness
\cite[\S1.4, p.~8]{Mat},
\cite[Cor.~8.3 and Thm.~9.2, pp.~182--185]{CHM}
makes it a multiple of the local Whittaker
form. This applies at infinity on smooth
vectors and at split places to each of the
$l$ equal factors with the same character.
Their cyclic permutation therefore preserves
the functional. At all but finitely many
places the spherical vectors are fixed, so
the restricted tensor operator exists and
preserves the global functional on pure
tensors by varying just finitely many factors.
It agrees with $D$ by irreducibility and the
nonvanishing of that functional. In particular
there is no undetermined global phase.

We compare traces using a common $S$ containing
the marked place, infinity and all exceptional
places for both pairs. At a finite $x\in S$
write $c_x$ for the scalar in the normalized
character identity, and set $c_x=1$ at split
places, where the operator is the permutation.
On a strongly associated regular pair the ratio
of the upstairs twisted trace to the downstairs
trace, when defined, has the form
\begin{equation}\label{eq:lab-dx}
                             d_x c_x
\end{equation}
with $d_x$ independent of the representations
and of the pair of tests. At split places use
the cyclic trace of convolution as in
Lemma~\ref{lem:lab-match}, including the
multiplier-compatible representatives at
infinity. Here $d_x$ just accounts for any
fixed measure convention in the convolution.

We include the local measure check for nonsplit
$x$ since the distinction between trace and
character constants is mentioned in
\cite[III.4.2, p.~55]{LabBC}. In local notation
at $x$ arrange $(g\theta)^l=b\in\GL_n(K)$
regular, so $g\in T(E)$ for $T=Z_{\GL_n}(b)$.
The twisted centralizer is $T(K)$, with the
same measure as on the ordinary side.
The regular norm class has exactly one twisted
class above it and the raw orbital integrals
agree, vanishing downstairs off norms
\cite[III.1.3, III.1.8, III.3.1, pp.~47--49,51]{LabBC}.
In III.1.8 Labesse uses the modified discriminant of
\cite[I.3, p.~13]{LabBC}, which removes the extra power of $l$.
For the Jacobian below we use the ordinary determinant on
the Lie algebra modulo the fixed subspace.

Compare the two regular conjugation charts
based on $g a\theta$ and $b a^l$ with $a$
in a sufficiently small neighborhood of one
in $T(K)$. The power map is injective there
with open image. Shrink to avoid all other
Weyl translates of the parameter neighborhood.
In the twisted chart the transverse Jacobian
is
\[
             |l|_K^n D^{\GL_n(K)}(b a^l)
\]
by the cycle determinant calculation before
Proposition~\ref{prop:ell-cyclic}, valid on
every regular torus. In the ordinary chart
the factor $|l|_K^n$ comes instead from the
parameter $a\mapsto a^l$ on the full torus of
dimension $n$.

Indeed the orbit derivatives
are one minus the respective adjoint actions
on the Lie algebra modulo the centralizer and
the parameter derivative in the torus is
multiplication by $l$ on the ordinary side,
the identity on the twisted side in translated
coordinates. These charts thus have equal
densities with quotient measures. There is
no elliptic central quotient in this
calculation. Covering the regular norm set
by such charts gives \eqref{eq:lab-dx}, with
$d_x=1$ for these compatible local measures.
In particular no choice depending on a
torus or on an individual representation
is involved.

Choose strongly associated tests at $S$ giving
nonzero traces as in Lemma~\ref{lem:lab-match},
separately for the two comparisons but with
the same measures. In each case the ordinary
terms are exactly the $l$ distinct twists
of the cuspidal representation by $X$, each with coefficient one
and equal trace. The twisted term is the one
lifted cuspidal representation, multiplied by $l$ in
\cite[VI.1.4(b), p.~99]{LabBC}. Cancelling $l$
and factoring the traces gives
\[
              \prod_{x\in S}d_x c_x=1,\qquad
              \prod_{x\in S}d_x c_x^0=1 .
\]
For $x\ne v$ the character scalars are one by
sphericity or splitting. Also $c_v^0=1$ by
sphericity. Division gives $c_v=1$. This proves
\eqref{eq:lab-whit} for every unitary discrete
series.

Finally complex unramified twists of discrete
series preserve the identity with the pulled
back twist. Apply Lemma~\ref{lem:lab-flag}
to these factors, grouping the upstairs
segments over each original block. At a common
real exponent their product is irreducible
after removing the shift by unitary induction,
so this gives precisely the standard modules
in the indicated order. For generic unitarizable
$\pi$ the full product is irreducible on both
sides by Lemma~\ref{lem:swap} and the nonlinkage
argument of Theorem~\ref{th:lab-local}, and
the operator has the prescribed normalization.
\end{proof}

\subsection{An adjunction at a prescribed place}
\label{sec:lab-adjoint}

\sectionopening{In this subsection, we compare the multiplicities for
induction and base change at a specified place. Lemma~\ref{lem:adjoint}
gives the required adjunction, including at a ramified
place.}

Let $L/F$ be cyclic of prime degree $l$. At a finite place $v$ with
one prolongation $w$ write $K=F_v$, $E=L_w$, $B=B_{E/K}$. Here
$[E:K]=l$, even when the extension is ramified. Write $P_v(A)$
for the local support of a unitary isobaric sum $A$ over $F$, and
likewise at $w$. In this section a unitary isobaric sum has unitary
cuspidal summands. Products of the local unitary factors are
irreducible by U(0), so supports add.

First we use strong cyclic lifting $\mathrm{BC}$ in
\cite[Ch.~3, Defs.~1.1--1.2, Thms.~4.2(c),5.1, pp.~199,202,212--213]{AC}.
On unitary isobaric sums use the isobaric sum of the lifts. Its support at $w$
is $BP_v(A)$ by Lemma~\ref{lem:B}. In particular these supports
are Galois invariant. Strong lifting is used at the specified place,
where a spherical calculation would not suffice. In the opposite
direction we need only automorphic induction $I$ at almost all
places \cite[Ch.~3, Def.~6.1, Thm.~6.2, pp.~215--217]{AC}.
We apply this theorem one prime-degree step at a time.
The prime-degree argument ends on p.~217 before Lemma~6.3.
Neither descent in composite degree nor a ramified local
induction formula is required here.

For clarity, if the upstairs cuspidal representation is invariant, the construction
takes all the cyclic twists of a cuspidal descent. Otherwise it
takes the cuspidal representation lifting to the orbit sum. These are unitary in
the unitary normalization of the factor. Equivalently this follows
by comparing absolute values of the central characters after
lifting, using \eqref{eq:ex}. In the invariant case the twists
have finite order. Apply this construction summand by summand.

\begin{lemma}\label{lem:adjoint}
For each such sum $Q$ over $L$ and any local support $S$ over $K$,
\[
  [P_v(I(Q)),S]=[P_w(Q),BS].
\]
\end{lemma}
\begin{proof}
Write $P=P_v(I(Q))$ and $T=P_w(Q)$. At good split places the
roots for induction concatenate the lists over that place. At good
inert places each root gives all its $l$-th roots, counted with
multiplicity. Hence twisting $I(Q)$ by any character of
$\Gal(L/F)$ preserves the good polynomials. Base change of $I(Q)$
has the polynomials of $\boxplus_{g\in\Gal(L/F)}Q^g$, since at
an inert place raising the new roots to the $l$-th power gives
$l$ copies of the original list.

At a split place each list is
the concatenation. By Theorem~\ref{th:strong} these equalities of
unitary isobaric sums hold everywhere. Its proof uses only the partial
Rankin products. The global characters restrict to all of
$X_{E/K}$ by local compatibility of reciprocity
\cite[Ch.~V, Prop.~5.2, Thm.~5.3, pp.~178--179]{CFT}
since the decomposition group is the whole group. Thus
\[
 P\otimes\xi=P\quad(\xi\in X_{E/K}),\qquad BP=\sum_g gT .
\]
Using \eqref{eq:gram}, then invariance of $BS$, gives
$l[P,S]=[BP,BS]=l[T,BS]$ as claimed.
\end{proof}

\proofstep{The adjunction from comparison at split infinity}
For the remainder of this subsection we give
a second proof and strengthen the conclusion.
We use the construction of
Sections~\ref{sec:ell-global}--\ref{sec:ell-separate}.
No normalization of a twisted character from
Section~\ref{sec:lab-strict} is needed. Impose
splitting at infinity for the global extension.
This allows arbitrary prime cyclic $E/K$ at the
marked finite place. In Lemma~\ref{lem:adjoint}
use $\mathcal B$ for $B$ and use
Proposition~\ref{prop:lab-up} and
Corollary~\ref{cor:lab-free} to construct the
two global operations by the same recipes.

To verify the good roots of $I(Q)$ it suffices
to take one cuspidal representation $Q$. Its lift back is the sum
of all conjugates of $Q$, with repetitions, and
$I(Q)$ is invariant under $X$. This follows
from the two recipes, the power rule and
Theorem~\ref{th:strong}. At a split place the
roots therefore concatenate, and at a good
inert place the $l$-th powers consist of $l$
copies of the given list.

Multiplication by
$l$-th roots of unity preserves the downstairs
list by the $X$-invariance. Each nonzero root
upstairs thus contributes exactly the full
list of its $l$-th roots downstairs, including
multiplicities. This proves the good rule for
induction. Now \eqref{eq:lab-recover} and
\eqref{eq:gram} for $\mathcal B$ give the
proof of Lemma~\ref{lem:adjoint} verbatim.

\begin{theorem}\label{th:lab-inverse}
Each Galois orbit of supercuspidals over $E$
occurs as $\mathcal B\sigma$ for a supercuspidal
over $K$. The set of all such $\sigma$ is a
single $X_{E/K}$-orbit of size $l$ divided by the
size of the given orbit. The image of
$\mathcal L$ on irreducibles is precisely the
invariant irreducibles upstairs. Descents are
obtained by independently descending each
orbit of segments, counting repetitions.

There is an additive map $\mathcal I$ on
supercuspidal supports over $E$ characterized by
\[
           [\mathcal I T,S]=[T,\mathcal B S].
\]
It multiplies rank by $l$. On Langlands data
apply this map to the centers, retaining each
length, then take the Langlands quotient.
Denote the resulting operation also by
$\mathcal I$. On the actual local components of
a global unitary isobaric sum $Q$ above and its induction,
\[
                    I(Q)_v=\mathcal I(Q_w).
\]
\end{theorem}

\begin{proof}
Take a unitary supercuspidal $\tau$ over $E$
and globalize it to a unitary cuspidal representation $Q$ over
the upper field by the one-place argument of
Section~\ref{sec:ell-separate}. Write
$P=P_v(I(Q))$. The previous calculation gives
\[
                  \mathcal B P=\sum_g\{g\tau\}.
\]
Some singleton in $P$ therefore has $\tau$
in its image. By Theorem~\ref{th:lab-single}
and the twist rule, this image is the orbit
of $\tau$ with each member occurring once.
Its preimages among singletons are exactly
the $X_{E/K}$-twists of this one by
\eqref{eq:gram}.

The stabilizer order equals
the size of the image orbit, proving the
count. Real twists give the statement for
all supercuspidals. The segment assertion
follows from uniqueness of the Langlands
data. In an invariant multiset all segments
in an orbit have the same multiplicity and
length and their centers form the corresponding
orbit with that multiplicity.

Define $\mathcal I\{\tau\}$ to be the sum of
these distinct preimages. The assertion on
pairings follows on singletons, hence in general.
If the orbit of $\tau$ has size $d$, each of the
$l/d$ preimages has rank $d\operatorname{rank}\tau$.
The construction commutes with duals and
field transport, and
\[
   \mathcal I(T\otimes\mu_E)=(\mathcal I T)\otimes\mu,
   \qquad
   \mathcal B\mathcal I T=\sum_g gT,\qquad
   \mathcal I\mathcal B S=\sum_{\xi\in X_{E/K}} S\xi .
\]
These formulas follow from the singleton
description or adjunction.

The real exponent
of a center is unchanged. Thus for a generic
unitarizable representation the transported segments
are unlinked by the same interval argument
as in Theorem~\ref{th:lab-local}. The component
$I(Q)_v$ is generic with the prescribed
supercuspidal support by
Lemma~\ref{lem:adjoint}. The uniqueness of
the generic irreducible with that support
identifies it with the indicated quotient.
\end{proof}

\begin{theorem}\label{th:lab-I-pairs}
For arbitrary smooth irreducibles $\pi$ of
rank $n$ over $K$ and $\tau$ of rank $m$ over
$E$, in the normalization of
Proposition~\ref{prop:ramind},
\begin{align}
 L_K(s,\pi\times\mathcal I\tau)
     &=L_E(s,\mathcal L\pi\times\tau),
                       \label{eq:lab-IL}\\
 \eps_K(s,\pi\times\mathcal I\tau,\psi)
     &=\lambda_{E/K}(\psi)^{nm}
          \eps_E(s,\mathcal L\pi\times\tau,\psi_E),
                       \label{eq:lab-Ieps}\\
 a_K(\pi\times\mathcal I\tau)
     &=f(E/K)\big(a_E(\mathcal L\pi\times\tau)
                       +nm\,v_E(\mathfrak D_{E/K})\big).
                       \label{eq:lab-Icond}
\end{align}
\end{theorem}
\begin{proof}
First take supercuspidal entries. At each $s$
the orders of the poles of the two $L$-factors
are the two pairings
\[
 [\{\pi\nu_K^s\},\mathcal I\{\tau^\vee\}],
 \qquad [\mathcal B\{\pi\nu_K^s\},\{\tau^\vee\}].
\]
Here the local products on each side are over
the lists of supercuspidals.

These products are
the actual quotient factors by multiplicativity
over the Langlands data. The pairings agree.
As in the proof of \eqref{eq:ell-product}
the reciprocal polynomials have constant
term one, so this gives \eqref{eq:lab-IL}.
For segments use the paired shifts displayed
after \eqref{eq:ell-product} and multiply over
the data to finish the proof for $L$.

For epsilon factors it is important to determine
the scalar before multiplying around an orbit.
The latter comparison alone could lose an
$l$-th root of unity. Take unitary supercuspidals
$\pi,\tau$ first. Choose unitary cuspidal representations $A,Q$
globalizing $\pi,\tau$ over the two fields
respectively. Let $A'$ be the global lift of $A$.
The central characters obey
\begin{equation}\label{eq:lab-Iomega}
 \omega_{\mathcal L\pi}=\omega_\pi\circ N_{E/K},
 \qquad
 \omega_{\mathcal I\tau}
          =\delta_{E/K}^{\,m}\omega_\tau|_{K^\times},
\end{equation}
where $\delta_{E/K}$ is the permutation sign
of the embeddings as in
Lemma~\ref{lem:weak-det}.

Indeed the global
equalities hold almost everywhere by taking
products of the roots. For induction, at a
split place this is the product of the
component characters. At an inert place the
product of all $l$-th roots of $\beta$ is
$(-1)^{l-1}\beta$, giving the indicated sign.
Weak approximation gives the global identities
and hence their localizations.

Use the global functional equations for the
sums $(A\otimes\chi,I(Q))$ over the lower
field and $(A'\otimes\chi_L,Q)$ over the
upper field, where $\chi$ runs over finite-order
Hecke characters trivial at infinity and
$\chi_L=\chi\circ N_{L/F}$. Take the global
trace additive characters. At good places the
$L$-factors, dual factors and epsilon factors
agree separately, even at newly ramified
twists. At split places this is concatenation.

At good inert places, for each unramified pair
of lines $\alpha$ downstairs and $\beta$ upstairs,
compare the Weil representations
\[
  (\alpha\chi_x)\otimes\Ind\beta
       =\Ind\big((\alpha\chi_x)_E\,\beta\big)
\]
in local notation. This follows in the translated
coset model of induction. On the left the
induced untwisted line has exactly the good
roots computed above and is unramified.
Therefore the comparison follows by the line
calculation and \eqref{eq:lambda}, since the
lambda factor is one here.

Take the excluded set before varying $\chi$
as in Proposition~\ref{prop:lab-gamma}, including
all failures of these good rules. By the same
separation of the two global functional equations
and Lemma~\ref{lem:char}, at the marked place
\[
 \frac{\gamma_K(s,(\pi\otimes\mu)\times
                             \mathcal I\tau,\psi)}
      {\gamma_E(s,((\mathcal L\pi)\otimes\mu_E)
                                    \times\tau,\psi_E)}
\]
is independent of $\mu$ and $s$, initially for
the given trace character. Indeed the ratio
is rational in $q_K^{-s}$ and a common
unramified twist translates $s$ on both sides,
as required in the argument after \eqref{eq:sep}.

Choose $\mu,c$ downstairs of sufficiently
large even conductor as in
Proposition~\ref{prop:stable}. By
\eqref{eq:automstable} on each supercuspidal
pair, the numerator is
\[
       (\omega_\pi^{lm}\omega_{\mathcal I\tau}^n)(c)
                              \gamma_K(s,\mu,\psi)^{lnm}.
\]
Upstairs the conductor of $\mu_E$ is arbitrarily
large, by the norm calculation in that proposition.
By \cite[Prop.~4.1 and \S4.2(1), pp.~326--327]{JS85}
replace the whole pair in the denominator by
principal series with respective line lists
$\alpha_{i,E}$ and $\beta_j$, where
\[
 (\alpha_i)=(\omega_\pi,1,\ldots,1),\qquad
 (\beta_j)=(\omega_\tau,1,\ldots,1)
\]
of lengths $n,m$. They have the required
central characters by \eqref{eq:lab-Iomega},
are unitary and generic, and the original
pairs are generic as well.

As in the proof
of Proposition~\ref{prop:autstab}, one may
scale $\psi_E$ to conductor zero first.
The matched ranks and central characters give
identical scaling factors. Consider the
semisimple Weil module downstairs
\[
               V=\bigoplus_{i,j}
                       \alpha_i\otimes\Ind_{W_E}^{W_K}\beta_j
\]
with reciprocity understood. By the determinant
calculation of Lemma~\ref{lem:weak-det},
$\Delta_V=\omega_\pi^{lm}\omega_{\mathcal I\tau}^n$.
Thus Proposition~\ref{prop:stable} identifies
the numerator with $\gamma_K(s,V\otimes\mu,\psi)$.
The projection formula and \eqref{eq:lambda}
identify this in turn with the denominator
times $\lambda_{E/K}(\psi)^{nm}$. The linearizing
element for the high twist was needed only
downstairs. In particular no parity condition
is imposed on the conductor upstairs.

Now scale the additive character by $a\in K^\times$.
The central multiplier for the quotient is
$\delta_{E/K}(a)^{nm}$ by \eqref{eq:lab-Iomega}
and Lemma~\ref{lem:scalejp}, since
$N_{E/K}a=a^l$ and $|a|_E=|a|_K^l$. The
absolute values cancel. This is also the
multiplier of $\lambda_{E/K}(\psi)^{nm}$ by
its definition and \eqref{eq:scale}. This
proves the gamma identity for every $\psi$.
Continue to general supercuspidals by real
shifts. On arbitrary Langlands quotients
multiply over supercuspidal supports for
gamma factors, then use \eqref{eq:lab-IL}
and its dual to obtain \eqref{eq:lab-Ieps}.
Taking $\psi$ of conductor zero and comparing
monomial exponents as in
Corollary~\ref{cor:lab-conductor} gives
\eqref{eq:lab-Icond}.
\end{proof}

\begin{corollary}\label{cor:lab-tower}
For any finite extension $H/K$ admitting a tower
of prime cyclic steps, the composites
$\mathcal B_{H/K}$ and $\mathcal I_{H/K}$ on
supports and the corresponding operations on
Langlands data are independent of that tower.
Equations~\eqref{eq:lab-IL}--\eqref{eq:lab-Icond}
hold with $E=H$. For two such extensions
$H,L$ in a common finite Galois extension $D/K$,
put $\Gamma=\Gal(D/K)$,
$\Gamma_H=\Gal(D/H)$ and $\Gamma_L=\Gal(D/L)$.
On supports one has
\begin{equation}\label{eq:lab-double}
 \mathcal B_{L/K}\mathcal I_{H/K} T
  =
  \sum_{g\in\Gamma_L\backslash\Gamma/\Gamma_H}
     \mathcal I_{C_g/L}\,
     \mathcal B_{C_g/gH}(gT),\qquad C_g=L(gH).
\end{equation}
The right side uses one representative per
double coset.
\end{corollary}

\begin{proof}
As in Section~\ref{sec:ell-separate}, take the
global splitting field of a polynomial over a
totally imaginary field with local splitting
field $D$ and take as global base the fixed
field of the selected decomposition group.
The latter identifies with $\Gamma$. This gives
a global Galois extension with that entire group
as decomposition group and with all intermediate
completions the prescribed fields. All infinite
places split. A local tower therefore lifts to
a tower of global prime cyclic steps with the
same degrees.

A unitary supercuspidal over $K$
can be globalized over the common base.
Lifting the resulting cuspidal representation to the global field
for $H$ by any tower gives the same unitary isobaric sum
by Theorem~\ref{th:strong}, since the powers on
good roots multiply by transitivity of residue
degrees. By \eqref{eq:lab-recover} this proves
tower independence on each such singleton.
Real shifts and addition give the result for
$\mathcal B$, and taking the transpose gives
it for $\mathcal I$. Both leave the lengths in
the segment operation unchanged, so this proves
the claim for the quotients.

To iterate the factor equations, for
$K\subset M\subset H$ note that
\[
 \lambda_{H/K}(\psi)
  =\lambda_{M/K}(\psi)^{[H:M]}
             \lambda_{H/M}(\psi_M).
\]
Indeed apply Proposition~\ref{prop:ramind}
successively to the trivial character over
$H$ using transitivity of induction, given by
the product of coset representatives. The power
$[H:M]$ is precisely the rank multiplier in
$\mathcal I_{H/M}$. Traces compose and the
conductor formula follows again by comparison
of epsilon exponents.

For \eqref{eq:lab-double}, base extension of
each prime cyclic step is either split or
prime cyclic, so the towers on the right
exist by forming composita and omitting
repetitions. The same holds globally, with
the very same subgroup intersections. Globalize
a unitary supercuspidal entry of $T$ as a cuspidal representation
over the field corresponding to $H$. Apply the
two recipes of the formula first to global
unitary isobaric sums. At a common good place of the
base, model the induction rule by a direct sum
over embeddings of the inducing field.

On
the cycle corresponding to a place above it
of residue degree $a$, put a copy of the
upper root space at each of the $a$ positions.
Act by the cyclic shift with the given diagonal
matrix on the last arrow and identity on the
other arrows. Each root $\beta$ contributes
$1-\beta X^a$ to the characteristic polynomial
in the convention $\det(1-X\,\Frob)$.
This model iterates by arranging a cycle of
cycles, multiplying the residue degrees.
Restriction to a place of the field for $L$
takes the power of this shift given by its
residue degree.

More explicitly, fix one prolongation to
the global field for $D$ and let $s\in\Gamma$
be its geometric Frobenius. Index the embeddings
by $\Gamma/\Gamma_H$ and $\Gamma/\Gamma_L$.
For a place of the latter field represented
by a cycle of length $b$, choose a point of
that cycle. Over that point the action on
the first set is by $s^b$. The pairs in the
two embedding sets lie in $\Gamma$-orbits
with representatives $(g\Gamma_H,\Gamma_L)$
and stabilizers
$g\Gamma_Hg^{-1}\cap\Gamma_L$, hence are the
embeddings of the various composita on the
right side of \eqref{eq:lab-double}.

Each
$s^b$-cycle of length $r$ on the first set
gives an $s$-cycle of pairs of length $br$.
If its first projection has length $a$, the
matrix on returning around the pairs is the
original matrix raised to $br/a$. This is
exactly lifting from the first projection to
the compositum, followed by induction over
the chosen place of the second field, with
cycle length $r$. Thus both global sums have
the same good roots. Theorem~\ref{th:strong}
identifies them. At the marked place take
supports by \eqref{eq:lab-recover} and
Theorem~\ref{th:lab-inverse}, using naturality
under the field identifications. This proves
the formula for a unitary singleton and hence
for all $T$ by shifts and addition.
\end{proof}

In particular, taking $H=L$ Galois, the sum
in \eqref{eq:lab-double} is the sum of the
Galois translates. The proof of this assertion
and of tower independence uses neither
a numerical theorem nor the assertion that
every supercuspidal eventually becomes a
product of characters. We have restricted
the statement to extensions admitting the
specified towers. A subgroup of a solvable
group need not be subnormal.

Applying \eqref{eq:lab-double} to each center
separately gives the same identity on Langlands
data, with each length retained. The sum on the
right then means concatenation of the data
followed by the Langlands quotient.

\begin{corollary}\label{cor:lab-Galois}
Let $H/K$ be finite Galois, with group $\Gamma$.
For each supercuspidal $\sigma$ over $K$ there
are a single $\Gamma$-orbit $O$ of supercuspidals
over $H$ and a positive integer $e_\sigma$ with
\[
 \mathcal B_{H/K}\sigma=e_\sigma\sum_{\tau\in O}\{\tau\}.
\]
For each $O$ and $\tau\in O$ one has
\begin{equation}\label{eq:lab-squares-G}
 \sum_{\sigma\mapsto O}e_\sigma^2
      =|\operatorname{Stab}_{\Gamma}\tau|,
 \qquad
 \mathcal I_{H/K}\tau
      =\sum_{\sigma\mapsto O}e_\sigma\{\sigma\}.
\end{equation}
In particular a free orbit has a unique
singleton preimage, with multiplicity one.

An invariant list of segments descends exactly
when, for each length and each orbit of
centers, the common multiplicity is a
nonnegative integer combination of the
corresponding $e_\sigma$.
\end{corollary}
\begin{proof}
There is a prime cyclic tower by solvability
\cite[Cor.~7.59]{Milne}. Transporting it by
an element of $\Gamma$ does not change the
map by naturality and
Corollary~\ref{cor:lab-tower}. Its columns are
therefore invariant. In the singleton bases
let $A$ be the matrix of $\mathcal B_{H/K}$.
We have $A_{\tau,\pi}\in\Z_{\ge0}$.

For either index fixed,
only finitely many entries are nonzero by adjunction and the
finite rank of each transfer. By
\eqref{eq:lab-double},
\[
                      AA^{\mathsf t}=\sum_{g\in\Gamma}g .
\]
If $\tau$ and $\tau'$ lie in distinct orbits, then
$\sum_\pi A_{\tau,\pi}A_{\tau',\pi}=0$. Hence their supports are disjoint.
Each column is nonempty by degree preservation,
so it consists of a positive multiplicity
on just one orbit. The diagonal entry for
$\tau$ and transposition give
\eqref{eq:lab-squares-G}. The last assertion
follows by choosing downstairs segments of
the indicated length for each copy of each
summand of the required multiplicity.
\end{proof}

\proofstep{Lifting pairs of tests}
One may also use base change directly in the descent of
Section~\ref{sec:recognition}. For a weak match over $F$, replace
each inducing field $H$ by the field factors $C$ of $H\otimes_F L$
and each character by its pullbacks under $N_{C/H}$. Over $w$ this
replaces the Weil representation by its restriction. Indeed the
$W_E$-orbits on the coset lines are the embeddings of the various
completed field factors, grouped by factor, and restriction to a
stabilizer is composition with the norm by Lemma~\ref{lem:art}.

This is the version for a single family of \eqref{eq:mackey}. At good places
restriction raises Frobenius to the local residue degree, precisely
the rule for cyclic lifting. Thus the lifted sum and these fields
again form one weak match, without any matching of the individual
cuspidal summands. Lemma~\ref{lem:common} can be used upstairs on
any finite list containing such lifts. Additivity, duality and
the twist rule of Lemma~\ref{lem:B} extend this assertion to
generated pairs, including positive cancellation since both
operations take genuine objects to genuine objects.

\section{Termination and prescribed characters}\label{sec:grp2}

\sectionopening{In this section, we relate termination to the regular representation, treat supercuspidal classes with a prescribed character after base change, and give a rank argument for wild terms.}

\subsection{Termination and the regular representation}

\sectionopening{In this subsection, we explain how the termination
assertion of Lemma~\ref{lem:stop} reduces the supercuspidal comparison
to characters in a finite Galois extension.}

\begin{lemma}\label{lem:stop}
For any finite list of supercuspidals over $K$ there is a finite
Galois extension $M/K$ and a tower
$K=K_0\subset K_1\subset\cdots\subset K_r=M$
of cyclic prime steps for which the composite $B_*$ sends each
singleton on the list to a multiset of unramified characters.
\end{lemma}
\begin{proof}
We adapt the opening of the proof of Theorem~12.3 in
\cite[p.~31]{Sch} to a finite list. Use only the preliminary
semisimple Weil module $\varsigma(\pi)$ of
\cite[Thm.~1.2(a),(b), p.~3, Thm.~12.1(i),(ii),(iv),(v),
pp.~30--31]{Sch}. We give the restriction argument for (iv)
below, following the proof of Theorem~\ref{th:tower}.

In the notation there this is $\sigma(\pi)$, obtained from that
paper's $\mathrm{rec}(\pi)$ by the twist $(1-n)/2$ in rank $n$.
Part (ii) gives additivity on supercuspidal support. Part (iv)
gives restriction for the cyclic lift of a supercuspidal. By
applying the latter to each term separately, additivity gives
\[
 \varsigma(B_{E/K}P)=\varsigma(P)|_{W_E}.
\]
Only the stated supercuspidal case of (iv) has been used.
No irreducibility assertion for $\varsigma(\pi)$ enters here.

Choose an open normal subgroup of $G_K$ whose intersection with
inertia kills all these Weil modules. Such a subgroup exists, since
the kernels on inertia are open and the intersections of open normal
subgroups with inertia form a neighborhood basis of $1$.
Let $M$ be the fixed field. Its Galois group is solvable by
\cite[Cor.~7.59]{Milne}. A composition series gives the required
tower since each simple solvable factor is cyclic of prime order.
By iteration and $I_M=G_M\cap I_K$, the dimension of
inertia invariants of the lifted class is the original total
rank. Taking invariants is additive here by averaging over
a finite quotient. By the proof of \cite[Thm.~12.1(v),
pp.~30--31]{Sch} a supercuspidal of rank greater than one
contributes zero to this dimension. A character contributes
one precisely when unramified, by part (i). Since the sum of
the terminal ranks is unchanged, every term must be an
unramified line.
\end{proof}

\proofstep{A second proof of Lemma~\ref{lem:stop} from Henniart's cyclic base change theorem}
The following argument uses neither \cite{Sch} nor the book of
Harris and Taylor, and no Langlands correspondence for $\GL_n$ is
invoked in it or in the cited statements. By Henniart
\cite[\S1, Th\'eor\`eme, pp.~138--139]{Hen90},
for every supercuspidal $\pi$ of
$\GL_n(F)$, $n\ge2$, over a finite extension $F$ of $\Q_p$, there is a
finite chain $F=K_0\subset K_1\subset\cdots\subset K_r$ with each
$K_{i+1}/K_i$ cyclic such that the representation of $\GL_n(K_r)$
obtained from $\pi$ by successive cyclic base change is not
supercuspidal.

Here base change goes from $K_i$ to $K_{i+1}$.
The order of the two fields in the last line of the printed
theorem is reversed, as is seen from both summaries on p.~138
and the terminal group $\GL_n(K_r)$ on p.~139.
The paragraph following the theorem even allows $K_r/F$
Galois with terminal representation the normalized induction
of $\chi\otimes\cdots\otimes\chi$ from the upper triangular
Borel for one unramified character $\chi$ of $K_r^\times$.
Only the loss of supercuspidality is needed here.
For the statement with $n\ge2$ see also
\cite[\S3.2, proof of the lemma, p.~545]{BHK} and
\cite[Thm.~1.1 and discussion, pp.~2--3]{HarInc}.
We treat rank one separately by local class field theory.
The other theorems are the transitivity of cyclic base change
\cite[Prop.~6.6, p.~519]{Num}, proved there by a global argument
following \cite{AC} and independent of the numerical theorem of that
paper, and Lemma~\ref{lem:B}.

First, each cyclic step may be refined into steps of prime degree.
Indeed if $E/L$ is cyclic and $L\subset L_1\subset E$, then
\cite[Prop.~6.6]{Num} gives that base change from $L$ to $E$ equals
base change from $L$ to $L_1$ followed by base change from $L_1$ to
$E$; by induction on $[E:L]$ any refinement into prime steps
produces the same representation.

By Lemma~\ref{lem:B} the composite
$B_*$ along the refined chain sends $\{\pi\}$ to the support of this
representation. Stop at the first prime step after which the lift
is not supercuspidal. Before it all lifts are supercuspidal of rank
$n$; after it the lift is irreducible and not supercuspidal, so
every member of its support has rank less than $n$.

Now take the finite list and the multiset $\Sigma$ of all members of
all supports, initially the list itself. While $\Sigma$ contains a
member of rank greater than one, choose one, $\sigma$, of maximal rank
$m$ over the current field $L$, and extend the tower by a prime chain
for $\sigma$ as above. Replace $\Sigma$ by the multiset sum of the $B_*$-images
of its members.

By additivity and preservation of degree in
Lemma~\ref{lem:B}, each member of rank $m'$ is replaced by members of
rank at most $m'$, the member $\sigma$ by members of rank less than
$m$, and a character $\chi$ by $\chi\circ N$, by the twist rule of
that lemma applied in rank one, since the cyclic lift of the trivial
character is trivial. Hence the pair formed by the maximal
rank and the number of members attaining it decreases
lexicographically, and the process stops with $\Sigma$ consisting of
characters.

Each character is an unramified character times a
finite-order character $\chi_0$ with $\chi_0(\varpi)=1$. Adjoin the
abelian extension cut out by the kernels of the finitely many
$\chi_0$, refined into cyclic steps of prime degree through a
composition series of its Galois group. Every $\chi_0\circ N$ is then
trivial, by the norm characterization \eqref{eq:artnorm}, and
unramified characters remain unramified. Finally let $M$ be the
Galois closure over $K$ of the top field $K_r$.

It is obtained from
$K$ by successive abelian extensions: the Galois closure of $K_{i+1}$
is the compositum of the conjugates of $K_{i+1}$, each abelian over a
conjugate of $K_i$ contained in the Galois closure of $K_i$, hence
abelian over that closure after composition with it. So $\Gal(M/K)$ is solvable and $M/K_r$ refines into cyclic
steps of prime degree, along which unramified characters stay
unramified. This proves Lemma~\ref{lem:stop} again. The status of this proof
is as follows.

The cited statements of \cite{BHK}, \cite{Num} and
\cite{AC} are checked in their texts and do not use a Langlands
correspondence for $\GL_n$. According to \cite[abstract and p.~3]{HarInc}, Henniart derived the theorem
from the numerical correspondence of \cite{Num}, whose proof uses,
among other theorems, the Jacquet--Langlands correspondence of
Deligne--Kazhdan--Vign\'eras and Rogawski, Kazhdan's close fields and
Laumon's local Fourier transform, but no Langlands correspondence
for $\GL_n$.

\proofstep{Derivation of the splitting step from the numerical theorem}
We give a proof of the assertion used above from the earlier
paper \cite{Num}. This also specifies the limited compatibility
with base change needed from the numerical construction.

Fix $n>1$ and a conductor exponent $a$. Let $\mathcal R$ and
$\mathcal P$ consist respectively of the unramified twist orbits
of irreducible Weil representations and of supercuspidals of
rank $n$ and conductor $a$ over $K$. Then
\[
                 |\mathcal R|=|\mathcal P|<\infty .
\]
Indeed \cite[Thm.~1.2, p.~498]{Num} gives an equivariant
bijection preserving conductors. On the automorphic side every
orbit has a representative whose central character is trivial
on $\varpi_K$, and all these representatives transfer to the
finite division algebra quotient in the proof of
Theorem~\ref{th:sim} by \cite[\S\S2.5--2.6, pp.~504--505]{Num}.
We use only that finiteness calculation. The numerical bijection
itself will not be applied to a base change.

For an irreducible Weil representation $R$ write $P(R)$ for
its projective image. It is finite, since some power of
Frobenius centralizes the finite inertia image and hence acts
by a scalar. Call $R$ essentially ramified if inertia maps onto
$P(R)$, as in \cite[\S7.8, p.~528]{Num}. For each field $D$
write $\psi_D$ for Henniart's map on essentially ramified
irreducibles, extended additively to sums of such terms.
By \cite[\S7.14(i)--(v),(viii), p.~533]{Num}, it is injective
on irreducibles, preserves rank and Swan exponent and commutes
with twists and field isomorphisms. For a cyclic prime step
$D'/D$ it satisfies
\[
 B_{D'/D}\psi_D(T)=\psi_{D'}(T|_{W_{D'}})
\]
when the restricted constituents are essentially ramified.
Here and below we identify the automorphic output with its
supercuspidal support.

Choose one $R$ in each orbit of $\mathcal R$. Take a common
finite unramified extension $U/K$ whose degree is divisible by
every $[P(R):P(R(I_K))]$, where $P(R(I_K))$ denotes the
projective inertia image. Thus the projective image of $W_U$
on each $R$ is already the image of $I_U=I_K$. Write
\[
                 R|_{W_U}=\bigoplus_{i=1}^r T_i .
\]
The $T_i$ are distinct and form one $\Gal(U/K)$-orbit.
Indeed the isotypic spaces form one orbit by irreducibility.
A constituent extends to its stabilizer since the stabilizer
modulo $W_U$ is cyclic. For a lift $g$ of a generator of order
$d$ modulo $W_U$, rescale an intertwiner so its $d$th power
equals $T_i(g^d)$, possible by Schur's lemma. The multiplicity
space is then an irreducible representation of that cyclic
quotient, hence has dimension one. Each $T_i$ is essentially
ramified by restriction of the projective action to its summand.

The distinct classes $\psi_U(T_i)$ therefore form a single
orbit. By \cite[Prop.~6.5, p.~517]{Num} their sum is the
cyclic lift of a supercuspidal $\pi_R$ over $K$. For $U=K$
take $\psi_K(R)$ itself. Writing $\operatorname{Sw}$ for the
Swan exponent, we have
\[
 \operatorname{Sw}(\pi_R)
 =\sum_i\operatorname{Sw}(\psi_U(T_i))
 =\sum_i\operatorname{Sw}(T_i)=\operatorname{Sw}(R).
\]
Indeed in Proposition~6.5 the wild different term vanishes,
the residue degree is $[U:K]$ and the $[U:K]$ twisting
characters are unramified. On the Weil side the inertia
filtration is unchanged. Since $n>1$, adding $n$ on both
sides gives the conductor exponent $a$.

If $\pi_{R'}=\pi_R\otimes\chi$ with $\chi$ unramified,
lifting to $U$ and using twist compatibility and injectivity
of $\psi_U$ gives
\[
          R'|_{W_U}\simeq (R\otimes(\chi\circ a_K))|_{W_U}.
\]
By Frobenius reciprocity $R'$ occurs in
$(R\otimes(\chi\circ a_K))\otimes\C[\Gal(U/K)]$.
Thus $R'$ and $R$ belong to the same unramified orbit.
Our injection $\mathcal R\to\mathcal P$ is consequently onto.

It remains to split a chosen $\pi_R$, since unramified twists
do not affect rank drop. Refine $U/K$ into prime steps by
\cite[Prop.~6.6, p.~519]{Num}. If $r>1$ we are done.
Otherwise $T=R|_{W_U}$ is irreducible and essentially ramified.
Let $L/U$ be the extension cut out by its projective action.
It is totally ramified. Let $D$ be the fixed field in $L$
of the wild inertia subgroup of $\Gal(L/U)$. Then $D/U$
is tame cyclic. For every intermediate field $J$ the image
of $I_J$ is $\Gal(L/J)$, since $L/J$ is totally ramified.
Thus every constituent over $J$ is essentially ramified.
Applying \cite[\S7.14(viii)]{Num} at each prime step gives
$\psi_D(T|_{W_D})$ at the top. A reducible restriction again
finishes the proof.

Otherwise $S=T|_{W_D}$ has nontrivial projective $p$-group
image, since a scalar representation of rank $n>1$ is reducible.
Choose a central element of order $p$ in this image and let
$A$ represent it. Then
\[
       AS(w)A^{-1}=\eta(w)S(w),\qquad \eta^p=1
\]
for a continuous character $\eta$ of $W_D$, because $A^p$
is scalar. It is nontrivial by Schur's lemma. Via reciprocity
and \cite[\S7.14(ii)]{Num}, $\psi_D(S)$ has the corresponding
self-twist. For the cyclic degree-$p$ extension it defines,
\eqref{eq:gram} gives squared norm $p$ for the lifted support.
A supercuspidal singleton has squared norm one. This proves
the required rank drop, using no compatibility of the full
numerical bijection with cyclic base change.

Thus the second proof can use \cite{Num} throughout in place
of the proof in \cite{Hen90}. The first proof and
Corollary~\ref{cor:first-all} avoid the numerical theorem
in all ranks, and the third proof below does so in ranks
prime to the residue characteristic.

\proofstep{A third proof for ranks prime to the residue characteristic}
Suppose every supercuspidal on the list has rank prime to the residue
characteristic $p$ of $K$. Then Lemma~\ref{lem:stop} follows from:
\begin{enumerate}
\item Lemma~\ref{lem:B} under its hypotheses;
\item the lemma of Section~\ref{tame:filtration}, which uses only
Jacquet--Langlands as in \cite[\S\S2.5--2.6]{Num} and cyclic division
algebras;
\item \cite[Ch.~1, Lemma~6.10 and text following Lemma~6.12, pp.~62,66]{AC} (Jacquet modules and the twisted
Casselman theorem): under a prime step of degree $\ell$ with generator $s$, a
supercuspidal of $\GL_{m'}$ lifts to a supercuspidal or to
$\Ind(\Gamma\otimes\Gamma^s\otimes\cdots\otimes\Gamma^{s^{\ell-1}})$ with
$\Gamma\not\simeq\Gamma^s$ supercuspidal of $\GL_{m'/\ell}$.
\end{enumerate}
None uses the numerical theorem, Harris--Taylor or a local correspondence,
and (3) is not needed when all ranks are $<p$. Run the procedure of the
second proof, replacing the
chain chosen for a member $\sigma$ of maximal rank $m>1$ over the
current field $L$, of residue cardinality $q$, by the following one.
Since $p\nmid m$, there is $f\ge1$ with $q^f\equiv1$ modulo every
prime divisor of $m$; adjoin the unramified extension of degree $f$,
refined into prime steps.

If the lift of $\sigma$ ceases to be a
singleton on the way, stop. Otherwise its lift $\sigma'$ over the
top field $L'$ is supercuspidal of rank $m$, and the lemma of
Section~\ref{tame:filtration} gives $\sigma'\simeq\sigma'\otimes\eta$
for a character $\eta$ of prime order $\ell\mid m$. By local class
field theory $\ker\eta$ is the norm group of a cyclic extension
$E/L'$ of degree $\ell$, and $X_{E/L'}$ is generated by $\eta$.
Adjoin $E$.

By \eqref{eq:gram},
\[
 [B_{E/L'}\{\sigma'\},B_{E/L'}\{\sigma'\}]
 =\sum_{\xi\in X_{E/L'}}[\sigma',\sigma'\otimes\xi]=\ell\ge2,
\]
so the lift of $\sigma'$ is not a singleton and its members have rank $<m$.
By (3) (not by \eqref{eq:gram} alone) every rank stays a divisor of an
original rank, hence prime to $p$. The rest of the second proof applies;
Henniart's theorem and \cite[Prop.~6.6]{Num} are not used, all steps having
prime degree.

\begin{lemma}\label{lem:joint-p-twist}
The same proof of Lemma~\ref{lem:stop} applies to a finite list
in which every entry either has rank prime to $p$ or has
rank $pm$ with $p\nmid m$ and a self-twist of order $p$.
\end{lemma}
\begin{proof}
Choose an entry in the second case. Take the cyclic extension
$E/L$ of degree $p$ cut out by its self-twist. By
\eqref{eq:gram} and \cite[Ch.~1, Lemma~6.10 and text following Lemma~6.12, pp.~62,66]{AC} this entry
splits into $p$ terms of rank $m$. Every other entry of rank
$pm'$ either splits into terms of rank $m'$ or stays supercuspidal.
In the latter case, if $\xi$ was its self-twist of order $p$,
the lift admits the twist $\xi\circ N_{E/L}$. This character
still has order $p$. Otherwise $\xi\in X_{E/L}$ by reciprocity,
so \eqref{eq:gram} would give squared norm $p$ for the lift,
contrary to its being a singleton.

An entry of rank prime to $p$ cannot split at this step.
Thus the number of entries of rank divisible by $p$, counted
with multiplicities, decreases strictly and the hypotheses
persist. After finitely many steps all ranks are prime to $p$.
Apply the preceding argument and pass to the Galois closure
as in the second proof.
\end{proof}

\proofstep{The regular test for a Galois extension}
Fix a finite Galois extension $M/K$ and one tower of cyclic steps of
prime degree from $K$ to $M$
(with no termination condition). For the trivial line $1_M$ at
the top we claim there is a finite support $C_M$ downstairs with
\begin{equation}\label{eq:adjreg}
 [C_M,S]=[\{1_M\},B_*S]\qquad\text{for every support }S.
\end{equation}
Moreover one can adjoin the pair
\[
  (C_M,\C[\Gal(M/K)])
\]
to any simultaneous construction of Lemma~\ref{lem:globalize}
in which the common local Galois extension contains $M$. Here
the group algebra carries the regular action inflated to $W_K$.

Here is a proof using one further weak match, without
descending by automorphic induction. Include $(M,1_M)$
in Lemma~\ref{lem:globalize} and undo the unramified
correction there. The local pair has second member
the regular representation, since the cosets are
indexed by $\Gal(M/K)$. Call the first member $P_0$.
The global character at the auxiliary place $x$
in that lemma still separates the embeddings.
It need not be the trivial global character.

Write $K=K_0\subset\cdots\subset K_r=M$ for the
given tower, $d_i=[K_i:K]$, $B_i=B_{K_{i+1}/K_i}$
and $P_{i+1}=B_iP_i$. In the common Galois extension
$D/K$ of the construction take the global fields
$F_3^{\Gal(D/K_i)}$. Their selected completions
are $K_i$ with a unique prolongation at each step
since the decomposition group is full. By the lifting
argument following Lemma~\ref{lem:adjoint}, $P_i$ is
paired with
\[
    \operatorname{Res}_{W_{K_i}}\C[\Gal(M/K)]
          =d_i\,\C[\Gal(M/K_i)]
\]
up to isomorphism. The cosets of the subgroup give
the $d_i$ copies. Here only strong cyclic lifting,
the calculation on embeddings and the norm rule
for the correcting twist have been used.

Apply Lemma~\ref{lem:common} at each level to the
lifted weak match and the trivial pair. Every
$\xi\in X_{K_{i+1}/K_i}$ factors through $\Gal(M/K_i)$,
so twisting the displayed representation by $\xi$
changes nothing. By closure under twists the isometry gives
\[
 [P_i-P_i\otimes\xi,P_i-P_i\otimes\xi]=0,
\]
so $P_i\otimes\xi=P_i$. At the final level compare with
$d_r$ copies of the trivial pair to obtain $P_r=d_r\{1_M\}$. For any
support $S_0=S$ set $S_{i+1}=B_iS_i$. Thus
\eqref{eq:gram} gives
\[
   [P_{i+1},S_{i+1}]=[K_{i+1}:K_i]\,[P_i,S_i].
\]
Iterate and cancel $d_r$ to obtain \eqref{eq:adjreg}
with $C_M=P_0$. Pairing with every singleton proves
independence from the globalization for a fixed tower.
The same initial pair can be used on every tower in
$M$, so the answer is independent of the tower as
well. The construction works for finitely many $M$
at once, including $M=K$.

Alternatively, induce the trivial Hecke character down the tower: across a
step of residue degree $f$,
\[
 1-\alpha T^a\ \longmapsto\ 1-\alpha T^{af},
\]
residue degrees multiply and places contribute by products, giving a weak
match with the regular representation locally, and Lemma~\ref{lem:adjoint}
gives \eqref{eq:adjreg}. The first proof still uses the cyclic descent of
orbit sums in Proposition~\ref{prop:multiple}; it dispenses only with the
global induction formula and its local adjunction.

\subsection{Supercuspidal classes with a prescribed character after base change}
\label{sec:finite-quotient}

\sectionopening{In this subsection, we determine which supercuspidal
classes contain a prescribed character after base change.
Proposition~\ref{prop:finite-quotient} gives the multiplicities
used in the study of Theorem~\ref{th:tower}.}

The same idea gives a finite result without any
termination hypothesis. In this subsection we use
the finite part of Section~\ref{sec:sim}, including
Proposition~\ref{prop:multiple}, and strong cyclic
lifting with \eqref{eq:gram}. We do not yet choose
a global system of local correspondences.

\begin{proposition}\label{prop:finite-quotient}
Fix a finite Galois extension $M/K$. For every
intermediate field $D$ put $\Gamma_D=\Gal(M/D)$.
One can choose simultaneously dimension-preserving
injections
\[
  j_D:\Irr\Gamma_D\longrightarrow
                  \{\text{supercuspidal classes over }D\}
\]
with the character, twist, dual and pair identities
of the finite construction of Theorem~\ref{th:sim}
for these classes. In particular twists here include
all characters of $\Gamma_D$. Extend $j_D$ by addition.
For any tower of cyclic prime steps from $D$ to
$H\subseteq M$, write $B_*$ for its composite.

For $A$ a representation of $\Gamma_D$, $T$ one
of $\Gamma_H$ and $S$ an arbitrary support over $D$,
\begin{align}
 B_*j_D(A)&=j_H(\operatorname{Res}^{\Gamma_D}_{\Gamma_H} A),
       \label{eq:finite-B}\\
 [B_*S,j_H(T)]&=[S,j_D(\Ind_{\Gamma_H}^{\Gamma_D}T)] .
       \label{eq:finite-I}
\end{align}
These statements hold for all such towers with
the same choices. They do not assert uniqueness
of the injections with just these finite data.
\end{proposition}

\begin{proof}
Use all the intermediate fields of $M$ at once.
In Lemma~\ref{lem:globalize} choose the Galois
realization for $M/K$ and put
$F_D=F_3^{\Gamma_D}$. Over $F_D$ both selected
decomposition groups are $\Gamma_D$ and the two
selected completions are $D$. Indeed the places
on $F_3$ have full decomposition group over the
initial field, with the two identifications fixed
in the proof of that lemma. The corresponding real
fields have even degree since they contain the
initial even-degree totally real field. All bases
use the same imaginary quadratic field split at $p$.

Apply Lemma~\ref{lem:finite-brauer} in each $\Gamma_D$ to every irreducible
character: each inducing field $J$ lies in $M$, and the line, factoring
through $\Gal(M/J)$, is a character of $J^\times$ by reciprocity. The
construction of Lemma~\ref{lem:globalize} with base $F_D$, inducing field $F_J$
and overfield $F_3$ (generator and trace calculation for $J/D$ at the second
place; $\operatorname{Stab}_{\Gamma_D}=\Gamma_J$ for the norm pullback) verifies
the hypotheses of Proposition~\ref{prop:multiple} for each pair, with weights
and second-place characters chosen separately; at the first place an
unramified twist gives the induction exactly.

At each base, the list for Lemma~\ref{lem:common} consists of these weak
matches, the trivial pair, and their strong cyclic lifts from lower bases
along all prime cyclic towers ending there (finite lists). Each lifted sum
is a weak match over the new base (field product calculation after
Lemma~\ref{lem:adjoint}; cyclic global extension of the local degree with
unique prolongation), even if a cuspidal match becomes non-cuspidal.

The isometry and signed differences (Theorem~\ref{th:recognition}) give $j_D$
and the identities of the finite construction. For a prime step $E/D$ every
pair forming $j_D(A)$ lifts to the upper collection (twists pulled back by
norm), and lifting commutes with sums and differences of supports; so
$B_{E/D}j_D(A)$ and $j_E(A|_{\Gamma_E})$ have the same second member and
\[
 \bigl[B_{E/D}j_D(A)-j_E(A|_{\Gamma_E}),\,B_{E/D}j_D(A)-j_E(A|_{\Gamma_E})\bigr]=0,
\]
which gives \eqref{eq:finite-B} by iteration.

For the second assertion take one step and $S=\{\pi\}$. When
$\pi=j_D(R)$, \eqref{eq:finite-I} follows from
\eqref{eq:finite-B} and
\[
 \operatorname{Hom}_{\Gamma_D}
                 (\Ind_{\Gamma_E}^{\Gamma_D} T,R)
     \simeq \operatorname{Hom}_{\Gamma_E}(T,R|_{\Gamma_E})
\]
by evaluation on the identity coset and extension
by translation. Suppose $\pi$ is outside the image.
For each $R\in\Irr\Gamma_D$,
\[
 [B_{E/D}\{\pi\}, B_{E/D}j_D(R)]
       =\sum_{\xi\in X_{E/D}}[\{\pi\},j_D(R\otimes\xi)]=0.
\]
Here $X_{E/D}$ consists of characters of $\Gamma_D$
trivial on $\Gamma_E$. Every irreducible $T$ upstairs
occurs in the restriction of some $R$, by taking a
simple quotient of its nonzero induction. Positivity
and \eqref{eq:finite-B} then give
$[B_{E/D}\{\pi\},j_E(T)]=0$ as required. Additivity,
iteration and transitivity of induction give the
general case. In particular the argument does not
assume surjectivity over any intermediate field.
\end{proof}

\begin{corollary}\label{cor:finite-quotient}
For any tower from $K$ to $M$ as above and any
$z\in\C$, the following list, with each class entered
once, is independent of all choices in the proposition.
\[
 \{\pi\text{ supercuspidal over }K:
             [B_*\{\pi\},\{\nu_M^z\}]>0\}
       =\{j_K(R)\otimes\nu_K^z:R\in\Irr\Gamma_K\}.
\]
If $\pi$ has rank $n$ and belongs to this set,
$B_*\{\pi\}$ consists of exactly $n$ copies of
$\nu_M^z$. The number of such classes of rank $n$
is the number of irreducibles of $\Gamma_K$ of
dimension $n$. For $n>1$ it is at most
\[
  \left\lfloor\frac{|\Gamma_K|-|\Gamma_K^{\ab}|}{n^2}\right\rfloor .
\]
\end{corollary}

\begin{proof}
For $z=0$ apply \eqref{eq:finite-I} with $H=M$, $T=1$, $S=\{\pi\}$: the
induced module is regular, containing each irreducible with multiplicity its
dimension. This gives the set equality and multiplicity; one tower recovers
the set without $j_K$, and one $j_K$ works for every tower. The norm rule of
Lemma~\ref{lem:B} gives general $z$. The bound follows from
\[
 |\Gamma_K|=\sum_{R\in\Irr\Gamma_K}(\dim R)^2,\qquad
 \#\{R:\dim R=1\}=|\Gamma_K^{\ab}| .
\]
\end{proof}

There is a useful variant for a line $\eta$ of
$H^\times$ at an intermediate field reached by
prime cyclic steps. Write $\eta=\eta_0\nu_H^z$
with $\eta_0$ of finite order by matching its
uniformizer value. Enlarge $M$ to a finite Galois
extension of $K$ killing $\eta_0$ over $H$ and
apply the proposition in this larger extension.
Then for every $S$ over $K$ we have
\[
 [B_*S,\{\eta\}]
    =[S,j_K(\Ind_{\Gamma_H}^{\Gamma_K}
                  (\eta_0\circ a_H))\otimes\nu_K^z],
\]
where the groups now refer to the enlargement.
Indeed apply \eqref{eq:finite-I} to $S\otimes\nu_K^{-z}$.
Testing against all $S$ makes the right-hand support
canonical for a fixed tower. Using a single enlargement
for all towers gives independence of the tower.
This conclusion compares supports, without supplying
a global automorphic induction.

The preceding corollary gives another way to use the
finite choices below. Only the occurrence of one
unramified line at the terminal field is needed for
each starting supercuspidal. Its entire lifted support
is then forced. The proof of the next theorem can also
be read directly from \eqref{eq:adjreg}.

\begin{theorem}\label{th:tower}
The conclusion of Theorem~\ref{th:sim} follows from cyclic transfer,
Lemma~\ref{lem:stop} and the simultaneous Brauer constructions of
Section~\ref{sec:sim}. Twists of the regular representation give
finite sets of supercuspidal classes for each Weil class.
With the first proof of Lemma~\ref{lem:stop}, or with its fourth
or fifth proof under their respective hypotheses, this argument
avoids the numerical theorem. For ranks prime to the
residue characteristic the third proof suffices, as in
Corollary~\ref{cor:tower-tame}.
\end{theorem}
\begin{proof}
For each irreducible Weil class $R$ choose $z_R$ such that
$R\nu^{-z_R}$ has finite image and factors through a finite Galois
extension $M_R/K$ \cite[(3.1.3)--(3.1.5)]{Wed}.

Fix one prime
tower to each such field. Denote by $X(R)$ the finite set of
constituents $\sigma$ of $C_{M_R}\otimes\nu_K^{z_R}$ satisfying
\[ \operatorname{rank}(\sigma)=\dim R,\qquad
    \omega_\sigma=\Delta_R,\qquad a(\sigma)=a(R) .\]
In Theorem~\ref{th:sim} replace $X_R$ by $X(R)$, keeping the
conditions on injectivity, characters, twists, duals and pair factors.
In a finite construction containing $R$ by Brauer induction and the
regular test for $M_R$, the representation paired with $R$ belongs
to $X(R)$.

Indeed, apply the isometry and the scalar and conductor
calculations of Section~\ref{sec:recognition} to the regular test
twisted by $\nu_K^{z_R}$, which is available by closure under twists.
The multiplicity of this representation in
the indicated support is $\dim R$, since any equivariant map out
of the regular representation is specified freely by the image
of the identity basis vector. Complete reducibility follows by
averaging over the finite group.

Conversely, for each supercuspidal $\pi$ choose $M_\pi$ and a
tower as in Lemma~\ref{lem:stop}. Take any terminal line
$\nu_{M_\pi}^{y_\pi}$ in $B_*\{\pi\}$. The restriction of
$\nu_K^{y_\pi}$ is exactly this character. By the twist rule and
\eqref{eq:adjreg}, $\pi$ occurs in $C_{M_\pi}\otimes\nu_K^{y_\pi}$.
Write $n=\operatorname{rank}(\pi)$ and put
\[ Y(\pi)=\{\rho\nu_K^{y_\pi}:\rho\in\Irr(\Gal(M_\pi/K)),\ \dim\rho=n\} .\]
For a choice $\sigma(R)\in X(R)$ require, in addition,
\begin{equation}\label{eq:tower-cover}
          \pi\in\{\sigma(R):R\in Y(\pi)\}.
\end{equation}

Consider finitely many of these requirements and of the original
conditions. Include the trivial character and every Weil class involved,
in particular all the members of the corresponding $Y(\pi)$. Choose
Brauer expressions as in Theorem~\ref{th:sim}. Take one local Galois
extension containing the $M_R$ for all these classes and the $M_\pi$
for all the prescribed supercuspidals. Apply
Proposition~\ref{prop:multiple} and Lemma~\ref{lem:globalize}
and include the regular tests. Lemma~\ref{lem:common} applies to
the entire family, so the finite construction of Theorem~\ref{th:sim}
applies through the removal of the scalar.

For each prescribed $\pi$ include also $\rho\nu_K^{y_\pi}$ for
all the other irreducibles of $\Gal(M_\pi/K)$ in this finite
construction. Their images and those for $Y(\pi)$ are distinct,
with multiplicities $\dim\rho$ in the twisted regular test. Since
\[ \sum_{\rho\in\Irr(\Gal(M_\pi/K))}(\dim\rho)^2=[M_\pi:K], \]
they account for the full degree. Thus $\pi$ is one of these images,
and preservation of rank gives \eqref{eq:tower-cover}. In making
the initial choices above we may include all these additional classes
and their fields $M_R$ at once, since each $M_\pi$ is fixed independently.

We have proved that every finite collection of conditions has a
simultaneous solution. In particular each $X(R)$ is nonempty.
The inverse-limit argument of Theorem~\ref{th:sim} gives an
injection, and \eqref{eq:tower-cover} gives surjectivity. The
change of character and uniqueness follow as in that theorem.
\end{proof}

\proofstep{Determination by twists of smaller ranks}
Proposition~\ref{prop:finite-force} compares finite constructions over different global fields
without identifying any of their individual automorphic realizations.
We retain the sets $X(R),Y(\pi)$ in the proof of Theorem~\ref{th:tower}.

\begin{proposition}\label{prop:finite-force}
Fix an irreducible Weil class $R$ of dimension $n$. Assume that the
regular tests give the finite sets $X(S)$ as above. Assume that every
finite family of the conditions in the proof of Theorem~\ref{th:tower}
has a common solution, where \eqref{eq:tower-cover} is required only
for supercuspidals of finite-order central character and rank at most
$\lfloor n/2\rfloor$. Then finitely many of these conditions determine
$\sigma(R)$. The same holds for any finite set of classes of dimension
at most $n$.

In separating the members of $X(R)$ one may use the ratios
\eqref{eq:central-ratios} at $s=1/2$. At most $|X(R)|-1$ tests
are needed for this set. In each successive application to a lower
rank, the dimension decreases by a factor of at least two. Thus
after at most $\lfloor\log_2 n\rfloor$ steps one reaches characters.
\end{proposition}
\begin{proof}
By taking finite unions it suffices to treat one class $R$.
For $n=1$ the character rule determines the image. Assume $n>1$
and argue by induction.

For a finite set $\mathcal U$ of twists put
\[ \pi\sim_{\mathcal U}\pi'\quad\Longleftrightarrow\quad
 \mathcal E_\pi(\tau)=\mathcal E_{\pi'}(\tau)\quad(\tau\in\mathcal U). \]
Start with $\mathcal U=\varnothing$. If two distinct members of $X(R)$
are equivalent, Proposition~\ref{prop:scalar-converse} supplies a
supercuspidal $\tau$ with the stated central character and rank bound
which separates them. Adjoining it increases the number of equivalence
classes. Thus $|\mathcal U|\le |X(R)|-1$ suffices to separate $X(R)$.

For each $\tau\in\mathcal U$ of rank $r$ impose
\eqref{eq:tower-cover} and injectivity on $Y(\tau)$. By induction
we may determine all $\sigma(S)$ for $S\in Y(\tau)$ by finitely
many conditions. There is then a unique $S$ with $\sigma(S)=\tau$.
For this $S$ we have
\[
  \mathcal E_{\sigma(R)}(\sigma(S))
    =\frac{\eps(1/2,R\otimes S,\psi)}
           {\eps(1/2,R,\psi)^r}.
\]
This follows from the pair identities for $(R,S)$ and $(R,\mathbf1)$
and the character rule. In particular it holds in a common finite
construction with any further finite list of the original conditions.
All choices for $\sigma(R)$ therefore agree on $\mathcal U$,
and hence coincide. If $n_j$ is the dimension at step $j$, then
\[ 1\le n_j\le 2^{-j} n,\qquad j\le\lfloor\log_2 n\rfloor . \]

Two finite families determining $\sigma(R)$ give the same value,
since their union has a simultaneous solution. To verify any
prescribed condition, including \eqref{eq:tower-cover}, adjoin it
to the determining families of the finitely many classes involved.
If \eqref{eq:tower-cover} is available for all supercuspidals, this
constructs the bijection by induction on rank. Independence
of the fields defining $X(R)$ follows by the same converse theorem
and induction. In the
construction with a fixed $M_R$, the number
$|X(R)|$ is at most the number of degree-$n$ irreducibles
of $\Gal(M_R/K)$, by
Corollary~\ref{cor:finite-quotient}. The argument
does not bound the sizes of the test fields or the
conductors of the distinguishing twists.
\end{proof}

\begin{corollary}\label{cor:tower-tame}
Using only theorems of class (a) in the sense of the list at the end
of the paper other than the numerical theorem, and in particular
without the book of Harris and Taylor or a local correspondence, the
construction of Theorem~\ref{th:tower} gives an injection of
irreducible Weil classes into supercuspidal classes preserving
dimension, central character, twists, duality and the $L$- and
epsilon factors of every pair, inverse to $\chi\mapsto\chi\circ a_K$
in degree one. The injection is a bijection in every rank prime to
the residue characteristic $p$. Its image also contains every
supercuspidal of rank $pm$ with $p\nmid m$ having a self-twist
of order $p$.

Every map with these properties
agrees with this one in each rank at most $2p-1$. This uniqueness
assertion includes rank $p$, where the present argument alone
does not assert surjectivity.
\end{corollary}
\begin{proof}
In the proof of Theorem~\ref{th:tower} impose the additional
condition \eqref{eq:tower-cover} for each supercuspidal $\pi$
whose rank is prime to $p$ and for each of the specified
supercuspidals of rank $pm$. Lemma~\ref{lem:joint-p-twist}
provides the required towers. The termination assertion is
used only to impose these conditions. They give the claimed
inclusions and hence bijectivity in ranks prime to $p$.

For uniqueness compare any other such map with the constructed
one. In rank one both have the prescribed value. Let
$1<m\le 2p-1$ and argue by induction. For a Weil class $R$ of
rank $m$, take any supercuspidal test $\tau$ of rank
$t\le\lfloor m/2\rfloor$. Since $t<p$, the constructed map
covers this test. Induction gives one Weil class $S$ mapping
to $\tau$ under both maps. The pair epsilon factors against
$\tau$ for both images of $R$ are those of $R\otimes S$.
Proposition~\ref{prop:scalar-converse} gives equality.
\end{proof}

\proofstep{All ranks from the numerical theorem}
The construction of Theorem~\ref{th:tower} without the additional
conditions (or with those of Corollary~\ref{cor:tower-tame}) gives an
injection in every rank, since Lemma~\ref{lem:stop} enters that proof
only through the additional conditions. It preserves conductors,
because pairing with the trivial line gives equality of the standard
epsilon factors, whose exponents determine the conductors by
\eqref{eq:power}, \cite[(2.5.3)--(2.5.4)]{Wed} and
\cite[\S2.5]{Num}, and it commutes with unramified twists.

By
\cite[Thm.~1.2, p.~498]{Num}, applied as in
Corollary~\ref{cor:numeric}, it is therefore bijective in every rank,
and the uniqueness argument above then applies in every rank. This
gives the conclusion of Theorem~\ref{th:tower} in all ranks from
class (a) theorems, without \cite{Sch} or Henniart's
1990 theorem; like Theorem~\ref{th:sim}, it uses the numerical
theorem. To dispense with that theorem also in ranks divisible
by the residue characteristic we have the first proof of
Lemma~\ref{lem:stop} and Corollary~\ref{cor:first-all}.

\proofstep{What this proof uses}
The original proof by regular tests uses the local cyclic product theorem
as a hypothesis. Deriving that theorem from global strong lifting
here would not establish an independent foundation, since
\cite[Ch.~1, p.~66]{AC} uses the local result in developing the
global theory. There is now a separate order of proof. The global
trace comparison in Section~\ref{sec:ell-global} uses
the split-infinity branch before any mixed
normalizing factors. All the global fields in
Lemma~\ref{lem:globalize} and its intermediate
towers contain the same imaginary quadratic
field.

Thus Proposition~\ref{prop:lab-up} and
Corollary~\ref{cor:lab-free} give the global
operations needed for Proposition~\ref{prop:multiple}
and \eqref{eq:adjreg}. Theorems~\ref{th:lab-single}
and~\ref{th:lab-local} give the marked component
rule and the intersection, duality and twisting
assertions of Lemma~\ref{lem:B} for $\mathcal B$.
In particular the third proof of
Lemma~\ref{lem:stop} can use the orbit statement
of Theorem~\ref{th:lab-single} directly. These
substitutions use neither an identification of the
normalized character scalar nor
Theorem~\ref{th:lab-I-pairs}. They leave the
separate choice of good-place Galois attachment
in Proposition~\ref{prop:multiple} and of the
surjectivity argument in Theorem~\ref{th:sim} or
Theorem~\ref{th:tower} unchanged.

The global functional equation (6.10) assumed in
their globalizing proof of the local proposition on pp.~64--65 is
available for the cuspidal pairs in
question by \cite[Thm.~2.1, pp.~9--11]{Cog}. The first proof of
the termination Lemma~\ref{lem:stop} uses the geometric work behind
\cite[Thm.~12.1]{Sch}. Parts (ii) and (v) there are proved before
the bijectivity theorem and without Henniart's numerical theorem, but
part (ii) is Theorem~1.2(b) of that paper, whose proof checks a
condition of its Lemma~3.2 in Section~10 using Theorem~10.2 and
Corollary~10.1 there, which quote Chapter~VI of the book of Harris
and Taylor \cite[Remark~10.4, pp.~26--27]{Sch}.
For that condition the global field can be chosen separately
for each local representation. Proposition~\ref{prop:sch-geometric-input}
below gives the required identity for all test functions and
all positive powers of Frobenius on such a choice of field.

For part (iv), Scholze~\cite[p.~30]{Sch} refers to
\cite[Lemma~VII.2.4]{HT01}, replacing Theorem~VII.1.9 there
by his Theorem~10.6. We give the argument in the normalization
used here. Compare the earlier proof of Harris and Taylor
\cite[Thm.~11.11, Lemmas~12.5 and 12.7(5), pp.~149,160--163]{HT99}.
We use their method of comparing multiplicities, without
identifying their unnormalized local map with Scholze's.

Let $E/K$ be cyclic of prime degree and $\pi$ supercuspidal
of rank $n$. Rank one follows from reciprocity. For $n>1$,
choose $F=TB,v,y$ as at the start of the proof of
Theorem~\ref{th:first-stop}, with $T$ totally real of even
degree, $F/T$ unramified at finite places, $B$ imaginary quadratic split at $p$, $F_v=K$
and $y$ over a different rational prime split in $B$.
Twist $\pi$ by an unramified norm power to make it unitary,
as in the proof of Theorem~\ref{th:first-stop}. At $y$ take
a unitary supercuspidal from Lemma~\ref{lem:first-cusp}.
Applying Lemma~\ref{lem:first-produce} at these two split
places gives a conjugate self-dual cuspidal $\Pi$ of trivial
infinitesimal type, with $\Pi_v=\pi\otimes\chi$ for an
unramified $\chi$
and $\Pi_y$ supercuspidal. By Lemma~\ref{rank:prescribe}
choose a totally real cyclic extension $T'/T$ of degree
$[E:K]$ with the character of $E/K$ at the place below $v$
and complete splitting below $y$. Put $F'=FT'$ and choose
$v'|v$ with $F'_{v'}=E$.

The cyclic lift $\Pi'$ is cuspidal since at each $y'|y$
its component is supercuspidal. It remains regular algebraic
at infinity and conjugate self-dual by the split archimedean
rule and strong multiplicity one applied at the good places
\cite[Ch.~3, Thms.~4.2 and 5.1]{AC}, \cite{JS}.
Apply Lemma~\ref{lem:first-global} over both fields, with
division places $y,y'$ and their conjugates, a common prime
$\ell\ne p$, the same coefficient identification and compatible
decomposition groups. By Lemma~\ref{lem:first-follow} the two
Galois representations satisfy
\[
        a\,\tr R'(g)=a'\,\tr R(g)\qquad(g\in G_{F'}).
\]
This comparison uses only absolute degree-one good places.
At the distinguished places we need all positive Frobenius
powers. We explain this extra step, since a single power does
not determine a Weil character.

For $\tau$ above the $j$th power of geometric Frobenius,
$j\ge1$, use \cite[Cor.~9.4, p.~25]{Sch} with
$s=j[F_v^{\rm ur}:\Q_p]$, where $F_v^{\rm ur}$ denotes the
maximal unramified subfield of $F_v/\Q_p$. Here the division
places are away from $p$. Select the finite part exactly as
in \eqref{eq:orb-selected}. For each $j$ and $h$ choose
a common sufficiently small level for $h^\vee$ and
$f_{\tau,h}^\vee$. Take the auxiliary projector with trace one
and separate the finitely many away modules at this level.
Corollary~\ref{cor:div-sep} identifies any coinciding finite
parts. This gives \eqref{eq:orb-selected} with the factor
$\psi_u(p^{-s})$. On tensoring with $\chi_\psi$ it cancels
against $\psi_u(p)^s$, since the restriction of $\tau$ has
geometric degree $s$ over $\Q_p$ and $\psi_u$ is unramified.
As in \eqref{eq:first-test}, descent of $\Pi^\vee$ removes
the two transpose-inverses. Thus
\[
 \frac{\tr R(\tau)}a
 =\frac{\tr\Pi_v(f_{\tau,h})}{\tr\Pi_v(h)}
 =\tr\bigl(\tau\mid\mathrm{rec}(\Pi_v)\bigr),
\]
where $h$ projects onto a nonzero space of congruence
invariants and $\mathrm{rec}$ is the preliminary assignment
of \cite[Thm.~1.2(a)]{Sch}. The same proof at $v'$ applies
even if $\Pi'_{v'}$ is not supercuspidal. A positive geometric
degree over $E$ remains positive over $K$, multiplied by
$f(E/K)$. Consequently the traces agree after restriction
at every positive degree. For each inertia element $i$ the
trace difference at $\Phi_E^j i$ satisfies the recurrence
of the characteristic polynomial of $\Phi_E$ on the direct
sum of the two Weil modules. Its constant term is nonzero,
so the difference vanishes for all $j\in\Z$. This gives
equality after semisimplification. The normalization twist
$(1-n)/2$ restricts to the same twist over $E$, giving
\[
 \varsigma(\Pi'_{v'})=\varsigma(\Pi_v)|_{W_E}.
\]

For completeness, unramified twists commute with this assignment
directly by \cite[Thm.~1.2(a), p.~3]{Sch}. For $\tau$ above the
$j$th power of geometric Frobenius, cut the matching function
$f_{\tau,h}$ to determinant valuation $j$. This preserves matching
since the norm of the support of $\phi_{\tau,h}$ has that valuation
and determinant is constant on conjugacy classes. Take $h$ the
normalized indicator of a compact open subgroup of $\GL_n(\OO_K)$
fixing a nonzero vector. Twisting leaves $\tr\pi(h)$ unchanged
and multiplies $\tr\pi(f_{\tau,h})$ by $\chi(\varpi_K)^j$.
By uniqueness in Theorem~1.2(a) this twists the Weil module
by $\chi\circ a_K$. On the lifted side the character is
$\chi\circ N_{E/K}$ by Lemma~\ref{lem:B}, so reciprocity cancels
both twists and proves (iv).

Thus in this restriction calculation the two-place
globalization and the selected trace replace
\cite[Thms.~10.5--10.7]{Sch}. In the construction of the
preliminary assignment, the uses of
\cite[Cor.~10.1 and Thm.~10.2]{Sch} can likewise be replaced
by Proposition~\ref{prop:sch-geometric-input}. Compare
\cite[Cor.~VI.2, Cor.~VII.2 and Lemma~VII.4,
pp.~205,212--217]{HT99}. The numbering there differs from
that of \cite{HT01}. We need neither the full global assertions
for every fixed Shimura datum nor a new proof of the geometric
fixed point formula.
The separate rank drop in Theorem~\ref{th:first-stop} and
the restriction calculation \eqref{eq:point-res} avoid this
appeal to Lemma~VII.2.4. They use the compatibility of good
roots in Lemma~\ref{lem:first-follow} and evaluate the geometric
trace over the extended field.

The second proof of Lemma~\ref{lem:stop} uses
cyclic transfer and the local cyclic
product theorem of Arthur and Clozel~\cite{AC}, transitivity
\cite[Prop.~6.6]{Num} and Henniart's cyclic splitting theorem
\cite[\S1, pp.~138--139]{Hen90}.
Harris~\cite[abstract and p.~3]{HarInc} explains its dependence on
the numerical theorem.

We know of no public proof of the 1990 theorem
for general supercuspidals of rank
divisible by the residue characteristic, avoiding all of the numerical theorem, the book of
Harris and Taylor and the local correspondence. For rank $p^m$
and no nontrivial unramified self-twist, Bushnell and Henniart
cite Henniart's note and \cite[\S3.2]{BHK} for the existence of
a tame extension. Their finer assertion concerns an extension
of degree prime to $p$ \cite[Introduction, \S\S2,8, pp.~1,5]{BHtl2}.

Harris's account of the
proofs of that theorem \cite[pp.~2--4]{HarInc} names, besides the
immediate deduction from the correspondence itself, only Henniart's
derivation from the numerical theorem, Scholze's geometric proof of a
stronger statement, on which our first proof rests, and a
conditional argument in positive characteristic for globalized
representations \cite[pp.~4--5, Thm.~2.6, pp.~11--12]{HarInc}.
The latter uses the parametrization of Genestier and Lafforgue
and assumes results of \cite{AC} over function fields.
Rank exactly $p$ is no exception.

Bijections in rank $p$
with the properties of the numerical theorem were constructed by
Kutzko and Moy and by Henniart before that theorem
\cite[p.~508, Remarque~2]{Num}, but we know of no published proof
that they are compatible with the base change of \cite{AC}, which
is what the termination lemma needs; and \cite[\S1.11, pp.~502--503]{Num}
states, for fields of characteristic zero and as a consequence of the
numerical theorem, that some tower of cyclic steps makes the lift
non-supercuspidal, referring to work then in preparation.
The cyclic splitting theorem appears in \cite[\S1, pp.~138--139]{Hen90}.

In
rank $p$ a supercuspidal splits under a cyclic step of prime degree
only if the degree is $p$ and the step is cut out by a self-twist,
and then into characters (\eqref{eq:gram} and
\cite[Ch.~1, Lemma~6.10]{AC}); so in that rank the termination lemma
amounts to the statement that every supercuspidal acquires, over
some field of a tower of cyclic steps along which it stays
supercuspidal, a self-twist by a character of order $p$ of that
field; the resulting characters then become unramified after
further cyclic steps by class field theory.

The trade-off between the
first two proofs is stated after the second one, and the third proof
avoids the theorems of both in ranks prime to the residue characteristic. None of the
five proofs of the termination lemma requires the bijectivity in
\cite[Thm.~12.3]{Sch}. Theorems~\ref{th:sim} and~\ref{th:tower} both
retain the good-place attachment of
Proposition~\ref{prop:multiple}; that attachment uses the 1991 cohomological
theorem with the corrected trace comparison. None of these proofs
reconstructs the geometry itself.

\subsection{Compatibility of the resulting maps with cyclic lifting}

\sectionopening{In this subsection, we prove that the correspondence
in Theorem~\ref{th:tower} takes cyclic lifting to restriction of Weil
representations.}

\begin{corollary}\label{cor:bcomp}
Write $\mathcal P_K(V)$ for the multiset of supercuspidals
corresponding to the irreducible summands of a semisimple Weil
module $V$. For any prime cyclic $E/K$ the resulting bijections
satisfy
\[
 B_{E/K}\mathcal P_K(V)=\mathcal P_E(V|_{W_E}).
\]
For any unitary isobaric sum $Q$ over $L$ as in
Lemma~\ref{lem:adjoint}, if $P_w(Q)=\mathcal P_E(U)$, then
$P_v(I(Q))=\mathcal P_K(\Ind_{W_E}^{W_K}U)$.
\end{corollary}
\begin{proof}
It is important that the comparisons over the two fields can be
made simultaneously.

Use the finite-choice construction of
Theorem~\ref{th:tower} with coordinates for both $K$ and $E$.
In addition to the individual conditions, for each irreducible
$V$ over $K$ impose the first equality in the statement. It is a
condition on finitely many coordinates, since the restriction is
semisimple of finite length by the finite-image twist description.

For any finite set of these conditions take the required tests
at both levels, including every irreducible in the restrictions
in question. Choose $D/K$ finite Galois containing $E$, the
inducing fields and every auxiliary local tower at either level.
For the upstairs fields take their normal closures over $K$ as
necessary. Use the two full decomposition groups constructed in
Lemma~\ref{lem:globalize}. In the upper construction replace
the base $F$ by $L=F_3^{\Gal(D/E)}$. Over this base the two
chosen places still have full decomposition group $\Gal(D/E)$,
and the completions are now $E$.

The real subfields are still
totally real of even absolute degree, and the same split
imaginary quadratic field is available. Thus the character
construction and Proposition~\ref{prop:multiple} apply separately to
all the upstairs inducing fields. Regular tests at this level
can be obtained by including the corresponding
fields with trivial local characters as in the first
proof of \eqref{eq:adjreg}.

Add to the upstairs collection the cyclic lifts of the finite
list of original downstairs weak matches, including the regular
tests. Extend to twists, duals and positive cancellation as
above. By the lifting argument after
Lemma~\ref{lem:adjoint}, the support paired upstairs with
$V|_{W_E}$ includes as a possible choice the lift of the
singleton paired with $V$, even when this singleton was obtained
by cancellation. Adding the upstairs singleton pairs for its
constituents gives another choice for the same Weil module.

The squared distance of the two supports is zero by the
isometry. Thus every finite family of the conditions holds simultaneously.
Finite choice and uniqueness over each field now imply the first
identity for the canonical maps. This requires no identification
of choices across unrelated globalizations in advance.

For the second assertion pair the proposed support with the
singleton for an arbitrary irreducible $V$ over $K$. Its
multiplicity is
\[
 \dim\operatorname{Hom}_{W_K}(\Ind U,V)
   =\dim\operatorname{Hom}_{W_E}(U,V|_{W_E}).
\]
Evaluation on $1\otimes U$ gives this equality, with inverse
obtained by translating that map on all cosets. The right side
equals $[P_w(Q),B_{E/K}\mathcal P_K(V)]$ by the first assertion.
Now use Lemma~\ref{lem:adjoint}.
\end{proof}

In particular $C_M$ consists precisely of the singletons attached
to $\rho\in\Irr(\Gal(M/K))$ with multiplicities $\dim\rho$.
This follows also by applying the first equality successively
in \eqref{eq:adjreg}. A Weil irreducible with a nonzero vector
fixed by $W_M$ is trivial there by normality. These identities
concern supercuspidal support. They do not recover a monodromy
operator from that support.

\subsection{A rank argument for wild terms}

\sectionopening{In this subsection, we separate the terms of rank
prime to the residue characteristic. The argument gives the decrease
in rank stated in Proposition~\ref{prop:rankdrop}.}

We isolate a useful alternative mechanism for decreasing ranks.
The idea of testing a square against characters and then reducing
its remaining degree modulo the residue characteristic is due to
\textit{constantterm} \cite{CT}. We give a local version. Here we have
already constructed the correspondence. This order lets us
construct the required auxiliary support directly. The following
argument is a consequence and a check on the tower calculation.

\begin{lemma}\label{lem:tame}
If $d>1$ divides $q-1$, every rank $d$ supercuspidal over $K$
has a nontrivial character self-twist of prime order dividing $d$.
\end{lemma}
\begin{proof}
By the correspondence of Theorem~\ref{th:tower}, already
constructed, it suffices to work with an irreducible
Weil module of dimension $d$. Twist by an unramified character
so that it factors through a finite Galois group $G$.
Let $J$ and $P$ be inertia and wild inertia there.

Thus $G/J$
and $J/P$ are cyclic, $P$ is a $p$-group, and arithmetic
Frobenius acts by the $q$-power on $J/P$. The last assertion
follows from the embedding
$\sigma\mapsto\overline{\sigma(\varpi_M)/\varpi_M}$ for a
uniformizer of the Galois extension $M$, in the proof of
\cite[Cor.~7.59]{Milne}. It is unchanged by multiplying the
uniformizer by a unit, so conjugation acts on its values by
the residue action.

On restricting to $P$ the isotypic spaces form a transitive
$G$-set, since any orbit sum is invariant. In particular the
dimension of each simple constituent divides $d$ and is prime to
$p$. Such a constituent of a $p$-group is a line. To see this,
induct on the order using a normal subgroup of index $p$,
which exists by the class equation and passage to a central
quotient.

An orbit of $p$ isotypic spaces would give dimension
divisible by $p$. Otherwise the restriction is isotypic, and
its simple type has degree prime to $p$, hence degree one by
induction. The subgroup now acts by scalars, and a lift of a
generator of the cyclic quotient has an eigenline, proving the
claim.

Let $H$ stabilize one $P$-character in this orbit. If $JH\ne G$
there is a nontrivial character trivial on $JH$ by cyclicity.
If $JH=G$ and $H\ne G$, note that $P$ fixes each of its
one-dimensional characters under conjugation. Hence
$P\subseteq J\cap H$, so $J\cap H$ is normal in $J$ and
$J/(J\cap H)$ is cyclic of order
$[G:H]$ dividing $d$. The action of $H$ there is trivial since
$q\equiv1\bmod d$. Hence $jh\mapsto j\bmod(J\cap H)$ is a
well-defined surjective homomorphism and again gives a nontrivial
character trivial on $H$. In either case choose one of prime
order. Multiplication by its value on $g$ on the isotypic space
indexed by $gH$ intertwines with the twist.

If $H=G$, $P$ acts by scalars and the image of $J$ is abelian
since $J/P$ is cyclic. Now take the isotypic spaces for $J$.
There must be more than one, since if $J$ acted by scalars
the cyclic quotient would give an invariant line. The stabilizer
contains $J$, so the cyclic argument just given produces a
prime-order self-twist. In all cases its order divides $d$,
also clear by taking determinants. Undoing the original twist
has no effect on self-twists.
\end{proof}
Lemma~\ref{lem:tame} is also the special case $d\mid q-1$ of the lemma
of Section~\ref{tame:filtration}, proved there without a Weil
correspondence; here it serves as a check.

For a support $S$ set $m(S)=\sum_{\sigma\in S}(\operatorname{rank}
\sigma)^2$, with repetitions. A prime cyclic lift cannot increase
$m$ by degree preservation and additivity. Suppose a singleton
$\sigma$ has a self-twist of prime order $l$. Take the cyclic
extension cut out by this character via reciprocity. In
\eqref{eq:gram} its lifted squared norm is $l$, so the lift
has at least two terms and their ranks are all strictly smaller.
Thus $m$ strictly decreases for any support containing $\sigma$.

Here is the character test needed in the absence of a self-twist.
Take $S=\{b,\chi_1,\ldots,\chi_r\}$, with $b$ of degree $d>1$
without nontrivial self-twists and all other terms lines. Suppose
a support $Y$ of degree $(d+r)^2$ satisfies
\begin{equation}\label{eq:wildlines}
   [Y,\{\mu\}]=[S\otimes\mu,S]\qquad
             \text{for every character }\mu .
\end{equation}
The lines in $Y$ are precisely one trivial line and the $r^2$
quotients $\chi_j/\chi_i$, counted with repetitions. Indeed rank
excludes all cross terms with $b$, and only $\mu=1$ matches $b$
to itself.

Thus the remaining degree is
\[
 (d+r)^2-(r^2+1)=d^2+2dr-1\equiv -1\pmod p\qquad(p\mid d).
\]
When $p\mid d$ there must be a nonlinear term of degree prime to
$p$. This deduction requires only \eqref{eq:wildlines}, and hence
also works if one knows a gamma comparison for these tests up
to scalar, by the divisor recurrence of
Theorem~\ref{th:recognition}.

\begin{proposition}\label{prop:rankdrop}
After finitely many prime cyclic steps, all terms of any prescribed
finite family of supports are lines. The steps can be chosen by
successive decreases of sums of squared ranks after one preliminary
unramified extension.
\end{proposition}
\begin{proof}
Combine the family in a single support $A$ and write
$n=\deg A$. For each singleton $\sigma$ in it let $V_\sigma$
be its irreducible Weil module.

Carry along the auxiliary support
\[
 Y_\sigma=\mathcal P_K(V_\sigma^\vee\otimes V_\sigma).
\]
At every extension this identity persists for the lifted supports
with the restricted Weil modules, by Corollary~\ref{cor:bcomp}.
Moreover if $S$ corresponds to $V$, then the support for
$V^\vee\otimes V$ satisfies \eqref{eq:wildlines} by tensor
adjunction. This constructs the local tests and explains why their
formation commutes with the steps.

Make the residue cardinality congruent to one modulo every
integer at most $n^2$ prime to $p$. Take an unramified extension
of degree a common multiple of the orders of the initial $q$
in the corresponding groups of units, and factor that cyclic
extension into prime steps. These congruences persist.
While some term in $A$ or any $Y_\sigma$ has a nontrivial
self-twist, take one of prime order by passing to a power.
Indeed self-twists have order dividing the rank by the central
character. Lift all supports via its cyclic field. Then
$m(A)+\sum_\sigma m(Y_\sigma)$ strictly decreases, so this stops.

At the endpoint all nonlinear terms have degree divisible by $p$,
by Lemma~\ref{lem:tame} and the bound $n^2$ on their degrees.
If a nonlinear $b$ remained in $A$, its Weil module would be a
direct summand of the restriction of some original $V_\sigma$.
The support corresponding to the endomorphisms of this summand
is a submultiset of the lifted $Y_\sigma$. Apply the preceding
congruence with $r=0$ to that submultiset. It gives a nonlinear
term of degree prime to $p$, a contradiction.
\end{proof}

If unramified lines are desired, split their finite unit characters
by a further abelian extension. Indeed each character is the product
of an unramified one and a finite-order character obtained by
retaining its restriction to units and assigning value one on the
uniformizer. Take the compositum of the cyclic extensions for those
finite-order characters. This conclusion concerns local lifting.
It does not produce a global automorphic tensor square with
prescribed auxiliary behavior.

\paperpart{Converse theorems and auxiliary tensor products}\label{part:converse}

\section{Auxiliary tensors for a prescribed supercuspidal class}
\label{sec:wild-auxiliary-tensor}

\sectionopening{In this section, we apply the converse theorem twice.
Proposition~\ref{prop:first-family} treats a product with a member
of the first test family. Proposition~\ref{prop:second-family} then
gives the weak tensor square used in Theorem~\ref{th:wild-conditional}.}

This conditional argument applies a converse principle twice to obtain a
unitary weak tensor of a specially constructed cuspidal representation and its dual; the
hypothesis on tensors of two test forms must be justified separately.

\proofstep{Conventions}
Let $k$ be a CM field unramified at every finite place over its
maximal real subfield. Assume it contains $\sqrt{h}$ for a positive
nonsquare integer $h$ and $\sqrt{-d_0}$ for a positive integer
$d_0\equiv7\pmod 8$. Write $v^c$ for complex conjugation on finite
places and call $v$ split if $v^c\ne v$. There are infinitely many such
places by Chebotarev~\cite[Thm.~8.31]{Milne}. An isobaric sum is a
finite multiset of cuspidal representations of general linear groups over
$k$, of rank $r(X)$ the sum of the ranks, and unitary if each summand is.
Induction is normalized. $D_v(X)$ is the union of the local supercuspidal
supports and $s_v(X)$ the union of the Satake multisets at a spherical place.
A weak tensor $B$ of $X,Z$ satisfies
\[
 s_v(B)=\{ab:a\in s_v(X),\ b\in s_v(Z)\}
 \quad\text{at almost all finite places.}
\]
Thus $r(B)=r(X)r(Z)$ by counting roots at one common spherical place.

For $X$ spherical off $S$, write $\mathcal C_S(X,Z;B)$ for a weak
tensor with the additional support identity, for every $v\notin S$,
\[
 D_v(B)=\coprod_{\chi\in D_v(X)}\coprod_{\rho\in Z}
 D_v(\rho_v\otimes(\chi\circ\det)).
\]
Here the support of a spherical component consists of unramified
characters. When $B$ is unitary, also require that the local list of
twisted components on the right, before taking supports, satisfies
the irreducible generic induction condition. We only use this extra
condition through the local implication stated below.

For a cuspidal representation $\tau$, call a unitary weak tensor $A$ of $Z,\tau$
\emph{exact off $S$} if, for all $v\notin S$ and every continuous
character $\xi$ of $k_v^\times$,
\[
 \prod_{\rho\in A}L_v(s,\rho_v\otimes\xi)^{-1}
 =\prod_{\rho\in Z}L_v(s,(\rho_v\otimes\xi)\times\tau_v)^{-1}.
\]
These are identities of inverse Euler polynomials. They concern
the actual local representations, including at ramified places.

\proofstep{Test families and hypotheses}
For an odd prime $p=2n+1$, a type $T$ prescribes a rank $p$
supercuspidal class $b_v$ at each place of a nonempty finite set
$T_1$ disjoint from $T_1^c$. Put $S(T)=T_1\cup T_1^c$. For positive
integers $d_\phi=d_{\bar\phi}$ indexed by complex embeddings,
let $\mathcal T(T,d)$ comprise unitary conjugate self-dual cuspidal representations
of rank $p$ of algebraic weight
$((d_\phi-1)(n-i))_{0\le i\le 2n}$ at $\phi$, with component
$b_v\otimes|\det|_v^{z_v}$ at each $v\in T_1$, for some $z_v\in\mathbb C$.
Adding places without changing the old prescriptions restricts this
family. We first state six assertions used in the two applications.

For items~1 and~6 see Lemma~\ref{lem:cyclic-types} and
Proposition~\ref{prop:global-two}. Section~\ref{rank:tower} proves
item~3 with its restriction on the residue characteristics.
For the unrestricted assertion one may use the cyclic base change
theorem of Henniart recalled there, or Theorem~\ref{th:first-stop}
under its geometric hypotheses.

Corollary~\ref{cor:two-split-converse} proves item~4 for every
nonempty $T_1$ using Theorem~\ref{th:trace-ascent} or
Theorem~\ref{th:trace-one}. Proposition~\ref{prop:complex-test}
gives the archimedean condition. For item~5 see
Corollary~\ref{cor:distinguished-square}, Proposition~\ref{prop:prime-pair}
and Lemma~\ref{lem:unitary-exact}.

The existence assertion in item~2 is a hypothesis. For
Theorem~\ref{th:wild-conditional} we need it only on the enlarged
families in Proposition~\ref{prop:first-family}.

\begin{enumerate}
\item At each split place and each odd prime rank choose distinguished
supercuspidal types admitting a nontrivial character self-twist.
We use the same local condition in all applications. The
distinguished unitary classes have unramified cyclic lift of
that prime degree with a single orbit of unitary lines distinct
on units. Lemma~\ref{lem:cyclic-types} proves existence.
An unramified twist preserves the self-twist group.
By compatibility of conjugation and duality with local components,
a self-twist by $\eta$ gives one by the transported inverse character
at the conjugate place.

\item For odd primes $p=2n+1<p'=2n'+1$ and any finite avoidance set,
there are types $T_0,T'_0$ on the same half-set with common full set
$S_0$ avoiding it. For any lower bound $H$ there are steps
$d_\phi\ge H$, $d'_\phi\ge p d_\phi$ such that the following holds.
For each pair of test forms $\tau,\tau'$ of these types and steps
satisfying the tower hypothesis below, there is a unitary cuspidal
weak tensor of $\tau,\tau'$ exact off $S_0$.
There are two assertions.

The first supplies a unitary cuspidal weak
tensor spherical wherever both representations are spherical outside $S_0$,
with simultaneous cuspidal base changes to a tower on which all
three have Iwahori fixed vectors outside $S_0$. For decreasing
parahoric block sizes $(a_i),(b_i)$ fixing vectors of $\tau,\tau'$,
the weak tensor has a fixed vector for the hook with first block
$\sum_i a_i b_i$ and all remaining blocks of size one, extending the shorter list by
zeros. The second assertion gives the stated local
polynomial identities. Section~\ref{sec:exact-parahoric} also
gives an alternative using geometry. In that version only
weak product existence for the enlarged test families is required.

\item The tower hypothesis for a pair and $S_0$ requires, disjointly
from any prescribed finite Galois extension of $k$, a tower of
prime cyclic CM extensions splitting $S_0$, with unitary cuspidal
weak base changes of both forms. Off $S_0$ they have Iwahori fixed
vectors and are spherical at nonsplit places. The fields in the tower
remain unramified over their real subfields. At a nonsplit place of
an intermediate field each next step must split it or be unramified
there with its underlying place outside the original nonspherical
set.

Weak base change means raising Satake roots to the residue
degree almost everywhere. Assume this tower exists for pairs each
supercuspidal somewhere on $S_0$ if, for each member and each
$v\notin S_0$ of residue characteristic at most its rank, the member
has prime rank and is supercuspidal with a nontrivial self-twist at
$v$. We will also consider fields where the tower assertion holds
without this last small-characteristic requirement.

\item For $T$ of rank $2n+1$ with $T_1\ne\emptyset$ there is a
threshold $\kappa(T)$.
For steps at least $\kappa(T)$ at every embedding, let $X,Z$ be
nonempty unitary isobaric sums, $r(X)r(Z)\le n$, with $X$ spherical off
$S(T)$. The converse implication is as follows. If for each
$\tau\in\mathcal T(T,d)$ there is a unitary weak tensor $A_\tau$
of $Z,\tau$ exact off $S(T)$ and satisfying the archimedean
condition below, then some $B$ satisfies $\mathcal C_{S(T)}(X,Z;B)$.

Write $\gamma_\infty$ for the product of archimedean pair gamma
factors in a fixed normalization. The condition is that for every
finite order Hecke character $\mu$ trivial at infinity there exists
a single meromorphic function $g_\mu$ such that, whenever
$\gamma_\infty(A_\tau,1)=c_\tau\gamma_\infty(Z,\tau)$ for a scalar,
\[
 \gamma_\infty(X\otimes\mu,A_\tau)=c_\tau^{r(X)}g_\mu .
\]
In fact Proposition~\ref{prop:complex-test} proves this condition
for every unitary weak product in the stated family. The tests
have common components at infinity, the weak product with fixed
$Z$ preserves this equality, and $c_\tau=1$. The family
$\mathcal T(T,d)$ is nonempty in this range by
Lemma~\ref{lem:nonempty}, so the converse implication is never
vacuous.

\item Assume $\mathcal C_S(X,\tau;A)$ for unitary $X,\tau,A$ with
$\tau$ cuspidal implies exactness off $S$ when $X$ is spherical
there. For unitary cuspidal representations with distinguished types up to unramified
twist at the same split place in distinct odd prime ranks, assume
every weak tensor is a single unitary cuspidal representation. For a unitary cuspidal representation $Q$
with such a type assume every weak tensor of $Q^\vee,Q$ is unitary.
The last assertion does not demand cuspidality.

\item Given two distinct split places $u,w$, a distinguished class
$b$ of rank $N$ at $u$, and a supercuspidal class $a$ of rank at
most $N$ at $w$, assume there is a unitary cuspidal representation $Q$ of rank $N$
spherical outside $\{u,w\}$ with
\[
 Q_u\simeq b\otimes|\det|_u^{z_u},\qquad
 D_w(Q)=\{a\otimes|\det|_w^{z_w}\}\sqcup R,
\]
where every member of $R$ is a character.
\end{enumerate}

\subsection{The two applications of the converse theorem}\label{sec:two-applications}

\sectionopening{In this subsection, we keep the two sets of local
conditions fixed while varying the weights. We first apply
Corollary~\ref{cor:two-split-converse} with the larger prime rank
and then apply it with the smaller prime rank.}
Given integers $n_0,R_0\ge0$, choose odd primes
\[
 p=2n+1,\quad p'=2n'+1,\qquad
 n\ge\max(1,n_0),\qquad n'\ge R_0p+n+1 .
\]
There are arbitrarily large primes. Put $M=p'$ and let $U$ be a finite
conjugation-stable set of split places containing $u$, disjoint from
a conjugation-stable avoidance set $D$. Require either the unrestricted
tower assertion above or that $U$ contain every place of residue
characteristic at most $M$.

\begin{proposition}[First application]\label{prop:first-family}
Assume items~1--4 above. There are enlarged types $T,T'$ of ranks
$p,p'$ on a common set with $S=S(T)=S(T')\supset U$, disjoint
from $D$, having the prescribed distinguished types over $U$.
For every $K\ge1$ there are steps $d_\phi\ge K$, $d'_\phi\ge p d_\phi$
such that for every nonempty unitary $Y$ of rank at most $R_0$
spherical off $S$, and every $\tau\in\mathcal T(T,d)$, some $A$
satisfies $\mathcal C_S(Y,\tau;A)$.
\end{proposition}
\begin{proof}
Choose the pair of initial types avoiding $U\cup D$.

Pick one place
in each conjugate pair of $U$, picking $u$ in its pair. At these
representatives append distinguished types of ranks $p,p'$,
respectively, to obtain $T,T'$ with common full set $S=S_0\cup U$.
The original half-set is nonempty and $u\notin S_0$.
Consequently each enlarged type has at least two prescribed
split places above distinct places of the real subfield. This is
the hypothesis of the two-place argument in
Corollary~\ref{cor:two-split}.
For a given bound $K$ take the steps of the initial types with
$H=\max(1,K,\kappa(T'))$.

Every pair of tests for the enlarged types
is a pair for the initial types. Both have a supercuspidal place
in the original nonempty half-set. The tower criterion applies
because on $U$ both have the required self-twists, including at the
conjugates, and off $U$ the residue characteristic exceeds both
ranks whenever the unrestricted assertion is unavailable.

Fix any nonempty unitary $Y$ of rank at most $R_0$ spherical off
$S$ and any $\tau\in\mathcal T(T,d)$. As $\tau'$ runs through
$\mathcal T(T',d')$, item~2 gives unitary cuspidal representations of rank $pp'$
weakly realizing $\tau,\tau'$ and exact off $S_0$, hence off $S$.
Proposition~\ref{prop:complex-test} gives their common components
at infinity. Since $r(Y)p\le n'$ and $d'_\phi\ge\kappa(T')$,
item~4 for $T'$ with $X=Y$ and $Z=\tau$ gives
\[
                   \mathcal C_S(Y,\tau;A)
\]
for some $A$. Both $Y$ and $\tau$ were chosen after the steps,
and $d_\phi\ge K$ as required.
\end{proof}

In particular, the proof uses item~2 only for the Cartesian product
$\mathcal T(T,d)\times\mathcal T(T',d')$ of the enlarged families.
It suffices to assume the existence of unitary cuspidal weak tensors
exact off $S$ for these pairs at the indicated common steps.

For $c_0\ge1$ take an odd prime $N=2m+1$ with $m\ge c_0$. In
Proposition~\ref{prop:first-family} take
\[ n_0=N^2+m+1,\qquad R_0=N,\qquad M=p' . \]
This fixes $N,p,p'$ before the choice of field and local class.

\begin{proposition}[Second application]\label{prop:second-family}
Assume items~1--6, with item~2 restricted as above. Suppose all
places of $k$ of residue characteristic at most $M$ split.
Let $w$ be split and $a$ a supercuspidal class of rank at most
$c_0$ over $k_w$. There exist a unitary cuspidal representation $Q$ of rank $N$ and
a unitary weak tensor $Y$ of $Q^\vee,Q$ such that
\[ D_w(Q)=\{a\otimes|\det|_w^z\}\sqcup R , \]
where $R$ consists of characters. We may take $Q$ spherical away
from $w$ and one further split place $u\notin\{w,w^c\}$.
\end{proposition}

\begin{proof}
Choose $u$ as in the statement and take $Q$ as in item~6, with
a distinguished class at $u$.
Let $U$ be the conjugation closure of $\{u,w\}$ and all places
of residue characteristic at most $M$. It is a finite set of split
places. Apply Proposition~\ref{prop:first-family} with
$D=\varnothing$. Once $T$ is fixed, take $K\ge\max(1,\kappa(T))$.

For every $\tau\in\mathcal T(T,d)$ we obtain
$\mathcal C_S(Q,\tau;A_\tau)$. At $u$ the two factors have
distinguished types of ranks $N,p$, with $p>N$. Hence $A_\tau$
is a unitary cuspidal representation by Proposition~\ref{prop:prime-pair}. The generic
induction condition of $\mathcal C_S$ now applies, and
Lemma~\ref{lem:unitary-exact} gives exactness off $S$.
Proposition~\ref{prop:complex-test} supplies the archimedean condition.

Since $Q^\vee$ is spherical off $S$ and $r(Q^\vee)r(Q)=N^2\le n$,
item~4 for $T$ yields $\mathcal C_S(Q^\vee,Q;Y)$.
Corollary~\ref{cor:distinguished-square} at $u$ proves that $Y$ is
unitary. Thus
\[
 r(Q)=N,\quad r(Y)=N^2,\quad
 s_v(Y)=\{\alpha^{-1}\beta:\alpha,\beta\in s_v(Q)\}
 \quad (\text{a.e. }v),
\]
with the prescribed support at $w$.
\end{proof}

Since $w\in U\subset S$, this conclusion gives no local tensor
identity at $w$. Lemma~\ref{lem:square-lines} below determines
the characters in $D_w(Y)$ by a separate argument.

\proofstep{Two variants when the unrestricted tower assertion holds}
In this paragraph the unrestricted tower assertion is assumed over
$k$ and over the quadratic extensions of $k$ constructed by
Lemma~\ref{rank:prescribe}. These are pulled back from totally real
quadratic extensions of $k^+$, contain the same two quadratic fields
and remain unramified over their real subfields, so they satisfy the
conventions of this section.
Suppose $X$ is a nonempty unitary isobaric sum and $Q$ a unitary cuspidal representation of
odd prime rank $N$ of distinguished type up to unramified twist at
a split $u$.

Suppose both are spherical at nonsplit places. Choose
$U$ to contain $u$ and all nonspherical places of either factor
together with their conjugates. With $n_0=r(X)N+N$ and $R_0=N$,
the first construction applies without any splitting requirement
on small residue characteristics. It gives the tensors of $Q,\tau$
needed in the second construction. The same argument with $X$ in
place of $Q^\vee$ gives a weak tensor of $X,Q$, without the final
unitarity assertion. If $X$ is empty take the empty tensor.

For arbitrary unitary cuspidal representations $\pi_1,\pi_2$ spherical at nonsplit places we use
two facts proved below (the second from the first variant over a quadratic
extension):
\begin{enumerate}
\item at a fresh split place there is a supercuspidal class of the test rank
with no nontrivial \emph{unramified} self-twist;
\item a weak tensor of $\pi_2,\tau$ is a unitary cuspidal representation if $\tau$ has
distinguished type up to unramified twist of odd prime rank at $u$, and at
another split place $u'$: $\pi_{2,u'}$ is spherical, $\tau_{u'}$ is
supercuspidal without nontrivial unramified self-twist, and the support of
the tensor at $u'$ is $\{\tau_{u'}\chi:\chi\in D_{u'}(\pi_2)\}$.
\end{enumerate}

Choose $u$ split and $U$ as above for the two cuspidal representations. Use
$n_0=r(\pi_1)r(\pi_2)$ and $R_0=r(\pi_2)$. After obtaining $T$,
choose $u'\notin S(T)$ split and add the new class at $u'$ to
form $T^+$. Take the steps for $T$ at least $\kappa(T^+)$.
Every test for $T^+$ is a test for $T$, so the first construction
gives $\mathcal C_{S(T)}(\pi_2,\tau;A_\tau)$. Crucially the
support identity still holds at $u'$ since this product uses the
\emph{old} exceptional set. Twisting by an unramified character
does not change the self-twist group.

Each summand of the support identity at $u'$ is a twist of a supercuspidal,
with singleton support, so by (2) $A_\tau$ is a unitary cuspidal representation. Exactness off
$S(T)$ implies exactness off $S(T^+)$, and the converse implication with
$T^+$ and common archimedean components gives a weak tensor of $\pi_1,\pi_2$
of rank $r(\pi_1)r(\pi_2)$. (This uses, and cannot supply, the unrestricted
tower assertion.)

\subsection{Cyclic types and globalization at two finite places}\label{sec:global-two}

\sectionopening{In this subsection, we prove items~1 and~6 used in
Section~\ref{sec:two-applications}. For the cyclic extension we use
only the arithmetic assertion of Lemma~\ref{rank:prescribe}.}

\begin{lemma}\label{lem:cyclic-types}
At every split $u$ and in each odd prime rank $p$ there is a unitary
supercuspidal class whose lift to the unramified extension of degree
$p$ consists of a single orbit of characters distinct on units.
Every such class admits a nontrivial unramified self-twist.
At a further split place $u'$ chosen outside any finite set there
is a unitary supercuspidal class of rank $p$ with no nontrivial
unramified self-twist.
\end{lemma}

\begin{proof}
Realize the unramified local extension of degree $p$ at $u$ by a global
cyclic $E/k$, and prescribe by Lemma~\ref{lem:char} a unitary Hecke character
$\theta$ of $E$ whose $p$ conjugates at the place over $u$ are distinct on
units, e.g.\ a faithful character of $\mathbb F_{q^p}^\times$ ($q$ the residue
size at $u$), trivial on the uniformizer; its orbit has length $p$ since
$x\mapsto x^q$ has order $p$. Cyclic induction
\cite[Ch.~3, Thms.~4.2(e), 5.1, 6.2]{AC} gives a unitary cuspidal representation with an
order-$p$ self-twist, whose lift at $u$ has support the $p$ distinct lines;
by Lemma~\ref{lem:B} each original support entry gives a nonempty invariant
submultiset of this orbit, so the original support is a singleton.
Call a unitary supercuspidal \emph{distinguished} if its unramified lift is
one orbit of unitary lines distinct on units. This is preserved by unitary
unramified twists and transport, and \eqref{eq:gram} gives
\[
 [B\{\sigma\},B\{\sigma\}]=p=\#\{\xi\in X:\sigma\xi\simeq\sigma\},
\]
so each such class has the self-twist.

For $u'$, take the place of the totally real subfield below it outside the
exceptions, prime to $p$ and split in $k(\mu_p)$; then $E'=k_{u'}(\varpi^{1/p})$
is cyclic totally ramified of degree $p$. Realize it by
Lemma~\ref{rank:prescribe}. Put $t=\varpi^{1/p}$, write $\kappa$
for the residue field, and prescribe a nontrivial character of
\[
 (1+t\mathcal O_{E'})/(1+t^2\mathcal O_{E'})\simeq(\kappa,+),
\]
extended trivially on the Teichm\"uller units and on $t$.
A generator acts on this quotient by multiplication by a primitive
$p$-th root of unity. No nonidentity power fixes the character,
since the difference of its scalar from one is invertible.
Globalize by Lemma~\ref{lem:char} and apply cyclic induction as
above. The conjugates are distinct on units.
An unramified self-twist $\chi$ pulls back to an unramified character fixing
each line (distinct unit restrictions), so $\chi\circ N_{E'/k_{u'}}=1$, and
$\chi=1$ since $f(E'/k_{u'})=1$.
\end{proof}

\begin{proposition}\label{prop:global-two}
Let $u,w$ be distinct split places, and let $b,a$ be supercuspidal
classes of ranks $N,d$ at $u,w$, respectively, with $d\le N$.
There is a unitary cuspidal representation $Q$ of rank $N$ spherical outside $\{u,w\}$
satisfying
\[ Q_u\simeq b|\det|_u^{z_u},\qquad
 D_w(Q)=\{a|\det|_w^{z_w}\}\sqcup R \]
for some $z_u,z_w\in\C$ and a multiset $R$ of $N-d$ unramified characters.
\end{proposition}
\begin{proof}
Put $G=\GL_N$. We use a Poincar\'e series, integrating over the
split center.

At the two places use the Bernstein components of
\[
         (G,b),\qquad
         (\GL_d\times\GL_1^{N-d},a\boxtimes 1^{\boxtimes(N-d)}).
\]
The component consists of smooth modules whose irreducible
subquotients have that supercuspidal support up to conjugation
and independent unramified twists. By the decomposition of Bernstein and Deligne, as
recalled in \cite[Thm.~1.41, p.~24]{Sol}, the right regular space of compactly
supported locally constant functions has a nonzero summand in
each such component. Indeed it maps onto any irreducible $\rho$
in the block by
$f\mapsto\int f(g)\rho(g^{-1})v\,dg$ for $v\ne0$.

This is nonzero
by averaging over an open compact fixing $v$, and the image is
a submodule. Irreducibles with the indicated support exist by
taking a constituent of normalized induction. Translate two
functions in these summands to have nonzero value at the identity.
By averaging the functions multiplied by all powers of a character
of the determinant valuation of order larger than the absolute
valuations on their supports, we can restrict them to valuation
zero. Each multiplication preserves the block since it twists
the cyclic module by an unramified character.

For every proper parabolic with radical $V$ we have
$\int_{V(k_u)} f_u(gvg')\,dv=0$ for all $g,g'$. This is the
local argument of \cite[Lemma~5.1, p.~12]{Muic}. Indeed otherwise
the cyclic right module generated by $f_u$ would have nonzero
$V$-coinvariants, by left translation and the indicated integration.
These coinvariants are finitely generated over the Levi, by
Iwasawa decomposition and finiteness of the span of the compact
translates of $f_u$.

A nonzero simple quotient would give a
nonzero map of the cyclic module into proper parabolic induction
by sending a vector to the function of its translates in that
quotient, with the modulus absorbed into the inducing representation.
The image would have an irreducible subquotient with proper
cuspidal support, impossible in this block.

Use maximal compact indicators at the remaining finite places
and a nonnegative smooth bump at infinity, positive at $1$.
With $f$ their product with $f_u,f_w$ take
\[
       P(g)=\int_{\R_{>0}}\sum_{\gamma\in G(k)}
                    f(t\gamma g)\,\frac{dt}{t}
\]
where $t$ is the common positive scalar at the infinite places.
On compact sets of $g$ the determinant norm confines $t$ to a
compact interval. Discreteness of $G(k)$ then leaves finitely many
$\gamma$.

At $g=1$ shrink the bump so that only elements with
$\gamma_\infty$ a common positive scalar can contribute. This
works because the possible $\gamma$ for the initial support are
finite and the scalar interval is compact. Such a scalar lies in
$\Q_{>0}$ since all its conjugates are equal. Its finite valuations
vanish by the determinant cutoffs, so it is $1$. Hence $P(1)\ne0$.

This is square-integrable on $G(k)\backslash G(\A_k)/\R_{>0}$
by compact support there. The constant terms vanish by unfolding
over $V(k)\backslash V(\A_k)$ and using the local integral at $u$.
For this unfolding one may use a compact set of representatives,
obtained by reducing the upper entries modulo $k$ in order of
increasing distance from the diagonal. Local finiteness as above
justifies integration and regrouping the sum. Project to a
cuspidal Hilbert summand and an archimedean compact type with
nonzero image \cite[(4.28)--(4.29), Thm.~4.30, pp.~25--26]{GZ},
where the two decompositions are credited to Gelfand,
Graev and Piatetski-Shapiro and to Borel.

The construction commutes with finite right translations.
By the restricted tensor decomposition proved above, fixing
all but either selected factor and applying linear functionals
to the other factors shows that the two local components belong
to the chosen blocks. The remaining finite components are spherical
because the projected vector is fixed by the corresponding maximal
compact subgroups. The two Bernstein components give the stated
support, including the unramified characters in $R$.
\end{proof}

\subsection{The initial product by cyclic induction}

\sectionopening{In this subsection, we apply cyclic induction as in
Section~\ref{sec:lab-adjoint}. Proposition~\ref{prop:initial-weak}
gives the weak product and its twisted Euler factors at all finite
places. We apply it to the two families in Theorem~\ref{th:induced-wt}.}

\begin{proposition}\label{prop:initial-weak}
Let $E/k$ be cyclic of prime degree $p$, $\theta$ a unitary Hecke
character of $E$, and $\pi$ a unitary cuspidal representation over $k$ of rank $d$
prime to $p$. Use cyclic base change and automorphic induction
\cite[Ch.~3, Thms.~4.2, 5.1, 6.2, pp.~202,212--213,215--217]{AC}.
Write $\Pi$ for the base change of $\pi$. Assume $\theta$ has
$p$ conjugates and for each nonidentity $\sigma$ there is a place
of $E$ where $(\theta^\sigma/\theta)^d$ is nontrivial.
Then the unitary cuspidal representation
\[ A=\operatorname{AI}_{E/k}\big(\theta\otimes\Pi\big) \]
is a weak tensor of $P=\operatorname{AI}_{E/k}\theta$ and $\pi$.

At every finite $v$ and for every character $\xi$ of $k_v^\times$
we have
\[ L_v(s,A_v\otimes\xi)=L_v(s,(P_v\otimes\xi)\times\pi_v) . \]
\end{proposition}
\begin{proof}
The base change $\Pi$ is cuspidal since the alternative forces $p\mid d$.
It is invariant under the cyclic group by matching at almost all
places and cuspidal uniqueness. The central characters of the
conjugates of $\theta\otimes\Pi$ distinguish them by the hypothesis,
so induction is cuspidal. More precisely, \cite[Ch.~3,
Thm.~4.2(e)]{AC} gives a cuspidal descent of the orbit sum.
The calculation in the proof of Theorem~6.2 there,
(6.5)--(6.6), identifies the good roots of this descent with
those of $A$, hence the representations agree by strong
multiplicity one. Theorem~5.1 there gives the strong lift,
and the same argument applies to $P$ using the orbit of
$\theta$. At a common good split place the two
Satake lists agree by concatenating the twists of the list of $\pi$
by the $p$ local values of $\theta$.

At a common good inert place
write $t$ for the value of $\theta$ on a uniformizer upstairs and
$\beta_j$ for the roots of $\pi$ downstairs. The induced tensor
candidate has polynomial
\[
  \prod_{j=1}^d(1-t\beta_j^p X^p)
  =\prod_{j=1}^d\prod_{\alpha^p=t}(1-\alpha\beta_j X).
\]
We prove the asserted local identities. At a split
$v$ this follows immediately by strong lifting and concatenation.
Otherwise let $w$ be the unique place above $v$. The two
inductions have the defining cyclic self-twist. Every character
of $k_v^\times/N E_w^\times$ is a power of its local component.

With $\xi_E=\xi\circ N_{E_w/k_v}$, the local cyclic product
\cite[Ch.~1, Prop.~6.9(i), pp.~60--61]{AC}, also proved in
Corollary~\ref{cor:ell-product}, gives
\[
\begin{aligned}
 L_v(s,A_v\otimes\xi)^p
   &=L_w(s,(\mathrm{BC}\, A)_w\otimes\xi_E),\\
 L_v(s,(P_v\otimes\xi)\times\pi_v)^p
   &=L_w(s,((\mathrm{BC}\, P)_w\otimes\xi_E)\times\Pi_w).
\end{aligned}
\]
By strong lifting both right sides equal
$\prod_\sigma L_w(s,\Pi_w\otimes\theta_w^\sigma\xi_E)$.
Indeed the cyclic orbit products are irreducible inductions of
unitary generic representations, and $\Pi$ is invariant.
Taking inverse polynomials, their constant terms one remove
any root of unity ambiguity. This proves exactness at $v$.

When $E/k$ comes from an extension of totally real fields,
$\theta^c=\theta^{-1}$ and $\pi^c\simeq\pi^\vee$, the good
roots also show $A^c\simeq A^\vee$ by strong multiplicity one.
The same computation works after passage to a field disjoint from
$E$ with the character pulled back by norm, provided the
cuspidality and character conditions persist.
\end{proof}

Theorem~\ref{th:induced-wt} below verifies the hypothesis on
$(\theta^\sigma/\theta)^d$ for regular test representations and
retains it throughout the preliminary tower. The congruence
argument for general pairs is given in Sections~\ref{sec:kw-change}--\ref{sec:wt-end}.

\subsection{Counting the lines of a weak tensor product}

\sectionopening{In this subsection, we count the characters in the
local support of a weak square. The comparison uses the poles of the
pair factors in Section~\ref{sec:test}.}

Let $F$ be a number field, $v$ a finite place, $K=F_v$ and $q$
the size of its residue field. Write $\nu=|\cdot|_K$ with
$\nu(\varpi)=q^{-1}$ for a uniformizer $\varpi$.
A support is a finite multiset of supercuspidal classes on general
linear groups over $K$. Its rank is the sum of their ranks. Write
$m_S(a)$ for the multiplicity of $a$ in $S$, $S^\vee$ for the
contragredient multiset, and $S\chi$ for the twist of its entries
by $\chi\circ\det$.

A line is a rank-one class, identified with
its smooth character of $K^\times$. Write $S_1$ for the multiset
of lines and $1$ for the trivial character. Fix additive characters
from one nontrivial character of the adeles trivial on $F$. Put
\[
 \Gamma_v(s;S,T)=\prod_{a\in S}\prod_{b\in T}
                     \gamma_v(s,a\times b),
 \qquad \gamma(s)=\epsilon(s)L^\vee(1-s)/L(s),
\]
counting repetitions, where the dual uses both contragredients.

\proofstep{Local and global hypotheses}
Suppose that $Q,Y$ are isobaric sums of unitary cuspidal
representations over $F$ of ranks $n,n^2$. Outside finitely many
places suppose the spherical roots of $Y$ are the ordered quotients
$\alpha_i^{-1}\alpha_j$ of the roots of $Q$. The following
deduction is relative to three hypotheses.
\begin{enumerate}
\item The global cuspidal Rankin--Selberg functional equations
hold after finite-order Hecke twists. Gamma factors multiply on
supercuspidal supports, are nonzero rational functions of $q^{-s}$
at finite places and translate $s$ to $s+z$ under a twist by
$\nu^z$.

At spherical places with an arbitrary character twist,
the local $L$, dual $L$ and epsilon factors are products of those
for the corresponding twisted inducing lines.
\item A finite-order character prescribed at one member of a
finite set of finite places extends to a finite-order Hecke
character trivial at infinity and at the other listed places.
Its order and further ramification are unrestricted.
\item For supercuspidals $a,b$ the factor $L(s,a\times b)$ has
no zeros and has a simple pole precisely when $a\nu^s\simeq b^\vee$.
Its epsilon factor has no zeros or poles. Duality and twisting
act on local supports in the indicated way.
\end{enumerate}
These inputs follow respectively from \cite[Thm.~2.1]{Cog}
and the automorphic factor rules of \cite[\S\S2.6,2.8]{Hen},
Lemma~\ref{lem:char}, and Lemma~\ref{lem:super-pair-pole} (cf.~\cite[(2.5.1.1), p.~32]{Wed}).
No local tensor parameter is assumed here.

\begin{lemma}\label{lem:square-lines}
Write $S,T$ for the supports of $Q,Y$ at $v$. For every smooth
character $\mu$ of $K^\times$,
\begin{equation}\label{eq:wild-lines-pairing}
 m_T(\mu)=\sum_a m_{S\mu}(a)m_S(a),
\end{equation}
where the sum runs over classes. Suppose
$S=\{b\}\sqcup\{\xi_1,\ldots,\xi_r\}$, where $b$ has rank $d>1$,
each $\xi_i$ is a line and $b\eta\simeq b$ implies $\eta=1$.
Then
\begin{equation}\label{eq:wild-lines-exact}
 T_1=\{1\}\sqcup\bigsqcup_{1\le i,j\le r}\{\xi_i^{-1}\xi_j\},
 \qquad |T_1|=1+r^2.
\end{equation}

\end{lemma}
\begin{proof}
\proofstep{Separation of the local variables}
Choose a finite set $D$ of finite places containing $v$, the
exceptions to spherical matching, all places of ramification of
the fixed data and those of nonzero additive conductor. With
$S_w,T_w$ the corresponding supports, set
\[
 R_w(s,\chi)=\frac{\Gamma_w(s;T_w\chi,\{1\})}
                       {\Gamma_w(s;S_w^\vee\chi,S_w)} .
\]
For a finite-order Hecke character $\omega$ trivial at infinity,
compare the functional equations for $(Y\omega,1)$ and
$(Q^\vee\omega,Q)$ by multiplying over ordered pairs of summands.
Outside $D$ the inducing lines in the two products agree after
multiplication by $\omega_w$. Thus the outside epsilon factors
and both outside Euler products agree, even where $\omega_w$
has introduced new ramification. The product equalities for
$L$ and its dual continue from their respective half-planes.

Indeed, for $U$ the union of $D$ and the infinite places, either
functional equation gives the product of the gamma factors in
$U$ as $L^U(s)/(\epsilon^U(s)L^{U,\vee}(1-s))$, with the
superscript denoting omission of $U$. Division therefore gives
\[
 \prod_{w\in D}R_w(s,\omega_w)=H(s),
\]
where $H$ is the inverse archimedean ratio, independent of
$\omega$. The extension theorem and comparison with $\omega=1$
show that $R_v(s,\chi)=R_v(s,1)$ for every finite-order local
$\chi$. All cancellations are in the field of meromorphic functions.

Write $R_v(s,1)=B(q^{-s})$. For each root of unity $\zeta$ choose
$z$ with $q^{-z}=\zeta$. Then $\nu^z$ has finite order, so the
translation rule gives $B(\zeta X)=B(X)$ as rational functions.
A nonzero point where $B$ is finite has an infinite orbit of equal
values. Clearing denominators shows that $B$ is a nonzero constant.
Every smooth $\chi$ is a finite-order character times $\nu^z$.
Choose $z$ to match the value at $\varpi$ and use finiteness of
the image of the compact unit group under a smooth character.
The translation rule now gives the same constant for every $\chi$.

\proofstep{Recovering the multiplicities}
Put $P_{A,B}(s)=\#\{(a,b)\in A\times B:a\nu^s\simeq b^\vee\}$,
counting occurrences separately. With positive order for a zero,
the third hypothesis gives
\[
 \operatorname{ord}_s\Gamma_v(s;A,B)=P_{A,B}(s)-P_{A,B}(s-1).
\]
Indeed the pole condition for the dual at $1-s$ is
$a^\vee\nu^{1-s}\simeq b$, equivalent to $a\nu^{s-1}\simeq b^\vee$.
Each $P$ vanishes for sufficiently large real part, since equality
of central characters at $\varpi$ fixes the real part of $s$
for each potential pair of equal rank. Comparing orders shows that
$P_{T\chi,\{1\}}(s)-P_{S^\vee\chi,S}(s)$ is invariant under
translation by one. Hence it vanishes identically. At $s=0$ with
$\chi=\mu^{-1}$ the first count is $m_T(\mu)$ and the second counts
ordered occurrences $a,b\in S$ with $a\mu\simeq b$. This proves
\eqref{eq:wild-lines-pairing}.

Twisting preserves rank. The pair $(b,b)$ contributes once exactly
when $\mu=1$, and mixed pairs contribute nothing. The remaining
pairs contribute once for each $(i,j)$ with $\mu=\xi_i^{-1}\xi_j$.
This proves \eqref{eq:wild-lines-exact}, including repetitions and
the case $r=0$. The value of the constant ratio was immaterial.
\end{proof}

\begin{lemma}[The rank obstruction]\label{lem:rank-obstruction}
In the setting of Lemma~\ref{lem:square-lines}, let $p$ be the residue
characteristic and suppose $p\mid d$. Then some entry of $T$ has rank
$e$ with $1<e\le n^2$ and $p\nmid e$.
\end{lemma}
\begin{proof}
The sum of the ranks of the entries of $T$ of rank greater than one is
\[
 (d+r)^2-(1+r^2)=d(d+2r)-1\equiv-1\pmod p .
\]
Hence some entry of rank $e>1$ is prime to $p$, and $e\le n^2$.
\end{proof}

If every supercuspidal class of such rank over $K$
admits a nontrivial character self-twist, this contradicts the
absence of nontrivial character self-twists for all entries of $T$.
That local assertion is an additional hypothesis. In a tower application
one must also supply the weak tensor product, the indicated shape
of the support after base change and both self-twist exclusions.
The count alone does not supply them.

\subsection{Unitarity of the auxiliary weak square}

\sectionopening{In this subsection, we count the characters in the
support at one finite place, using Lemma~\ref{lem:square-lines}.
We derive the three assertions of item~5 in
Corollary~\ref{cor:distinguished-square},
Proposition~\ref{prop:prime-pair} and Lemma~\ref{lem:unitary-exact}.}

We prove the unitarity assertion for the auxiliary cuspidal representation, allowing
real exponents in the weak tensor at the outset. Write $D_v$ for normalized
supercuspidal support, with multiplicities, and $s_v$ for the normalized
Satake multiset at a spherical place. For an isobaric sum
take the multiset union over the cuspidal summands in both
definitions. Twists on general linear groups are via the determinant.

\begin{proposition}\label{prop:square-unitary}
Let $P$ be a unitary isobaric sum of rank $n$ over a number field $F$.
Suppose that an isobaric sum $A$, allowing real twists, has
$s_v(A)=\{\alpha^{-1}\beta:\alpha,\beta\in s_v(P)\}$
almost everywhere, counting ordered pairs. Suppose at one finite
place $w$ that $D_w(P)=\{\lambda_1,\ldots,\lambda_n\}$ consists
of unitary characters. Then
\[
 D_w(A)=\{\lambda_i^{-1}\lambda_j:1\le i,j\le n\},
 \qquad A\text{ is unitary}.
\]

\end{proposition}
\begin{proof}
Here the comparison by twisted functional equations must be made
\emph{before} asserting that $A$ is unitary. We spell out why the
line count applies in this order. Use the cuspidal Rankin--Selberg
functional equations, multiplicativity of gamma factors on supports,
and the supercuspidal pole criterion as in the line count. Write
each member of $A$ as $\rho|\det|^y$ with $\rho$ a unitary cuspidal representation
and $y\in\mathbb R$.

For a finite-order Hecke character $\omega$,
the equation for that member twisted by $\omega$ is the one for
$\rho\omega$ at $s+y$ with dual variable $1-s-y$. There are
only finitely many shifts, so the Euler products on either side
can be compared in their respective common half-planes. Multiplying
the equations for $A\omega$ and dividing by the product for
$(P^\vee\omega)\times P$ therefore works for every such $A$.

Indeed, let $J$ contain $w$ and all finite exceptions to spherical
matching and to the unramified additive normalization. Outside $J$
both sides, after twisting, have the same inducing characters with
multiplicity, so the local factors cancel there even at places of
new ramification. For $v\in J$ put
\[
 R_v(s,\chi)=
 \frac{\prod_{a\in D_v(A)}\gamma_v(s,a\otimes\chi)}
 {\prod_{b,b'\in D_v(P)}
    \gamma_v(s,(b^\vee\otimes\chi)\times b')},
\]
using the same global additive character throughout. The product
of $R_v(s,\omega_v)$ on $J$ is independent of $\omega$ when
$\omega$ is trivial at infinity.

Prescribe any finite-order local
character at $w$ and the trivial character on $J\setminus\{w\}$
by the finite-order character extension lemma, allowing auxiliary
ramification. Comparison to $\omega=1$ makes $R_w(s,\chi)$
independent of those finite-order twists. Unramified finite-order
twists multiply $q_w^{-s}$ by arbitrary roots of unity, so this
nonzero rational function is constant. Every smooth local character
is finite order times an unramified complex power of the norm, hence
translation in $s$ gives the same conclusion for all $\chi$.

Write $\nu=|\cdot|_w$. Let $h(s)$ count lines $a$ of $D_w(A)$
with $a\chi\nu^s=1$, minus the number of ordered pairs with
$\lambda_i^{-1}\lambda_j\chi\nu^s=1$. The order of $R_w$
at $s$ is $h(s)-h(s-1)$ by the pole criterion and the dual factor
at $1-s$. Higher rank supercuspidals paired with a character have
no poles. Hence $h$ is periodic with period one and vanishes for
large real part, so $h=0$. Taking $s=0$ and varying $\chi$ proves
the asserted character multiplicities. They exhaust the rank $n^2$
read at a common good place.

The local central character of each member of $A$ at $w$ is the
product of its support characters there, since the normalizing
modulus of a parabolic is trivial on the center. It is unitary.
For $\rho|\det|^y$ of rank $r$ its absolute value on a uniformizer
is $q_w^{-ry}$, so $y=0$ summand by summand.
\end{proof}

\begin{corollary}\label{cor:distinguished-square}
Let $Q$ be a unitary cuspidal representation with distinguished type up to unramified
twist at a split place $u$. Then every weak tensor $Y$ of
$Q^\vee,Q$ is unitary.
\end{corollary}
\begin{proof}
By Lemma~\ref{rank:prescribe} choose a cyclic extension $M/k$ of
prime degree $r(Q)$ whose completion at the unique place $w$ over $u$
is the unramified extension of this degree. The twist at $u$ is unitary
by comparison of central characters. Let $P$ be the unitary cyclic
lift of $Q$. By Arthur and Clozel~\cite[Ch.~1, Prop.~6.8 and Ch.~3,
Thms.~4.2, 5.1]{AC} and Lemma~\ref{lem:B}, $D_w(P)$ is the orbit of
unitary characters in Lemma~\ref{lem:cyclic-types}, twisted by the
pullback of the unramified character under $N_{M_w/k_u}$.

Lift each unitary part
of a member of $Y$ to $M$ and restore its real twist on every
resulting cuspidal representation. Call the sum $A$. The lift of each unitary part
is a nonempty unitary isobaric sum by cyclic transfer. At good places
the residue-degree power rule commutes with products, inversion
and the restored real twists, since $q_{w'}=q_v^{f(w'/v)}$
for $w'\mid v$. Thus $A$ is a weak tensor of $P^\vee,P$.
Proposition~\ref{prop:square-unitary} at $w$ gives $A$ unitary.
Every member of $Y$ contributes a nonempty sum with its original
exponent. All these exponents therefore vanish.
\end{proof}

\begin{proposition}\label{prop:prime-pair}
Let $P,Z$ be unitary cuspidal representations with distinguished types up to unramified
twist at the same split place $u$, of distinct odd prime ranks
$p,p'$. Every weak tensor $A$ of $P,Z$ is a single unitary cuspidal representation.
\end{proposition}
\begin{proof}
The unramified twists are unitary by the central characters.
First consider the following form of Proposition~\ref{prop:square-unitary}
for two isobaric sums. If $D_w(P)$ and $D_w(Z)$ are lists
of unitary lines, the support of any weak tensor at $w$ is exactly
their product list and the tensor is unitary.

Indeed in the
argument above replace $(P^\vee\omega)\times P$ by
$(P\omega)\times Z$ and the denominator by the gamma product
over $D_v(P)\times D_v(Z)$ twisted on the first argument.
The same finite-order prescriptions make the quotient constant.
The order recurrence counts products $\lambda_i\lambda'_j$
of the two lists, which exhaust rank $r(P)r(Z)$. The central
character calculation is unchanged. This works for arbitrary
unitary isobaric sums in both factors.

Take two global cyclic extensions as in the construction of types
whose completions at $u$ are unramified of degrees $p,p'$.
The compositum has degree $pp'$ globally and locally, so it has
a unique place above $u$. Lift both factors and every constituent of the weak tensor
in stages, restoring each real exponent after lifting its unitary
part. The two orders of lifting any unitary member give the same
unitary isobaric sum by the good power rule and isobaric multiplicity one.

The result is invariant under the full Galois group, by the same
rule. At the top each factor has support consisting of its own
orbit of lines pulled back by the further norm. These lines
remain distinct on units because the norm of an unramified
extension is onto on units by class field theory. The two prime
factors of the Galois group act separately and transitively on
the respective lists. The products form a single free orbit.

Indeed a nontrivial stabilizer would contain an element of prime
order acting on just one list, where it would have to fix a line.
The two-factor test proves unitarity at the top and identifies
the product with this orbit at the specified place. Each original
member contributes a nonempty invariant submultiset there. Exactly
one member is therefore possible. Its real shift is zero as in
the square case.
\end{proof}

\begin{lemma}\label{lem:unitary-exact}
Suppose $\mathcal C_S(X,\tau;A)$ holds for unitary $X,\tau,A$,
with $\tau$ cuspidal and $X$ spherical off $S$. Then $A$ is exact
off $S$.
\end{lemma}
\begin{proof}
At $v\notin S$ the induction of the local members of $A$ is
irreducible by U(0) in the proof of Lemma~\ref{lem:swap} and
generic by \cite[Cor.~4.1.2]{CogFields} and
\cite[Thm.~9.7, p.~199]{Zel}. The induction prescribed by
$\mathcal C_S(X,\tau;A)$ is also irreducible and generic.

The two
have the same supercuspidal support, so they are isomorphic by the
interval argument in the proof of Theorem~\ref{th:lab-local}.
Multiplicativity for unlinked segments, also after a smooth
character twist $\xi$, gives
\[
 \prod_{\rho\in A}L_v(s,\rho_v\otimes\xi)
     =\prod_{\lambda\in D_v(X)}L_v(s,\tau_v\otimes\lambda\xi)
     =\prod_{\rho\in X}L_v(s,(\rho_v\otimes\xi)\times\tau_v).
\]
Indeed each spherical generic factor in $X$ is the irreducible
induction of its unramified lines. Taking reciprocals gives the
required polynomial identity.
\end{proof}

\proofstep{A second use of the line count}
We justify the cuspidality assertion of the second variant,
assuming only the first variant and strong cyclic transfer.
Put $x=\pi_2$, $Q=\tau$, $A=A_\tau$ and write $w=u'$.
First make a quadratic step by Lemma~\ref{rank:prescribe}, as
in the preparation at the end of Section~\ref{rank:tower},
marking $u,w$ and all nonspherical places of $A,x,Q$ and their
conjugates. In addition require ramification at a fresh split
place of odd residue characteristic where $x$ is spherical.

The associated character cannot fix $x$, since its twist of
an unramified support there has ramified entries. Thus the
lift of $x$ is cuspidal by \cite[Ch.~3, Thm.~4.2(a), p.~202]{AC}.
The lift of $Q$ stays cuspidal by the singleton support at the
split place $u$, and its local type there is preserved. Lift
$A$ summand by summand with the original shifts. Now all sums
are spherical at CM-nonsplit places. At the selected places
the hypotheses are unchanged. We retain the notation upstairs.
It suffices to prove that this lifted $A$ is a single unitary
cuspidal representation since each original member contributes at least one member
with the same real shift.

Apply the first variant to the dual of each unitary part of
$A$ and to $Q$, restoring the opposite shift. Thus we have a
weak tensor $B$ of $A^\vee,Q$. At $w$ write
$D_w(x)=\{\lambda_i\}$, all unramified. The prescribed support
of $A$ there is $\{Q_w\lambda_i\}$. Applying the gamma ratio
argument for the pair $A^\vee,Q$ and product $B$, which allows
real shifts on either side, gives for every unramified $\mu$
\[
      m_{D_w(B)}(\mu)
         =\#\{i: Q_w\lambda_i\mu\simeq Q_w\}
         =\#\{i:\lambda_i^{-1}=\mu\}.
\]
The last equality uses the choice of $w$. Thus any occurrence of
$x^\vee|\det|^t$ with $t$ real in $B$ accounts for the entire
unramified list. Taking the product of absolute values forces
$t=0$, and there is at most one such occurrence.

Let $y$ be the least real shift of $A$. The product of the
absolute values of all roots at one good place is one by the
unitary factors. Consequently the sum of real shifts weighted
by ranks is zero, and $y\le0$. Let $\overline A$ denote complex
conjugation, retaining the real shifts. Its good roots agree with
those of $A^\vee$ since $x,Q$ are unitary. Outside a sufficiently
large finite set $J$, including infinity, we have
\[
       L^J(s,A\times\overline A)=L^J(s,B\times x).
\]
Indeed the two root lists are the ordered products of the roots
of $A^\vee,x,Q$.

Equality continues from the right half-plane.
At $s=1-2y$ every shifted pair on the left has argument of real
part at least one. The diagonal terms for each occurrence with
shift $y$ give simple poles, and none of the other factors vanish
there by the boundary theorem of Section~\ref{sec:strong}.
Removing the finite factors at $J$ does not cancel these poles.

The local factors there are finite at arguments of real part at
least one, since the local components are generic and unitary,
with segment centers of absolute value below $1/2$, and the poles of
the local pair factors therefore have real part below one.
On the right even a factor evaluated further left can have a
pole only from a twist of $x^\vee$. More precisely a pole on the
real axis requires a summand $x^\vee|\det|^t$ with real $t$,
by the two possible poles of the completed cuspidal product.

Deleting finite and infinite factors introduces no poles, since
their reciprocals are entire. The preceding support count forces
$t=0$, so a pole at $1-2y\ge1$ is possible only at $1$ and has
order at most one. Hence $y=0$. The weighted sum then forces all
shifts to vanish, and the diagonal count leaves a single member.
This proves the assertion without using the second variant in
its own proof.

\section{Tame factors and uniform estimates for twists}\label{sec:grp3}

\sectionopening{In this section, we compute tame local factors, choose a common multiplier and prove uniform estimates for a family of twists.}

\subsection{Tame local factors and base change}

\sectionopening{In this subsection, we establish the local assertions
in the proof of Theorem~\ref{th:wild-conditional} that precede the
construction of a Weil parameter.}

\subsubsection{A prime-order self-twist from a division algebra}
\label{tame:filtration}

\sectionopening{In this subsubsection, we use the filtration of a
division algebra to obtain a self-twist of prime order. This gives the
tame alternative in Proposition~\ref{prop:rankdrop}.}

\begin{lemma}\label{lem:division-twist}
Let $K$ be a finite extension of $\mathbb Q_p$, with residue field
$k$ of order $q$ and uniformizer $\varpi$. Suppose $d>1$ and
each prime divisor of $d$ divides $q-1$. Then every irreducible smooth complex supercuspidal representation
$\pi$ of $\mathrm{GL}_d(K)$ satisfies
\[
 \pi\otimes(\eta\circ\det)\simeq\pi
\]
for some smooth character $\eta$ of $K^\times$ of prime order
dividing $d$. There is no depth restriction on $\pi$.

\end{lemma}
\begin{proof}
We use the characteristic-zero Jacquet--Langlands theorem
of Deligne--Kazhdan--Vign\'eras and Rogawski in the form
\cite[\S\S2.5--2.6, pp.~504--505]{Num}. For any central
division algebra of reduced degree $d$ over $K$, the bijection
from essentially square-integrable classes to irreducible smooth
classes of its multiplicative group preserves conductors and
central characters and respects twists via determinant and reduced
norm. Steinberg corresponds to the trivial representation.
In particular there is no restriction to prime $d$.

Take the unramified extension $L/K$ of degree $d$ with arithmetic
Frobenius $\sigma$ and residue field $l$. Form the cyclic algebra
\[
 D=\bigoplus_{i=0}^{d-1} L\Pi^i,\qquad
 \Pi^d=\varpi,\qquad \Pi a=\sigma(a)\Pi .
\]
Associativity follows by taking the skew polynomial ring modulo
the central relation. For $x=\sum a_i\Pi^i\ne0$ put
$w(x)=\min_{a_i\ne0}(d v_L(a_i)+i)$ with $v_L(\varpi)=1$.
The unique terms of least weight multiply to the unique leading
term of a product, so $w$ is additive under multiplication.

Thus $D$ has no zero divisors and is a division algebra by finite
dimensionality. Commuting with $L$ forces an element into $L$,
and commuting also with $\Pi$ forces it into $K$.
Write $\mathcal O_D=\{w\ge0\}$ with $w(0)=+\infty$,
$U=\mathcal O_D^\times$, and $U_j=1+\Pi^j\mathcal O_D$ for $j\ge1$.
Then $D^\times=\langle\Pi\rangle U$ and $U/U_1=l^\times$.

Write $N$ for reduced norm. It is the determinant of left
multiplication on the right $L$-space $D$. Indeed the operators
from $L$ are diagonal with pairwise distinct embeddings on the
basis $\Pi^i$, and together with right scalars they span all
diagonals by independence of embeddings. The shift $\Pi$ then
gives the full matrix algebra over $L$, proving the splitting.
Consequently $N(\Pi)=(-1)^{d-1}\varpi$, $N(a)=a^d$ on $K^\times$
and $\overline{N(u)}=N_{l/k}(\bar u)$ on $U$. For the last formula
reduce the integral matrix modulo $\varpi$. Its diagonal entries
are the conjugates of $\bar u$ and terms of positive weight
contribute strictly lower triangular entries.

Let $\rho$ correspond to $\pi$. It is finite dimensional since
$D^\times/K^\times$ is compact, the center acts by scalars and
the orbit of a smooth vector thus spans a finite dimensional space.
Its kernel contains $U_j$ for large $j$ by taking a basis.
Since $p\nmid d$, raising to the $d$th power is an automorphism
of $1+\varpi\mathcal O_K$ by Hensel's lemma. We can therefore
make the central character trivial there by twisting by a character
through $N$. Explicitly prescribe the inverse central character on
$d$th roots in this principal unit group and extend trivially
on Teichm\"uller units and $\varpi$. This does not change the
self-twists.

If $U_1$ acts nontrivially, take the last $j\ge1$ for which $U_j$
acts nontrivially; since $U_{j+1}$ acts trivially, $U_j/U_{j+1}$
acts. Decompose under the finite abelian normal group
$U_j/U_{j+1}\simeq(l,+)$ via $1+x\Pi^j\mapsto\bar x$ for
$x\in\mathcal O_L$. The weights form one orbit by irreducibility.
Fix a nontrivial weight
\[
 \lambda_b(x)=\exp\bigl(2\pi i\,\mathrm{Tr}_{l/\mathbb F_p}(bx)/p\bigr),
 \qquad b\in l^\times ,
\]
using nondegeneracy of the trace pairing. Let $H$ be its stabilizer
in $D^\times$. If $U_1$ acts trivially, instead take any weight
of $U/U_1=l^\times$ and its stabilizer $H$.
In either case $K^\times\subset H$, so $w(H)=m\mathbb Z$ with
$m\mid d$. If $m>1$, choose a prime $\ell\mid m$. The unramified
character of $K^\times$ taking $\varpi$ to a primitive $\ell$th
root kills $N(H)$ since $v_K\circ N=w$.

Suppose now $m=1$. In the case of $U/U_1$, an element of $H$
of weight one acts by Frobenius on $l^\times$, its unit part acting
trivially since $U/U_1$ is abelian. The chosen
multiplicative character is invariant under Frobenius and hence
factors through $N_{l/k}$, since the kernel of this norm consists
of the $(q-1)$st powers. Extend the resulting character of $k^\times$
to $K^\times$ and remove its norm twist. Now $U$ acts trivially
and the quotient generated by $\Pi$ is cyclic, giving a line,
that is a character $\chi'\circ N$ with $\chi'$ unramified.
Thus the original division representation was a norm character,
which would give a twist of Steinberg, impossible for $d>1$.

For $j\ge1$, conjugation by $u\in U$ acts on the additive layer by
$x\mapsto\bar u^{1-q^j}x$, while $\Pi$ acts by $x\mapsto x^q$.
If $d\mid j$, units act trivially, so $w(H)=\mathbb Z$ forces
$b\in k^\times$ by Frobenius invariance. Restricted to $x\in k$
the weight then has coefficient $db\ne0$ for the trace of
$k/\mathbb F_p$. This contradicts triviality on the central
principal units $1+\varpi^{j/d}\mathcal O_K$.
Thus $g=\gcd(d,j)<d$. The stabilizer $H\cap U$ reduces to
$\mathbb F_{q^g}^\times$, by nondegeneracy of the trace.

Its norm residues are $(d/g)$th powers in $k^\times$ by
transitivity of finite field norm. Choose a prime $\ell\mid d/g$.
Since $\ell\mid q-1$, a residue character of order $\ell$ exists
and kills these powers. Choose $h\in H$ of weight one and extend
the residue character to $K^\times$ by making it trivial at the
uniformizer $N(h)$. This character kills $N(H)$ because
$H=\langle h\rangle(H\cap U)$.

In all possible cases we have a character $\eta$ of the required
order trivial on $N(H)$. On the weight space indexed by the coset
$xH$ multiply by $\eta(N(x))$. These scalars are well defined and
give an invertible intertwiner from $\rho$ to
$\rho\otimes(\eta\circ N)$ since left translation permutes the
spaces. Twisting back and applying Jacquet--Langlands proves
the assertion.
\end{proof}

\subsubsection{The two local cases in the auxiliary tower}
\label{tame:terminal}

\sectionopening{In this subsubsection, we use
Lemma~\ref{lem:division-twist} to study the supercuspidal support
at the top of a cyclic tower. Lemma~\ref{lem:final-lines} gives a
criterion for every member of this support to be a character.}

A support is a finite multiset of supercuspidal classes, of degree
equal to the sum of their ranks. Call it principal if all terms
are lines. A self-twist below means a nontrivial character
stabilizing an individual term. A twist permuting an entire support
is not needed.

\begin{lemma}\label{lem:final-lines}
Suppose local lifting through a prime cyclic step replaces each
term of degree $a$ either by one term of degree $a$ or by $\ell$
terms of degree $a/\ell$, where $\ell$ is the step degree.
Suppose also that twisting commutes with lifting by composition
with the local norm and that a self-twist by a nontrivial character
of the step forces the second case. Split steps act by identification
on each completion. These are the support properties needed from
cyclic base change.

Let a finite tower end at a field of residue
cardinality $Q$ and residue characteristic $p$ with
\[
 \ell\mid Q-1\quad (\ell\le C\text{ prime},\ \ell\ne p)
\]
and with no self-twist on any term of the final support. Consider
a starting packet of total degree at most $C$ for which each
summand of degree $a$ satisfies one of the following conditions.
\begin{enumerate}
\item The residue characteristic $p$ exceeds $a$.
\item The summand is a singleton of prime degree $a$ having
a self-twist.
\end{enumerate}
Then the final support is principal.
\end{lemma}

\begin{proof}
In the first case each term obtained from a summand of
degree $a$ has degree $d\le a<p$. Each prime divisor of $d$
divides $Q-1$, so Lemma~\ref{lem:division-twist} excludes
$d>1$. In the second case
a split into smaller terms produces only lines, which stay lines.
As long as no splitting has occurred a self-twist persists.
If its norm pullback were trivial then local class field theory
would make it a character of the cyclic step, forcing splitting.

Hence no singleton of degree greater than one remains.
\end{proof}
The argument applies separately at every place above the
prescribed starting set. In particular one may use two auxiliary
prime ranks $a,a'$ with $C=a+a'$, enforcing the second condition
at all tested places over $p\le\max(a,a')$. At conjugate places
the same condition passes to transported duals and character
twists, because transport and inversion preserve nontriviality
of a self-twist and twisting commutes with twisting.

The numerical congruence alone can be obtained by a finite
unramified local extension. Take its degree divisible by the
orders of the original residue cardinality modulo the indicated
primes $\ell$, and factor that degree into prime steps. In
particular their least common multiple divides
$\operatorname{lcm}_{\ell\le C,\ \ell\ne p}(\ell-1)$, with the
index restricted to primes and an empty least common multiple
equal to one. The congruence
persists under further extension. This observation alone gives
no global tower with prescribed splitting or disjointness.

\subsubsection{One ramified twist for the whole test family}
\label{tame:family}

\sectionopening{In this subsubsection, we choose a single ramified
character for all members of the family. Lemma~\ref{lem:common-ramification}
keeps the choice independent of the exceptional sets of the weak
products.}

Let $F$ be a number field, $S$ a finite set of finite places,
$X,Z$ nonempty isobaric sums of unitary cuspidals of ranks $r,m$,
and $\tau$ a varying unitary cuspidal of fixed rank $h$.
Assume at each $v\in S$ that
$\tau_v=b_v|\det|_v^{z_{\tau,v}}$ with $b_v$ a fixed supercuspidal.
For each $\tau$ assume given an isobaric sum $A_\tau$ of rank $mh$
whose spherical parameters almost everywhere are the pairwise
products for $Z,\tau$. The exceptional set may depend on $\tau$.

For an isobaric sum $Y$ write $P_v(Y)$ for its local supercuspidal
support. Write $P\chi$ for the twist of each term by $\chi\circ\det$,
and $\Gamma_v(s;P,T)$ for the product over $P,T$ of the local
Rankin--Selberg gamma factors with respect to the local component
of a fixed global additive character. Let $P_v^0$ be the list
of the central character of $X_v$ and $r-1$ trivial lines.

\begin{lemma}\label{lem:common-ramification}
There is one finite-order Hecke character $\mu$, trivial at infinity
and at any further prescribed finite set disjoint from $S$, such
that for every test $\tau$ and every $v\in S$,
\[
 \Gamma_v(s;P_v(X)\mu_v,P_v(A_\tau))
 =\Gamma_v(s;P_v^0\mu_v,P_v(A_\tau)).
\]
No term of $P_v(X)\mu_v$ is an unramified twist of the dual of
a term of $P_v(A_\tau)$. The conductors at $S$ may be chosen
arbitrarily large and even.

\end{lemma}
\begin{proof}
We use the global Rankin--Selberg functional equations, local
multiplicativity and the standard supercuspidal factor formulas.
First fix $\tau$ and a place $v\in S$. For a finite-order local
character $\xi$ consider
\[
 R_v(s,\xi)=
 \frac{\Gamma_v(s;P_v(A_\tau)\xi,\{1\})}
 {\Gamma_v(s;P_v(Z)\xi,\{\tau_v\})}.
\]
Include $v$ and all exceptional finite places for this comparison
in a finite set $D$. By Lemma~\ref{lem:char} extend $\xi$ to
a finite-order Hecke character trivial on $D\setminus\{v\}$ and
at infinity, allowing extra ramification away from $D$.

Compare the functional equations for
the standard function of $A_\tau$ and the pair $(Z,\tau)$, twisting
the first argument of each. Outside $D$ all finite factors agree
term by term on inducing lines, including at new ramification.
Thus the product of gamma ratios over $D$ equals the inverse
archimedean ratio. Indeed each product of gamma factors over $D$
and infinity equals the complementary partial $L$-function divided
by the complementary epsilon product and complementary dual
$L$-function at $1-s$. Compare with the trivial twist. All terms
except the one at $v$ cancel, so $R_v(s,\xi)=R_v(s,1)$.

This rational function of $q_v^{-s}$ is constant. To see this,
write an arbitrary smooth local character as a finite-order
character times $|\cdot|_v^z$. For the finite-order character
trivial on a uniformizer and with a prescribed restriction to units,
the unramified part translates $s$ by $z$. In particular for
finite-order unramified characters the rational function is
invariant under multiplication of its variable by all roots of
unity. Its Laurent expansion at zero has only the constant term.
Hence with $c_{\tau,v}\ne0$ we have
\[
 \Gamma_v(s;P_v(A_\tau),\{1\})
   =c_{\tau,v}\Gamma_v(s+z_{\tau,v};P_v(Z),\{b_v\}).
\]
Only the right hand argument and the nonzero scalar vary.

For completeness, if the additive character is trivial on
$\mathfrak p_v^{-b}$ but not on $\mathfrak p_v^{-b-1}$, the order
at $q_v^{-s}=0$ of the left hand side is
$\sum_{\rho\in P_v(A_\tau)} a(\rho)+bmh+u$, where $a(\rho)$
is its standard conductor exponent and $u$ counts unramified
lines. Indeed each epsilon factor contributes its exponent,
and precisely the unramified lines contribute a denominator
of degree one in $q_v^s$ to the gamma quotient.
Translation preserves this order, so the sum of conductors is
bounded independently of $\tau$.

There are finitely many possible
terms up to unramified twist. Indeed for each degree $d>1$,
\cite[\S\S2.5--2.6, p.~505]{Num} gives the division algebra
formula $a(\rho)=j+d-1$ with $j$ the least kernel depth, due to
Godement and Jacquet, and the conductor-preserving Jacquet--Langlands
correspondence of Deligne--Kazhdan--Vign\'eras and Rogawski.
Thus one common $U_J$ acts trivially. Normalize the central
value at $\varpi$ to one by an unramified twist. The division
representations now factor through the finite group
$D^\times/(\langle\varpi\rangle U_J)$, where here $D$ denotes
the division algebra. For lines the finite unit quotient suffices.

For each representative apply Jacquet and Shalika~\cite[Prop.~4.1
and \S4.2, eq.~(1), pp.~326--327]{JS85} to each
supercuspidal of $P_v(X)$ and of $P_v^0$. The resulting product
of twisted line factors depends on the first support only through
rank and central character. Explicitly, if $1+x\mapsto\psi_v(x/c)$
describes the twist on the half-conductor subgroup, the twisted
line factor for a fixed character $\alpha$ divided by the twisted
trivial-line factor is $\alpha(c)$ by the local Gauss sum.
This proves the required equality at one common threshold.

The threshold persists under unramified twists of the representative
by translation of $s$. To exclude dual matches, fix each pair
$\rho,\rho'$ of first term and representative of the same rank
$e$. A match forces $\mu_v^e$ on units to equal
$(\omega_\rho\omega_{\rho'})^{-1}$ there. For any fixed depth
the subgroup of $e$th powers of the principal units at that depth
is open by Hensel's lemma. Thus all characters with the indicated
$e$th power have bounded conductor. Increasing the threshold for
the finite list excludes every match.

Finally for any even $a\ge2$ above the threshold choose a character
of the units modulo $1+\mathfrak p_v^a$ nontrivial on the last
layer, possible by finite abelian duality. Assign value one on
a uniformizer. Apply Lemma~\ref{lem:char} simultaneously
to these choices and the prescribed trivial characters.
This time the local choices and hence the global character
are independent of $\tau$.
\end{proof}

The argument presupposes the weak products $A_\tau$ with the
given type restrictions. It neither supplies their existence nor
gives the analytic converse theorem producing a weak product of
$X$ and $Z$. In particular, the principal-support conclusion of
the preceding tower argument alone does not imply either hypothesis.

\subsection{A common multiplier by paired conductors}\label{sec:paired-conductors}

\sectionopening{In this subsection, we pair conjugate places in the
functional equation and apply Lemma~\ref{lem:paired-scalar} to compute
the multiplier in Section~\ref{sec:class-padding}.}

We return to item~4 of Section~\ref{sec:wild-auxiliary-tensor}.
Put $a=r(X)$, $b=r(Z)$, $M=2n+1$ and $S=S(T)$. Use the trace
characters $\psi_v=\psi_v^0$ of \eqref{eq:psi}.

\begin{lemma}\label{lem:paired-scalar}
Let $\tau\in\mathcal T(T,d)$ and let $A=A_\tau$ be a unitary weak
tensor of $Z$ and $\tau$. For every finite $v$ and every character
$\eta$ of $k_v^\times$ we have
\[ \gamma(s,A_v\otimes\eta,\psi_v)=
\gamma(s,(Z_v\otimes\eta)\times\tau_v,\psi_v) . \]
Moreover $\gamma_\infty(A,1)=\gamma_\infty(Z,\tau)$.
\end{lemma}
\begin{proof}
By separation of local variables as in Lemma~\ref{lem:square-lines},
the quotient at a finite place is independent of $s$ and $\eta$.
Equality of the Satake multisets almost everywhere implies
\[ \omega_A=\omega_Z^M\omega_\tau^b \]
by uniqueness of Hecke characters.

At a given $v$ choose $\eta$
of sufficiently large conductor for these fixed representations.
By stability the ratio is one. Indeed, the proof of
Proposition~\ref{prop:autstab} uses only irreducibility and genericity
in the application of Jacquet and Shalika~\cite[Prop.~4.1, p.~326]{JS85}.
These hypotheses hold for the local components of the unitary isobaric sums. The global functional equations now give the equality at infinity.
\end{proof}

\proofstep{Infinity types of the tests and their products}
We refine Lemma~\ref{lem:paired-scalar} to an equality of local
parameters at each complex place.
At a complex place write an inducing character as
$\chi_{h,u}(z)=(z/|z|_{\rm usual})^h|z|_\C^u$.
For a generic unitary representation $|\Rea u|<1/2$ by Lemma~\ref{lem:swap}.
For algebraic weights as in the tests, the two infinitesimal
character lists are the highest weights shifted by
$(n-i)_{0\le i\le 2n}$, hence are $d_\phi(n-i)$ and their negatives
as multisets. The local normalized principal series has lists
$u+h/2,u-h/2$ by the triangular evaluation computation in
Proposition~\ref{prop:cyc} with the common twist omitted.

Both numbers are integers. Therefore $u\in\frac12\Z$, and the
strict bound forces $u=0$. The angular list is uniquely
$2d_\phi(n-i)$. The same argument for the translated highest
weights of Section~\ref{sec:class-padding} adds $2c_\phi$
to that angular list. Here the weights specify infinitesimal
character in the algebraic representation convention. Taking
the dual convention negates both lists and leaves the centered
family unchanged.

\begin{proposition}\label{prop:complex-test}
In Lemma~\ref{lem:paired-scalar} let $\phi$ induce a complex place $v$.
Write $D_v^\infty$ for the corresponding Weil parameter. Then
\[ D_v^\infty(A)\simeq \bigoplus_{i=0}^{2n}
 D_v^\infty(Z)\otimes\chi_{2d_\phi(n-i),0} . \]
In particular $\gamma_\infty(X\otimes\mu,A)$ is independent of
$\tau$ for every finite-order Hecke character $\mu$ trivial at infinity.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:paired-scalar}, the finite gamma factors agree
after any smooth character twist. We may therefore twist the first
argument in the global equations by any unitary Hecke character. At each
complex place prescribe independently a twist $\chi_{L_v,0}$,
$L_v\in\Z$. These prescriptions extend.

On diagonal units $y$
the quotient $y/y^c$ is a root of unity, and the product of
the angular characters is trivial on a sufficiently deep congruence
subgroup of the units by the proof of Lemma~\ref{lem:char} with $S$ empty, since its square
has finite image. Impose triviality on the corresponding open
finite units and on $k^\times$. The remaining quotient is
a finite ray class group, so the character extends by
divisibility of the unit circle.

The two infinite gamma products now agree for every tuple
$(L_v)$. The parameter lists to compare are the inducing
characters of $A_v$ and the products of those of $Z_v,\tau_v$.
Both have $|\Rea u|<1/2$ since the test has $u=0$.
On $\Rea s<1/2$ the numerator gamma functions have no poles
and the denominator gives zeros at
$-u-|h+L_v|/2-j$ for $j\ge0$. Negate the zero multiset
and subtract its translate by one. The two sides have the same
sum over $v$ of
\[
     F_v(L_v)=\sum_{(h,u)}[u+|h+L_v|/2]
\]
in the free abelian group on $\C$.

Varying one integer shows
that the difference at that place is independent of the integer.
It vanishes because the supports escape every bounded set as
$L_v\to+\infty$. For the translation $T_t[z]=[z+t]$ one has
\[
 F_v(L+1)+F_v(L-1)-(T_{1/2}+T_{-1/2})F_v(L)
       =(T_{1/2}-T_{-1/2})\sum_{h=-L}[u].
\]
Indeed terms with $h+L\ne0$ cancel. The displayed difference of
translations is injective on finite sums, since its kernel would
be periodic under translation by one. Thus the inducing lists
agree place by place. In particular the infinite components of
the product are fixed when those of $Z$ and the test are fixed.
The scalar $c_\tau$ equals one and the multiplier for $X$ is
independent of $\tau$ by the complex tensor rule.
\end{proof}

\proofstep{One choice of finite ramification}
By Lemma~\ref{lem:paired-scalar}, the standard gamma factors of
$A_v$ for $v\in S$ lie in a fixed translation family as $\tau_v$
varies by unramified twists. Apply Proposition~\ref{prop:uniform}
with $T=D_v(A)$ of degree $bM$ and first support $D_v(X)$.
Use Lemma~\ref{lem:char} to choose one finite-order global twist
$\mu$ trivial at infinity, taking equal even conductor
$m_v=m_{v^c}$ above both thresholds in each pair.

With additive
conductor exponent $\delta_v$ and linearization element $c_v$
of valuation $m_v+\delta_v$, the full high-twist formula gives
\[
 \gamma_v(s,X_v\mu_v\times A_v)
 =\gamma_v(s,\mu_v)^{abM}
 \omega_{X_v}(c_v)^{bM}\omega_{Z_v}(c_v)^{aM}
 \omega_{\tau_v}(c_v)^{ab}.
\]
Only the last term varies. Relative to a reference test, a shift
$z_v$ at $v$ entails shift $-z_v$ at $v^c$ by conjugate self-duality.
The product ratio is
\[
 q_v^{-abM z_v(m_v+\delta_v)}
 q_{v^c}^{abM z_v(m_{v^c}+\delta_{v^c})}=1
\]
by invariance of residue sizes and trace conductors.

Off $S$ use the list of local summands of $Z_v$ twisted by each
$\lambda\mu_v$ for $\lambda\in D_v(X)$. Exactness for every
character twist identifies the Euler polynomial of this list
against $\tau_v$ with that of $(X_v\mu_v)\times A_v$ by multiplying
over the unramified lines $\lambda$. Cancelling the matching
forward factors from the gamma identity leaves two dual inverse
polynomials differing by a Laurent monomial unit. Their constant
terms one force equality of the polynomials and of the epsilon
factors, including at extra ramification of $\mu$.

At any one
place in $S$ uniform stability excludes every contragredient match
up to norm twist. The character $\mu$ given by uniform stability is
chosen independently of $\tau$, so this exclusion holds for every
test at once. Hence no global cuspidal pair can be so related.
Ordinary cuspidal Rankin--Selberg theory supplies entire completed
factors and strip bounds. Multiplying the functional equations gives
a common omitted gamma product by the paired calculation and the
archimedean hypothesis.

On a half-plane of absolute convergence of
the dual products one can use the quotient for one reference test
to extend the common multiplier across exceptional points, since the
dual product is nonzero there. Each remaining identity extends by
continuity separately. The family is nonempty by
Lemma~\ref{lem:nonempty} for every nonempty $T_1$.

\proofstep{Bounds for the test representation}
The omitted finite factors both equal one by the exclusion of
contragredient matches up to unramified twist and the segment
formula. Hence the functions in the finite test are the ordinary
finite Rankin--Selberg products. For each pair in the product
the completed function is entire and bounded in finite-width
vertical strips by \cite[Thms.~9.1--9.2, p.~74]{CogFields}.
Indeed, even for equal ranks a global contragredient match up to
an imaginary norm twist would give an excluded local match at
every place in $S$. Its finite part is
entire. It has polynomial growth on each such strip, as we now
verify. The same proof works for the added rank-one data in
Section~\ref{sec:class-padding}, since the other rank is $M>1$.

Take $\Rea s=c>2$ sufficiently far to the right. Absolute
convergence bounds the finite part there and the dual at $1-s$
on the other boundary $\Rea s=1-c$. On this latter line the
functional equation bounds the finite part by a constant times
a ratio of gamma products. The numerator and denominator have
the same number of complex gamma functions. Stirling's formula
\cite[(5.11.3), (5.11.9)]{DLMF} bounds the ratio by a polynomial
in $1+|\Im s|$ at large height. The exponential factors cancel
up to bounded ratios since all shifts are fixed.

Throughout the
strip the reciprocal infinite factors have at most exponential
growth, and the completed function is bounded. Choose $C>c$
and divide the finite function by $(s+C)^j$ with $j$ large
enough for boundedness on both boundaries. Apply the maximum
principle to the quotient times $e^{\delta s^2}$ on expanding
rectangles and let $\delta\downarrow0$, as in the boundary
argument above. This proves polynomial growth, with constants
allowed to depend on the test.

Where $Z_v$ and $X_v\mu_v$ are spherical, replace each twisted
summand in the test datum by its unramified inducing lines.
The spherical generic inductions are irreducible, so all pair
factors with $\tau_v$ are preserved by multiplicativity. At
the remaining places retain the generic summands. For a segment
of length $h$ in $Z_v$ the real exponents of its support after
twist by $\lambda\mu_v$ have absolute value strictly less than
\[
     1/2+(h-1)/2+1/2=(h+1)/2\le (b+1)/2\le n+1.
\]
Here $\mu$ is unitary and $\lambda$ comes from the spherical
generic unitary factor $X_v$.

Almost everywhere $h=1$. For the
Euler products and their duals the exact identities above
permit the common half-plane $\Rea s\ge 3$. Indeed the actual
unitary pairs have local poles of real part less than one by the
segment formula, and at good places every product of roots has
absolute value less than $q_v$. This yields normal absolute
convergence there by comparison with $\sum_v q_v^{-2}$.

In the notation of Section~\ref{sec:class-padding} take
\[
 B=n+1,\qquad x=3,\qquad k_w=0,
\]
with the paired conductors above; the right half-plane multiplier is regular
there (pole bounds for the dual factors, nonvanishing of the dual finite
product). Take the maximal step threshold over ranks $1,\ldots,n$ and apply
the argument adjoining characters to the twisted datum. Untwisting by
$\mu^{-1}$ restores the support and preserves unitarity and irreducibility,
and regrouping the lines at the split places gives back the original local
summands. So the fourth assertion reduces to the restricted rank-$n$
assertion below.

\subsection{Uniform estimates for a family of twists}
\label{sec:uniform-edge}

\sectionopening{In this subsection, we estimate the twists in the
converse theorem by comparing nearby vertical lines.
Proposition~\ref{prop:nearby-line} makes the dependence on the
conductors explicit.}

The polynomial bound above allows constants depending on the test; a converse
with one testing rank much larger than the proposed rank may need uniformity
over the family. We prove this extra estimate in the two applications above,
also at small residue characteristic. The restricted converse does not use
it.

\proofstep{An analytic criterion}
Consider pairs $F_\tau,L_\tau$ of meromorphically
continued Euler products over finite places.
Fix $r\ge1$. For $D=F_\tau,L_\tau$ assume a
functional equation giving the following identity
of absolute values on a common left half-plane.
\begin{equation}\label{eq:side-gamma}
 |D(s)|=Q_D^{1/2-\Rea s}|D^\vee(1-s)|
  \prod_j\left|
 \frac{\Gamma_{v_j}(1-s+\overline{a_j})}
      {\Gamma_{v_j}(s+a_j)}\right|.
\end{equation}
Here the number of factors is uniformly bounded,
$v_j\in\{\R,\C\}$, $\Rea a_j\ge-A$ uniformly, and
$Q_D>0$ includes the discriminant, with
$Q_{L_\tau}\ge1$. A denominator
pole gives zero. Assume $|D^\vee(w)|$ is bounded
above and below by positive constants uniformly on
$\Rea w\ge A_0$ for some $A_0$. This is the form
of the equation for unitary products with conjugate
dual infinite factors and root numbers of modulus
one. Put $d_\R=1$, $d_\C=2$ and
\[
 {\mathcal H}_D(t)
   =Q_D\prod_j (1+|\Rea a_j|+|t+\Im a_j|)^{d_{v_j}}.
\]

\begin{proposition}\label{prop:nearby-line}
Under these hypotheses the following conditions
are equivalent.
\begin{enumerate}
\item For each $\theta>1$ and all sufficiently large
integers $h$ depending on $\theta$, a constant
$C_{\theta,h}$ works for every $\tau$ and
$s=1/2-h+\ii t$, in the sense that there is
an $s'$ satisfying
\[
 \begin{gathered}
 |F_\tau(s)|\le C_{\theta,h}|L_\tau(s')|^r,\\
 -\theta h\le\Rea s'\le\Rea s,\qquad
             |\Im(s'-s)|\le1 .
 \end{gathered}
\]
\item For each $\eta>0$ one has
$\mathcal H_{F_\tau}(t)\ll_\eta
\mathcal H_{L_\tau}(t)^{r+\eta}$ uniformly in $\tau,t$.
\end{enumerate}
If the second bound holds with $\eta=0$, one can
take $\Rea s'=\Rea s$.

In the implication to the first
condition one may also multiply $F_\tau$ by additional
factors uniformly bounded in $\tau,t$ on each of
the stated lines.
\end{proposition}
\begin{proof}
For $u$ in a compact interval sufficiently far to
the right, set $s=1/2-u+\ii t$. Uniformly for
these $u$ we have
\begin{equation}\label{eq:side-size}
 |D(s)|\ll\mathcal H_D(t)^u,\qquad
 |D(s)|\gg_\delta\mathcal H_D(t)^u
     \quad\text{if } |t+\Im a_j|\ge\delta
                              \text{ for all }j .
\end{equation}
Indeed conjugate the numerator in \eqref{eq:side-gamma}.
With $z=(1/2+\Rea a_j+\ii(t+\Im a_j))d_{v_j}/2$
the ratio is, up to bounded positive factors, the
absolute value of
$\Gamma(z+u d_{v_j}/2)/\Gamma(z-u d_{v_j}/2)$.

For large $|z|$ both arguments lie uniformly away
from the negative real ray since $\Rea z$ is
bounded below. The ratio has size comparable with
$|z|^{u d_{v_j}}$ by Stirling's formula
\cite[(5.11.3)]{DLMF}, uniformly for these bounded
shifts. On the remaining compact set the argument
of the numerator has positive real part. The
reciprocal denominator is bounded, and bounded
away from zero under the indicated imaginary-part
restriction. Multiplication proves \eqref{eq:side-size}.

If there are at most $J$ factors, every $t$ can
be moved by at most one to satisfy this restriction
with $\delta=1/(2J+2)$, by deleting intervals of
total length at most $2J\delta<2$. Each height
changes by a bounded factor under such a move.

Assume the second condition. Choose
$0<\eta<r(\theta-1)$ and take $1/2-\Rea s'=
h(1+\eta/r)$. The required real interval contains
this choice of $\Rea s'$. Move the imaginary part
to apply the lower bound for $L_\tau$. The upper
bound for $F_\tau$ gives the assertion, since the
constant in condition 2 may be raised to the fixed
power $h$. The variant $\eta=0$ works verbatim.

Conversely, choose $\theta>1$ sufficiently near one
and then a single sufficiently large $h$ with
$r(\theta+1/(2h))\le r+\eta$. First move $t$ by at
most one to apply the lower bound for $F_\tau$.
Use the first condition at that moved point and
the upper estimate for $L_\tau$ on the compact
range $h\le u\le\theta h+1/2$. The second height
is now evaluated at distance at most two from $t$,
which still changes it by only a bounded factor.
Thus $\mathcal H_{F_\tau}(t)^h\ll_{\theta,h}
\mathcal H_{L_\tau}(t)^{r(\theta h+1/2)}$.
Taking the $h$-th root proves the claim.
\end{proof}

\proofstep{A finite-place inequality before the correspondence}
Here $q$ is the residue size. For generic representations
$D,T$ of ranks $r,M$ over a finite extension of $\Q_p$,
let $f(D,T)$ denote the exponent of $q^{-s}$ in
the local epsilon monomial for an additive character
$\psi_0$ of conductor zero. Allow finite sums by
addition over pairs. Put
\[
 J(D,T)=\operatorname{ord}_{X=0}\gamma(s,D\times T,\psi_0),
                     \qquad X=q^{-s}.
\]
In particular $J$ is additive on supercuspidal supports
by \cite[\S\S2.6,2.8, pp.~595--596]{Hen}. For
$L(s,D^\vee\times T^\vee)=1/P(q^{-s})$ we have
\[
                  J(D,T)=f(D,T)+\deg P.
\]
Indeed the dual factor at $1-s$ is $1/P(q^{-1}/X)$.
An unramified shift in a pair translates $s$,
preserving both orders and hence $f$ and $J$.

\begin{lemma}\label{lem:local-uniform-cond}
At every such place,
\[
 f(D,T)\le J(D,T)
       \le M J(D,1)+r J(1,T)
       \le M J(D,1)+r(f(1,T)+M).
\]
If $D$ consists of unramified lines then
$f(D,T)=r f(1,T)$.
\end{lemma}
\begin{proof}
For supercuspidals $\rho,\eta$ write $t(\rho,\eta)$
for the number of unramified twists carrying $\rho$
to $\eta$, zero for unequal ranks. The supercuspidal
Euler formula of Lemma~\ref{lem:super-pair-pole} (cf.~\cite[(2.5.1.1), p.~32]{Wed}) gives
$J(\rho,\eta^\vee)=f(\rho,\eta^\vee)+t(\rho,\eta)$.
For any three supercuspidals $\rho_i$ of ranks $d_i$,
the Bushnell--Henniart inequality in the corrected
conductor form \cite[Prop.~4, p.~11]{LapCond} is
\[
 \frac{J(\rho_1,\rho_3^\vee)}{d_1 d_3}\le
 \max\left(\frac{J(\rho_1,\rho_2^\vee)}{d_1 d_2},
           \frac{J(\rho_2,\rho_3^\vee)}{d_2 d_3}\right).
\]

We detail the conversion because the intermediate
display in that proof uses inconsistent indices.
Unitarize the three supercuspidals by real shifts.
Put $l=d_1d_2d_3$, $h_i=l/d_i$ and
$\delta_i=\mathrm{St}_{h_i}(\rho_i)$ in centered
normalization. Under local Jacquet--Langlands take
the corresponding representations of the multiplicative
group of a central division algebra of degree $l$.
The discrete-series bijection and compatibility with
unitary twists are \cite[Thm.~7.1, (48), p.~34]{APcond}.
Between unitaries any matching twist is unitary by
central characters.

By \cite[Prop.~3, Lemma~2 and \S5, pp.~9--11]{LapCond}
the corrected exponents on that group satisfy the
maximum inequality and equal
\[
       f(\delta_i,\delta_j^\vee)+h_i t(\rho_i,\rho_j).
\]
Indeed the positive reducibility point on the division
algebra side is $h_i$ in Lapid's notation
\cite[\S5, p.~9]{LapCond}, and the unramified twist
matches are preserved.
The Euler degree for this discrete pair is precisely
$h_i t(\rho_i,\rho_j)$ by the segment formula
\cite[\S2.6, p.~595]{Hen}, since any match requires
$h_i=h_j$.

Thus the last display equals
$J(\delta_i,\delta_j^\vee)=h_i h_j J(\rho_i,\rho_j^\vee)$
by support multiplicativity. Dividing the inequality
by $l^2$ proves the asserted form. This argument uses
the comparison of Plancherel measures for inner forms
in the proof of Lapid's lemma, namely
\cite[Thm.~7.2, pp.~35--37]{APcond} with split
rank $2l$ and division algebra rank two. The
transfer there uses orbital integrals and discrete
series characters, without a parameter comparison.

Apply it to $(\rho,1,\eta^\vee)$ for supercuspidals
of ranks $d,1,e$. The two entries of the maximum
are nonnegative by nonnegativity of standard
conductors for generic representations
\cite[(2.5.4), p.~33]{Wed}, \cite[p.~1]{Mat}. Bounding the maximum
by their sum gives
\[
          J(\rho,\eta)\le e J(\rho,1)+d J(1,\eta).
\]
Sum over the two supports. The degree of the inverse
standard factor is at most the rank, by the segment
formula. This proves all inequalities. The last
assertion is unramified translation.
\end{proof}

\begin{corollary}\label{cor:unitary-bound}
In the two applications of the restricted converse, fix
the representations $X,Z$ and the weights and type of the varying
test $\tau$, with the weak products and exactness used
in Section~\ref{sec:paired-conductors}. Set $r=ab$
and let $\mu$ be the common twist constructed there.
Use
\[
   F_\tau(s)=L_f(s,X\mu\times A_\tau),
        \qquad L_\tau(s)=L_f(s,\tau)
\]
with products over the indicated unitary summands.
Then condition 1 of Proposition~\ref{prop:nearby-line}
holds for every integer $h\ge2$, even with $s'=s$.
One may delete from $F_\tau$ any additional fixed
finite set of Euler factors.
\end{corollary}

\begin{proof}
We use the global functional equation for unitary
cuspidal pairs, including the standard case,
\cite[Thm.~2.1, pp.~9--11]{Cog} and
\cite[Thms.~9.1--9.2, p.~74]{CogFields}, with the normalizations
verified in Section~\ref{sec:completed}. The infinite
components are fixed by the preceding calculation.
The dual of a unitary irreducible is its complex
conjugate, so the table in Section~\ref{sec:arch}
gives exactly the conjugated shifts in
\eqref{eq:side-gamma}. Root numbers have absolute
value one. Standard conductors are nonnegative by
\cite[p.~1]{Mat}, so $Q_{L_\tau}\ge1$.

Every finite local reciprocal root of
the dual pair product has absolute value at most
$q_v$ by the segment formula and the strict
generic unitary bounds, and there are at most
$rM$ roots at $v$. The same bounds apply to the
standard product. Thus for $\Rea w\ge5/2$ the dual
values lie in absolute value between
$\prod_v(1+q_v^{-3/2})^{-rM}$ and
$\prod_v(1-q_v^{-3/2})^{-rM}$. These bounds are
positive and finite, by grouping over rational primes.
The same root bounds show that deleting finitely
many factors multiplies $F_\tau$ by a polynomial
in the corresponding $q_v^{-s}$ bounded uniformly
on each fixed vertical line.

It remains to compare finite conductors. 
At $v\notin S$, write $D_v$ for the fixed local
list in the test, including $\mu_v$. Its total
rank is $r$. The local epsilon factor for $F_\tau$
there was identified with the one for
$D_v\times\tau_v$ in the paired conductor calculation.
If $D_v$ consists of unramified lines, the exponent
is exactly $r$ times the standard exponent of
$\tau_v$ by unramified translation. At the remaining finitely many
$v\notin S$ use Lemma~\ref{lem:local-uniform-cond}
to obtain an upper bound $r f_v(1,\tau_v)+C_v$
where $C_v=M J_v(D_v,1)+rM$ is independent of
$\tau$. The trace-character term on both sides
is $rM\delta_v$ in the notation of the paired
calculation.

At $v\in S$ the high-twist equation and absence
of Euler factors for both duals give the fixed
exponent $rM(m_v+\delta_v)$ with $m_v$ the conductor
of $\mu_v$. This proves $Q_{F_\tau}\ll Q_{L_\tau}^r$
with a constant independent of $\tau$. At each
complex place the infinite factors have $rM$ and
$M$ fixed shifts respectively. Since each corresponding
base in the height is comparable to $1+|t|$, we
obtain the height inequality with $\eta=0$. For $h\ge2$ the numerator
gamma arguments on $\Rea s=1/2-h$ have positive
real parts, since the real parts of the shifts
are greater than $-1$.

In the denominator for
$L_\tau$, the shifts are nonnegative integers by
the weight calculation, so $1/2-h$ avoids every
pole for integral $h$. Thus the lower estimate
in \eqref{eq:side-size} applies here also on
the remaining compact interval of $t$, without
moving $t$. The upper estimate there for $F_\tau$
and the conductor comparison give the result.
\end{proof}

\proofstep{A second comparison at large residue characteristic}
If each place outside $S$ at which $D_v$ is
not a list of unramified lines has residue
characteristic greater than $M$, one can also obtain the conductor
comparison above directly, without Lemma~\ref{lem:local-uniform-cond}.
For two Weil--Deligne modules $U,V$ over a common local
field one has
\begin{equation}\label{eq:pair-side}
 a(U\otimes V)\le(\dim V)a(U)+(\dim U)a(V).
\end{equation}
Indeed combine the $i=0$ term of \eqref{eq:cond}
with the monodromy contribution to obtain the
codimension of $(\ker N)^I$.

The tensor of the two
such fixed kernels lies in the fixed kernel for
the tensor. At $i>0$ use the same inclusion for
the spaces of $J_i$-invariants in a common splitting
field for the inertia actions. In each case use
$mn-xy\le n(m-x)+m(n-y)$ for $0\le x\le m$,
$0\le y\le n$, and add with the nonnegative
weights of \eqref{eq:cond}.

All supercuspidal ranks in $D_v,\tau_v$
are now prime to the residue characteristic,
since $r\le M$. By Corollary~\ref{cor:tower-tame}
and the segment calculation of Section~\ref{sec:llc}
we can identify the pair epsilon exponents with
those of the tensor of their parameters. Only the
supercuspidal factors need the comparison. There
is no use of a correspondence in rank $rM$.
By \eqref{eq:pair-side} and \eqref{eq:power} one
can therefore use $C_v=M a(D_v)$ above, where
$a(D_v)$ denotes the sum of conductors of the
fixed parameters. Neither argument requires the
termination theorem in wild ranks.

\proofstep{Consequences of an automorphic realization}
For illustration, suppose $a_{i,v}$ of modulus one are the
spherical roots of a fixed unitary isobaric sum
$P$ of rank $r$ over a number field, at every
$v$ outside a fixed finite set $S$. For any
unitary cuspidal representation $\tau$ of fixed rank $m_\ast>r$ use
\[
 F_\tau(s)=L_f(s,P^\vee\times\tau),\qquad
 L_\tau(s)=L_f(s,\tau).
\]
Deleting the factors at $S$ in the first function
gives exactly the product in
Corollary~\ref{cor:unit-root-converse} because
$P^\vee$ has the conjugated roots and the first
factor is spherical there. In this case the same
comparison holds over the entire family of
$\tau$, including varying ramification and
varying archimedean type.

Indeed no pair of cuspidal ranks is equal. The
argument on strip bounds in
Section~\ref{sec:paired-conductors} gives entire
continuation of the first finite function and
finite order on strips, here also allowing real
gamma factors by the same Stirling argument.
The uniform dual bounds and the boundedness of
the removed polynomials follow exactly as in
Corollary~\ref{cor:unitary-bound}, with $m_\ast$
in place of $M$. For the conductors
use Lemma~\ref{lem:local-uniform-cond} at the
finitely many nonspherical places of $P$ and
unramified translation everywhere else.

This gives
$Q_{F_\tau}\ll_P Q_{L_\tau}^r$ uniformly. Once
the full local comparison is available, one can
also use \eqref{eq:pair-side} to get
\[
                 Q_{F_\tau}\le Q_{P^\vee}^{m_\ast}
                                      Q_{L_\tau}^r ,
\]
where $Q_{P^\vee}$ denotes the standard conductor
including the discriminant. The discriminant is
included twice on the right, which only weakens
the bound.

For the archimedean part consider one block of
$\tau$ at a time. The real parts of its radial
exponents have absolute value below $1/2$ by
Lemma~\ref{lem:swap}. By the table of
Section~\ref{sec:arch} the real parts of the
gamma shifts of the tensor are bounded below by
$-1$. Tensoring with a fixed complex line changes
the absolute angular index by at most its own
absolute index. For a real line the possible
change of parity changes the exponent by at most one.

A real plane
of index $b$ tensored with a fixed plane of index
$a$ gives indices $a+b,|a-b|$, both at distance
at most $a$ from $b$. Index zero gives two real
lines with the same total gamma degree as a
complex gamma factor. Tensoring a variable line
with a fixed plane only adds bounded shifts and
gives the requisite degree two. In all cases the
new radial parameters differ by fixed shifts.

Consequently the bases in the height are bounded
by constant multiples of the original base, and
the sum of their degrees for each original block
is $r$ times its original degree. Thus
$\mathcal H_{F_\tau}(t)\ll_P\mathcal H_{L_\tau}(t)^r$
with the field and ranks fixed. Apply
Proposition~\ref{prop:nearby-line}. This verifies
a necessary bound on products of known origin.
It cannot be used to assert the existence of $P$.

\subsection{A pointwise estimate with exponent independent of the testing rank}
\label{sec:point-bound}

\sectionopening{In this subsection, we bound the relevant automorphic
functions by a fixed power of the height. The independence of the
exponent from the rank is used in Section~\ref{sec:even-limit}.}

Here we examine a separate, even-rank construction of
\emph{constantterm} \cite{CT}. The issue is to bound a smoothed
unipotent coefficient in a rank that can still be
increased \emph{after} obtaining the exponent in
the height estimate. We prove this part by an elementary
lattice count and successive integration along columns.
No automorphic origin of a proposed system of roots is
assumed. We keep the further operator estimate separate.

Write $d=[k:\Q]$, $s=r+1$ with $r\ge1$, and
$g\in\GL_s(\A_k)$. Use the sup norm on covectors at each
place, with the ordinary modulus at a complex place,
and put
\[
 h(x)=\prod_{v\mid\infty}\|x_v\|_v^{d_v}
                \prod_{v<\infty}\|x_v\|_v,\qquad
              d_v=[k_v:\R]\quad(v\mid\infty).
\]
Use this for nonzero rational covectors translated by
an invertible adelic matrix, so that the finite
product has only finitely many factors different
from one. Call $g$ thick at $R$, for $0<R\le1$,
if $h(\xi g)\ge R$ for every $0\ne\xi\in k^s$.
Consider the real lattice and height
\[
 \begin{split}
 L_g&=\{\xi g_\infty:\xi\in k^s,\
              \xi g_v\in\OO_v^s\text{ at every finite }v\},\\
 \lambda_{\min}(g)&=\min_{0\ne x\in L_g}\|x\|_\infty,\qquad
 H(g)=\max\bigl(1,|\det g|_{\A}^{1/d}/\lambda_{\min}(g)^s\bigr),
 \end{split}
\]
where the infinite norm is the maximum over infinite
places.

\begin{lemma}\label{lem:height-count}
For a fixed compact set $\mathcal B$ in the infinite
matrix space of size $s$, the number of $\alpha\in M_s(k)$
satisfying
\[
  g_\infty^{-1}\alpha g_\infty\in\mathcal B,\qquad
  g_v^{-1}\alpha g_v\in M_s(\OO_v)\quad(v<\infty)
\]
is $O_{k,s,\mathcal B}(H(g)^{d(s-1)})$. This exponent
cannot in general be lowered, even for invertible
$\alpha$ fixing the last coordinate covector.
\end{lemma}
\begin{proof}
The lattice $L_g$ has real rank $D=ds$ and
covolume $c_k^s|\det g|_{\A}$, with $c_k$ the
covolume of $\OO_k$ in $k_\infty$. Indeed the
rational covectors satisfying the finite conditions
lie between $a\OO_k^s$ and $a^{-1}\OO_k^s$ for some
positive integer $a$.

The indices are products of
the corresponding local indices, by the Chinese
remainder theorem in the finite quotient by
$a\OO_k^s$. At $v$ the allowed module is
$\OO_v^s g_v^{-1}$, of relative volume
$|\det g_v|_v^{-1}$. The inverse ratio enters the
global covolume. At infinity the real Jacobian is
$\prod_{v\mid\infty}|\det g_v|_v$ with normalized
absolute values. This proves the formula, using
the integral basis of $\OO_k$ and the nondegeneracy
of the embedding matrix over $\Q$.

Use a Euclidean norm in the infinite space. Choose
lattice vectors greedily, taking a shortest one
outside the real span already obtained. Denote their
lengths by $\lambda_1\le\cdots\le\lambda_D$.
In an orthonormal basis adapted to this flag divide
coordinate $j$ by $\lambda_j$. The transformed lattice
has minimum distance at least one. Indeed a nonzero
vector whose last nonzero coordinate is $j$ had
original length at least $\lambda_j$, and all earlier
coordinates are divided by numbers at most $\lambda_j$.

A ball of radius $1/2$ injects up to its boundary in the
quotient by the transformed lattice. Also the transforms
of lattice vectors of original length at most $T$ have
disjoint open balls of radius $1/2$ in the box of
half-widths $T/\lambda_j+1/2$. Consequently
\[
 \prod_j\lambda_j\ll_D\operatorname{covol}(L_g),
 \qquad
 \#\{x\in L_g:\|x\|_2\le T\}
             \ll_D\prod_j\max(1,T/\lambda_j).
\]

Select $s$ covectors independent over $k$ whose translated
lengths are at most $\mu_i=\lambda_{1+d(i-1)}$ for
$1\le i\le s$. At step $i$ the $k$-span of the
previous rational covectors, after translation, lies
in a real subspace of dimension $d(i-1)$.
Thus one of the first $1+d(i-1)$ greedy vectors
is available. For a permissible $\alpha$ the images
of these covectors under $\xi\mapsto\xi\alpha$, after
translation, are in $L_g$ and have lengths
$O_{\mathcal B}(\mu_i)$. They determine $\alpha$.
The box bound gives at most a constant times
\[
 \prod_{i=1}^s(\mu_i/\lambda_1)^{d(i-1)}
 \ \le\
 \left(\frac{\prod_i\mu_i^d}{\lambda_1^D}\right)^{s-1}
 \ \le\
 \left(\frac{\prod_j\lambda_j}{\lambda_1^D}\right)^{s-1}.
\]
For the $i$th covector all factors with $j\ge1+d(i-1)$
in the box bound are bounded by a constant.
Since $\lambda_1\ge\lambda_{\min}(g)$ this proves the
asserted estimate.

For sharpness take $g$ finite integral invertible
and equal to $\diag(T,1,\ldots,1)$ at each infinite
place, $T\ge1$. We have $\lambda_{\min}(g)=1$ by the product
formula and the last basis vector. Thus $H(g)=T$.
Choose $\alpha=1_s+\sum_{j=2}^s a_j E_{1j}$, where
$a_j\in\OO_k$ and $|a_j|_v\le T$ for $v\mid\infty$
in our choice of modulus. All conjugates lie in one fixed
box and $e_s^{\rm t}\alpha=e_s^{\rm t}$. For
each entry there are $\gg_k T^d$ choices, by
taking integral basis coefficients bounded by a
sufficiently small multiple of $T$. This gives
the lower bound.
\end{proof}

Take $m_\ast>s$ and write $G=\GL_{m_\ast}$,
$\Gamma=G(k)$, $\widehat g=\diag(g,1_{m_\ast-s})$.
Let $U$ be the unipotent radical with block lengths
$(s,1,\ldots,1)$ in the upper triangular convention.
Write $[U]=U(k)\backslash U(\A_k)$ and use the
character
\[
       \chi(u)=\psi^0\Big(\sum_{j=s+1}^{m_\ast}
                                      u_{j-1,j}\Big).
\]
The Haar measure on $U$ is product additive measure
in the entries, with $[U]$ of volume one. On $G$ fix
a Haar measure and its quotient by counting measure
on $\Gamma$.

At a finite place $w$ and for $0<|y|_w\le1$ put
\[
 K_0(w,y)=\{x\in G(\OO_w):
           |x_{m_\ast,j}|_w\le |y|_w,\ j<m_\ast\}.
\]
It is a subgroup, as is clear by reduction modulo
$y\OO_w$ when $|y|_w<1$. Let $b$ be a continuous
compactly supported function on $G(\A_k)$ with
$\|b\|_1\le1$. Its support is to lie in a fixed
compact set at infinity, in $G(\OO_v)$ at every
finite place, and in $K_0(w,y)$ at $w$.

\begin{proposition}\label{prop:height-point}
There is $C\ge1$ depending only on the field, ranks,
infinite compact set and measure conventions such
that, if $g$ is thick at $R$ and $C|y|_w<R$, then
for $F\in L^2(\Gamma\backslash G(\A_k))$,
\begin{equation}\label{eq:height-point}
 \begin{split}
 \left|\int_{[U]}\overline{\chi(v)}
       \int_{G(\A_k)} b(x)F(v\widehat g x)\dd x\,\dd v\right|^2
  \le C\|b\|_\infty H(g)^{dr}
       |\det g|_{\A}^{m_\ast-s}\|F\|_2^2.
 \end{split}
\end{equation}
In particular the exponent $dr$ has been fixed
without using $m_\ast$.
\end{proposition}
\begin{proof}
Periodize the kernel
\[
 P(h)=\int_{[U]}\overline{\chi(u)}
       \sum_{\gamma\in\Gamma}
         b(\widehat g^{-1}u^{-1}\gamma h)\dd u .
\]
This is well-defined and compactly supported modulo
$\Gamma$.

Indeed $[U]$ has a bounded fundamental
domain obtained from the compact additive quotient
$k\backslash\A_k$ in each coordinate. For the latter
one first subtracts a rational element by the Chinese
remainder theorem to make all finite coordinates
integral, then works modulo the integral lattice at
infinity. For $U$ write an element as a product of
its column subgroups from the last down to column
$s+1$. Each last column subgroup is normal in the
remaining upper block group, on which conjugation
acts on it by matrices of determinant one.

Reduce
the quotient by this normal subgroup first, then
reduce the column modulo its rational points. This
gives product integration in the stated coordinates.
Compact sets meet $\Gamma$ in finite sets by the
same additive lattice argument. Thus the sum is
locally finite on compact representatives before
integration. These observations also justify using
absolute values when unfolding the kernel and its
square. In the pairing with $F$, local integrability
follows from Cauchy--Schwarz.

The linear functional in \eqref{eq:height-point}
equals $\int_{\Gamma\backslash G(\A_k)}P(h)F(h)\dd h$
by unfolding the sum. Applying the conjugate identity
with $F=\overline P$ gives
\[
 \|P\|_2^2=\int_{G(\A_k)}\overline{b(x)}
                  \int_{[U]}\chi(v)P(v\widehat g x)\dd v\,\dd x.
\]
For fixed $x$ in the support of $b$ unfold the first
unipotent integration in $P(v\widehat g x)$.
It becomes the sum over $U(k)\backslash\Gamma$ of
\[
  P_\gamma(v)=\int_{U(\A_k)}\overline{\chi(u)}
            b(\widehat g^{-1}u^{-1}\gamma v\widehat g x)\dd u .
\]
For $v$ ranging over the chosen compact representatives
only finitely many cosets occur. This follows already
before unfolding by taking $u$ also in a bounded
fundamental domain. Each individual integral has
compact support in $u$ for fixed $v$.

\proofstep{The last coordinate}
For a nonzero integrand the element
$z=\widehat g^{-1}u^{-1}\gamma v\widehat g$
is in a fixed compact set at infinity, is integral
invertible at finite places and is in $K_0(w,y)$
at $w$. Put $\xi=(\gamma_{m_\ast,1},\ldots,\gamma_{m_\ast,s})$.
Then $(z_{m_\ast,1},\ldots,z_{m_\ast,s})=\xi g$. For $\xi\ne0$
they have height at most $C_1|y|_w$, contrary to
thickness as soon as $C\ge C_1$. Thus $\xi=0$.
For each following entry before the last, if all
previous entries vanish, the entry of $z$ is just
the corresponding rational entry of $\gamma$.
By the product formula this entry too is zero,
since $C_1|y|_w<R\le1$. Thus $e_{m_\ast}^{\rm t}\gamma=a e_{m_\ast}^{\rm t}$
for some $a\in k^\times$.

\proofstep{The successive column integrations}
Integrate $v$ from column $m_\ast$ down to $s+1$.
At the $j$th integration suppose
$\gamma_{i b}=a\delta_{i b}$ for $j\le i\le m_\ast$ and $b\le i$.
This describes the situation just obtained for
$j=m_\ast$. Write the column as
$w_j(t)=1+\widetilde t e_j^{\rm t}$ where $t$ has
$j-1$ entries and $\widetilde t$ is padded by zeros.
Then $\gamma w_j(t)\gamma^{-1}$ belongs to $U$.
Indeed $\gamma\widetilde t$ has zero entries from
$j$ down and $e_j^{\rm t}\gamma^{-1}$ has no entry
before $j$ and entry $a^{-1}$ there.

Consequently
\[
 \chi(\gamma w_j(t)\gamma^{-1})
       =\psi^0\Big(a^{-1}\sum_{i<j}\gamma_{j-1,i}t_i\Big).
\]
Left translation by this conjugate in the $u$-integral
gives
\[
 \chi(w_j(t)v)P_\gamma(w_j(t)v)
  =\psi^0\Big(t_{j-1}
                -a^{-1}\sum_{i<j}\gamma_{j-1,i}t_i\Big)
                  \chi(v)P_\gamma(v).
\]
The integrated character on $(k\backslash\A_k)^{j-1}$
is trivial precisely when $\gamma_{j-1,b}=a\delta_{j-1,b}$
for $b\le j-1$, since multiplication by a
nonzero rational scalar preserves nontriviality.
Otherwise the integral vanishes by translation.
This proves the induction and allows setting the
integrated column to zero at each step. Individual
summands need not be invariant under the entire
right $U(k)$. The integration uses fixed fundamental
representatives, and at the current column the
displayed character is invariant under rational
translations.

The surviving left cosets have unique representatives
$\gamma=\diag(\alpha,a1_{m_\ast-s})$ with
$\alpha\in\GL_s(k)$ satisfying $e_s^{\rm t}\alpha=a e_s^{\rm t}$.
Indeed left multiplication by $U(k)$ removes the
upper right block and the strictly upper triangular
part of the lower block. After the column integrations
we have $v=1$. The diagonal blocks of $z$ are now
$g^{-1}\alpha g$ and $a1_{m_\ast-s}$. Thus $a$ belongs
to a fixed bounded set of algebraic integers and
there are $O(H(g)^{dr})$ choices for $\alpha$ by
Lemma~\ref{lem:height-count}.

Finally these diagonal blocks and their inverses are
in fixed compact sets. This follows from the bounds
on $z$ and $z^{-1}$ and their block triangular form.
It follows that $\widehat g^{-1}u\widehat g$ is in
a fixed compact subset of $U(\A_k)$. In changing
variables from that element to $u$, the first $s$
entries in each of the last $m_\ast-s$ columns
are multiplied by $g$ and the other entries are
unchanged. The Jacobian is
$|\det g|_{\A}^{m_\ast-s}$. Thus each remaining
integral is bounded by a constant times
$\|b\|_\infty|\det g|_{\A}^{m_\ast-s}$. Integrate
against $|b(x)|$, use $\|b\|_1\le1$, and apply
Cauchy--Schwarz to the pairing with $P$.
\end{proof}

\proofstep{The families of cuspidal tests}
In the even-rank problem the proposed roots have modulus one off a finite set
$S$ and are $0$ on $S$, and the Euler product uses their conjugates
(Corollary~\ref{cor:unit-root-converse}). We require that one nonzero cuspidal eigenvector
satisfy all of the following local conditions. Its central character is
trivial on norm-one id\`eles; equivalently, after a common twist by
$|\cdot|^{\ii t}$ it is trivial (a unitary character of the positive id\`ele
norm is $x\mapsto x^{\ii t}$), the determinant of a scalar being its
$m_\ast$-th power.

At all places above an auxiliary prime $\ell$ of residue size $\ell$: Iwahori
invariance, and average zero under each of the $m_\ast$ simple affine
parahorics. In a common basis the Iwahori is lower triangular modulo $\pp$;
an ordinary wall allows one adjacent upper entry in $\OO$, and the remaining
wall allows the lower left corner in $\varpi^{-1}\OO$. To see this, index the
basis from $0$ and put $x_a=a$.

The inequalities
\[
 |\det z|=1,\qquad
 |z_{ab}|\le q^{(x_a-x_b)/m_\ast+b-a}
\]
become $|z'_{ab}|\le q^{(x_a-x_b)/m_\ast}$ on
putting $z'=D^{-1}zD$ with $D=\diag(\varpi^a)$.
Rounding the
exponents down gives the stated Iwahori.
Increasing any one $x_a$ by one gives the
listed wall for the next index cyclically.
An ordinary wall has $q+1$ Iwahori cosets by
the choices of a line in a residue plane.
For the last wall first move the last basis
index to the front, subtracting $m_\ast$ from
its $x$-coordinate by conjugating by $\diag(\varpi,1,\ldots,1)$.
The same line count applies. Thus the average
is the sum of the right actions of the coset
representatives divided by $q+1$. The conditions
involve all walls, including both parities.

At one place $u_0$ away from $\ell$ impose
simple supercuspidal equivariance. Explicitly,
in a scaled basis take the subgroup of integral
matrices upper triangular modulo the maximal ideal
with constant nonzero residual diagonal. Write
$z$ for a unit lifting the diagonal, and fix an
additive character $\psi_*$ trivial on the
maximal ideal and nontrivial on the integers.
The right action on this vector is by the character
\[
 x\longmapsto \psi_*\left(
 z^{-1}\left(\sum_{i=1}^{m_\ast-1} x_{i,i+1}
                         +x_{m_\ast,1}/\varpi\right)\right)
\]
using indices starting at one.

This is independent
of the lift of the diagonal. Precisely, choose
$\psi_*(t)=\psi_{u_0}^0(\delta t)$ with the stated
conductor. For the original matrix $z_0$ take
$x=Cz_0C^{-1}$ with $C=\diag(\delta^a)$,
$0\le a<m_\ast$. The original simple upper entries
are $\delta x_{i,i+1}$ and
$\delta^{m_\ast}(z_0)_{m_\ast,1}=\delta x_{m_\ast,1}$.
On multiplication,
each normalized summand adds modulo the maximal
ideal, by triangularity and the scalar diagonal.
For the corner, products of two strict lower entries
vanish modulo $\varpi^2$ before division.

A smaller family fixes this character and place
in advance, requires $K_0(u,y)$-invariance at
a specified second place $u$ away from $\ell$
for some level, and imposes spherical invariance
at all remaining finite places outside the primes
above $\ell$. Here $u,u_0$ and the places above
$\ell$ are included in $S$. Allowing $y=0$ in
the congruence on the final covector makes no difference for
smooth vectors. Indeed the open stabilizer of a vector fixed
by the intersection of the decreasing compact congruence
subgroups contains one of them, by compactness. In the larger
family the extra equivariance place can vary and
there are no such further level restrictions.
Neither choice fixes the infinite component.

The analytic condition for such a comparison
requires compatible local standard zeta factors,
entire continuation of finite order on strips
for the twisted product and the \emph{uniform}
inequality of Proposition~\ref{prop:nearby-line}
for the relevant testing family. In the restricted
unitary method we have, instead, an odd prime
rank $2m+1$, conjugate self-duality, fixed large
weights, prescribed split supercuspidal classes
and arbitrary levels off the marked set. There
we use a common functional-equation multiplier
and individual strip bounds.

In particular the
two ranks $p,p'$ in the square construction are
chosen before the field and local class. The
weight thresholds come after the types and
before the test forms. No substitution of one
family for the other is used. Even a weak
conclusion at almost all places would still
require a separate argument for the support
identities off the specified set in item~4.

\proofstep{A bound for alternating parahoric projections}
Here is the local source of both a saving and a
support restriction. For this calculation the rank
$m_\ast\ge4$ is even, and $q\ge256$. Work on the
Iwahori fixed space of any unitary representation,
and let $P_i$ be the orthogonal projections obtained
by averaging over the walls just described. Number
them cyclically, so that the extra corner is wall
zero. Put
\[
 \epsilon=\frac{\sqrt q}{q+1},\qquad
             D(x)=\sum_i\|P_i x\|^2 .
\]
Start with $x_0$ killed by all odd $P_i$, and set
\[
   x_{t+1}=\prod_{i\equiv t\bmod 2}(1-P_i)x_t .
\]

\begin{lemma}\label{lem:affine-save}
Let $P$ denote projection onto $\bigcap_i\ker P_i$.
For every $t\ge0$ we have
\[
       \|x_t-Px_0\|\le (2\epsilon)^t\|x_0-Px_0\|
            \le q^{-3t/8}\|x_0\|.
\]
Each group element $z$ used in these $t$ layers,
or its inverse, satisfies in the original coordinates
\[
           |z_{ab}|\le q^{(a-b)/m_\ast+b-a+t/m_\ast}
                                  \quad(0\le a,b<m_\ast).
\]
\end{lemma}
\begin{proof}
Nonadjacent projections commute. For adjacent
ones their ranges, orthogonal to their common
intersection, have mutual projection norm at most
$\epsilon$. We give the verification.

A cyclic
reordering of the coordinates and diagonal scaling
as above move any adjacent pair to two ordinary
walls. In fact rotating the last index to the
front and subtracting $m_\ast$ from its weight
gives the same cyclic list up to adding a constant,
which changes no inequality. Two disjoint walls
can likewise be treated as ordinary walls by
placing the cut at an unused wall.

For an ordinary pair take the compact parahoric
in which the corresponding adjacent blocks are
merged. The orbit map $x\mapsto (h\mapsto h x)$
on this compact group is an isometry with Haar
probability and takes $P_i$ to right averaging.
The functions are right Iwahori invariant. Reduction
to the residue field identifies the right averaging
with averaging over refinements of the corresponding
partial flag. Indeed reduction is onto by lifting
invertible matrices, and its kernel is in the
Iwahori.

For disjoint walls the two refinements
are independent choices in residue planes. For
adjacent walls the choices are a line and a plane
containing it in a three-dimensional residue space.
The projections are conditional averages retaining
one or the other. Starting with a function of the
plane, averaging first over planes through a line
and then over lines in the original plane counts
the original plane $q+1$ times and every other
plane once.

Division by $(q+1)^2$ gives
\[
             P_iP_jP_i=\epsilon^2 P_i+(1-\epsilon^2)P_{ij},
\]
where $P_{ij}$ is the common invariant projection.
Indeed the constant average on the residue flags
is the full compact average. The argument exchanges
lines and planes as well. It applies to vector-valued
functions and gives
$\|(P_j-P_{ij})P_i\|\le\epsilon$.

Within one layer apply the commuting factors in
any order, writing $v_i$ for the vector just
before the $i$th factor and $y$ for the final vector.
If $j$ is in the opposite parity, applying
$1-P_i$ does not increase $\|P_j v_i\|$ for a
nonadjacent $i$. At an adjacent index we have
\[
 P_j(1-P_i)v_i=(P_j-P_{ij})v_i-
                          (P_j-P_{ij})P_i v_i ,
\]
so the increase is at most $\epsilon\|P_i v_i\|$.
Each $j$ starts with projection zero, and each
index has two neighbors.

Squaring and summing
therefore gives, with $x$ the initial vector,
\[
        D(y)\le4\epsilon^2\sum_i\|P_i v_i\|^2
           =4\epsilon^2(\|x\|^2-\|y\|^2)
           \le4\epsilon^2 D(x).
\]
The last inequality uses commutation within the
layer. Moreover $\|x-y\|^2=\|x\|^2-\|y\|^2$
since the layer is an orthogonal projection.
In fact $a_t=\|x_t-x_{t+1}\|^2$ satisfies
$a_{t+1}\le D(x_{t+1})\le4\epsilon^2 a_t$.
Hence $\sum_t\sqrt{a_t}$ converges. The limit
of the vectors belongs to every kernel and the
common projection is unchanged. Therefore
\[
  \|x_t-Px_0\|^2=\sum_{j\ge0}a_{t+j}
     \le(2\epsilon)^{2t}\sum_{j\ge0}a_j
     =(2\epsilon)^{2t}\|x_0-Px_0\|^2.
\]
Finally $2\epsilon\le2q^{-1/2}\le q^{-3/8}$.

For the support assertion increase $x_a=a$ by one
simultaneously at those $a$ for which $a+1$ modulo
$m_\ast$ is a wall in the layer. Every individual
wall subgroup in the layer lies in the group for
the resulting list. Indeed the old integral bounds
are retained, and the extra position of each wall
remains allowed since the following index has
opposite parity.

The inequalities define a group
by multiplication and the cofactor formula for
inversion, since intermediate weights cancel.
Thus one layer adds at most $1/m_\ast$
to the exponent of each entry. In multiplying successive
layers the intermediate exponents again telescope,
with no factor for a sum by the ultrametric inequality.
The same argument works in reverse order.
\end{proof}

In particular at at most $d$ places of residue
size $\ell$, the joint iteration differs from
projection onto all the kernels by at most
$d\ell^{-3t/8}$ in norm relative to the original
vector, by telescoping over places. This uses
the initial odd relations at all those places
and commutation between places. For heights of covectors,
these translations multiply the height by
at most $C\ell^{dt/m_\ast}$. Indeed the fixed
part of every entry exponent is at most $m_\ast$,
and there are at most $d$ such places. The constant
can depend on $\ell$ and $m_\ast$. A fixed finite
linear combination of further translations there
changes only the constant in this support bound.

\proofstep{Two operator bounds and a reproduction identity}
We spell out the precise conditional implication needed
to use the preceding estimates. Take $\ell\ge256$,
with all places over $\ell$ of residue size $\ell$,
the trace character of conductor zero there and
outside $S$, and a distinct finite place $u$.
Use the cuspidal subspace of
$L^2(\Gamma\backslash G(\A_k))$, with the indicated
Iwahori invariance at the chosen places over $\ell$.

In the application we impose norm-one central
invariance and all the conditions of the smaller
family away from $\ell$, with the specified $u$
level $K_0(u,y)$. Let $P$ be the simultaneous projection
onto the wall kernels and $L_t$ the product of $t$
layers at each of these places. Write
$\mathcal P_{g,b}F$ for the integral on the left of
\eqref{eq:height-point} before taking absolute values.

Suppose the following data and estimates hold for
a function $V$ on $\GL_s(\A_k)$. Take
$X=-\log|\det g|_{\A}\ge0$, $0<c<1$ and $\sigma>0$.
For $y$ at $u$ with
$e^{-(1-c)X}\le |y|_u^r\le1$ assume the following.
\begin{enumerate}
\item There is a vector $x_y$ killed by the odd
projections and a kernel $b_y$ as in
Proposition~\ref{prop:height-point} with $w=u$,
uniform infinite support and
$\|b_y\|_\infty^{1/2}\|x_y\|_2\ll1$.
\item A linear operator $T_{X,y}$ into the full
$L^2$ space satisfies
\begin{equation}\label{eq:large-m-norms}
 \|T_{X,y}\|\ll e^{(1-m_\ast)X/2},\qquad
 \|T_{X,y}P\|\ll e^{-(\sigma+(m_\ast+3)/2)X}.
\end{equation}

\item For $g$ thick at $R$, whenever
$C\ell^{dt/m_\ast}|y|_u<R$, assume
\[
 |V(g)|\ll e^{(m_\ast+1-r/2)X}
         |\mathcal P_{g,b_y}(T_{X,y}L_t x_y)|.
\]
For example an identity with a scalar multiplying
$V$ works if its modulus is uniformly bounded below.
\end{enumerate}
All constants may depend on $c,\sigma$ and the fixed
data but are uniform in $g,t,y,R$. The last assumption
is a separate reproduction requirement. A bound for
the support of translations alone cannot give that
identity.

\begin{proposition}\label{prop:large-m-conditional}
Under these conditions and the stated thickness
and size restrictions one has, enlarging $C$ if
necessary,
\begin{equation}\label{eq:large-m-sharp}
 |V(g)|\ll H(g)^{dr/2}
             \big(e^{2X}\ell^{-3t/8}+e^{-\sigma X}\big).
\end{equation}
\end{proposition}
\begin{proof}
Enlarging $C$ ensures the size hypothesis of
Proposition~\ref{prop:height-point}. Split $L_t x_y$
as $(L_t-P)x_y+Px_y$. The joint version of
Lemma~\ref{lem:affine-save} bounds the norm of
the first term by $d\ell^{-3t/8}\|x_y\|_2$.
Apply the first operator estimate to this term
and the second to the other one. Take the square
root in \eqref{eq:height-point} and use the
normalization in condition 1. The net exponential
factor before applying the operator bounds is
\[
   e^{(m_\ast+1-r/2)X}e^{-(m_\ast-s)X/2}
                =e^{(m_\ast+3)X/2},
\]
since $s=r+1$. Multiplication proves the assertion.
\end{proof}

\proofstep{A larger even rank and a height estimate}
For comparison, the following parameter argument
of \emph{constantterm} \cite{CT} explains why a different
family of tests can call for a very large even
rank. We give the exact inequality needed for
this choice, keeping the estimate to which it
would apply as a hypothesis.

Let $r\ge1$ be the proposed rank and $d$ the
degree of the number field. For a number $X\ge0$
put
\[
 \delta=\frac{1}{8r^2},\qquad c=\frac{\delta}{8},
 \qquad R_X=\exp\bigl(-(1-\delta/4)X/r\bigr).
\]
Consider an integral height exponent $B_0\in\Z_{\ge0}$ obtained for this field and $r$, uniformly
in the testing rank $m_\ast$. In particular it
is unrelated to the local support bound $B$ of
Section~\ref{sec:class-padding}. The model
estimate on rank $r+1$, for
$X=-\log|\det g|_{\A}\ge0$, is
\begin{equation}\label{eq:large-m-estimate}
 |V(g)|\le C H(g)^{B_0}
         \big(e^{2X}\ell^{-t/4}+e^{-\sigma X}\big)
\end{equation}
on a region with $1\le H(g)\le e^X$.

In the
application one imposes a lower height bound
$R_X$ on every nonzero rational covector translated
by $g$. Indeed for a shortest translated covector integral at
finite places we have $R_X\le\lambda_{\min}(g)^d$, whence
\[
 H(g)\le\max(1,e^{-X/d}R_X^{-s/d})
          \le e^{X/(dr)}\le e^X.
\]
Under the assumptions of
Proposition~\ref{prop:large-m-conditional} this
model estimate follows with $B_0=dr$ by weakening
\eqref{eq:large-m-sharp}. For fixed
$\sigma$, $c$ and the auxiliary data let $C\ge1$
be independent of $g$, the integral depth $t\ge0$
and a shift $y$ at a place $u$. The estimate is
available provided
\begin{equation}\label{eq:large-m-bounds}
 0<|y|_u\le1,\qquad |y|_u^r\ge e^{-(1-c)X},
 \qquad C\ell^{dt/m_\ast}|y|_u<R_X ,
\end{equation}
where $\ell>1$ is the auxiliary prime.

\begin{lemma}\label{lem:rank-bound}
For $\sigma=B_0+2$ and
$t=\lceil4(B_0+4)X/\log\ell\rceil$, the conditions
\eqref{eq:large-m-bounds} admit a uniformizer
power as shift for all sufficiently large $X$ if
and only if
\[
                   m_\ast>256\,d r^3(B_0+4).
\]
In this range \eqref{eq:large-m-estimate} gives
$|V(g)|\le2C e^{-2X}$ for all such $X$ in the
indicated region.
\end{lemma}
\begin{proof}
Put $q=q_u$ and $y=\varpi_u^j$. The exact interval
for $j$ is
\[
 \frac{(1-\delta/4)X}{r}+\log C+
        \frac{dt\log\ell}{m_\ast}
       <j\log q\le \frac{(1-\delta/8)X}{r}.
\]
Its length is at most $\Delta X-\log C$ and
at least $\Delta X-\log C-d\log\ell/m_\ast$, where
\[
 \Delta=\frac{\delta}{8r}
                 -\frac{4d(B_0+4)}{m_\ast}.
\]
When $\Delta\le0$ the strict inequality is impossible,
including at equality.

For $\Delta>0$ and
$X\ge(\log C+d\log\ell/m_\ast+\log q)/\Delta$
take the floor of the right endpoint divided by
$\log q$. It loses strictly less than one spacing.
Each summand in parentheses in
\eqref{eq:large-m-estimate} is at most
$e^{-(B_0+2)X}$. Multiplication gives the claim.
\end{proof}

One may therefore choose
\[
       m_\ast=2\big(256\,d r^3(B_0+4)+r+2\big)
\]
before choosing the candidate system, the prime
$\ell$, the exceptional set or the shift place.
This even rank exceeds $r+1$ and gives
$\Delta\ge\delta/(16r)$. The threshold on $X$
may depend on the later data. A bound with a new
uncontrolled exponent $B_0$ for each $m_\ast$
would not justify this choice. We prove the operator
bounds, reproduction and nonvanishing separately below.

\begin{corollary}\label{cor:decay-second}
Assume the hypotheses of Proposition~\ref{prop:large-m-conditional}
for $\sigma=5/2$, $c=\delta/8$ and $R=R_X$. If $m_\ast>768\,dr^3$,
then on the indicated region of thickness $R_X$ we have
$|V(g)|\ll e^{-2X}$ for all sufficiently large $X$.
\end{corollary}
\begin{proof}
We use the interval in Lemma~\ref{lem:rank-bound} with the new
choice $t=\lceil12X/\log\ell\rceil$. By \eqref{eq:large-m-sharp},
it suffices to use $H(g)^{dr/2}\le e^{X/2}$.
The interval has length at least
\[
 \left(\frac{1}{64r^3}-\frac{12d}{m_\ast}\right)X
                        -\log C-d\log\ell/m_\ast .
\]
Since $m_\ast>768\,dr^3$, the interval contains a multiple of
$\log q_u$ for all large $X$. With the corresponding $y$ we obtain
\[ |V(g)|\ll e^{X/2}\bigl(e^{2X}e^{-9X/2}+e^{-5X/2}\bigr)
           \ll e^{-2X} . \]
\end{proof}

For the operators constructed below, Theorem~\ref{th:one-line-even}
uses a smaller testing rank.

\section{Spectral estimates and spherical matching}\label{sec:grp4}

\sectionopening{In this section, we prove a direct spectral estimate, an explicit series in the next rank, spherical matching at the unmarked places and parahoric bounds.}

\subsection{A direct spectral estimate by matrix Poisson summation}
\label{sec:direct-poisson}

\sectionopening{In this subsection, we use Poisson summation on
matrices to prove the spectral estimates in Theorem~\ref{th:poisson-norm}.
The local norm twists are handled by Lemma~\ref{lem:shift-absorption}.}

Here we prove the operator bounds of
\eqref{eq:large-m-norms} for explicit kernels.
This is an alternative to estimating character
expansions at each bad place. The idea is to test
at the specified simple character in both directions
of Poisson summation. This removes the singular
matrices. A nearby shift in the comparison of
$L$-values can be absorbed at infinity because the
test function there is supported inside the invertible
locus. We will only need a single line of comparison.

Write $m=m_\ast$, $G=\GL_m$, $\lambda(g)=\log|\det g|_\A$
and $G^1=\ker\lambda$. Use the finite set $S$, the
places $u_0,u$, the smaller family of simultaneous
conditions and the conductor assumptions of the
preceding subsection. Outside $S$ take $r$ numbers
$a_{i,v}$ of absolute value one at each $v$.
Use the central product
\[
 G(\A)=G^1\times\R,\qquad
  t\longmapsto z_t,\qquad (z_t)_\infty=e^{t/(dm)}1_m,
               \quad (z_t)_f=1 .
\]
Then $\lambda(z_t)=t$. At finite places normalize
$G(\OO_v)$ to have Haar measure one. Normalize the
measure on $G^1$ so the global product measure is
$\dd g^1\dd t$. Let $R(g)$ act by translation on
the right, thus $R(g_1)R(g_2)=R(g_1g_2)$.
Write $\mathcal H_y$ for the cuspidal subspace with
the conditions used in
Proposition~\ref{prop:large-m-conditional},
\emph{before} the wall kernels are imposed.

\proofstep{The spectral spaces}
The rational group lies in $G^1$ by the product
formula. Fourier transformation in $t$ expresses
the right action on the cuspidal subspace as the
family of actions on the cuspidal subspace of
$\Gamma\backslash G^1$ twisted by the unitary
characters of the real factor. Indeed for a product
of a cuspidal vector on $G^1$ and an integrable
square-integrable function of $t$, right translation
separates, and the assertion follows by the ordinary
Fourier isometry and density.

The constant term
integrations involve only $G^1$. For example one
can define their vanishing distributionally by
pairing against compactly supported test functions
on the quotient by the radical and the rational
parabolic. Using product tests and Fubini gives
the cuspidal condition on almost every slice. One
may use a countable dense family of tests on compact
sets and then exhaust the quotient.

Each such fiber is a discrete orthogonal sum of
unitary cuspidal representations by
\cite[(4.28)--(4.29) and Thm.~4.30, pp.~25--26]{GZ}
as explained above. The conditions at finite places,
the norm-one center and the wall kernels are imposed
summand by summand. They commute with translation
in $t$ since all involved determinants have norm one.
In each summand take a dense set of compact-finite
vectors at infinity subject to the prescribed
conditions, by compact projection. These vectors
are smooth at the finite places because of the fixed
open level, and have bounded automorphic representatives
by \cite[(4.22), p.~24]{GZ}.

Their extensions by the
unitary character in $t$ are bounded as well. We use
these representatives when unfolding. Norm estimates
independent of the summand and of the real Fourier
variable then hold in the original cuspidal space by
integration. All convolutions by integrable kernels
have norm at most the $L^1$ norm of the kernel,
by unitarity and integration, and act fiber by
fiber by the same argument first for product vectors.

\proofstep{The unramified calculation}
Write $K_v=G(\OO_v)$ and normalize $|\varpi|=q^{-1}$
locally. For $|b|=1$ use the finite kernel
\[
 k_{v,b}(w,g)={\bf1}_{M_m(\OO_v)}(g)
          b^{\operatorname{ord}\det g}|\det g|^{w+(m-1)/2}.
\]
On a spherical line with roots $\beta_j$ its
operator is multiplication by
\begin{equation}\label{eq:elementary-spherical}
              \prod_{j=1}^m(1-b\beta_j q^{-w})^{-1}
\end{equation}
far to the right. In fact, a right $K_v$-coset
is a lattice generated by the columns. Each integral
lattice of full rank has an upper triangular matrix
of generators with diagonal $\varpi^{n_j}$,
$n_j\ge0$, and entries in positions $(j,i)$, $j<i$, chosen from
representatives modulo $\varpi^{n_j}$.

To see this, intersect successively
with the coordinate subspaces spanned by the first
$j$ coordinate vectors. The last coordinate in
each such intersection is an ideal with the indicated
generator. Reduce the earlier coordinates of a lift
from the last backwards. The prescribed residues
and generator determine the lift uniquely modulo
the earlier lattice. There are therefore
$q^{\sum_j(m-j)n_j}$ cosets with this diagonal.
In the normalized induction the spherical vector
on these representatives takes the value
\[
                \prod_{j=1}^m
                  \beta_j^{n_j}q^{-(m+1-2j)n_j/2}
\]
when it has value one at the identity.

The powers
from the count, the modulus and the determinant
weight cancel except for $q^{-w\sum_j n_j}$,
proving \eqref{eq:elementary-spherical} by
geometric summation. Here we use the spherical
generic classification of Section~\ref{sec:llc}.
The same count without the spherical vector
shows that the product kernel off $S$ is absolutely
integrable for $\Rea w>(m+1)/2$. Indeed the largest
ratio in absolute value is $q^{(m-1)/2-\Rea w}$
and these majorants are summable over $v$.

\proofstep{Finite tests whose dual misses the singular locus}
Let $y$ be as in the operator estimates. Define a
Schwartz--Bruhat function $\Psi_y$ on the finite
matrices of size $m$ as follows. At $v\notin S$ take
the indicator of the integral matrices. At the
places of $S$ we want compactly supported functions
on $K_v$ or a conjugate subgroup, extended by zero,
which act as the identity on each vector in our
level. At $u$ take the indicator of $K_0(u,y)$
divided by its group volume. At the places over
$\ell$ use normalized indicators of the indicated
Iwahori and at all remaining places of $S$ other
than $u_0$ use those of $K_v$.

At $u_0$ work first in the scaled coordinates of
the simple character $\chi_*$. Use upper triangular
reduction with all diagonal entries one, a compact
subgroup $J^+$, and take
$\overline{\chi_*}{\bf1}_{J^+}/\operatorname{vol}(J^+)$.
Transport this by conjugation to the original
coordinates. Plainly this operator too acts as
the identity. With the trace pairing use the Fourier
transform
\[
 \widehat\Psi(Y)=\int\Psi(X)\psi^0(\Tr(XY))\dd X
\]
with self-dual additive measure. At $u_0$ both the
test and its transform vanish on singular matrices.
To prove the assertion for the transform, first
use $\psi_*$ for the pairing in the scaled coordinates.

Here $J^+=1+\mathfrak j$, with entries of
$\mathfrak j$ in $\OO$ strictly above the diagonal
and in $\pp$ otherwise. Hence the Fourier support
lies in $Y_0+\mathfrak j^\perp$, with
\[
 (Y_0)_{i+1,i}=1,\quad (Y_0)_{1,m}=\varpi^{-1}
\]
and all other entries zero. This follows by
integrating a character on the additive group
$\mathfrak j$. In fact group and additive measure
are proportional on this set, since the group
density is a constant times $|\det X|^{-m}$, as
follows by both matrix Jacobians for multiplication.

The strict lower entries of $\mathfrak j^\perp$
are in $\pp$, the others in $\OO$. Expanding the
determinant in the entries $(1,j)$ gives valuation
$-1$ on the entire coset, since the minor at the
last entry is upper triangular with diagonal one
modulo $\pp$. Changing from $\psi_*$ to $\psi^0$
rescales the support by a nonzero scalar and
changing coordinates conjugates it. Both operations
preserve invertibility.

At $u$ the Fourier transform has bounded supremum
independent of $y$, because the $L^1$ additive norm
of the normalized indicator is constant. The test
is invariant under addition of matrices with entries
in $\pp_u$, subject only to membership in $y\OO_u$
as well at the positions $(m,i)$, $i<m$.
Indeed such addition preserves invertibility of the
reduction and the congruence at $(m,i)$, $i<m$.

The annihilator
therefore bounds all entries in the Fourier support
by a fixed constant except for the first $m-1$ in the
last column, which are $O(|y|_u^{-1})$.
Thus
\begin{equation}\label{eq:one-column-bound}
 |\det Y|_u\ll |y|_u^{-1},\qquad
 \operatorname{vol}_{\rm add}(\operatorname{supp}
                     \widehat\Psi_{y,u})\ll |y|_u^{-(m-1)}.
\end{equation}
At the other places of $S$ the dual supports and
supremum bounds are fixed. Outside $S$ the Fourier
test is again the integral indicator because the
trace character has conductor zero.

\proofstep{The global identity}
Take $\Phi$ smooth and compactly supported inside
$G(k_\infty)$, extended by zero on the rest of
the infinite matrix space, and put $B=\Phi\Psi_y$.
For a bounded continuous vector $f$ in a cuspidal
summand as above put
\[
 \begin{split}
 Z(w,B)f(h)&=\int_{G(\A)} B(x)
       |\det x|_\A^{w+(m-1)/2} f(hx)\dd x,\\
 \widetilde Z(w,B)f(h)&=\int_{G(\A)} B(x)
       |\det x|_\A^{w+(m-1)/2} f(hx^{-1})\dd x .
 \end{split}
\]
Then
\begin{equation}\label{eq:poisson-op}
                   Z(w,B)f=\widetilde Z(1-w,\widehat B)f
\end{equation}
by entire continuation, agreeing with the respective
integrals for $\Rea w>(m+1)/2$ and
$\Rea(1-w)>(m+1)/2$.

Indeed, for either test the
absolute integral of the kernel is finite on the
corresponding right half-plane. At infinity and
at $S$ use the additive matrix density with power
$\Rea w-(m+1)/2$ for the first integral, and
likewise with $1-w$ for the second. The other
places were treated above.

We give the summation details. On a single additive
copy of $\A$ a fundamental domain for $k$ has
measure one. With finite component $\prod_v\OO_v$
its infinite component is a fundamental domain
for $\OO_k$. The latter has self-dual volume
$|\operatorname{disc}k|^{1/2}$ by the determinant
of the trace matrix on an integral basis. The
finite volume is its reciprocal by
Proposition~\ref{prop:globalpsi} and the self-dual
measure calculation in Section~\ref{sec:char}.
For any test invariant under translation by
$a\prod_{v<\infty}\OO_v$ at the finite places,
$a$ a positive integer, the periodization is a
smooth function on the torus
$k_\infty/a\OO_k$ by additive approximation.

Every frequency is a trace pairing with a member
of the trace-dual lattice of $a\OO_k$, hence with
a rational element of $k$. By the trace conductor
formula these give precisely the global characters
trivial on the finite level and on $k$. Unfolding
gives the Fourier coefficients, and the series is
absolutely convergent by integration by parts.
Evaluation at zero proves Poisson summation, the
sign being immaterial in the sum.

This works in
all matrix entries at once, the trace pairing just
permuting coordinates. In particular, for fixed
$h,b\in G(\A)$,
\[
 \sum_{\gamma\in\Gamma} B(h^{-1}\gamma b)
  =|\det h|_\A^m|\det b|_\A^{-m}
                \sum_{\gamma\in\Gamma}\widehat B(b^{-1}\gamma h).
\]
Both sums can be taken over the invertible rational
matrices since both tests exclude the singular
locus at $u_0$.

Split the first integral in \eqref{eq:poisson-op}
at $|\det x|_\A=1$. On the smaller side unfold
$hx=\gamma b$ over $\Gamma\backslash G(\A)$.
The character-free factor $f(\gamma b)=f(b)$ and
the determinant weight depend only on $b$.
Apply the preceding summation and refold with
$x'=b^{-1}\gamma h$, now of determinant norm
greater than one. The weight becomes
\[
 (|\det b|_\A/|\det h|_\A)^{w+(m-1)/2-m}
                  =|\det x'|_\A^{1-w+(m-1)/2},
\]
and $f(b)=f(h(x')^{-1})$. Haar measure is preserved,
including by inversion as the group is unimodular.

Absolute convergence before summation follows from
the initial right half-plane, and after summation
from restriction to determinant norm at least one.
On that region each kernel with arbitrary parameter
on a compact set is dominated by its absolute kernel
at one sufficiently large real parameter. Both
large-determinant pieces are therefore entire,
also as operators on the Hilbert space. The set of
determinant norm one is null by the real factor.
Reversing the same identity on the other side gives
\eqref{eq:poisson-op}. The equalities for bounded
vectors hold in the Hilbert fibers as well by Fubini,
and extend there by density.

\proofstep{Absorbing the nearby shift}
Let $\tau$ be a unitary cuspidal summand satisfying
the stated conditions for $y$, initially without the
wall equations. Write $L^S(w,\tau)$ for its standard
finite product off $S$, and put
\[
 A(w)=\int_{G(k_\infty)}
      \Phi(x)|\det x|_\infty^{w+(m-1)/2}R(x)\dd x .
\]
The notation $A$ here denotes an archimedean operator.
It is entire and uniformly bounded in operator norm
on each vertical strip since $\Phi$ is compactly
supported inside the group.

\begin{lemma}\label{lem:shift-absorption}
Let $h_0\ge m+2$ be an integer, $\theta>1$ and
\[
 \Rea w=1/2-h_0,\qquad
 -\theta h_0\le\Rea w'\le\Rea w,\qquad
                   |\Im(w'-w)|\le1.
\]
On the indicated subspace of the summand,
\begin{equation}\label{eq:absorb}
       |L^S(w',\tau)|\,\|A(w)\|
       \ll_{h_0,\theta,\Phi}|y|_u^{-\theta h_0-(m-1)/2}.
\end{equation}
The same estimate holds with the full standard
finite product $L_f$. The constants are uniform in
the summand, $w,w'$ and the level $y$.
\end{lemma}
\begin{proof}
Apply \eqref{eq:poisson-op} with archimedean test
$\Phi'(x)=\Phi(x)|\det x|_\infty^{w-w'}$ at $w'$.

More precisely, hold $\Phi'$ fixed when continuing
the identity to this point. In the initial right
half-plane the finite factors at $S$ give the
identity on our vectors, and the other finite
factors give the partial standard function by
\eqref{eq:elementary-spherical}. Thus the continued
left side is $L^S(w',\tau)A(w)$ by meromorphic
continuation of the standard product. No division
by its values is used.

On the dual side take the absolute kernel mass,
using the unitary action. At infinity this is
uniformly bounded since $w-w'$ ranges in a compact
set, so the Fourier transforms of $\Phi'$ are
uniformly rapidly decreasing by integration by
parts. At the places off $S$ we have the preceding
absolutely convergent product. At $S$ the only
varying support is at $u$. Relative to additive
measure the power of the determinant there is
\[
          1-\Rea w'-(m+1)/2
              \ \in\ [h_0-m/2,\theta h_0-(m-1)/2].
\]
This is positive.

By \eqref{eq:one-column-bound}
the contribution is
$O(|y|_u^{-(m-1)-\theta h_0+(m-1)/2})$, as claimed.
All estimates are uniform on the subspace.
For the last assertion recall that a reciprocal
root of a local standard factor of a unitary generic
representation of rank $m$ has modulus between
$q^{-m/2}$ and $q^{1/2}$. In the segment formula
only strings on unramified lines contribute, with
length at most $m$ and center of real part strictly
between $-1/2$ and $1/2$. It follows that
$|\beta q_v^{-w'}|\ge q_v^{h_0-(m+1)/2}$
for every such root at $S$, so reinserting the
finitely many omitted factors changes the bound by a fixed
constant.
\end{proof}

\proofstep{The hypothesis on one line}
Now require the simultaneous wall equations, so
that the summand belongs to the smaller family
of tests. At $v\notin S$ use its spherical roots
$\beta_{j,v}$ and put
\[
 F_\tau(w)=\prod_{v\notin S}\prod_{i=1}^r\prod_{j=1}^m
             (1-\overline{a_{i,v}}\beta_{j,v}q_v^{-w})^{-1}.
\]
For some $h_0,\theta$ as in
Lemma~\ref{lem:shift-absorption} suppose that
each $F_\tau$ continues to an entire function of
finite order on strips and that on the indicated
line each $w$ admits an indicated $w'$ with
\begin{equation}\label{eq:single-line}
                |F_\tau(w)|\le C |L_f(w',\tau)|^r .
\end{equation}
The one constant $C$ must work for all these
summands at all levels $y$ and all $w$ on the
line.

The strip orders and bounds may depend on
the summand. One can also use $L^S$ on the right.
It is enough to assume this for trivial central
character since an imaginary norm twist translates
both variables by the same imaginary number. The
line estimate involves the ordinary standard
products of actual cuspidal representations.
In this version there is no separate assumption
on local zeta operators and no functional equation
assumed for $F_\tau$.

\proofstep{The convolution}
Work on the group with the places of $S$ omitted.
For $1\le i\le r$ use the kernels
\[
 B_i(x)=\Phi(x_\infty)|\det x|_\A^{m+1}
           \prod_{v\notin S,\ v<\infty}
       {\bf1}_{M_m(\OO_v)}(x_v)
              \overline{a_{i,v}}^{\operatorname{ord}_v\det x_v}.
\]
They are integrable by the counting argument above
at $w_0=(m+3)/2$. Set
$\overline\kappa=B_1*\cdots*B_r$ in the convention
$R(B_1*B_2)=R(B_1)R(B_2)$. Let
$\eta\in C_c^\infty(\R)$ be real and one on
$[-1,1]$. Define
\[
 K_X=\int\kappa(x)\eta(-\lambda(x)-X)R(x^{-1})\dd x ,
\]
where $x$ is off $S$ throughout, with components
set equal to one on $S$ in the translation.
This cutoff kernel has compact support.

Indeed the
infinite components stay in a fixed compact set,
all finite matrices are integral, and the determinant
bound from the cutoff bounds the norm of the integral
determinant ideal. There are finitely many such ideals
as their indices as lattices are bounded. Matrices
with these conditions range in a compact set in the
adelic group. The operator and its adjoint preserve
the level space, including the wall conditions if
imposed, by the bi-invariance outside $S$ at finite
places and commutation with actions at $S$.

\begin{theorem}\label{th:poisson-norm}
On $\mathcal H_y$ we have for any fixed $b>3/2$
\[
              \|K_X\|\ll_b e^{(b-(m+3)/2)X}
                       \qquad(X\ge0).
\]
This estimate requires no continuation hypothesis.
Under \eqref{eq:single-line} with the stated
continuation, if $|y|_u^r\ge e^{-(1-c)X}$ then
\begin{equation}\label{eq:poisson-norm}
 \|K_X P\|\ll
   \exp\left(-X\left[
      (1-(1-c)\theta)h_0+\frac{3+c(m-1)}2\right]\right).
\end{equation}
In particular both estimates of
\eqref{eq:large-m-norms} follow for $T_{X,y}=K_X$
or this operator followed by a fixed bounded
operator, if $b=2$ and
\begin{equation}\label{eq:poisson-order}
       (1-(1-c)\theta)h_0
                   \ge \sigma+\frac{m-c(m-1)}{2}.
\end{equation}
Thus for any $0<c<1$ the choice $\theta=1+c/2$
and a single sufficiently large integer $h_0$
suffice.
\end{theorem}

\begin{proof}
Test the adjoint $K_X^*$ in a unitary cuspidal summand
of any central fiber, against two unit vectors
in the level space. This also suffices with the
wall conditions, since the adjoint and the operator
commute with their projection. The transform with
an extra multiplier $|\det x|_\A^{w-w_0}$ in the
uncut adjoint is
\[
                      F_\tau(w) A(w)^r
\]
for $\Rea w=w_0$, by absolute convergence, the
convolution rule and \eqref{eq:elementary-spherical}.
Indeed the determinant multiplier is multiplicative
in the product of the $r$ variables, so the shift
in each variable is $w-w_0$, with no division by $r$.
Here $F_\tau$ is given by the same Euler product
also for summands without the wall conditions.

Let $J(w)$ be the matrix coefficient of this
transform and put
$\widehat\eta(z)=\int_\R\eta(v)e^{zv}\dd v$.
Fourier inversion shows that the desired matrix
coefficient of the adjoint is
\begin{equation}\label{eq:single-contour}
 \frac1{2\pi\ii}\int_{\Rea w=w_0}
   J(w)\widehat\eta(w-w_0)e^{(w-w_0)X}\dd w .
\end{equation}
Indeed the kernel is multiplied by
$e^{\ii t\lambda(x)}$ when $w=w_0+\ii t$, giving
$\eta(-\lambda(x)-X)$ as required. The transform
of the cutoff is rapidly decreasing on fixed
strips by integration by parts. Thus Fubini holds.
On $\Rea w\ge\min(b,w_0)>3/2$ the root bound
$|\beta_{j,v}|<q_v^{1/2}$ gives absolute and
uniform Euler bounds. On the finite strip between
$b$ and $w_0$ the infinite operators are bounded
as well. Moving the integral to $b$ proves the
first estimate, uniformly in all summands.

For the second estimate the matrix coefficient
continues to an entire function of finite order
on strips. On the left line of \eqref{eq:single-line}
we have
\[
  |J(w)|\le C\bigl(|L_f(w',\tau)|\|A(w)\|\bigr)^r
      \ll |y|_u^{-r(\theta h_0+(m-1)/2)}
\]
by Lemma~\ref{lem:shift-absorption}. No choice of
$w'$ continuous in $w$ is required. To shift
\eqref{eq:single-contour} to this line write
$a=1/2-h_0$, $b_0=(a+w_0)/2$ and first multiply
the integrand by
\[
      \exp(-\epsilon\cos(\rho(w-b_0))),\qquad
               0<\rho<\pi/(w_0-a),\quad \epsilon>0.
\]
Its modulus throughout the strip is bounded by
$\exp(-\epsilon C_\rho\cosh(\rho\Im w))$ with
$C_\rho=\cos(\rho(w_0-a)/2)>0$.

For each fixed
matrix coefficient the horizontal integrals
therefore tend to zero by finite order. On both
vertical boundaries we may let $\epsilon$ tend
to zero by the rapid decay of $\widehat\eta$ and
the bounds there. The result is bounded by a
constant times
\[
 \begin{split}
 e^{-(h_0+(m+2)/2)X}|y|_u^{-r(\theta h_0+(m-1)/2)}
 &\le e^{-(h_0+(m+2)/2)X}
            e^{(1-c)(\theta h_0+(m-1)/2)X}.
 \end{split}
\]
This is \eqref{eq:poisson-norm}. The constants are
uniform, so we can take the operator norms, sum
orthogonally and integrate over the central fibers.
The last assertion follows since
$1-(1-c)(1+c/2)=c(1+c)/2>0$.
\end{proof}

\subsection{An explicit series in the next rank}
\label{sec:extra-coordinate}

\sectionopening{In this subsection, we construct a series on the
general linear group of the next rank. Its Hecke relations enter the
proof of Theorem~\ref{th:one-line-even}.}

We now construct the function $V$ of
Proposition~\ref{prop:large-m-conditional}.
Keep $m=m_\ast$ even as before, $s=r+1<m$,
and write $N_j$ for the maximal upper unipotent
group of rank $j$, $N=N_m$. Write $\psi_N$ for
$\psi^0$ applied to the sum of the first upper
diagonal, and similarly in every rank.
We use the same notation locally. Use
$\Phi\ge0$ real, positive near the identity and
supported sufficiently near it, in the preceding
convolution. Write $K_{\rm full}$ for the integrable
convolution with the cutoff $\eta$ omitted.

\proofstep{One local vector at each finite place}
At a place off $S$ and at a place of $S$ other than
$u,u_0$ and the places over $\ell$, use
\[
     W_0(nk)=\psi_N(n),\qquad n\in N(k_v),\quad k\in K_v,
\]
extended by zero. At $u$ use $W_y$ given by the
same formula with $K_0(u,y)$ in place of $K_v$.
These definitions agree on overlaps because
$\psi_v^0$ is trivial on $\OO_v$.

At $u_0$ let $J$
be the subgroup with scalar residual diagonal
in the scaled coordinates used above, and
$\chi_*$ its simple character, both transported
to the original coordinates. Take
$W_*(nj)=\psi_N(n)\chi_*(j)$ on $N(k_v)J$ and
zero elsewhere. Indeed on $N(k_v)\cap J$ the
two characters agree by the scaling computation.
All the functions are continuous, since they
are right invariant by open subgroups, and all
have determinant norm one on their supports.

At a place over $\ell$ write $I$ for the Iwahori
in the \emph{original} coordinates, $I_i$ for its
wall subgroups, and take
$W(ni)=\psi_N(n)$ on $N(k_v)I$, zero elsewhere.
The simple entries on $N(k_v)\cap I$ are integral
and the character has conductor zero. Use the
unitary right action on the space of functions
transforming by $\psi_N$ on the left and square
integrable modulo $N(k_v)$. This quotient has an
invariant measure since both groups are unimodular.
The vector $W$ has finite positive norm by compact
support modulo $N(k_v)$.

\begin{lemma}\label{lem:local-scalar}
For every $t\ge0$, the local iteration $L_t W$
of Lemma~\ref{lem:affine-save} satisfies
$|(L_t W)(1)-1|<1/2$. There is a fixed finite
linear combination $D$ of right translations by
unipotent elements, independent of $t$, such that
for every scalar $z$ and every mirabolic $p$ with
$e_m^{\rm t}p=e_m^{\rm t}$,
\[
       (D L_t W)(zp)=(L_t W)(1)\,(D W)(zp),\qquad
                    (D W)(z)={\bf1}_{|z|=1}.
\]
\end{lemma}
\begin{proof}
The projection $P_i W$ is zero for every ordinary
wall $i\ne0$. It is supported on $N(k_v)I_i$, and
$N(k_v)\cap I_i$ permits the relevant simple entry
to be in $\varpi^{-1}\OO_v$, on which the character
is nontrivial.

At the remaining wall $I_0$ the
upper unipotent intersection has not changed.
Thus $I_0\cap N(k_v)I=I$ and $(P_0 W)(1)=1/(q+1)$.
For every right $I$-invariant vector $F$ in this
space one has
$\int F\overline W=F(1)\|W\|^2$ by restriction to
the support of $W$. Consequently the initial sum
of squared projections is $\|W\|^2/(q+1)$.
The proof of Lemma~\ref{lem:affine-save} bounds
the first step in norm by $\|W\|/\sqrt{q+1}$ and
successive steps by a geometric series of ratio
$2\sqrt q/(q+1)$. Since $q\ge256$, the total is
less than $\|W\|/2$. Apply the evaluation formula
and Cauchy--Schwarz.

Here is the fixed translation argument. On the
whole space of smooth right $I$-invariant Whittaker
functions, start with $D_0=1$ and construct $D_j$,
$1\le j<m$, so that $D_j F$ has value $F(1)$
at one and its restriction to $N(k_v)\GL_j(k_v)$
is determined by $F(1)$. The smaller general linear
group is in the top left. This is true for $j=0$
by equivariance. Given $D_{j-1}$ a finite sum,
the functions $D_{j-1}F$ have a common open
right stabilizer, by intersecting finitely many
conjugates of $I$.

Average $D_{j-1}F$ on the right
by the matrices
\[
 w_{j+1}(x)=1+\widetilde x e_{j+1}^{\rm t},
             \qquad x\in k_v^j ,
\]
over a sufficiently large compact additive ball
with probability measure and weight $\psi_v^0(-x_j)$.
This is a finite combination of translations on
our space by the common stabilizer and local
constancy of the weight. On $h\in\GL_j(k_v)$
it multiplies $D_{j-1}F(h)$ by the indicator
that $e_j^{\rm t}h-e_j^{\rm t}$ belongs to the
annihilator of the ball.

Indeed conjugating
$w_{j+1}(x)$ by $h$ replaces $x$ by $hx$.
Take the ball large enough that in this annihilator
condition the matrix $k=1_j+e_je_j^{\rm t}(h-1_j)$ belongs to
the common stabilizer in $\GL_j$. Then $hk^{-1}$
is in $N(k_v)\GL_{j-1}(k_v)$ and the induction
applies. The average preserves the value at one
and left Whittaker equivariance. This proves the
claim, including the assertion on the left translates.

Take $D=D_{m-1}$. On the mirabolic we have $DF=F(1)DW$.
Apply this to $F(h)=(L_t W)(zh)$. All translating
elements have unit determinant norm, and scalar
units belong to $I$, so $F(1)$ is zero unless $z$
is a unit and is $(L_tW)(1)$ otherwise. The same
argument for $W$ itself gives the displayed formulas.
\end{proof}

Let $\mathcal D$ be the product of these fixed
operators over the places above $\ell$, and let
$c_t$ be the product of the local values $(L_tW)(1)$.
Then $|c_t|\ge2^{-d}$. At $u$ we also have
$W_y(zp)=W_1(zp)$ on the scalar mirabolic.
Indeed, if $zp=nk$ with $k\in K_u$, then
$e_m^{\rm t}k=ze_m^{\rm t}$, and $k$ belongs
to every $K_0(u,y)$.

\proofstep{A Whittaker function and a central average}
At infinity take a nonnegative smooth function
$b_0$ supported sufficiently near the identity and
positive there, and set
\[
 f_\infty(h)=\int_{N(k_\infty)}
          \overline{\psi_N(n)} b_0(nh)\dd n .
\]
This transforms on the left by $\psi_N$ and is
continuous with support compact modulo $N(k_\infty)$.
For continuity the integrating variable stays in
a compact set when $h$ ranges in a compact set.
The function is bounded by restriction to compact
representatives. Multiply it by the chosen finite
functions to obtain $f_y$.

The product makes sense
since almost everywhere the local value is one
on $K_v$. For any left $N(k)$-invariant function
$B$ with compact support modulo $N(k)$ put
\[
              \Theta B(h)=
                \sum_{\gamma\in N(k)\backslash\Gamma}B(\gamma h).
\]
In particular this applies to $f_y$. The support
modulo $N(\A)$ can be represented in a fixed compact
set with component at $u$ in $K_0(u,y)$. Multiply
on the left by bounded representatives for
$N(k)\backslash N(\A)$ integral at every finite
place, obtained as in the column integration above.
The resulting compact set $\Omega_y$ of representatives
modulo $N(k)$ is contained in a fixed compact
$\Omega$ and has volume $O(\vol K_0(u,y))$ because
the component at $u$ stays in that subgroup.

On any compact set of $h$ only finitely many cosets
occur in the periodization. In fact their number
at a given $h$ is bounded independently of $h,y$.
If $\gamma h$ and $\gamma' h$ have both been
placed in $\Omega$ by the choice of coset
representatives, then
$\gamma'\gamma^{-1}\in\Gamma\cap\Omega\Omega^{-1}$.
This set is finite. By Cauchy--Schwarz in the sum
and unfolding,
\begin{equation}\label{eq:seed-bound}
 \|\Theta f_y\|_2^2\ll
  \int_{N(k)\backslash G(\A)}|f_y(h)|^2\dd h
                     \ll\vol K_0(u,y).
\end{equation}
The last inequality uses the representatives and
the uniform bound for the functions. The integral
on the quotient is at most the integral over
$\Omega_y$ by counting lifts.

The series is cuspidal by the simple character at
$u_0$. We include the argument. For the radical $V$
of a proper standard parabolic $P_1$, the average
of $\Theta f_y(vh)$ over $V(k)\backslash V(\A)$
is invariant under $h\mapsto v_0 h$ for $v_0\in V(\A)$.
At $u_0$ in the scaled basis, we claim that
$h_{u_0}^{-1} V(k_{u_0})h_{u_0}$ meets $J$ in
an element where $\chi_*$ is nontrivial.
The diagonal change of basis normalizes $V$.
Write $h_{u_0}=p w i$ in these coordinates, with
$p\in P_1$, $w$ a permutation and $i$ in the upper
Iwahori.

Indeed a flag over the local field has
an adapted integral basis by intersecting its
subspaces with the integral lattice and splitting
successive saturated inclusions. This gives
$G=P_1 K$. Reduction of $K$ gives the stated
permutation decomposition by ordinary flag
elimination over the residue field, since upper
triangular matrices lift and the reduction kernel
is in the Iwahori. In the cyclic list of block
indices of the permuted parabolic there is a
strict increase, since the list is nonconstant.

Thus $w^{-1}Vw$ contains a root group at $(i',i'+1)$
or $(m,1)$. Use parameters in $\OO$ in the first
case and in $\pp$ in the second. The resulting
subgroup lies in $J$ and the character on it is
nontrivial. Conjugating by the upper Iwahori
preserves this assertion, because it is generated
by $J$ and the diagonal units. Conjugation by
$J$ preserves its character and diagonal units
rescale the chosen root parameter by a unit.
This proves the claim. Right translation by
the element so obtained multiplies the average
by a nontrivial scalar but also fixes it.
Every proper standard constant term is zero.

Choose $\epsilon>0$ small with
$(m+2)\epsilon\le1/4$. We shall use a nonnegative
compactly supported continuous function $\zeta$
on the id\`eles, positive at one, supported on
$|\log|z|_\A|\le\epsilon$ and such that
\[
        C_\zeta F(h)=\int\zeta(z)F(zh)\dd^\times z
\]
is invariant under norm-one central translation
for every continuous left $\Gamma$-invariant $F$.
Here and below id\`eles in group arguments denote
scalar matrices.

For existence, the indicated band modulo $k^\times$
has compact representatives. To see this, the
rank-one lattice $L_z$ in the proof of
Lemma~\ref{lem:height-count} has bounded covolume
throughout the band. The same greedy bound gives
$a\in k^\times$ with $az$ integral at every
finite place and bounded at infinity. The product
formula bounds all its infinite components below
in absolute value and bounds the norm of the
finite integral ideal from above. Only finitely
many ideals can occur, so there is a common compact
set as required.

Choose a nonnegative compactly
supported continuous function $b$ positive on this
compact set and at one. Then
$\sum_{a\in k^\times} b(az)$ is locally finite by
discreteness and positive on the band. Multiply
$b$ divided by this sum by a nonnegative function
of $\log|z|_\A$ supported inside the band and
positive at zero, extending by zero outside.
The periodization of the result depends only on
the norm. Unfold the id\`ele integral to the
class group to obtain the desired invariance.

Set $x_y=C_\zeta\Theta f_y$. It belongs to
$\mathcal H_y$, since central averaging preserves
cuspidality and all the finite conditions. The
odd wall projections kill it by the local calculation.
By \eqref{eq:seed-bound} and boundedness of the
central convolution,
\[
                       \|x_y\|_2^2\ll\vol K_0(u,y).
\]

\proofstep{The reproduction identity}
Let $\beta$ be a nonnegative smooth probability
density at infinity supported sufficiently near
one and positive there, and let $R(\beta)$ denote
its right convolution. Take $b_0,\beta$ supported
where $|\lambda|\le\epsilon$. Put
\[
 E=R(\beta)\mathcal D K_{\rm full}f_1,\qquad
 E_{X,t,y}=R(\beta)\mathcal D K_X L_t f_y.
\]
Here the translations forming a layer can be
implemented by finite sums on the successive
$I$-fixed vectors. The same translations act
on the Whittaker functions $f_y$ and on the automorphic vectors.
Both functions transform on the left by $\psi_N$.
Define, for $g\in\GL_s(\A)$ and $\widehat g$ as before,
\begin{equation}\label{eq:rank-plus-one}
 \begin{split}
 V(g)&=|\det g|_\A^{r/2-(m+1)}
       \sum_{a\in k^\times}
       \sum_{\gamma\in N_r(k)\backslash\GL_r(k)}
 (C_\zeta E)(a\diag(\gamma,1_{m-r})\widehat g).
 \end{split}
\end{equation}

We check convergence and continuity. In a fixed
determinant band only a compact set of convolution
variables can contribute to $E$. Indeed $f_1$ is
supported where $|\lambda|\le\epsilon$, the
operator $\mathcal D$ uses determinant-one elements
and the archimedean smoothing changes $\lambda$
by at most $\epsilon$. The remaining variable in
$K_{\rm full}$ therefore has bounded $\lambda$
and hence lies in a compact set as in the proof
for $K_X$. Thus $E$ has compact support modulo
$N(k)$ on every determinant band, and is continuous
by integration.

This persists under $C_\zeta$.
The terms in \eqref{eq:rank-plus-one} use distinct
left $N(k)$-cosets, all in the same band for
$g$ in any compact set. The sum is locally finite.
Moreover the full sum of absolute values of the
translates of $C_\zeta E$ over $N(k)\backslash\Gamma$
is uniformly bounded, by integrating the analogous
bound for $f_1$ against absolute values of all the
convolution kernels. Thus
\begin{equation}\label{eq:series-crude}
       |V(g)|\ll |\det g|_\A^{r/2-(m+1)}.
\end{equation}
Reindexing shows left invariance by the rational
mirabolic in $\GL_s$. In fact the indexing subgroup
modulo $N(k)$ consists of the products of a scalar,
an embedded member of $\GL_r(k)$ and a left upper
unipotent. It is stable by the embedded rational
mirabolic on the right.

Take $T_{X,y}=\mathcal D K_X$. At the places
above $\ell$ choose sufficiently small fixed open
compact subgroups inside $K_v$ stabilizing all
images under the local operators $D$ of right $I$-invariant
vectors. Such subgroups exist since the sums are finite.
At $u_0$ use an open subgroup of $K_{u_0}$ in
the kernel of the simple character and at $u$
use $K_0(u,y)$. Take $b_y$ equal to $\beta$ at
infinity times the probability indicators of
these subgroups and of $K_v$ elsewhere.

Then
$\|b_y\|_1=1$ and
$\|b_y\|_\infty\ll(\vol K_0(u,y))^{-1}$.
This verifies the first condition in the pointwise
argument. Furthermore
\begin{equation}\label{eq:series-average}
 R(b_y)T_{X,y}L_t x_y=\Theta C_\zeta E_{X,t,y}.
\end{equation}
Indeed all finite averages are the identity on
these images, the operations commute with the
central translations and all sums can be interchanged
with the compactly supported convolutions by local
finiteness.

\begin{proposition}\label{prop:series-repro}
For $X=-\lambda(g)\ge0$, if $g$ is thick at $R$
and $C\ell^{dt/m}|y|_u<R$ with $C$ sufficiently
large independent of $X,g,t,y,R$, then
\[
 \mathcal P_{g,b_y}(T_{X,y}L_t x_y)
                      =c_t e^{-(m+1-r/2)X}V(g).
\]
\end{proposition}
\begin{proof}
We first check two support assertions.
On the support of $E_{X,t,y}(h)$, the covector $e_m^{\rm t}h$ has
height $\ll\ell^{dt/m}$, with the first $m-1$
entries at $u$ of size at most $|y|_u$ times the
norm of that covector. Indeed at $S$ all translating
operators except the fixed $D$ and the layers
are trivial, and the factor of $f_y$ at $u$ is supported on
$N K_0(u,y)$.

At the places above $\ell$ use the
entry bounds of Lemma~\ref{lem:affine-save}, also
for inverses. At $u_0$, on the support of the initial function,
$e_m^{\rm t}h$ is integral in the original coordinates as well.
In fact $\ord(\delta)=-d_{u_0}-1$ for the different
exponent $d_{u_0}$, and its $j$th entry is
$\delta^{j-m}x_{m,j}$ for $x$ the scaled
matrix of the compact factor in $J$. At all remaining
finite places the corresponding covector is integral.

To
recover it before the inverse translation
one multiplies it by an integral matrix. At infinity the support of the
smoothing function, representatives of the support of $f_\infty$ modulo
$N(k_\infty)$ and the supports of the kernels lie in fixed compact sets.
This proves the bounds. Under $C_\zeta$ the ratio
condition is unchanged and the height increases
by at most a factor $e^\epsilon$.

Next, for any scalar $z$ and mirabolic $p$ in rank
$m$ with $|\lambda(zp)+X|\le1/2$,
\begin{equation}\label{eq:mir-same}
                     E_{X,t,y}(zp)=c_t E(zp).
\end{equation}
The variables at $S$ separate. There one has
the asserted scalar identity by
Lemma~\ref{lem:local-scalar} and the equality at
$u$. If the factors are nonzero all determinants
at $S$ have norm one. For a contributing off-$S$
convolution variable $x$ the determinant restriction
on $f_y$ and $\beta$ gives
$|\lambda(zp)-\lambda(x)|\le2\epsilon$.
Thus $|\lambda(x)+X|\le1$ and the cutoff equals one,
proving \eqref{eq:mir-same}.

By \eqref{eq:series-average} the left side of the
proposition is the $\chi$-coefficient along $[U]$
of $\Theta C_\zeta E_{X,t,y}$ at $\widehat g$.
Unfold it as a finite sum on fixed bounded
representatives of $[U]$. For a contributing coset
represented by $\alpha\in\Gamma$, put $\xi=(\alpha_{m,1},\ldots,\alpha_{m,s})$.
The first $s$ coordinates of $e_m^{\rm t}\alpha v\widehat g$
are $\xi g$. Were $\xi\ne0$, the height and ratio
bounds would give
$h(\xi g)\ll \ell^{dt/m}|y|_u<R$,
a contradiction. For each following entry before
the last, once all earlier entries are zero the
entry is rational. The same bounds would give
height less than one if nonzero. Consequently
$e_m^{\rm t}\alpha=a e_m^{\rm t}$.

Integrate the columns of $v$ successively, exactly
as in Proposition~\ref{prop:height-point}. Here the
character from the conjugation is $\psi_N$ on
the left and the outer weight is $\overline\chi$,
so both signs in that computation are reversed.
The conjugates in question are in $U$, on which
$\psi_N=\chi$. Only those $\alpha$ with $\alpha_{ij}=a\delta_{ij}$
for $s\le i\le m$ and $j\le i$ survive. Left multiplication by
$N(k)$ now gives the representatives
$a\diag(\gamma,1_{m-r})$ in
\eqref{eq:rank-plus-one}, with $\gamma$ taken
modulo $N_r(k)$, and the integrations set $v=1$.

For each central variable $z$ the resulting argument
is a scalar $za$ times a mirabolic matrix and
has determinant logarithm $-X+m\log|z|_\A$,
since $a,\gamma$ are rational. On the support
of $\zeta$ the offset is at most $1/2$. Apply
\eqref{eq:mir-same} term by term to conclude.
\end{proof}

\proofstep{The local calculation away from $S$}
For a local field of residue size $q$ outside $S$
write $t_\lambda=\diag(\varpi^{\lambda_j})$ for
integral weights and $|\lambda|=\sum_j\lambda_j$.
Let $p_v$ be the result of applying the full
inverse convolution at $v$ to $W_0$. Thus the
successive kernels have determinant weight $m+1$
and coefficients $a_{i,v}$, without a conjugation.
This is indeed the local factor of $E$. Absolute
integrability and boundedness of $f_1$ justify
separating any finite set of places by Fubini.
For the unrestricted product, first restrict all
variables outside increasing finite sets to $K_v$.
These exhaust the group, and the same absolute
majorant applies. The factor at almost every place
will equal one.

For a partition $\lambda$, let $s_\lambda$
denote the Schur polynomial, zero if the length
exceeds the number of variables. We prove
\begin{equation}\label{eq:spherical-cut}
 p_v(t_\lambda)
    =q^{-(m+1)|\lambda|+\sum_j(j-1)\lambda_j}\,
                       s_\lambda(a_{1,v},\ldots,a_{r,v})
\end{equation}
on partitions, and zero on all other weights.
The order of kernel application will therefore
be immaterial for this vector.

To apply one kernel with coefficient $a$, set
$t_\lambda x^{-1}=n t_\mu k$. In these variables
the Haar integral is a sum over $\mu$ of integrals
in $n,k$ with density $\delta_B(t_\mu)^{-1}$,
where $\delta_B(t)=\prod_{i<j}|t_i/t_j|$.
Indeed the triangular representatives of lattices
above, after a scalar dilation for nonintegral
lattices, give the decomposition. At fixed $\mu$
the stabilizer in $N(k_v)$ of $t_\mu K_v$ is
$t_\mu N(\OO_v)t_\mu^{-1}$ of volume
$\delta_B(t_\mu)$ when $N(\OO_v)$ has volume one.
At $nt_\mu K_v$ the stabilizer is its conjugate by
$n$ with the same volume.

The determinant valuation of $x$ is
$|\lambda|-|\mu|$, and $x$ is integral exactly if
\[
     \mu_i\le\lambda_i,\qquad
 (n^{-1})_{ij}\in\varpi^{\mu_i-\lambda_j}\OO_v
                                                    \quad(i<j).
\]
Use the entries of $n^{-1}$, which preserve Haar
measure by unimodularity. The character integral
vanishes unless $\mu_i\ge\lambda_{i+1}$ for all
$i<m$, since the character has conductor zero.
When these inequalities hold the character is
trivial on the integration box. Its volume times
the density is
\[
 \delta_B(t_\mu)^{-1}
       q^{\sum_{i<j}(\lambda_j-\mu_i)}
                 =q^{\sum_j(j-1)(\lambda_j-\mu_j)}.
\]
Starting at the zero partition, one thus extends
a partition by interlacing, weighting the extension
by $a^{|\lambda|-|\mu|}$ after taking out the
displayed $q$-power in \eqref{eq:spherical-cut}.
Each step increases the possible length by at most
one.

We recall two polynomial identities that justify
this calculation and its use below. For length at
most $l$ use the alternant quotient
\[
 s_\lambda(x_1,\ldots,x_l)=
 \frac{\det(x_i^{\lambda_j+l-j})}{\det(x_i^{l-j})}.
\]
The alternating numerator is divisible by every
$x_i-x_j$ and hence by their product, so repetitions
are allowed. To pass from $l$ to $l-1$ put $z=x_l$,
$L_j=\lambda_j+l-j$. In order from the left,
replace column $j$ by column $j$ minus
$z^{L_j-L_{j+1}}$ times column $j+1$ for $j<l$.
Expanding at the lower right corner gives a factor
$z^{\lambda_l}$.

Extracting $\prod_{i<l}(x_i-z)$ from the
remaining determinant leaves the $(i,j)$ entry
$\sum_{b=L_{j+1}}^{L_j-1}x_i^b z^{L_j-1-b}$.
Writing $b=\mu_j+l-1-j$ gives exactly the
interlacing condition $\lambda_j\ge\mu_j\ge
\lambda_{j+1}$. Expanding and dividing by the
Vandermonde proves the claimed branching rule.
For the second identity multiply on the left by
$\diag(1+T x_i)_i$ and expand by columns. Each
selected column increases its exponent by one.
Invalid partitions give two equal columns.
Taking the coefficient of $T^j$ shows that
multiplication by the elementary symmetric
polynomial $e_j$ adds one to $j$ distinct parts,
retaining only partitions of the allowed length.

For $h\in\GL_s(k_v)$ put
\[
 w_v(h)=|\det h|_v^{r/2-(m+1)}
                      p_v(\diag(h,1_{m-s})).
\]
For any scalar $z$ one has
\begin{equation}\label{eq:scalar-support}
 p_v(z\diag(h,1_{m-s}))=
        {\bf1}_{|z|_v=1}\,p_v(\diag(h,1_{m-s})).
\end{equation}
Indeed the last diagonal valuation after triangular
decomposition is the valuation of $z$, which
must be zero by the length bound $r<m$, and
scalar units act trivially. For the smaller group
we obtain
\[
 w_v(t_\lambda)=\delta_{B_s}(t_\lambda)^{1/2}
                                 s_\lambda(a_v)
\]
on partitions and zero otherwise, with
$a_v=(a_{1,v},\ldots,a_{r,v})$. In particular this
vanishes for $\lambda_s>0$.

Denote by $H_j$ the rank-$s$ Hecke sum for the
diagonal with $j$ entries $\varpi$ and $s-j$
entries one, using right cosets, $H_0=1$.
For $0\le j\le s$ we have
\begin{equation}\label{eq:add-one-hecke}
     H_j w_v(h)=q^{j(s-j)/2}e_j(a_v)w_v(h)
                    \qquad\text{if }\|e_s^{\rm t}h\|_v\le1.
\end{equation}
To prove this reduce to diagonal arguments by
left Whittaker equivariance and right spherical
invariance. At a nondominant weight both sides
are zero. Indeed the conjugate by $t_\lambda$
of the integral unipotent group then contains a
simple root subgroup with nontrivial character.

For a dominant weight the condition $\|e_s^{\rm t}h\|_v\le1$ means
$\lambda_s\ge0$. Right cosets correspond to
lattices between $\varpi\OO_v^s$ and $\OO_v^s$
of residual codimension $j$, hence to subspaces.
In upper triangular representatives the entries
$\varpi$ are on a subset $J$ of $j$ diagonal
positions. The free residue entries are exactly
$(a,b)$ with $a<b$, $a\in J$, $b\notin J$, by
column elimination over the residue field.

In
multiplying by $t_\lambda$ on the left these
entries yield trivial Whittaker phases since
$\lambda_a\ge\lambda_b$. Their count contributes
a factor $q^{\sum_{a\in J}(s-a)-j(j-1)/2}$,
which combined with the change in $\delta_{B_s}^{1/2}$
is $q^{j(s-j)/2}$. The second polynomial identity
gives \eqref{eq:add-one-hecke}, including $e_s=0$.
When the starting partition has length exceeding $r$,
every valid extension also does, so both sides vanish.

\begin{proposition}\label{prop:series-hecke}
At every $v\notin S$ the series $V$ is right
spherical and satisfies \eqref{eq:add-one-hecke}
in the $v$-coordinate whenever $\|e_s^{\rm t}g_v\|_v\le1$. There is $c_1>0$
such that, for every such $v$, every uniformizer
and every integer $j\ge0$, there exists
$n\in N_s(\A)$ with
\begin{equation}\label{eq:series-nonzero}
 |V(n\,\diag_v(\varpi^j1_r,1))|\ge c_1 q_v^{-rj/2}.
\end{equation}
Here $\diag_v$ means the identity at other places.
\end{proposition}
\begin{proof}
By \eqref{eq:scalar-support} the local factor
in a summand of \eqref{eq:rank-plus-one}, including
its determinant power, is a scalar independent of
$g_v$ times $w_v(\diag(\gamma,1)g_v)$.

In detail,
the scalar id\`ele in the integral contributes
only the indicator that its product with $a$
at $v$ is a unit, and the extra determinant power
from $\gamma$ is constant. Also $e_s^{\rm t}\diag(\gamma,1)=e_s^{\rm t}$.
Apply \eqref{eq:add-one-hecke} term by term to
obtain the first assertion.

Integrating \eqref{eq:rank-plus-one} along
$N_s(k)\backslash N_s(\A)$ against the conjugate
Whittaker character gives
\begin{equation}\label{eq:full-coeff}
 |\det g|_\A^{r/2-(m+1)}
                       \sum_{a\in k^\times}(C_\zeta E)(a\widehat g).
\end{equation}
In fact the integrations from column $s$ down to $2$ impose
$\gamma_{ij}=\delta_{ij}$ for $j\le i$. Apply the same conjugation
calculation, starting with $e_s^{\rm t}\diag(\gamma,1)=e_s^{\rm t}$
and using the full upper character. Hence only the identity
coset survives. Local finiteness on the compact
unipotent representatives justifies the integration.

At $g=1$ the expression \eqref{eq:full-coeff} has
positive real part for sufficiently small supports
of the archimedean functions. At all finite places
the value on a scalar is the indicator of the units.
This follows at $v\notin S$ from
\eqref{eq:spherical-cut}, at the places above
$\ell$ from Lemma~\ref{lem:local-scalar}, and
elsewhere directly from the definitions. At infinity
the kernels have nonnegative weights. A contributing
term at a scalar $z$ in the infinite convolution
has
\[
                   b_0(n z b x^{-1})\ne0
\]
for $b$ in the support of $\beta$ and $x$ a product
of $r$ elements of the support of $\Phi$.

Taking
all these supports sufficiently near one forces
$nz$ near one. Its diagonal then forces $z$ near
one, hence $n$ near one, so
$\Rea\overline{\psi_N(n)}>0$. The term $a=1$
has positive contribution from central variables
near one because $\zeta$, $b_0$, $\beta$, $\Phi$
are all positive there. There are no negative
real contributions. Thus the coefficient satisfies
\[
             c_1:=\left|\sum_{a\in k^\times}
                    (C_\zeta E)(a1_m)\right|>0 .
\]

For $g=\diag_v(\varpi^j1_r,1)$ the local
calculation multiplies this coefficient by
$q_v^{-rj/2}(\prod_i a_{i,v})^j$, since the
Schur polynomial for the $r$ equal parts $j$
is the $j$-th power of the product. The character
has modulus one and the compact unipotent
quotient has probability measure. Taking a
maximum proves \eqref{eq:series-nonzero}.
\end{proof}

\proofstep{A decay estimate and the choice of ranks}
The spectral and series arguments now prove the
hypotheses used in the pointwise calculation for
these particular operators. A smaller testing rank suffices
for weak automorphy, since the proof below needs only
$|V(g)|\ll e^{-X}$ on the indicated region.

\begin{theorem}[A converse with one line of growth]
\label{th:one-line-even}
Let $k$ be a number field of degree $d$ and $r\ge1$.
Take any even
\[
                       m>8dr(r^2+r+1).
\]
Choose real numbers $\omega,b,c$ such that
\begin{equation}\label{eq:wide-choices}
 b>3/2,\quad 0<c<\omega<\frac1{r^2+r+1},
 \qquad
          \frac{8d}{3m}(b+3/2)<\frac{\omega-c}{r}.
\end{equation}
Take $\theta=1+c/2$ and an integer $h_0\ge m+2$
satisfying \eqref{eq:poisson-order} with $\sigma=3/2$.
All these choices can be made before specifying
the following data.
\begin{enumerate}
\item Take a rational prime $\ell\ge256$ with all
places above it of residue size $\ell$ and trace
character of conductor zero.

Let $S$ be a finite
set of finite places containing these places,
two distinct further finite places
$u,u_0$, and every finite place where the trace
character has nonzero conductor. Fix a simple
character as above at $u_0$.

\item At each finite $v\notin S$ prescribe $r$
numbers $a_{i,v}$ of modulus one.
\end{enumerate}
For the fixed $\theta,h_0$ assume the stated
continuation and \eqref{eq:single-line}, with
one comparison constant uniform over all levels
and all unitary cuspidal representations of rank $m$ admitting
one simultaneous vector of
the smaller family, including all wall equations,
with $K_0(u,y)$ for some $0<|y|_u\le1$.
Then there is a unitary isobaric sum of rank $r$
over $k$ with the prescribed spherical roots
at every finite place off $S$.
\end{theorem}

We divide the proof into two steps. First,
\eqref{eq:wide-choices} is possible since as
$b\downarrow3/2$, $c\downarrow0$ and $\omega$
approaches its upper endpoint the inequality
becomes strict by the rank condition. The choice
of $h_0$ is possible by
Theorem~\ref{th:poisson-norm}. Write
\[
            R(X)=e^{-(1-\omega)X/r},\qquad
             t=\left\lceil\frac{8(b+3/2)X}{3\log\ell}\right\rceil .
\]
For every sufficiently large $X$ the interval
\[
 (1-\omega)X/r+\log C+dt\log\ell/m
                 < j\log q_u\le (1-c)X/r
\]
contains an integral multiple of $\log q_u$ by
\eqref{eq:wide-choices}, for any fixed $C\ge1$.
Take $y=\varpi_u^j$. The inequality of
Proposition~\ref{prop:series-repro} and the level
condition of Theorem~\ref{th:poisson-norm} both hold.

For $g$ thick at $R(X)$, $X=-\lambda(g)\ge0$,
we have $H(g)^{dr/2}\le e^{X/2}$ as before.
The proof of Proposition~\ref{prop:large-m-conditional},
using the first norm at $b$ in place of $2$ and
the fixed operator $\mathcal D$, now gives
\begin{equation}\label{eq:decay-line}
             |V(g)|\ll e^{X/2}
        (e^{bX}\ell^{-3t/8}+e^{-3X/2})\ll e^{-X}.
\end{equation}
The estimate extends over the bounded range of $X$
by \eqref{eq:series-crude}. This is uniform in
$g$, with the testing data fixed. For $m>768\,dr^3$ and
the corresponding hypothesis in \eqref{eq:poisson-order} with $\sigma=5/2$, the
sharper estimate of Corollary~\ref{cor:decay-second} applies with
\[ \omega=\delta/4,\qquad c=\delta/8,\qquad b=2,\qquad
 t=\lceil12X/\log\ell\rceil .\]

\subsection{From decay to spherical matching at every unmarked place}
\label{sec:even-limit}

\sectionopening{In this subsection, we combine the decay in
Section~\ref{sec:extra-coordinate} with the Hecke relations in
Proposition~\ref{prop:series-hecke} to recover the spherical eigenvalues
at each prescribed place. We then deduce Corollary~\ref{cor:triple-line}.}

We continue the proof of Theorem~\ref{th:one-line-even}.
Only the properties of $V$ established above enter
from now on. In particular the argument will retain
the local equation even at the auxiliary place at
which a limit is taken.

\proofstep{Hecke sums on the lower block}
Fix a finite $v\notin S$ and work locally there with
uniformizer $\varpi$ and residue size $q$, writing
all right actions on the $v$-coordinate.
Write $T_j$ for the rank-$r$ Hecke sum embedded
in the lower right block of rank $s=r+1$, with
$T_0=1$ and $T_s=0$. In particular $T_r$ is right
translation by $D_v=\diag(1,\varpi1_r)$.
For fixed lifts of residue classes put
\[
 \mathcal A=\sum_{b\in(\OO_v/\pp_v)^r}
             R\begin{pmatrix}\varpi&b\\0&1_r\end{pmatrix}.
\]
For right spherical functions we have
\begin{equation}\label{eq:graph-decomp}
                 H_{j+1}=T_{j+1}+q^{-j}\mathcal A T_j
                         \qquad(0\le j\le r).
\end{equation}
Indeed classify the residue subspaces of
codimension $j+1$ according to whether they contain
the first coordinate line.

Those containing it
give the first term. Otherwise projection onto
the last $r$ coordinates is injective and its image
has codimension $j$. The subspace is a graph of a
linear functional on that image. Each such functional
has $q^j$ extensions to the whole residue space,
exactly the multiplicity of the graph in the second
sum before division.

All the translations in $\mathcal A$ preserve the
condition $\|e_s^{\rm t}g_v\|_v\le1$. Thus for
$u_i=(\mathcal A^i V)(g)$ on this region, induction
in \eqref{eq:graph-decomp} gives
\begin{equation}\label{eq:backward-sum}
 q^{j(j-1)/2}(\mathcal A^i T_j V)(g)=
     \sum_{l=0}^j(-1)^l q^{(j-l)r/2} e_{j-l}(a_v)\,u_{i+l}.
\end{equation}
In the step to $j+1$ the eigenvalue of $H_{j+1}$
is multiplied by $q^{j(j+1)/2}$, giving the new
first term, and the rest is minus the preceding
sum starting at $i+1$. No commutation of $T_j$
with $\mathcal A$ is needed. Taking $j=s$ and
using $e_s=0$ gives the recurrence with polynomial
\[
                      Z\prod_{l=1}^r(Z-q^{r/2}a_{l,v}).
\]
The initial factor $Z$ matters. We will propagate
backwards only as far as $u_1$.

Choose constants
\begin{equation}\label{eq:choice-of-exponents}
 \frac{\omega}{1-\omega}<\rho<\alpha<\alpha'
                   <\frac1{r(r+1)},\qquad
       1<1+\tau_0<(1-\omega)(1+\rho).
\end{equation}
They exist by \eqref{eq:wide-choices}. For
$X=-\lambda(g)\ge0$ consider the following three
conditions at $v$.
\begin{enumerate}
\item $\|e_s^{\rm t}g_v\|_v\le1$.
\item Every nonzero rational covector has translated
height at least $e^{-(1+\tau_0)X/r}$.
\item Whenever $0\ne\xi\in k^s$ has
$h(\xi g)\le e^{-(1/r-\alpha)X}$,
the first coordinate of $\xi g_v$ vanishes.
\end{enumerate}
\begin{lemma}\label{lem:lower-error}
Under these conditions, for all sufficiently large
$X$ and $1\le j\le r$,
\begin{equation}\label{eq:lower-error}
       T_j V(g)=q^{j(s-j)/2}e_j(a_v)V(g)+O_v(e^{-3X/4}).
\end{equation}
The constants may depend on the fixed data and the
place but are independent of $g$.
\end{lemma}

\begin{proof}
Put $N_0=\lceil\rho X/\log q\rceil$. Consider
$i=N_0,\ldots,N_0+r-1$. Each of the $q^{ri}$
terms of $u_i$ multiplies $g_v$ on the right by
$\left(\begin{smallmatrix}\varpi^i&b\\0&1_r\end{smallmatrix}\right)$
with $b$ integral. This increases $X$ to
$X'=X+i\log q$. A covector with first coordinate zero
at $v$ is unchanged. Otherwise its height after
the multiplication is greater than
\[
              e^{-(1/r-\alpha)X-i\log q},
\]
by the entry bound $q^i$ for the inverse.
This last quantity is at least $e^{-X/r}$ for
large $X$ since $\alpha>\rho$. In both cases
the resulting height is at least
$e^{-(1+\tau_0)X/r}\ge e^{-(1-\omega)X'/r}$.
Apply \eqref{eq:decay-line}. The terminal bounds
are
\[
        |u_i|\ll q^{ri}e^{-X'}\ll_v
             e^{-(1-(r-1)\rho)X}\ll e^{-3X/4},
\]
since $(r-1)/(r(r+1))<1/4$.

For $i\ge1$ the vectors $(u_i,\ldots,u_{i+r-1})$
advance by the companion matrix with characteristic
polynomial $\prod_l(Z-q^{r/2}a_{l,v})$. Its inverse
has all eigenvalues of modulus $q^{-r/2}<1$, so
all its nonnegative powers are bounded. Indeed the
entries in Jordan form are bounded by a constant
times $(1+i)^{r-1}q^{-ir/2}$ in power $i$, also
for repeated roots. The terminal estimates therefore
hold for $u_1,\ldots,u_r$. Apply
\eqref{eq:backward-sum} with $i=0$ to conclude.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:one-line-even}]
We begin by choosing a point satisfying the height bounds in \eqref{eq:limit-start}.
For a column use the same product height as for
a covector. Put $z(g)=g^{-1}e_s$, with $e_s$ the last
column vector. Two elementary inequalities are
\begin{align}
 1&\le s^d h(\xi g) h(z(g)) &&(\xi_s\ne0),\label{eq:pair-height}\\
 h(z(g))&\le(r!)^d e^X\prod_{j=1}^r h(e_j^{\rm t}g).
                                          \label{eq:cofactor-height}
\end{align}
The first follows by pairing to the nonzero
rational scalar $\xi_s$ and using the product
formula. The second follows by expanding the
cofactors in positions $(s,j)$. In both, the numerical
loss occurs only at infinity.

For the fixed $v$ take arbitrarily large integers
$J$ in \eqref{eq:series-nonzero}. There is a point
\[
 g=n\diag_v(\varpi^J1_r,1),\quad
 X=rJ\log q,\qquad |V(g)|\ge c_1 e^{-X/2}.
\]
Its last covector is $e_s^{\rm t}$, and every nonzero
rational covector has translated height at least
$e^{-X/r}$. Indeed the first nonzero coordinate
is unchanged by the upper unipotent, so use the
product formula for that coordinate.

We claim that, for all sufficiently large $J$,
the rational covectors of translated height at most
$e^{-(1/r-\alpha')X}$ span dimension at least $r$.
Otherwise, after multiplying $g_v$ on the right by
$\kappa\in\GL_s(\OO_v)$, all these covectors have
their first two coordinates zero at $v$. To see
this, their common annihilator over $k_v$ has
dimension at least two. Its intersection with
$\OO_v^s$ is saturated and a basis of the intersection
extends to an integral basis. Take its first two
columns for $\kappa$.

Write $p=g\kappa$, with local operators here and
below embedded at $v$, and let $w$ exchange the
first two coordinates. Both $p$ and $p D_v w$
satisfy the three hypotheses of
Lemma~\ref{lem:lower-error} for large $X$. For
$p$ this is immediate. For the latter point the
last covector remains integral, all heights decrease
by at most a factor $q$, and $X$ increases by
$r\log q$. This gives the required lower bound
since $\tau_0>0$. A covector short enough for the
third condition at the latter point had height
at most $q e^{-(1/r-\alpha)X}$ at $p$, hence
was among the selected covectors since $\alpha'>\alpha$.
Its new first coordinate is still zero.

Put $\gamma_v=q^{r/2}e_r(a_v)$, so
$|\gamma_v|=q^{r/2}$. The two applications of
\eqref{eq:lower-error} with $j=r$ and right
spherical invariance give
\[
                 V(pD_vwD_v)=\gamma_v^2 V(g)
                                     +O_v(e^{-3X/4}).
\]
But $D_v w D_v$ is $\varpi$ times an integral
matrix. At every point whose last covector at $v$
is in $\pp_v^s$ the value of $V$ is zero. Indeed
divide the matrix by $\varpi$ there and apply
\eqref{eq:add-one-hecke} for $H_s$ with $e_s=0$.
This contradicts the lower bound at $g$, proving
the claim, also for $r=1$.

Take $r$ independent covectors as in this claim, and
let $A$ be their $r$ by $s$ rational matrix.
The first $r$ columns of $A$ are independent.
In fact let $I$ be the column pivots obtained
by taking each successive independent column
from the left. The minor on $I$ of $An$ equals
the nonzero rational minor of $A$ since only
earlier columns have been added. If the pivot
set included the last index, the product of
the absolute values of this minor after the
diagonal scaling would be $q^{-(r-1)J}$. On
the other hand this product is at most
\[
               (r!)^d e^{-(1-r\alpha')X}
\]
by the height bounds. This is impossible for
large $J$, as $r\alpha'<1/r$.

Consequently $\left(\begin{smallmatrix}A\\e_s^{\rm t}\end{smallmatrix}\right)$
belongs to the rational mirabolic.
Multiply $g$ by it on the left. This preserves
$V$, the determinant norm, the family of bounds for rational covectors,
and $e_s^{\rm t}g$. By
\eqref{eq:cofactor-height} the new inverse
column has height at most $(r!)^d e^{r\alpha'X}$.
Finally rotate on the right at $v$ by an integral
invertible matrix making the first column a
multiple of $e_s$. One takes the inverse last
column rescaled to be primitive and extends
it to an integral basis.

This preserves the covector
and column heights and the value of $V$.
Write $g_0$ for the result and $X_0=X$. We have
\begin{equation}\label{eq:limit-start}
 \begin{gathered}
 |V(g_0)|\ge c_1e^{-X_0/2},\qquad
 h(z(g_0))\le(r!)^d e^{r\alpha'X_0},\\
 h(\xi g_0)\ge e^{-X_0/r}\quad(0\ne\xi\in k^s).
 \end{gathered}
\end{equation}
The last covector is integral at every finite place.
The starting $X_0$ may be taken arbitrarily large.

\proofstep{A locally uniform limit}
For $p$ of rank $s$ with first column at $v$ on
the last axis, put $p_i=pD_v^i$ and
$X_i=-\lambda(p_i)=-\lambda(p)+ri\log q$.
Then
\begin{equation}\label{eq:axis}
 h(z(p_i))=h(z(p)),\qquad
                 h(\xi p_i)\ge q^{-i}h(\xi p).
\end{equation}
Indeed the first coordinate axis contains the
inverse last column at $v$, and $D_v^{-i}$ fixes
this axis pointwise. The second assertion is the
norm bound on $D_v^{-i}$. By \eqref{eq:pair-height},
if
\begin{equation}\label{eq:axis-test}
 s^d e^{-(1/r-\alpha)X_i} h(z(p_i))<1 ,
\end{equation}
then every covector subject to the third condition of
Lemma~\ref{lem:lower-error} has $\xi_s=0$ and
therefore first coordinate zero after translation
at $v$. In particular for $p=g_0$ this holds for
all $i\ge0$ if $X_0$ is large, since
$r\alpha'<1/r-\alpha$. The other two conditions
hold by \eqref{eq:limit-start} and \eqref{eq:axis}.

For $x\in\GL_r(\A)$ put $p=\diag(x,1)g_0$. Then
\[ e_s^{\rm t}p=e_s^{\rm t}g_0,\qquad z(p)=z(g_0), \]
and the first column at $v$ still belongs to the required axis.
For these points all three conditions hold for
\[
                i\ge C(1+\log\mathcal B(x))
\]
with a constant independent of $x$, and so does
any fixed lower bound on $X_i$, by increasing $C$.
Here $\mathcal B$ is the product height using
the maximum of one and the entry norms of $x$
and $x^{-1}$, with weights $d_v$ at infinity.

For clarity, the entry bounds on $p^{-1}$ and
the product formula for a nonzero coordinate
of $\xi$ give $h(\xi p)\gg\mathcal B(x)^{-1}$,
using the established covector height.
Similarly $|\lambda(p)|\ll1+\log\mathcal B(x)$
by the determinant expansion for $p,p^{-1}$.
The second condition follows by comparing
\[
   q^{-i}\mathcal B(x)^{-1}\quad\text{and}\quad
   q^{-i(1+\tau_0)}e^{(1+\tau_0)\lambda(p)/r}
\]
using $\tau_0>0$. The last covector remains integral,
and \eqref{eq:axis-test} holds by the bound on
$\lambda(p)$.

Define
\[
      F_i(x)=\gamma_v^{-i}V(\diag(x,1)g_0D_v^i).
\]
For the stated $i$, \eqref{eq:lower-error} gives
\[
 |F_{i+1}(x)-F_i(x)|\ll
       |\gamma_v|^{-i-1} e^{3\lambda(p)/4}q^{-3ri/4}.
\]
This is summable locally uniformly, because
$\mathcal B$ is locally bounded. Hence
$\Phi_0=\lim_i F_i$ is continuous. It has moderate
growth, meaning a bound by a fixed power of
$\mathcal B$ times a constant. Indeed the tail
beginning at the ceiling of the displayed threshold
is bounded by a power of $\mathcal B$, and
\eqref{eq:series-crude} at that index gives the
same conclusion for the first term.

Since $V$
is left invariant by the rational mirabolic,
$\Phi_0$ is left $\GL_r(k)$-invariant. At $x=1$
the increment estimate holds starting at $i=0$,
with constant independent of the choice of the
large starting point. Thus
\[
             |\Phi_0(1)-V(g_0)|\ll_v e^{-3X_0/4}.
\]
Choose $X_0$ sufficiently large once and for all.
Then $\Phi_0(1)\ne0$ by \eqref{eq:limit-start}.

\proofstep{Keeping all the good places}
It is essential here that the top Hecke sum in
rank $s$ has eigenvalue zero on the indicated
region. At every finite $w\notin S$ choose
$\kappa_w\in\GL_s(\OO_w)$ such that
\[
 (g_0)_w\kappa_w=
     \begin{pmatrix}0&B_w\\\upsilon_w&b_w\end{pmatrix}
\]
by the same primitive column argument. Use
$\kappa_v=1$. Here $\upsilon_w\ne0$, $B_w$ is invertible,
and $\upsilon_w,b_w$ are integral since the last covector
is integral. Almost everywhere one may take
$\kappa_w=(g_0)_w^{-1}P$ for
$P=\left(\begin{smallmatrix}0&1_r\\1&0\end{smallmatrix}\right)$,
so $B_w=1_r$ there.

In fact $\upsilon_w$ is always a unit. If $\upsilon_v$ in
this display were a nonunit, the last covector at
$v$ of $g_0D_v^i$ would lie in $\pp_v^s$ for
every $i\ge1$, forcing $\Phi_0(1)=0$. For a
fixed $w\ne v$ apply \eqref{eq:lower-error}
at $w$ to $g_0D_v^i\kappa_w$ as $i\to\infty$.
Indeed the integral rotation preserves covector and
inverse column heights, so \eqref{eq:axis-test}
still holds at these points. Their first column
at $w$ is on the last axis and their last covector is
integral.

Thus the same three conditions hold
at $w$, with $X_i$ tending to infinity. If
$\upsilon_w$ is a nonunit, the value after the lower
block scalar $D_w$ is zero by the same vanishing criterion
on the last covector. Since the corresponding lower eigenvalue
is nonzero, \eqref{eq:lower-error} gives
$|V(g_0D_v^i)|\ll_w e^{-3X_i/4}$. This again
contradicts the limit. No uniform threshold in
$w$ is needed.

Now the matrices
\[
 U_w=\begin{pmatrix}\upsilon_w^{-1}&-\upsilon_w^{-1}b_w\\0&1_r\end{pmatrix}
\]
are integral invertible and give
$(g_0)_w\kappa_w U_w=\diag(B_w,1)P$. At $v$,
$D_v^{-i}U_v D_v^i$ is still integral invertible.
Hence we may perform these right rotations even
inside the sequence defining $\Phi_0$, by right
spherical invariance. Let $B$ have components
$B_w$ at these places and identity elsewhere.
Write
\[
      p_i(x)=\diag(x B^{-1},1)g_0
                  \left(\prod_{w\notin S}\kappa_w U_w\right)D_v^i.
\]
The product denotes the compact adelic element
with these components. Invariance under the
product follows from continuity and density of
finite products. We have
$\Phi_0(x B^{-1})=\lim_i\gamma_v^{-i}V(p_i(x))$.

At every $w\notin S$ and for $y\in\GL_r(k_w)$
we have
\[
                   p_i(xy)=p_i(x)\diag_w(1,y),
\]
since $P\diag(1,y)=\diag(y,1)P$ and $D_v^i$
commutes with the lower block. The limit is
therefore right spherical in $x$ at $w$. For
each fixed $x,w$ the three conditions of
Lemma~\ref{lem:lower-error} hold for $p_i(x)$
for all sufficiently large $i$. Indeed the
previous height estimates for $xB^{-1}$ are
unchanged by the indicated integral right
rotations, and at $w$ the first column lies
on the last axis while the last covector is integral.

Apply the lemma and pass to the limit in each
finite Hecke sum. Multiplication by
$|\det x|_\A^{1/2}$ contributes $q_w^{-j/2}$
in the $j$-th equation. We have thus obtained
a nonzero continuous left rationally invariant
function of moderate growth
\[
                       \Psi(x)=|\det x|_\A^{1/2}\Phi_0(x B^{-1})
\]
with the rank-$r$ Hecke equations
\begin{equation}\label{eq:final-hecke}
       H^{(r)}_{j,w}\Psi
          =q_w^{j(r-j)/2}e_j(a_{1,w},\ldots,a_{r,w})\Psi
          \quad(0\le j\le r,\ w\notin S).
\end{equation}

\proofstep{Extracting the unitary cuspidal summands}
For completeness we show how to pass from
\eqref{eq:final-hecke} to the conclusion without
losing a finite place, even if $\Psi$ is not itself
square integrable. Smooth by a compactly supported
smooth right convolution at infinity and in $S$
preserving one nonzero value, and retain the name
$\Psi$. This is possible by continuity. The equations
off $S$ persist and all infinite derivatives have
the same growth exponent, since differentiation
can be put on the kernel.

Choose a standard parabolic $P_1=M U_1$ with
$M=\prod_{i=1}^l\GL_{m_i}$ with the most blocks
such that the constant term $\Psi_{P_1}$ is
nonzero, allowing the whole group. Write $M^1$
for the group where each block determinant has
norm one. For every $g$ the function
$y\mapsto\Psi_{P_1}(yg)$ on $M(k)\backslash M^1$
is cuspidal in each block by further integration.
It is square integrable and continuous in $g$ in
the Hilbert norm. The detailed proof in the
cuspidal coefficient part of
Proposition~\ref{prop:semiloc} below applies
verbatim to this single function. It uses only
the common growth exponent of the derivatives,
finite level, reduction theory and vanishing of
the refined constant terms. In particular no
infinitesimal character hypothesis on $\Psi$
is needed.

By \cite[(4.28), p.~25]{GZ}, project onto a Hilbert
summand $\sigma=\bigotimes_i\sigma_i$ of unitary
cuspidal representations giving a nonzero function $H(g)$ with values
in its Hilbert space. Extend each constituent
trivially across its blockwise positive split center.
We have
\[
 H(u y g)=\sigma(y)H(g)\qquad(u\in U_1(\A),\ y\in M^1).
\]
The operations preserve right invariance under the maximal compact subgroups and all
right Hecke equations off $S$. Write $a(t)$ for
the blockwise positive split scalar with logarithms
of determinant norms $t_i$, $t\in\R^l$, and
$L(t)H(g)=H(a(t)g)$. This action preserves the
covariance and all the equations.

Fix $w\notin S$ and put $q=q_w$. By Iwasawa
decomposition there is a point with $g_w=1$
at which $H$ is nonzero. More explicitly, a local
compact factor on the right leaves it unchanged,
a unipotent factor on the left drops out and a
Levi factor on the left can be written as a
norm-one element times $a(t)$. Move $a(t)$
to the other coordinates and use invertibility
of the action of the norm-one element.

At such a
point $H(g)$ is fixed by $M(\OO_w)$, so all block
components are spherical. Write $\beta_{i,b}$,
$1\le b\le m_i$, for their spherical roots.
The block Hecke sums act by their usual scalars on
the entire $M(\OO_w)$-fixed Hilbert space. Indeed
this follows on the dense finite vectors by
\eqref{eq:sat} and factorization, hence on the
fixed space by projecting those vectors onto
compact invariants and using continuity.

Put
\[
 d_i=\sum_{h>i}m_h-\sum_{h<i}m_h,\qquad
 Z_i=q^{d_i/2}L(-(\log q)e_i).
\]
The equations in \eqref{eq:final-hecke} imply the
identity of polynomials in a formal variable $Y$
acting on $H$,
\begin{equation}\label{eq:block-poly}
 \prod_{i,b}(Y-\beta_{i,b}Z_i)\,H
                       =\prod_{j=1}^r(Y-a_{j,w})\,H .
\end{equation}
Here is an explicit verification at points with
$g_w=1$. Filter the residue subspace defining a
Hecke coset by the first $i$ blocks. Prescribe
the resulting graded subspaces of codimensions
$j_i$ in the respective blocks, $\sum_i j_i=j$.
The $i$-th subspace of dimension $m_i-j_i$ can
be lifted as the graph of any linear map to the
earlier blocks modulo the already chosen subspace.

This gives $q^{\sum_{h<i}j_h(m_i-j_i)}$ choices
over all steps. Lift by block upper triangular
matrices, using the graded lattices on the diagonal
and lifts of the graphs above it. The upper
unipotent drops out and the diagonal acts by
$\sigma$ and the translation
$L(-(\log q)\sum_i j_i e_i)$. After summing over
graded subspaces and normalizing the ambient
Hecke sum, the residual power of $q$ is
\[
 \sum_{h<i} j_h(m_i-j_i)
   +\frac12\sum_i j_i(m_i-j_i)-\frac12 j(r-j)
                      =\frac12\sum_i d_i j_i .
\]
Here and in the count the first sum runs over
all ordered pairs $h<i$.

Thus the normalized sum
has the elementary symmetric coefficient of the
left side of \eqref{eq:block-poly}. The right
side follows from \eqref{eq:final-hecke}. The
difference of the polynomial coefficients has
the same covariance and compact invariance as
$H$, so the identity holds everywhere by Iwasawa
decomposition.

Use one fixed $w\notin S$ in this calculation.
Since the operators commute, substitution of
$Y=\beta_{i,1}Z_i$ annihilates the left side
for each $i$. The resulting polynomial for $Z_i$
has nonzero constant term. Thus translation of
$H$ by $(\log q)\Z^l$ spans a finite-dimensional
space, using the relations for both positive
and negative powers. On it take a nonzero common
eigenvector $H'$ of the commuting lattice
translations. Extend its character to $e^{\nu\cdot t}$
on $\R^l$ by choosing logarithms. The continuous
function $e^{-\nu\cdot t}L(t)H'$ is periodic
in $t$.

Some Fourier coefficient $H''$ is nonzero
by scalar Fourier uniqueness, applied after
evaluation at a point and pairing with a Hilbert
vector. Integrate over a compact period box.
The coefficient has $L(t)$-character $e^{z\cdot t}$
where $z$ is $\nu$ plus the imaginary frequency.
These operations preserve \eqref{eq:block-poly}
at \emph{every} good place, including the place
used for the lattice, since the underlying
translations commute.

Consequently the lists
\[
       \{\beta_{i,b}q_w^{-u_i}\}_{i,b}
             =\{a_{j,w}\}_{1\le j\le r},
                 \qquad u_i=z_i-d_i/2,
\]
agree with multiplicity at every $w\notin S$,
using the spherical roots of the respective blocks
there. At even one such place, each block has
$\prod_b|\beta_{i,b}|=1$ by its unitary central
character. Hence $\Rea u_i=0$ since every
prescribed number has modulus one. The unitary
cuspidal representations $\sigma_i|\det|^{u_i}$ give the required
isobaric sum.
\end{proof}

\begin{corollary}\label{cor:one-line-equivalent}
For the fixed choices of
Theorem~\ref{th:one-line-even} the following
statements are equivalent.
\begin{enumerate}
\item The prescribed spherical system off $S$ is
realized there by a unitary isobaric sum.
\item The continuation and one-line hypothesis of
that theorem hold with the ordinary standard
function $L_f(w,\tau)$.
\item The same conditions hold when, separately
for each test, one can choose a meromorphic
comparison function of the form
\[
             L_{\rm aux}(w)= L^S(w,\tau)
                      \prod_{v\in S}P_v(q_v^{-w})^{-1},
                \qquad P_v(0)=1,
\]
holomorphic on $\Rea w<-m/2$, with arbitrary
polynomials $P_v$.
\end{enumerate}
In item 3 the comparison constant still precedes
the choice of the test and of its polynomials.

One may specify the standard off-$S$ polynomials in
$L_f$ and $L_{\rm aux}$ by requiring that multiplication by the
polynomial normalize the spherical integral
\eqref{eq:elementary-spherical} with $b=1$ to
the identity near $q_v^{-w}=0$ on a nonzero
spherical vector.
\end{corollary}
\begin{proof}
The last normalization forces the usual polynomial
by \eqref{eq:elementary-spherical} and polynomial
uniqueness. For $1\Rightarrow2$ apply the calculation
at the end of Section~\ref{sec:uniform-edge} with
$m_\ast=m$. The infinite shifts have real parts
greater than $-1$ and the dual products are
uniformly bounded above and below on
$\Rea w\ge 5/2$.

Thus the proof of
\eqref{eq:side-size} applies at every $h_0\ge m+2$.
The height bound with exponent $r$ gives
\eqref{eq:single-line} using $\Rea w'=\Rea w$
and moving the imaginary coordinate by at most
one. These estimates use the conductor inequality
for the necessary direction. The sufficient
direction in Theorem~\ref{th:one-line-even}
did not need it. Item 2 implies item 3 with
the ordinary polynomials by the standard global
functional equation and entireness in rank
$m>1$ \cite[Thm.~2.1, pp.~9--11]{Cog}.

For $3\Rightarrow1$ observe that $L^S(w,\tau)$
has zeros on $\Rea w<-m/2$ at only finitely
many distinct imaginary coordinates, for each
fixed $\tau$. Indeed the ordinary standard product
at $1-w$ for the dual converges absolutely and
is nonzero, the numerator gamma factors in
\eqref{eq:side-gamma} are regular and nonzero,
and the denominator poles have imaginary
coordinates $-\Im a_j$. The omitted polynomials
cannot introduce further zeros there by the
standard reciprocal-root bound used in
Lemma~\ref{lem:shift-absorption}.

An inverse
root $\beta\ne0$ of any $P_v$ of modulus less
than $q_v^{-m/2}$ would require zeros of $L^S$
at every solution of $q_v^w=\beta$. These have
infinitely many distinct imaginary coordinates
in that half-plane, a contradiction. Here we
used holomorphy of $L_{\rm aux}$ and the fact
that all modifications are inverse polynomials.
It follows at every allowed $w'$ that
\[
 |1-\beta q_v^{-w'}|\ge q_v^{h_0-(m+1)/2}-1\ge1.
\]
Thus $|L_{\rm aux}(w')|\le |L^S(w',\tau)|$ with
no loss even if the degrees vary. The version with
$L^S$ of Theorem~\ref{th:one-line-even} applies.
In particular it is enough to have one compatible
choice of polynomials per test on the chosen line.
No identification of the factors at $S$ is needed.
\end{proof}

Suppose instead that for each candidate one has
the continuation and estimate for every $\theta>1$
and all sufficiently large integers $h_0$ depending
on $\theta$, with a constant for each such line
before the tests are varied. Fix $m,b,c,\omega$
and $\theta$ as above. Now choose any $h_0$ beyond
both the numerical and the analytic thresholds.
The latter can depend on the candidate data.
The rank and the numerical threshold do not.
The argument works also when the comparison
products are supplied for each nonzero vector
in the test class. One uses a vector satisfying
all the stipulated local conditions and keeps
one resulting choice on the whole line.

The result characterizes automorphy for these
unit-modulus data. It leaves the uniform estimate
\eqref{eq:single-line} to be proved in each proposed
application. Assertions about individual zeros
of test functions alone would not give this
uniform comparison for their twisted products.
The restricted unitary converse uses its own
ramified generic lists and prescribed family.

\proofstep{Roots bounded by powers of the residue size}
The single line can also detect a prescribed
system before one knows temperedness. This
version will apply to the tensor of two unitary
cuspidal representations. We allow real shifts in the conclusion
and say explicitly when they disappear.

\begin{theorem}\label{th:power-one-line}
Keep the number field, degree $d$ and rank $r$
of Theorem~\ref{th:one-line-even}. Fix real
numbers $A,D$ such that
\[
                   0\le D\le A\le D+r/2.
\]
Take any even
\[
          m>\frac83(3+A+D)dr(r^2+r+1).
\]
In \eqref{eq:wide-choices} take instead
\[
 b>3/2+A,\quad 0<c<\omega<\frac1{r^2+r+1},
 \qquad
       \frac{8d}{3m}(b+3/2+D)<\frac{\omega-c}{r}.
\]
Keep $\theta=1+c/2$ and require
\eqref{eq:poisson-order} with $\sigma=3/2+D$,
$h_0\ge m+2$ integral and
$(\theta-1)h_0+1/2\ge A$.
Make these choices before choosing the finite
data in item~1 of Theorem~\ref{th:one-line-even}.

In place of its item~2 require at every $v\notin S$
\begin{equation}\label{eq:bounded-target}
     q_v^{-A}\le |a_{i,v}|\le q_v^A,\qquad
                 \left|\prod_{i=1}^r a_{i,v}\right|
                                      \ge q_v^{-rD}.
\end{equation}
Then the three conditions of
Corollary~\ref{cor:one-line-equivalent} remain
equivalent with condition~1 replaced by realization
at every $v\notin S$ by an isobaric sum
\[
                      P=\boxplus_j\pi_j|\det|^{z_j}
\]
of unitary cuspidal representations $\pi_j$ with real shifts $z_j$.
The numerator in the test always uses the
\emph{conjugates} of the proposed roots.
Every realization satisfies $|z_j|\le A$,
and if all the proposed roots have modulus one
at even one place off $S$ then every $z_j=0$.
\end{theorem}

\begin{proof}
The strict numerical inequalities are possible
by letting $b$ decrease to $3/2+A$, $\omega$
increase to its upper endpoint and $c$ decrease
to zero. Fix them and then increase $h_0$.
We give all changes in the proof of sufficiency.
The comparison-polynomial argument of
Corollary~\ref{cor:one-line-equivalent} uses only
the actual standard function of the testing cuspidal representation.
It therefore suffices to allow $L^S$ on the
right of \eqref{eq:single-line}.

In each kernel $B_i$ replace $m+1$ by
$m+1+A$ in its determinant power. The initial
line is now
\[
                         w_0=(m+3)/2+A.
\]
In \eqref{eq:elementary-spherical} the geometric
summations with parameter $\overline{a_{i,v}}$
still apply. The ratio for the absolute kernel
mass is at most
$q_v^{A+(m-1)/2-\Rea w}$, hence at most $q_v^{-2}$
at $w_0$. The transformed Euler product is
uniformly absolutely bounded on
$\Rea w\ge\min(b,w_0)$ since a test root has
modulus at most $q_v^{1/2}$.

The archimedean transform and
Lemma~\ref{lem:shift-absorption} have not changed.
Thus \eqref{eq:single-contour} on this new initial
line gives
\[
 \begin{split}
 \|K_X\|&\ll e^{(b-w_0)X},\\
 \|K_XP_{\rm wall}\|
    &\ll e^{-(h_0+(m+2)/2+A)X}
          |y|_u^{-r(\theta h_0+(m-1)/2)}
       \le e^{-(w_0+3/2+D)X}
 \end{split}
\]
up to fixed constants, where $P_{\rm wall}$ is
the joint projection previously denoted by $P$.
The last comparison uses
$|y|_u^r\ge e^{-(1-c)X}$ and
\eqref{eq:poisson-order}.

Use the power $r/2-(m+1+A)$ in
\eqref{eq:rank-plus-one} and in its local
normalization $w_v$. All support and continuity
arguments there use only the same compact
supports on determinant bands and the absolute
kernel masses just verified. The crude bound is
now $|V(g)|\ll|\det g|_\A^{r/2-(m+1+A)}$.
Proposition~\ref{prop:series-repro} gives
$c_t e^{-(m+1+A-r/2)X}V(g)$, as its proof
uses just cutoff removal on that band.
The coefficient of $|\lambda|$ in the exponent
of \eqref{eq:spherical-cut} is now $-(m+1+A)$
by interlacing, and the change cancels in $w_v$.
In particular the Hecke equations are unchanged.

In \eqref{eq:full-coeff} the same power as in
the series is used. The coefficient at the
identity remains nonzero by the identical
support argument. At the point used in
\eqref{eq:series-nonzero} its absolute value is
\[
                c_1q_v^{-rj/2}
                         \left|\prod_l a_{l,v}\right|^j
                \ge c_1 e^{-(1/2+D)X},
                       \qquad X=rj\log q_v .
\]
Before applying the two norm bounds the
pointwise estimate has exponent
$m+1+A-r/2-(m-s)/2=w_0$, with $s=r+1$.
Take
\[
             t=\left\lceil
            \frac{8(b+3/2+D)X}{3\log\ell}\right\rceil .
\]
The strict inequality for $m,b,\omega,c$ gives
the same level interval as before. On the thick
region $H(g)^{dr/2}\le e^{X/2}$, so
\[
 |V(g)|\ll e^{X/2}\big(e^{bX}\ell^{-3t/8}
                       +e^{-(3/2+D)X}\big)
                 \ll e^{-(1+D)X}.
\]

We check the recurrence with this strength of
decay. At a fixed good place the terminal values
in Lemma~\ref{lem:lower-error} satisfy
\[
         |u_i|\ll q^{ri}e^{-(1+D)(X+i\log q)}
          =e^{-(1+D)X}q^{(r-1-D)i}
              \quad (N_0\le i<N_0+r).
\]
The spectral radius of the inverse companion
on the nonzero roots is at most $q^{A-r/2}\le q^D$.
Its $j$-th power is bounded in norm by
$O_v((1+j)^{r-1}q^{Dj})$ by Jordan form.
Propagation from that terminal vector to the
one beginning at $u_1$ therefore gives a bound
\[
  O_v\big((1+X)^{r-1}
       e^{-(1+D-(r-1)\rho)X}\big)
                   = O_v(e^{-(3/4+D)X})
\]
since $(r-1)\rho<1/4$. The loss from inverse
powers has been absorbed even when some roots
of the companion have modulus less than one.
Consequently \eqref{eq:lower-error} has error
$O_v(e^{-(3/4+D)X})$.

In the two successive scalar equations at the
starting point this error is smaller than the
lower bound by an exponential factor, and
$\gamma_v=q^{r/2}\prod_l a_{l,v}$ is fixed and
nonzero. This proves the same assertion about
the dimension of the short covectors. The inverse
column estimates are independent of the roots.
For the subsequent limit we have
\[
          |\gamma_v|^{-i}\le q^{r(D-1/2)i},
 \qquad
 |\gamma_v|^{-i}e^{-(3/4+D)X_i}
       \le e^{(3/4+D)\lambda(p)}q^{-5ri/4}.
\]
Thus the differences are still locally uniformly
summable, the initial term at an index
$O(1+\log\mathcal B(x))$ still has moderate
growth by the new crude bound, and the tail
at the identity is $O_v(e^{-(3/4+D)X_0})$.

It cannot cancel the initial value for large
$X_0$. The same displayed estimate deals with
the error at a second fixed good place as
$i\to\infty$, including the argument excluding
a nonunit pivot. We obtain \eqref{eq:final-hecke}
at all the required places. The constant term
and simultaneous extraction up to the multiset
equality at the end of the preceding proof
use no bound on the proposed roots. Absorb the
imaginary parts of the shifts by unitary twists.
The product of the absolute values within a
block of rank $r_j$ at each good place is then
$q_v^{-r_jz_j}$ by the unitary central character
of $\pi_j$. This proves the assertions about
the shifts.

For necessity use
\[
 D_j(w)=L_f(w,\pi_j^\vee\times\tau),\qquad
                   F_\tau(w)=\prod_j D_j^S(w+z_j),
\]
where $D_j^S$ denotes deletion of the places of
$S$. The sign is positive because conjugation
retains a real shift. This identity holds first
by the Euler products, hence supplies the
continuation. There are no poles because $m>r_j$.
Real translation and deletion of finitely many
factors preserve finite order on strips. By the
unitary calculation at the end of
Section~\ref{sec:uniform-edge}, applied to
each block, including the local conductor
inequality of Lemma~\ref{lem:local-uniform-cond},
\[
             \mathcal H_{D_j}(t)\ll
                    \mathcal H_{L_\tau}(t)^{r_j},
                  \qquad L_\tau(w)=L_f(w,\tau).
\]
This calculation for a fixed unitary cuspidal representation uses
only unitarity and the local segment bounds.

The restriction to modulus-one spherical roots
in the illustration there served to identify
the proposed Euler product. Here the block
identity above gives the identification directly.
Apply \eqref{eq:side-size} to the unshifted
unitary functions at $h_0-z_j$. These numbers
lie in $[h_0-A,h_0+A]$, with $h_0-A>2$ by
the choice of $m$. At a removed place the
deleting polynomial on this line is bounded by
$(1+q_v^{h_0+1/2-z_j})^{mr_j}$ by the same
unitary segment bound. We obtain uniformly
\[
 |F_\tau(1/2-h_0+\ii t)|
    \ll\mathcal H_{L_\tau}(t)^{rh_0-\sum_j r_jz_j}.
\]
Put $\eta=\max(0,-\sum_j r_jz_j/r)\le A$.

Move the imaginary coordinate by at most one
as in Proposition~\ref{prop:nearby-line} and
use its lower bound at $\Rea w'=1/2-h_0-\eta$.
This real part is allowed by the hypothesis
on $h_0$. Since $\mathcal H_{L_\tau}(t)\ge1$,
we obtain \eqref{eq:single-line}. If the absolute
value of the product of the proposed roots is
one at one good place, then $\sum_j r_j z_j=0$
and no real movement is necessary.
\end{proof}

\proofstep{The precise triple product needed for a weak tensor}
The following equivalence requires neither a
tensor product theorem for arbitrary cuspidal representations nor
a correspondence for their ramified components.

\begin{corollary}\label{cor:triple-line}
Let $X,Z$ be nonempty unitary isobaric sums
of fixed ranks over a number field $k$, with
$d=[k:\Q]$ and $r=r(X)r(Z)$. Fix any even
\[
                      m>8dr(r^2+r+1).
\]
Use the numerical choices of
Theorem~\ref{th:one-line-even}, in particular
$b>3/2$ as in \eqref{eq:wide-choices}. Choose
$\ell,u_0,u$ and the simple character as in
Theorem~\ref{th:one-line-even}. The prime may
be taken completely split in a normal closure
of $k$ by Chebotarev \cite[Thm.~8.31]{Milne},
avoiding $2$ and the finitely many ramified
primes and increasing it past the stated bound.
All these choices may precede $X,Z$.

Fix an allowed $S$ containing the nonspherical
places of both sums. For each testing cuspidal representation
$\Omega$ in the smaller family of rank $m$ put
\begin{equation}\label{eq:triple-test}
 \mathcal F_\Omega(w)=
 \prod_{v\notin S}
 \prod_{\substack{a\in s_v(X),\ b\in s_v(Z)\\
                         \beta\in s_v(\Omega)}}
                  (1-a^{-1}b^{-1}\beta q_v^{-w})^{-1}.
\end{equation}
Then there is an isobaric weak tensor spherical
with the product roots at every $v\notin S$
if and only if each \eqref{eq:triple-test}
continues to an entire function of finite order on
strips and
\begin{equation}\label{eq:triple-line}
 \left|\mathcal F_\Omega(1/2-h_0+\ii t)\right|
        \le C\left|L_f(1/2-h_0+\ii t',\Omega)\right|^r,
                 \qquad |t'-t|\le1
\end{equation}
for a single $C$ before all levels, $\Omega$ and
$t$, with $t'$ chosen last. Thus for existence
of a weak tensor it suffices and is necessary
that this assertion hold for \emph{some} such $S$.
\end{corollary}

\begin{proof}
Each given root has absolute value strictly
between $q_v^{-1/2}$ and $q_v^{1/2}$ by the
generic unitary bounds. Each sum is invariant
under conjugate inversion at spherical places
since its complex conjugate is its contragredient.
Thus the prescribed products $ab$ satisfy
\eqref{eq:bounded-target} with $D=0$,
$A=1$ if $r\ge2$ and $A=0$ otherwise.
Their total product has absolute value one by
the two central characters. In rank one both
characters are unitary. Their conjugated product multiset is
the inverse multiset appearing in
\eqref{eq:triple-test}. The product converges absolutely
factor by factor for $\Rea w>5/2$.

The improvement of the rank bound here uses
absolute convergence after grouping at each place.
Write $p_j(Y_v)=\sum_{\alpha\in s_v(Y)}\alpha^j$.
For either $Y=X$ or $Y=Z$ and every $\epsilon>0$,
\[
 \sum_{v\notin S}\sum_{j\ge1}
       \frac{|p_j(Y_v)|^2}{j q_v^{j(1+\epsilon)}}<\infty .
\]
Indeed on a finite set of good places the sum
is the real logarithm of the local products for
$Y\times Y^\vee$ at $1+\epsilon$. The expansion
is valid at each place by the strict unitary
root bounds. The partial products converge to a
finite nonzero value by Jacquet--Shalika
\cite[\S3.2, pp.~794--795]{JS}, applied to the
constituents as in Section~\ref{sec:strong}.

Here the infinite places are omitted as well.
Finitely many additional good factors may be
restored by the same strict root bounds.
All terms displayed are nonnegative.
Cauchy--Schwarz now gives the same convergence
with numerator $|p_j(X_v)p_j(Z_v)|$.
Since $|p_j(\Omega_v)|\le m q_v^{j/2}$, the
logarithmic expansion
\[
 \sum_{v\notin S}\sum_{j\ge1}
    \frac{\overline{p_j(X_v)p_j(Z_v)}\,p_j(\Omega_v)}
                              {j q_v^{jw}}
\]
therefore converges absolutely and uniformly for
$\Rea w\ge b$ for any $b>3/2$, even uniformly
in the tests. Exponentiation agrees with
\eqref{eq:triple-test} on the initial half-plane
and gives a uniform bound on this larger region.

Keep the kernel power $m+1+A$ and initial line
$(m+3)/2+A$ in the preceding proof. Their absolute
integrability is unaffected. The only use there
of $b>3/2+A$ is to bound the transformed product
on the strip between $b$ and the initial line.
The logarithmic estimate just proved gives this
for $b>3/2$ instead. Thus $D=0$ gives precisely
\eqref{eq:wide-choices} and the level interval
of Theorem~\ref{th:one-line-even}. The sufficient
direction follows without any real movement of
$w'$. Conversely the determinant identity gives
$\sum_j r_jz_j=0$
in the proof of Theorem~\ref{th:power-one-line},
so \eqref{eq:triple-line} holds with exactly
that real part. If only an almost-everywhere
identity is given, enlarge $S$ once to contain
all exceptions, before considering $\Omega$.

One can sometimes take \emph{every} allowed $S$
without an enlargement for exceptions. At a
common spherical place the local line count
\eqref{eq:two-line-support}, proved below by
twisting the two global functional equations,
forces the product support to be the products of
the two unramified line supports. This count is
valid also for a shifted product. If no two
product roots there have quotient $q_v$, every
segment of the product has length one, since a
longer segment contains two adjacent lines.

Each cuspidal component is generic, so its
unramified lines in singleton segments induce
irreducibly and give a spherical component.
In particular this applies if either factor
has all roots of modulus one there, by the
strict bounds for the other. If at one common
spherical place both sums have all roots of
modulus one, the block determinant argument
forces every resulting shift to be zero.
\end{proof}

For the enlarged marked families of
Theorem~\ref{th:wild-conditional}, the last local
hypothesis holds at every common spherical place
by Lemma~\ref{lem:half-weights}, with its geometric
hypotheses. A prescribed supercuspidal marking in rank
greater than one cannot be spherical, so it poses
no exception to the application of that lemma.
In this case the original modulus-one theorem
already gives the same rank threshold. For each field choose $m$ from
the field degree and $r=pp'$ before varying
the two cuspidal representations. It is a new testing rank.

The primes $p,p'$ in the restricted converse
remain the originally chosen ones. A constant
in \eqref{eq:triple-line} may depend on the
pair and $S$. It must be independent of the
auxiliary cuspidal representation $\Omega$, its level, its infinite
type and the ordinate. In particular the
continuation and uniform bound for these triples
would supply precisely the weak existence hypothesis
of the geometric variant of
Theorem~\ref{th:wild-conditional}. The two
restricted converse arguments and the local
support comparisons still have to be made.

Conversely, for the choices of steps and types
of Corollary~\ref{cor:wt-end}, its weak products
give the asserted analytic properties by the
necessary direction, relative to the theorems
there. In this deduction one first constructs
the products. It does not prove the analytic
hypothesis independently of that construction.

\proofstep{A criterion in terms of finite sums alone}
We can replace the analytic assumptions on the
twisted products by one weighted coefficient
estimate. In particular we can use integer
frequencies, powers of two as lengths and a fixed
polynomial weight on each interval. We will show
why only sufficiently long sums enter.

Use the smaller family of rank $m$ and take just
the testing cuspidal representations $\Omega$ with trivial central
character. Put
\[
 \mathcal H_\Omega(t)=\mathcal H_{L_\Omega}(t),
                 \qquad L_\Omega(w)=L_f(w,\Omega)
\]
with the standard height of Section~\ref{sec:uniform-edge}.
This height is computed from the testing cuspidal representation
alone. Write $B_\Omega(n)$ for the coefficients
obtained by formal multiplication in
\eqref{eq:triple-test}, grouping equal integer
norms. Each coefficient involves only finitely
many factors. There is no assumption of
continuation in the following criterion.

\begin{theorem}\label{th:finite-line}
With the fixed choices of
Corollary~\ref{cor:triple-line} put $\Delta=0$.
The same assertion below applies to
Theorem~\ref{th:power-one-line} with $\Delta=A$,
using for $B_\Omega(n)$ the coefficients of its
proposed twisted product $F_\Omega$.
Take
\begin{equation}\label{eq:finite-exponents}
 \begin{gathered}
 H=h_0+1,\qquad J=\theta h_0+1/2,\qquad
       \lambda_\ast=\frac{J}{H+3/2+\Delta}>1,\\
 L\in\Z,\qquad L>dmr(H+\Delta),\\
 W(u)={\bf1}_{1/4<u<1}(1-u)^L(4u-1)^L .
 \end{gathered}
\end{equation}
An isobaric sum realizing the prescribed roots at
every $v\notin S$ exists if and only if
\begin{equation}\label{eq:finite-line}
 \left|\sum_{M/4<n<M} B_\Omega(n)n^{-\ii k_0} W(n/M)\right|
     \le C\,\mathcal H_\Omega(k_0)^{rJ}\,M^{1/2-H}
\end{equation}
for all the indicated tests $\Omega$, all
$k_0\in\Z$ and all
\[
        M=2^j,\quad j\in\Z_{\ge1},\qquad
                   M\ge\mathcal H_\Omega(k_0)^{r\lambda_\ast}.
\]
The estimate has one constant after fixing the
data and $L$, independent of $\Omega,k_0,M$.

For a fixed length $M$ it only involves
$1+|k_0|\le M^{1/(dr\lambda_\ast)}$.
For weak existence in the triple case one may
choose $S$ as in Corollary~\ref{cor:triple-line}.
\end{theorem}
\begin{proof}
Since $c<1/3$ and $\theta=1+c/2$,
\eqref{eq:poisson-order} yields
\[
 (\theta-1)h_0
 \ \ge\ \frac{3/2+(m-c(m-1))/2}{1+c}>m/4
 \ >\ 2+\Delta
\]
by the respective rank bounds. This proves the
strict assertion about $\lambda_\ast$.
At each infinite place the weighted sum of the
imaginary parts of the standard gamma shifts is
zero, with weights their gamma degrees.

Indeed
the line and plane formulas in
Section~\ref{sec:arch} give the imaginary part
of the central norm exponent, multiplied at a
complex place by two. This vanishes because the
central character is trivial. Consequently at
least one shift has $|k_0+\Im a_j|\ge |k_0|$
there. Each gamma degree is at least the local
degree over $\R$. As the finite conductor
including discriminant is at least one, we get
$\mathcal H_\Omega(k_0)\ge(1+|k_0|)^d$,
proving the frequency restriction.

Use $F_\Omega$ for either twisted product. We
first have
\begin{equation}\label{eq:uniform-absolute}
              \sum_{n\ge1}|B_\Omega(n)|n^{-2-\Delta}
                        \ll1 .
\end{equation}
In the general case the individual Euler
expansions are majorized in product by
$\prod_{v\notin S}(1-q_v^{-3/2})^{-rm}$.
For the triple case use the logarithmic estimate
in the proof of Corollary~\ref{cor:triple-line}
at $b=2$. In detail, for a finite set of places,
exponentiate the power series for the logarithms,
majorizing by the exponential of their sums of
absolute values at $2$. This bounds the sum of
absolute values of the resulting Dirichlet
coefficients with weight $n^{-2}$. Each coefficient
stabilizes and the majorant is uniform, giving
\eqref{eq:uniform-absolute}.

Assume \eqref{eq:finite-line}. The left hand
side is $O(M^{2+\Delta})$ by
\eqref{eq:uniform-absolute}. Thus the same
inequality holds automatically below the given
length threshold, since then
$M^{H+3/2+\Delta}\le\mathcal H_\Omega(k_0)^{rJ}$.
We may therefore use the estimate for all the
stated integer frequencies and all $j\ge1$.

Choose $\chi$ smooth on $\R_{>0}$, equal to one
up to $3/5$ and zero from $4/5$ onwards. Take
$\rho(u)=\chi(u)-\chi(2u)$. Its support is in
$[3/10,4/5]$, in the interior of the interval
of positivity of $W$, and
$\sum_{j\ge1}\rho(n/2^j)=1$ for $n\ge1$ by
telescoping. For $w=\sigma+\ii t$ expand on the
logarithmic interval $-\pi<z<\pi$ the smooth
function
\[
         \frac{\rho(e^z)e^{-\sigma z}}{W(e^z)}
                          e^{-\ii tz},
\]
extended by zero off the interior of the support
of $W(e^z)$ and then periodically.

The coefficient
of $e^{-\ii k_0z}$ is
\[
 C_\sigma(k_0-t),\qquad
 C_\sigma(a)=\frac1{2\pi}\int_{1/4}^1
          \frac{\rho(u)u^{-\sigma}}{W(u)}u^{\ii a}
                          \frac{\dd u}{u}.
\]
Uniformly for $\sigma$ on a compact interval it
is $O_N((1+|k_0-t|)^{-N})$ for every $N$, by
integration by parts. The absolutely convergent
Fourier series gives back the function by Fourier
inversion. The whole support of $W(e^z)$ lies
inside this single period. Thus multiplication
by the original weight gives, for \emph{all}
$u>0$,
\[
    \rho(u)u^{-w}=W(u)\sum_{k_0\in\Z}
                         C_\sigma(k_0-t)u^{-\ii k_0}.
\]
The lower cutoff in $W$ is useful here. A weight
supported all the way down to zero would also
see translates of the logarithmic interval.

Apply this identity at $u=n/M$ and multiply by
$M^{-w}$. The height satisfies
\[
 \mathcal H_\Omega(k_0)\le
      \mathcal H_\Omega(t)(1+|k_0-t|)^{dm}
\]
by the triangle inequality and the total gamma
degree $dm$. Hence \eqref{eq:finite-line} and
$N>dmrJ+2$ give
\begin{equation}\label{eq:band-analytic}
 \left|\sum_n B_\Omega(n)n^{-w}\rho(n/M)\right|
       \ll M^{1/2-H-\sigma}\mathcal H_\Omega(t)^{rJ}
\end{equation}
uniformly on that strip. The factors
$M^{\ii k_0}$ from the substitution have modulus
one. Summing \eqref{eq:band-analytic} over $j$
gives a normally convergent series of entire
functions on $\Rea w>1/2-H$, agreeing with
$F_\Omega(w)$ on the original right half-plane
by \eqref{eq:uniform-absolute}.

Its growth is
polynomial on each closed vertical strip inside
this region. At $\Rea w=1/2-h_0$ the exponent
of $M$ is $-1$, so
\[
          |F_\Omega(1/2-h_0+\ii t)|
              \ll\mathcal H_\Omega(t)^{rJ}.
\]
By \eqref{eq:side-size} for the ordinary standard
function, choose $w'$ on $\Rea w'=1/2-J
=-\theta h_0$ with imaginary part within one of
$t$, avoiding the finitely many gamma pole
ordinates by the uniform distance there. This
gives \eqref{eq:single-line} for trivial central
character.

Imaginary translation gives it with
the same constant for the original norm-one
center condition. The proof by
\eqref{eq:single-contour} requires holomorphy
and finite order only on the strip between the
initial line and $1/2-h_0$, which is inside the
half-plane just obtained. All other steps of
sufficiency are unchanged. In the triple case
the stronger conclusion \eqref{eq:triple-line}
with no real displacement follows once the
realization exists.

Conversely suppose the realization exists. At
$w=1/2-H+\ii t$ the calculation for necessity
in Theorem~\ref{th:power-one-line}, made at
depth $H$ instead of $h_0$, gives
\[
           |F_\Omega(w)|
                    \ll \mathcal H_\Omega(t)^{r(H+\Delta)}.
\]
Indeed in the general case every real shift is
at least $-A$ and in the triple case the shifts
have weighted sum zero. Both statements use
only the block determinants. The function is
entire of finite order on strips.

Set
\[
               \widehat W(w)=
               \int_{1/4}^1 W(u)u^w\,\frac{\dd u}{u}.
\]
Uniformly on each fixed vertical strip we have
$\widehat W(w)\ll (1+|\Im w|)^{-L-1}$.
To see this use the logarithmic variable, absorb
the real exponent into the amplitude and integrate
by parts $L$ times. All endpoint terms vanish
since the amplitude has order $L$ at both ends.
One more integration by parts gives the stated
bound, including the two bounded endpoint terms.

By Fourier inversion in the logarithmic variable
and \eqref{eq:uniform-absolute} the sum of
\eqref{eq:finite-line} equals
\[
       \frac1{2\pi\ii}\int_{\Rea w=2+\Delta}
                    F_\Omega(w+\ii k_0)
                    \widehat W(w)M^w\dd w .
\]
Move to the line $1/2-H$. To justify the shift,
first use the damping factor from the proof of
\eqref{eq:single-contour}, centered at the midpoint
of these two lines. The horizontal integrals
then tend to zero for each fixed test and $k_0$.
On the initial line we can remove the factor
by absolute convergence.

On the new line the
integrand before damping has the majorant
\[
 C M^{1/2-H}\mathcal H_\Omega(k_0)^{r(H+\Delta)}
              (1+|\Im w|)^{dmr(H+\Delta)-L-1},
\]
again by the height comparison under translation.
This is integrable by the choice of $L$, so
dominated convergence justifies removal there
too. Since $J>H+\Delta$ and
$\mathcal H_\Omega(k_0)\ge1$, the bound gives
\eqref{eq:finite-line} even at every real length
$M>0$ and with the smaller exponent $r(H+\Delta)$.
\end{proof}

The finite sums above involve all prime powers
and all products of ideals of a given norm. A
bound for a prime sum with no such coefficients
does not supply \eqref{eq:finite-line}. In
particular the theorem reduces the analytic
question to uniform cancellation in these
weighted sums. It leaves that cancellation to
be established when the target is unknown.

\subsection{Twisted Euler polynomials and parahoric bounds}
\label{sec:exact-parahoric}

\sectionopening{In this subsection, we compare twisted local Euler
polynomials and the dimensions of parahoric fixed spaces. We will
apply these bounds in Section~\ref{sec:class-padding}.}

We give a conditional proof of the local implication for the selected
test forms. It compares actual Rankin--Selberg factors without
identifying representations with Weil parameters.

\proofstep{Notation and hypotheses}
Let $\tau,\tau',\sigma$ be unitary cuspidal representations over
a number field with $\sigma$ a weak tensor of $\tau,\tau'$.
Almost everywhere the spherical roots of $\sigma$ are the pairwise
products of those of $\tau,\tau'$, with multiplicity. Suppose a
finite tower of cyclic extensions of prime degree carries
simultaneous unitary cuspidal weak base changes of the three forms.
At almost every place base change raises each root to the residue
degree. Each new triple thus satisfies weak tensor matching,
since $(ab)^f=a^fb^f$.

Fix a finite place $v$ of the ground
field. We record the hypotheses for this comparison.
\begin{enumerate}
\item On the top field above $v$ all three components have
Iwahori invariants. For any decreasing parahoric block lists
$(a_i),(b_i)$ giving nonzero invariants for the two factors, the
product has invariants for the hook with first block $\sum_i a_i b_i$
and all remaining blocks of size one. Pad lists with zeros.
A parahoric here is the inverse image under reduction of the
corresponding block upper triangular subgroup.

\item Use the generic segment classification and the local
Rankin--Selberg segment formula below. Use the global functional equations for finite-order twists
of $(\sigma,1)$ and $(\tau,\tau')$ at every stage, with local
gamma factors rational in $q^{-s}$, norm twists translating $s$
and the inducing-line formulas for twists of spherical pairs.
Assume a finite-order character at one finite place extends to
a finite-order Hecke character trivial at infinity and at any
prescribed finite list of other finite places.

Each local component is generic with real segment centres strictly
between $-1/2$ and $1/2$. We use the Iwahori criterion that an
Iwahori fixed component has only unramified lines in its support.
For a Steinberg block on an unramified line we use the sign
character on its Iwahori line. Thus a finite simple Hecke generator
acts by $-1$, whereas invariance under a simple enlargement
requires eigenvalue $q$, the residue cardinality.
\item At each cyclic step we use the support comparison and
scalar product rule specified below. They involve supercuspidal
classes alone.
\end{enumerate}

At a current completion $K$ write $\nu=|\cdot|_K$ and $\pi\chi$
for a determinant twist. Use
$L(s,\pi\times\pi')=P_{\pi,\pi'}(q^{-s})^{-1}$ with
$P_{\pi,\pi'}(0)=1$. Let $p_{\pi,\pi'}(s)$ count poles with
multiplicity, zero at regular points. Write $1$ for the trivial
line. We will show at the initial place, for every smooth character
$\chi$ of $K^\times$, that
\begin{equation}\label{eq:exact-parahoric-conclusion}
 P_{\sigma_v\chi,1}(X)=P_{\tau_v\chi,\tau'_v}(X).
\end{equation}
We omit place subscripts on local components below.

\proofstep{A one-sided bound throughout the tower}
Write $[a,l]$ for the essentially square-integrable block of
length $l\ge1$ with supercuspidal centre $a$. Its support consists
of $a\nu^{(l-1)/2-i}$ for $0\le i<l$. Define $x(a)$ by requiring
$a\nu^{-x(a)}$ to be unitary, with $x(a)$ real.
For a generic product of unlinked blocks add the pole counts
over pairs of blocks. The local formula we use is
\[
 p_{[a,l]\chi,[b,m]}(s)
   =\sum_{i=0}^{\min(l,m)-1}
       \mathbf{1}_{\,a\chi\nu^{s+(l+m-2)/2-i}\simeq b^\vee}.
\]
In particular the standard factor sees only line centres.
Use $\gamma(s)=\epsilon(s)L^\vee(1-s)/L(s)$ with nonvanishing
exponential epsilon and positive order for a zero.

Fix a finite set of finite places containing the place under
study and every exception to spherical matching. Divide the two
global functional equations after twisting the first arguments
by the same finite-order Hecke character trivial at infinity.
Outside the set all finite factors cancel by the matching of the
inducing lines, including at new places of ramification of the twist.
The product of local gamma ratios on the set is therefore independent
of the twist.

Prescribing it at one place and taking trivial components
at the others shows the local ratio is unchanged by finite-order
twists. In particular its rational function in $q^{-s}$ is invariant
under multiplication of the variable by every root of unity, so is
constant by evaluation on an infinite orbit away from zero and poles.
Every smooth character is a finite-order character times a norm
power, by matching its uniformizer value. Translation now shows the
two local gammas have equal orders at every $s$ for every $\chi$.

A pole of the standard factor of $\sigma\chi$
and a pole of its reflected dual cannot coincide. A coincidence
would give two line centres $a,b$ of lengths $l,m$ with
\[
 a\chi\nu^{s+(l-1)/2}=1,\qquad b\chi\nu^{s-1-(m-1)/2}=1 .
\]
Hence $x(b)-x(a)=1+(l+m-2)/2\ge1$, contradicting the strict
centre bound. The twist cancels from this difference. Therefore
the positive part of the standard gamma order equals the standard
pole count. For the pair the positive part is at most its pole
count. This gives
\begin{equation}\label{eq:exact-parahoric-inequality}
 p_{\sigma\chi,1}(s)\le p_{\tau\chi,\tau'}(s)
 \qquad\text{for every smooth $\chi$ and every $s\in\mathbb C$.}
\end{equation}

\proofstep{Equality on the top field}
For a generic Iwahori fixed representation with segment lengths
$l_1,\ldots,l_h$ the parahoric of sizes
$a_i=\#\{j:l_j\ge i\}$, $1\le i\le\max_j l_j$, fixes a nonzero
vector. Conversely every block of any parahoric fixing a nonzero
vector has size at most $h$. Indeed the representation is the
irreducible induction of the unlinked blocks, each an unramified
twist of Steinberg. Restrict to the maximal compact subgroup
by Iwasawa decomposition.

The double cosets modulo the compact
part of the inducing parabolic on the left and the given parahoric
on the right have permutation representatives by reduction to
flags over the residue field. Their intersection matrices $(a_{ji})$
satisfy $\sum_i a_{ji}=l_j$, with column sums the given parahoric sizes. For each
permutation the intersection projects on the inducing Levi to
the product over $j$ of the parahorics of sizes $(a_{ji})_{i:a_{ji}>0}$.
Indeed the diagonal blocks preserve exactly those subflags,
and every such block diagonal matrix lies in the intersection
in the adapted bases.

The unipotent part acts trivially and the
modulus is one there. Evaluation at the permutation identifies
fixed sections supported on this coset with vectors fixed by
that product, the inverse being extension by equivariance.
The Steinberg condition therefore requires all entries to be
zero or one, and this suffices. Taking entry $(j,i)$ equal to
$\mathbf{1}_{i\le l_j}$ gives the asserted sizes. The bound
on each column sum follows as well.

For given lengths $l_j,m_k$ take the corresponding sizes $a_i,b_i$.
All centres are unramified lines. At the trivial twist the degree
of the inverse pair polynomial equals
\[
 \sum_{j,k}\min(l_j,m_k)=\sum_i a_i b_i ,
\]
since every term of the segment formula contributes one root
in $X=q^{-s}$. The standard inverse polynomial has degree the
number of resulting blocks. By the hook assumption and the preceding
bound on column sizes its degree is at least the displayed sum.

Inequality \eqref{eq:exact-parahoric-inequality} gives the reverse
inequality root by root, since $s\mapsto q^{-s}$ covers
$\mathbb C^\times$ with nonzero derivative and neither polynomial
vanishes at zero. Thus all multiplicities agree. Unramified twists
translate $s$. A ramified twist makes every indicator vanish
on both sides, so both polynomials are one. This proves equality
upstairs for all twists.

\proofstep{Descent through one step}
At a chosen place above the current one let $E/K$ be the extension
of completions, $d=[E:K]$, and $\xi$ a generator of the characters
of $K^\times/N_{E/K}E^\times$. For a split step take $d=1$ and
$\xi=1$. Write $\chi_E=\chi\circ N_{E/K}$.
We assume the local support rule for this step. A supercuspidal
class $a$ over $K$ gives a multiset $B(a)$ of supercuspidal
classes over $E$.

Replacing each support entry by that multiset
gives the actual upstairs supports of the three forms. Assume
$B(1)=\{1\}$, compatibility with duals, preservation of unitarity
for unitary classes and
\[
 B(a\chi)=B(a)\chi_E,\qquad
 \sum_c m_{B(a)}(c)m_{B(b)}(c)
       =\sum_{j=0}^{d-1}\mathbf{1}_{a\simeq b\xi^j}.
\]
Here $m_D(c)$ denotes multiplicity in $D$. These are
identities for supports, not assertions about the local factors
of the desired tensor.

Since $\nu_K\circ N_{E/K}=\nu_E$, every entry of $B(a)$ has
the same real exponent as $a$. Replacing $[a,l]$ by the list of
$[c,l]$ for $c\in B(a)$ gives the required upstairs support.
These blocks are unlinked. Indeed on a common line of integer
norm twists, two strings of equal length have centre difference
an integer of absolute value less than one and hence coincide.
For different lengths the absolute difference of real centres is
at most half the length difference.

This follows at once for length
difference at least two, and for difference one the centres differ
by a half-integer of absolute value less than one. Thus the shorter
string is contained in the longer. The generic classification
identifies the lifted list with the actual generic component, since
it is the unique generic representation of that support.

For a pair of centres, the number of matches upstairs at exponent
$t$ is the scalar product of $B(b^\vee)$ and $B(a\chi\nu_K^t)$.
By the support rule it equals
\[
 \sum_{j=0}^{d-1}\mathbf{1}_{a\chi\xi^j\nu_K^t\simeq b^\vee}.
\]
Apply this at every shifted exponent in the segment formula and
sum over the blocks. Writing a superscript $+$ for the next stage
gives
\[
 p_{\pi^+\chi_E,\rho^+}(s)
   =\sum_{j=0}^{d-1}p_{\pi\chi\xi^j,\rho}(s)
 \quad\text{for }(\pi,\rho)=(\sigma,1),(\tau,\tau').
\]
Equality upstairs at $\chi_E$ makes the two sums equal. Each
summand of the first is at most its counterpart in the second
by \eqref{eq:exact-parahoric-inequality}. The terms with $j=0$
therefore agree. This proves equality downstairs for arbitrary
$\chi$. Repetition reaches $v$, and the common multiplicities
and constant term one give \eqref{eq:exact-parahoric-conclusion}.

\proofstep{Intermediate stages}
If cuspidal changes are specified only at the two ends, it suffices
additionally to have transitive unitary isobaric base change along
the tower, additive on sums and preserving rank, and strong
multiplicity one for unitary isobaric sums. Indeed each intermediate change
lifts to the prescribed terminal cuspidal representation by equality almost everywhere.
Two or more summands at an intermediate stage would yield at least
two at the top, because every summand has positive rank. This
supplies the cuspidal stages used above.

Lemma~\ref{lem:B} gives the support and scalar product rule. Unitary centers
are preserved: a tempered product has unitary segment centers
\cite[Ch.~1, Thm.~6.2 and Lemma~6.10, pp.~51,62]{AC}, and under a prime cyclic
step a unitary supercuspidal stays supercuspidal or splits into
supercuspidals of rank divided by the degree \cite[Ch.~1, p.~62 and
Lemma~6.10]{AC}. (This is also the splitting rule
\cite[\S2.6(f), p.~543]{BHK}, deduced in the appendix of \cite{BHK} from cyclic
base change and the automorphic induction of Henniart and Herb
(\emph{Duke Math.~J.} \textbf{78} (1995)), independently of \S3 there; we have
not checked Henniart--Herb and do not rely on it.)

\proofstep{An alternative to the parahoric bound for polarized tests}
For the restricted families a preliminary geometric trace calculation
removes the hook hypothesis, since only one factor needs a restriction on its
real exponents. We keep these geometric dependencies separate from the
parahoric proof.

\begin{lemma}\label{lem:sim-char}
Let $B$ be imaginary quadratic with involution
$c$ and fix $B_\infty=\C$. Suppose a Hecke
character $\omega$ of $B$ satisfies
$\omega^c=\omega^{-1}$ and
$\omega_\infty(z)=(z/\bar z)^a$ with $a\in\Z$.
For a finite set of split rational primes choose
one place $u$ of $B$ above each. There exists a
Hecke character $\psi$ of $B$ with
\[
               \psi^c/\psi=\omega,\qquad
               \psi_\infty(z)=z^{-a},\qquad
               \psi_u|_{\OO_{B_u}^\times}=1
\]
at every chosen place. If $a=0$ it has finite
order.
\end{lemma}
\begin{proof}
This gives the character step of
\cite[Lemma~VI.6, pp.~207--210]{HT99} with
simultaneous prescriptions.

Write $J_B$ for
the id\`ele class group and $J_B^1$ for its
norm-one subgroup. The latter is compact
\cite[pp.~33,35--36]{Poonen}. Restriction of
$\omega$ to the rational id\`eles is trivial
on norms because $\omega^c\omega=1$.
The quotient of the rational id\`ele classes
by norms from $B$ has order two, with the
nonidentity class represented by $-1$ at
infinity and $1$ elsewhere, by global reciprocity
and its local compatibility for $B/\Q$
\cite[Ch.~V, Prop.~5.2 and Thm.~5.3,
pp.~178--179]{CFT}. The prescribed infinity
value on this id\`ele is one. Hence $\omega$
is trivial on all rational id\`eles.

On $J_B$ the kernel of $x\mapsto x^c/x$ is
the image of the rational id\`eles. Indeed,
if for a representative $x$ the ratio is
$b\in B^\times$, then $bb^c=1$ and we may
write $b=y^c/y$. For $b\ne-1$ use $y=1+b^c$,
and otherwise use any nonzero trace-zero $y$.
Then $x/y$ is fixed by $c$. The image $H$ of
this map is already the image of $J_B^1$, by
removing a positive real factor at infinity.
Thus $H$ is compact and
$\alpha(x^c/x)=\omega(x)$ defines a continuous
character of $H$, by the compact quotient map.
In particular $H$ contains the unit circle at
infinity and $\alpha$ there is $z^{-a}$.

Let $U$ be the product of the chosen unit groups
embedded by id\`eles supported there. It intersects
$H$ trivially. In fact an element of $H$ has
trivial norm class in $\Q$. The norm of our
representative of an element of $U$ would
therefore be a rational number with infinite
component one, hence one everywhere. At each
selected prime only one split factor is present,
so each unit is one. It follows that $\alpha$
extends continuously to $HU$ trivially on $U$,
by compactness of the direct product.

We explain the last extension step. Let $V$
be a sufficiently small open subgroup of the
finite integral units such that $\alpha$ is
trivial on $V\cap HU$. Such a subgroup exists
since the restriction to the intersection of
$HU$ with the finite integral units is a
continuous character of a profinite group.
Indeed its inverse image of a small arc
containing no nontrivial subgroup contains
an open subgroup. Extend trivially across $V$.
The product $HUV$ is open in $J_B^1$, since
it contains $V$ and the entire circle at
infinity.

Thus it has finite index. Extend
the character successively across generators
of the finite quotient, taking an appropriate
root of the prescribed value on the first
power lying in the subgroup at each step.
Continuity follows from openness. Finally on
the complementary positive real factor at
infinity use $r^{-a}$. The equation for the
ratio persists since the image of $c-1$ is in
$H$. For $a=0$ the kernel contains the positive
real factor, the circle and $V$, giving finite
image.
\end{proof}

\begin{lemma}\label{lem:integral-weights}
Let $D/\Q_p$ be finite with residue field of
order $q$, let $\ell\ne p$, and fix any
geometric Frobenius lift $\Phi$ in $G_D$.
On each degree of the geometric $\ell$-adic
cohomology of a smooth projective variety over
$D$ every eigenvalue of $\Phi$ has absolute
value in $q^{\frac12\Z}$ under any choice of
complex embedding. The same holds for
subquotients and integral Tate twists.
\end{lemma}
\begin{proof}
This is the integral-weight part of
\cite[\S8(i), p.~11]{ICM}. We give the
argument of \cite[pp.~52--53]{dJ} to specify
exactly the use of semistable reduction.

Pass to a finite extension of $D$ over which the
geometric connected components are defined
and work on each separately. It is geometrically
integral by smoothness. Take its integral
projective closure over the valuation ring and
apply \cite[Thm.~6.5, p.~83]{dJ} with the
special fiber as the closed subset. The altered
scheme is proper over the initial trait and
hence over the new trait by the graph argument.

Its dense open immersion into the projective
compactification is therefore surjective. Over
a finite extension $D'/D$ we obtain a projective
strictly semistable scheme whose generic fiber
$Y$ maps properly and generically finitely to
the component $X_{D'}$ under consideration.
The map is dominant since its image has full
dimension and the component remains integral.

Pullback on geometric cohomology is injective.
Indeed if $h=\dim X$, choose a geometric point
of the target in the open set where the map
is finite étale of degree $a>0$, which exists
by generic finiteness and characteristic zero.
Its class in degree $2h$ with twist $h$ pulls
back to the sum of the $a$ point classes by
étale excision, using the local fundamental
classes at those points. Therefore the trace
on top cohomology multiplies by $a$.

For
classes of complementary degrees their cup
pairing after pullback is $a$ times the original
pairing, by \cite[Thm.~24.1 and Remark~24.2,
pp.~144--145]{LEC}. This calculation works
first modulo every $\ell^j$. A class killed by
pullback is killed by $a$ by perfectness. Passing
to compatible systems and inverting $\ell$ proves
injectivity, even if $\ell$ divides $a$.

For the resulting model apply
\cite[\S1.10, (2.2), Satz~2.10, pp.~32,
35,40--41]{RZ}. Its regularity, smooth generic
fiber and strict normal crossings with smooth
components of multiplicity one give the
hypotheses there. The purity in (2.2) holds
by case (c) there and Satz~2.21, p.~47.
One point is that the stated abutment uses
invariants under $P$, the kernel of the
projection of inertia onto its maximal
pro-$\ell$ quotient. In this case inertia is
trivial on each nearby-cycle sheaf by
\cite[Satz~2.23 and Korollar~2.25, pp.~49--50]{RZ}.

The nearby-cycle spectral sequence for the
proper model thus gives a finite filtration on
cohomology on whose graded pieces inertia is
trivial. The image of inertia is pro-$\ell$.
Indeed one can choose a stable lattice by
compactness and filter it by intersections with
these subspaces, which are saturated. In an
adapted basis inertia acts by integral upper
unitriangular matrices, a pro-$\ell$ group by
reduction modulo powers of $\ell$. Thus $P$
acts trivially. In total degree $i$ each term
$E_1^{-r,i+r}$ has Weil weight $i+r$. Its
subquotients on the last page have the same
weight whenever nonzero. Consequently any
geometric Frobenius lift for $D'$ has eigenvalues
of integral Weil weights on $H^i(Y_{\bar D},\Q_\ell)$.

Choose one $d>0$ so that $\Phi^d$ belongs
to all the $G_{D'_j}$, where $j$ indexes the
fields obtained for the different geometric
components. Put $f_j=f(D'_j/D)$, so $f_j\mid d$.
For a geometric lift $s_j$ over $D'_j$, the
actions of $\Phi^d$ and $s_j^{d/f_j}$ on
the $j$-th altered cohomology have the same
characteristic polynomial. Indeed they agree
on the inertia-trivial graded pieces coming
from the nearby-cycle filtration. Now use the
weights computed for $s_j$ by the weight
spectral sequence.

Each original eigenvalue
$\alpha$ thus satisfies
\[
       |\alpha^d|=(q^{f_j})^{(d/f_j)(i+r)/2}
\]
for some $j,r$, by injectivity on the components.
Taking the positive $d$-th root gives the claim.
Subquotients select eigenvalues and Tate twists
shift their exponents by integers. This uses
no identification of the resulting filtration
with the monodromy filtration.
\end{proof}

\begin{lemma}\label{lem:weighted-coeff}
For the division-algebra Shimura data of
\cite[Lemma~8.1, pp.~19--22]{Sch} in rank $n>1$
and every
algebraic coefficient $\xi$, the conclusion of
Lemma~\ref{lem:integral-weights} holds on
the coefficient cohomology at sufficiently small
finite level at every finite place of residue
characteristic different from $\ell$.
\end{lemma}
\begin{proof}
Use the characteristic-zero moduli problem and
coefficient sheaves of \cite[pp.~56--61]{HT99}.
The finite-level canonical variety occurs as a
summand in the sense of disjoint components of
the projective moduli space, compatibly with
coefficients.

To see this one may choose a
completely split good auxiliary prime, away
from the given level and $\ell$, and work with
the prime-to-auxiliary-prime moduli description.
The generic fiber is a disjoint union of copies
indexed by $\ker^1(\Q,G)$ as in
\cite[\S\S5--6,8, pp.~389--393,399--400]{Kot92}
and \cite[p.~22]{Sch}. This auxiliary prime
exists by \cite[Thm.~8.31]{Milne}, excluding the
finitely many primes of division, level and
nonintegrality of the chosen lattice, form and
order. At that prime the pairing is perfect
and the order maximal since their discriminants
are units.

We work with the smooth projective
generic fiber $X$ over the reflex field and
the universal abelian scheme $A$ up to isogeny. On each
connected component take a representative of
the universal tuple, available by representability
\cite[pp.~56--57]{HT99}. Its rational Tate module
and rational cohomology are unchanged up to
isomorphism under isogeny.
The projectivity uses the division hypothesis
\cite[p.~392]{Kot92}. We do not require good
reduction at the place being tested.

Here are details for arbitrary coefficients. Over
$\overline{\Q}_\ell$ write the group as
$\mathbf G_m\times\prod_\phi\GL_n$, with one
embedding $\phi$ in each pair and similitude
character $\nu$. Let $P_\phi$ be the corresponding
standard modules. The rational Tate module of $A$
is the sheaf of the defining algebra representation.
Indeed on the tower the level structure specifies a basis,
and a change of basis acts through
the $\ell$-component on the underlying algebra.

The pairing identifies the similitude line with
$\Q_\ell(1)$. The two summands for a pair of
embeddings in the defining module are copies
of $P_\phi$ and $\nu\otimes P_\phi^\vee$,
by the column decomposition of a matrix algebra
and the pairing. Thus the first relative cohomology
sheaf, dual to this module by
\cite[Thm.~12.1(a), p.~55]{MilAV}, has copies of
$P_\phi^\vee$ and $P_\phi\otimes\nu^{-1}$.

By complete reducibility take $\xi$ irreducible,
of $\nu$-exponent $b$ and dominant weights
$\lambda_\phi$. Write $m_+$ and $m_-$ for the
sums of the positive entries and of the absolute
values of the negative entries, respectively,
over all lists. Put $m=m_++m_-$. Then $\xi$
is a direct summand of the $m$-fold tensor power
of the first cohomology module twisted by
$\nu^{m_++b}$. At each embedding use exterior
powers of $P_\phi$ of orders given by the
column lengths of the positive partition.

Use exterior powers of $P_\phi^\vee$ for the
partition of absolute negative entries in
reverse order. The wedges of initial standard
vectors and final dual vectors give a highest
weight tensor of weight $\lambda_\phi$. Exterior
powers split off by antisymmetrization. The
similitude exponent from $m_+$ standard
factors is $-m_+$, giving the stated twist.
This proves the summand assertion by
\cite[Thm.~22.2 and Cor.~22.43]{MilAG}. These
projections are taken after separating the
embedding factors of the algebra representation.

For the $m$-fold fiber power $a:A^m\to X$,
relative K\"unneth gives this tensor power
before twisting as a summand of
$R^ma_*\overline{\Q}_\ell$, by the first formula
for $R^j$ in \cite[p.~12]{TY}. Simultaneous
multiplication by two acts by $2^j$ on $R^ja_*$
by \cite[Thm.~12.1(b)]{MilAV} on geometric
fibers. All Leray differentials from the
second page on change $j$, hence vanish by
equivariance. It follows that in degree $i$
the coefficient cohomology is a subquotient
of a Tate twist of degree $i+m$ cohomology
of the smooth projective variety $A^m$. The
case $m=0$ uses the identity of $X$. Apply
Lemma~\ref{lem:integral-weights} after restriction
to the completion in question.
\end{proof}

\begin{lemma}\label{lem:half-weights}
Let $F=F^+B$ be CM with $[F^+:\Q]$ even and $B$ imaginary
quadratic. Let $\Pi$ be a unitary conjugate self-dual cuspidal
representation of odd rank $n$ with the infinitesimal character
of an algebraic representation at infinity. Suppose it is
supercuspidal at a finite place $x$ split over $F^+$.
At any finite $w\ne x,x^c$ with support consisting of unramified
lines, all real segment centers of $\Pi_w$ vanish.
\end{lemma}
\begin{proof}
The case $n=1$ follows by unitarity. Arrange that the rational
primes below $x,w$ both split in the imaginary quadratic field.

Indeed write $B=\Q(\sqrt{-b})$. Choose positive rational $r$
in the square class of $-b$ at these primes, with valuation
one at a fresh prime unramified in $F$, by weak approximation
and openness of the local square subgroup. The real quadratic
$R=\Q(\sqrt r)$ is disjoint from $F$, and $FR/F$ splits at
$x,w$ since both completions already contain a root of
$X^2+b$. Now $FR=(F^+R)B'$ for the imaginary quadratic field
$B'=\Q(\sqrt{-br})$, in which both rational primes split.

Strong quadratic lifting preserves the selected local components
and the infinite types, and the lift is cuspidal since its
support at a place over $x$ is a singleton. It is conjugate
self-dual by good roots and multiplicity one. Thus we may use
this lift, retaining the notation $F,B,x,w$.

Let $p$ be the rational prime below $w$ and choose $\ell\ne p$.
Use the Shimura datum of \cite[\S8, Lemma~8.1, pp.~19--22]{Sch}
with division places $x,x^c$. It has the required parity and
splitting, and the algebra is split at $w$. Apply
Corollary~\ref{cor:div-sep} to $C=\Pi^\vee$ with the
orientation $w|_B$, as in \cite[Thm.~10.5, p.~27]{Sch}. This gives a finite part $\pi_f$
on the similitude group with nonzero coefficient cohomology,
$\pi_w=\Pi_w^\vee$ and the extra factor $\pi_{p,0}$ unramified
at the specified prime. The latter comes from a Hecke character
of $B$ algebraic at infinity.

Write $\chi_i$ for the unramified lines of the support at $w$.
Apply Theorem~\ref{th:first-powers} with $y=x$ and $v=w$,
using the descent just chosen. The required field, component
and archimedean conditions hold by construction. For every lift
$\Phi$ of geometric Frobenius the roots on the cohomology
space $R$ of Lemma~\ref{lem:first-global} are precisely
$q_w^{(n-1)/2}\chi_i(\varpi_w)$ repeated with a common positive
multiplicity. This use of Theorem~\ref{th:first-powers} is
independent of the assertion on segment centers. Its proof
uses the global descent and cohomological trace identity,
cyclic lifting of supports, the spherical unit and the
calculation on principal congruence subgroups.

Every eigenvalue on the multiplicity space before the character twist has
absolute value in $q_w^{\frac12\Z}$ under the chosen identification. At a
place of bad reduction, evaluate on a nonzero vector fixed by a small level
(injective, since the vector generates $\pi_f$); as the tower is a direct limit
and the multiplicity spaces are finite dimensional, it suffices to work in
the coefficient cohomology of one finite level. Apply
Lemma~\ref{lem:weighted-coeff} at $w$ with $\ell\ne p$; the
characteristic-zero variety is smooth projective over $F_w$, in every degree.

For an algebraic Hecke character of the imaginary quadratic
field with infinity exponents $a,b$, the absolute value is
$|\cdot|^{(a+b)/2}$ by the norm-one compactness argument of
\eqref{eq:ex}. The extra unramified character thus preserves
the asserted set of absolute values, since restriction to
the local Weil group raises the Frobenius value to the residue
degree. Semisimplification preserves characteristic polynomials,
so each $q_w^{(n-1)/2}\chi_i(\varpi_w)$ has absolute value in
$q_w^{\frac12\Z}$. The shift $(n-1)/2$ is a half-integer,
and the real exponents of the support lines are therefore
half-integral. Each segment center differs
from one of these by a half-integer, and has real part strictly
between $-1/2$ and $1/2$ by generic unitarity. This forces real
part zero.
\end{proof}

Suppose now only that each pair in the \emph{enlarged} families
has a weak tensor, with no local parahoric assumption on the
product. Since the appended types at $u$ have the same cyclic
splitting property in distinct prime ranks, the two-factor argument
makes any such product a single unitary cuspidal representation. Retain the protected
place $x$ of the first test in the original half-set $S_0$.
Take a tower splitting $S_0$ on which the first test has unramified
line support off $S_0$, as obtained in Section~\ref{rank:tower}.

The lifted test stays cuspidal and conjugate self-dual by the
protected place and the power rule. Complex base change preserves
its algebraic infinitesimal characters, and the fields still
contain the two quadratic fields. The other factor and the weak tensor
lift at least as unitary isobaric sums by cyclic lifting.
Apply the one-sided pole bound to each pair of summands
of the two factors and add the bounds. The equality of gamma
orders applies to the total products. It requires no matching
of individual tensor constituents.

At the top over $v\notin S_0$ the first factor has zero real
segment centers by Lemma~\ref{lem:half-weights}. For each pair
of segments the term indexed by $i$ in the pole formula has
shift $t_i=(l+m-2)/2-i\ge0$. The sum of the real centers is
strictly between $-1/2$ and $1/2$, since the other member is
generic unitary. After a fixed character twist of real exponent
$z$, every pole of the forward product thus has real part
$<1/2-z$, and every pole of the reflected dual has real part
$>1/2-z$.

This gives equality in
\eqref{eq:exact-parahoric-inequality} at the top for every
character twist. The preceding cyclic descent, or directly the
two instances of \eqref{eq:ell-product}
and the same one-sided inequality, gives exactness downstairs.
In particular the global tensor hypothesis needed in this variant is
just existence of a weak product for the selected pairs of
tests. For pairs where neither factor is cyclically
induced we use the subsequent construction in
Section~\ref{sec:wt-end}. The geometric argument for
Lemma~\ref{lem:half-weights} uses Theorem~\ref{th:first-powers},
which proves the required trace comparison on unramified line
support without constructing a local parameter.

More
precisely, the special case of \cite[Cor.~10.1,
p.~26]{Sch} is proved in Section~\ref{sec:first-orbital}
from the geometric point count. The descent needed
in place of \cite[Thm.~10.5, p.~27]{Sch}, with
a specified similitude component and separation
away from one rational prime, is given by
Corollary~\ref{cor:div-sep}. Both the geometric count
and the underlying trace comparisons are external
theorems in this argument.

\section{Restricted converse theorems}\label{sec:grp5}

\sectionopening{In this section, we descend from a restricted converse theorem of one rank and pass from rational Whittaker sums to local intertwiners.}

\subsection{Descent from a restricted converse of one rank}
\label{sec:class-padding}

\sectionopening{In this subsection, we adjoin characters with widely
separated exponents to reduce the converse theorem to one rank.
Proposition~\ref{prop:rank-reduction} gives the precise
implication.}

We separate the representation-theoretic descent from the analytic
converse on which it depends. The distinction matters because a converse
using arbitrary twists of lower rank does not supply the hypothesis below.

\proofstep{Data and conventions}
Let $k$ be a CM field unramified over its real subfield at finite places.
Fix $m\geq 1$ with $M=2m+1$ prime. Let $S_1$ be a nonempty finite
set of finite places disjoint from its conjugate, and write
$S=S_1\cup\overline{S_1}$. For each $w\in S_1$ prescribe a
supercuspidal $b_w$ of $\mathrm{GL}_M(k_w)$. We may take $b_w$
unitary. Indeed twisting it by the negative of the real exponent
of its central character per rank gives unitary central character,
hence a unitary supercuspidal by square integrability modulo the
center.

This changes $z_w$ by a fixed real translation. It only
multiplies the common function $G$ below by a fixed nonzero
scalar and preserves the test for every realization of the shifts. Put
$\nu_v=|\det|_v$, with absolute value of a uniformizer $q_v^{-1}$.
Use unitary conjugate self-dual cuspidal tests $\tau$ of rank $M$
with $\tau_w=b_w\nu_w^{z_w}$ on $S_1$ and fixed infinity type.
For the intended family the highest weights at $\phi$ are
$c_\phi+(d_\phi-1)(m-i)$, $0\leq i\leq 2m$, with
$c_\phi\in\Z$, $d_\phi\in\Z_{\ge1}$,
$c_{\bar\phi}=-c_\phi$ and $d_{\bar\phi}=d_\phi$.
We use that the
infinite local factors are common to these tests. The centered family
has $c_\phi=0$. All assertions about the exponents $z_w$ apply to
every choice realizing the local prescriptions.

For each finite $v\notin S$ let $D_v$ be a multiset of irreducible generic
representations of positive ranks with total rank $r$, $1\leq r\leq m$.
Eventually all entries are unramified characters of rank one.
Write $U(D_v)$ for the sum with multiplicities of their normalized
supercuspidal supports. If $\rho$ has rank $a$, put
$|\omega_\rho(x)|=|x|_v^{a e(\rho)}$. Assume
$|e(\rho)|\leq B$ on $U(D_v)$, uniformly, where $B\geq0$.
All inductions below are normalized.

Use the finite local Rankin--Selberg factors with respect to one
global additive character. Write $E_\tau(s)$ for the Euler product
of $L_v(s,\tau_v\times\pi)$ over finite $v\notin S$, $\pi\in D_v$,
and $E_\tau^*(s)$ for the product with both arguments dualized.
Write $\epsilon_\tau^S$ for the corresponding product of epsilon
factors, using the original arguments.

Say the test is satisfied at
$x$ if both products converge for $\Re s\geq x$, the first has
entire continuation of polynomial growth on closed vertical strips,
and there are a common multiplier $G$ and common integers $k_w$
such that
\[
 E_\tau(1-s)=G(s)\prod_{w\in S_1}q_w^{-k_w z_w}
       \epsilon_\tau^S(1-s)E_\tau^*(s)
       \qquad(\Re s\geq x).
\]
We take $x$ sufficiently far right for the products used below.
Only finitely many epsilon factors differ from one for each test.

\proofstep{Fixing the additive character}
We use the undilated trace character $\psi^0$ of \eqref{eq:psi}
throughout the unitary construction. It is conjugation invariant
and trivial on the finite integer lattices. To compare the
hypothesis for a dilation $\psi^a$, $a\in k^\times$, let
$\omega_{D_v}$ be the product of the central characters in the
list at $v$. By Lemma~\ref{lem:scalejp} the ratio of the two
epsilon products at $1-s$, dilated over undilated, is
\[
 \prod_{v\notin S,\ v<\infty}
  \omega_{\tau_v}(a)^r\,\omega_{D_v}(a)^M
                      |a|_v^{Mr(1/2-s)} .
\]
The formula also applies to $I_v$ by multiplication, with
$r=m$.

Use $\prod_v\omega_{\tau_v}(a)=1$ and the fixed infinite
type to replace the factors involving $\tau$ by their inverses
at the omitted places. The shifts of $\tau$ at $w,\bar w$
are $z_w,-z_w$ by conjugate duality. Thus the ratio is
\[
 C(s)\prod_{w\in S_1}
 q_w^{rM(\ord_w a-\ord_{\bar w}a)z_w},
\]
where $C$ is independent of the test and of the shift
representatives. In fact a change $\Delta z_w$ realizing
the same twist leaves the central character at $w$ fixed,
so $q_w^{M\Delta z_w}=1$. The equation for $\psi^a$ therefore becomes
the one for $\psi^0$ on multiplying $G$ by $C$ and subtracting
$rM(\ord_w a-\ord_{\bar w}a)$ from $k_w$. The conditions on the
two Euler products and the weight threshold are unchanged.

\proofstep{The hypotheses of the converse theorem}
We use the following results on the representation side.
\begin{enumerate}
\item We use the Bernstein--Zelevinsky classification in its
Langlands quotient convention. A generic irreducible is the
irreducible product of its pairwise unlinked essentially
square-integrable segments. A standard module, ordered by decreasing
real centers, has an irreducible head, which is generic exactly when
these segments are pairwise unlinked. All irreducible subquotients of
a parabolic product have the same supercuspidal support.

For a standard module induced directly from unramified characters
of the diagonal torus, the head is spherical by the unramified
classification. For the generic unitary local components of unitary
cuspidal automorphic representations we use the strict segment center
bound $|t|<1/2$ of the generic unitary classification.
\item We use Jacquet--Piatetski-Shapiro--Shalika multiplicativity of
local pair factors over the unlinked segments of a generic entry,
and translation under norm twists.

For a unitary cuspidal test we use
the standard finite $L$-function theorem of Godement--Jacquet,
including the functional equation, entire continuation and polynomial
strip bounds for rank greater than one, with Euler products for the
test and its dual in $\Re s\geq2$. At a supercuspidal place of
rank greater than one the standard and dual local $L$-factors are
one and the epsilon factor is a nonzero constant times an integral
power of $q_v^{-s}$.
\end{enumerate}

\proofstep{Restricted rank-$m$ assertion}
Corollary~\ref{cor:two-split} below proves the following assertion
for every nonempty $S_1$. For every $H\geq0$ there is a
threshold on the steps $d_\phi$,
depending only on $k,m,S_1,(b_w),H$, with the following property.
At each finite $v\notin S$ form a standard module $I_v$ of rank $m$
from an ordered list of unitary square-integrable modulo center
blocks with real shifts in $[-H,H]$, unramified lines almost
everywhere. Test their factors as a list, without replacing that
list by an irreducible quotient.

If the test holds at $H+2$, there
are unitary cuspidal representations $\sigma_i$ of positive ranks $m_i$ summing to $m$
and complex $u_i$, all independent of $v$, with a nonzero local
intertwiner
\[
 \mathcal W(I_v)\longrightarrow
 J_v=\mathop{\times}_{i}\bigl(\sigma_{i,v}\nu_v^{u_i}\bigr)
 \quad(v\notin S).
\]
Here $\mathcal W(I_v)$ is the span of the functions
$g\mapsto\Lambda(I_v(g)f)$ for Whittaker functionals $\Lambda$
and vectors $f$. This is the only global converse theorem used
when adjoining characters.
In particular, no assertion of irreducibility of $J_v$ is included.

\begin{proposition}\label{prop:rank-reduction}
Assume the restricted rank-$m$ assertion above.
For fixed $r,B,x$ a sufficiently large lower bound on the steps,
independent of $D$, suffices for the following. If $D$ satisfies
the test at $x$, there is an isobaric sum of rank $r$, allowing
real norm twists, with support $U(D_v)$ at every finite $v\notin S$.
Every summand is spherical wherever $D_v$ consists of unramified
characters. If all the summands are unitary, the product
of the entries of $D_v$ in every order is irreducible and generic.

\end{proposition}
\begin{proof}
\proofstep{The test for an added line}
Add $\nu_v^{-A}$ at all $v\notin S$, where $A\geq0$.
Its two products are
\[
 L_{\rm fin}(s-A,\tau),\qquad L_{\rm fin}(s+A,\tau^\vee).
\]
Indeed both factors at all places in $S$ are one, by
supercuspidality, conjugate self-duality and $M>1$.
Both products converge for $\Re s\geq A+2$.
The first is entire of polynomial strip growth. In the ordinary
functional equation put $t=1-s-A$, so $1-t=s+A$.

Upon moving the infinite factors across, their ratio and the
infinite epsilon factor depend only on $s,A$ and the common
infinite type. Equivalently the infinite multiplier is
$\epsilon_\infty(t,\tau)L_\infty(1-t,\tau^\vee)/L_\infty(t,\tau)$,
regular on this right half-plane by the standard archimedean
factors for a unitary cuspidal representation. Off $S$ the finite epsilon factors are
exactly the translated factors for the added line.

At $w\in S_1$ the local component has shift $z_w$ from $b_w$,
and at $\bar w$ it has shift $-z_w$ from the transported dual
of $b_w$. Write the two unshifted epsilon factors as
$C_v q_v^{-f_v t}$. Since $q_{\bar w}=q_w$, their shifted product is
\[
 C_w C_{\bar w}\, q_w^{-(f_w+f_{\bar w})t}
                 q_w^{-(f_w-f_{\bar w})z_w}.
\]
Thus this line satisfies the test with the same allowable dependence
on the shifts.

This computation uses no common choice of branches of
a logarithm of a Satake parameter. All powers of positive real numbers
use the real logarithm. On concatenating lists, entire functions and
multipliers multiply, integer exponents add, and the abscissa may
be taken to be the larger of the two. Polynomial strip bounds
multiply as well.

\proofstep{Padding and passage to standard modules}
Put $p=m-r$ and
\[
 L=m/2+2,\qquad C=B+L+1,\qquad A_j=C(j+1)\quad(0\leq j<p).
\]
Adjoin the $p$ lines $\nu_v^{-A_j}$ and call the result $D'_v$.
Use $H=B+|x|+\sum_{j<p}(A_j+2)$. The preceding argument gives
the test at $H+2$. This also covers $p=0$. Split each entry of $D'_v$
into its own unlinked segments and order the entire list by decreasing
real centers. The center of a segment is the mean of its support
exponents, hence is bounded in absolute value by $H$.

Multiplicativity
within each original entry preserves the two products and the
epsilon factor, with opposite shifts in the dual product.
No multiplicativity across linked segments in an irreducible
quotient is needed. The rank-$m$ assertion applies with this $H$,
which was chosen independently of the particular data.

For each $v$ some Whittaker functional gives a nonzero composition
$I_v\to\mathcal W(I_v)\to J_v$ since the images span. A simple
constituent of its nonzero image is a common subquotient of the two
finite-length modules. Consequently, with $a_{i,v}=\sigma_{i,v}\nu_v^{u_i}$,
\[
 \sum_i U(\{a_{i,v}\})=
 U(D_v)+\sum_{j<p}\{\nu_v^{-A_j}\}.                         \tag{P}
\]
This equality holds at every $v\notin S$, including ramified places.

\proofstep{Removing the same indices at all places}
Set $w_i=\Re u_i$. Every segment of $a_{i,v}$ has center $t$
with $|t-w_i|<1/2$ and length at most $m$. Its exponents are
$t-(h-1)/2,\ldots,t+(h-1)/2$ in steps of one for length $h$.
Each added line has multiplicity one in (P), and every other support
entry has exponent at distance greater than $L$ from $-A_j$.
We claim
\[
 \nu_v^{-A_j}\in U(\{a_{i,v}\})
 \ \Longrightarrow\ |w_i+A_j|<1/2
 \ \Longrightarrow\ a_{i,v}=\nu_v^{-A_j}.
\]
Indeed the segment containing the line has length one, since any
longer segment would supply a neighbor at distance one.

This gives
the first implication. Under the middle inequality, every support
exponent $e$ of $a_{i,v}$ satisfies
\[
 |e+A_j|\leq |e-t|+|t-w_i|+|w_i+A_j|
             <(m-1)/2+1<L.
\]
Only the indicated line is possible. The support is nonempty and
the line occurs once, so the representation has rank one and equals
the line.

Choose a single place outside $S$. For each $j$ select there an
index $i(j)$ containing the line. These indices are distinct since
the intervals of radius $1/2$ around the $-A_j$ are disjoint.
Their defining inequalities only involve global $w_i$, so the
second implication gives the same lines at every place outside $S$.
Deleting those indices reduces the rank by exactly $p$ and cancels
the added terms in (P). This proves the support assertion without
choosing unrelated permutations at different places.

\proofstep{Sphericity and unitarity}
When $D_v$ consists of unramified lines, so does the ordered list
defining $I_v$. Any nonzero quotient of $I_v$ has a simple quotient,
necessarily its spherical head. Exactness of taking maximal compact
invariants by averaging shows that the image in $J_v$ has a nonzero
fixed vector. By Iwasawa decomposition the maximal compact invariants
of $J_v$ identify with the tensor product of the maximal compact
invariants of its inducing factors. Indeed evaluation at the identity
identifies a fixed section with a vector fixed by the compact part of
the Levi, and extension by the induction rule gives its inverse.
All factors, in particular every retained factor, are spherical.

Now suppose every retained global member is unitary. At a fixed
$v\notin S$ all its segment centers lie in $(-1/2,1/2)$.
Two linked segments, after putting them on the same cuspidal line
and ordering the left endpoints, have both left and right endpoints
strictly increasing by positive integers. Their centers therefore
differ by at least one. Thus no two retained segments are linked.
A deleted singleton cannot link with a retained segment or another
deleted singleton, since this would require an adjacent exponent
at distance one.

The full product $J_v$ is consequently irreducible
and generic. The nonzero map $I_v\to J_v$ is now surjective, so the
standard module $I_v$ has generic head. By the generic quotient
criterion all its segments are pairwise unlinked. Dropping the
added singletons preserves this property. Regrouping the remaining
segments into the original entries of $D_v$ in any order proves
the last assertion by transitivity of normalized induction.
\end{proof}

This proves the reduction to the restricted rank-$m$ intertwiner
assertion. Section~\ref{sec:paired-conductors} supplies the test
for the original tensor datum whenever the requisite exact weak
products are available.

\subsection{From a rational Whittaker sum to the local intertwiners}
\label{sec:intertwiners}

\sectionopening{In this subsection, we pass from a Whittaker series
indexed by rational points to local intertwining operators. The
precise conclusion is Proposition~\ref{prop:semiloc}.}

We prove the representation-theoretic part of the restricted
rank-$m$ assertion. It suffices to extend one function on a
dense subgroup for each vector in a spanning set. The argument
uses a single finite place to control all real exponents of a
cuspidal constant term.

Put $T=S\cup\{\text{infinite places}\}$,
$k_T=\prod_{v\in T} k_v$, and write superscript $T$ for the
complementary adèles. Write $G=\GL_m$, $N$ for the upper
unitriangular subgroup, $e=(0,\ldots,0,1)$ and
$P_0=\{g:eg=e\}$. On $N$ use the character given by the trace
character $\psi=\psi^0$ of \eqref{eq:psi} on the sum of the first
superdiagonal entries. Let
\[
       \mathcal X=\bigotimes_{v\notin T}'\mathcal W(I_v)
\]
be the algebraic restricted tensor product with the usual
spherical Whittaker functions of value one at almost all places.
Write $R(a)\xi(g)=\xi(ga)$. All vectors in $\mathcal X$ are
smooth for $G(\A^T)$.

Here are details ensuring that the tensor product is nonzero,
including for reducible $I_v$. Each inducing block is generic.
The functions supported compactly modulo the inducing parabolic
in its open opposite cell restrict there to compactly supported
sections on $(N\cap w^{-1}Pw)\backslash N$. Here $w$ puts the
blocks in reverse order, preserving the order within each block.
The cell is open by ordinary block elimination. Its stabilizer in
$N$ is the product of the block upper unipotents.

Apply their
Whittaker functionals to the section evaluated at $wn$, multiply
by $\psi_v(n)^{-1}$ and integrate over the quotient. The integrand
is well defined, since conjugation by $w$ preserves the within-block
simple roots in their new order. This is a nonzero equivariant
functional on the cell subspace. Indeed one can take a section
supported on the stabilizer times a small compact open subgroup
of $N$, with a constant value there on the compact subgroup
having nonzero image under the block functionals.

Shrink the
subgroup to fix the value on the intersection and to kill
$\psi_v$. A vector detected by this integral remains nonzero in
the twisted coinvariants of the full induction. Otherwise it is
a finite sum of differences $R(n)f-\psi_v(n)f$. A compact subgroup
of $N$ containing the finitely many $n$ exists by conjugating
$N(\OO_v)$ by a sufficiently expanding diagonal. Averaging against
the inverse character on that subgroup kills these differences
but preserves the integral on the cell subspace. This contradiction
gives a nonzero functional on the full induction by taking a
linear functional on the twisted coinvariants.

At almost all places the modules are standard inductions of
unramified lines and $\psi_v$ has conductor zero. The nonzero
image for one functional has a nonzero maximal compact invariant,
as in the spherical head argument above. This invariant space
is one-dimensional since invariants are exact and the original
induction has one invariant line. For completeness its generator
$W$ satisfies $W(1)\ne0$. Indeed let $K=\GL_m(\OO_v)$ and
$t_\lambda=\diag(\varpi^{\lambda_i})$ for integral $\lambda$.
A nonzero $W(t_\lambda)$ requires
$\lambda_1\ge\cdots\ge\lambda_m$, by conjugating the integral
simple unipotents by $t_\lambda$.

Central translation lets us
consider only $\lambda_m\ge0$. Sum $W$ over the right $K$-cosets
of $Kt_\lambda K$. The result is a scalar times $W(1)$,
by one-dimensionality. In each decomposition $nt_\mu K$
of such a coset all $\mu_i\ge0$ and $\sum\mu_i=\sum\lambda_i$.
For every $r$ the determinant of the lower right $r$-square
corner has valuation at least the sum of the last $r$ entries
of $\lambda$, since this bound holds for all $r$-minors on
$Kt_\lambda K$. Thus contributing $\mu$ are dominated by
$\lambda$.

When $\mu=\lambda$ use the minor with index sets
$\{i,j+1,\ldots,m\}$ and $\{j,j+1,\ldots,m\}$ for $i<j$.
The same bound gives $n_{ij}\in\OO_v$. Hence all top terms
contribute exactly $W(t_\lambda)$, and at least one occurs.
If $W(1)=0$, induction on the finite dominance order for each
fixed sum forces $W(t_\lambda)=0$ for all $\lambda$.
Iwasawa decomposition gives a contradiction. Normalize $W(1)=1$.
This supplies the asserted reference functions.

\begin{proposition}\label{prop:semiloc}
Suppose $W_T$ is a continuous function on $G(k_T)$ with left
$(N,\psi_T)$ transformation and $W_T(1)\ne0$. Suppose
\[
 F(\xi)=\sum_{\delta\in N(k)\backslash P_0(k)}
                       W_T(\delta_T)\xi(\delta^T)
\]
converges absolutely for each $\xi\in\mathcal X$. For a spanning
set of $\xi$ assume the functions on $h\in G(k)$
\begin{equation}\label{eq:rational-orbit}
           F\big(R((h^T)^{-1})\xi\big)
\end{equation}
extend continuously in $h_T$ to $G(k_T)$, of polynomial growth
in $1+\|h_\infty\|+\|h_\infty^{-1}\|$ with $h_S$ in compact
sets. Then there are common unitary cuspidal representations $\sigma_i$, exponents
$u_i$ and nonzero intertwiners as in
Section~\ref{sec:class-padding} at every $v\notin T$.
\end{proposition}

\begin{proof}
The sum is well defined on the quotient by the product formula
for $\psi$. It cannot vanish identically. Indeed, representatives
are $\diag(\delta',1)$ for
$\delta'\in N_{m-1}(k)\backslash\GL_{m-1}(k)$, where $N_j$
denotes the analogous subgroup in rank $j$. Translate $\xi$
on the right by the upper unipotent with last column $(x,1)$
for $x\in(\A^T)^{m-1}$. This multiplies the term by
$\psi^T(e_{m-1}\delta' x)$, where $e_{m-1}=(0,\ldots,0,1)$
in dimension $m-1$. Average against
$\psi^T(-e_{m-1}x)$ on increasing compact additive subgroups
exhausting this space, with probability Haar measure. The
absolute majorant is the original series.

Only
$e_{m-1}\delta'=e_{m-1}$ survives, since a nonzero rational
covector gives a nontrivial character, already at one finite place
outside $T$. Such an exhaustion is obtained by allowing more
primes and successively larger denominators there. If $F$ were
zero, the smaller mirabolic sum would therefore vanish on all
$\xi$. Repeat in the upper left block. We obtain
$W_T(1)\xi(1)=0$ for all $\xi$, including directly when $m=1$.
This is impossible, since nonzero local Whittaker functions
can be translated to have nonzero value at $1$.

\proofstep{An automorphic family}
By weak approximation on matrix entries, $G(k)$ is dense in
$G(k_T)$. Thus the extensions $f_\xi$ respect every linear
relation and are defined for the entire span. For $\gamma\in G(k)$
we have
\[
 f_\xi(\gamma_T h)=f_{R((\gamma^T)^{-1})\xi}(h)
\]
by density. Hence $\Psi_\xi(g)=f_{R(g^T)\xi}(g_T)$ is left
$G(k)$-invariant, nonzero for some $\xi$, continuous, and
$\Psi_{R(b)\xi}(g)=\Psi_\xi(gb)$ for $b\in G(\A^T)$.
It has polynomial growth at infinity locally uniformly in the
finite variables, since compact sets move a smooth vector through
a finite set away from $T$.

Convolve on the right at $T$ with one smooth compactly supported
function of integral one sufficiently concentrated at $1$ to
preserve a nonzero value. Retain the notation $\Psi$.
This preserves the right action away from $T$ and gives smooth
vectors at $T$. All archimedean derivatives from the right action now have the
same polynomial growth exponent for fixed $\xi$ and finite
compact set, since they differentiate the convolution kernel.
For fixed $\xi$ there is an open compact subgroup of the group
of finite adèlic points fixing the function on the right.

\proofstep{A cuspidal coefficient}
Choose a standard parabolic $P=MU$, $M=\prod_{i=1}^j\GL_{m_i}$,
with as many blocks as possible for which some constant term
$\Psi_{\xi,P}(g)=\int_{U(k)\backslash U(\A)}\Psi_\xi(ug)\,du$
is nonzero. The whole group is allowed. Normalize the unipotent
quotient to volume one. For $M^1=\{y:|\det y_i|_\A=1\ \forall i\}$,
\[
            y\longmapsto \Psi_{\xi,P}(yg)
                 \quad\text{on }M(k)\backslash M^1
\]
is cuspidal in each block, by integration first along $U$ and
then along the additional unipotent radical of any refinement.
Rational Levi conjugation preserves the measure by the product
formula. The function has the preceding growth property, also
for derivatives in $y$, uniformly for $g$ in compact sets,
by compact representatives for the unipotent quotient and the
bounded adjoint action of $g$ there.

Here are details giving square integrability without assuming
finiteness under the center of the enveloping algebra. Use the
product Siegel sets of reduction theory, as recalled in
\cite[Thm.~5.1, pp.~22--23]{GJ} following Godement, in the
Levi. They have finite volume and cover the quotient. One can
write $y=a\omega$ with $\omega$ in a fixed compact set and $a$
a positive diagonal matrix at infinity with common positive
entries across embeddings, determinant one in each block, and
adjacent ratios within each block bounded below by a fixed
positive constant. Write $D$ for the maximum of one and all
these ratios. The entries of $a,a^{-1}$ are bounded by powers
of $D$ times constants, by multiplying ratios and using the
determinant condition.

When $D>1$ take the maximal parabolic of a block cutting at a
ratio $D$ and let $V$ be its rectangular additive radical. On
$V(k)\backslash V(\A)$ the function
$v\mapsto\Psi_{\xi,P}(v a\omega g)$ has mean zero. It is invariant
by a fixed lattice of finite adèlic translations on $V$, since
$a$ has trivial finite part and $\omega,g$ range in compact
sets. Indeed the conjugates of the right stabilizer by a compact
family contain one common open identity neighborhood.

By additive
approximation this realizes the function on a fixed real torus,
the quotient of $V(k_\infty)$ by the rational points in that
lattice. In detail any finite adèle can be moved by a rational
point into the lattice by clearing denominators and applying the
Chinese remainder theorem. We may choose a product of fractional
ideal lattices, so the diagonal rational subgroup is a full
lattice at infinity.

Commuting an archimedean derivative to the right of $a$ introduces a factor
$O(D^{-1})$, because each entry across the rectangle acquires
the reciprocal of a product of adjacent ratios including $D$.
Conjugation by $\omega g$ introduces a bounded factor. Evaluating
on compact torus representatives therefore gives a bound
$O_r(D^{C-r})$ for every derivative of order $r$, with $C$
independent of $r$. A mean-zero function on a fixed torus is
bounded by a constant times the sup norm of its gradient,
by subtracting its average and integrating along segments.

Every derivative again has mean zero. Iterating, and taking
$r>C$, bounds the original function uniformly. There are only
finitely many choices of cut, and the region $D=1$ is compact
in these coordinates. This proves the needed $L^2$ bound and
continuity in $g$ in $L^2$ by dominated convergence.

By the discrete cuspidal decomposition
\cite[(4.28)--(4.29), pp.~25--26]{GZ} project onto a single
Hilbert tensor product $\sigma=\bigotimes_i\sigma_i$ of
irreducible unitary cuspidal spaces giving a nonzero projection
for some $\xi,g$. We identify $M^1$ with the quotient by the
blockwise positive split center, extending each $\sigma_i$
trivially there. The product decomposition follows by applying
the block projections successively, using Fubini and the
vanishing of every proper block constant term. Denote the
resulting continuous family by $H_\xi(g)$. We have
\[
 H_\xi(uyg)=\sigma(y)H_\xi(g),\qquad
 H_{R(b)\xi}(g)=H_\xi(gb)
 \quad (u\in U(\A),\ y\in M^1,\ b\in G(\A^T)).
\]

\proofstep{Exponents from one finite place}
Write $a(t)$ for the blockwise positive archimedean scalar
whose $i$-th logarithmic determinant norm is $t_i$, so $t\in\R^j$.
Let $L(t)H_\xi(g)=H_\xi(a(t)g)$. These translations preserve
the displayed identities. Fix one finite $v\notin T$ and in
the $i$-th Levi block at $v$ put $z_i=\varpi_v I_{m_i}$, with
the other blocks trivial. Write $z_i=a(t_i^*)y_i$ where
$t_i^*=-m_i\log(q_v)e_i$ and $y_i$ is central in $M^1$.
Write $\sigma(y_i)=c_i$ for its nonzero scalar action.

For $g_v=1$ the map $\xi\mapsto H_\xi(g)$, with the other tensor
factors fixed, factors through the unnormalized $U(k_v)$
coinvariants at $v$. Indeed $g$ commutes with this group and
$H$ is left invariant by it. On the coinvariants of $I_v$
each $z_i$ satisfies a nonzero polynomial $Q_i$ with nonzero
constant term. Induction and the Jacquet functor preserve finite
length by \cite[Prop.~1.4, p.~171]{Zel}, and $z_i$ acts by a
nonzero scalar on each simple subquotient. Take the product
of the corresponding linear factors along a composition series.

The same polynomial works on the coinvariants of every image
under a Whittaker functional by right exactness, and hence on
their sum. Right equivariance gives
\[
                   Q_i(c_i L(t_i^*))H=0 .
\]
Indeed for $g_v=1$ right translation by $z_i^r$ moves to the
left and acts by $c_i^r L(rt_i^*)$. For general $g$ absorb its
$v$-coordinate into the vector after applying the left
translations. Thus the relation holds as an identity of maps.

The lattice generated by the $t_i^*$ has finite-dimensional
orbit span on $H$, by the polynomial relations in both positive
and negative powers. Choose a nonzero common eigenmap for this
lattice, possible by successive eigenspaces of commuting matrices.
Denote it by $H'$ and extend its eigencharacter to
$\exp(\lambda\cdot t)$ by taking logarithms on a lattice basis.
Then $e^{-\lambda\cdot t}L(t)H'$ is periodic. One of its Fourier
coefficients is a nonzero map, by evaluating at a nonzero vector
value against a continuous linear functional and using Fourier
uniqueness on the torus.

The coefficient integrals exist in
the Hilbert space pointwise and preserve continuity by compactness.
For the resulting map $H''$ we have
\[
       H''_\xi(mug)=\sigma(m)
             \prod_i|\det m_i|_\A^{s_i}\,H''_\xi(g),
\]
where $s$ is $\lambda$ plus the imaginary frequency of that
coefficient. This follows by a change of variable in the torus
integral. Right equivariance off $T$ is preserved.

\proofstep{Local maps}
At any finite $v\notin T$ fix the other tensor factors of a
pure tensor giving a nonzero value and a point $g$ with
$g_v=1$, absorbing an initial $v$-component into the vector.
For a variable local vector $\xi_v$ evaluate $H''_\xi(gx)$
at $x\in G(k_v)$. The values are smooth at $v$ as Levi vectors,
by the covariance just proved and local right invariance in
$x$ under the stabilizer of $\xi_v$. They are smooth at the
other finite places outside $T$ by the same argument.

In fact
if $J\subset G(\A^T)$ is a compact open stabilizer of the tensor,
the simultaneous Levi stabilizer contains
$M(\A^T)\cap gxJ(gx)^{-1}$, whose block determinant norms are
one by compactness. At the remaining places project the values onto compact types at infinity
and onto open compact invariants at $S$, choosing projections
preserving a nonzero value. These commute with the $v$-action.
The resulting values belong to the finite-vector module of
$\sigma$ by admissibility and the unitary decomposition above.

By restricted tensor factorization contract the factors other
than $v$ against a linear functional preserving that value.
The result is a nonzero map into smooth functions of $x$,
intertwining right translation. Its left transformation law is
that of normalized induction with exponents
\[
       u_i=s_i-\frac12\left(\sum_{h>i}m_h-\sum_{h<i}m_h\right),
\]
since the subtracted term is the exponent of $|\det m_i|$ in
$\delta_P^{1/2}$. No support restriction is needed since
$P(k_v)\backslash G(k_v)$ is compact. The same cuspidal representations and shifts
work at every place, as required.
\end{proof}

\subsection{An estimate for rational covectors}
\label{sec:cells}

\sectionopening{In this subsection, we estimate the sums over rational
vectors that occur in Proposition~\ref{prop:semiloc}. We first
separate them according to the relevant cells.}

We give a quantitative continuation argument for
\eqref{eq:rational-orbit}. It makes explicit the arithmetic
uniformity needed of an estimate obtained by analytic means.
Let $\mathcal O_S$ be the ring of elements of $k$ integral
outside $S$ at the finite places. Write $d=[k:\Q]$, $s=|S|$,
$N(D)=|N_{k/\Q}D|$ and use a maximum norm on the archimedean
coordinate space. Fix a product $\Omega$ of compact open
additive balls about zero in $k_S^m=\prod_{v\in S}k_v^m$.
The character $\psi_T$ on the additive group of $k_T$ is
trivial on diagonal $\mathcal O_S$, since the trace character
kills the local integers at all omitted places. Use normalized
finite absolute values.

\begin{lemma}\label{lem:grid}
Let $\mathcal P$ be a parameter space with continuous size
$\lambda:\mathcal P\to[0,\infty)$, and let
$c:k^m\times\mathcal P\to\C$ vanish when the $S$-coordinates
of the covector are outside $\Omega$. Take $C\ge1$, $b,M\ge0$.
There exists $\sigma_0$ depending only on $b,d,m,s$ with the
following property.

Suppose that for one $\sigma\ge\sigma_0$
and every pair of nonzero integral $D,\nu$ prime to $S$ with
$N(\nu)\le N(D)$ there are summable nonnegative weights $w_i$
of sum at most $C$, continuous $t_i:\mathcal P\to\C$, vectors
$f_i,\beta_i\in k^m$, numbers $\delta_i\ge1$ and positive
integers $m_i$ such that
\[
 m_i\le C\delta_i,\quad m_i^2\beta_i\in\mathcal O_S^m,\quad
 |f_i|_v\le C\delta_i\ (v\in S).
\]
For $\Lambda\ge2$, $\lambda(p)\le\Lambda$ assume
\[
 |t_i(p)|\le \Lambda^M N(D)^b w_i
       \big(\delta_i\max(1,\|f_i\|_\infty)\big)^{-\sigma}.
\]
Suppose for $\zeta\in\mathcal O_S^m$, $x=\zeta/D$ with
$\|x\|_\infty\le\Lambda$ and $x_S\in\Omega$ that
\begin{equation}\label{eq:cells}
 \left| c(x,p)-
  \sum_i t_i(p)\psi_T(\langle x,f_i\rangle)
                   \psi_T(\nu\langle\zeta,\beta_i\rangle)\right|
 \le C\Lambda^M N(D)^{b-\sigma}.
\end{equation}
Then $c$ extends uniquely to a jointly continuous function on
$k_T^m\times\mathcal P$, bounded by a constant times
$(2+\|x\|_\infty+\lambda(p))^M$.
\end{lemma}

\begin{proof}
Fix a rational prime $\ell$ below none of $S$. Use $X=\ell^j$,
$D=B X$ for an arbitrary fixed nonzero $B\in\OO_k$ prime to
$S$, in particular $B=1$. Estimates below may depend on $B$.
Choose
\[
 0<\epsilon<\min\{1/(8d),1/(8(s+1)),1/32\},\quad
 Y=X^\epsilon,\qquad
 \min(K/4,\epsilon\sigma)>db+(2dm+1)\epsilon+3
\]
with $K$ a positive integer. This is possible for all sufficiently
large $\sigma$. Throughout, estimates apply uniformly for
$\|x\|_\infty,\lambda(p)\le\Lambda$, $\Lambda\ge2$, $x_S\in\Omega$.
We may enlarge $\Lambda$ by a bounded factor.

Discard indices with
$\delta_i\max(1,\|f_i\|_\infty)>Y$. The error, including the
original remainder, is $O(\Lambda^M X^{db}Y^{-\sigma})$.
Each remaining character
$\theta_i(\zeta)=\psi_T(\nu\langle\zeta,\beta_i\rangle)$
factors through $\mathcal O_S^m/m_i^2\mathcal O_S^m$.
There are $O(Y^{2dm+1})$ possibilities, by summing the bound
$m_i^{2dm}$ for the size of each character group over integers
$m_i\le CY$. We show that the total contribution of the
nonidentity groups of terms in the $\nu=1$ expansion is
$O(\Lambda^M X^{-2})$.

\proofstep{Removing one character}
Fix such a nontrivial character $\theta_0$ and a prime ideal
$\mathfrak q$ outside $S$ where its primary component is
nontrivial. This means its restriction to the $\mathfrak q$
factor in the Chinese remainder decomposition of a defining
quotient is nontrivial. Choose $r$ minimal with
$N\mathfrak q^r>(CY)^{2d}$. Since $\mathfrak q$ divides some
$m_i\le CY$, $N\mathfrak q^r\le(CY)^{3d}$. Take
$\nu\equiv0\bmod\mathfrak q^r$ and
$\nu\equiv1\bmod\prod_{v\in S}\pp_v$.

Reducing a representative modulo the rational integer equal
to the norm of the product ideal gives coordinates in an
integral basis of size $O(Y^{3d})$. Use a nonzero representative,
adding that integer if needed. Thus $N(\nu)\ll Y^{3d^2}$
is at most $N(D)$ for large $X$. In the truncated expansion
for this $\nu$, every $\mathfrak q$-part is trivial since
$N(m_i^2)\le(CY)^{2d}$. The character $\theta_0$ cannot occur.

Choose an ideal $I$ supported on $S$ with $|I|_v\le(CY)^{-1}$
there and $NI\ll Y^s$, taking the least sufficient exponents.
A $\Z$-basis of $I^m$ can be chosen with archimedean size
$O(Y^s)$. Indeed for $I$ in integral coordinates, project to
the first coordinate and take a generator of the image and
a basis of the kernel recursively. Reduce the remaining
coordinates of each lifted generator by later basis vectors.
The diagonal entries are positive with product $NI$ and the
reduced entries are smaller than the corresponding diagonal
entries.

Take copies for the $m$ coordinates. Distinct truncated
characters remain distinct on $I^m$, since the ideal maps onto
every quotient modulo ideals prime to $S$ by Chinese remaindering.
The translation $\zeta\mapsto\zeta+z$, $z\in I^m$, leaves the
finite phases of $\psi_T(\langle\zeta/D,f_i\rangle)$ unchanged
by integrality. For large $X$ it also preserves membership in
$\Omega$.

On functions of $\zeta$, use the average $A$ of the translations
by $\sum_j r_j e_j$ with $0\le r_j<L=\lfloor X^{1/2}\rfloor$,
where the $e_j$ form this basis, weighting each translation
by $\theta_0(-\sum_jr_je_j)$. On a term of either truncated
expansion its multiplier differs from the average for the
finite character $\theta_i/\theta_0$ by
$O(LY^{s+1}/X)$, since $\|f_i\|_\infty\le Y$ and $B$ is fixed.

For $\theta_i\ne\theta_0$ some basis vector gives a nontrivial
root of unity of order at most $(CY)^4$, since the two characters
are killed by the respective integers $m_i^2$ and $m_0^2$.
Here $m_0$ is taken from any index giving $\theta_0$.
The geometric sum in that direction is $O(Y^4/L)$.
Thus the multiplier is within $O(X^{-1/4})$ of $1$ on the
selected group and of $0$ on all others.

Apply the polynomial
\[
 Q(A),\qquad
 Q(t)=\frac{\int_0^t z^{K-1}(1-z)^{K-1}\,dz}
             {\int_0^1 z^{K-1}(1-z)^{K-1}\,dz}.
\]
These are polynomial antiderivatives. The order-$K$ contacts
at zero and one improve both errors to $O(X^{-K/4})$.
The sum of absolute values of the translation coefficients
is bounded in terms of $K$ since $A$ has norm at most one in
that algebra. All translations used change the archimedean
covector by $O_K(LY^s/X)$, so both error estimates apply on the
slightly enlarged box. Comparing the two expansions for the
same function after applying $Q(A)$ bounds the selected group
by
\[
       O\big(\Lambda^M X^{db}(X^{-K/4}+Y^{-\sigma})\big).
\]
The series manipulations are justified by absolute convergence
with total coefficient mass $O(\Lambda^M X^{db})$. Summing
over nontrivial characters proves the claimed bound.

\proofstep{Comparison of grids}
Let $G_D(x,p)$ be the truncated trivial-character sum for
$\nu=1$, now evaluating the first phases at arbitrary $x\in k_T^m$
and setting it zero outside $\Omega$ in the finite variables.
It is continuous by locally uniform absolute convergence and
is invariant under finite translations by the local lattices
of $I^m$ at $S$. It approximates $c$ on its grid with error
$O(\Lambda^M X^{-2})$. Its archimedean derivatives of order
$K$ are bounded by $O(\Lambda^M X^{db}Y^K)$, by the same
convergence and the truncation of $\|f_i\|_\infty$.

Compare $G_X$ and $G_{BX}$ using the grid $X^{-1}\mathcal O_S^m$
common to both. For $B=\ell$ use the common ideal for the larger
cutoff $(\ell X)^\epsilon$. Changing either cutoff between
$X^\epsilon$ and $(\ell X)^\epsilon$ changes the sum by at most
$O_\ell(\Lambda^M X^{db-\epsilon\sigma})$ by the absolute tail
estimate. Thus the comparison applies to successive terms with
their own cutoffs. For any $x$ choose a numerator in $\mathcal O_S^m$
agreeing with $Xx_S$ modulo the local lattices of $I^m$. This
is the additive approximation used in the previous proof.
Translate the resulting covector by the above basis of $I^m$ divided
by $X$ to put $x_\infty$ in the corresponding fundamental
parallelepiped. In each real basis coordinate use the integer
nodes $0,\ldots,K-1$ for interpolation from the translated covector.

All grid values needed agree with the target finite precision,
and the archimedean displacement is $O_K(Y^s/X)$.
Lagrange coefficients on $[0,1]$ are bounded in terms of $K$.
In one coordinate the remainder is bounded by a constant
times the supremum of the $K$-th derivative in that coordinate,
by Taylor expansion about zero and exactness for polynomials
of degree below $K$. Applying the bounded interpolation operators
successively, and expanding the difference from the identity
as a telescoping sum, gives a total interpolation error
\[
           O\big(\Lambda^M X^{db}(Y^{s+1}/X)^K\big).
\]
It follows that $|G_X-G_{BX}|\ll_B\Lambda^M X^{-2}$.

For $B=\ell$ the estimates sum over $j$ and prove locally
uniform convergence to a continuous limit. A fixed initial
$G_X$ and the summed bounds give the stated growth exponent.
Finally any rational covector belongs to all the grids for $BX$
for some fixed $B$ prime to $S$. Choose $B$ divisible by
the denominators outside $S$ and a unit at $S$ by Chinese
remaindering. Comparison to these grids proves agreement at
the rational covector. Density proves uniqueness.
\end{proof}

\begin{lemma}[One denominator parameter suffices]\label{lem:grid-one}
Suppose the hypotheses of Lemma~\ref{lem:grid} hold for $\nu=1$ only,
with exponent $b$ and $\sigma$ at least the threshold
$\sigma_0$ attached to $2b$. Then the conclusion of
Lemma~\ref{lem:grid} holds with $2b$ in place of $b$.
\end{lemma}
\begin{proof}
Use the expansion for multiplier one at $D'=\nu D$ and
$\zeta'=\nu\zeta$. Then $\zeta'/D'=\zeta/D$ and
$\psi_T(\langle\zeta',\beta_i\rangle)
=\psi_T(\nu\langle\zeta,\beta_i\rangle)$. Since
$N(D)\le N(D')\le N(D)^2$,
\[
 N(D')^b\le N(D)^{2b},\qquad
 N(D')^{b-\sigma}\le N(D)^{2b-\sigma}.
\]
These are the coefficient and remainder bounds of
Lemma~\ref{lem:grid} for all the required multipliers.
\end{proof}

\proofstep{The precise series to be estimated}
Set $A=1+m/2$ and $d^T(\gamma)=|\det\gamma|_{\A^T}$.
Take a continuous left $(N,\psi_T)$ function $w$ on $G(k_T)$
with $w(1)\ne0$ and a continuous scalar function $\kappa$ on
$\R_{>0}$ with $\kappa(u_0)\ne0$. For each member of a
spanning set of $\mathcal X$, consider
\[
 C_\xi(r,h,u)=
 \sum_{\substack{\gamma\in N(k)\backslash G(k)\\ e\gamma=r}}
    w(\gamma_T h)\,d^T(\gamma)^A
       \kappa(u\,d^T(\gamma))\,\xi(\gamma^T),
   \qquad r\in k^m,\quad h\in G(k_T),\quad u>0 .
\]
For $r=0$ set the sum to zero. Here are sufficient analytic
conditions for the restricted converse after its Euler identities
are given.
\begin{enumerate}

\item The displayed series converges absolutely.
\item For $h_S$ in each prescribed compact open set, the series
is supported on a fixed compact set in the finite coordinates of the covector
and satisfies Lemma~\ref{lem:grid} with $p=(h,u)$ and size
$1+\|h_\infty\|+\|h_\infty^{-1}\|+u+u^{-1}$. The constants can
depend on $\xi$ and this compact set. The exponent $\sigma$
must meet the lower bound there for the corresponding $b$.
\end{enumerate}
Indeed put $D(h)=|\det h|_T$ and
\[
      W_T(h)=w(h)D(h)^{-A}\kappa(u_0/D(h)).
\]
This gives absolute convergence of $F$ in
Proposition~\ref{prop:semiloc} by taking $r=e,h=1,u=u_0$ and
extending linearly.

For $h\in G(k)$ substitute $\delta=\gamma h$.
Then $e\delta=e$ exactly when $e\gamma=e h^{-1}$, and the
product formula gives $d^T(h)=D(h_T)^{-1}$. Thus
\[
 F(R((h^T)^{-1})\xi)
   =D(h_T)^{-A}\, C_\xi(eh^{-1},h_T,u_0/D(h_T)).
\]
Use the extension given by Lemma~\ref{lem:grid} at
$eh_T^{-1}$ on the right. Both $D(h_T)$ and its reciprocal
grow at most polynomially in the archimedean height on the
specified sets. This proves precisely the continuity and growth
in \eqref{eq:rational-orbit}. In particular the conclusion holds
if one can prove these bounds and construct $w,\kappa$ from the
restricted Euler identities. That implication is an additional
analytic problem. The proof above does not assume uniformity
of the intertwiners or common cuspidal data in advance.

\paperpart{An integral identity on unitary groups}\label{part:unitaryid}

\section{An integral identity on a unitary group}
\label{sec:unitary-kernels}

\sectionopening{In this section, we deduce the estimates of
Section~\ref{sec:cells} from an integral identity on a unitary group.
We describe the resulting series in Proposition~\ref{prop:unitary-series}.}

We now deduce the two conditions just stated from a more
explicit analytic hypothesis. In this reduction the first kernel
detects the desired covector and the second supplies slowly varying
coefficients. The saving on the first side comes from a rational
minor or from a nonzero difference of two covectors. On the second
side the same minors control both the frequency and its
denominator. The strategy of averaging a unitary identity is
due to \textit{constantterm} \cite{CT}. We give the estimates with one
affine height on a list of exterior powers.

Write $k^+$ for the real subfield, use a bar for conjugation,
put $M=2m+1$, $E=dm$, and keep $A=1+m/2$. Let $J_j$ be the
$j$ by $j$ antidiagonal identity and put $J=J_m$. Use the
unitary group
\[
 U(k^+)=\{g\in\GL_M(k):g J_M\,{}^t\bar g=J_M\},
 \qquad
 \iota(a)=\diag(a,1,J\,{}^t\bar a^{-1}J).
\]
Write $U_T$ for the same equations over $k_T$, with conjugation
interchanging the coordinates in each split pair. Write $V$ for
the upper unitriangular subgroup of $U$ and
$\ell(v)=\sum_{i=1}^m v_{i,i+1}$.
Thus $\ell$ is additive on $V$ and $\psi_T\ell$ restricts to
the specified character on $\iota(N(k_T))$.

Write $g_{i,*}=(g_{i1},\ldots,g_{iM})$. For $0\le j\le m+1$ put
\[ R_j(g)=\bigwedge_{i=M-j+1}^{M} g_{i,*},\qquad R_0(g)=1 . \]
Use the maximum norm
$r_{j,v}$ of its coordinates at finite places and their
Euclidean norm $r_{j,v}$ at each complex place, with ordinary
complex modulus there. Define
\[
 \theta_v(g)=\prod_{j=1}^m
   \max\left(\frac{r_{j,v}(g)}{r_{j-1,v}(g)},
             \frac{r_{j-1,v}(g)}{r_{j,v}(g)}\right),\qquad
 \Theta(g)=\prod_{v\mid\infty}\theta_v(g).
\]
For rational $\gamma$ put
$P(\gamma)=\prod_{v\notin T}r_{m,v}(\gamma)$.
Write $e_*$ for the middle coordinate column of length $M$.
Write $(L,y,Z)=(\gamma_{ij})_{i>m+1,\,1\le j\le M}$ with block widths
$m,1,m$. When $\det L\ne0$ put
\[
     B(\gamma)=L^{-1}(L,y,Z),\qquad b(\gamma)=L^{-1}y .
\]

\proofstep{The identity and local conditions}
Fix nonnegative numbers $B_0,B_1$. Choose $\Sigma$ sufficiently
large in terms of $B_0,B_1,d,m,|S|$ and then $K$ sufficiently
large in terms of these data and $\Sigma$. The following are
hypotheses on functions, with no regularity in the level required.

\begin{enumerate}
\item There are continuous $W_+,W_-$ on $U_T$ transforming on
the left by $\psi_T\ell$ on $V_T$, with
$|W_\pm(g)|\ll\Theta(g)^{-K}$. Where either function is nonzero,
$r_{j,v}(g)\asymp1$ for $v\in S$ and $1\le j\le m+1$.
Take $g_0\in U_T$ with $W_+(g_0)\ne0$ and a continuous
$\kappa$ on $\R_{>0}$ nonzero at some $u_0>0$. The function
$W_+$, the point $g_0$ and $\kappa,u_0$ are common to the
vectors below.

\item For every $\xi$ in a spanning set of $\mathcal X$, for
all positive integers $l$ divisible by a fixed level depending
on $\xi$, there are functions $K_\pm(l,\gamma,x)$ continuous in
$x>0$, $\gamma\in U(k^+)$. Assume that for all $g\in U_T$, $x>0$,
\begin{equation}\label{eq:unitary-series}
 \sum_\gamma W_+(\gamma_Tg)K_+(l,\gamma,x)
   =\sum_\gamma W_-(\gamma_Tg)K_-(l,\gamma,x).
\end{equation}
The sums are over representatives of $V(k^+)\backslash U(k^+)$.
The first summand is invariant under a change of representative.
One can take fixed representatives on the second side.
We prove absolute convergence below.

\item For either sign $s=\pm1$ assume
\begin{equation}\label{eq:unitary-finite}
 |K_s(l,\gamma,x)|\ll x^{s\Sigma}P(\gamma)^{-\Sigma-A}
                \left(\prod_{v\notin T}\theta_v(\gamma)\right)^{B_1}.
\end{equation}
When the kernel is nonzero, at each $v\notin T$ there is a column
$z_v$ with $\|z_v-e_*\|_v\le |l|_v$ for which the last $m+1$
entries of $\gamma z_v$ equal those of $e_*$. Also
\[
 r_{m+1,v}(\gamma)=r_{m,v}(\gamma),\qquad
 |l|_v r_{j-1,v}(\gamma)\le C_v r_{j,v}(\gamma)
       \quad(1\le j\le m),
\]
where $C_v\ge1$ is one almost everywhere. On the minus side
nonvanishing requires $\det L\ne0$. The constants, including
the $C_v$, can depend on $\xi$ but are uniform in $l,\gamma,x$.

\item There are $V_l>0$ with $V_l^{-1}\ll l^{E}$ such that for
$a\in G(k)$,
\begin{equation}\label{eq:first-cell}
 K_+(l,\iota(a),x)=
  V_l\,d^T(a)^A\,\kappa(xd^T(a))\,\xi(a^T)\,
  {\bf1}_{\psi_T(l\,ea\cdot c)=1\ \text{for all } c\in\OO_k^m}.
\end{equation}
For positive integers $q$ prime to $S$, the action
$\xi((qa)^T)=\omega(q)\xi(a^T)$ has
$0<|\omega(q)|\le q^{EB_0}$. For the modules of
Section~\ref{sec:class-padding} one can take $B_0=H$. Indeed
at $v\notin T$ the absolute central exponent is bounded by
$mH$, and $\prod_{v\notin T}|q|_v=q^{-d}$.
\end{enumerate}

\begin{proposition}\label{prop:unitary-series}
Under these hypotheses take $w(h)=W_+(\iota(h)g_0)$. Then the
series $C_\xi$ converges absolutely and satisfies both
conditions following its definition, including the estimates of
Lemma~\ref{lem:grid}. Consequently the intertwiners of the
restricted converse exist.
\end{proposition}

\begin{proof}
Throughout the proof implicit constants can depend on a fixed
compact set for the finite $T$-coordinates of the translating
element. We first prove a summable estimate uniform in the level.

\proofstep{Counting rational classes}
Set
\[
 \mathcal H(\gamma)=
 \prod_{v\nmid\infty}\max_{0\le j\le m+1}r_{j,v}(\gamma)
 \prod_{v\mid\infty}\max_{0\le j\le m+1}r_{j,v}(\gamma)^2.
\]
The tuple of exterior products through $m+1$ is constant on
the classes in the sum and separates them. Indeed if two tuples
agree, $\gamma'_{M,*}=\gamma_{M,*}$. Descending induction gives
\[ \gamma'_{i,*}-\gamma_{i,*}\in\langle\gamma_{j,*}:j>i\rangle,\qquad i\ge m+1 .\]
Thus $\gamma'\gamma^{-1}$ has zeros below the diagonal and ones on it
for $i\ge m+1$. By the unitary pairing its upper left block is the reversed conjugate
inverse transpose of the lower right block. This is upper
unitriangular too, as required.

There is an $L_0$ depending only on $m,d$ with
$\sum_\gamma\mathcal H(\gamma)^{-L_0}<\infty$. To see this, the
finite part of the height is the norm of the ideal of common
denominators of the tuple. That positive integer clears them,
since it kills the quotient by the ideal. If $\mathcal H\le Y$,
there are at most $Y$ choices of the integer and the resulting
integral entries have archimedean norm at most $Y^2$. In a fixed
integral basis each entry has $O_k((1+Y)^{2d})$ possibilities,
by invertibility of the matrix of embeddings. This gives a
polynomial count with exponent depending only on $m,d$.
Summation on dyadic intervals proves the assertion.

\proofstep{A bound for one term}
For $g\in U_T$ put
\[
 Y(g)=1+\|g_\infty\|+\|g_\infty^{-1}\|,\qquad
 \mathcal R(\gamma,g)=P(\gamma)
   \prod_{v\in S}r_{m,v}(\gamma_Tg)
   \prod_{v\mid\infty} r_{m,v}(\gamma_Tg)^2 .
\]
For a nonzero summand put $\Theta_*=\Theta(\gamma_Tg)$.
At each finite $v\notin T$, iterating the ratio bound gives
$\max_{0\le j\le m+1}r_{j,v}\le(C_v/|l|_v)^m r_{m,v}$.
For $t=r_{j,v}/r_{j-1,v}$ one has
$\max(t,t^{-1})\le (C_v/|l|_v)^2 t$. Multiplication gives
\[
 P\gg l^{-E},\qquad
 \prod_{v\notin T}\theta_v(\gamma)\ll l^{2E}P,\qquad
 \mathcal H(\gamma)\ll
       l^E P\,Y(g)^{d(m+1)}\Theta_*^2 .
\]
For the last inequality use the support bounds at $S$ after
translation and undo $g$ by exterior multiplication by $g^{-1}$.

At infinity $r_{j,v}(\gamma_Tg)\le\theta_v(\gamma_Tg)$ for
$j\le m$ by telescoping, and $r_{m+1,v}=r_{m,v}$. Indeed the
complementary minor formula for the inverse pairs the coordinates of
$R_{m+1}$ with those of $R_m$, up to signs,
conjugation and a determinant of modulus one. This proves the
claimed archimedean bound. Also $\mathcal R\ll P\Theta_*^2$.

Write $C_0=L_0+B_1$, $\sigma=\Sigma-C_0>0$ and
$B_2=E(2B_1+A+L_0)+d(m+1)L_0$. We obtain
\begin{equation}\label{eq:one-cell-term}
 \left|W_s(\gamma_Tg)K_s(l,\gamma,x)\right|
 \ll x^{s\Sigma}(lY(g))^{B_2}
 \mathcal R(\gamma,g)^{-\sigma}
 \Theta_*^{-\sigma}\mathcal H(\gamma)^{-L_0}.
\end{equation}
In fact after \eqref{eq:unitary-finite} the remaining power of
$P$ is $P^{-\sigma-L_0-A}$. Use $\mathcal R\ll P\Theta_*^2$
on the first part, the estimate for $\mathcal H$ on the
second and $P\gg l^{-E}$ on the third. It suffices to take
$K\ge3\sigma+2L_0$. In particular $B_2$ is independent of
$\sigma$.

\proofstep{Three lower bounds}
For an integral column $c\in\OO_k^m$ put
\[
 n(c)=\begin{pmatrix}
 I_m&2c&-2c\,{}^t\bar c J\\
 0&1&-2\,{}^t\bar c J\\
 0&0&I_m
 \end{pmatrix}.
\]
Multiplication with $J_M$ verifies that this lies in $V(k^+)$.
It and its inverse are integral. Write $\delta=\gamma n(c)$,
$g=n(c)_T\iota(qI_m)g'$ for a positive rational integer $q$
prime to $S$. Since $n(c)$ acts isometrically on all finite
exterior powers, $P(\delta)=P(\gamma)$. Multiplication by
$g'$ loses at most a constant times $Y(g')^E$ in a lower
bound for $\mathcal R$, by applying the inverse exterior
power and using compactness at $S$.

We claim
\begin{align}
 \mathcal R(\gamma,g)&\gg Y(g')^{-E}q^{-E},
      \label{eq:minor-general}\\
 \mathcal R(\gamma,g)&\gg Y(g')^{-E}q^{-E+d}
       &&\text{if }(L,y)\ne0,
      \label{eq:minor-middle}\\
 \mathcal R(\gamma,g)&\gg Y(g')^{-E}q^E
   \Delta(\delta)\max(1,\|b(\delta)\|_\infty/q)
       &&\text{if }\det L\ne0,
      \label{eq:minor-open}
\end{align}
where $\Delta(\delta)=\prod_{v\nmid\infty}\|B(\delta)\|_v$,
using the maximum of the entries. Each factor is at least one
by the identity block. Indeed choose a nonzero coordinate
of $R_m(\delta)$. Its contribution to the product of
the finite norms and squared complex norms is one by the
product formula. Multiplication by $\iota(qI_m)$ at $T$
does not alter the $S$-norms and multiplies the chosen minor
at infinity by $q^{a-b}$ for $a$ first-block and $b$ last-block
columns.

This yields \eqref{eq:minor-general}. The first two
blocks of $\delta$ are $(L,y+2Lc)$, so if $(L,y)\ne0$ we can
start with a nonzero column from these two blocks and extend
to a basis of columns. This gives \eqref{eq:minor-middle}.
Finally in the open case use $\det L$ and the minors replacing
just one of its columns. Their ratios to $\det L$ are the
entries in the other blocks of $B(\delta)$ up to sign.
For the middle column the ratio after scaling at infinity is
$b_i(\delta)/q$. Taking maxima separately at every place and
using the product formula for $\det L$ gives \eqref{eq:minor-open}.
With $q=1,c=0$ the first bound proves absolute convergence in
\eqref{eq:unitary-series} by \eqref{eq:one-cell-term}, locally
uniformly in $g,x$.

\proofstep{The middle coordinate}
For $\gamma$ with $(L,y)=0$, orthogonality of $\gamma_{m+1,*}$
to $\gamma_{i,*}$ for $i>m+1$ gives $\gamma_{m+1,*}=(0,z,*)$, with
$z\bar z=1$. If the first summand is nonzero, the support
condition for $z_v$ gives $|z^{-1}-1|_v\le |l|_v$ off $T$.
Indeed the bottom right block is invertible, so the last $m$
coordinates of $z_v$ vanish. At $S$ the ratio
$r_{m+1,v}(\gamma)/r_{m,v}(\gamma)=|z|_v$ is bounded above
and below whenever $g_S$ remains in a compact set. At infinity
$|z|=1$.

Thus $z=1$ for every sufficiently divisible $l$.
Otherwise the product formula for $z^{-1}-1$ gives
$1\ll\prod_{v\notin T}|l|_v$, impossible after adding a
sufficiently high fixed power of a prime below none of $S$ to
the required divisibility. This applies uniformly for
$g=n(c)_T\iota(qI_m)g'$ with $g'_S$ in a fixed compact set,
since all the other factors are integral with integral inverse
at $S$.

With $z=1$ the class has a representative $\iota(a)$, unique
up to left multiplication of $a$ by $N(k)$. Indeed the upper
left and lower right blocks are paired inverse transposes as
above, and removing the resulting diagonal leaves an element
of $V$. The same calculation for the quotient of two
representatives proves the uniqueness assertion.

For $g'$ as above and $a\in G(k)$ one has
\begin{equation}\label{eq:covector-arch-bound}
   \|ea\|_\infty\ll Y(g')\Theta(\iota(a)g').
\end{equation}
Also $ea$ lies in a fixed compact box at $S$ whenever
$W_+(\iota(a)g')\ne0$. To see both assertions consider the
ratio of the norms of the last $m-1$ and last $m$ exterior
products. It is the norm of the linear functional on the
span of $(\iota(a)g')_{i,*}$, $i>m+1$, taking the first of them to one
and the others to zero. At infinity this follows by orthogonal
projection.

At a finite place take a basis of the saturated
integral lattice of that span and extend to an integral basis
of the ambient lattice. In those coordinates the assertion
is the cofactor formula with the maximum norm. For $\iota(a)$
the functional is the first column of $J\,{}^t\bar aJ$ on
the bottom coordinates, with norm that of $\overline{ea}$.
Right translation by $g'$ can decrease this norm by at most
the operator norm of $g'$.

Use the ratio bound from $\theta_v$
at infinity and the bounds on the support of $W_+$ at the
places of $S$, a set stable by conjugation. This proves the
claims. In particular $C_\xi(r,h,u)$ vanishes outside a fixed
$S$-box for $g'=\iota(h)g_0$ with $h_S$ in a fixed compact set.

Absolute convergence of the series at any rational $r$ now
follows by taking $g=g'$, $x=u$ and $l$ sufficiently divisible
that $lr\in\OO_k^m$. The terms for $\gamma=\iota(a)$ with
$ea=r$ in the first series of \eqref{eq:unitary-series}
are exactly those of the series multiplied by $V_l$, by
\eqref{eq:first-cell}. The zero covector contributes nothing since
$a$ is invertible.

\proofstep{Choice of level and averaging}
Take $D,\nu$ as in Lemma~\ref{lem:grid}, $X=N(D)$ and
$r=\zeta/D$. Take a positive integer $q$ prime to $S$ with
$X\le q\ll X$, for instance a power of a fixed suitable prime.
Choose $l_0$ imposing the fixed divisibilities above and put
\[
 l=l_0 q N(D)N(\nu),\qquad
 g'=\iota(h)g_0,\qquad
 x=u/q^E,\qquad \rho=V_l^{-1}q^{-EA}\omega(q).
\]
In particular $lq\ll X^4$, $l/(Dq\nu)\in\OO_k$ and
$lr/q\in\OO_S^m$, since each nonzero integral element divides
its norm.

Average \eqref{eq:unitary-series} at
$g=n(c)_T\iota(qI_m)g'$ after multiplication by
\[
                \rho\,\psi_T(-2r\cdot c/q)
\]
over a set $\mathcal D_l$ of representatives of
$(\OO_k/l\OO_k)^m$ of archimedean size $O_k(l)$, obtained
in an integral basis. In particular $Y(g)\ll l^2 q Y(g')$.
Throughout this average suppose the parameter size of
$(h,u)$ and $\|r\|_\infty$ are at most $\Lambda\ge2$ and
$r_S$ lies in the chosen box. Thus $Y(g')\ll\Lambda$.

For $\gamma=\iota(a)$, conjugation of $n(c)$ by $\iota(a)$
gives a member of $V$ with $\ell$ equal to $2ea\cdot c$.
Thus the average gives the factor
\[
     \frac1{|\mathcal D_l|}\sum_{c\in\mathcal D_l}
                \psi_T(2(ea-r/q)\cdot c).
\]
For a nonzero first kernel the character descends to the
finite quotient by \eqref{eq:first-cell} and $lr/q\in\OO_S^m$.
The average vanishes unless
$\psi_T(2(ea-r/q)\cdot c)=1$ for every integral $c$.
For $ea=r/q$ the indicator in \eqref{eq:first-cell} is one.
Putting $a'=qa$ in these terms gives $ea'=r$,
$d^T(a)=q^E d^T(a')$ and
$\xi(a^T)=\omega(q)^{-1}\xi((a')^T)$. Thus the contribution
of exactly these terms, with the multiplier $\rho$, is
$C_\xi(r,h,u)$. This verifies in particular the signs of the
dilation in $x$ and the central factor in $\rho$.

\proofstep{Discarding the other first terms}
If a surviving term for $\iota(a)$ has $ea\ne r/q$, put
$t=ea-r/q$. Each coordinate of $2t$ lies in
$\different_k^{-1}\OO_S$ by the character condition. Indeed
the character on $k$ at $T$ is the inverse of the product at
the omitted places. One can test any single omitted place by
Chinese remaindering at the finitely many places of possible
nontriviality on $\OO_k$. The annihilator of the local integers
is the inverse different.

At $S$ the covector $t$ is bounded, because
$q$ is a unit there, $r_S$ is bounded and
$W_+(\iota(qa)g')\ne0$. The product formula for one nonzero
coordinate therefore gives $\|t\|_\infty\gg1$. It follows from
\eqref{eq:covector-arch-bound} that
\[
 q\ll\|qea\|_\infty+\|r\|_\infty
      \ll\Lambda\Theta(\iota(qa)g').
\]
The final $\Theta$ is unchanged by left upper unipotents, so
it equals $\Theta_*$ in the summand. Thus in
\eqref{eq:one-cell-term} the two inverse powers for these
classes give at most
$O(\Lambda^{(E+1)\sigma}q^{E\sigma-\sigma})$
by \eqref{eq:minor-general}. All first terms with $(L,y)\ne0$
satisfy the same bound by \eqref{eq:minor-middle}, since
$d\ge1$.

For clarity take
\[
 B_3=3B_2+E(1+B_0+C_0),\qquad
 M_0=B_2+(E+1)\sigma+\Sigma .
\]
In the first sum $x^\Sigma=u^\Sigma q^{-E\Sigma}$
cancels $q^{E\sigma}$ with a saving. Since
$|\rho|\ll l^E q^{EB_0}$, the total absolute error after
averaging each rational class and summing is at most
\[
 \ll \Lambda^{M_0}(lq)^{B_3}q^{-\sigma}
       \sum_\gamma\mathcal H(\gamma)^{-L_0}
 \ll \Lambda^{M_0} X^{4B_3-\sigma}.
\]
The estimate uses exact cancellation before taking absolute
values for the characters with zero average.

\proofstep{The second terms and their denominators}
Index the second sum by $i=(c,\gamma)$, keeping only
$K_-(l,\gamma,\cdot)$ not identically zero. Write
$\delta=\gamma n(c)$ and put
\[
 t_i(h,u)=\frac{\rho}{|\mathcal D_l|}
    W_-(\gamma_Tg)K_-(l,\gamma,u/q^E),\qquad
 f_i=-b(\delta)/q,\quad
 \beta_i=b(\gamma)/(Dq\nu),\quad \delta_i=\Delta(\delta).
\]
The coefficients are continuous. Since
$b(\delta)=b(\gamma)+2c$, the phase is exactly
\[
 -2r\cdot c/q=r\cdot f_i+\nu\zeta\cdot\beta_i .
\]
By \eqref{eq:minor-open} and \eqref{eq:one-cell-term},
\[
 |t_i|\ll \Lambda^{M_0} X^{4B_3}
    \frac{\mathcal H(\gamma)^{-L_0}}{|\mathcal D_l|}
    \left(\delta_i\max(1,\|f_i\|_\infty)\right)^{-\sigma}.
\]
Indeed $x^{-\Sigma}=u^{-\Sigma}q^{E\Sigma}$ now leaves
$q^{EC_0}$ after the saving $q^{-E\sigma}$, precisely the
allowance in $B_3$. The weights given by the fraction,
multiplied by a fixed constant, have bounded sum independently
of $D,\nu$.

Finally $B(\delta)=B(\gamma)n(c)$, so the two matrices have
the same maximum norm at every finite place. In particular
$\|f_i\|_v\le\delta_i$ for $v\in S$. The integer
$m_i=\Delta(\delta)$ is the norm of the common denominator
ideal of $B(\gamma)$ and clears its entries. Off $T$ the
column $z_v$ satisfies $B(\gamma)z_v=0$. Hence
\[
 \|b(\gamma)\|_v
   =\|B(\gamma)(e_*-z_v)\|_v
   \le \|B(\gamma)\|_v |l|_v .
\]
As $Dq\nu$ divides $l$, this gives even
$m_i\beta_i\in\OO_S^m$. All conditions of
Lemma~\ref{lem:grid} follow with $b=4B_3$, $M=M_0$.
Crucially $B_3$ was fixed before choosing $\Sigma$.
This proves the proposition by the preceding argument for rational covectors
and Proposition~\ref{prop:semiloc}.
\end{proof}

This calculation leaves the production of
\eqref{eq:unitary-series} with the indicated local data from
the restricted Euler identities. In particular the nonzero
first weight must work simultaneously for a generating family.
The estimates just proved require no positivity of either
series and no prior automorphy of the data $I_v$.

\proofstep{Reduction to finitely many vectors}
In the preceding proposition it suffices to use finitely many
vectors determined by the family $I_v$. We give the reduction
also for the conditions on the series alone.

For products of segments in \emph{any} order the Whittaker
functional is unique up to scalars, by the derivative calculation
in \cite[\S1.4, p.~8, paragraph before Prop.~1.3]{Mat}. Changing the
nontrivial additive character amounts to diagonal conjugation.
Thus $\mathcal W(I_v)$ is the nonzero image of a single map
from $I_v$. In a finite-length module with simple head, every
vector with nonzero image in the head generates, since each
proper submodule lies in a maximal one and the radical is the
unique maximal submodule.

Choose such a vector of $I_v$ and
take its image in $\mathcal W(I_v)$. This image is cyclic,
irrespective of the kernel of the Whittaker map. At almost all
places we can and do take the normalized spherical Whittaker
vector. Indeed the spherical line of $I_v$ maps onto the
spherical line in its head by exactness of compact invariants,
and normalization in the Whittaker image was proved in
Section~\ref{sec:intertwiners}.
The restricted product $\xi_0$ of these cyclic vectors is
cyclic for $G(\A^T)$, since an arbitrary pure tensor differs
from it at just finitely many places.

Take a compact open stabilizer $J_0$ of $\xi_0$. Determinant
identifies the double quotient
\[
        G(k)^T\backslash G(\A^T)/J_0
         \ \longrightarrow\
     k^\times\backslash(\A^T)^\times/\det J_0 .
\]
Here $G(k)^T$ means the diagonal image away from $T$.
Surjectivity follows by taking diagonal matrices. For
injectivity, adjust a representative on the left by a rational
diagonal and on the right by an element of $J_0$ to make the
determinants agree. The remaining left ratio belongs to
$\mathrm{SL}_m(\A^T)$. The rational special linear group
is dense there.

Indeed at any finite set of places outside $T$
write each target as a product of elementary matrices by Gaussian
elimination, concatenating the lists and prescribing zero for
the parameters at the other places. Approximate each parameter
by a rational element integral at all remaining places off $T$.
For this approximation clear the listed denominators by an
integer and use Chinese remaindering, imposing divisibility of
the numerator also at every extra prime of that integer.
The resulting rational product is integral elsewhere.

In rank
one there is no ratio to approximate. By density the left
ratio can be absorbed by a rational matrix and the conjugate
of $J_0$. The right quotient is finite by ideal class finiteness
\cite[Thm.~4.4]{Milne}, since the omitted primes only quotient
the ideal class group further and $\det J_0$ has finite index
in the product of the remaining unit groups.

Take representatives $a_j$ and use only $\eta_j=R(a_j)\xi_0$.
Their rational translates span $\mathcal X$. For every
$\gamma,h\in G(k)$ one has
\[
 F(R((h^T)^{-1})R(\gamma^T)\eta_j)
       =F\big(R(((\gamma^{-1}h)^T)^{-1})\eta_j\big).
\]
If the conditions on the series hold for each $\eta_j$, the substitution
in the definition of $C_{\eta_j}$ proves absolute convergence
of the right side term by term for every rational $h$. This
also gives absolute convergence of $F$ on every vector by
linearity. The extension and growth properties pass to all
rational translates by the displayed formula.

This proves the
reduction. In the hypotheses on the series one may even fix
$u=u_0/D(h)$ and restrict the covectors to any compact open box
containing all $eh_S^{-1}$ for the finite compact set in use.
Apply Lemma~\ref{lem:grid} to the product with the indicator
of that box, with parameter $h$ alone. On overlaps the orbit
extensions agree by rational density.

\subsection{The finite sections and the Mellin kernels}
\label{sec:unitary-sections}

\sectionopening{In this subsection, we specify the local sections at
finite places and calculate the Mellin transforms used in
Proposition~\ref{prop:unitary-series}.}

The support, denominator and size hypotheses in
Proposition~\ref{prop:unitary-series} can all be checked before
summing over rational points. We do so explicitly. The exponent
in a Whittaker bound must be fixed before choosing a contour.
Only the implicit constants may depend on the inducing data and
the individual nonspherical vectors.

\begin{lemma}\label{lem:whitt-size}
Let $F$ be nonarchimedean with residue cardinality $Q$,
uniformizer $\varpi$, and nontrivial additive character trivial on $\OO_F$.
Let $I$ be an induction of essentially discrete blocks of total
degree $m$ with real centers bounded in modulus by $H$. For a
Whittaker function $W$ of $I$, put $a_\lambda=\diag(\varpi^{\lambda_i})$
and $|\lambda|_1=\sum_i|\lambda_i|$. There is $B_*$ depending
only on $m,H$ with
\[
   |W(a_\lambda)|\le C_W Q^{B_*|\lambda|_1},\qquad
   W(a_\lambda)\ne0\ \Longrightarrow\
          Q^{\lambda_{i+1}-\lambda_i}\le C_W\quad(i<m).
\]
The constant is uniform on bounded subsets of any fixed
finite-dimensional subspace.

It can be taken to be one for
the normalized spherical function on unramified lines and a
conductor-zero character.
\end{lemma}
\begin{proof}
Right invariance under a compact open group and left equivariance
on the simple root subgroups give the second assertion. It
suffices to prove the first for one functional applied to one
vector, say $W(g)=\Lambda(I(g)f)$, and then use a finite basis.

For $j<m$ set $z_j=\diag(\varpi I_j,I_{m-j})$. On the
unnormalized coinvariants at the cut $j$, $z_j$ satisfies a
polynomial with nonzero roots of modulus at most $Q^{mH+m^2}$.
Indeed use finite length and normalized adjunction
\cite[Props.~1.1(b), 1.4, pp.~170--171]{Zel}.
Each distinct root occurs on a simple quotient of the
coinvariants, by projecting to the corresponding generalized
eigenspace and taking a simple quotient there. On normalizing,
this quotient gives a nonzero map from $I$ to induction from
the two quotient blocks.

A simple subquotient of the image
has the support on both sides by
\cite[(2.2.9)--(2.2.10), pp.~23--24]{Wed}. Thus all the real
exponents in the two supports are bounded in modulus by
$H+(m-1)/2$ on expanding segments. The first block central
value has modulus at most $Q^{j(H+(m-1)/2)}$. Undoing the
normalization contributes at most $Q^{j(m-j)/2}$. This proves
the bound. One may use the polynomial obtained by multiplying
the scalar linear factors on a composition series.

Write $D_j$ for this monic polynomial. The vector
$D_j(I(z_j))f$ is a finite sum of differences under the upper
rectangular radical at the cut. After applying
$\Lambda I(a_\lambda)$ all differences vanish whenever
$\lambda_j-\lambda_{j+1}$ is sufficiently large, independently
of the other gaps. Indeed the only entry of the rectangle
seen by the character is the $(j,j+1)$ entry, multiplied by
$\varpi^{\lambda_j-\lambda_{j+1}}$. Thus, in the coordinates
$\lambda_m,\lambda_j-\lambda_{j+1}$, each gap sequence obeys
the fixed recurrence $D_j$ beyond a fixed threshold.
The coordinate $\lambda_m$ acts by the central character,
of modulus at most $Q^{mH|\lambda_m|}$.

The other coordinates
are bounded below on the support. Iterating the recurrences
reduces the values to those on a fixed finite box with
$\lambda_m=0$. More explicitly, powers $t\ge0$ of each
companion matrix are bounded by
$O_{I}(Q^{(mH+m^2+1)t})$ by its Jordan form, with the
polynomial in $t$ absorbed in $Q^t$. The sum of positive gaps
is at most $2|\lambda|_1$. This proves the assertion with an
exponent depending only on $m,H$.

For uniformity in the spherical case write $K_0=\GL_m(\OO_F)$.
First take dominant $\lambda$ with $\lambda_m\ge0$.
If $\lambda\ne0$ choose $j$ with $\lambda_j>\lambda_{j+1}$,
setting $\lambda_{m+1}=0$. Then $\mu=\lambda-{\bf1}_{[1,j]}$
is still dominant and nonnegative. The right $K_0$-cosets in
$K_0 z_j K_0$, allowing $z_m=\varpi I_m$, have representatives
$n a_{{\bf1}_I}$ with $|I|=j$ and $n$ upper unitriangular
integral. Indeed the image lattices lie between $\varpi\OO_F^m$
and $\OO_F^m$. Echelon bases of their reductions, using the
last nonzero coordinate as pivot, lift to these representatives,
with the nonpivot columns equal to $\varpi e_i$. The number
of lattices is at most $Q^{m^2}$ by counting spanning lists
modulo $\varpi$. Each possible $I$ occurs.

The characteristic function of the double coset with compact
volume one acts on the spherical line by a scalar of absolute
value at most $Q^{mH+2m^2}$. Evaluate on the inducing spherical
section of value one at the identity and sum over the indicated
representatives. Each value is bounded by $Q^{mH+m^2}$ by
the inducing characters and the square root of the modulus.
On evaluating the same operator on $W$ at $a_\mu$, the
unipotent phases all equal one by dominance of $\mu$.

The terms are $W(a_{\mu+{\bf1}_I})$, vanishing for
nondominant indices. For $I=[1,j]$ these are $W(a_\lambda)$,
with positive integral multiplicity. All other indices have
strictly smaller $h(\lambda)=\sum_i(m+1-i)\lambda_i$.
Induction from $W(1)=1$ therefore gives
\[
             |W(a_\lambda)|\le Q^{(mH+2m^2+1)h(\lambda)}.
\]
For general dominant $\lambda$ subtract $\lambda_m$ from all
coordinates and restore the central character. The new
$h$ is at most $m(m+1)|\lambda|_1$. This finishes the proof,
for instance with $B_*=(m+1)^2(mH+3m^2+3)$.
\end{proof}

\proofstep{A local integral}
Fix a finite place $v^+$ of $k^+$ away from $S$ and put
$F=k^+_{v^+}$, $\mathcal E=k\otimes_{k^+}F$. Thus
$\mathcal E$ is a split pair or an unramified quadratic field.
Bars denote its involution, $|\cdot|_{\mathcal E}$ the product
of the normalized absolute values at $v\mid v^+$, and
$\chi=\prod_{v\mid v^+}\psi_v$ the character of $\mathcal E$.
It kills $\OO_{\mathcal E}$, with possibly larger conductor
lattice at primes of the different. Let $H'$ be the even
unitary group fixing $e_*$, written inside $U(F)$.

It preserves
the hyperbolic form on the other coordinates. Its upper Siegel
radical consists of the matrices $n_H(Y)$ with sole off-diagonal
block $Y$ in the top right, $YJ+J\,{}^t\bar Y=0$. Put
$K_U=U(\OO_F)$ and $K_H=H'\cap K_U$, using the indicated
integral matrices and their integral inverses. Write $K_l$
for the kernel of reduction modulo $l\OO_{\mathcal E}$ in
$K_U$, interpreted as $K_U$ when $l$ is a unit.

For a parameter $z$ with $\Re z=\Sigma$ let $f_z(h)(a)$ be
a smooth section on $H'$ taking Whittaker functions on
$\GL_m(\mathcal E)$ as values, with character $\chi$ and rule
\begin{equation}\label{eq:section-rule}
  f_z(\iota(b)n_H(Y)h)(a)=
       |\det b|_{\mathcal E}^{z+m/2} f_z(h)(ab).
\end{equation}
Assume right invariance by $K_l\cap H'$. Extend $f_z$ to
$\widetilde f_z$ on $U(F)$ by $f_z(h)$ on $hK_l$ and zero
elsewhere. This is well defined by the invariance. Choose
$\theta\in\OO_{\mathcal E}$ with $\theta+\bar\theta=1$.
In the split case use $(1,0)$.

In the field case lift an
element of residue trace one and divide by its trace, a unit.
This works at residue characteristic two as well. Put
\[
 u(y)=\begin{pmatrix}
 I_m&y&-\theta y\,{}^t\bar y J\\
 0&1&-{}^t\bar yJ\\
 0&0&I_m
 \end{pmatrix},
 \qquad
 I_z(g)=\int_{\mathcal E^m}
         \widetilde f_z(u(y)g)(1)\chi(-ey)\,dy ,
\]
where $\OO_{\mathcal E}^m$ has volume one. A different choice
of $\theta$ changes $u(y)$ by a left $n_H(Y)$, leaving the
integrand unchanged. Multiplication verifies
$u(y)u(y')\in n_H(\cdot)u(y+y')$ and
$\iota(b)u(y)\iota(b)^{-1}=u(by)$.

We give the evaluation, including convergence. At $\iota(a)k$
with $k\in K_H$, use $y=ay'$ in the integral. Membership
$u(y')k\in H'K_l$ is equivalent to $y'\in l\OO_{\mathcal E}^m$.
Indeed the inverse applied to $e_*$ must be congruent to $e_*$
modulo $l$ in the integral lattice, and
$u(y')^{-1}e_*=(-y',1,0)^t$. Conversely $u(y')\in K_l$
for such $y'$ and $k$ normalizes $K_l$. By \eqref{eq:section-rule}
and integration of the remaining character,
\begin{equation}\label{eq:local-eval}
 I_z(\iota(a)k)=
 |l|_{\mathcal E}^m|\det a|_{\mathcal E}^{z+A}
    f_z(k)(a)\,
    {\bf1}_{\chi(l\,ea\cdot c)=1\ \text{for all } c\in\OO_{\mathcal E}^m}.
\end{equation}
Here $A=1+m/2$, since $dy=|\det a|_{\mathcal E}dy'$.
The sign in the character does not affect its annihilator.

Every $h\in H'$ is a product of a Siegel parabolic element
and $k\in K_H$. Indeed the span of $h_{i,*}$ for $i>m$ in the
hyperbolic space is maximal isotropic. Its intersection with
the unimodular integral lattice is a direct summand of rank
$m$ over each factor, by saturation. A basis of this summand
has integral dual vectors for the pairing by unimodularity.
With the dual vectors ordered for identity pairing, subtract
$\theta$ times their Hermitian Gram matrix times the isotropic
basis from the list of dual vectors.

This makes their mutual
Gram matrix zero because $\theta+\bar\theta=1$. Reversing
one basis gives the antidiagonal pairing. The resulting
matrix is integral with integral inverse and has the specified
maximal isotropic subspace. Its removal on the right gives the asserted
parabolic. Applying triangular elimination over each valuation
ring to the Levi block now gives
$h=v_0\iota(t)k$ with $v_0\in V(F)\cap H'$ and $t$ a
diagonal of uniformizer powers.

If the integrand is ever nonzero then $u(y_0)g=h j$ for some
$h\in H'$ and $j\in K_l$. Hence $g=v_1\iota(t)k j$ with
$v_1\in V(F)$. To reduce the integral to \eqref{eq:local-eval}
use the rule $I_z(vg)=\chi(\ell(v))I_z(g)$ for $v\in V(F)$.
For $v=u(y_0)$ this is translation in $y$. For $v=n_H(Y)$
it follows from commutation and \eqref{eq:section-rule}.
For $v=\iota(n)$, $n$ upper unitriangular, change $y$ to
$n y'$ and use $en=e$ and the Whittaker law on the values.
These elements generate $V(F)$, as one sees by removing
the top left block and then the middle column. All changes
of variables carry compact supports to compact supports.
Thus the reduction proves compact support in $y$ and the
formula at general $g$. Right $K_l$-invariance is immediate.

\proofstep{Consequences of the evaluation}
Suppose the $f_z(k)$, as $k\in K_H$ and $\Re z=\Sigma$ vary,
lie in a bounded subset of a fixed finite-dimensional span of
products of Whittaker functions as in Lemma~\ref{lem:whitt-size}.
The factors are indexed by $v\mid v^+$. Take normalized
spherical sections and conductor-zero characters almost
everywhere. This condition allows both the original and dual
data and permutation of conjugate places. From the displayed
decomposition with $I_z(g)\ne0$ one obtains the following.

\begin{enumerate}
\item The column $z_v$ required in the kernel hypotheses is
the component of $j^{-1}e_*$. Indeed $k$ and $\iota(t)$ fix
$e_*$ and the last $m+1$ coordinates of $v_1e_*$ have the
required values. The exterior norms $r_{j,v}$ are unchanged
by $v_1$ on the left and $kj$ on the right. In particular
$r_{m+1,v}=r_{m,v}$ and
\[
        r_{i,v}/r_{i-1,v}=|\bar t_i|_v^{-1}\qquad(1\le i\le m).
\]
The indicator in \eqref{eq:local-eval} bounds $|lt_m|_v$
by the radius of the annihilator of the integers.
Lemma~\ref{lem:whitt-size} bounds $|t_i/t_{i+1}|_v$,
using a finite spanning list if necessary. Iterating and
using the conjugate place gives $|l|_v r_{i-1,v}\le C_v r_{i,v}$
with $C_v=1$ almost everywhere.

\item At the places above $v^+$ one has
\[
 \prod_{v\mid v^+}r_{m,v}=|\det t|_{\mathcal E}^{-1},
 \qquad
 \prod_{v\mid v^+}\theta_v
   =\prod_{v\mid v^+}\prod_i\max(|t_i|_v,|t_i|_v^{-1}).
\]
Consequently
\[
 |I_z(g)|\le C_{v^+}
     \prod_{v\mid v^+}r_{m,v}(g)^{-\Sigma-A}
                        \theta_v(g)^{B_*}.
\]
Here $C_{v^+}=1$ for the specified spherical data.
When $l$ is a unit and the data are spherical with
conductor-zero character the integral equals one on $K_U$,
by \eqref{eq:local-eval} and right invariance.

\item At one place $v^+$ impose on the minus section that,
on its support, the lower $m$ by $M$ block of the embedded $h$ has the form
$L_h(I_m,0,\beta)$ with $L_h$ invertible and $\beta$
bounded independently of $z,h$. If $I_z(g)\ne0$, for some
$y_0$ we have $u(y_0)g=h j$ with $f_z(h)(1)\ne0$.
Choose the level sufficiently divisible at this place.
The first $m$ columns of $(I_m,0,\beta)j$ then differ from
the identity by a matrix of norm strictly less than one.
Thus the lower left block of $g$ is invertible. For a rational
point nonvanishing of its determinant at this one completion
implies nonvanishing over $k$.
\end{enumerate}

\proofstep{Passing to two contours}
We state exactly which identity remains to be proved by
global analysis. For signs $s=\pm1$ write
$z_s=s\Sigma+\ii t$, $t\in\R$. On the two lines use the
sections just described, denoting their local integrals by
$I_{s,v^+}(z_s,g)$, with parameter \emph{$s z_s$} in
\eqref{eq:section-rule}. In particular the real part in that
rule is positive on \emph{both} lines. Write
\[
 \mathcal I_s(z_s,\gamma)
      =\prod_{v^+\text{ away from }T} I_{s,v^+}(z_s,\gamma)
\]
with $l$ fixed. Assume pointwise continuity along each line of
the sections, with one common level of invariance along the
line before increasing $l$.

For a fixed vector $\xi$ the sections,
exceptional sets, bounds on compact values and scalar
multipliers are independent of $l$. Only the congruence
subgroup used for extension varies with $l$.
The product has only finitely many
factors different from one for fixed $l,\gamma$, by integrality
almost everywhere. The local evaluation proves continuity
along each line as well. Take a pure tensor
$\xi=\otimes'_{v\notin T}\xi_v$ as above, and suppose
\[
 \prod_{v^+\text{ away from }T}
      f_{+,v^+}(z_+,1)(a)=p(z_+)\,a_\xi^{z_+}\,\xi(a^T)
             \qquad(a\in G(k)),
\]
where $a_\xi>0$ may depend on $\xi$ and $p$ is a common
nonzero exponential polynomial, a finite sum of $c b^z$ with
$b>0$.

In the product $a$ is evaluated in each local Levi.
The finite exceptional set may depend on $\xi$.
Choose continuous integrable multipliers $h_s(t)$ with
$h_+$ common and not identically zero. Assume the functions
$W_\pm$ and the nonzero value $W_+(g_0)$ in
Section~\ref{sec:unitary-kernels}. The remaining identity is
\begin{equation}\label{eq:contours}
\begin{aligned}
 &\sum_{\gamma} W_+(\gamma_T g)
   \int_\R h_+(t)y^{z_+}\mathcal I_+(z_+,\gamma)\,dt\\
 &\hspace{12mm}=
   \sum_{\gamma} W_-(\gamma_T g)
   \int_\R h_-(t)y^{z_-}\mathcal I_-(z_-,\gamma)\,dt
       \qquad(g\in U_T,\ y>0).
\end{aligned}
\end{equation}
Use the same rational classes as before. The assertion is for
all sufficiently divisible $l$ and the finitely many chosen vectors $\xi$.

\begin{corollary}\label{cor:unitary-contours}
With these local conditions and \eqref{eq:contours}, the
restricted converse conclusion of Section~\ref{sec:class-padding}
holds.
\end{corollary}
\begin{proof}
Use the integrals in \eqref{eq:contours} with $y=x/a_\xi$ for
$K_s(l,\gamma,x)$. Their bounds and continuity follow by
integration of the estimates above, with $B_1=B_*$.
For each $\xi$ the scalar $a_\xi^{-s\Sigma}$ is fixed.
Left equivariance of the first kernel has character
$\prod_{v\notin T}\psi_v\ell$ on rational $V$, inverse to the
one on $W_+$. At $\iota(a)$ the product of the indicators in
\eqref{eq:local-eval} equals the indicator in \eqref{eq:first-cell}
by the product formula for the additive character and Chinese
remaindering at the finite exceptional primes.

Also
\[
 V_l=\prod_{v\notin T}|l|_v^m\ge l^{-E},\qquad
 \kappa(u)=\int_\R h_+(t)p(z_+)u^{z_+}\,dt .
\]
This gives \eqref{eq:first-cell} with the same $\kappa$ for
all the chosen vectors, even when the $a_\xi$ differ.
The multiplier $p(z_+)$ is bounded on the line and its zeros
are isolated. Thus $h_+(t)p(z_+)$ is integrable and nonzero
on some open interval. Its Fourier transform cannot vanish
identically. Indeed convolution with the Gaussians
$\epsilon^{-1}e^{-\pi t^2/\epsilon^2}$ would then be zero by
the Gaussian integral and Fubini, whereas at every continuity
point these convolutions tend to the original function by
splitting the integral into a neighborhood and its complement.
Taking $u=e^x$ shows $\kappa(u_0)\ne0$ for some $u_0>0$.
The proposition and the finite generation argument apply.
\end{proof}

\subsection{The archimedean and split test functions}
\label{sec:unitary-tests}

\sectionopening{In this subsection, we choose test functions at
infinity and at the prescribed split places. Lemma~\ref{lem:determinant-cut}
will be used in Section~\ref{sec:unitary-unfolding}.}

We construct the weights used in \eqref{eq:contours}. This
step explains why the regularity threshold at infinity can be
imposed before choosing the data off $S$. All pairings of
Whittaker functions below are bilinear, with inverse characters
on their two arguments.

\proofstep{Infinite places}
At an infinite place of $k^+$, choose the indicated embedding
$\phi$ of $k$. Write $\chi=\psi_\phi\ell$ on the real
unipotent group, with $\psi_\phi$ the local character of $k$.
It is nondegenerate, since each of the $m$ simple coordinates
can vary freely in $\C$ and the real trace pairing on $\C$
is nondegenerate. Put
\[
 \lambda_i=c_\phi+d_\phi(m-i),\qquad 0\le i\le2m .
\]
This is the indicated highest weight plus the half sum of
positive roots of $\GL_M$. The real unitary group has signature
$(m+1,m)$.

There is a $\chi^{-1}$-generic discrete series
$\sigma_\phi$ of infinitesimal character $\{\lambda_i\}$
by \cite[Appendix~A, pp.~41--42, in particular Thm.~A.2 and
the odd-rank description following it]{Atobe}, which reviews
results of Langlands, Shelstad and Vogan, the genericity criterion
being Vogan's. The parameters
are strictly decreasing integers and the two compact signatures
alternate in their decreasing order. The group has just one
Whittaker datum up to conjugacy. Its contragredient $\pi$ is
$\chi$-generic, by complex conjugation of a unitary realization.

For each prescribed $K>0$, if $d_\phi$ is sufficiently large
in terms of $K,m$ there is a nonzero smooth right compact-finite
Whittaker function $w_\phi$ in $\pi$ such that
\begin{equation}\label{eq:arch-decay}
               |D w_\phi(g)|\ll_D\theta_\phi(g)^{-K}
\end{equation}
for every right differentiation $D$. Here compact-finite
refers to the maximal compact subgroup preserving the ordinary
positive Hermitian norm. We prove the estimate and the claimed
uniform choice of step.

Use the matrix coefficient $b(g)=\langle\pi(g)v,v'\rangle$
with compact-finite vectors, the inner product linear in the
first variable. Write $L(g)=1+\|g\|+\|g^{-1}\|$ in operator norm.
For any prescribed $D_0>0$ one has
\[
                     |D b(g)|\ll_{D,v,v'}L(g)^{-D_0}
\]
for every such coefficient once the step is large enough.
Indeed restrict to $\mathrm{SU}(m+1,m)$. It is connected,
semisimple with finite center, and the restriction remains
irreducible and square integrable because the full group is
its product with the compact scalar circle, acting by scalars.
The half sum of positive roots is integral.

The common shift
$c_\phi$ disappears on restriction, and the absolute value
of pairing the Harish-Chandra parameter with any root is at
least $d_\phi$ when roots have squared length two. For a root
$\alpha$ of type $A_{M-1}$,
$\frac14\sum_\beta|(\alpha,\beta)|=M-1$ by counting roots
with a shared index. Thus for any fixed $a>0$,
$d_\phi\ge a(M-1)$ permits the bound
$\Xi(g)^{1+a}$ times a polynomial in the norm of the Cartan
projection by \cite[III.3, Thm.~1, p.~84]{Milicic}.
The estimate on $\Xi$ in \cite[\S3, estimate~2, p.~7]{Wallach}
bounds it by $e^{-\rho(H)}$ times a polynomial in $1+\|H\|$
on the closed positive Cartan chamber.

Here $\rho$ is the
half sum of positive restricted roots with multiplicities.
It is positive on the intersection of the chamber with the
unit sphere, as the simple roots span. Also $\log L(g)\ll
1+\|H\|$ by the Cartan decomposition in the defining
representation. Increasing $a$ gives the claim. Right
differentiation merely replaces $v$ by another compact-finite
vector, by finite dimensionality of the adjoint translates of
each enveloping algebra element.

By \cite[Thm.~37, pp.~30--31]{Wallach} a nonzero Whittaker
functional on this discrete series can be realized by some
compact-finite $v'$ as
\[
         v\longmapsto\int_{V(\R)}
              \langle\pi(n)v,v'\rangle\chi(n)^{-1}\,dn .
\]
Here the theorem concerns continuous functionals on smooth
vectors of an irreducible square-integrable representation.
One may choose compact-finite $v$ on which this value is
nonzero. In fact translates by the maximal compact group
of any smooth vector with nonzero value give a continuous
scalar function there, detected by a compact matrix
coefficient by Peter--Weyl. Averaging against it gives such
a $v$. Use the displayed integral at $\pi(g)v$ for $w_\phi(g)$.

For the decay write $g=n_0 a k_0$ in the upper triangular
Iwasawa decomposition with $a$ positive diagonal and $k_0$
unitary. This also follows by orthogonalizing the covectors $g_{i,*}$
in decreasing order of $i$. In fact $g g^*$ has a unique factorization
$b b^*$ with $b$ upper triangular with positive diagonal.
The involution $x\mapsto J_M(x^*)^{-1}J_M$ fixes $g$ and
preserves both triangular and unitary factors, so by uniqueness
it fixes $b$ and $k_0=b^{-1}g$. Write $a$ for the diagonal of
$b$.

If $A_0$ is its largest entry, then
$\theta_\phi(g)\le A_0^m$ and $L(na)\ge A_0$ for every
$n\in V(\R)$. Also $L(n)\ll L(na)A_0\ll L(na)^2$.
Some negative power $L(n)^{-b_0}$ is integrable on $V(\R)$.
Indeed in upper triangular unipotent logarithm coordinates
Haar measure is Lebesgue measure by the triangular multiplication
law ordered by superdiagonal, and the finite logarithm polynomial
bounds all coordinates by a fixed power of $L(n)$.
Taking $D_0\ge mK+2b_0$ and absorbing $n_0$ by translation
in the integral proves \eqref{eq:arch-decay}.

The same bounds
on compact neighborhoods justify differentiation. The function
is integrable modulo $V(\R)$ for sufficiently large $K$.
For example the absolute integral is bounded by that of
$|b|$ on the group by disintegration, and the latter is finite
by \cite[III.3, Corollary, p.~84]{Milicic} with $p=1$, a
criterion due to Trombi--Varadarajan and Hecht--Schmid.

Take the product $W_\infty$ of these functions. The right
Harish-Chandra module generated by each factor is that of
$\sigma_\phi^\vee$, since the Whittaker map is nonzero on the
irreducible module. Both signs will use this same $W_\infty$.

\proofstep{A split finite place}
At $w\in S_1$ project $U(k^+_{w^+})$ to the $w$ factor
$\GL_M(k_w)$, with $w^+$ below $w$. The other component is
the reversed inverse transpose. Thus the character induced by
$\psi_T\ell$ has positive coefficients on the first $m$ simple
roots and negative coefficients on the last $m$, in terms of
$\psi_w$. This follows by taking the first superdiagonal of the
inverted upper unitriangular matrix. Denote the character by
$\chi$. Write $N_M$ for the upper unitriangular group,
$D(g)=\ord_w\det g$, and $\rho=b_w$.

Choose a Whittaker function $B$ on $\rho^\vee$ of character
$\chi$ with $B(1)\ne0$, possible by genericity of the
supercuspidal and diagonal conjugation. For $j\in\Z$ put
\[
                 B_j(g)={\bf1}_{D(g)=j}B(g).
\]
These functions have compact support modulo $N_M$. In fact
for the finitely many translates by a maximal compact group
modulo the right stabilizer, use triangular decomposition and
write diagonal entries as powers of a uniformizer. Successive
valuation gaps are bounded below by the simple root argument
of Lemma~\ref{lem:whitt-size} and above by the vanishing of
each proper Jacquet module.

For the latter express the vector
itself as finitely many differences for the corresponding
rectangle, and use the same large-gap argument as in that
lemma. The sum of the valuations is $j$, so only finitely
many diagonals occur. Moreover the cyclic right module of
$B_j$ has zero coinvariants for every proper parabolic radical.
Indeed express the vector of $B$ as a sum of differences for
that radical and then cut by $D=j$. The cut commutes with
all these translations, whose determinants are one.

This
argument also works for every right translate, with the new
cut and vector. Equivalently for any such radical a sufficiently
large compact subgroup of it has averaging operator killing
the given cut function. One can enclose the elements occurring
in the differences in a single compact subgroup by conjugating
integral unipotents by a diagonal in a suitable basis. This last
description also proves the assertion inside the cyclic module.

\begin{lemma}\label{lem:determinant-cut}
For any smooth irreducible $\sigma$ of $\GL_M(k_w)$ and any
Whittaker function $W$ of inverse character consider
\[
 J_j(W,B)=\int_{N_M\backslash\GL_M(k_w)}
                         W(g) B_j(g)\,dg .
\]
Every $J_j$ vanishes unless $\sigma=\rho\nu_w^z$ for some
$z\in\C$. If $\sigma=\rho\nu_w^z$ and the integer $b$ satisfies
$\alpha^b=1$ for every unramified self-twist
$g\mapsto\alpha^{D(g)}$ of $\rho$, then
\begin{equation}\label{eq:det-cut}
               J_b(W,B)=q_w^{-bz}J_0(W,B).
\end{equation}
\end{lemma}
\begin{proof}
Vary both vectors with their Whittaker functionals
fixed. The bilinear forms are invariant under simultaneous
translation by $\ker D$. Translation by an element with $D=1$
defines an operator $T_0$ on such forms and
$T_0 J_j=J_{j+1}$ by a change of variable.

Its $M$-th power
acts by the nonzero ratio of the central characters on a
uniformizer, since that power of the translating element differs
from the scalar uniformizer by an element of $\ker D$.
Consequently the orbit span is a sum of eigenspaces. A nonzero
form of eigenvalue $\alpha$ gives an intertwiner from $\sigma$
to $\rho\otimes\alpha^{D(\cdot)}$ by currying in the second
variable. The resulting functionals are smooth since vectors
in the first variable have open stabilizers. Irreducibility and
smooth biduality give the claimed twist restriction. When
$\sigma=\rho\nu_w^z$, all eigenvalues differ from $q_w^{-z}$
by self-twists, proving \eqref{eq:det-cut}.
\end{proof}

In particular, if a global test with those local shifts exists,
the exponent $k_w$ in Section~\ref{sec:class-padding} annihilates
the self-twists in this sense. Vary the single choice of $z_w$
by a self-twist in the functional equation. Its Euler functions
are unchanged, and nonzero as meromorphic functions by the
convergent Euler product far to the right. Comparison proves
the assertion. The same reasoning applies to any other
prescribed monomial in the shifts which is independent of their
realization. This accounts for the importance of requiring the
equations for \emph{every} choice of the shifts.

\subsection{Unfolding and the precise use of the Euler equations}
\label{sec:unitary-unfolding}

\sectionopening{In this subsection, we unfold the global integral and
identify the precise functional equations needed for
Proposition~\ref{prop:restricted-euler}.}

We reduce \eqref{eq:contours} to a statement about the lift of
a generic unitary cuspidal representation and a pair of local zeta identities.
We first prove the estimates needed for this reduction.

\proofstep{Quotient measures away from the prescribed set}
Use the notation of Section~\ref{sec:unitary-sections} at $v^+$.
Write $V_H=V\cap H'$, $J'=K_l$, $J'_H=K_l\cap H'$.
Normalize all four local Haar measures on $U,H',V,V_H$ to
give the integral points volume one and use quotient measures.
For bounded smooth $W$ with character inverse to that of
$I_z$, let $W^{J'}$ be its right probability average. Put
$c_l=\vol_U(J')/\vol_{H'}(J'_H)$.

For $\Sigma>B_*+3m/2+1$,
\begin{align}
 \int_{V\backslash U}W(g)I_z(g)\,dg
   &=c_l\int_{V_H\backslash H'}W^{J'}(h)f_z(h)(1)\,dh ,
      \label{eq:local-unfold}\\
 \int_{V\backslash U}|I_z(g)|\,dg
   &=c_l\int_{V_H\backslash H'}{\bf1}_{\rm ann}(h)
                         |f_z(h)(1)|\,dh ,
      \label{eq:local-abs}
\end{align}
where the indicator at $\iota(t)k$ is that of
\eqref{eq:local-eval}, extended by left $V_H$-invariance. The
last integral need only be used on the support of $f_z(h)(1)$.
There the indicator is independent of choices by
\eqref{eq:local-eval}. Equivalently, use uniformizer powers
for $t$, determined by the successive exterior norms in each factor.

Here is a proof avoiding any unbounded auxiliary integral.
The map from $V_H\backslash H'/J'_H$ to
$V\backslash VH'J'/J'$ is a bijection. In fact for
$h=\iota(t)k$, $k\in K_H$, write the general element of $V$
as $v_Hu(y)$. By the local calculation,
$u(y)h\in H'J'$ exactly when $y\in t l\OO_{\mathcal E}^m$,
and then $u(y)h\in hJ'$. This proves injectivity and also
\[
 \vol_V(V\cap hJ'h^{-1})
 =|\det t|_{\mathcal E}|l|_{\mathcal E}^m
                \vol_{V_H}(V_H\cap hJ'_Hh^{-1}).
\]
Indeed the measure $dv_H\,dy$ is Haar by the multiplication
rules for $u(y)$ and the determinant-one action of the Levi
unipotent on $y$, with the stated normalization by integral
points.

The quotient volume of the coset $VhJ'$ is
$\vol_U(J')/\vol_V(V\cap hJ'h^{-1})$, by integrating the
indicator of $hJ'$. The analogous formula holds in $H'$.
These volume ratios cancel the extra determinant and level
powers in \eqref{eq:local-eval}. Also $W^{J'}(h)$ vanishes
if the annihilator condition fails, by translating by $u(y)$
for the same $y\in tl\OO_{\mathcal E}^m$. This proves the two
formulas on each double coset, using the right average in the
first one.

For absolute convergence the volume of
$V_H\iota(t)K_H$ in $V_H\backslash H'$ is
\[
              \prod_{i=1}^m |t_i|_{\mathcal E}^{-(2m+1-2i)} .
\]
Indeed conjugation by $\iota(t)$ acts on the upper unipotents
of the Levi with exponents $m+1-2i$. On the Siegel radical,
after using $YJ$ as skew Hermitian coordinate, each off-diagonal
pair gives $|t_i t_j|_{\mathcal E}$ and a diagonal coordinate
gives $|t_i|_{\mathcal E}$ by the norm to $F$. This adds $m$
to every exponent. The resulting product is the volume of
the stabilizer before taking the reciprocal.

At a good place all valuations $\lambda_{v,i}$ of $t_{i,v}$
are nonnegative on the indicated support, by the annihilator
condition on the last entry and the gap bounds above it.
The zero tuple contributes one to \eqref{eq:local-abs}.
By the volume calculation, \eqref{eq:section-rule} and
Lemma~\ref{lem:whitt-size}, each other tuple contributes at most
\[
           \prod_{v\mid v^+} q_v^{-(\Sigma-B_*-3m/2+1)
                                      \sum_i\lambda_{v,i}} .
\]
Take $\Sigma\ge B_*+3m/2+1$. Summing the geometric series in
at most $2m$ coordinates gives an excess $O_m(Q_{v^+}^{-2})$, where $Q_{v^+}$
is the residue cardinality downstairs. At the other places the
same inequalities give fixed lower bounds for every valuation
for fixed $l$.

Translating the lower bounds to zero only changes
the implicit constant in the geometric sums. All estimates are
uniform along each contour. This proves absolute convergence
of both integrals, since the integrand on the right of
\eqref{eq:local-unfold} vanishes off the indicated support.
The product of the absolute bounds is finite by comparison
with $\sum_p [k^+:\Q] p^{-2}$ in the tail.

\proofstep{The global sums}
Use the subscript $+$ for the functions $B_0$ at all places
of $S_1$ and the subscript $-$ for $B_{b_w'}$, where the
integers $b_w'$ will be specified below. Thus
$W_s=W_\infty\prod_{w\in S_1}B_{s,w}$. They satisfy the
required conditions at $T$. Indeed the cut functions are
compactly supported modulo $N_M$, and all bottom exterior
products are invariant under left multiplication by upper unitriangular matrices,
also in the conjugate factor. The first function is nonzero
at the identity.

Form the two sides $\mathcal P_s(g,y)$ of \eqref{eq:contours}
on $U(\A_{k^+})$ by replacing the arguments by $\gamma_Tg_T$
and $\gamma^{T}g^{T}$ at the respective sets of places.
Both summands are invariant under changing representatives
by $V(k^+)$, by the global character law. Each $\mathcal P_s$
is a classical cuspidal automorphic form for fixed $y,l$.
We give details of the regularity and the vanishing of its
constant terms.

Take
\[
 Y_{\A}(g)=Y(g_T)\prod_{v\nmid\infty}
                   \max(1,\|g_v\|_v,\|g_v^{-1}\|_v)
\]
using both factors at split places. In the proof of
\eqref{eq:one-cell-term} take $P$ and the finite $\theta_v$
at $\gamma g_v$. The same proof applies
with $Y_{\A}(g)$ throughout. In fact to recover the rational
exterior coordinates at finite places one loses at most
$\max(1,\|g_v^{-1}\|_v)^{m+1}$ at $v$, by exterior multiplication.
In \eqref{eq:minor-general} for $q=1,c=0$ use the full translated matrix
and recover a nonzero rational minor in the same way,
losing at most $O(Y_{\A}(g)^E)$.

This bounds every summand
before integration by a fixed polynomial in $Y_{\A}(g)$
times $|h_s(t)| y^{s\Sigma}\mathcal H(\gamma)^{-L_0}$.
The same bound applies to every right derivative at infinity
by \eqref{eq:arch-decay}, with constants depending on the
derivative. It follows that the sums are smooth and of
uniform moderate growth. They have a common open compact
right stabilizer at finite places, are compact-finite at infinity
and transform under the center of the enveloping algebra
according to the infinitesimal character of
$\otimes_\phi\sigma_\phi^\vee$, with one $\phi$ per conjugate
pair. This follows by applying the right differential operators
to $W_\infty$. The center of $U$ has no split part over $k^+$.

At any $w\in S_1$, the radical of a proper $k^+$-parabolic
becomes a proper parabolic radical of $\GL_M(k_w)$.
The map from the local cut function to $\mathcal P_s$ commutes
with right translations there. At a fixed point $g$, integration
of $\mathcal P_s(ug,y)$ over the rational quotient of that
radical is invariant under right translation of $\mathcal P_s$
by $g^{-1}u_0g$ for any element $u_0$ of the radical at $w$,
by the substitution $u\mapsto uu_0$. The quotient is compact,
as follows by successive additive quotients of the unipotent
radical. The vanishing of the local coinvariants proved above
now gives zero. This is where nonemptiness of $S_1$ is used.

We may consequently test equality against pure finite vectors
$\varphi$ in irreducible cuspidal summands, by integration of
$\mathcal P_s\varphi$ without conjugation. Indeed cuspidal
automorphic forms are bounded and the finite vectors decompose
algebraically by \cite[(4.22), (4.28)--(4.29), pp.~24--25]{GZ}.
The groups here are connected reductive. The algebraic tensor
factorization in \cite[Thms.~3.7, 3.12 and 3.15]{GZ} applies
with the indicated central ideal at infinity. More specifically
one can take the summands of the complex conjugates of the two
forms.

Both original forms are images of the same irreducible
archimedean module by varying the vector in $W_\infty$, since
all the preceding estimates and the constant term argument
hold throughout that module. Thus every summand tested in
this way has archimedean module $\otimes_\phi\sigma_\phi$.
To see the last claim project onto a summand of the algebraic
decomposition and contract the finite tensor factors against
a functional retaining a nonzero vector. This gives a nonzero
map of irreducible archimedean modules. Complex conjugation
takes each unitary module to its contragredient.

Unfold against such a $\varphi$. Put $\Psi=\psi\ell$ on the
adelic radical $V$ and write
\[
 W_\varphi(g)=\int_{V(k^+)\backslash V(\A_{k^+})}
                  \varphi(vg)\Psi(v)\,dv ,
\]
using probability measure. This function transforms by
$\Psi^{-1}$ and is bounded. The unfolded integral is, up to
a common positive measure constant,
\begin{equation}\label{eq:unfolded-global}
 \int_\R h_s(t)y^{z_s}\!
 \int_{V(\A_{k^+})\backslash U(\A_{k^+})}
   W_\varphi(g) W_s(g_T)
       \prod_{v^+\text{ away from }T} I_{s,v^+}(z_s,g_{v^+})
              \,dg\,dt .
\end{equation}
In fact the absolute integral after replacing $\varphi$ by
its supremum is finite by \eqref{eq:local-abs}, compactness
modulo the radical on the determinant slices, integrability
of $W_\infty$ modulo the radical and integrability of $h_s$.

For the restricted product exhaust by integral cosets outside
increasing finite sets. The good integral coset has measure
one on the quotient and the local absolute integral on it is
one. The convergent product of the bounds thus proves absolute
integrability by monotone convergence. This justifies the
sum, changes of variables and Fubini in the unfolding.

\proofstep{Remaining transfer and local zeta hypotheses}
Only the following assertions about the spectrum in
\eqref{eq:unfolded-global} will be needed. They are stated as
hypotheses. The Euler functions here are those of the prescribed
standard modules $I_v$ paired with the global test, with the
same shifts as in Section~\ref{sec:class-padding}.

\begin{enumerate}
\item For each cuspidal summand $\sigma$ with the preceding
infinity module, a nonzero global Whittaker coefficient of
character $\Psi^{-1}$ and
$\sigma_{w^+}\simeq b_w\nu_w^{z_w}$ on the chosen split
factors, suppose there is a test $\tau$ with the prescribed
infinity type and these same local components at $w$.
When $\sigma$ is fixed, the choice of $\tau$ is fixed
independently of the realization of the shifts.

\item Choose the two local sections as in
Section~\ref{sec:unitary-sections} for each of the finitely many
vectors $\xi$. Require common nowhere vanishing normalizing functions
$\ell_{s,v^+}(z_s)$ on each of the corresponding lines,
continuous there with
$\sum_{v^+}\sup_t|\ell_{s,v^+}(z_s)-1|<\infty$ away from a
fixed finite set, and bounded on the line also at that set.
They are independent of the spectral summand, the level and $\xi$.
For a place off $T$ put
\[
 \begin{aligned}
 A_{+,v^+}(z)&=\prod_{v\mid v^+} L_v(1/2+z,\tau_v\times I_v),\\
 A_{-,v^+}(z)&=\prod_{v\mid v^+}
     \eps_v(1/2+z,\tau_v\times I_v,\psi_v)
     L_v(1/2-z,\tau_v^\vee\times I_v^\vee).
 \end{aligned}
\]
Here products over the inducing blocks are understood.

For
a bounded local Whittaker function $W$ of $\sigma_{v^+}$ of
the indicated inverse character, let
$Z_s(z,W)=\int_{V_H\backslash H'}W(h) f_s(z,h)(1)\,dh$
when the integral is absolutely convergent. Require for the
right $K_l$-fixed functions that on the respective lines
\begin{equation}\label{eq:zeta-list}
 \begin{aligned}
 \ell_{+,v^+}(z) Z_+(z,W)&=A_{+,v^+}(z) R_W(z),\\
 \ell_{-,v^+}(z) Z_-(z,W)&=c_{\sigma,v^+} A_{-,v^+}(z) R_W(z).
 \end{aligned}
\end{equation}
Here the same Laurent polynomial $R_W$ in $Q_{v^+}^{-z}$
occurs on both sides, without an order bound. The constants
$c_{\sigma,v^+}$ are nonzero and one almost everywhere.

For almost all places, when $l$ is a unit and the initial
vector is spherical, require $R_W(z)=W(1)$.
Finally assume, for common integers $j_w$, that
\[
             \prod_{v^+\text{ away from }T} c_{\sigma,v^+}
                   =\prod_{w\in S_1} q_w^{-j_w z_w}
\]
for every realization of the shifts. No assertion on isolated
zeros of $R_W$ is required.
\end{enumerate}

\begin{proposition}\label{prop:restricted-euler}
Assume these transfer and local zeta hypotheses. If the Euler
test of Section~\ref{sec:class-padding} holds for the standard
modules, \eqref{eq:contours} holds for suitable multipliers
with $h_+$ nonzero. Thus the restricted converse follows.
\end{proposition}
\begin{proof}
Choose $\Sigma$ so large that the preceding bounds and the
Euler identities hold on the needed lines, with the individual
local $L$-factors regular and nonzero there. This last condition
is uniform by the segment formula with shifts bounded by $H$
and the unitary test bound.

Take
\[
 b_w'=k_w-j_w,\qquad
 h_+(t)=e^{z_+^2}\prod_{v^+}\ell_{+,v^+}(z_+),\qquad
 h_-(t)=e^{z_-^2}G(1/2-z_-)\prod_{v^+}\ell_{-,v^+}(z_-),
\]
where the products omit $T$. This choice depends on neither the
spectrum nor the level, since $G$ is fixed by the test hypothesis;
if no summand of the stated kind contributes at any level,
take instead $h_-=0$ and keep $h_+$ as given. Indeed, after
the determinant cuts every tested pairing then vanishes. In
the other case one fixed test expresses $G(1/2-z_-)$ by its Euler equation as a
constant times an entire function of polynomial strip growth
divided by an epsilon monomial and the dual Euler product on
its right line.

On this line the epsilon monomial has constant
nonzero modulus and the reciprocal Euler product is bounded by
absolute convergence far enough to the right. Thus the chosen
multipliers are continuous and integrable, and the plus one
is not identically zero. Both are independent of $\xi$ and of the level.

If $W_\varphi=0$ both integrals vanish. At each prescribed split factor apply
the determinant calculation to the local variable of $W_\varphi$, the others
fixed (which defines a possibly zero local Whittaker functional). If the twist
condition fails both pairings vanish; otherwise \eqref{eq:det-cut} applies
with $b=b_w'$ (both monomials are invariant under self-twists), so the two
integrations over $T$ give the same bounded function of the remaining
variables up to the factor $\prod_wq_w^{-b_w'z_w}$ on the minus side. As they
act on the Whittaker function, the remaining character and local relations are
preserved.

\proofstep{A common polynomial after integration}
At each remaining place use \eqref{eq:local-unfold}, followed
by \eqref{eq:zeta-list} for $W^{J'}$. Here the first argument
is bounded even after the integrations over $T$. At all but
finitely many places this replaces the local function by its
value at one times the indicated scalar, since the initial
vector is spherical. One can do this simultaneously by the
same exhaustion as for \eqref{eq:unfolded-global}.

Indeed an
integral coset outside the finite set being integrated gives
exactly the value at one by right invariance of the initial
vector and the integral-coset calculation for $I_z$.
Enlarge the finite set to include the exceptional data for
both signs, the nonspherical components and the primes of $l$.
Outside that set the scalar products converge on the lines
by the Euler bounds and the hypotheses on the normalizations.

Here are details for the finitely many remaining variables
which avoid a global multiplicity-one assumption. Fix the
local vector $a$ of the pure tensor $\varphi$ at one such
place, taking $a\ne0$. Among bounded functions on $U(F)$
consider those with the specified left character, satisfying
every linear relation imposed by the vectors
$\sigma_{v^+}(g)a$. More precisely, a finite relation
$\sum_i d_i\sigma_{v^+}(g_i)a=0$ must imply
$\sum_i d_i W(g_i)=0$. This is a closed subspace in the
supremum norm.

Its members are exactly the bounded functions
obtained from Whittaker functionals at $a$, since $a$ is cyclic.
In particular they are right invariant by a common compact
open subgroup. For each fixed $z$ on the first line,
$W\mapsto R_{W^{J'}}(z)$ is a bounded linear functional there
by \eqref{eq:local-unfold}, \eqref{eq:local-abs} and
\eqref{eq:zeta-list}. The denominator $c_l A_{+,v^+}(z)$
does not vanish.

The subspace on which the Laurent powers lie in $[-n,n]$
is closed. Interpolate at $2n+1$ points with distinct values
of $Q_{v^+}^{-z}$ and impose equality with this interpolant
at all points of the first line. These are closed linear
conditions. Since these subspaces cover the Banach space, the
Baire theorem implies that one of them is the whole space.
Thus every Laurent coefficient is a bounded linear functional
given by finitely many such evaluations and hence by integrals
against fixed integrable functions.

Applying these functionals
to a bounded function of several variables leaves bounded
functions satisfying the relations in each remaining variable,
by linearity and absolute convergence. Iterating produces
a single exponential polynomial $R(z)$, common to both signs,
possibly identically zero. This proves the required separation
without any uniform Laurent degree in the spectral family.

\proofstep{The contour shift}
Write $C_l$ for the product of the local ratios $c_l$ of
volumes, one almost everywhere. Apart from the common measure
constant, the plus pairing is the integral on the line
$\Re z=\Sigma$, with measure $dz/\ii$, of
\[
                 C_l e^{z^2} y^z R(z) E_\tau(1/2+z).
\]
On $\Re z=-\Sigma$ the minus pairing replaces the last factor by
\[
 G(1/2-z)
 \prod_{w\in S_1}q_w^{-(b_w'+j_w)z_w}
    \epsilon_\tau^S(1/2+z) E_\tau^*(1/2-z).
\]
This is the very same $E_\tau(1/2+z)$ by the test and
$b_w'+j_w=k_w$. The integrand is entire since the continued
Euler function is entire.

On the strip the exponential
polynomial and $y^z$ are bounded for fixed $y$, and the
Gaussian dominates the polynomial growth of the Euler
function. The horizontal sides of expanding rectangles tend
to zero and Cauchy's theorem proves equality. In the empty
case both pairings already vanish. The algebraic cuspidal
decomposition and continuity now give pointwise equality
everywhere. Restricting to $g^T=1$ gives \eqref{eq:contours},
as claimed.
\end{proof}

The new assumptions in this reduction concern the generic
unitary spectrum and the simultaneous existence and matching
of the local sections. In particular \eqref{eq:zeta-list}
requires a comparison at ramified places as well as a common
choice of the two sections for different $\sigma$. A separate
normalization fitted to each individual global test would
not imply the contour identity.

\subsection{The spherical factors and their correction}
\label{sec:unitary-good}

\sectionopening{In this subsection, we compute the unramified
integrals in Proposition~\ref{prop:restricted-euler} and the extra
factors in their Euler product.}

We compute the good-place part of \eqref{eq:zeta-list}.
Fix a place away from $T$ with unramified characters of
conductor zero in the additive datum, odd residue characteristic
and spherical initial lines, using the notation of the local
integral. Write $Q$ for the residue cardinality of $F$ and
$q_v$ for that of $k_v$. We specify what is required of an
unramified lift. For the split pair the two sets of roots are
$x=(x_i)_{i=1}^M$ and $x^{-1}$, where $x$ is the Satake
multiset in the chosen $\GL_M(F)$ factor.

For the inert place
the roots on $\GL_M(\mathcal E)$ must be
\[
                (t_1,t_1^{-1},\ldots,t_m,t_m^{-1},1),
\]
where the $t_i$ are the parameters for the split torus of the
odd unitary group. In this formula $q_v=Q^2$. We assume this
matching at almost all places when using a unitary lift.
The computation itself is local.

Take the plus spherical section with unramified inducing roots
$\alpha_{v,i}$ of $I_v$, ordered by decreasing real exponent,
and value the normalized Whittaker function throughout $K_H$.
Put $s=1/2+z$ and $Y_{v,i}=\alpha_{v,i}q_v^{-s}$.
In the split case abbreviate the two lists to $Y,Z$, in the
inert case to $Y$. Define
\begin{equation}\label{eq:asai-good}
 D_+(z)=
 \begin{cases}
  \displaystyle\prod_{i,j}(1-Y_i Z_j),&\text{split},\\[2mm]
  \displaystyle\prod_i(1-Y_i)\prod_{i<j}(1-Y_iY_j),
      &\text{inert}.
 \end{cases}
\end{equation}
For the minus section use the conjugate contragredient of
the inducing list, ordered again, with the parameter $-z$.
Thus in forming $D_-(z)$ replace $z$ by $-z$ and the inducing
roots by their reciprocals at the conjugate place.

\begin{proposition}\label{prop:unitary-good}
When the odd-group vector is spherical and the Satake matching
holds, \eqref{eq:zeta-list} holds with
$\ell_{\pm,v^+}=D_\pm^{-1}$, $c_{\sigma,v^+}=1$,
$R_W=W(1)$. The two families of normalizers satisfy the required
uniform convergence condition on the respective contours.
\end{proposition}
\begin{proof}
For a decreasing integral tuple $\lambda$ of length $r$ use the
Laurent character
\[
 s_\lambda(x)=\frac{\det(x_i^{\lambda_j+r-j})}
                    {\det(x_i^{r-j})}.
\]
For a partition $\lambda$ of length at most $m$, with zeros
appended, put
\[
 \mathrm{sp}_\lambda(t)=
    \frac{\det(t_i^{\lambda_j+m+1-j}-t_i^{-\lambda_j-m-1+j})}
         {\det(t_i^{m+1-j}-t_i^{-m-1+j})}.
\]
Ratios at coincident parameters mean their Laurent polynomial
extensions.

For the first, clear a common monomial and divide
an alternating polynomial by the Vandermonde determinant.
For the second extract $\prod_i(t_i-t_i^{-1})$ from both determinants and use that
$(t^a-t^{-a})/(t-t^{-1})$ is monic of degree $a-1$ in
$t+t^{-1}$ for $a\ge1$, by the two-term recurrence.

We explain the spherical formula used here. On $\GL_r$ the
value at a dominant diagonal of valuation $\lambda$ is the
square root of the Borel modulus times $s_\lambda(x)$ times
the value at one. For a direct verification continue the
minuscule coset calculation of Lemma~\ref{lem:whitt-size}.
For $|I|=j$ the number of representatives is
$Q^{\#\{(a,b):a\in I,\ b\notin I,\ a<b\}}$ from the free
nonpivot coordinates in echelon form, using the residue size
of that field. This number is
$Q^{j(r-j)/2}\delta_B(a_{{\bf1}_I})^{-1/2}$ by counting the
two possible orders of an index in $I$ and one outside.

Hence after removing the modulus square root the recurrence
at a dominant tuple $\mu$ reads
\[
       e_j(x) F_\mu
        =\sum_{\substack{|I|=j\\\mu+{\bf1}_I\ \mathrm{dominant}}}
               F_{\mu+{\bf1}_I},
\]
where $e_j$ is the elementary symmetric polynomial. The
eigenvalue before division is $Q^{j(r-j)/2}e_j(x)$ by
evaluation on the spherical section. The alternant formula
solves the recurrence, since multiplication by $e_j$ adds one
to the exponents of a subset of columns in the alternating sum,
and a violation of dominance gives repeated exponents. The
induction on $h$ above and the central character give uniqueness.

For the inert group the spherical value at the torus element
$\iota(a_\lambda)$ is
\[
 W(1)\delta_{B_U}(\iota(a_\lambda))^{1/2}
                  \mathrm{sp}_\lambda(t)
             \quad(\lambda_1\ge\cdots\ge\lambda_m\ge0).
\]
This is the conductor-zero Casselman--Shalika formula
\cite[Thm.~5.4, p.~227]{CS},
\cite[Prop.~2.10, and Example~(2), p.~10, Weyl formula p.~20 and Thm.~10.1,
p.~24]{GK}. Indeed the unramified quadratic extension and
the self-dual lattice give the unramified quasi-split form
and hyperspecial subgroup. The simple coordinates have
conductor the integers, also for the inverse character.
For the multipliable root one tests the integral lattice
modulo the double-root subgroup. Take the lower parabolic
in \cite{GK}, so its opposite is $B_U$. Their valuation map
uses minus the valuation. Hence their dominant cocharacter
is $-\lambda$ in that chamber and its representative is
$\iota(a_\lambda)$ modulo the maximal compact torus.
The opposite modulus gives the displayed positive half power,
and the long Weyl element $-1$ returns the weight to our chamber.

The indivisible positive relative roots are $e_i-e_j,e_i+e_j$
for $i<j$ and $e_i$, from the two off-diagonal blocks and
the middle column. Their coroots have type $C_m$ with last
simple root $2e_m$. Signed permutations in the Weyl alternant
therefore give precisely the displayed determinant. The center
is anisotropic and no split central parameter occurs. Inversion
of the Satake variables has no effect on this character.

For completeness the identity normalized at one extends from
generic unramified parameters to singular ones without division
by a value of a specialized Whittaker functional. Use the
spherical operator of the double coset of $\iota(a_\lambda)$
at the identity. In triangular decompositions with torus
$\iota(a_\mu)$ a contributing $\mu$ is dominant and nonnegative
by the simple unipotent tests, the last test using the middle
column. The same orthogonal-lattice argument as for $H'$
gives triangular decomposition here.

Complete the integral
isotropic covectors by hyperbolic pairs, with the remaining line
of unit norm up to a norm of a unit, by taking determinants.
Its generator can therefore be normalized to norm one.
The norm of $R_j$ gives
$\sum_{i\le j}\mu_i\le\sum_{i\le j}\lambda_i$ for $j\le m$
by the bounds on all $j$-minors of a matrix in the double
coset. At $\mu=\lambda$, write the upper unipotent factor as $n$.
For $i<j$ use the minor with index sets
\[ \{i,j+1,\ldots,M\},\qquad \{j,j+1,\ldots,M\} .\]
Its determinant is $n_{ij}$ times the product of the last $M-j+1$
diagonal entries.

These entries have the smallest valuations of
the full dominant diagonal, so the bound on minors gives
$n_{ij}\in\OO_v$, as before Proposition~\ref{prop:semiloc}.
Thus the coefficient of the
top term is a positive integer. The other terms have strictly
smaller sum of the $m$ partial sums. This recursively expresses
the spherical value as $W(1)$ times a Laurent polynomial of
the unramified parameters, since the operator eigenvalue is
a finite sum of inducing monomials on the spherical section.
The generic formula identifies that polynomial by density.

Write the diagonal valuations in the two split factors as
$\lambda,\mu$, or as $\lambda$ at the inert place. For the
odd-group vector the vanishing off the dominant chamber gives
precisely partitions in each list. In the split case the full
tuple is $(\lambda,0,-\mu^{\rm rev})$, where the superscript
means reversal. The extra middle column in $V$ adds one to
each exponent of the even Borel modulus.

Thus for each diagonal
coordinate the powers in the product of the quotient measure,
the odd Whittaker function, the section and the inducing
Whittaker function add up to
\[
  -(2m+1-2i)+(m+1-i)+(z+m/2)+(m+1-2i)/2=z+1/2.
\]
It follows that the plus integral is $W(1)$ times, respectively,
\begin{align}
 &\sum_{\lambda,\mu}
    s_{(\lambda,0,-\mu^{\rm rev})}(x)s_\lambda(Y)s_\mu(Z),
       \label{eq:split-cauchy}\\
 &\sum_{\lambda}\mathrm{sp}_\lambda(t)s_\lambda(Y).
       \label{eq:inert-cauchy}
\end{align}
All partitions have at most $m$ parts. We evaluate both sums,
first as power series at zero in the inducing variables.

In \eqref{eq:split-cauchy} center the exponents of the
$x$-alternant around zero by factoring $x_i^m$ from numerator
and denominator. Put $\Delta(Y)=\det(Y_i^{m-j})$, likewise
for $Z$, and $\Delta_0(x)=\det(x_i^{m+1-j})_{1\le i,j\le M}$.
Multiplication by $\Delta(Y)\Delta(Z)\Delta_0(x)$ gives the
determinant of the matrix whose $i$th covector is
\[
 \left(
  \left(\frac{x_i}{1-x_iY_j}\right)_{j=1}^m,\quad 1,\quad
  \left(\frac{x_i^{-1}}{1-x_i^{-1}Z_j}\right)_{j=m,\ldots,1}
 \right).
\]
Indeed expand columns by geometric series. Repeated indices
within a block vanish and sorting the distinct indices in
decreasing order gives the two alternating determinants of
exponents $\lambda_j+m-j$ and $\mu_j+m-j$, with the second
block reversed on both sides.

For fixed $i$ clear denominators
by $\prod_j(1-x_iY_j)(1-x_i^{-1}Z_j)$. All entries are now
linear combinations of the powers $x_i^m,\ldots,x_i^{-m}$
with polynomial coefficients. Thus the determinant is
$\Delta_0(x)$ times a polynomial alternating separately in
$Y,Z$. It vanishes when $Y_j Z_k=1$ because every cleared
column, as a function of $x$, vanishes at $x=Z_k$.
The degree of the polynomial in each $Y_j$ is at most
$2m-1$. To see this, multiply column $j$ by $Y_j$ and add
the middle column to it before clearing denominators.

The
new entry $1/(1-x_iY_j)$ after clearing is independent of
$Y_j$ and each other column has degree at most one. Divide
out the factor $Y_j$ of the determinant. The argument for
$Z_k$ is identical. The factors
$\Delta(Y)\Delta(Z)\prod_{j,k}(1-Y_j Z_k)$ account for the
entire possible degree in every variable. The constant is
one by the term with both partitions zero. Hence the sum is
\[
       \frac{\prod_{j,k}(1-Y_j Z_k)}
       {\prod_{i,j}(1-x_i Y_j)(1-x_i^{-1} Z_j)} .
\]

For \eqref{eq:inert-cauchy}, multiply by $\Delta(Y)$ and
the denominator of $\mathrm{sp}_\lambda(t)$. The analogous
column expansion gives the determinant of
\[
 \sum_{a\ge0}(t_i^{a+1}-t_i^{-a-1})Y_j^a
     =\frac{t_i-t_i^{-1}}{1-(t_i+t_i^{-1})Y_j+Y_j^2}.
\]
Extract $\prod_i(t_i-t_i^{-1})$ and clear denominators
for each $i$. The columns are polynomials of
degree at most $m-1$ in $u_i=t_i+t_i^{-1}$, so the resulting
determinant is $\Delta(u)$ times a polynomial alternating
in $Y$. This polynomial vanishes for $Y_jY_k=1$, $j\ne k$,
since the corresponding two denominator polynomials in $u$
are then proportional and so are the cleared columns.

Each variable has degree at most $2(m-1)$, exhausted by
$\Delta(Y)\prod_{j<k}(1-Y_jY_k)$. The zero partition again
gives constant one. The sum is therefore
\[
       \frac{\prod_{j<k}(1-Y_jY_k)}
               {\prod_{i,j}(1-t_iY_j)(1-t_i^{-1}Y_j)} .
\]
The elementary determinant arguments apply also at coincident
parameters by the polynomial identities after clearing. At
the chosen contour all the geometric series converge absolutely,
since the test roots have absolute exponents less than $1/2$
and the inducing exponents are bounded by $H$.

The extra root $1$ in the inert lift contributes
$\prod_j(1-Y_j)^{-1}$ to $A_{+,v^+}$, explaining the first
product in the inert line of \eqref{eq:asai-good}. We have
proved $Z_+=W(1)D_+ A_{+,v^+}$. The minus calculation gives
$Z_-=W(1)D_- A_{-,v^+}$, since conjugation switches the two
split root lists, the inert list is inverse stable, and the
unramified epsilon factors are one at conductor zero.
Finally every factor removed in \eqref{eq:asai-good} has
the form $1-u$ with $|u|\le Q^{-2(\Sigma+1/2-H)}$ on the
respective line. At inert places this uses $q_v=Q^2$ even
for the single-variable factors. The bounded number of factors
and the convergent prime sum prove the assertion on the
normalizers.
\end{proof}

This computation determines the almost-everywhere
normalization. Even at an unramified place of the inducing data
one still needs an identity for nonspherical unitary vectors
if the level is raised there.

\section{Siegel intertwiners and the global comparison}\label{sec:grp6}

\sectionopening{In this section, we introduce independent inducing parameters, the Siegel intertwiner and the global identities, ending with a quotient of two Siegel periods.}

\subsection{Independent inducing parameters and the common Laurent polynomial}
\label{sec:laurent-pair}

\sectionopening{In this subsection, we vary the inducing parameters
independently in the two integrals. Proposition~\ref{prop:polynomial-pair}
gives a common Laurent polynomial for the comparison.}

A difficulty with using a local functional equation directly on
the two lines in \eqref{eq:contours} is that the real centers of
the inducing blocks may be far apart. There need be no common
strip of absolute convergence on the original diagonal. We first
vary all the blocks independently. This also gives a way of
specializing the identity at a reducible standard module.

Fix $v^+\notin T$ and keep $F,\mathcal E,\chi,H',U$ as in
Section~\ref{sec:unitary-sections}. At each $v\mid v^+$ let
$\delta_j$ be the ordered unitary square-integrable modulo center
blocks of $I_v$, of ranks $r_j$, and put
\[
 X_j=q_v^{-y_j},\qquad I_v(X)=\mathop{\times}_{j\ {\rm at}\ v}
                \delta_j\nu_v^{y_j}.
\]
The index includes $v$ and $\nu_v=|\det|_v$. The original
parameters are $X^0_j=q_v^{-u_j}$, with real $|u_j|\le H$,
and the line of interest is
\begin{equation}\label{eq:diag-X}
                 X_j(z)=X^0_j q_v^{-z}.
\end{equation}
All the $q_v$ over $v^+$ are equal, to $Q$ or $Q^2$ as before.

The compact model of an induction is its restriction to the
integral maximal compact subgroup. The model is independent of
$X$, since the unramified twists are trivial there. A Laurent
family in this model is a finite sum of fixed vectors with
Laurent polynomial coefficients. The same terminology will apply
to its Whittaker functions with the normalization below.

\begin{lemma}\label{lem:polynomial-model}
There are Whittaker functionals on the $I_v(X)$, nonzero at
every $X$ in the complex torus, with the following properties.
At every fixed group element the Whittaker function of a Laurent
family is Laurent in $X$. Along \eqref{eq:diag-X}, for a vector
constant in the compact model, the Whittaker function is
$\nu_v^z$ times its value at $X^0$. Every member of
$\mathcal W(I_v)$ at $X^0$ is obtained this way.

Write $\delta_B$ for the upper Borel modulus of $\GL_m(k_v)$.
Given such a Laurent family $B_X$, an integer $b\ge0$ and
$R\ge1$, some monomial $X^\alpha$ with nonnegative exponents and
some $C,N$ give
\begin{equation}\label{eq:polynomial-ball}
 \left|X^\alpha B_X(a_\lambda k)\right|
 \le C\delta_B(a_\lambda)^{1/2}
      (1+|\lambda|_1)^N R^{|\lambda|_1}
 \qquad (0<|X_j|\le R)
\end{equation}
for all integral $k$ and tuples with
$\lambda_j-\lambda_{j+1},\lambda_m\ge-b$ for $j<m$, with
the last-coordinate bound also imposed in rank one. The same
estimate holds for the dual family defined below with variables
$X_j^{-1}$, and for the normalized spherical family on unramified
lines with character of conductor zero.
\end{lemma}

\begin{proof}
For the first assertion, the open cell integral of
Section~\ref{sec:intertwiners} (fixed block functionals and quotient measure)
is a functional on the cell subspace; it extends uniquely to the full
induction, since the cell subspace injects into the twisted coinvariants
(compact averaging, loc.\ cit.) and
\[
 \dim(\text{twisted coinvariants})=1
\]
for each parameter by \cite[\S1.4, p.~8, paragraph preceding Prop.~1.3]{Mat},
for products of segments in any order; the open cell contributes a nonzero
class. Choose $f_0$ in the open cell with integral one, independent of the
parameters in the compact model ($n$ in an integral compact open subgroup).

Here is the uniformity needed for evaluating the extension.
Fix a Laurent vector $f_X$, allowing translation by a fixed
element. Translation preserves this class of vectors, by a
finite partition of the maximal compact into right cosets at
one sufficiently small level and the induction rule. For an
increasing exhaustive sequence of compact open subgroups of
the upper unipotent let $e_i$ denote the averages with inverse
Whittaker character. At each $X$, for some $i$, $e_i f_X$ is
supported on the open cell.

In fact $f_X$ differs from a
scalar multiple of $f_0$ by a finite sum of twisted differences,
and a sufficiently large $e_i$ kills that sum. For fixed $i$
the averaged vector is Laurent as the average is a finite sum
at one common level. The condition of vanishing off the cell
is closed on the compact torus $|X_j|=1$, by evaluation at all
points outside the cell. By Baire's theorem it holds for one
$i$ on a relatively open nonempty subset there.

Laurent
polynomials vanishing on such a set vanish identically, by
successive one-variable uniqueness. Thus the same $i$ works
throughout the complex torus. The support modulo the parabolic
now lies in a common compact subset of the cell, since the
averages have a common right open stabilizer and the flag
variety is compact. Integration on that set gives a Laurent
polynomial. A common norm twist multiplies the sections by
$\nu_v^z$, trivial at the elements $wn$ of the cell integral.
This proves the twist rule, and uniqueness gives the asserted
surjectivity at $X^0$.

We sharpen the recurrence of Lemma~\ref{lem:whitt-size}.
Express $\delta_i$ as a unitary segment of length $h_i$
on a unitary supercuspidal of rank $d_i$, so $r_i=h_i d_i$.
On the normalized Jacquet module at the cut $j<m$ the
eigenvalues of $z_j=\diag(\varpi I_j,I_{m-j})$ are among
\begin{equation}\label{eq:jac-roots}
   \prod_i \omega_i(\varpi)^{k_i}
       q_v^{-d_i k_i(h_i-k_i)/2} X_i^{d_i k_i},
 \qquad 0\le k_i\le h_i,\quad \sum_i d_i k_i=j ,
\end{equation}
where $\omega_i$ is the unitary central character of the
supercuspidal. The product of the corresponding linear factors
annihilates the action, retaining repetitions for different
choices.

Indeed the filtration in the
geometric lemma of Bernstein and Zelevinsky, as stated in
\cite[Thm.~1.2 and \S\S1.3--1.6, pp.~170--172]{Zel}, splits
each block between the two sides. By
\cite[Prop.~9.5, p.~198]{Zel} the first side receives the
$k_i$ \emph{largest} exponents of that segment, of sum
$k_i(h_i-k_i)/2$ before twisting. Other cut sizes in that
block give zero. The central action is scalar on the entire
induction making up each filtration quotient. This proves the
annihilation assertion even when a quotient is reducible.

Apply the resulting monic recurrence to
$\delta_B(a_\lambda)^{-1/2}B_X(a_\lambda k)$ as a function
of the $j$-th gap. The extra unnormalized Jacquet factor is
$\delta_B(z_j)^{1/2}=q_v^{-j(m-j)/2}$, exactly removed by
this normalization. The proof of Lemma~\ref{lem:whitt-size}
gives the recurrence beyond a threshold for each parameter
independently of the other coordinates. The threshold can be
chosen uniformly in $X$. For each proposed threshold all
these identities, taken together, cut out a closed subset of
the unit torus by the first part of the proof. Use Baire and
Laurent uniqueness again.

There are only finitely many right
translates by integral $k$ to consider. If the Jacquet module
is zero the recurrence simply states vanishing in the tail.
The last coordinate acts by the central character, with
variable part $\prod_i X_i^{r_i}$. For the spherical family
the normalized values are the Laurent characters of
Section~\ref{sec:unitary-good} or zero. The same recurrences
follow on the unit torus and hence everywhere.

On the closed polydisc of radius $R$ the roots in
\eqref{eq:jac-roots} have modulus at most $R^j$. The first
$t$ iterates of the recurrence are bounded by
$C(1+t)^N R^{jt}$, uniformly even for colliding roots.
Indeed the generating series starting at the threshold is
a polynomial of bounded degree, linear in the initial values
with bounded coefficients, divided by the product of the
$1-\rho T$ over the roots $\rho$.

Expanding the geometric
series gives the claim. Reduce every gap and the central
coordinate to a fixed finite box. All recurrences use only
nonnegative powers of $X_i$, so one monomial clears all
negative powers in that box. Finally
\[
  \sum_{j<m}j(\lambda_j-\lambda_{j+1})_+
           +m(\lambda_m)_+\le |\lambda|_1+O_m(b)
\]
by telescoping, where $t_+=\max(t,0)$. This proves
\eqref{eq:polynomial-ball}.

For the dual operation write
\[
    a^\natural=J\,{}^t\bar a^{-1}J,\qquad
    d_*=\diag((-1)^i)_{1\le i\le m},\qquad
    B_X^*(a)=B_X(d_* a^\natural)
\]
on the product of the local Levi factors. This preserves the
Whittaker character. Indeed $a^\natural$ reverses and negates
the simple coordinates of a unipotent, with conjugation,
$d_*$ reverses their signs again and $\chi$ is invariant
under conjugation. Pullback by $\natural$ reverses the order
of the inducing blocks, interchanges conjugate places and
replaces every twist variable by its inverse. It preserves
the upper Borel modulus under this identification.

The
transformed unitary blocks remain square-integrable modulo
center by change of variables. On the compact model the
transformation is independent of the parameters. Equivalently
the new values are given by $B_X$ on the reversed negative
tuple at the conjugate place with integral translates. In
particular they are Laurent, so the same recurrence argument
in the inverse variables gives the dual estimate. For the
normalized spherical functions the operation gives the
normalized spherical function with reversed reciprocal
parameters at the conjugate place, directly by the determinant
formula.
\end{proof}

\proofstep{The bound needed from the odd group}
For an inverse-character Whittaker function $W$ write
$t_\lambda=(a_{\lambda_v})_{v\mid v^+}$,
$L(\lambda)=\sum_{v,i}|\lambda_{v,i}|$. At this place consider
the following strict estimate for some $0\le\theta<1/2$.
\begin{equation}\label{eq:strict-odd}
 |W(\iota(t_\lambda)k)|
 \le C(1+L(\lambda))^N
       \prod_{v\mid v^+}
       q_v^{-\sum_i (m+1-i)\lambda_{v,i}+\theta|\lambda_v|_1}
          \qquad(k\in K_H).
\end{equation}
There is no need for uniformity of $\theta$ across the
spectrum or across places. On the support, all gaps and
all last coordinates are bounded below.

Indeed the right
stabilizer contains a congruence subgroup of $K_U$, normal
in $K_U$. Conjugating the Levi simple roots and the elements
$u(y)$ with only the last entry of $y$ varying gives
these bounds by the nontriviality of the characters on each
factor. In the split algebra the two entries can be varied
separately.

At a split place \eqref{eq:strict-odd} holds for any generic
unitary irreducible of $\GL_M(F)$. Write its inducing
segments with real centers in $[-\theta,\theta]$, using the
strict unitary bound of Section~\ref{sec:class-padding}.
In rank $M$, formula \eqref{eq:jac-roots} now bounds the
normalized eigenvalues for the cut $j$ by
$Q^{\theta\min(j,M-j)}$. For the second bound use the sum
zero of the real centers counted with their ranks, from
unitarity of the central character. The extra exponent
$d_i k_i(h_i-k_i)/2$ only improves the estimate. The full
central coordinate contributes modulus one.

For the tuple
$\eta=(\lambda_1',0,-(\lambda_2')^{\rm rev})$ made from
the two lists, we have
\[
   \sum_{j<M}\min(j,M-j)(\eta_j-\eta_{j+1})
      =\sum_i(\lambda'_{1,i}+\lambda'_{2,i}).
\]
Replacing the gaps by their positive parts introduces a bounded
error on the support. Apply the same recurrence estimate,
using the half modulus of the upper Borel of $\GL_M$ at
this tuple. It is exactly the product in \eqref{eq:strict-odd}
with $\theta=0$. This proves the split assertion.

At an inert place a sufficient condition uses just $m$
Jacquet modules. Let $a_j=\iota(\diag(\varpi I_j,I_{m-j}))$,
with $\varpi$ in $F$, and let $N_j$ consist of the elements
contracted by positive powers of $a_j$. Suppose the action
of $a_j$ on the unnormalized $N_j$-coinvariants of the
module of $W$ satisfies a polynomial with roots of modulus
at most
\begin{equation}\label{eq:inert-jac}
     q_v^{-\sum_{i=1}^j(m+1-i)+j\theta}
                   \qquad (1\le j\le m).
\end{equation}
Then \eqref{eq:strict-odd} follows. In fact in $N_j\subset V$
the character reads only the simple entry at the cut, the
middle column for $j=m$.

This follows from the weights
$(1^j,0^{M-2j},(-1)^j)$ of $a_j$. Applying the polynomial
to the vector gives a finite sum of differences as before,
annihilated on evaluation beyond a threshold in the
corresponding gap or last coordinate. Apply the generating
series estimate successively to these $m$ coordinates, after
dividing out the half modulus. The telescoping bound used
in \eqref{eq:polynomial-ball} proves the claim. We retain
\eqref{eq:strict-odd} as a hypothesis where it has not been
established.

\proofstep{Local integrals with independent variables}
In \eqref{eq:section-rule} first set the parameter there
equal to zero, incorporating all twists in the inducing
representation. Use sections $f_+(X)$ whose values on $K_H$
are Laurent families in the Whittaker model above, and
$f_-(X)$ with values in the dual model. Require a common
right open subgroup for each family. Allow also the two
normalized spherical families at the places of
Section~\ref{sec:unitary-good}. Define
\[
  Z_\pm(X,W)=\int_{V_H\backslash H'}
               W(h) f_\pm(X,h)(1)\,dh .
\]
Set $A_+(X),A_-(X)$ equal to the expressions of
Section~\ref{sec:unitary-unfolding} with the shifts $u_j+z$
replaced by $y_j$ and the blocks by their unitary parts.

Thus $A_+^{-1}$ is a polynomial in $X$ and $A_-^{-1}$ is a
polynomial in $X^{-1}$ times a nonzero Laurent monomial.
In forming the latter we use the dual at each original
place, including the epsilon factors with the original
additive characters. For the normalizers allow either
$\ell_+=\ell_-=1$ or, at a spherical place of the inducing
data, $\ell_\pm=D_\pm^{-1}$ with the same substitution
in \eqref{eq:asai-good}.

\begin{proposition}\label{prop:polynomial-pair}
Suppose \eqref{eq:strict-odd} holds and, for some constant
$C_\sigma\ne0$, the identity
\begin{equation}\label{eq:torus-comparison}
 \ell_+(X) A_+(X)^{-1}Z_+(X,W)=
 C_\sigma\ell_-(X) A_-(X)^{-1}Z_-(X,W)
\end{equation}
holds on a relatively open nonempty subset of $|X_j|=1$.
Then both sides are restrictions of the same Laurent polynomial
in all variables on their respective domains
$0<|X_j|<1+\eta$ and $0<|X_j^{-1}|<1+\eta$ for some $\eta>0$.
Consequently \eqref{eq:zeta-list} holds on all sufficiently
distant lines with $c_{\sigma,v^+}=C_\sigma^{-1}$. The distance
needed for the domains depends only on $H$.
\end{proposition}
\begin{proof}
Choose $1<R<\min_{v\mid v^+} q_v^{1/2-\theta}$.

For the plus integral use the quotient volume of
Section~\ref{sec:unitary-unfolding}, followed by
\eqref{eq:strict-odd} and \eqref{eq:polynomial-ball}. The
compact integral for each tuple is a finite sum since all
vectors have a fixed level. After multiplication by one
monomial in $X$ its terms are polynomials even at the
coordinate hyperplanes, by the recurrence proof. Their sum
in absolute value is bounded by
\[
 C(1+L(\lambda))^{N'}\prod_{v\mid v^+}
        \bigl(R q_v^{-1/2+\theta}\bigr)^{|\lambda_v|_1}.
\]
Indeed the net modulus is the power $1/2$ computed in
Section~\ref{sec:unitary-good} with $z=0$.

Replacing a sum
of coordinates by the sum of their absolute values changes
the bound by a fixed factor, by the support restrictions.
There are polynomially many tuples of a given size. The
series is therefore normally convergent, including on the
coordinate hyperplanes after the monomial multiplication.
The identical argument works for the minus integral in
$X^{-1}$. All spherical denominators $D_\pm$ are nonzero
on the respective closed polydiscs since $R q_v^{-1/2}<1$.
Thus the normalized integrals have the same holomorphy
property after a further monomial if necessary.

Apply the one-variable identity theorem successively on
annuli to obtain equality throughout
$R^{-1}<|X_j|<R$. Both Laurent expansions there are unique
by iterated integration on circles. The first has an exponent
lower bound in each coordinate, the second an upper bound in
each coordinate. Only finitely many coefficients survive.
The resulting Laurent polynomial agrees with the functions
on the respective products of discs with the origin removed from each factor, by analytic
continuation. In particular the two restrictions to
\eqref{eq:diag-X} agree in the required sense for
$\Sigma>H$.

On these lines extract $\nu_v^{\pm z}$ from
the compact values of the sections, as allowed by
Lemma~\ref{lem:polynomial-model}. This changes the section rule
back to \eqref{eq:section-rule} with the signed parameter
and does not change evaluation at $1$ in the integral.
Specialization gives a Laurent polynomial in $Q^{-z}$ even
in the inert case. This proves the assertion.
\end{proof}

\subsection{The Siegel intertwiner and the scalar local equation}
\label{sec:siegel}

\sectionopening{In this subsection, we calculate the standard
intertwining operator for the Siegel parabolic. We relate its scalar
to the local gamma factor in Proposition~\ref{prop:raw-gamma}.}

We next construct the scalar to be compared to the
general linear factors. We work over the nonarchimedean
fields of characteristic zero of the preceding subsection.
The argument will keep track of a property stronger than
rationality in independent variables. Call a Laurent polynomial
\emph{nonzero on common lines} if
\[
                 T\longmapsto D(x_1T,\ldots,x_bT)
\]
is not identically zero for any $x\in(\C^\times)^b$, where
$b$ is the number of variables. We allow individual zeros on
these lines.

Write $\mathcal S$ for the multiplicative set
of such polynomials, $\mathcal R$ for the Laurent polynomial
ring, and $\mathcal R_{\mathcal S}$ for its localization.
In particular the restriction to every common line of a
unit of $\mathcal R_{\mathcal S}$ is a nonzero rational
function. The converse holds for an element of this ring
whose restrictions are all nonzero, by testing its numerator.

Write $P=LN$ for the Siegel parabolic of $H'$ with
$L=\iota(\GL_m(\mathcal E))$. In the even coordinates the
matrix
\[
    w=\begin{pmatrix}0&I_m\\ I_m&0\end{pmatrix}
         =\iota(J_m)J_{2m}
\]
preserves the form and interchanges $P$ and its opposite.
It swaps the two blocks of $\diag(a,a^\natural)$, so
$w\iota(a)w^{-1}=\iota(a^\natural)$. Put $c_*=(-1)^{m+1}I_m$.
The transformation of Levi functions in the preceding proof
satisfies
\[
          B^{**}(a)=B(c_*a),
     \qquad (R(b)B)^*=R(b^\natural)B^*.
\]
Indeed $d_*d_*^\natural=c_*$ and $\natural$ is an involutive
automorphism. Use $*$ in the transport from the minus model
back to the plus model.

In the reverse direction take its
inverse, so the two transports multiply to the identity.
On the inducing representations these choices differ from
the evident identifications of the two compact models by
the central action of $c_*$ in one direction and its inverse
in the other. These scalars are constant in $X$.

For a minus section the unnormalized intertwiner to the plus
model is
\begin{equation}\label{eq:even-intertwiner}
  (\mathcal M f)(h)(a)=
     \int_{YJ+J\,{}^t\bar Y=0}
          f(w n_H(Y)h)(d_*a^\natural)\,dY .
\end{equation}
Give integral matrices volume one. Denote the reverse
intertwiner by $\mathcal M'$. In defining both, use the full
compact models of induction before applying the Whittaker
functionals. We interpret \eqref{eq:even-intertwiner} first
for sufficiently negative common real shift and otherwise
by continuation.

\begin{lemma}\label{lem:siegel}
On any fixed compact open level the two compact-model
intertwiners have entries in $\mathcal R_{\mathcal S}$.
Their composites in both orders are nonzero scalar units in
this ring times the identity.
\end{lemma}
\begin{proof}
We give the specialization argument since a rational
function of several variables can have a whole common
line in its polar divisor. Refine $P$ by the block parabolic
in $L$ for the source model, calling the result $P_1$ with
Levi $L_1$. Use as target $P_2=(P_1\cap L)\bar N$, where
$\bar N=wNw^{-1}$.

By transitivity the operator before Weyl
transport is the standard operator from $P_1$ to $P_2$.
Indeed the common part of the radicals is the upper radical
in $L$ and the remaining integration is over $\bar N$.
Evaluating at $wh$ gives \eqref{eq:even-intertwiner}.
The inducing data on $L_1$ are the exterior product of
irreducible unitary square-integrable modulo center blocks,
varying by independent unramified characters. The groups
are connected reductive over $F$ and both parabolics contain
the standard diagonal split torus.

Thus the induction,
convergence and rationality statements of
\cite[\S I.3, pp.~243--244, Thm.~IV.1.1, p.~278,
Prop.~IV.2.1, p.~284]{Wald}
apply, also at a split place. Every root crossed is in the
Siegel radical. Under a common positive inducing shift it
has strictly positive pairing, so the minus model is in
the convergence region for sufficiently negative $\Re z$
on \eqref{eq:diag-X}. The reverse operator has the opposite
convergence region.

For clarity, scalar Whittaker evaluation in the integral is
also valid far in that cone along each common line. For a
fixed $h$ and fixed argument $d_*a^\natural$, absorb $h$
in the section. Set
\[
 R(Y)=\max(1,\max_{v,i,j}|Y_{ij,v}|_v).
\]
The lower block in $w n_H(Y)=\iota(b)n_H(Y')k$ gives
$(0,b^\natural)k=(I_m,Y)$. The integral matrix
$k$ and its inverse have integral entries. Thus
$\|b^\natural\|_v\le R(Y)$ and
$\|(b^\natural)^{-1}\|_v\le 1$ by the first block $I_m$.
Moreover the exterior norm of $(I_m,Y)$ at $v$ is
$|\det b^\natural|_v$, at least one and at least each
$|Y_{ij,v}|_v$ by replacement of one column.

Hence
$|\det b|_{\mathcal E}\le R(Y)^{-1}$. The matrix $b$ and
its inverse have entries bounded by $R(Y)$, after allowing
for interchange of the split places. The same holds up to a
fixed factor after multiplication by the fixed Levi argument.
Taking minors and their ratios in a triangular decomposition
now bounds the diagonal entries and their inverses by fixed
powers of $R(Y)$ up to constant factors.
Lemma~\ref{lem:whitt-size} at the fixed offsets therefore
bounds the integrand by $C_z R(Y)^{B+\Re z}$, with $B$
independent of the common shift.

Here the factor from
$|\det b|_{\mathcal E}^{-\Re z}$ gives $R(Y)^{\Re z}$
for negative $\Re z$. Right translation by the fixed $h$
uses finitely many compact-model vectors, with coefficients
allowed to depend on $z$. Balls in the skew space have
polynomial volume by taking $F$-coordinates. This proves
absolute convergence sufficiently far to the left. Truncating
on integral dilates of the unit ball gives Levi vectors fixed
by a common compact open subgroup, since every integral Levi
unit normalizes these balls and we may intersect with the
stabilizer of the translated section.

These fixed spaces are
finite-dimensional. Weak convergence there gives convergence
after Whittaker evaluation, since functionals on the fixed
space extend to smooth linear forms by compact averaging.
This proves agreement with the vector integral. The argument
with signs reversed applies to $\mathcal M'$.

To control denominators, use
\cite[\S IV.1 (12), (14), pp.~283--284]{Wald} to factor the
operator into adjacent steps along a shortest sequence of
chambers from $P_1$ to $P_2$. Such a sequence is obtained
by a segment between generic interior points avoiding all
intersections of distinct walls. Only separating walls are
crossed. Each step is induced from the Levi enlarged at
that wall. In its compact model the step is unchanged by
twisting all the inducing data by the restriction of an
unramified character of the enlarged Levi.

This follows
in the cone from the integral, since the character is
trivial on compact elements and unipotents, and then holds
rationally. The compact models in induction by stages are
identified by restriction to the integral subgroups, with
no twist factors there. Thus each step has rational matrix
entries in the single remaining variable. Explicitly,
\begin{itemize}
\item at a split place the blocks on the two halves in
$\GL_{2m}(F)$ have opposite sign of twist. A separating
wall merges one block from each half. The ratio of the two
characters on this pair, in the original variables, is
$X_iX_j$ or its inverse.

\item at an inert place the weights of the Siegel radical
on the block centers are $e_i+e_j$ and $2e_i$ from the
off-diagonal and diagonal parts of a skew Hermitian matrix.
The first kind merges a block with the conjugate dual of
another in a general linear group, again leaving $X_iX_j$
up to inversion. The second replaces one block by the
even unitary group on that block and its opposite, leaving
$X_i$ up to inversion.
\end{itemize}
Indeed the enlarged groups are read off by grouping the
equal weights of a generic cocharacter in the wall on the
hyperbolic space.

Nonzero opposite weight spaces pair
perfectly, while a zero weight space retains its form. On a
merged general linear factor all common twists extend by
the determinant. Invariance under these twists gives the
single-variable assertion by setting one of the two
variables to one, or to a fixed generic value. Other
unaffected blocks can be twisted independently. In each
case the remaining variable is nonconstant along \emph{every}
common line. This proves the denominator assertion.

The composites of opposite steps are scalar by
\cite[\S IV.3 (4)--(6), pp.~285--287]{Wald}. Each scalar
is a nonzero rational function, since the initial blocks
are square-integrable modulo center. Equivalently, on
generic unitary twists the refined inducing representation
is regular and the two operators are isomorphisms by
\cite[Prop.~IV.2.2, pp.~284--285]{Wald}. Regularity here
means that the stabilizer in the relative Weyl group of
the inducing Levi is trivial. A nonidentity signed
permutation or permutation of blocks can fix the data only
on a proper subset by the independent variation of their
central characters.

The reverse path has the same walls.
Apply the single-variable argument to the scalar of each
step to see that it is a unit of $\mathcal R_{\mathcal S}$.
Cancelling adjacent opposite steps proves the assertion for
the whole operator. Choices of the unipotent Haar measures
can change this computation only by fixed nonzero constants.
\end{proof}

\proofstep{Rationality of each local integral}
Let $\sigma$ be an irreducible admissible representation of
$U(F)$ with a nonzero inverse-character Whittaker functional.
Suppose \eqref{eq:strict-odd} holds for its Whittaker functions.
For either sign, $Z_\pm(W,f)$ on Laurent sections belongs to
$\mathcal R_{\mathcal S}$. We justify this supplementary
assertion, which does not follow just from holomorphy on
the two polydiscs.

For each gap, including the last coordinate in each list,
the odd Whittaker function, divided by the odd half modulus,
satisfies a constant-coefficient recurrence beyond a fixed
threshold independent of the other gaps. At an inert place
use the argument for \eqref{eq:inert-jac}, without imposing
any bound on those Jacquet roots. Such a polynomial for the
chosen vector exists because its Jacquet image is fixed by a
compact open subgroup of the Levi and $a_j$ is central in
the Levi.

The fixed space is finite-dimensional by admissibility
of the Jacquet module \cite[\S I.3, p.~243]{Wald}. At a split
place increasing a gap in the first list multiplies the full
tuple by the cut diagonal for $\GL_M$. Increasing a gap in
the second list subtracts one on the last $j$ entries,
which is the cut $M-j$ followed by an inverse central
translation. This proves the same assertion there.

For a fixed compact representative $k$, multiply this
sequence by the normalized inducing sequence of
Lemma~\ref{lem:polynomial-model} and the remaining power
$\prod_{v,i}q_v^{-\lambda_{v,i}/2}$ from the measure and
moduli. In the $j$-th gap with $j=m$ for the last coordinate,
the resulting sequence satisfies the recurrence of the
tensor product of the two companion matrices times
$q_v^{-j/2}$. Indeed arrange the consecutive values of
each sequence in a column, take the tensor product and
apply Cayley--Hamilton.

Its characteristic roots are
constants times monomials of total degree $j$ for the
plus section, $-j$ for the minus section, by
\eqref{eq:jac-roots} and the central character rule.
If there is no allocation at a cut, the corresponding
Jacquet module is zero. The recurrence polynomial there
is $1$, which says that the sequence itself vanishes
beyond the uniform threshold. In this case the product
sequence already has a polynomial generating series
in that gap, and no companion matrix is needed.

Shift all gap lower bounds to zero and form the generating
series in one auxiliary variable per gap. Multiplication
by $\prod_\rho(1-\rho T_j)$ in each such variable, over the
respective characteristic roots, leaves a polynomial since
the thresholds are independent of the other coordinates.
Its coefficients are Laurent in $X$. The generating series
converges absolutely at all $T_j=1$ on the corresponding
polydisc with the axes removed, by the absolute convergence
estimate at the start of the proof of
Proposition~\ref{prop:polynomial-pair}.

Evaluate the cleared
series identity at $T_j=1$, then divide generically. The
denominators belong to $\mathcal S$ by the degree calculation,
and any singularities on this convergence domain are removable. Summation over
the finitely many compact representatives proves the claim.

\proofstep{A nonzero integral independent of the parameters}
For either sign there exist $W$ and a Laurent section $f$
for which $Z_\pm(W,f)=1$ identically. Take a compact-model
Levi vector whose Whittaker function $B_X$ has value one
at the identity by the open cell construction. For the
dual model, first right translate by $d_*^{-1}$ and then
apply $*$. These functions have a common right compact
open stabilizer. Write $K^0$ for a sufficiently small
principal congruence subgroup of $\GL_m(\mathcal E)$ in
that stabilizer, and $N_m$ for the upper unitriangular
subgroup of this general linear group.

We can arrange that
\[
 W(1)=1,\qquad
 \operatorname{supp}(a\longmapsto W(\iota(a)))\subset N_m K^0,
 \qquad
 W(\iota(a))B_X(a)\in\{0,1\}
\]
with the product independent of $X$. Begin with any
Whittaker function nonzero at one and rescale. For
$j=1,\ldots,m$ consider its restriction to $\iota$ of
$\diag(g,I_{m-j})$, $g\in\GL_j(\mathcal E)$. By averaging
right translates in the column above position $j+1$ one
can multiply this restriction by the indicator of
$e_j g\equiv e_j$ to any prescribed sufficiently high precision,
where $e_j=(0,\ldots,0,1)$.

For $j<m$ use the matrices $\iota(I+\sum_{i\le j}y_i E_{i,j+1})$,
for $j=m$ use $u(y)$. On moving the matrix to the left
the vector becomes $gy$. Average over the dual lattice of
the prescribed neighborhood of zero in the dual space, with probability
measure and weight $\chi(e_j y)$. The character contributes
$\chi(-e_jgy)$, proving the assertion by orthogonality.
The average is a finite linear combination by smoothness.

At stage $j$ take the congruence sufficiently small that
$1_j+{}^te_j(e_jg-e_j)$ belongs, after embedding, both to $K^0$ and
to the right stabilizer of the function \emph{before} the
stage-$j$ average. On this congruence neighborhood the
new restriction equals that previous function. In the
latter one may remove this matrix on the right, leaving
an upper last column times
$\diag(g',1)$. Apply the preceding stage to $g'$.
For $j=1$ this simply removes a unit near one.

Induction
shows that whenever the restriction is nonzero, the
argument is $nk$ in the corresponding embedded
$N_j^{\rm up} K^0$, where $N_j^{\rm up}$ denotes the
unitriangular group in the first $j$ coordinates, and the
value is the inverse Whittaker character at $n$. All stages
preserve the value at one. This proves the displayed assertions.

Take the section supported on $P J_0$ with value $B_X$
on a sufficiently small compact open $J_0\subset K_H$
fixing $W$ on the right. Shrink it so that $P\cap J_0$
projects into $K^0$, making the prescription consistent.
Modulo $V_H$ its support is represented by
$\iota(a)j_0$, $j_0\in J_0$. Wherever the integrand is
nonzero the Levi determinant has absolute value one and
the integrand is one. Its nonzero set is independent of
$X$, open, contains the identity and has compact image
in the quotient, being closed there inside the image of
$\iota(K^0)J_0$. Division by its positive finite volume
gives the desired section.

\begin{proposition}\label{prop:raw-gamma}
Under the preceding odd-group hypotheses there is a unique
$\Gamma_{\sigma}(X)\in\mathcal R_{\mathcal S}^{\times}$
such that for every minus section over the compact model
and all $W$
\begin{equation}\label{eq:raw-gamma}
     Z_+(W,\mathcal M f)=\Gamma_{\sigma}(X) Z_-(W,f)
\end{equation}
as a rational identity. Here it suffices to test Laurent
sections. The assertion requires no prior choice of a
lift $\tau$.
\end{proposition}
\begin{proof}
For regular unitary block parameters, induction from the
refined Levi is irreducible by
\cite[Prop.~IV.2.2, p.~284]{Wald}. We may discard zeros of
finitely many denominators for each comparison.

On this
locus the two integrals define invariant bilinear forms on
$\sigma$ times the same minus induction, by absolute
convergence and simultaneous right translation on
$V_H\backslash H'$. The characters cancel on $V_H$.
The forms take $\sigma$ into the smooth dual of this
induction since each vector of $\sigma$ has an open
stabilizer in $H'$. That dual is irreducible and admissible,
also by normalized induction of duals
\cite[\S I.3, p.~243]{Wald} and regularity of the dual
blocks.

By \cite[Thms.~1 and~$1'$, pp.~1--2]{AGRS}
this Hom space has dimension at most one. In the split case
we have the codimension-one embedding of general linear
groups up to permutation of coordinates. In the field case
the even space is the orthogonal complement of the norm-one
middle vector, so this is precisely the unitary restriction
in that theorem. Both theorems apply in characteristic zero.

Use the preceding choice with $Z_-=1$. The value of the
left side for that choice defines $\Gamma_{\sigma}$ in
$\mathcal R_{\mathcal S}$ by Lemma~\ref{lem:siegel} and
the rationality just proved. Multiplicity one gives
\eqref{eq:raw-gamma} at regular unitary parameters and
hence as a rational identity by Laurent uniqueness.

The scalar does not depend on the Whittaker model: for fixed regular unitary
parameter, the map from inverse-character functionals to minus bilinear forms
is linear and injective (nonzero integral construction), so the functionals
are proportional. Finally take $W,f_+$ with $Z_+(W,f_+)=1$ and
$f=\mathcal M'f_+$ with denominators cleared: the left side is a unit
(Lemma~\ref{lem:siegel}) and the second factor on the right lies in
$\mathcal R_{\mathcal S}$, so $\Gamma_\sigma\in\mathcal R_{\mathcal S}^\times$.
This gives nonvanishing as a rational function on every common line, also
where the inducing representation is always reducible.
\end{proof}

\subsection{Pairing the sections and fixing the split constants}
\label{sec:paired-sections}

\sectionopening{In this subsection, we pair the sections of
Section~\ref{sec:laurent-pair} and compute the constants at the split
places.}

We now replace the simultaneous requirements on the sections
in Section~\ref{sec:unitary-unfolding} by a relative product
identity. The reference summand, the set of exceptional places
and the auxiliary sections will all be independent of the
congruence level.

Take all the cuspidal summands $\sigma$ specified in the first
transfer hypothesis of Section~\ref{sec:unitary-unfolding}
and assume that hypothesis, with the Satake matching of
Section~\ref{sec:unitary-good} almost everywhere. Assume
\eqref{eq:strict-odd} for their local Whittaker functions at
inert places. This family is fixed before the reference
summand, the local sections and the auxiliary levels are chosen.
For a nonempty family fix a reference
$\sigma_0$ with test $\tau_0$ and shifts $z_w^0$. For
each finite place downstairs define
\begin{equation}\label{eq:relative-H}
 \mathcal H_{\sigma,v^+}(X)=
      \Gamma_{\sigma_{v^+}}(X)\frac{A_{-,\sigma,v^+}(X)}
                                    {A_{+,\sigma,v^+}(X)} .
\end{equation}
The $A$'s use the chosen lift $\tau$ of this summand, as
in Section~\ref{sec:laurent-pair}. Off $T$ use the prescribed
lists of unitary blocks.

At each $w\in S_1$ fix a single unitary supercuspidal
block of rank $m$ at each of $w,\bar w$. This ensures the
single block condition in the density argument below.
For $m=1$ take the trivial character. For $m>1$ use the
construction in Lemma~\ref{lem:first-cusp} over the completion
in question, replacing $r$ in the congruence subgroups by a
uniformizer and $\mathbf F_r$ by the residue field. An irreducible
polynomial of degree $m$ exists over every finite field. Pairing
a nonzero opposite block by the matrix trace maps onto the
residue field, so any nontrivial additive character suffices.
The elementary divisor and saturated lattice arguments hold
over any discrete valuation ring.
The same lists are used for all summands. Both $A$'s and
$\mathcal H$ are units of the corresponding
$\mathcal R_{\mathcal S}$, since the local factors are
reciprocals of one-variable polynomials with constant term
one, times nonzero monomials for epsilon factors. The lists
at $S$ are only used in this comparison.

The \emph{relative product hypothesis} is that, for each pair
$\sigma,\sigma_0$, for some finite set $\mathcal B$ of finite places
downstairs containing the finite places below $S$ and all finite
exceptions to the spherical computation for either member, one has
the following identity. Treat all infinite places separately
through the archimedean factor.

Include in $\mathcal B$ every
place above $2$, every exception to conductor zero for the
additive datum, every place where the inducing data are
not unramified lines, every ramified place of
$\sigma,\sigma_0,\tau$ or $\tau_0$, and every exception
to the Satake matching of Section~\ref{sec:unitary-good}.
\begin{equation}\label{eq:relative-product}
      \prod_{v^+\in\mathcal B}
        \frac{\mathcal H_{\sigma,v^+}(X_{v^+})}
             {\mathcal H_{\sigma_0,v^+}(X_{v^+})}=1
\end{equation}
as a rational identity in the independent variables of all
these places. The spherical computation below shows that
enlarging $\mathcal B$ has no effect. It is enough to have
this equality on a Zariski dense subset on which the factors
are defined and nonzero.

\begin{proposition}\label{prop:paired-sections}
Under these assumptions the sections and constants of
\eqref{eq:zeta-list} can be chosen for the finitely many
generators of Section~\ref{sec:unitary-kernels}, with the
required product of constants. Their common multiplier
$p$ is nonzero and one can take $a_\xi=1$. In particular
the restricted rank-$m$ conclusion follows from the Euler
test of Section~\ref{sec:class-padding} and the stated
hypotheses.
\end{proposition}
\begin{proof}
First suppose there is a reference summand.
At a place satisfying all the good-place conditions just
listed for one summand and its lift, including the Satake
matching, use the normalized spherical sections $f_\pm^\circ$.

On
regular unitary inducing parameters,
$\mathcal M f_-^\circ=m(X) f_+^\circ$ by uniqueness of
the compact fixed line. Indeed in the compact model this
line is given by the tensor of the block fixed lines and
the intertwiners are isomorphisms there. Take the spherical
odd Whittaker vector of value one. It exists because the
spherical vector generates the irreducible representation
and the recurrence of Section~\ref{sec:unitary-good} would
force the whole associated Whittaker function to vanish if
its value at one were zero.

By
Propositions~\ref{prop:unitary-good} and~\ref{prop:raw-gamma},
\begin{equation}\label{eq:relative-sph}
        \mathcal H_{\sigma,v^+}(X)
                =m(X) D_+(X)/D_-(X).
\end{equation}
Here the spherical calculation with independent unitary
twists follows from the absolute convergence estimate at
the start of the proof of Proposition~\ref{prop:polynomial-pair},
which uses only the strict bound and the individual
Whittaker estimates. Its determinant
identities hold also as rational identities, by continuation
from small variables separately on the two sides.
In particular the scalar on the right of
\eqref{eq:relative-sph} is independent of the summand.

By fixing all but one group of variables at points of
regular nonvanishing in \eqref{eq:relative-product}, we get
constants $C_{\sigma,v^+}\ne0$ with
\begin{equation}\label{eq:constant-ratio}
  \mathcal H_{\sigma,v^+}=C_{\sigma,v^+}
             \mathcal H_{\sigma_0,v^+},\qquad
  \prod_{v^+<\infty}C_{\sigma,v^+}=1 .
\end{equation}
They are one almost everywhere by \eqref{eq:relative-sph}.
The exceptional set for this last statement may depend on
$\sigma$.

\proofstep{The two sections}
Choose one finite set $\mathcal D$ off $T$ containing all
the preceding good-place exceptions for the reference and
its lift, all exceptions for the prescribed inducing data and
all the generators, and at least one place. Off $T\cup\mathcal D$ use $f_\pm^\circ$ with
$\ell_\pm=D_\pm^{-1}$. This choice works even for a
\emph{nonspherical} local component of a different
$\sigma$. In fact \eqref{eq:raw-gamma} for that component
gives $m(X)Z_+(W,f_+^\circ)=\Gamma_{\sigma_{v^+}}Z_-(W,f_-^\circ)$
on regular unitary parameters.

Substitute
\eqref{eq:constant-ratio} and \eqref{eq:relative-sph} for
the reference. The result is \eqref{eq:torus-comparison}
with $C_\sigma=C_{\sigma,v^+}$. The normalized spherical
families need only be realized on the regular unitary locus
in this argument. Proposition~\ref{prop:polynomial-pair}
then applies to their explicit values everywhere. When both
sides are spherical with the matching, the common Laurent
polynomial is $W(1)$ as required.

At a place of $\mathcal D$ write
$\mathcal H_{\sigma_0,v^+}=K_N/K_D$ with $K_N,K_D\in\mathcal S$.
For a prescribed local vector $\xi_{v^+}$, a tensor over $v\mid v^+$,
take the family $B_X$ of a constant compact-model vector
with $B_{X^0}=\xi_{v^+}$. Put $B_X'(a)=B_X(c_*a)$.
Use the minus section $f'$ supported in the open cell, specified by
\[
      f'(X,w n_H(Y))(a)
        ={\bf1}_{Y\ {\rm integral}}\,(B_X')^*(a).
\]
This is a Laurent section. Indeed $Y$ parametrizes
$P\backslash P w N$ by block elimination, and the indicated
subset is compact and open there with representatives in
$K_H$.

On $K_H$ use the section rule on the left by
$P\cap K_H$, which is independent of $X$ in the compact
model. The result is locally constant by continuity of
block elimination and smoothness of the compact-model
vector. Compactness gives one right level. On the support, the lower
block of the embedded matrix is $L_h(I_m,0,Y)$, as required in
Section~\ref{sec:unitary-sections}. By the normalization
of measure and $c_*^2=1$,
\[
            (\mathcal M f')(X,1)(a)=B_X(a).
\]
The integral here has compact support in $Y$ and the
identity continues from the convergence cone.

Choose one
$D\in\mathcal S$ clearing the compact-model denominators of
$\mathcal M f'$ for all the finitely many chosen vectors by
Lemma~\ref{lem:siegel}. Set
\begin{equation}\label{eq:sections-final}
   f_+=K_D D\,\mathcal M f',\qquad
   f_-=K_N D\, f',\qquad \ell_+=\ell_-=1.
\end{equation}
Then \eqref{eq:raw-gamma} and \eqref{eq:constant-ratio}
give \eqref{eq:torus-comparison} with exactly the same
constant as before. Proposition~\ref{prop:polynomial-pair}
gives \eqref{eq:zeta-list}, initially with
$c_{\sigma,v^+}=C_{\sigma,v^+}^{-1}$.

Now specialize to \eqref{eq:diag-X} and remove the norm
twists in the Levi argument as in
Proposition~\ref{prop:polynomial-pair}. At $h=1$ the
resulting plus value is $K_D(X(z))D(X(z))\xi_{v^+}$,
and at the unexceptional places it is the spherical vector.
Thus $p$ is the product of the indicated factors over
$\mathcal D$. It is nonzero because each factor lies in
$\mathcal S$ before restriction. The compact values along
either contour are bounded in a fixed finite-dimensional
space, since the coefficients are Laurent polynomials on
circles of fixed radii and the remaining Levi vectors are
fixed. The level and continuity conditions follow too.
The product of normalizers has the convergence established
in Proposition~\ref{prop:unitary-good}.

\proofstep{The sign and constant at the split places}
It remains to compute the product of $C_{\sigma,v^+}^{-1}$
off $T$. At $w\in S_1$ write $u=z_w-z_w^0$, and let $e_j$
be $1$ for blocks at $w$ and $-1$ for those at $\bar w$.
Write $X[u]_j=X_jq_w^{-e_j u}$. Exact matching on the chosen
split factor and conjugate self-duality give twists $u,-u$
of the two reference GL components. Thus the quotient of
$A$'s in \eqref{eq:relative-H} is the reference quotient
at $X[u]$. We verify the same translation for the raw scalar.

Identify $U(F)$ and $H'$ with general linear groups by the
chosen projection and let $\Delta$ be absolute determinant
in that projection. On the Levi,
$\Delta(\iota(a))=|\det a_w|/|\det a_{\bar w}|=:\Delta_L(a)$.
An odd Whittaker function for the new summand is
$\Delta(g)^u W_0(g)$ for the reference representation.
A section for $X$ on either side is carried to one for
$X[u]$ by
\[
                f(h)(a)\longmapsto
                   \Delta(h)^u\Delta_L(a)^u f(h)(a).
\]

Indeed this is the section rule, and
$\Delta_L(d_*a^\natural)=\Delta_L(a)$ verifies the minus
model as well. This transformation commutes with
\eqref{eq:even-intertwiner} since $\Delta(wn_H(Y))=1$.
It gives the same zeta integral against $W_0$ as the old
section against $\Delta^u W_0$. The assertions on the
integrals follow first in their respective regions of
convergence and then rationally. The shift $u$ is imaginary
by unitarity. By uniqueness in Proposition~\ref{prop:raw-gamma},
\[
      \mathcal H_{\sigma,w^+}(X)=
      \mathcal H_{\sigma_0,w^+}(X[u]).
\]

Choose a fixed generic $x$ and write the nonzero rational
function $\mathcal H_{\sigma_0,w^+}((x_j R^{-e_j})_j)$ as
$P(R)/Q_0(R)$ with Laurent polynomials in one variable.
By \eqref{eq:constant-ratio},
\[
 P(q_w^u R) Q_0(R)= C_{\sigma,w^+} P(R)Q_0(q_w^u R).
\]
The highest powers give
\[
   C_{\sigma,w^+}=q_w^{-j_w(z_w-z_w^0)},\qquad
                     j_w=\deg Q_0-\deg P .
\]
These integers are independent of $\sigma$ and the shift
choices. In particular every self-twist gives the value one.

The product of our constants off $T$ equals the product of
the $C_{\sigma,w^+}$ at the prescribed pairs by
\eqref{eq:constant-ratio}. Multiply a single minus section
in $\mathcal D$ by $\prod_{w\in S_1}q_w^{-j_w z_w^0}$ for
every $\xi$, changing its $c_{\sigma,v^+}$ by this same
factor. This gives precisely the required monomial with
the absolute shifts, and changes neither the plus weight
nor the open support.

If the family is empty use the same open-cell construction
on a finite exceptional set with $K_N=K_D=1$, the spherical
choices elsewhere and $j_w=0$. No comparison on a contributing
summand is then necessary. In either case
Proposition~\ref{prop:restricted-euler} gives the conclusion.
\end{proof}

The comparison just made only uses one global test per
summand. Away from the prescribed split factors we do not
require that two global lifts have the same local component
whenever their unitary summands do. The dependence on the
chosen lifts is retained in \eqref{eq:relative-product}.

\subsection{Global identities for the comparison}
\label{sec:density}

\sectionopening{In this subsection, we obtain the local identity of
Proposition~\ref{prop:global-raw} from global comparisons by varying a
supercuspidal representation.}

We reduce \eqref{eq:relative-product} to identities for
cuspidal representations of the general linear group over $k$.
Two issues are important here. The different twists in a list
must vary independently, and the desired singular parameters
may lie on no cuspidally realized line.

\begin{lemma}\label{lem:dense-supercuspidal}
Let $B$ be a finite nonempty set of finite places of $k$.
At $v\in B$ prescribe an ordered list of unitary supercuspidals
$\rho_{v,j}$ of total rank $m$, with one of these places
having a single block. Vary them by arbitrary unramified
characters $X_{v,j}^{\ord_v\det}$. A Zariski dense subset
of this product of tori gives irreducible local products
simultaneously occurring in unitary cuspidal representations
of $\GL_m(\A_k)$ spherical at every finite place outside $B$.

If the cuspidal representations are required to be trivial on the common
positive scalar at infinity, the same density holds after
allowing one additional common imaginary norm twist.
\end{lemma}
\begin{proof}
Take any nonzero Laurent polynomial $p$ on the product
torus. Multiply it by equations excluding all the loci of
linked supercuspidal singletons. These loci require two
terms to differ by $\nu_v$ or its inverse, and lie on
finitely many proper hypersurfaces by comparison of central
characters. Off those loci the induction is irreducible
by the segment criterion.

Next take the product of all
translates under the finite groups of block permutations
preserving the inertial data with the necessary unramified
identifications and unramified self-twists. Each identification
is determined up to a self-twist, and a self-twist has order
dividing the rank by the central character. The resulting
nonzero polynomial $p_0$ descends to the product of Bernstein
support varieties.

By \cite[Thms.~1.41 and~3.7, (3.9), Cor.~3.11,
pp.~24, 43, 45]{Sol}, $p_0$ acts by a natural endomorphism on
the prescribed components, and on irreducibles it acts by
evaluation on the supercuspidal support. More explicitly,
a Laurent polynomial in these finitely many groups of variables
is a sum of products of Laurent polynomials on individual
tori. Averaging each group separately gives such an expression
for $p_0$ with the local factors invariant. Use the corresponding
sum of products of central endomorphisms.

In the tensor of the compactly supported right regular
spaces in these components choose a function with nonzero
image $f_B$ under $p_0$. Indeed the tensor maps onto a
tensor of irreducibles with nonzero evaluation by the
averaging maps of Section~\ref{sec:wild-auxiliary-tensor}.
Translate to make $f_B(1)\ne0$. Keep its full determinant
support, since cutting it after applying $p_0$ could destroy
the polynomial condition.

Multiply by the usual integral indicators elsewhere at finite
places and a smooth compactly supported function at infinity
to get $f$. First form the \emph{unintegrated} sum
\[
        P_0(g)=\sum_{\gamma\in\GL_m(k)} f(\gamma g).
\]
At $g=1$ we can arrange that only $\gamma=1$ contributes,
by shrinking the archimedean support around one. Indeed
there are only finitely many rational elements in the
initial compact support, and even one infinite embedding
distinguishes them. Now $P_0(t)$ on the common positive
scalar is continuous of compact support by the determinant
norm.

It is nonzero at one. Hence for some real $a$ the
function
\[
          P_a(g)=\int_0^\infty P_0(tg)t^{\ii a}\,\frac{dt}{t}
\]
is nonzero at one by Fourier uniqueness on the logarithm.
It is cuspidal by the one supercuspidal component, with the
constant-term argument of Section~\ref{sec:wild-auxiliary-tensor}
applied to each pure tensor. The same compact-support argument
as there gives square integrability modulo the common scalar,
now with transformation $P_a(tg)=t^{-\ii a}P_a(g)$. Project
to a cuspidal summand and an infinite compact type with
nonzero image. This decomposition for a unitary scalar
character follows from that for trivial character by twisting
by $|\det|_{\A_k}^{\ii a/(m[k:\Q])}$ and twisting back.

The map from the selected tensor of components to this
projection, with all other local data fixed, commutes with
right translations in each selected factor. It is defined
on the whole tensor, since the same cuspidality argument
applies throughout it. Every finite vector in the image
belongs to the indicated restricted product of the
projected cuspidal representation. Thus the local representations are in the
chosen components and $p_0$ acts there by its evaluation.

This follows also by fixing the other factors and applying
linear forms to them, one place at a time. Since the vector
obtained from $f_B$ has nonzero projection, this evaluation
cannot vanish. The induction with that support is irreducible
and $p$ is nonzero at every ordered lift of the support.
The other finite components remain spherical. This proves
the density assertions, with the indicated common twist
accounting for the scalar.
\end{proof}

\begin{lemma}\label{lem:refine-gamma}
In \eqref{eq:relative-H} a unitary discrete block on a
supercuspidal $\rho$ of length $h$ may be replaced by the
ordered family of supercuspidal representations
\[
             \rho\nu^{(h-1)/2},\ \rho\nu^{(h-3)/2},\
                  \ldots,\ \rho\nu^{-(h-1)/2},
\]
keeping the common variable on the whole list. The restriction
of the resulting rational function equals the original one.
This holds simultaneously for any number of such replacements.
\end{lemma}
\begin{proof}
For the factor $A_-/A_+$ this is precisely gamma
multiplicativity on support
\cite[\S\S2.6, 2.8, pp.~595--596]{Hen}. Henniart takes it there
from the calculations of Jacquet, Piatetski-Shapiro and Shalika
\cite[Thm.~3.1(i), pp.~404--405]{JPSS}, which do not use the correspondence. Retaining the
epsilon factor in this quotient is essential.

For $\Gamma$ use the segment embedding with the indicated
order \cite[\S9.1, p.~197]{Zel}. Induction preserves the
injection \cite[Prop.~1.1(a), p.~170]{Zel} and is
transitive, so there is an injection $i$ of the original
inducing module in the refined one at the prescribed
parameters. It is fixed on compact models under a common
norm shift. The refined Whittaker functional restricts to a
nonzero multiple of the original. Indeed twisted coinvariants
preserve injections by the compact averaging argument of
Section~\ref{sec:intertwiners}, and both spaces have
dimension one. The multiple is constant on a common line
by the twist rule of Lemma~\ref{lem:polynomial-model}.

Apply the same injection by pullback on the minus model.
The scalar is the same on both sides by the definition of
$*$. The two standard intertwiners commute with these
injections before Whittaker evaluation, first by the
convergent integrals far to the left and then by rational
continuation. The same compatibility up to the common
scalar holds for the two zeta integrals, first far to
the right or left, respectively. The restrictions here
are legitimate even if every parameter on the refined
line is singular for the general linear induction.

Every
denominator used above belongs to $\mathcal S$, and a common
line in the original variables goes to a common line in
the refined variables. For the plus integral of the
intertwined section one first clears the denominators on
its compact model. Restrict \eqref{eq:raw-gamma} for the
refined list to the image of the original minus sections
and cancel the common scalar. A section with original minus
integral one determines the raw factor uniquely. Applying
this on every common line proves the rational identity.
\end{proof}

We state the global hypothesis in a form convenient for the
density argument. Fix $\sigma,\sigma_0$ and $\mathcal B$
as in \eqref{eq:relative-product}. Write $B$ for all places
above $\mathcal B$ and require a single supercuspidal block
at one of the places over $S$ in our freely chosen lists.
Take a unitary cuspidal $\pi$ of $\GL_m(\A_k)$, spherical
at all finite places off $B$, trivial on the common positive
scalar at infinity.

It suffices to consider $\pi_v$ at
$v\in B$ induced irreducibly from the refined supercuspidal
lists up to independent unramified twists, with the real
shifts of the refinement now included in the twist variables.
Write $x$ for those parameters. In the following formulas
set $s=1/2+z$, $X_{v,j}=x_{v,j} q_v^{-z}$. Use
\[
  L^B_\sigma(s)=\prod_{v\notin B,\ v<\infty}L_v(s,\tau_v\times\pi_v),
 \qquad
  L^{B,*}_\sigma(1-s)=\prod_{v\notin B,\ v<\infty}
                L_v(1-s,\tau_v^\vee\times\pi_v^\vee).
\]

The needed global unitary identity is equality for
$\sigma,\sigma_0$ of the following meromorphic functions:
\begin{equation}\label{eq:global-raw}
  \frac{L^B_\sigma(s)}{L^{B,*}_\sigma(1-s)}
    \prod_{v^+\in\mathcal B}
            \Gamma_{\sigma_{v^+}}(X_{v^+}).
\end{equation}
All factors off $B$ are understood by continuation from
their convergence half-planes. No assertion about equality
at a specified central point is involved.

\begin{proposition}\label{prop:global-raw}
With the transfer and growth assumptions of
Section~\ref{sec:paired-sections}, equality of
\eqref{eq:global-raw} for these cuspidal tests implies
\eqref{eq:relative-product} for the original lists.
\end{proposition}
\begin{proof}
The general linear Rankin--Selberg functional equation
for the unitary cuspidal representations $\tau,\pi$
\cite[\S\S2.2, 2.5, pp.~9, 11, Thm.~2.1]{Cog}, with
the infinite factors of \cite[Thm.~2.1(iii), pp.~5--7,
Appendix, pp.~109--111]{Jac}, gives
\[
  \frac{L^B_\sigma(s)}{L^{B,*}_\sigma(1-s)}
  =\gamma_\infty(s,\tau_\infty\times\pi_\infty)
     \prod_{v^+\in\mathcal B}
          \frac{A_{-,\sigma,v^+}(X_{v^+})}
               {A_{+,\sigma,v^+}(X_{v^+})}.
\]
Here we use only the general linear analytic equation with
the undilated trace characters and the sign conversion of
Section~\ref{sec:completed}.

The finite products over
the inducing terms give the gamma factors by multiplicativity.
The omitted finite epsilon factors are one, by the choices
of $\mathcal B$ and $B$. The infinite factor is common since
the two lifts have the same infinity type. The products are
nonzero as meromorphic functions by convergence far to the
right for each orientation. Thus equality of
\eqref{eq:global-raw} gives \eqref{eq:relative-product} on
all the indicated lines.

Clear denominators before using density. Each such line
takes care of the possible common imaginary twist in
Lemma~\ref{lem:dense-supercuspidal}. Therefore the cleared
Laurent identity holds on the full refined torus. To restrict
it to the original lists, use representatives of all factors
with denominators in $\mathcal S$. This is possible also for
the reciprocal factors by Proposition~\ref{prop:raw-gamma}.
None of these denominators vanishes identically under the
substitution of Lemma~\ref{lem:refine-gamma}, since every
common line there stays a common line. That lemma now proves
the required identity.
\end{proof}

\subsection{A quotient of two Siegel periods}
\label{sec:siegel-global}

\sectionopening{In this subsection, we compare two Siegel periods. The
quotient in Proposition~\ref{prop:global-siegel} supplies the global
identity required in Section~\ref{sec:density}.}

We prove \eqref{eq:global-raw} by the equal-rank unitary
Rankin--Selberg method. For the local integrals and the global
functional equation of Ben-Artzi--Soudry and Morimoto--Soudry
see \cite[\S\S2.2 and 4.2, pp.~5--9, 13]{CW}. We give the argument
for this quotient because only the unnormalized local
intertwiner is needed. In particular we do not invoke any
identification of unitary gamma factors via local parameters.

\begin{proposition}\label{prop:global-siegel}
Let $\sigma,\sigma_0$ be globally inverse-character generic
cuspidal summands with the same indicated representation at
infinity. Suppose \eqref{eq:strict-odd} holds at inert places.
Let $\tau,\tau_0$ be unitary cuspidal representations of general linear groups giving the
Satake matching of Section~\ref{sec:unitary-good} off
$\mathcal B$ for the respective summands. For every test
$\pi$ of Section~\ref{sec:density}, the two functions
\eqref{eq:global-raw} agree.
\end{proposition}
\begin{proof}
Write $[D]=D(k^+)\backslash D(\A_{k^+})$ for groups downstairs,
using the analogous notation over $k$. Normalize unipotent
quotients to volume one, and use products of the earlier local
measures on the other groups.

Fixed positive conversion factors
in disintegration of measures are kept the same for both
summands. We write $H'$ also for the global even group,
$P=LN$ for its Siegel parabolic, $N_m$ for the general
linear upper unipotent and $V_H=\iota(N_m)N$. Take compatible
integral compact groups at finite places and intersections
with the ordinary unitary matrix groups at infinity. These
are in good position for the upper parabolics. At the finite
places this is the lattice decomposition proved in
Section~\ref{sec:unitary-sections}.

At infinity an isotropic
flag admits an orthonormal adapted basis and its images under
the matrix of the form give orthogonal partners. In the odd
case the remaining positive line completes the basis. This
gives the triangular decompositions and identifies the
compact subgroup of the Siegel Levi with the usual unitary
group. The modulus of $P$ is $|\det a|_{\A_k}^{m}$, by
the skew Hermitian calculation above.

\proofstep{The vectors and the Eisenstein equation}
For $\varphi$ in either unitary cuspidal representation use $W_\varphi$ of
\eqref{eq:unfolded-global}. On the general linear side take
ordinary Whittaker coefficients with character $\chi$ on
$N_m$ (the trace character on the simple entries). They
are nonzero on a cuspidal representation. Indeed expand
successively in the last column above the diagonal, then
the preceding column, and so on. The zero Fourier term at
the $j$-th column of length $j-1$ is zero by cuspidality
along the parabolic with first block of size $j-1$.

Its radical consists of that column together with the
entries with first index $<j$ in the columns already integrated, where
the previous simple characters are trivial. The nonzero
covectors form one orbit of $\GL_{j-1}(k)$, so some translate has
nonzero coefficient at the last coordinate covector. This proves
the assertion by descent, starting with a nonzero value
and including the empty expansion in rank one.

For pure finite vectors the coefficients factor as products
of local Whittaker functions. Here are details of the
normalizations and continuity used in this assertion.
Work with the irreducible smooth cuspidal realizations
and their compact-finite vectors as in
\cite[Thms.~3.7, 3.12, 3.15 and 4.30]{GZ}. At fixed finite
level the smooth vectors embed continuously as smooth
automorphic forms of uniform moderate growth. Their
Whittaker functionals are continuous by compactness of
the unipotent quotient.

At infinity we use smooth
Whittaker multiplicity one in
\cite[pp.~152, 182--185, Cor.~8.3 and Thm.~9.2]{CHM}.
The real groups here are quasi-split linear reductive,
the modules irreducible and the characters nondegenerate
unitary. At finite places use the uniqueness in the proof
of Proposition~\ref{prop:raw-gamma} and the general linear
uniqueness of \cite[\S1.4, p.~8]{Mat}. On fixing the other
tensor vectors these results apply to each variable.

Start with one pure tensor with nonzero coefficient at one,
normalizing almost all local factors to be one there.
Such a tensor exists by nonvanishing and density. Varying
one factor at a time proves the product formula on finite
tensors, then continuity extends it in the infinite
variables. In particular the two odd cuspidal representations may be tested
with exactly the same infinite Whittaker function $W_\infty$.
Absorb any overall constants in the choice of the global
vectors.

Local Whittaker functions obtained this way are
bounded, since the global unitary cuspidal representations are bounded and
all other factors can be held nonzero. This applies to
derivatives at infinity as well, with a bound uniform for
compact sets of right translates. The bounds on smooth
vectors are continuous seminorm bounds by the rapid decay
assertion used below.

Realize the minus data by pulling the cuspidal representation
$\pi$ back by $a\mapsto a^\natural$ on the adèles of the
Levi. This preserves rational points and cuspidality. In
Whittaker functions the result is exactly $B^*$, since
$d_*$ is rational and the change $n\mapsto d_*n^\natural d_*^{-1}$
preserves the rational unipotent lattice, quotient volume
and character. Take a compact-finite section induced from
this cuspidal representation. In scalar automorphic notation write it as
$\Phi_{-z}$ with
\[
 \Phi_{-z}(n\iota(a)k)
     =|\det a|_{\A_k}^{m/2-z}\phi_k(a)
       \qquad(n\in N(\A_{k^+})).
\]
Here $k$ in a group argument denotes a compact element
and $\phi_k$ the corresponding Levi cuspidal vector.

The
dependence on the compact element is that of a pure tensor
of local sections, with the usual covariance under the
compact Levi. In particular the scalar formula is obtained
by realizing the tensor of their compact values as a Levi
cusp form and evaluating it at $a$. Allow finite sums of
such sections. Define the transform
\[
 \mathcal W\Phi(h,a)=|\det a|_{\A_k}^{-m/2}
     \int_{[N_m]}\Phi(\iota(na)h)\chi(n)^{-1}\,dn .
\]

Thus $\mathcal W\Phi_{-z}$ has the local minus sections as
its factors with the twists included in the Levi argument.
At $v^+\in\mathcal B$ we can use arbitrary compact-model
sections of this induction. Indeed the local products
defining $\pi_v$ are irreducible and have the specified
Whittaker models. Elsewhere take the normalized spherical
sections. At infinity the compact values span a finite
dimensional space of Levi cuspidal vectors.

Consider
\begin{equation}\label{eq:siegel-period}
   I_\sigma(z)=\int_{[H']} \varphi(h)E(h,\Phi_{-z})\,dh,
   \qquad E(h,\Phi_{-z})=
          \sum_{\gamma\in P(k^+)\backslash H'(k^+)}
                            \Phi_{-z}(\gamma h).
\end{equation}
Use \cite[\S2.2, theorem of \S2.3, parts~(1), (3)--(5), pp.~5--6]{BL}
with the modulus half power included in the initial section.
This is an automorphic form on
$N(\A_{k^+})P(k^+)\backslash H'(\A_{k^+})$ by construction,
with compact-finite translates and finite infinitesimal
type on the Levi. The split center of the Levi has one
dimension, and $w$ takes the inducing parameter to its
negative. Thus the series converges absolutely for
$\Re z\ll0$, continues meromorphically in the space of
uniform moderate growth and equals
$E(h,\Phi'_z)$ with the transformed section given initially by
\begin{equation}\label{eq:global-M}
       \Phi'_z(g)=
         \int_{N(\A_{k^+})}\Phi_{-z}(w n g)\,dn .
\end{equation}
Here $w=w^{-1}$ by the block formula and
$wNw^{-1}\cap N=1$. The measure gives the adelic unipotent
quotient volume one as in \cite[\S2.2, p.~5, n.~1]{BL}.
Thus \eqref{eq:global-M} has the stated normalization.
After removal of the twist its meromorphic continuation
takes values in a finite-dimensional space of automorphic
sections.

The transformed section has cuspidal Levi values and a
unitary Levi central character after removal of
$|\det|^{m/2+z}$. In the integral move $\iota(a)$ past
$w n$ on the left. This replaces $a$ by $a^\natural$
and contributes the Jacobian $|\det a|^m$. The central
character assertion follows, and the constant term along
any proper standard Levi radical vanishes since $\natural$
takes it to another such radical. The change of order
here involves a compact unipotent quotient.

Absolute
convergence locally uniformly in $g$ follows also by
majorizing with the integral for the trivial Levi data
and the real parameter, since the compact family of Levi
cusp forms is bounded. These identities continue
meromorphically, proving the assertion. Consequently
the transformed compact values, with the modulus and
twist removed, are again bounded cusp forms at every
regular parameter.

For the pairing in \eqref{eq:siegel-period} we give the
growth check. In the notation of
\cite[\S7.1, pp.~26--27, \S7.4, proof of the lemma,
pp.~32--33]{BL}, the rapid decay being taken there from Moeglin and
Waldspurger, a Siegel domain in the minimal parabolic
quotient projects onto the automorphic quotient with
uniformly bounded multiplicity, and smooth cuspidal
functions of uniform moderate growth decay faster there
than $e^{-R\|H_0\|}$ for every $R>0$ in the absence of
a split center. To see continuity, fix the finite level and
the order of uniform moderate growth. The cuspidal subspace
of the resulting Fr\'echet space is closed, since each constant
term at a point is an integral over a compact unipotent quotient.
For each $R$, restriction to the Siegel set takes values in the
Banach space of continuous functions with finite norm
$\sup_g e^{R\|H_0(g)\|}|f(g)|$. Point evaluations are continuous
on both spaces, so the graph is closed. The closed graph theorem
gives the asserted continuous bound.

For the Levi cuspidal functions the same
assertion applies with the split center coordinate bounded,
which suffices by their unitary central characters. Both
unitary groups have anisotropic center. The simple
positive ratios on the even diagonal are $t_i/t_{i+1}$
and $t_m^2$ on the real split torus, with the last root
$t_m$ for the odd group. The same lower bounds in logarithmic
coordinates, after a fixed change of constants, therefore
give an odd Siegel domain containing the image of the even
one. The unipotent and compact factors embed as well.

The two height norms there are comparable since the
diagonal has the same $m$ independent coordinates.
The measure in height coordinates is bounded by a constant
times an exponential of the norm, by triangular decomposition,
the Borel modulus, compact unipotent quotients and compactness
of the norm-one idèle class group. Thus restriction and
pairing with $\varphi$ defines a continuous linear functional
on each uniform moderate growth space of the even quotient,
and hence on their inductive limit.

This proves meromorphy
of the period. In the initial half-plane the absolute
Eisenstein sum is bounded by a constant times the Eisenstein
series with constant Levi function one and the same real
exponent. This series has moderate growth there by the
same theorem. Thus one can unfold the series absolutely.
The identical argument applies to the transformed section
in the opposite half-plane.

\proofstep{Fourier expansion in the middle column}
For either of the two sections $\Phi$ in its convergence
half-plane we claim the unfolding
\begin{equation}\label{eq:siegel-unfold}
 \int_{[H']}\varphi(h)E(h,\Phi)\,dh
   =c_H\int_{V_H(\A_{k^+})\backslash H'(\A_{k^+})}
          W_\varphi(h)\mathcal W\Phi(h,1)\,dh ,
\end{equation}
where $c_H>0$ depends only on measures. First integrate
over $P(k^+)\backslash H'(\A_{k^+})$. Since $\Phi$ is
left invariant by $N(\A_{k^+})$, replace $\varphi$ by its
average over $[N]$. For $1\le j\le m$ let $V_j\subset V$
consist of matrices whose upper left $j$ by $j$ block is
the identity, and put $V_{m+1}=N$. Let $F_j$ denote the
coefficient of $\varphi$ on $[V_j]$ with weight $\Psi$
as in \eqref{eq:unfolded-global}. Thus $F_{m+1}$ is the
average just taken and $F_1=W_\varphi$.

The quotient $V_j/V_{j+1}$ is the additive column of
length $j$ at position $j+1$, the middle column for $j=m$.
In the latter case use the representatives $u(y)$, with
a rational trace-one choice of $\theta$. Their product law
modulo $N$ is addition. The character on $V_{j+1}$ is
preserved by the column group and the embedded
$\GL_j(k)$. Consequently $F_{j+1}$ on left translation
in the column is periodic modulo $k^j$.

Its constant term
vanishes. Indeed the radical of the odd parabolic stabilizing
the first $j$-plane is normal in $V_j$, and the old
character is trivial on it. This is immediate from the
diagonal block sizes $j,M-2j,j$ since the old simple
entries lie inside the middle block. Integrating that
radical first gives zero by cuspidality.

The other Fourier characters are a single orbit indexed
by $P_j(k)\backslash\GL_j(k)$, where $P_j$ fixes the last
coordinate covector $e_j$. Its Fourier coefficient is $F_j$, so
\[
        F_{j+1}(h)=
            \sum_{\gamma\in P_j(k)\backslash\GL_j(k)}
                        F_j(\iota(\gamma)h).
\]
In this formula smaller matrices are extended by an identity
block. It follows by conjugating the column by $\gamma$ and
using rational invariance. Changes of variables on rational
unipotent quotients preserve probability measure.

The
Fourier series at each step converges absolutely by smoothness,
since at fixed finite level it is a Fourier series on a
compact real torus, and repeated differentiation gives
summable coefficients. Equivalently, the covectors in $k^j$
lie in a fixed fractional lattice by finite invariance, and
are rapidly decreasing at infinity. The trace pairing
identifies these covectors with all characters, by the usual
duality of the additive adèle quotient.

Explicitly, killing a product of open finite lattices
identifies the quotient in one variable with the infinite
space modulo the corresponding fractional ideal by Chinese
remaindering. The dual lattice is its trace dual, and the
finite characters on it are forced by triviality on $k$.

Iterating gives the sum of $W_\varphi(\iota(\gamma)h)$
over $N_m(k)\backslash\GL_m(k)$ since
$P_j=\GL_{j-1}\ltimes\mathbb G_a^{j-1}$ and the column
is in the upper unipotent. The absolute verification for
rearranging the nested sums under the integral is given
below. Unfold this last sum, using rational Levi invariance
of $\Phi$. Integrating over $[N_m]$ now gives
$\mathcal W\Phi(h,1)$ because $W_\varphi$ has the inverse
character. This proves \eqref{eq:siegel-unfold}.

For the absolute verification after the column expansions
it suffices by Tonelli to integrate
$|W_\varphi(h)\Phi(h)|$ over
$N_m(k)N(\A_{k^+})\backslash H'(\A_{k^+})$, identifying
$N_m$ with its image under $\iota$. Write $\delta$ for
the real part of the inducing shift, so
$\delta=-\Re z$ or $\Re z$, respectively.
The bound for the Levi cuspidal values gives on the full
triangular decomposition $h=v_H\iota(t)k$
\[
            |\Phi(h)|\le C_z|\det t|^{m/2+\delta}.
\]
This bound and the absolute value of $W_\varphi$ are
invariant by the upper unipotent, whose remaining rational
quotient has finite volume.

At finite places the bounded
local Whittaker functions, support inequalities preceding
\eqref{eq:inert-jac}, and the quotient volumes of
Section~\ref{sec:unitary-unfolding} give convergent
geometric sums when $\delta$ is large. At spherical places
with the matching one can use the same uniform bound on
all local odd Whittaker functions of value one.

Indeed vary only that one local argument in the bounded
global Whittaker function, holding the other factors at
fixed nonzero values and using the identity at all good
places. The zero tuple contributes one at every such place,
and the rest is $O(Q_{v^+}^{-2})$ for sufficiently large
$\delta$. For the remaining places the lower bounds on
the tuples are fixed and finite.

At each infinite place write $t_i>0$ for the positive
diagonal coordinates, $r_i=t_i/t_{i+1}$ for $i<m$ and
$r_m=t_m$. For every $D$,
\begin{equation}\label{eq:arch-Wh-global}
       |W_\infty(\iota(t)k)|\ll_D
            \prod_{\phi}\prod_{i=1}^m(1+r_{\phi,i})^{-D}.
\end{equation}
Indeed right differentiation in a simple root direction
conjugated by $k^{-1}$ differentiates the character on
the left with a nonzero constant times $r_i$ at the
diagonal. Use the middle column for the last simple root.
Products of derivatives give products of these factors by
left equivariance of every right derivative.

All the
derivative bounds are uniform on the compact group by
boundedness of the corresponding smooth cusp forms.
In these coordinates $|\det t|$ is the product of
$r_{\phi,i}^{2i}$ and the triangular measure adds fixed
monomial powers to the product of multiplicative measures.
Taking $\delta$ large first and then $D$ large proves
integrability. This verifies the exchanges in
\eqref{eq:siegel-unfold} and gives the same convergence
with the transformed Whittaker section in place of $\Phi$.

\proofstep{Preserving the finite factors under continuation}
We explain why no archimedean functional equation for
individual local integrals is required. In the left
half-plane of convergence, \eqref{eq:global-M} gives
\begin{equation}\label{eq:transform-global-M}
   \mathcal W\Phi'_z(h,a)
     =\int_{N(\A_{k^+})}
           \mathcal W\Phi_{-z}(w n h,d_*a^\natural)\,dn .
\end{equation}
In fact passing $\iota(ua)$ through $w n$ for $u\in N_m$
gives the Jacobian $|\det a|^m$ already computed.
The two half powers cancel it since
$|\det a^\natural|=|\det a|^{-1}$. Insert the rational
$d_*$ and change $u$ to $d_*u^\natural d_*^{-1}$.
This proves the formula with exactly the transport of
\eqref{eq:even-intertwiner}.

Fix pure sections at the finite places. At $v^+\in\mathcal B$
put $g_{v^+}=\mathcal M f_{-,v^+}$, where $f_{-,v^+}$
is the chosen compact-model minus section on the line for
$\pi$. Off $\mathcal B$ put $g_{v^+}=f_{+,v^+}^\circ$.
For all parameters outside a countable set we have
\begin{equation}\label{eq:continue-local}
       \mathcal W\Phi'_z(h,a)
         =G_{\infty,z}(h_\infty,a_\infty)
             \prod_{v^+<\infty}g_{v^+}(z,h_{v^+})(a_{v^+})
\end{equation}
for an infinite component common to both periods, using
the same global inducing section.

To see this, hold all but one finite-place pair of arguments
fixed. The integral in \eqref{eq:transform-global-M} converges
absolutely by the same majorant used for \eqref{eq:global-M}
and compactness of the coefficient quotient. Integration in
the selected variable first gives a function proportional
to the local $g_{v^+}$, by Fubini and local intertwining.
At a spherical place the image is in the spherical line.
Thus the two-by-two determinant formed from the global
function and this local function at any two pairs of
arguments is zero.

This relation continues meromorphically
in $z$, by the theorem of \S2.3 of \cite{BL} on the global side
and Lemma~\ref{lem:siegel} on the finite side. Each nonzero
local section has nonzero image generically on the line by
that lemma and irreducibility of $\pi_v$ on the whole
common twist line. This last point makes the Whittaker
realization injective. For each place fix a nonzero
evaluation generically, taking the identity pair off
$\mathcal B$. Exclude its zeros, the local poles and the
global poles. These exclusions are countable.

The local
poles can be taken for a whole compact model at the chosen
level, since at other arguments the induction rule only
inserts monomials. The determinant relation and successive
variation at finitely many places prove
\eqref{eq:continue-local}. Indeed at every other place the
arguments are integral compact and the normalized factor
is one. This proof does not divide by an infinite product of
intertwining scalars.

\proofstep{Nonzero choices}
At each $v^+\in\mathcal B$ choose one common nonzero minus
section and an odd Whittaker vector for each summand so
that the two local minus integrals are nonzero as rational
functions on the line. For each summand separately the
primitive integral of Section~\ref{sec:siegel} gives such
a choice. The compact-model section may be taken constant
along this line, since the initial Levi vector and the
compact subgroup in that construction have this property.
For the two chosen odd vectors a linear combination of the
two sections works outside at most two exceptional scalar
choices. Off $\mathcal B$ use spherical vectors of value one.

At infinity fix a compact-finite Whittaker function
$B_\infty$ for the minus Levi representation without
the norm shift, with $B_\infty(1)\ne0$. Fix a sufficiently
large real $\delta=-z$. We show that for some compact-finite
$W_\infty$ in the indicated odd representation
\begin{equation}\label{eq:arch-Levi-test}
 \int_{N_m(k_\infty)\backslash\GL_m(k_\infty)}
     W_\infty(\iota(a)) B_\infty(a)
              |\det a|^{\delta-m/2}\,da\ne0 ,
\end{equation}
where $k_\infty$ is the product of its complex completions.
This integral is continuous in the smooth odd vector.
Indeed the estimates of \eqref{eq:arch-Wh-global} use
finitely many continuous seminorms, and $B_\infty$ is
bounded by the cuspidal realization.

Suppose it vanished for
all compact-finite vectors, hence for all smooth vectors by
compact approximation. We descend from $j=m$ to $j=0$ in
the analogous integrals for $\GL_j$, embedded by
$\diag(a,I_{m-j})$ in both functions and with determinant
exponent $\delta-m/2-(m-j)$. They all converge for this
choice of $\delta$, enlarged in advance for the finitely
many ranks. The same estimates apply to the varying
coordinates, with the later diagonal entries fixed at one,
and also with any fixed compact set of right translations.

If the $j$-th integral vanishes identically, translate the
odd vector in the column of length $j$ used in the proof
of Proposition~\ref{prop:raw-gamma}. The integrand is
multiplied by $\chi(-e_j a y)$ for every column $y$ at
infinity. Thus the finite complex measure obtained by
pushing the integrand forward by $a\mapsto e_j a$ has zero
Fourier transform. It is zero by Fourier uniqueness, for
example by convolution with shrinking Gaussians.

Near $e_j$ choose a smooth section $s(r)$ of $a\mapsto e_j a$
with $s(e_j)=1$. Write
\[
     a=\begin{pmatrix}b&x\\0&1\end{pmatrix}s(r).
\]
At fixed $r$ the measure in $b,x$ is left Haar on the
mirabolic, hence $|\det b|^{-1}db\,dx$ for Haar measure
$db$ on the smaller general linear group. Indeed left
multiplication changes the additive column measure by
the determinant modulus. The remaining density in $r$ is
smooth and positive by the smooth coordinate map and the
Haar volume form.

Quotienting by $N_j^{\rm up}$ removes
$x$ and replaces $db$ by the smaller unipotent quotient
measure. The remaining integral is continuous in $r$ by
the preceding compact-uniform estimates. Its value at
$e_j$ must vanish. That value is the next integral up to
the positive density, with the exponent decreased by one.
At rank zero we would have $W_\infty(1)B_\infty(1)=0$
for every vector, a contradiction.

To pass from \eqref{eq:arch-Levi-test} to an actual
compact-finite section, put $K=K_{H,\infty}$,
$K_L=\iota^{-1}(P_\infty\cap K)$. Use compact values
\[
       k\longmapsto\int_{K_L} c(\iota(t)k)
                                  R(t^{-1})B_\infty\,dt
\]
with probability measure and $c$ compact-finite on $K$.
These satisfy the required covariance. In the local zeta
integral over all infinite places insert the Levi and
compact decomposition, with the measure factor
$|\det a|^{-m}$. Changing $k$ to $\iota(t)k$ and $a$ to
$at^{-1}$ shows that the integral is the pairing of $c$
with the continuous function on $K$ given by
\eqref{eq:arch-Levi-test} with $W_\infty(\iota(a)k)$ in
place of $W_\infty(\iota(a))$. Its value at one is nonzero.

For example take normalized positive powers of
$(1+\Re\tr(k)/d)/2$ in a faithful unitary matrix
realization of dimension $d$. These are compact-finite,
and the base has its unique maximum at one, so after
normalizing the integrals to one they concentrate at one.
The same approximation applied to a smooth vector under
its compact group justifies the density used above, with
convergence in every continuous seminorm by continuity
of the action. This proves the nonzero assertion for a
common infinite section. Its integral varies holomorphically
in a left half-plane by the absolute estimates, choosing
$\delta$ in the interior of that range.

\proofstep{Comparison of the two half-planes}
Let $P_\sigma(z)$ be the finite product of the local minus
integrals over $\mathcal B$, and $J_\sigma(z)$ the finite
product of the raw scalars there. Both are nonzero
meromorphic functions by the construction and
Proposition~\ref{prop:raw-gamma}. In a left half-plane
the unfolding gives
\[
       I_\sigma(z)= b_-(z)\,L^{B,*}_\sigma(1-s)P_\sigma(z).
\]
Here $b_-$ includes the common infinite integral, measure
constants and the spherical $D_-$ factors.

The latter
product converges to a nonzero value by the estimates of
Section~\ref{sec:unitary-good}, applied to the local
components of the unitary cuspidal representation $\pi$. The inverse roots
at the conjugate place on the minus side give exactly
the dual good product by the two Satake rules there.
Since $b_-$ is common and not identically zero, both
periods are nonzero as meromorphic functions, and the
common quotient continues to the whole plane.

In a right half-plane use the transformed Eisenstein
series, \eqref{eq:siegel-unfold} and
\eqref{eq:continue-local}. We get
\[
       I_\sigma(z)= b_+(z)\,L^B_\sigma(s)
                          J_\sigma(z)P_\sigma(z).
\]

Indeed the integral of $G_{\infty,z}$ against
$W_\infty$ is common, the good products now give $D_+$
times the stated Euler product, and the finite exceptional
integrals are $J_\sigma P_\sigma$ by
\eqref{eq:raw-gamma}. The infinite integral is absolutely
convergent there. Evaluate \eqref{eq:continue-local} with
the finite arguments fixed at the chosen nonzero values
and use the bound for the transformed Levi cusp forms and
\eqref{eq:arch-Wh-global}. All these products are justified
by the absolute unfolding, or by exhausting the restricted
product as in \eqref{eq:unfolded-global}.

These formulas on the right initially omit the countable
exceptional set. At all other points where the period
and its displayed meromorphic factors are finite and nonzero,
$b_+$ is nonzero too. The two displays give, in a left and in a
right half-plane respectively,
\[
 \frac{I_\sigma}{I_{\sigma_0}}
 =\frac{L^{B,*}_\sigma P_\sigma}{L^{B,*}_{\sigma_0}P_{\sigma_0}},
 \qquad
 \frac{I_\sigma}{I_{\sigma_0}}
 =\frac{L^B_\sigma J_\sigma P_\sigma}{L^B_{\sigma_0}J_{\sigma_0}P_{\sigma_0}},
\]
the common factors $b_\mp$ cancelling. Both right sides are
meromorphic on the whole plane by Rankin--Selberg continuation and
the rationality of $P$ and $J$, and the left side is one
meromorphic function. Hence the two right sides agree, and
cancelling the nonzero $P_\sigma$, $P_{\sigma_0}$ gives
\eqref{eq:global-raw}. In
particular no independent continuation of an infinite
local zeta integral was used.
\end{proof}

Combining Propositions~\ref{prop:global-siegel},
\ref{prop:global-raw} and~\ref{prop:paired-sections}
leaves two assertions for the analytic converse. The first is
the existence of the specified unitary cuspidal lifts: a unitary
conjugate self-dual cuspidal representation with the same
infinity type, with the exact prescribed components at the places
of $S_1$, and with the good Satake matching almost everywhere.
The second is the inert estimate \eqref{eq:strict-odd}. A lift
built from the stable twisted trace formula in the generality of
Mok or Kaletha--Minguez--Shin--White would not serve here, since
local base change at ramified places is proved there using the
local correspondence for $\GL_N$.

Section~\ref{sec:trace-ascent}
deduces both assertions from the simple twisted trace formula
of Harris and Labesse, under supercuspidality at two split places,
and from the Jacquet estimate of Section~\ref{sec:inert-orbits}.
Section~\ref{sec:one-split} uses the regular coefficient
at infinity to obtain the two assertions with one split place.
Both proofs are independent of the nonarchimedean
correspondence.

\paperpart{Base change in CM towers}\label{part:cmtower}

\section{Inert and split base change}\label{sec:grp7}

\sectionopening{In this section, we compute inert base change locally and treat base change with split supercuspidal places.}

\subsection{A local calculation for inert base change}
\label{sec:inert-orbits}

\sectionopening{In this subsection, we compute the orbital integrals
at inert places needed for the base change comparison of
Section~\ref{sec:trace-ascent}.}

For the enlarged families we can insist on supercuspidality at
two split places. Under this condition the preceding lift
and exponent requirements can both be obtained from the
trace comparison of Harris and Labesse. We give the local
calculation first. Its purpose is to see a Jacquet
eigenvalue at an inert place even when the unitary
representation there is ramified. We use the idea of
\textit{constantterm} \cite{CT} of varying the positive diagonal in
deep level operators. We will compare the traces of all
positive powers.

In this subsection $E/F$ is an unramified quadratic
extension of nonarchimedean local fields of characteristic
zero. Put $G=\GL_M(E)$, $H=U(F)$, $M=2m+1$, and
\[
     \vartheta(g)=J_M\,{}^t\bar g^{-1}J_M,\qquad H=G^\vartheta.
\]
Thus $H$ now denotes the odd group. For $1\le j\le m$
write
\[
 a=\diag(\varpi I_j,I_{M-2j},\varpi^{-1}I_j)
\]
for a uniformizer $\varpi$ of $F$. Use the upper block
parabolics of sizes $(j,M-2j,j)$ in the two groups, and
write $L_G,L_H$ for their diagonal Levis and
$\delta_G,\delta_H$ for their moduli. The two identities
\begin{equation}\label{eq:inert-moduli}
 \delta_H(a)^{1/2}
       =q_E^{-\sum_{i=1}^j(m+1-i)},\qquad
 \delta_G(a)=\delta_H(a)^2
\end{equation}
follow from the Borel modulus computation above, or from
the weights on the upper radical. In the second identity
the upper radical Lie algebra for $G$ is obtained by
extension of scalars from that of $H$.

For a compact open subgroup $J$, let $e_J$ be its indicator
divided by its Haar volume and $e_{bJ}$ the left translate.
We identify a function on $G$ with its function on the
twisted component by $g\mapsto g\vartheta$. Use the stable
orbital integrals of \cite[\S\S1.5--1.6, pp.~7--10]{HL},
with compatible measures on identified centralizers. Stable base
change is a comparison of stable orbital integrals with no transfer
factor, since the stable transfer is the case of the trivial
endoscopic character \cite[\S1.6, p.~9]{HL}. The centralizers in
the unitary group occurring below are connected, being products of
general linear and unitary groups.

\begin{lemma}\label{lem:inert-orbits}
There are arbitrarily small pairs $J_G,J_H$, with $J_G$
stable under $\vartheta$, such that for every integer $t>0$
\begin{equation}\label{eq:inert-transfer}
              e_{a^t J_G}\quad\longmapsto\quad
                  e_{a^{2t}J_H}
\end{equation}
is stable transfer. Both subgroups have an ordered product
decomposition into their intersections with the upper
radical, Levi and opposite radical, with product probability
measures. Conjugation by $a$ contracts the upper subgroup
into itself and by $a^{-1}$ contracts the lower subgroup
into itself.
\end{lemma}
\begin{proof}
We give coordinates also for residue characteristic two.
All Lie algebras and dimensions here are over $F$.

Put
$\vartheta_*=d\vartheta$ and choose a lattice $D$ in the
fixed Lie algebra $\mathfrak l_H$ of the Levi, and a lattice
$D'$ in the negative eigenspace of $\vartheta_*$ on
$\mathfrak l_G$. These spaces have equal dimension $d$ since
multiplication by a nonzero trace-zero scalar interchanges
them by conjugate linearity of $\vartheta_*$. In the
off-diagonal blocks take the integral matrix lattices
$B_{G,c}$ of weight $c$ under $a$, meaning that conjugation
by $a$ acts by $\varpi^c$, $c\in\{-2,-1,1,2\}$. They are
stable under $\vartheta_*$. Let $B_{H,c}$ be the fixed
sublattices and abbreviate sums over $c$ to $B_G,B_H$.

Multiply all these lattices by the same $\varpi^r$ for
$r$ sufficiently large, keeping the notation. Define
\[
 \begin{aligned}
  J_G^0&=\exp(D\oplus D'\oplus B_G),&
  J_G&=\exp(D\oplus 2D'\oplus B_G),\\
  J_H^0&=\exp(D\oplus B_H),&
  J_H&=\exp(2D\oplus B_H),\qquad J_L=\exp D .
 \end{aligned}
\]

Here are details of the analytic assertions concerning these
coordinates. In any fixed lattice coordinates on the matrix
spaces the exponential and logarithm series converge on a
sufficiently small ball, are inverse there and intertwine
the involutions. This follows by the formal one-variable
identities, using $\ord_p(n!)\le n/(p-1)$ for convergence.
For the logarithm of a product of exponentials the linear
term is the sum of the arguments. All terms of degree at
least two, in the coordinates scaled by $\varpi^r$ on both
source and target, have Lipschitz constant at most
$|\varpi|_F$ for large enough $r$.

Indeed on one fixed
smaller convergence ball the scaled coefficients are
bounded, each further scaling by $\varpi^s$ contributes a factor at most
$|\varpi|_F^s$ in degree at least two, and monomials on the
unit ball are $1$-Lipschitz by telescoping. We may allow
the fixed losses for division by two or changes among the
finitely many lattice bases throughout. The same bound
holds after any substitutions by integral linear matrices
in the initial coordinates.

It follows that these sets are subgroups, with inversion
given by negation in logarithm coordinates. Whenever the
linear term of a product chart is a lattice isomorphism,
the chart is bijective and preserves normalized additive
volume in lattice coordinates. In fact after applying the
inverse linear map one solves $x+R(x)=y$ by iteration of
$x\mapsto y-R(x)$, and the chart maps every residue ball
bijectively onto a ball of the same radius.

Left translations
in each exponential lattice preserve this volume by the
same argument with an added constant. Thus these are the
Haar probabilities. Applying the charts to the ordered
upper, diagonal and lower factors proves the asserted
decompositions. Contraction follows from the signs of the
weights. In particular
\begin{equation}\label{eq:inert-indices}
       \frac{\vol J_G}{\vol J_G^0}=
       \frac{\vol J_H}{\vol J_H^0}=|2|_F^d .
\end{equation}

Define two sets of transverse coordinates
\[
 \begin{aligned}
  \mathcal X_G(t)&=D'\oplus
        \bigoplus_c\varpi^{t\max(c,0)}B_{G,c},\\
  \mathcal X_H(t)&=\bigoplus_c\varpi^{2t\max(c,0)}B_{H,c}.
 \end{aligned}
\]
We claim bijections, with $b=\exp Y$, $Y\in D$,
\begin{align}
 (X,Y)&\longmapsto
       \exp(-X)a^t b\,\vartheta(\exp X)
              &&\text{onto }a^tJ_G,\quad X\in\mathcal X_G(t),
                  \label{eq:chart-G}\\
 (X,Y)&\longmapsto
       \exp(-X)a^{2t}b^2\exp X
              &&\text{onto }a^{2t}J_H,\quad X\in\mathcal X_H(t).
                  \label{eq:chart-H}
\end{align}
Remove the leading $a^t$ on the first line and take
logarithms. The linear term is
\[
        -\operatorname{Ad}(a^{-t})X+\vartheta_*X+Y .
\]
On $D'$ it is $-2$, and on the scaled positive weight
block, expressed in the unscaled source parameter, it
is $-1+\varpi^{tc}\vartheta_*$.

On a negative block it
is $\vartheta_*-\varpi^{-tc}$. Both block maps are
invertible over the integers. This is a lattice
isomorphism onto the defining lattice of $J_G$. In the
second line the Levi term is $2Y$ and on the other blocks
the same argument applies with $2t$ and the identity in
place of $\vartheta_*$. The higher terms are uniformly
small by the preceding argument, since both $X$ and its
conjugate by the inverse positive diagonal are now given
by bounded linear substitutions. The claims follow with
$r$ independent of $t$.

The norm of $a^tb\vartheta$ is $a^{2t}b^2$. For $b,b'$
in $J_L$ any $g\in G$ conjugating $a^{2t}b^2$ to
$a^{2t}(b')^2$ must be block diagonal. Indeed all
eigenvalues in each of the three blocks have the same
valuation and the three valuations are distinct. Thus $g$
conjugates $b^2$ to $(b')^2$ and hence $b$ to $b'$ by
the convergent logarithm and division by two. If it also
conjugates the two twisted elements then $\vartheta(g)=g$.
Conversely, a conjugator in $H$ of the norms conjugates the
twisted elements.

The common centralizer is
$C=Z_{L_H}(b)$. For semisimple $b$ this identification holds
as algebraic groups. Indeed over an algebraic closure the
twisted centralizer for a quadratic restriction of scalars
projects isomorphically to the ordinary centralizer of the
norm in one general linear factor, by solving the equation
in the other factor. The inclusion of the ordinary unitary
centralizer gives that very isomorphism in these coordinates.
The same description gives stable conjugacy by the geometric
conjugacy class of the norm. The representative $b$ is
semisimple precisely when $b^2$ is, and a twisted element
is semisimple precisely when its square is, by the Jordan
decomposition in characteristic zero.

Consequently the rational conjugacy classes in any matching
pair of stable semisimple classes which meet the two supports
correspond bijectively. In particular every ordinary class
meeting the support has a norm representative. We check
the ordinary orbital integrals for corresponding rational
classes. Fix $b\in J_L$ semisimple and put
\[
          \Omega_b=\{l\in L_H:l^{-1}bl\in J_L\}.
\]
The sets of conjugators taking the twisted representative
and its norm into the respective supports are exactly
\[
       \Omega_b\exp\mathcal X_G(t),\qquad
       \Omega_b\exp\mathcal X_H(t).
\]
This follows by removing the exponential in each chart
and applying the conjugator assertion.

For either ambient group $D_0=G,H$, write $s=t,2t$
respectively. In the unscaled transverse chart
$J_L\times\mathcal X_{D_0}(0)\to J_{D_0}^0$,
$(l,X)\mapsto l\exp X$, Haar probabilities are products
as above. Left translation by $L_H$ gives the same chart
over every left coset of $J_L$ in $L_H$. The different
charts are disjoint since $J_{D_0}^0\cap L_H=J_L$.
The relative volume of $\mathcal X_{D_0}(t)$ in the
transverse space is $\delta_{D_0}(a)^s$ by the positive
weights.

Disintegrating on the left by $C$ and dividing
by the volume of $J_{D_0}$ gives the orbital integral
\[
     \frac{\vol J_{D_0}^0}{\vol J_{D_0}}\,
        \delta_{D_0}(a)^s
        \frac{\vol(C\backslash\Omega_b)}{\vol J_L}.
\]
For this disintegration one can first integrate on
$L_H\times\mathcal X_{D_0}(t)$ by the product formula just
proved, then apply the quotient formula to $C\backslash L_H$
in the first coordinate. By \eqref{eq:inert-moduli} and
\eqref{eq:inert-indices} the expressions agree. The
Kottwitz signs in the stable sums agree as well, since
the centralizers are identified. This is exactly stable
matching, proving the lemma.
\end{proof}

\begin{lemma}\label{lem:trace-positive}
For $D_0=G,H$, let $\rho$ be a smooth admissible
representation, $J=J_{D_0}$ as above, and $p$ the
projection to the \emph{unnormalized} Jacquet module along
the upper block radical. For $n>0$ one has
\[
 \tr \rho(e_{a^n J})=
          \tr\bigl(a^n\mid p(\rho^J)\bigr).
\]
The same holds with an intertwining automorphism realizing
$\vartheta$ inserted on both sides in the $G$ case.
\end{lemma}
\begin{proof}
Write $J_+,J_0,J_-$ for the upper, Levi and lower parts
and $e$ for probability averaging on $J$. On $\rho^J$
put $T_n=e\rho(a^n)$.

The vector $\rho(a^n)v$, $v\in\rho^J$,
is fixed by $J_-$ and $J_0$. Thus $T_n v$ is just its
$J_+$ average. In particular $p(T_n v)=a^n p(v)$ and
$T_rT_n=T_{r+n}$ since conjugation by $a^r$ takes
$J_+$ into itself. Every vector in $\rho^J\cap\ker p$
is a finite sum of differences under the upper radical.
The increasing groups $a^{-n}J_+a^n$ exhaust that radical,
so their averages eventually kill the vector. This says
precisely $T_n v=0$ for large $n$.

Hence $T_1$ is
nilpotent on this kernel by finite dimensionality.
The trace of $\rho(a^n)e$ is that of $T_n$ on the fixed
space, which gives the formula. An operator realizing
$\vartheta$ commutes with $e$ and $\rho(a)$ and preserves
the kernel, so multiplying by it leaves that kernel
contribution nilpotent and the same reasoning applies.
\end{proof}

\subsection{Base change with two split supercuspidal places}
\label{sec:trace-ascent}

\sectionopening{In this subsection, we prove the base change assertion
of Theorem~\ref{th:trace-ascent} with supercuspidal components at two
split places.}

\begin{theorem}\label{th:trace-ascent}
Let $k/k^+$ and $M=2m+1$ be as in
Section~\ref{sec:class-padding}. Let $\sigma$ be an
irreducible cuspidal representation of the quasi-split
$U$ of this odd rank. Suppose it is supercuspidal at
two distinct finite places of $k^+$ split in $k$. Then
there exists a unitary conjugate self-dual cuspidal
representation $\tau$ of $\GL_M(\A_k)$ with the following
properties.
\begin{enumerate}
\item The local components at split places and the
unramified components at inert places have the matching of
Section~\ref{sec:unitary-good}, with the exact pair
$(\sigma_{w^+},\sigma_{w^+}^{\vee})$ at a split pair in
the chosen identification, including ramified representations
at split places.

For the infinite type of Section~\ref{sec:unitary-tests}
the lift has the required infinite type of
Section~\ref{sec:class-padding}.
\item At every finite inert place take $\theta$ to be
the maximum absolute real center of the generic segments
of $\tau_v$. Then $\theta<1/2$ and \eqref{eq:inert-jac}
holds for $\sigma_{v^+}$. In particular the required
Whittaker functions satisfy \eqref{eq:strict-odd}.
\end{enumerate}
\end{theorem}

\begin{proof}
Use \cite[Thm.~2.2.2, p.~21]{HL}, with $S_0$ the two
split places. Here the group is already quasi-split,
so the split Jacquet--Langlands transfers in the hypotheses
are the given supercuspidals. The parity condition is met
since $M$ is odd. This is the two-place result proved by
the refined cuspidal trace identity in that paper.
That identity comes from the simple form of the twisted trace
formula \cite[\S1.10, Lemma~1.10.1 and Prop.~1.10.4,
pp.~16--17]{HL}.

The local theorems are the stable transfer and the
stable base change fundamental lemma at unramified places recalled
in \cite[Prop.~1.6.1, p.~9]{HL} and \cite[Lemma~4.1 and Thm.~4.2, pp.~29--30]{LabCM}, with the attributions given
there. These are theorems: the transfer is due to Shelstad and
Bouaziz at archimedean places and to Waldspurger at $p$-adic places,
where the fundamental lemma needed is trivial for a quasi-split
inner form. The stable base change fundamental lemma is due to
Kottwitz for the unit element and to Clozel and Labesse for the
whole spherical Hecke algebra, as needed to separate Hecke strings.

The word \emph{conditional} in the title of \cite{HL} refers to
the local hypothesis of supercuspidality at two split places, which
replaces the full stabilization of the trace formula
\cite[Introduction, p.~1]{HL}. That hypothesis holds here. The other
theorem is the strong cuspidality of truncated supercuspidal
coefficients \cite[Lemmas~1.9.1--1.9.2, p.~15]{HL}. For the exchange convolution see also \cite[p.~16]{HL}. At split
places the comparison is the identity on $\GL_M$. No local
correspondence for supercuspidal representations enters these
statements.
It gives a cuspidal lift fixed by conjugate contragredience.
Its central character is unitary since its positive real
norm exponent equals its own negative. The cuspidal
representation is therefore unitary.

For the choice of form, the alternating signs in the
pinned antidiagonal matrix of \cite[\S1.1, pp.~2--3]{HL}
are removed by multiplying the form by a scalar sign
to give middle entry one and conjugating by a diagonal
sign matrix. This preserves the upper parabolics, integral
compact groups and the positive diagonal used above.
At a split place projection to the chosen factor is the
stated general linear group. At an inert unramified place
the torus norm sends a diagonal $(x_i)$ to
$(x_i/\bar x_{M+1-i})$, as in
\cite[\S1.7, pp.~11--12]{HL}.

An unramified character of
the middle norm-one torus is trivial. Evaluating the other
characters on uniformizers gives exactly the pairs
$t_i,t_i^{-1}$ and an additional $1$. The residue size
upstairs is $Q^2$. This proves the finite assertions in
the first part. At infinity the same theorem matches
infinitesimal characters; on the two complex factors the
inverse transpose in the second projection gives
$\{\lambda_i\}$ and $\{-\lambda_i\}$ of
Section~\ref{sec:unitary-tests}.
The argument of Section~\ref{sec:paired-conductors} for
translated highest weights gives the required angular
characters, using just genericity and unitarity at infinity.

\proofstep{The spectral identity at a fixed inert place}
Fix such a place with completion $E/F$, a cut $j$, and a
pair of subgroups from Lemma~\ref{lem:inert-orbits}. In
the refined trace identity of \cite[Thm.~2.2.1, pp.~20--21]{HL}
fix the string of general linear Hecke eigenvalues of
$\tau$ outside a finite set of places containing this
one, the archimedean places, the two split places and
all exceptions to spherical matching. Use
\eqref{eq:inert-transfer} at the selected place, varying
$t\ge1$. We detail the auxiliary choices to ensure that a
Jacquet trace for $\sigma$ cannot disappear in the
comparison.

At each of the two split places take a compactly supported
truncation of a diagonal coefficient of the dual of the
local component $\rho$ of $\sigma$. More explicitly take
\[
       h(g)={\bf1}_{\ord\det g=0}
                     \overline{\langle\rho(g)u,u\rangle}
\]
for a smooth unit vector $u$, with inner product linear in
the first variable. This has compact support by
supercuspidality and $\langle\rho(h)u,u\rangle>0$ by
integration of the square modulus. Use $h^**h$ as the
ordinary test, where the star on a test function denotes
the convolution adjoint.

Its trace is nonnegative on
unitaries and positive on $\rho$. It is a linear combination
of truncated diagonal coefficients of the same dual.
Indeed the integral is zero off determinant valuation
zero, and on that subgroup convolution translates the
second coefficient on the left, giving another matrix
coefficient. Apply polarization. By
\cite[\S1.9, Lemma~1.9.1 and the split construction on
pp.~14--16]{HL}, these tests select only supercuspidal
components and have twisted associates of the required
type.

In split coordinates making the involution the
exchange, the transfer of a tensor is convolution, by
integration in one of the two coordinates. One may take
the second factor to be a small compact averaging
idempotent fixing the truncated coefficient. Thus at the
first place we meet the truncated coefficient condition
by linearity and at the second the cuspidal condition.

At infinity take adjoint convolution squares $f^**f$ of smooth functions
supported sufficiently near the identity and acting
nontrivially on the specified module, for instance from an
approximate identity. At the remaining exceptional places
take sufficiently small subgroup averages with nonzero
fixed vectors in the specified representation. By
\cite[Lemma~1.6.3, p.~10]{HL} these small tests have
twisted associates, and at a nonsplit such place the transfer
for the second endoscopic character can be taken zero
since the rank is odd.

We include in the exceptional set
the ramification of the auxiliary character of that comparison
and an additional finite inert place, available by Chebotarev,
distinct from the place of the varying test. At this place choose
the ordinary test on $H$ of positive type as above. On the twisted
side replace its associate $g(x)$ by
$\frac12(g(x)+g(\alpha x))$, with $\alpha^M$ not a norm.
By \cite[Lemma~1.6.3, p.~10]{HL} the first transfer is unchanged
and the second vanishes.

This place guarantees that
a nonsplit place with zero second transfer is present whatever the
other exceptional places are; no vanishing is claimed for the test
at the selected place. At unexceptional places take the
spherical units \cite[Prop.~1.6.1, p.~9]{HL}.

Here stable transfer specifies a stable equivalence class
of functions. We take the displayed representatives,
including zero in the second transfer, as in the proof
of \cite[Thm.~2.2.2, p.~21]{HL}. The second sum of the
refined identity consequently vanishes. All auxiliary
functions are independent of $t$.

The twisted side has only the lift $\tau$ on the general
linear group by the uniqueness assertion in
\cite[Thm.~2.2.1]{HL}. Its contribution has the form of
a fixed scalar times
$\tr(\tau_v(e_{a^tJ_G})A_v)$, for an operator $A_v$
realizing $\vartheta$. Indeed factor the intertwining
operator over the selected factor and its complement.
One can take a unitary local isomorphism to the twist,
since the full representation is fixed by the involution.

After removal of this local isomorphism the operator
commutes with the irreducible local action and acts only
on the complementary tensor factor. This follows by
taking matrix entries on that factor and applying Schur's
lemma. Traces then factor, since the selected compact
average has finite rank and the other tests are fixed.
Any ambiguity of normalization is a fixed scalar.

On the ordinary side each contributing cuspidal representation $\sigma'$ is
supercuspidal at the two split places by the choice there,
and has the same weak base change $\tau$ by
\cite[Thms.~2.2.1--2.2.2]{HL}. In particular all their
infinite infinitesimal characters agree, since either
projection of the lifted pair of lists determines the
original one. Only finitely many such cuspidal summands
are visible at the fixed finite level.

To check this, the
finite tests away from the selected place are bi-invariant
at a fixed level. At the selected place one needs only
$J_H$-fixed vectors, even though the translated functions
need not have a common left stabilizer. All these cuspidal
vectors and their infinite derivatives are bounded by
\cite[(4.22), p.~24]{GZ}, which quotes Moeglin and Waldspurger.

Thus their infinite compact-finite modules lie in one
space of fixed growth order and finite level killed by a
fixed power of the central ideal. This space of compact-finite
vectors is finitely generated by
\cite[p.~8 and Prop.~2.5, p.~10]{GZ}, taking a smaller
common level in the defining sequence if necessary. It is
Noetherian over the enveloping algebra, since compact
translates of finitely many generators span a finite
dimensional space and the associated graded enveloping
algebra is polynomial. The direct sum of the nonzero
modules in question must be finite.

It follows that there are a scalar $c$ and finitely many
nonnegative $b_{\sigma'}$, independent of $t$, with
\begin{equation}\label{eq:inert-traces}
     c\,\tr(\tau_v(e_{a^tJ_G})A_v)
       =\sum_{\sigma'} b_{\sigma'}\,
                  \tr\sigma'_{v^+}(e_{a^{2t}J_H})
                       \qquad(t=1,2,\ldots).
\end{equation}
Each ordinary coefficient is a multiplicity times the
product of traces at the other places. The trace of a
convolution square is nonnegative and strictly positive
when the original operator is nonzero. Thus $b_\sigma>0$,
since the tests at the other places act nontrivially on $\sigma$.
Separately, $J_H$ must be small enough that $\sigma_{v^+}$ has
nonzero $J_H$-fixed vectors, so that $\sigma$ occurs in the finite
sum at all. If the Jacquet module of $\sigma_{v^+}$ is zero, the
estimate below holds trivially, with polynomial one.

\proofstep{Comparison of positive powers}
Take an eigenvalue $\lambda$ of $a$ on the unnormalized
Jacquet module of $\sigma_{v^+}$. Choose a preimage of
a nonzero eigenvector and take $r$ large enough in
Lemma~\ref{lem:inert-orbits} for $J_H$ to fix that
preimage. Lemma~\ref{lem:trace-positive} writes the
ordinary side of \eqref{eq:inert-traces} as a finite sum
of powers $\beta^t$, with \emph{positive} coefficients
after zero terms have been omitted. Indeed the coefficients
are sums of the $b_{\sigma'}$ weighted by algebraic
multiplicities. One of these bases is $\lambda^2$.

The twisted side is a finite sum of powers $\mu^t$ of
eigenvalues on the unnormalized general linear Jacquet
module. The coefficients need not be positive. There are
no extra polynomial terms, since $A_v$ commutes with $a$
on the projected space, and its product with a positive
power of the nilpotent part on a generalized eigenspace
is nilpotent. Distinct nonzero bases give linearly independent
sequences for $t\ge1$ by the Vandermonde determinant.
It follows that $\lambda^2$ occurs among the general
linear bases.

For the normalized general linear Jacquet module the
modulus of each eigenvalue at $a$ is at most
$q_E^{2j\theta}$. Indeed apply the same filtration as
in \eqref{eq:jac-roots} at the two cuts $j,M-j$.
The first block receives the largest available exponents
of each segment contributing to it and the last receives
the smallest. The first exponents have mean at least the
respective center and the last mean at most that center,
separately for each segment. This also follows by applying
\cite[Prop.~9.5, p.~198]{Zel} successively.

Evaluation
at $\varpi$ in the first block and $\varpi^{-1}$ in the
last gives a bound of $q_E^{j\theta}$ for each block.
Here the strict bound $\theta<1/2$ is the general linear
generic unitary bound of Lemma~\ref{lem:swap}(1), applicable
to the local components of a unitary cuspidal representation, which are generic
and unitary. Restoring the modulus gives
\[
       |\lambda|^2\le\delta_G(a)^{1/2} q_E^{2j\theta}
                     =\delta_H(a) q_E^{2j\theta}.
\]
To obtain one polynomial on the whole module, take a nonzero
vector $v_0$ in $\sigma_{v^+}$.

Its translates by a maximal
compact subgroup as in the Iwasawa decomposition span a
finite dimensional space $V_0$ by smoothness. The Levi
translates of $p(V_0)$ span the Jacquet module, by irreducibility
and the same decomposition. Choose $r$ so large that $J_H$ fixes
$V_0$. By Lemma~\ref{lem:trace-positive} and its proof the space
$p(\sigma_{v^+}^{J_H})$ is finite dimensional and stable under
$a$. The characteristic polynomial of $a$ there has the bound
\eqref{eq:inert-jac} just proved and annihilates $p(V_0)$.
Since $a$ is central in the Levi, it annihilates all the Levi
translates as well.
This proves the theorem.
\end{proof}

\subsection{One split place with regular coefficients}
\label{sec:one-split}

\sectionopening{In this subsection, we replace one of the two split
conditions in Theorem~\ref{th:trace-ascent} by regular coefficients at
infinity. We then deduce Corollary~\ref{cor:two-split-converse}.}

For the actual tests a second finite prescription can be
dispensed with. At infinity the required representation is
already a discrete series. A cohomological trace there has
the two properties needed in the proof. It is a cuspidal
test at another place, and it gives equal signs to all
contributing unitary representations.

\begin{theorem}\label{th:trace-one}
Keep the field and group of Theorem~\ref{th:trace-ascent}.
Suppose $\sigma$ is cuspidal, is supercuspidal at one
finite split place $u^+$ and has at each real place the
discrete series of Section~\ref{sec:unitary-tests} with
$d_\phi\ge2$. The two conclusions of
Theorem~\ref{th:trace-ascent} hold, including the bound
at every inert place. The translations $c_\phi$ may be
arbitrary integers with $c_{\bar\phi}=-c_\phi$.
\end{theorem}

\begin{proof}
\proofstep{The sign at infinity}
Use the chosen embedding $\phi$ at a real place, and put
$\rho=(m,m-1,\ldots,-m)$, $\lambda=(\lambda_i)_{0\le i\le 2m}$
as in Section~\ref{sec:unitary-tests}. The irreducible
algebraic representation $V_\phi$ of highest weight
$\mu=\lambda-\rho$ has strictly decreasing entries in
its highest weight since the gaps are $d_\phi-1$.
Use the Euler--Poincar\'e test with cohomology coefficient
$V_\phi^\vee$. Its trace on every irreducible unitary
representation of $U(m+1,m)$ is zero or one, and is one
on the required discrete series.

Here is the verification. The compact central circle must
act trivially on the tensor in the relative cochain complex,
since it acts trivially on tangent vectors. On the
prescribed series the scalar $z$ acts by
$z^{\sum_i\lambda_i}=z^{Mc_\phi}$, cancelling its action
on $V_\phi^\vee$. One can thus compute for the special
unitary group. Restriction to it
preserves irreducibility since it and the central circle
generate the group. Apply \cite[Prop.~5.4, Thms.~5.5--5.6,
pp.~74--75]{VZ} to this connected semisimple group and
the finite dimensional coefficient.

A contributing unitary
has module $A_{\mathfrak q}(\eta)$ for a Cartan-involution
stable parabolic $\mathfrak q=\mathfrak l+\mathfrak u$.
The lowest weight of the coefficient in a compatible
positive system is $-\eta$, with $\eta$ a character of
$\mathfrak l$. Every root $\alpha$ of $\mathfrak l$ satisfies
$\langle\eta,\alpha^\vee\rangle=0$, while $\mu$ is regular,
also modulo its mean. Hence $\mathfrak l$ is a compact
Cartan and $\mathfrak q$ is a Borel, obtained by ordering
the diagonal weights with the orders in the two compact
blocks fixed. Exactly $m(m+1)$ positive roots are
noncompact.

For such a chamber take $\eta$ to be the highest weight
of $V_\phi$ in that chamber. For the chamber indexed by
$w$ this means using $w\mu$ and the positive half-sum
$w\rho$ together. The weight is integral, dominant
and unitary on the compact Cartan, so satisfies
\cite[(5.1), p.~73]{VZ}. The module is the discrete series
with Harish-Chandra parameter the same permutation of
$\lambda$, by \cite[(6.6)--(6.15) and Thm.~6.16,
pp.~81--83]{VZ}. The circle character is fixed by the
coefficient.

In particular the chamber for the prescribed
discrete series gives that series, by the discrete series
parametrization in \cite[Appendix~A, pp.~41--42]{Atobe}.
Theorem~5.5 of \cite{VZ} gives a line in degree $m(m+1)$
and zero in every other degree, since the Cartan has
zero noncompact part. This proves the assertion on
traces, as $m(m+1)$ is even.

\proofstep{The trace identity}
Write $d=[k^+:\Q]$. On the quasi-split unitary group
take the product of these tests divided by
$\binom{M}{m}^d$. On the twisted general linear group
take the product of the Lefschetz tests divided by
$2^{Md}$. These are stable associates by
\cite[\S4.6, Lemma~4.4 and Remark~4.5, pp.~31--32]{LabCM}.
To fix the dual convention, including nonzero translations,
use \cite[\S3, pp.~110--111, and Thm.~5.1, p.~114]{CLcorr}.
In the notation of \cite[\S4.6, p.~31]{LabCM}, $f_V$
computes cohomology with $V^\vee$. For each chosen $\phi$ the ordinary cohomology coefficient
is $E=V_\phi^\vee$. In exchange coordinates the twisted
cohomology coefficient is $\mathcal F=E\boxtimes E$ with interchange.

Its trace on a twisted element of
norm $\gamma$ is $\tr E(\gamma)$, the multiplier of
the ordinary orbital integral with this cohomology
coefficient. The pinned involution differs from the
Cartan involution by inner conjugation by a unitary
matrix. Its extra actions on the coefficients, vectors
and tangent space cancel on relative cochains by compact
equivariance, as in Lemma~\ref{lem:div-arch}.
Use the full local functions and the one
global positive split central quotient as in
\cite[\S1.10, p.~16]{HL}.

At $u^+$ use the positive test $h^**h$ of the proof
of Theorem~\ref{th:trace-ascent}, for the component
of $\sigma$ there. Take its twisted associate in the
split exchange coordinates. This gives a strongly
cuspidal test on each side. At every other finite
place take sufficiently small probability averages
fixing nonzero vectors of $\sigma$, hyperspecial
wherever it is spherical, with twisted associates
by \cite[Lemma~4.1 and Thm.~4.2, pp.~29--30]{LabCM}.
At split places this is just convolution in exchange
coordinates.

For these tests the ordinary cuspidal trace equals
the twisted cuspidal trace. This is the one-place
case of \cite[Prop.~3.1.1, pp.~23--24]{HL}, with
the general coefficient transfer specified above.
Indeed \cite[Lemma~1.10.1 and proof of Prop.~1.10.4,
pp.~16--17]{HL} applies with the strongly cuspidal
place $u^+$ and \emph{a real place} as the other
cuspidal place. Both infinite tests are cuspidal by
\cite[Lemma~4.4 and proof of Thm.~4.12, pp.~31--32,40]{LabCM}.
Thus both discrete traces reduce to elliptic traces,
and the split supercuspidal component ensures that
only cuspidal representations contribute.

Theorem~4.12 there identifies
the twisted elliptic trace with the stable ordinary
elliptic trace, with constant one. The latter equals
the ordinary elliptic trace by the split cuspidal
test, as in \cite[proof of Cor.~1.10.3, p.~17]{HL}.
In particular we may vary the other finite associates
including at ramified inert components.

\proofstep{Choice of the cuspidal representation of the general linear group}
Outside a fixed finite set of places including the infinite
ones and $u^+$ vary spherical general linear tests with
the base change homomorphism on the ordinary side, as in
\cite[Thm.~4.2, pp.~29--30]{LabCM}. This gives the
Satake matching of Section~\ref{sec:unitary-good}, with
the residue degree and the extra central $1$ at inert
places computed in Theorem~\ref{th:trace-ascent}.
There are only finitely many systems of eigenvalues
in the two traces. On the ordinary side the preceding
cohomology calculation fixes the infinitesimal character
and leaves only finitely many discrete series at infinity.

On the twisted side a contributing cuspidal representation is unitary and
generic and has nonzero cohomology with the stated
coefficient. By \cite[Lemma~4.7, p.~32]{LabCM}
it has the unique such infinite type. Its infinitesimal
character is that of $\mathcal F^\vee$, giving the entries of
$\lambda$ and their negatives in the original coordinates
since the second exchange coordinate uses inverse transpose.
The calculation in Section~\ref{sec:paired-conductors}
therefore gives precisely the prescribed angular list,
also for translated weights. At fixed finite level the
finiteness argument using \cite[Props.~2.5 and~2.8,
p.~10, and (4.22), p.~24]{GZ} in the preceding proof
now applies on both sides.

Select the eigenvalues of $\sigma$ transferred to the
spherical general linear algebras. For every different
system take an operator distinguishing it, subtract its
unwanted eigenvalue times the unit and divide by the
difference of the two eigenvalues. Their product projects
in the trace identity onto this one system. After this
projection all contributing ordinary terms are nonnegative
by the sign calculation and the positivity of the finite
tests, and the chosen term is positive. A twisted cuspidal
term must occur.

There is at most one general linear
representation $\tau$ with the selected system by cuspidal
strong multiplicity one, and it occurs once by multiplicity
one. A nonzero twisted trace forces
$\tau^c\simeq\tau^\vee$, and $\tau$ is unitary. We may
make the projection after enlarging the finite exceptional
set or changing levels. Any surviving twisted term then
belongs to this same $\tau$ by agreement almost everywhere.
In particular the argument gives matching at every inert
place where $\sigma$ is spherical, by keeping that place
outside the exceptional set.

We explain exactness at a split place, including $u^+$.
Mark it exceptional and let $f$ be its ordinary test,
bi-invariant under a compact open subgroup with averaging
idempotent $e$. Suppose the chosen general linear factor of
$\tau$ differs from the local representation of $\sigma$.
In $e\mathcal H e$ for the local Hecke algebra choose $k$
acting as the identity on the latter fixed space and by
zero on the former. Indeed the fixed modules, if nonzero,
are simple, since a nonzero fixed vector generates
and one can average its translates by $e$.

Distinct
irreducibles give distinct modules. For a simple
module $D$ the sum of all proper submodules of
$\mathcal H e\otimes_{e\mathcal H e}D$ is killed by
$e$, since its $e$-part would otherwise contain $D$
which generates. This sum is therefore proper and
the irreducible quotient unique. Apply the elementary
matrix separation in the proof of
Lemma~\ref{lem:matrix-separation} to the two simple
modules over the image algebra, taking
$k=e$ if the unwanted fixed space is zero. Replace $f$
by $k^**f*k$ and use its tensor with $e$ in exchange
coordinates.

This preserves positivity and the chosen
term. At $u^+$ convolutions of the truncated coefficients
are finite sums of translated coefficients, each truncated
at one determinant valuation. Average each on both sides
by $e$ before polarizing, which leaves the total unchanged.
The averaging preserves the valuation and makes both
vectors fixed, so the split construction of
\cite[\S1.9, pp.~14--16]{HL} applies term by term with
this $e$. The exchange trace $\tr((A\otimes B)
\operatorname{swap})=\tr(AB)$ now kills the only possible
twisted term after projection, a contradiction. The
opposite component is determined by conjugate duality.

\proofstep{The inert estimate}
At any selected inert place replace the two tests by
\eqref{eq:inert-transfer} for a fixed sufficiently deep
level, varying the positive integer $t$. Form the finite
list at that level before discarding any representation
whose local trace happens to vanish for a particular $t$.
Project away from this place as above. The ordinary side still has
the nonnegative coefficients of \eqref{eq:inert-traces}
with the coefficient of $\sigma$ positive.

Only the
local trace at the selected place varies, and its fixed
right level suffices for finiteness. On the twisted side
we still have at most $\tau$, whose contribution factors
as in the proof of Theorem~\ref{th:trace-ascent}. Thus
\eqref{eq:inert-traces} holds with constants independent
of $t$. The comparison of positive powers there gives
\eqref{eq:inert-jac} and \eqref{eq:strict-odd}. In
particular no local transfer theorem for a ramified
inert representation is required.
\end{proof}

\begin{corollary}\label{cor:two-split}
The restricted rank-$m$ assertion in
Section~\ref{sec:class-padding} holds for every nonempty
$S_1$. It uses the general linear representation and analytic
theorems specified there and the trace comparisons above.
\end{corollary}
\begin{proof}
Choose the contour bound, the decay order and the weight
threshold in that order as in
Sections~\ref{sec:unitary-kernels}--\ref{sec:unitary-tests},
increasing the threshold to at least two. For each contributing
summand the determinant cuts give supercuspidality at the
prescribed pairs, and the archimedean module is
$\bigotimes_\phi\sigma_\phi$ as proved before \eqref{eq:unfolded-global}.

Thus Theorem~\ref{th:trace-ascent} for at least two pairs
or Theorem~\ref{th:trace-one} for one pair gives the test, with
the stated infinity type and matching, and the required
inert estimates. The choice of lift is independent of the
shift choices by uniqueness. Propositions~\ref{prop:global-siegel}
and~\ref{prop:global-raw} give \eqref{eq:relative-product}
for any two such summands. Proposition~\ref{prop:paired-sections}
gives the common local sections and constants. By
Proposition~\ref{prop:restricted-euler} these yield
\eqref{eq:contours}. Corollary~\ref{cor:unitary-contours}
and Proposition~\ref{prop:unitary-series} then give the
intertwiners. If the unitary group spectrum of $\sigma$
with the prescribed conditions in \eqref{eq:relative-H} is empty, the empty case of
Proposition~\ref{prop:paired-sections} needs no reference summand.
The two spectral pairings vanish, and the plus multiplier is
still nonzero as required in Corollary~\ref{cor:unitary-contours}.
The test family itself is nonempty by Lemma~\ref{lem:nonempty}. No part of
the argument varies the weight threshold with the
cuspidal spectrum or with the number of exceptional
places in the lists.
\end{proof}

\begin{corollary}\label{cor:two-split-converse}
Item~4 of Section~\ref{sec:wild-auxiliary-tensor} holds with a bound
$\kappa(T)$ depending only on the prescribed type and the field.
In particular the test families in both applications may have
arbitrary ramification off their prescribed set.
\end{corollary}
\begin{proof}
Use $m=n$ and $S_1=T_1$. At each rank $r=1,\ldots,n$ take
$B=n+1$, $x=3$ and the corresponding $H$ from the padding
argument. The maximum of the finitely many thresholds of
Corollary~\ref{cor:two-split} for these $H$ suffices.
Indeed, Section~\ref{sec:paired-conductors} verifies the test
for the datum of rank $r=r(X)r(Z)$ with this $B,x$.
Proposition~\ref{prop:complex-test} fixes the infinite factors,
and Proposition~\ref{prop:uniform} and Lemma~\ref{lem:char}
give a single finite-order twist for the entire family.

The conductor and even the choice
of this twist may depend on $X,Z$ and the family of products.
They do not occur in any of the thresholds. Apply
Proposition~\ref{prop:rank-reduction} with the restricted
rank-$m$ assertion of Corollary~\ref{cor:two-split}.
Removing the added lines and undoing the twist give the asserted
support and irreducibility condition. At almost all finite places the
datum consists of unramified lines and every resulting member
is spherical there by the argument following (P). The support
identity there is therefore exactly the weak tensor identity.
\end{proof}

\begin{corollary}\label{cor:unit-root-converse}
Let $k$, $m$, $S_1$, $S$ and the prescribed type be
as in Section~\ref{sec:class-padding}. Fix $1\le r\le m$.
For each $v\notin S$ prescribe $r$ numbers
$a_{i,v}$ of modulus one. Write $\beta_{\tau,v}$
for the multiset giving the inverse standard polynomial
of $\tau_v$, so the polynomial is
$\prod_{\beta\in\beta_{\tau,v}}(1-\beta X)$.
Form the product
\[
  F_\tau(s)=
  \prod_{v\notin S}\prod_{i=1}^r
  \prod_{\beta\in\beta_{\tau,v}}
   (1-\overline{a_{i,v}}\,\beta q_v^{-s})^{-1}.
\]
Take the conjugate self-dual tests of rank $2m+1$
of Section~\ref{sec:class-padding} at one common
sufficiently large step vector.

Suppose the test
there holds at $x=3$ for these functions, using the
unramified local lines with uniformizer values
$\overline{a_{i,v}}$ to specify all factors, including
the dual and epsilon factors. Then a unitary isobaric
sum of rank $r$ is spherical with roots $a_{i,v}$
at every $v\notin S$.
\end{corollary}
\begin{proof}
The Euler formula is exactly the one for these lines,
even when $\tau_v$ is ramified, by unramified translation.
Both products converge absolutely at $\Rea s\ge3$
by the standard root bound $|\beta|<q_v^{1/2}$.

Apply the conclusion of Section~\ref{sec:class-padding}
with support exponent bound zero and
Corollary~\ref{cor:two-split}. The threshold depends
on the rank and type and can be fixed before the
numbers $a_{i,v}$ are given. After cancellation in
(P), at each $v\notin S$ the support of each member
is a submultiset of the prescribed unitary lines.
Their ratios cannot be $\nu_v^{\pm1}$, even with
repetitions. Thus the induction on that submultiset
is irreducible and is the corresponding member,
by the segment criterion and support classification
\cite[(2.2.9), (4.1.3)]{Wed}.

The same holds for
the whole induction. The partition may vary with $v$.
Every member is therefore spherical off $S$ with
all roots of absolute value one. For
a unitary cuspidal representation of rank $e$ shifted by $u$ their
product has modulus $q_v^{-e\Rea u}$ by its central
character. Thus every real shift is zero. Dualizing
the resulting list inverts the conjugated roots,
as required.
\end{proof}

The converse implication of item~4 and the restricted rank-$m$
assertion would be false for an empty test family. Indeed their
hypotheses would then hold for arbitrary local data. The following
construction gives nonemptiness even for one prescribed pair.

\begin{lemma}\label{lem:defcompact}
For the standard positive definite unitary group $U$ in any rank
over $k^+$ with CM extension $k$, the quotient
$U(k^+)\backslash U(\A_{k^+})$ is compact.
\end{lemma}
\begin{proof}
Let $h$ be the Hermitian form and $\psi=\operatorname{Tr}_{k/\Q}h$,
a positive definite rational symmetric form. Let $J$ be the stabilizer
of the completed standard lattice at the finite places. Each finite
adele $g$ of $U$ gives a full $\mathcal O_k$-lattice by intersecting
its translate of this completed lattice with $k^n$.

Its completions
are the prescribed translates. Indeed the translates are sandwiched
between $m$ times and $1/m$ times the completed standard lattice
for one positive integer $m$. Between these bounds the assertion is
the Chinese remainder theorem on a finite quotient. The resulting
integral lattices for $\psi$ all have the same determinant, since the
valuations agree at every rational prime.

In a fixed dimension $r$, positive definite integral lattices of
given determinant $D$ have only finitely many Gram matrices up to
integral basis change. For completeness a shortest nonzero vector
has squared length $a$ bounded in terms of $r,D$. A ball of volume
greater than $\sqrt D$ contains two points differing by a lattice
vector, by integration over a fundamental parallelepiped. This bounds
the length by twice that radius. A shortest vector is primitive.

Orthogonal projection along it gives a quotient lattice whose form
multiplied by $a$ is integral, of determinant $a^{r-2}D$ by elimination.
For $r>1$ use induction on this quotient and lift the resulting bases,
changing each lift by an integral multiple of the shortest vector
to make its pairing with that vector at most $a/2$ in absolute value.
There are only finitely many possibilities for the pairings and
hence for the entire Gram matrix. Rank one starts the induction.

On these lattices each member of a fixed integral basis of
$\mathcal O_k$ acts with operator norm at most the maximum of its
archimedean absolute values, by the expression for $\psi$. In each
of the finitely many bases just obtained its integral matrix therefore
has only finitely many possibilities. Equal Gram matrices and equal
actions yield a $k$-linear isometry for $\psi$, hence for $h$ by
testing the pairing after multiplying one argument by every scalar
of $k$ and using nondegeneracy of the trace pairing.

This is an
element of $U(k^+)$. Equality of the resulting completed lattices
then gives equality of double cosets modulo $J$. Finitely many such
cosets, compactness of $J$ and compactness at infinity prove the
lemma.
\end{proof}

\begin{lemma}\label{lem:nonempty}
Let $T$ be a type of odd prime rank $p=2n+1$ with
$T_1\ne\emptyset$. For all steps $d_\phi=d_{\bar\phi}\ge1$
the family $\mathcal T(T,d)$ is nonempty. The same is true
after adding the integer $c_\phi$ to every entry of the
weight at $\phi$, where $c_{\bar\phi}=-c_\phi$.
\end{lemma}
\begin{proof}
For this existence argument only, if $|T_1|=1$ add
a fresh split place with a distinguished supercuspidal
of rank $p$ from the cyclic construction above.
Removing this extra prescription enlarges the family.
This does not remove an additional Euler factor in the
restricted converse, where the trace argument used the
original prescribed set.

Let $V=k^p$ with the hermitian form $\sum_i x_i\bar y_i$, and let
$U=U(V)$ over $k^+$. Every infinite place of $k^+$ is real with
complex conjugation inducing $c$, so $U(k^+\otimes\R)$ is a product
of compact groups $U(p)$. In particular $U$ is anisotropic, and
$X=U(k^+)\backslash U(\A_{k^+})$ is compact by Lemma~\ref{lem:defcompact}. At a place $v^+$ of
$k^+$ below $v\in T_1$, projection to the $v$-component identifies
$U(k^+_{v^+})$ with $\GL_p(k_v)$. The places of $T_1$ lie over
distinct places of $k^+$ because $T_1\cap T_1^c=\emptyset$.

At the real place below $\phi$ let $W_\phi$ be the irreducible
algebraic representation of $U(p)$ with highest weight
$\lambda_\phi=(c_\phi+(d_\phi-1)(n-i))_{0\le i\le 2n}$.
In particular the translated representation is the original
one tensored with $\det^{c_\phi}$. Since
$-w_0\lambda_\phi=\lambda_{\bar\phi}$, conjugating the
projection and dualizing lead to the same data.
Choose one $\phi$ above each real place
of $k^+$ and put $f_\infty=\prod_\phi\dim W_\phi\,
\overline{\chi_{W_\phi}}$, the product over these chosen
embeddings only, with $\chi$ the character.

At
$v\in T_1$ let $c_v$ be a normalized diagonal coefficient of the
contragredient of $b_v$, and let $f_v=\tau c_v$ with $\tau$ the
characteristic function of $\{g:\det g\in\OO_v^\times\}$. This is a
truncated coefficient in the sense of \cite[\S1.9, pp.~14--15]{HL},
compactly supported and of positive type, since $\tau$ is the
characteristic function of an open subgroup. Here we first replace
$b_v$ by $b_v\nu_v^{-e_v}$, where
$|\omega_{b_v}(x)|=|x|_v^{p e_v}$. The twist has unitary
central character and is unitary by square integrability
modulo the center. Neither the family nor the restriction
to $\{g:\det g\in\OO_v^\times\}$ changes.

At one further
finite place $v_0\notin S(T)$ take $f_{v_0}$ to be the characteristic
function of a small open compact subgroup $K_0$, specified below.
At all remaining finite places take the characteristic function of
a fixed open compact subgroup, hyperspecial almost everywhere.
Put $f=\otimes_v f_v$.

The operator $R(f)$ on $L^2(X)$ has finite rank. Indeed $f$ is
bi-invariant under an open compact subgroup $K'$ of the finite
adèles, $f_\infty$ projects onto the $\otimes_\phi W_\phi$-isotypic
part, and $L^2(X)^{K'}$ is the space of functions on finitely many
quotients of the compact group $U(k^+\otimes\R)$ by finite groups.
Hence $R(f)$ has the continuous kernel
$\sum_{\gamma\in U(k^+)}f(x^{-1}\gamma y)$ and
\[
 \operatorname{tr}R(f)=\int_X\sum_{\gamma\in U(k^+)}f(x^{-1}\gamma x)\,dx
 =\sum_\rho m(\rho)\operatorname{tr}\rho(f),
\]
the sum over irreducible constituents $\rho$ of $L^2(X)$ with
multiplicities $m(\rho)$.

Fix a compact set $C$ mapping onto $X$; it does not depend on
$K_0$. Fix an initial choice $K_0^{(0)}$ with function $f^{(0)}$.
Only finitely many $\gamma\in U(k^+)$ satisfy
$x^{-1}\gamma x\in\operatorname{supp}f^{(0)}$ for some $x\in C$,
since $U(k^+)$ is discrete and the condition defines a compact set.
For each such $\gamma\ne1$, central or not, the compact set
$\{x_{v_0}^{-1}\gamma x_{v_0}:x\in C\}$ does not contain $1$,
because $\gamma_{v_0}\ne1$. Choose $K_0\subset K_0^{(0)}$ disjoint
from these finitely many compact sets.

The support of $f$ only
shrinks, so only $\gamma=1$ contributes. Then
\[
 \operatorname{tr}R(f)=\operatorname{vol}(X)\,f(1)
 =\operatorname{vol}(X)\prod_\phi(\dim W_\phi)^2
 \cdot\prod_{v\ne\infty}f_v(1)>0 .
\]
Hence some $\rho$ has $\operatorname{tr}\rho_v(f_v)\ne0$ at every
place. At infinity this forces $\rho_\infty\simeq\otimes_\phi W_\phi$
by orthogonality of characters. At $v\in T_1$ we need an
\emph{unramified} twist. We prove the precise local assertion,
also for use in arbitrary rank below.

Write $G=\GL_d(k_v)$, $J=\ker(\operatorname{ord}_v\det)$ and
$\beta$ for a unitary supercuspidal representation of $G$.
For a smooth unit vector $b$ set
\[
             h(g)=\mathbf1_J(g)\overline{\langle\beta(g)b,b\rangle},
\]
using an inner product linear in the first variable. For any
smooth irreducible representation $\pi$, if $\pi(h)v_1\ne0$,
consider
\[
 S(x)=\int_J\langle x,\beta(g)b\rangle\,\pi(g)v_1\,dg.
\]
The integral on smooth vectors is a finite sum after subdivision,
since supercuspidal coefficients are compactly supported modulo
the center and the determinant valuation fixes the central
valuation up to a finite set on that support.

By left translation
$S$ intertwines the restrictions to $J$, and $S(b)\ne0$.
For $t=\operatorname{diag}(\varpi,1,\ldots,1)$ the operation
$S\mapsto\pi(t)S\beta(t)^{-1}$ preserves this intertwining space.
Its $d$-th power is scalar multiplication by
$\omega_\pi(\varpi)/\omega_\beta(\varpi)$ since
$t^d\in(\varpi I_d)J$. Hence the span of the iterates of $S$
contains a nonzero eigenvector of eigenvalue $z\ne0$.
This eigenvector intertwines $\beta\otimes z^{\operatorname{ord}_v\det}$
with $\pi$ on $J$ and $t$, hence on $G$. Irreducibility makes
it an isomorphism. Conversely on any such twist the coefficient
of the operator at $b$ is the integral over $J$ of the squared
modulus of the coefficient of $\beta$, which is positive.
Applying this to $b_v$ and $\rho_v$ proves
$\rho_v\simeq b_v\otimes|\det|_v^{z_v}$ for some $z_v\in\C$.

Since $U$ is anisotropic, $\rho$ is cuspidal. It satisfies the
hypotheses of \cite[Thm.~2.2.2, p.~21]{HL}. Indeed $p$ is odd, the
two places chosen in $T_1$ after its possible enlargement
give two split places with $\rho_v$ supercuspidal,
and $U$ is an inner form of the quasi-split unitary group as allowed
there; since $p$ is odd it is quasi-split at every finite place, and
for this definite inner form the proof of that theorem passes through
the transfer of \cite[Thm.~2.1.1, p.~19]{HL}.

The weak base change $\pi$ is a cuspidal conjugate self-dual
representation of $\GL_p(\A_k)$. It is unitary since conjugation
preserves the real norm exponent of its central character and
duality negates it. At $v\in T_1$ we have
\[
 \pi_v\boxtimes\pi_{v^c}\simeq\rho_v\boxtimes\check\rho_v,
 \qquad \pi_v\simeq b_v\otimes|\det|_v^{z_v}.
\]
Here $U(k^+_{v^+})$ is
$\{(g,{}^t\bar g^{-1})\}$ inside $\GL_p(k_v)\times\GL_p(k_{v^c})$, identified with
$\GL_p(k_v)$ by the first projection, and this matches conjugate
self-duality. With the other projection the roles of $v$ and $v^c$
are interchanged; then take $c_v$ to be a coefficient of $b_v$
instead.

At infinity the infinitesimal
characters correspond, which gives the algebraic weight $\lambda_\phi$
at $\phi$. This determines $\pi_\infty$ itself, since $\pi_\infty$ is generic
and unitary: the argument of Section~\ref{sec:paired-conductors}
for translated highest weights, which uses just genericity and
unitarity at infinity, applies as in the proof of
Theorem~\ref{th:trace-ascent}. Thus $\pi$ lies in the specified
family, which for zero translations is $\mathcal T(T,d)$.
Neither theorem uses the nonarchimedean local correspondence.
\end{proof}

\section{Rank reduction in CM towers}\label{sec:grp8}

\sectionopening{In this section, we reduce ranks simultaneously in a CM tower and construct test representations with a character self-twist.}

\subsection{Simultaneous rank reduction in a CM tower}\label{rank:tower}

\sectionopening{In this subsection, we arrange the local rank
reductions simultaneously in a tower of CM fields.
Theorem~\ref{th:wild-conditional} states the resulting reduction to
weak products.}

Let $K$ be a CM number field, $F=K^+$ its maximal real subfield
and $c$ complex conjugation. Assume $K/F$ is unramified at every
finite place. Call a finite place $v$ of $K$ split if $cv\ne v$.
This refers to $K/F$. Splitting completely in a subsequent
extension is a separate condition.

\begin{lemma}[Prime degree prescriptions]\label{rank:prescribe}
Fix a finite Galois extension $X/K$, a prime $\ell$ and a finite
set $T$ of finite places of $F$. At each $u\in T$ split in $K$,
choose a continuous character $F_u^\times\to\mu_\ell$. At each
inert $u\in T$ choose the trivial character, allowing also the
unramified quadratic character when $\ell=2$. There is a totally
real cyclic extension $L/F$ of degree $\ell$ with defining
character having these components, unramified at every inert place,
such that $K'=KL$ has degree $\ell$ over $K$ and $K'\cap X=K$.
\end{lemma}

\begin{proof}
We use Chebotarev density~\cite[Thm.~8.31]{Milne} and the class
field theory of Milne~\cite[Chs.~I and V, especially Ch.~V,
Thms.~3.23, 5.3, 5.5]{CFT}. Finite cyclic idele class quotients
correspond to cyclic extensions. The reciprocity map on units
has image inertia, and restriction corresponds to composition
with the norm.

Choose a place $u_0$ outside $T$ splitting completely in the Galois
closure over $F$ of $X(\mu_\ell)$, away from $\ell$. Its residue
field contains $\mu_\ell$. Add $u_0$ to $T$ and prescribe a
character nontrivial on residue units and trivial on a uniformizer.
Let $V$ consist of the classes in $F^\times/F^{\times\ell}$ whose
valuations outside $T$ are divisible by $\ell$. This is finite.
Dividing the divisor outside $T$ by $\ell$ gives a class in the
$\ell$-torsion of the class group of the ring of $T$-integers.
The kernel consists of classes of $T$-units, finite modulo
$\ell$-th powers by the unit theorem \cite[Thms.~4.4, 5.11]{Milne}.

Put $D=K(\mu_\ell)$. For each class of $V$ nontrivial in
$D^\times/D^{\times\ell}$ choose a place outside $T$ split
completely in $D$ where it is not an $\ell$-th power locally.
For a representative $a$, the extension $D(\sqrt[\ell]{a})/F$ is Galois.
By Chebotarev~\cite[Thm.~8.31]{Milne} we may prescribe the conjugacy
class of a nonidentity element fixing $D$ as Frobenius. The resulting
place splits completely in $D$ and does not split completely in
$D(\sqrt[\ell]{a})$. Let $U$ be the finite set so chosen.

If instead $a$ is an $\ell$-th power in $D$, then for odd
$\ell$ it is one in $F$ by the norm since $[D:F]$ divides
$2(\ell-1)$. For $\ell=2$ it is a square in $K$, hence a square
at split places with even valuation at inert places since $K/F$
is unramified there. Either way the prescribed product on $a$ is one.

Take the ideles modulo $\ell$-th powers, the full infinite factors
and the unit groups outside $T\cup U$. This is a discrete vector
space over $\mathbb F_\ell$ since local $\ell$-th powers are open
at finite places. The prescribed product on the image of the $T$
factors kills its intersection with the diagonal image of $F^\times$.
Indeed such a diagonal element has valuations divisible by $\ell$
outside $T$ and is locally an $\ell$-th power at $U$.

The previous
argument applies. Identifying $\mu_\ell$ with the additive group
of $\mathbb F_\ell$, extend the functional linearly after quotienting
by the diagonal image. The resulting idele class character has
exact order $\ell$ by $u_0$. Its field $L$ is totally real and
ramifies at $u_0$ where $X$ splits completely. Primality gives
both degree and disjointness.
\end{proof}

Now $K'$ is CM with real subfield $L$ and $K'/L$ is unramified
at finite places by base change. At a split pair the two local
prescriptions agree under conjugation. At an inert place with
quadratic prescription the completion of $L$ is the unramified
quadratic completion of $K$. Thus the place of $K$ splits
completely in $K'/K$ and all its prolongations are split in the
CM sense. At unprescribed inert places $K'/K$ is unramified.
At each successive step replace $X$ by its compositum with the
current field. Multiplication of degrees proves disjointness
for the composite tower.

\proofstep{Automorphic hypotheses}
A unitary isobaric sum is a finite multiset of unitary cuspidal
representations. Its support at a finite place is the multiset union
of the local supercuspidal supports. Weak base change raises spherical
roots to the local residue degree almost everywhere. We require the
following properties at the prime steps of Lemma~\ref{rank:prescribe}.
\begin{enumerate}
\item Unitary isobaric weak base change exists and is additive,
preserves rank and takes spherical components to spherical components.
At a completely split place the support is transported by the
completion isomorphism.

\item At a place of local degree $\ell$ every occurrence of a
supercuspidal class $a$ is replaced by the same nonempty multiset
$B(a)$ for every global sum being lifted, of total rank
$\operatorname{rk}a$. Twisting $a$ by a character twists $B(a)$
by its pullback along the local norm. Lines go to norm pullbacks.
If a defining local character of this prime extension fixes $a$
by determinant twist, all entries of $B(a)$ have rank
$\operatorname{rk}(a)/\ell$.
\end{enumerate}
The support rule is needed even for two different globalizations
of one class. A weak identity away from the selected place alone
does not give that rule.

\proofstep{Verification of the cyclic rules}
Both properties follow from \cite[Ch.~3, Thms.~4.2,5.1]{AC}
and Lemma~\ref{lem:B}. In detail, lift the unitary cuspidal
members separately, and at a split place use strong lifting.
At a spherical place the original supports consist of unramified
lines of exponents in $(-1/2,1/2)$. Their norm pullbacks have
the same bound, so are still pairwise unlinked. Their induction
is irreducible and spherical, so the lifted
components are spherical. At a nonsplit place the local rule is exactly that
of the lemma.

If a defining character fixes a singleton, then
its lifted squared norm is $\ell$ by \eqref{eq:gram}.
The two possibilities in \cite[Ch.~1, p.~62 and Lemma~6.10]{AC}
are a singleton and a multiplicity-free orbit of length $\ell$.
The norm excludes the first, so all $\ell$ terms have rank
$\operatorname{rk}(a)/\ell$. This dichotomy
applies first to a unitary representative, which suffices
by unramified twisting. These cyclic results require no
identification of a supercuspidal with a Weil parameter.

For a support $D$ put $h(D)=\sum_{a\in D}(\operatorname{rk}a)^2$.
Each replacement has squared-rank sum at most the old square,
with equality precisely for a singleton, since all ranks are
positive. Thus if the sum does not decrease along a path of places,
every occurrence survives with its rank, and a twisted copy in
another support survives as the corresponding twisted copy.
This follows step by step, including the norm pullback of the twist.

\begin{lemma}[Eliminating self-twists]\label{rank:clean}
Let $R,S$ be disjoint finite sets of finite places of $K$, with
$R$ split in the CM sense and $S$ stable under $c$. Fix an integer
$C\ge1$, a finite family of unitary isobaric sums and $X$ as above.
Under the two automorphic hypotheses there is a tower as above
disjoint from $X$, splitting $S$ completely, such that at every
$w$ above $R$ the following hold for the lifted family.
\begin{enumerate}

\item Every prime $\ell\le C$ distinct from the residue
characteristic divides $q_w-1$, where $q_w$ is the residue
cardinality.
\item No support entry $a$ admits a nontrivial smooth character
$\eta$ with $a\otimes(\eta\circ\det)\simeq a$.
\end{enumerate}
\end{lemma}
\begin{proof}
Enlarge $R$ by its conjugate, which still misses $S$. Take a common
multiple of the orders of $q_v$ modulo all primes $\ell\le C$
coprime to $q_v$, for all $v\in R$, taking one for the empty set. Realize
this residue degree at every pair by factoring it into primes
and applying Lemma~\ref{rank:prescribe} with unramified characters
of exact prime order there and trivial characters below $S$.
The divisibilities persist since subsequent residue cardinalities
are positive integral powers.

Give a conjugate pair weight $(0,0)$ if no entry on either side
has a nontrivial self-twist. Otherwise give it lexicographic weight
$(H,\ell)$ with $H$ the sum of $h$ over the whole family at both
places and $\ell$ the least prime order of a nontrivial self-twist
there. Indeed comparison of central characters gives
$\eta^{\operatorname{rk}a}=1$, so a power of any nontrivial
self-twist has prime order and still fixes $a$.

If the maximum weight is positive, at each pair attaining it
choose a self-twist of the common order $\ell$ at one member.
Prescribe these simultaneously via the real subfield completions,
with trivial prescriptions at all other monitored pairs and below
$S$. Each selected pair has just one pair above it. At the chosen
member the contribution of the fixed occurrence drops from $d^2$
to $\ell(d/\ell)^2$ for $d=\operatorname{rk}a$. All other
contributions are nonincreasing. Every unselected pair splits
completely, giving copies with unchanged weight. The maximum
lexicographic weight strictly decreases. This proves termination,
taking the maximum of the empty set to be $(0,0)$.
\end{proof}

\proofstep{The auxiliary square hypothesis}
For this step restrict to $K$ containing $\sqrt h$ and $\sqrt{-d_0}$
as in the conventions of Section~\ref{sec:wild-auxiliary-tensor}. These conditions persist in our towers.
For a given rank bound $c_0\ge1$, suppose there are integers $M,N$
uniform over these fields with the following property whenever
every place of residue characteristic at most $M$ is split in
the CM sense.

At each split place $v$ and for each supercuspidal
class $a$ of rank at most $c_0$ there exist a unitary cuspidal
$Q$ of rank $N$ and a unitary isobaric sum $Y$ of rank $N^2$
such that
\[
 \operatorname{supp}(Q_v)=
 \{a\otimes|\det|_v^z\}\sqcup\{\xi_1,\ldots,\xi_r\},
 \qquad r=N-\operatorname{rk}a,\quad z\in\mathbb C ,
\]
where the $\xi_i$ are lines, and the spherical roots of $Y$ are
the ordered quotients of those of $Q$ almost everywhere.
We also require the analytic hypotheses for the line identity
\eqref{eq:wild-lines-exact} over each tower field. The square
hypothesis is a separate existence assertion. The argument below
does not deduce it from cyclic lifting.

\begin{proposition}[Rank induction]\label{rank:drop}
Assume the preceding hypotheses, including the splitting of the
places of residue characteristic at most $M$. For $R,S,X$ as in
Lemma~\ref{rank:clean} and a unitary isobaric sum $A$ of rank at
most $c_0$, there is a tower disjoint from $X$ splitting $S$
completely, at whose top every support of the lift of $A$ over
$R$ consists of unramified lines.
\end{proposition}
\begin{proof}
At each $v\in R$ where the support has a nonlinear entry, choose
one such $a_v$ of rank $d>1$ and one auxiliary pair $Q_v^*,Y_v^*$
as above, the star indicating global objects.

Apply
Lemma~\ref{rank:clean} once to the list consisting of $A$ and
\emph{all} the chosen pairs, with $C=\max(c_0,N^2)$. Fix any $w$
above such a $v$ and suppose the value of $h$ for $A$ has not
decreased. The chosen occurrence survives as a class of rank $d$.
If the residue characteristic $p$ does not divide $d$, then
all prime factors of $d$ divide $q_w-1$ and the lemma in
Section~\ref{tame:filtration} supplies a nontrivial
self-twist, contrary to the conclusion of Lemma~\ref{rank:clean}.

Suppose $p\mid d$. Denote the lifts of the chosen pair by $Q',Y'$.
The quotient identity still holds almost everywhere, since taking
a common positive power commutes with taking quotients. The
support rule gives one rank-$d$ class $b$ in $Q'$ at $w$, namely
the corresponding twist of the surviving class, and exactly
$r=N-d$ lines. No self-twist survives on $b$ or on any entry
of the support of $Y'$. Equation~\eqref{eq:wild-lines-exact}
gives exactly $r^2+1$ lines in $Y'$ there. The remaining rank is
\[
   N^2-r^2-1=d(d+2r)-1\equiv-1\pmod p,
\]
so some constituent has rank $1<e\le N^2$ with $p\nmid e$
(Lemma~\ref{lem:rank-obstruction}). Again all its prime factors
divide $q_w-1$, contradicting
the lemma in Section~\ref{tame:filtration} and the exclusion of self-twists.

Thus $h$ drops at \emph{every} prolongation of each place where
a nonlinear entry was present. A support of lines stays so.
Induct on the maximum of $h$ over supports still containing a
nonlinear entry, with empty maximum zero. Each new field still
satisfies the auxiliary field hypotheses, since a prolongation
of a split place remains split and residue characteristic is
unchanged. The global rank of $A$ stays bounded by $c_0$.
This justifies repeating the construction with fresh pairs.

It remains to remove ramification of the lines. To monitor both
members of each pair one may start the entire proof with
$R\cup cR$. Give a pair the sum, over its lines on both sides,
of the orders of their restrictions to units, minus the number of
lines. The orders are finite by smoothness and compactness.
For each positive sum use as second weight the least prime
dividing one of these orders.

At each pair of maximal positive
lexicographic weight choose such a character $\xi$ of unit order
$t$ divisible by the common prime $\ell$. Prescribe the character
$\xi^{t/\ell}$ on units, extended by one on a uniformizer. At
the other pairs and below $S$ prescribe the trivial character.
By local reciprocity the norm image lies in the prescribed kernel,
so the chosen line has new unit order dividing $t/\ell$.
All other unit orders divide their old values. Selected pairs
have a unique pair above them and the rest are copied unchanged.
The maximum again decreases until all lines are unramified.
\end{proof}

\proofstep{Preparation at all finite places}
Suppose each cuspidal summand of $A$ has supercuspidal component
at some place of the conjugation-stable set $S$. Take the finite
set of nonspherical places of the summands, their conjugates and
the places of residue characteristic at most $M$. Include $S$.
In Lemma~\ref{rank:prescribe} take $\ell=2$ and prescribe the
unramified quadratic character below every inert place of this
set and the trivial character below the split ones. Every marked
place splits completely over $K$ and its prolongations are split
in the CM sense.

Use Proposition~\ref{rank:drop} upstairs with
the prolonged protected set and the remaining marked places.
In later steps a place still nonsplit in the CM sense and lying
outside the marked set is unramified in the step. Sphericity
at all originally spherical places persists by hypothesis.
At a protected supercuspidal place the support remains a singleton.
Consequently the lift of each original cuspidal summand stays
cuspidal, since each nonzero summand of an isobaric decomposition
would contribute at least one support entry there.

For completeness, the implication needed for Iwahori invariants
can be seen directly. An irreducible representation with
unramified line support embeds in normalized induction from
an ordered list of these lines. Indeed use the subrepresentation
classification \cite[(2.2.9)(1)--(3), (2.2.10), pp.~23--24]{Wed}
to embed into the induction of the segment submodules. Compose
with their embeddings into inductions of lines by exactness and
transitivity. In this induced
model choose a function $f$ nonzero at the identity, by translating
a nonzero function.

Write $B$ for the upper triangular subgroup,
$I$ for the standard Iwahori subgroup of $\mathrm{GL}_n$, and
$\overline U$ for the lower unitriangular group. Elimination with
unit pivots gives $I=(I\cap B)(I\cap\overline U)$.
For a uniformizer $\varpi$ put
$t=\operatorname{diag}(1,\varpi,\ldots,\varpi^{n-1})$.
For large $j$ the group $t^j(I\cap\overline U)t^{-j}$ is in the
neighborhood of the identity where $f$ is constant. The inducing
character and the modulus are both trivial on $t^j(I\cap B)t^{-j}$
since the diagonal consists of units.

Hence averaging $f$ on the
right over $t^j I t^{-j}$ preserves its nonzero value at the
identity. Translating the average gives a nonzero $I$-fixed
vector in the original subrepresentation. This proves the
Iwahori assertion away from the protected places. Every place
still nonsplit in the CM sense there is spherical. This proof
uses the auxiliary square to treat wild terms.

\proofstep{The preliminary tower without an auxiliary square}
For the restricted tower requirement in the third assertion,
one may work directly with the test pair after the initial
quadratic step of the preparation just described, without applying
Proposition~\ref{rank:drop}. At a place of small residue characteristic
outside the protected set, a prime-rank supercuspidal with a
nontrivial self-twist splits immediately after the corresponding
prime step. Indeed the order of the twist divides the rank by
central characters. At a given marked pair make the step on
one member at a time.

Identify the two completions at a split pair with the completion
of the real subfield. Consider every still nonlinear component
of prime rank $q$ at least the residue characteristic, on either
side of this pair. Write $\xi$ for a nontrivial self-twist of
that component. In a step defined by $\eta$ of prime order,
the kernel of pullback on characters is $\langle\eta\rangle$.
If $\xi$ belongs to this group, it generates it, so the component
splits into lines. Indeed \eqref{eq:gram} gives squared support
norm $q$, and the multiplicity-free orbit in
Lemma~\ref{lem:point-orbit} therefore has $q$ members of total rank $q$. Otherwise, either
the component splits or it remains supercuspidal with nontrivial
self-twist $\xi\circ N$. This follows from the orbit description
of Lemma~\ref{lem:point-orbit}, since a nonsingleton orbit has
prime cardinality dividing $q$, and from twist compatibility in
Lemma~\ref{lem:B}. In particular equal prime ranks cause no
exception. Choose $\eta$ from one remaining occurrence each time.
The number of nonlinear occurrences in question strictly decreases,
since the local step is a field extension on both sides and lines
stay lines. Use trivial prescriptions at other marked pairs and at
the protected set. At larger residue characteristic every
nonlinear entry has rank prime to the residue characteristic.

Enlarge the residue field as in Lemma~\ref{rank:clean} and use
the tame self-twist result of Section~\ref{tame:filtration} to
force a strict decrease. In both arguments the finite set of
marked pairs can be processed one original pair at a time,
performing the same prescriptions simultaneously on all its
copies. The removal of ramification of lines in the last
paragraph of the proof of Proposition~\ref{rank:drop}, which does
not use the auxiliary square, and the protected places then finish
the tower. This proves the restricted assertion of item~3.
In the conjugate self-dual case a step splitting one side
automatically splits the other, by compatibility with duality.
All entries of any remaining factor have rank less than the
residue characteristic, even if
its original local support was arbitrary. This inequality
survives lifting. Take $C$ equal to the larger rank for the
joint family in Lemma~\ref{rank:clean}. Apply
Lemma~\ref{lem:final-lines} separately to each member, whose
total degree is at most $C$. Only lines remain at those places.

For unrestricted ranks one can instead apply the first proof
of Lemma~\ref{lem:stop} to each nonlinear entry, stopping at
its first split. This uses Scholze's geometric result.
Alternatively use Henniart's splitting theorem
\cite[\S1, pp.~138--139]{Hen90}. For a
supercuspidal of rank greater than one over a finite extension
of $\Q_p$, a finite chain of cyclic local extensions, which may
be refined to prime steps, makes its successive base change
cease to be supercuspidal.

The assertion is announced in \cite[\S1.11, pp.~502--503]{Num}
and used in \cite[\S3.2, proof of the lemma, p.~545]{BHK}.
For its dependence on the numerical correspondence see
\cite[p.~3]{HarInc}.

Since Proposition~\ref{rank:drop} recovers a splitting of this kind,
this variant gives no independent proof of that statement. After the initial
quadratic preparation, at each marked pair with a nonlinear
entry on either side choose one such entry and a chain ending
at its first split. Prescribe this chain step by step at this
pair using Lemma~\ref{rank:prescribe} and prescribing trivial
characters at all other marked pairs and below the protected
places. The active pair has only one prolongation pair in the
chain.

Its sum of squared ranks on the two sides strictly drops
by the end, while at the other pairs only unchanged copies arise.
For a finite list of pairs attaining the maximum sum among pairs
with nonlinear entries, do this for each original pair in turn,
using the chosen chain simultaneously on all its copies. Thus
the maximum among pairs still having nonlinear entries strictly
drops. Repetition and the line argument above give the unrestricted
tower, including disjointness and the two splitting requirements.
This version requires neither a weak square nor a change of order
in a tower of local lifts.

\proofstep{Status of this construction}
For the two enlarged test families the two split places used
in Theorem~\ref{th:trace-ascent} are available before the steps
are chosen. The local comparison \eqref{eq:inert-transfer} and
the refined trace identity give \eqref{eq:strict-odd}. With this
bound Proposition~\ref{prop:global-siegel} proves the equality
of \eqref{eq:global-raw}. Propositions~\ref{prop:global-raw}
and~\ref{prop:paired-sections} give the required matching of
sections. Proposition~\ref{prop:restricted-euler} then proves
\eqref{eq:contours} from the restricted Euler equations.
Corollary~\ref{cor:unitary-contours} supplies the necessary
data of \eqref{eq:unitary-series}. Proposition~\ref{prop:unitary-series}
proves the estimates \eqref{eq:cells} from that identity and
the specified local conditions. Proposition~\ref{prop:semiloc}
constructs all the intertwining maps. Thus
Corollary~\ref{cor:two-split-converse} applies both times.

In the geometric variant with Lemma~\ref{lem:half-weights},
the initial product required in item~2 reduces to the following
existence statement. For the ranks and fields in the first
application, choose the two initial types avoiding $U\cup D$,
with the same nonempty half-set, and append the specified
distinguished classes on $U$. For arbitrarily large lower
bounds one needs steps $d_\phi,d'_\phi$ simultaneously as in
item~2 such that \emph{every} pair in these enlarged families
has an isobaric weak tensor over $k$.

No local fixed vectors,
unitarity or exact local factors on this tensor need be prescribed.
Indeed the orbit calculation at $u$ proves unitary cuspidality
and the preliminary tower and Lemma~\ref{lem:half-weights} give
exactness. This uses only preliminary splitting for the two
tests. Applying Proposition~\ref{rank:drop} to obtain that
splitting would beg the question.

The reductions to this point do not give existence.
See Corollary~\ref{cor:wt-end} for a construction with the
local comparison $(\mathrm C_0)$ proved in
Theorem~\ref{th:pd-strict}. The geometric variant uses the
point count and trace comparisons described after
Lemma~\ref{lem:half-weights}.
The families themselves are nonempty by Lemma~\ref{lem:nonempty}.
Subject to the existence statement above, and in the geometric variant
to those geometric theorems, the two applications and the
line counts give the auxiliary square for each prescribed
class; Theorem~\ref{th:wild-conditional} below states this
precisely. The comparison
Theorem~\ref{th:comparison} below is independent of this
conditional construction.

We now state the conditional result. Call a field
\emph{admissible} if it is obtained by finitely many steps $K'=KL$ of
Lemma~\ref{rank:prescribe} from the field $k$ of Section~\ref{sec:wild-auxiliary-tensor},
which satisfies its conventions; then so does every admissible
field. The analytic theorems used over these fields, namely those for
the line identity \eqref{eq:wild-lines-exact}, those listed for
Section~\ref{sec:exact-parahoric} and the trace formula theorems of
Corollary~\ref{cor:two-split-converse}, apply over every
admissible field under the indicated splitting and type
hypotheses.

\begin{theorem}[Cyclic splitting under the weak product hypothesis]
\label{th:wild-conditional}
Fix $c_0\ge1$ and choose the primes $N,p,p'=M$ as in
Proposition~\ref{prop:second-family}. Assume, over every admissible field
in which all places of residue characteristic at most $M$ split in
the CM sense, the following hypothesis.
\begin{enumerate}
\item[(WT)] For each choice of the sets $U,D$ in
the first application of Section~\ref{sec:wild-auxiliary-tensor} with the small residue characteristics
included in $U$, one can first choose initial types of ranks
$p,p'$ on a nonempty common half-set avoiding $U\cup D$
and enlarge them over $U$ as there.

Fix these enlarged types
$T,T'$ before imposing any lower bound on the steps.
Each has at least two prescribed split places over distinct
places of the real subfield. For every $H$ there are common
steps $d_\phi\ge H$ and $d'_\phi\ge pd_\phi$ such that
every pair $\tau\in\mathcal T(T,d)$,
$\tau'\in\mathcal T(T',d')$ has a unitary cuspidal weak tensor
spherical wherever both are spherical off the set $S_0$ of item~2,
with simultaneous cuspidal base changes along some tower as in item~3
on which all three have Iwahori fixed vectors off $S_0$, the product
satisfying the hook condition of item~2.
\end{enumerate}
Then, over every admissible field in which these places split, the
property required in the auxiliary square hypothesis holds for $c_0$
with these $M,N$, and the conclusion of Proposition~\ref{rank:drop} holds for
every unitary isobaric sum of rank at most $c_0$ over such fields;
the preparation step at all finite places arranges the splitting
condition.

In the geometric variant, (WT) may be replaced by the
existence of an isobaric weak tensor for every such pair, by
the geometric results stated after
Lemma~\ref{lem:half-weights}.
In fact Corollary~\ref{cor:first-hook} recovers the entire
conclusion required of each product in (WT) under the geometric
theorems of Section~\ref{sec:direct-stop}.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:cyclic-types} and Proposition~\ref{prop:global-two}
give items~1 and~6. Corollary~\ref{cor:two-split-converse} proves
item~4, with nonempty families by Lemma~\ref{lem:nonempty}.
Corollary~\ref{cor:distinguished-square}, Proposition~\ref{prop:prime-pair}
and Lemma~\ref{lem:unitary-exact} give item~5. Under (WT),
Section~\ref{sec:exact-parahoric} gives the exactness in item~2
for the enlarged families used
here.

In particular take $H\ge\max(1,\kappa(T),\kappa(T'))$
after fixing the types. Proposition~\ref{prop:first-family} uses
all $\tau'$ at the common steps for each fixed $\tau$, since
$Np\le n'$. Once these intermediate products are unitary and exact,
Proposition~\ref{prop:second-family} uses all $\tau$ with $N^2\le n$.
The two prescribed pairs suffice at both stages. This argument
does not give item~2 for the entire initial families.

The tower
used in the first application is the
preliminary one, which Section~\ref{rank:tower} provides because
the places of residue characteristic at most $M$ split; the
unrestricted tower assertion enters only the two variants of
Section~\ref{sec:two-applications} that assume it. The resulting weak
square and Lemma~\ref{lem:square-lines} yield the required character
multiplicities. Proposition~\ref{rank:drop} uses them over each
successive admissible field, which is why the hypotheses are
required over all of them.
\end{proof}

The theorem separates the automorphic existence issue
from its consequences. Corollary~\ref{cor:wt-end} below
addresses (WT) with explicit auxiliary types and weights,
under the further stated hypotheses. Even for $c_0=2$ the test ranks are large.
The first rank bound with nonlinear classes is $c_0=2$. Then the
second application takes $m=2$, $N=5$ and $n_0=N^2+m+1=28$, so the
first application needs $n\ge28$ with $p=2n+1$ prime and
$n'\ge5p+n+1$ with $p'=2n'+1$ prime; the smallest choice is $p=59$
and $p'=653$. For $c_0=3$ it is $p=107$, $p'=1607$.

The
step condition $d'_\phi\ge pd_\phi$ makes the expected tensor regular,
since the infinitesimal characters $\{d_\phi(n-i)\}$ and
$\{d'_\phi(n'-j)\}$ have pairwise distinct sums once
$d'_\phi>(p-1)d_\phi$. Potential automorphy theorems for regular
conjugate self-dual tensor products could therefore supply weak
tensors after suitable CM extensions, but their proofs use the local
correspondence through local-global compatibility, so they cannot
serve in an independent derivation.

Since Lemma~\ref{lem:stop} has a
second proof from public statements that, by the account recalled
there, use the numerical theorem but no local correspondence, and
in ranks prime to the residue characteristic a third proof from
theorems of class (a), the proof of Section~\ref{sec:towers} does
not need Theorem~\ref{th:wild-conditional}. The fourth proof
in Section~\ref{sec:direct-stop} also avoids (WT), in every
rank and without the numerical theorem.

\subsection{Test representations with a character self-twist}
\label{sec:induced-wt}

\sectionopening{In this subsection, we prove all the assertions about
an individual pair in (WT) when one member admits a nontrivial global
character self-twist. We use Proposition~\ref{prop:initial-weak} over
each field in the preliminary tower of Section~\ref{rank:tower}.}

Let $E/k$ be cyclic of prime degree $p$. Let $\theta$ be a unitary
Hecke character of $E$, and write
\[
 P=\operatorname{AI}_{E/k}\theta,\qquad
 Z_E=\operatorname{BC}_{E/k} Z,\qquad
 A=\operatorname{AI}_{E/k}(\theta\otimes Z_E)
\]
for a unitary cuspidal representation $Z$ of rank $d$ prime to $p$. We assume $P$ is
cuspidal. Then $Z_E$ is cuspidal by Arthur and Clozel~\cite[Ch.~3,
Thm.~4.2(a), p.~202]{AC}, since an order-$p$ self-twist would fix
the central character and force $p\mid d$. By
\cite[Ch.~3, Def.~6.1, Thm.~6.2 and (6.1)--(6.2), pp.~215--216]{AC},
$A$ is a unitary isobaric sum. The calculation of the good Euler
polynomials in Proposition~\ref{prop:initial-weak} makes $A$ a weak
tensor, even before proving its cuspidality.

\begin{lemma}\label{lem:induced-parahoric}
Assume $A$ is cuspidal. At a finite place $v$ where $P_v$ has an
Iwahori fixed vector, it is spherical with unramified unitary
support $\{\lambda_1,\ldots,\lambda_p\}$. At every such place,
\begin{equation}\label{eq:induced-parahoric}
             A_v\simeq
             (Z_v\otimes\lambda_1)\times\cdots\times
             (Z_v\otimes\lambda_p).
\end{equation}
If the parahorics of decreasing block sizes $(a_i),(b_i)$ fix nonzero
vectors in $P_v,Z_v$, respectively, then $A_v$ has a nonzero fixed
vector for the parahoric of block sizes
\[
          (H,1,\ldots,1),\qquad H=\sum_i a_i b_i ,
\]
where the shorter sequence is extended by zeros.
\end{lemma}

\begin{proof}
Write $D_v$ for supercuspidal support. For the trivial Iwahori
character, Proposition~\ref{prop:pc-table} shows that $D_v(P)$
consists of unramified characters. Only the local argument is needed
here. Indeed, Lemma~\ref{lem:pc-lines} gives support on characters.
Lift an Iwahori fixed vector to the induction from these characters
by compact averaging. Evaluation at a permutation representative
with nonzero value and invariance under diagonal units show that
each character is unramified.

Put $G=\Gal(E/k)$. The good polynomials and
Theorem~\ref{th:strong} give
\begin{align*}
 \operatorname{BC}_{E/k}P
   &=\mathop{\boxplus}_{\sigma\in G}\theta^\sigma,\\
 \operatorname{BC}_{E/k}A
   &=\mathop{\boxplus}_{\sigma\in G}(\theta^\sigma\otimes Z_E).
\end{align*}
Indeed the $p$-th powers of the $p$ roots above each eigenvalue
at an inert place give that eigenvalue $p$ times. At a split
place the lists concatenate. Both lifts are strong by
\cite[Ch.~3, Def.~1.2, p.~199 and Thm.~5.1, pp.~212--213]{AC}.

If $v$ splits, the two identities give $P_v$ as the induction
of the $\theta_w$ for $w\mid v$, all unitary and, by the Iwahori
hypothesis, unramified. This gives sphericity and
\eqref{eq:induced-parahoric} directly. Otherwise take $w\mid v$
and write $B=B_{E_w/k_v}$ as in Lemma~\ref{lem:B}. Then
\[
 \{\lambda_i\circ N_{E_w/k_v}\}_{i=1}^p
      =B D_v(P)=\{\theta_w^\sigma:\sigma\in G\}.
\]
Each $\lambda_i$ is unitary since its norm pullback is unitary
and the norm subgroup has finite index. A generic irreducible
representation with this support is the irreducible induction
of the unramified unitary characters. Indeed they are pairwise
unlinked, and a generic representation is determined by its
support as in the proof of Theorem~\ref{th:lab-local}. Thus $P_v$
is spherical.

For the remaining identity put
\[
     D=D_v(A),\qquad D'=\coprod_{i=1}^p D_v(Z)\lambda_i .
\]
By the twist rule, the second lift gives
\[
 BD=\coprod_{\sigma\in G} D_w(Z_E)\theta_w^\sigma=BD'.
\]
Let $\eta$ be a generator of the group of idele class characters
attached to $E/k$. Both $P$ and $A$ are invariant under $\eta$,
by their good polynomials and Theorem~\ref{th:strong}. The powers
of $\eta_v$ exhaust the characters of $k_v^\times/N E_w^\times$
by local reciprocity~\cite[Ch.~V, Prop.~5.2 and Thm.~5.3,
pp.~178--179]{CFT}. Therefore $D,D'$ are invariant under this
group. Extending \eqref{eq:gram} bilinearly to differences gives
\[
         0=[B(D-D'),B(D-D')]=p[D-D',D-D'] .
\]
Thus $D=D'$. The induction in \eqref{eq:induced-parahoric} is
irreducible by U(0) in the proof of Lemma~\ref{lem:swap} and
generic by \cite[Thm.~9.7, p.~199]{Zel}. Uniqueness for this
support proves the isomorphism.

To compute the fixed vectors, write $Z_v$ as the generic product
of segments of lengths $h_1,\ldots,h_s$. By
Proposition~\ref{prop:pc-table} the parahoric fixed vector for
$(b_i)$ gives a matrix with entries zero or one, sums $h_j$
over the block indices and sums $b_i$ over the segment indices.
In particular $b_1\le s$ and all the centers are unramified.
The induction in \eqref{eq:induced-parahoric} has $ps$ segments,
the $p$ unramified twists of each of the $s$ segments.

Since
\[
             H\le b_1\sum_i a_i=p b_1\le ps,
\]
assign one position in each of $H$ distinct segments to the first
block and a separate singleton block to each remaining position.
This gives the required matrix for $A_v$, so the same proposition
proves nonvanishing. In particular $A_v$ has an Iwahori fixed vector
when both factors do, and a spherical vector when both factors do.
\end{proof}

\begin{theorem}[An induced test representation]\label{th:induced-wt}
Fix a pair of the enlarged families in
Theorem~\ref{th:wild-conditional}. Suppose one representation admits
a nontrivial self-twist by a Hecke character. Then the pair has a
unitary cuspidal weak tensor, spherical at every finite place where
both factors are spherical. It is exact at every finite place. Along the preliminary
tower of item~3 the product has cuspidal base changes and satisfies
the Iwahori and parahoric conditions in (WT). The tower may be
chosen disjoint from any prescribed finite Galois extension of $k$.
\end{theorem}

\begin{proof}
Interchange the two ranks if necessary. Denote the representation
with self-twist by $P$, its prime rank by $p$, the other member
by $Z$ and its rank by $d$. Thus $p\nmid d$. From
$P\otimes\eta\simeq P$ and $\eta\ne1$ we have $\eta^p=1$ by central
characters. Let $E/k$ be the cyclic extension cut out by $\eta$.
Arthur and Clozel~\cite[Ch.~3, Thm.~4.2(b),(e), p.~202]{AC}
give the lift of $P$ as the orbit of a unitary cuspidal representation of rank one,
say $\theta$. The uniqueness in part~(e) and the induction formula
in \cite[Ch.~3, pp.~215--217]{AC} give $P\simeq\operatorname{AI}_{E/k}\theta$.

At a complex place $v$ of $k$ the extension splits completely.
The characters $\theta_w$ for $w\mid v$ are the inducing characters
of $P_v$ by strong lifting. For $\phi$ inducing $v$ they have the
distinct angular indices
\[
                 2d_\phi(n-i),\qquad 0\le i\le 2n,\quad p=2n+1,
\]
where $d_\phi$ denotes the step for $P$, by the calculation before
Proposition~\ref{prop:complex-test}. Each $1\ne\sigma\in\Gal(E/k)$
permutes the $p$ places above $v$ without a fixed point. Hence
$\theta^\sigma/\theta$ has nonzero angular index at every one
of these places, and $(\theta^\sigma/\theta)^d\ne1$.
Proposition~\ref{prop:initial-weak} now gives the unitary cuspidal representation $A$
and exactness for all finite character twists.

Take the preliminary tower in Section~\ref{rank:tower}, which uses
the self-twists prescribed at the places of small residue characteristic.
It does not use the auxiliary square of Proposition~\ref{rank:drop}.
In Lemma~\ref{rank:prescribe} include $E$ together with the prescribed
Galois extension in the field to be avoided. At each later step use
their compositum with the current field. Thus for every intermediate
field $F$ the extension $EF/F$ is cyclic of degree $p$. The two base
changes $P_F,Z_F$ are cuspidal by the preserved supercuspidal place
over $S_0$.

Put $\theta_F=\theta\circ N_{EF/E}$. We claim that
\[
                 P_F\simeq\operatorname{AI}_{EF/F}\theta_F .
\]
Take $v$ outside the finite set of ramified places for the fields
and representations, and a place of $F$ of residue degree $f$
over $v$. The roots on
the left are the $f$-th powers of those at $v$. At a split $v$ the
norm pullbacks give precisely these powers. At an inert $v$ write
$t=\theta_w(\varpi_w)$ and take the $p$ roots of $x^p=t$.
If $p\nmid f$, their $f$-th powers are the $p$ roots of $x^p=t^f$.
If $p\mid f$, this place of $F$ splits in $EF$ and each of
the $p$ characters has value $t^{f/p}$. Thus the good roots agree
in all cases. Apply Theorem~\ref{th:strong}.

At every complex place of $F$ these angular indices remain distinct,
since every completion above a complex place is again $\C$.
Proposition~\ref{prop:initial-weak} over $F$ gives the unitary cuspidal representation
\[
    A_F=\operatorname{AI}_{EF/F}
          \bigl(\theta_F\otimes\operatorname{BC}_{EF/F}Z_F\bigr).
\]
At each step these products are the base changes of the preceding
ones by $(\alpha\beta)^f=\alpha^f\beta^f$ and
Theorem~\ref{th:strong}. Over $k$, apply Lemma~\ref{lem:induced-parahoric}
at the common spherical places. Over the top field both lifted
factors have Iwahori fixed vectors off $S_0$. The same lemma gives
the required parahoric invariants there.
\end{proof}

The self-twist in Theorem~\ref{th:induced-wt} is global.
At a prescribed supercuspidal place $v$ the extension $E/k$ cannot
split, since the split induction is a principal series. Hence
$\eta_v\ne1$ and $P_v\simeq P_v\otimes\eta_v$. A prescribed class
without a nontrivial local self-twist excludes this construction.
The two applications in Section~\ref{sec:two-applications} require
all pairs, including those for which neither representation has a
nontrivial global self-twist.

\begin{proposition}[Two induced members]\label{prop:both-induced}
Let $\tau=\operatorname{AI}_{E/k}\theta$ and
$\tau'=\operatorname{AI}_{E'/k}\theta'$ be cuspidal, with $E/k$ and
$E'/k$ cyclic of distinct prime degrees $p,p'$ and $\theta,\theta'$
unitary Hecke characters. Put $M=EE'$ and $\Gamma=\Gal(M/k)$. Then
\[ \chi=(\theta\circ N_{M/E})(\theta'\circ N_{M/E'}),\qquad
 A=\operatorname{AI}_{M/k}\chi \]
give a unitary isobaric weak tensor of $\tau,\tau'$. It is cuspidal
if and only if the stabilizer of $\chi$ in $\Gamma$ is trivial.
\end{proposition}
\begin{proof}
Since $E\cap E'=k$, the group $\Gamma$ is cyclic of order $pp'$.
Thus $A$ exists by \cite[Ch.~3, Def.~6.1 and Thm.~6.2, p.~215]{AC}.

We check the good-place comparison and the pole criterion.
\begin{enumerate}
\item At a good place $v$, take the embeddings of $E$ and $E'$
over $k$ into an algebraic closure of $k_v$. Their Cartesian
product is the set of embeddings of $M$. An orbit of Frobenius
on the product corresponds to a place $u\mid v$ of $M$. Write
$w,w'$ for its restrictions and $f_u,f_w,f_{w'}$ for the residue
degrees over $v$. The two Frobenius cycles in the factors have
lengths $f_w,f_{w'}$.

On the cycle above $u$, the scalar by which
the $f_u$-th power acts on each line is
\[
 \theta_w(\varpi_w)^{f_u/f_w}
 \theta'_{w'}(\varpi_{w'})^{f_u/f_{w'}}
       =\chi_u(\varpi_u),
\]
by the norm formula. The two sides thus contribute the same
inverse polynomial $1-\chi_u(\varpi_u)X^{f_u}$. This proves weak
matching. For later use, a place $v$ where $\tau$ is
spherical is unramified in $E$: otherwise the character $\eta_v$
attached to $E/k$ is ramified, and $\tau_v\simeq\tau_v\otimes\eta_v$
is impossible for a spherical $\tau_v$.

And $\theta$ is unramified
above $v$: the base change of $\tau$ to $E$ is the isobaric sum of
the conjugates of $\theta$, both sides being isobaric and equal at
almost all places \cite[Thm.~4.4]{JS}, and its components above $v$
are local base changes of the spherical $\tau_v$ along an unramified
extension, hence spherical. The same holds for $\tau'$.
\item On the tensor of the induced parameter of $\chi$ with its dual,
the pairs of embeddings decompose into the $|\Gamma|$ orbits
$\{(g\sigma,\sigma):\sigma\in\Gamma\}$ for $g\in\Gamma$.

The same
calculation gives, for a sufficiently large finite set $S$,
\[ L^S(s,A\times A^\vee)=
        \prod_{g\in\Gamma} L^{S_M}(s,\chi^g\chi^{-1}), \]
where $S_M$ consists of the places over $S$. By the boundary
nonvanishing and pole criterion of Section~\ref{sec:strong}, the
pole order at $1$ on the right is $|\operatorname{Stab}_\Gamma(\chi)|$.
For a unitary isobaric sum
$\boxplus_i m_i\pi_i$ of distinct cuspidal representations the order on the left is
$\sum_i m_i^2$, by the same argument over $k$
\cite[Props.~3.3, 3.6 and Thm.~3.7]{JS}. Thus
\[ |\operatorname{Stab}_\Gamma(\chi)|=\sum_i m_i^2, \]
which equals one precisely when $A$ is cuspidal.
\end{enumerate}
\end{proof}

For a cyclic step $L/k$ of prime degree with $L\cap M=k$, the
base change of $A$ is $\operatorname{AI}_{ML/L}(\chi\circ N_{ML/M})$
by the same computation on Frobenius orbits and Theorem~\ref{th:strong}.
By the pole computation just given, it is cuspidal unless
\[
 \chi^g/\chi\in\langle\omega_{ML/M}\rangle\quad\text{for some }g\ne1,
\]
where $\omega_{ML/M}$ is the character of $M$ attached to $ML/M$ by
class field theory. If $A$ is cuspidal, each $\chi^g/\chi$ ($g\ne1$)
is nontrivial, so it can occur only if it has prime order, and then
its kernel determines $ML/M$. Hence only finitely many $L$ are
exceptional. The same holds at each step of a tower disjoint from
$M$, and for the two factors separately.

For an enlarged test pair as in Theorem~\ref{th:induced-wt},
the weak tensor of Proposition~\ref{prop:both-induced} agrees with
that of Theorem~\ref{th:induced-wt} by Theorem~\ref{th:strong}.
It is therefore cuspidal, and the stabilizer of $\chi$ is trivial. Theorem~\ref{th:induced-wt} gives the
parahoric fixed vectors over the preliminary tower as well.
The method of inducing a character tensored with a base change
occurs in Arthur and Clozel~\cite[Ch.~3, Thm.~7.3 and (7.3),
pp.~221--222]{AC} for finite-image parameters. Here the proof
uses the corresponding operations on unitary isobaric sums.

\paperpart{Weak tensor products and hypothesis (WT)}\label{part:weak}

\section{Weak tensor products and hypothesis (WT)}\label{sec:wt-extract}

\sectionopening{In this section, we study the weak products required
by Theorem~\ref{th:wild-conditional}. We separate the descent and
congruence arguments from the local and geometric hypotheses they
require.}

The hypothesis (WT) of Theorem~\ref{th:wild-conditional} asks for
weak tensors of the families $\mathcal T(T,d)$, $\mathcal T(T',d')$
with Iwahori control. The work of \textit{constantterm} \cite{CT} contains an
argument for an existence statement of this shape, through Galois
representations attached to regular conjugate self-dual cuspidal representations and a
chain of congruences between such cuspidal representations. This section separates some of its
local and global arguments. The construction in
Section~\ref{sec:wt-end} uses a different version of the
congruence chain and keeps the local hypothesis $(\mathrm C_0)$
explicit. The uses of this section
below are of particular local calculations, definitions and
reductions to weak matching. They require no automorphy lifting
theorem.

\subsection{Jordan types of tensor products of unipotent matrices}
\label{sec:unip-tensor}

\sectionopening{In this subsection, we compute Jordan block lengths
for tensor products. Proposition~\ref{prop:unip-tensor} explains the
length formula used in the comparison of parahoric fixed
spaces.}

The first piece is linear algebra over an arbitrary field $F$. It
controls the monodromy of a tensor product of two local Galois
representations at a tame place by the monodromy of the factors.
All vector spaces are finite dimensional. For an endomorphism $N$ of
$V$ put $k_N(j)=\dim\ker N^j$ and $\delta_N(j)=k_N(j+1)-k_N(j)$ for
$j\ge0$. For a unipotent $A\in\mathrm{GL}(V)$ write
$k_A,\delta_A$ for $k_{A-1},\delta_{A-1}$.

\begin{lemma}[Chain bases]\label{lem:chains}
Let $N$ be a nilpotent endomorphism of $V$. There are vectors
$v_1,\dots,v_r$ and integers $m_1,\dots,m_r\ge1$ with
$N^{m_i}v_i=0$ such that the vectors $N^kv_i$, $1\le i\le r$,
$0\le k<m_i$, form a basis of $V$. For every such basis
$k_N(j)=\sum_i\min(m_i,j)$ and
$\delta_N(j)=\#\{i:m_i>j\}$; in particular $\delta_N$ is
nonincreasing and vanishes for large $j$.
\end{lemma}

\begin{proof}
Induction on $\dim V$; the case $V=0$ is empty. If $V\ne0$ then
$N$ is not surjective, since $N^m=0$ for some $m$, so
$U=N(V)$ is a proper $N$-stable subspace. By induction $U$ has a
basis $N^kw_i$ ($1\le i\le s$, $0\le k<n_i$) with
$N^{n_i}w_i=0$. In this basis $N|_U$ sends $N^kw_i$ to
$N^{k+1}w_i$ for $k<n_i-1$ and $N^{n_i-1}w_i$ to $0$; thus distinct
basis vectors go to distinct basis vectors or to $0$, so
$\ker N\cap U$ has basis $N^{n_i-1}w_i$ ($1\le i\le s$).

Choose
$u_i\in V$ with $Nu_i=w_i$, and choose $z_1,\dots,z_t\in\ker N$
completing $N^{n_1-1}w_1,\dots,N^{n_s-1}w_s$ to a basis of
$\ker N$. Then $s+t=\dim\ker N$ and, by rank and nullity,
$\dim V=\dim U+s+t=\sum_i(n_i+1)+t$. The proposed basis consists
of the vectors $N^ku_i$ ($0\le k\le n_i$), with $N^{n_i+1}u_i=0$,
and the vectors $z_j$, with $Nz_j=0$; there are $\dim V$ of them,
so it suffices to show that they are linearly independent.
Suppose $\sum_{i,k}c_{ik}N^ku_i+\sum_je_jz_j=0$. Applying $N$
gives $\sum_i\sum_{k<n_i}c_{ik}N^kw_i=0$, since
$N^{k+1}u_i=N^kw_i$ and $N^{n_i+1}u_i=0$; hence $c_{ik}=0$ for
$k<n_i$. What remains is
$\sum_ic_{in_i}N^{n_i-1}w_i+\sum_je_jz_j=0$, a relation in a basis
of $\ker N$, so all coefficients vanish.

For the formula, $N^j$ sends $N^kv_i$ to $N^{k+j}v_i$, which is a
basis vector if $k+j<m_i$ and $0$ otherwise, and distinct basis
vectors go to distinct basis vectors or to $0$. Hence $\ker N^j$
is spanned by the basis vectors $N^kv_i$ with $k\ge m_i-j$, of
which there are $\min(m_i,j)$ for each $i$. Then
$\delta_N(j)=\sum_i(\min(m_i,j+1)-\min(m_i,j))=\#\{i:m_i>j\}$.
\end{proof}

\begin{lemma}[Intertwiners]\label{lem:intertw}
Let $N_X$ and $N_Y$ be nilpotent endomorphisms of $X$ and $Y$, and
let $H$ be the space of linear maps $Z:X\to Y$ with
$N_YZ=ZN_X$. Then $\dim H=\sum_{j\ge0}\delta_{N_X}(j)\,
\delta_{N_Y}(j)$.
\end{lemma}

\begin{proof}
Take chain bases as in Lemma~\ref{lem:chains}: vectors $x_\alpha$
with lengths $m_\alpha$ for $X$ and $y_\beta$ with lengths
$n_\beta$ for $Y$. Let $X_\alpha$ be the span of the
$N_X^kx_\alpha$, so that $X=\bigoplus_\alpha X_\alpha$ with each
$X_\alpha$ stable under $N_X$, and similarly
$Y=\bigoplus_\beta Y_\beta$. A linear map $Z$ is the sum of its
components $Z_{\beta\alpha}:X_\alpha\to Y_\beta$, and $Z\in H$ if
and only if every component intertwines $N_X|_{X_\alpha}$ and
$N_Y|_{Y_\beta}$. An intertwiner $X_\alpha\to Y_\beta$ is
determined by $y=Z(x_\alpha)$, since $Z(N_X^kx_\alpha)=N_Y^ky$,
and $y$ must satisfy $N_Y^{m_\alpha}y=0$.

Conversely, for any
$y\in Y_\beta$ with $N_Y^{m_\alpha}y=0$ the formula
$N_X^kx_\alpha\mapsto N_Y^ky$ ($0\le k<m_\alpha$) defines a linear
map, since these vectors form a basis of $X_\alpha$, and it
intertwines: both $ZN_X$ and $N_YZ$ send $N_X^kx_\alpha$ to
$N_Y^{k+1}y$, which is $0$ when $k=m_\alpha-1$. So the space of
intertwiners $X_\alpha\to Y_\beta$ has dimension
$\dim\ker(N_Y^{m_\alpha}|_{Y_\beta})=\min(m_\alpha,n_\beta)$ by
Lemma~\ref{lem:chains} applied to $Y_\beta$. Summing,
\[
\dim H=\sum_{\alpha,\beta}\min(m_\alpha,n_\beta)
=\sum_{\alpha,\beta}\#\{j\ge0:j<m_\alpha,\ j<n_\beta\}
=\sum_{j\ge0}\delta_{N_X}(j)\,\delta_{N_Y}(j),
\]
the last step by the formula for $\delta$ in
Lemma~\ref{lem:chains}.
\end{proof}

\begin{proposition}[Fixed vectors of a tensor product]
\label{prop:unip-tensor}
Let $A\in\mathrm{GL}(V)$ and $B\in\mathrm{GL}(W)$ be unipotent. Then
$A\otimes B$ is unipotent and
\[
\dim\ker(A\otimes B-1)=\sum_{j\ge0}\delta_A(j)\,\delta_B(j).
\]
\end{proposition}

\begin{proof}
Write $A\otimes B-1=(A-1)\otimes B+1\otimes(B-1)$. The two
summands commute, and they are nilpotent because
$((A-1)\otimes B)^m=(A-1)^m\otimes B^m$ and
$(1\otimes(B-1))^m=1\otimes(B-1)^m$. A
sum of two commuting nilpotent endomorphisms is nilpotent by the
binomial theorem, so $A\otimes B$ is unipotent.

Let $W^\vee$ be the dual space and $B^\vee$ the transpose of $B$.
The isomorphism $V\otimes W\to\mathrm{Hom}(W^\vee,V)$,
$v\otimes w\mapsto(\varphi\mapsto\varphi(w)v)$, carries
$A\otimes B$ to $Z\mapsto AZB^\vee$, because
$(AZB^\vee)(\varphi)=\varphi(Bw)\,Av$ for $Z$ the image of
$v\otimes w$. So $\ker(A\otimes B-1)$ is isomorphic to the space
of $Z$ with $AZB^\vee=Z$, that is, $AZ=ZD$ with
$D=(B^\vee)^{-1}$, that is, $(A-1)Z=Z(D-1)$.

By
Lemma~\ref{lem:intertw} with $N_X=D-1$ on $W^\vee$ and
$N_Y=A-1$ on $V$ its dimension is
$\sum_j\delta_{D-1}(j)\delta_A(j)$; here $D-1$ is nilpotent
because $D-1=-D(B^\vee-1)$ with $D$ and $B^\vee-1$ commuting, and
$(B^\vee-1)^m=((B-1)^m)^\vee=0$ for large $m$. It remains to see
$\delta_{D-1}=\delta_B$. For $j\ge0$,
$(D-1)^j=(-1)^jD^j(B^\vee-1)^j$ with $D^j$ invertible, so
$\operatorname{rank}(D-1)^j=\operatorname{rank}(B^\vee-1)^j
=\operatorname{rank}((B-1)^j)^\vee=\operatorname{rank}(B-1)^j$,
since a linear map and its transpose have the same rank. Hence
$k_{D-1}=k_B$ by rank and nullity, and $\delta_{D-1}=\delta_B$.
\end{proof}

We use the proposition through a dominance condition. Let
$n=(n_0\ge n_1\ge\dots\ge n_{s-1}\ge 1)$ be a nonincreasing
sequence of positive integers with $\sum_jn_j=\dim V$, and put
$n_j=0$ for $j\ge s$. Say that a unipotent $A\in\mathrm{GL}(V)$
\emph{has type at least $n$} if
\begin{equation}\label{eq:type-dom}
\operatorname{rank}(A-1)^t\le\dim V-(n_0+\dots+n_{t-1})
\qquad(1\le t\le s).
\end{equation}
For $t=s$ this says $(A-1)^s=0$. Since $n$ is nonincreasing, the
largest value of $n_{j_1}+\dots+n_{j_t}$ over $t$ distinct indices
is $n_0+\dots+n_{t-1}$: if $j_1<\dots<j_t$ then $j_k\ge k-1$, so
$n_{j_k}\le n_{k-1}$. So \eqref{eq:type-dom} is equivalent to
requiring $\operatorname{rank}(A-1)^{|I|}\le\dim V-\sum_{j\in I}n_j$
for every nonempty $I\subset\{0,\dots,s-1\}$, which is the form in which such rank
conditions define closed loci of unipotent matrices.

\begin{lemma}[Summation by parts]\label{lem:abel}
Let $f,g,h:\Z_{\ge0}\to\Z_{\ge0}$ be finitely supported, with $f$
nonincreasing and $\sum_{i<t}g_i\le\sum_{i<t}h_i$ for every $t$.
Then $\sum_if_ig_i\le\sum_if_ih_i$.
\end{lemma}

\begin{proof}
Put $E_t=\sum_{i<t}(h_i-g_i)\ge0$, so that $E_0=0$. Choose $T\ge1$
beyond the supports of $f$, $g$ and $h$. Then
\[
\sum_{i<T}f_i(h_i-g_i)=\sum_{i<T}f_i(E_{i+1}-E_i)
=f_{T-1}E_T+\sum_{1\le i\le T-1}(f_{i-1}-f_i)E_i\ge0,
\]
since each term is a product of two nonnegative numbers.
\end{proof}

\begin{corollary}[Tensor products of types]\label{cor:type-tensor}
Let $A\in\mathrm{GL}(V)$ and $B\in\mathrm{GL}(W)$ be unipotent of
types at least $n$ and $n'$, of lengths $s$ and $s'$. Then
\[
\operatorname{rank}(A\otimes B-1)\le\dim V\dim W-\sum_{j\ge0}n_jn'_j.
\]
\end{corollary}

\begin{proof}
By \eqref{eq:type-dom} and rank and nullity,
$\sum_{i<t}n_i\le k_A(t)=\sum_{i<t}\delta_A(i)$ for $1\le t\le s$.
For $t>s$ this holds as well, because the left side is $\dim V$
and $(A-1)^s=0$ gives $k_A(t)=\dim V$. The same holds for $n'$
and $B$, with $s'$ in place of $s$. Lemma~\ref{lem:abel} with $f=n'$, $g=n$, $h=\delta_A$
gives $\sum_jn_jn'_j\le\sum_j\delta_A(j)n'_j$. Next,
$\delta_A$ is nonincreasing by Lemma~\ref{lem:chains}, so
Lemma~\ref{lem:abel} with $f=\delta_A$, $g=n'$, $h=\delta_B$ gives
$\sum_j\delta_A(j)n'_j\le\sum_j\delta_A(j)\delta_B(j)$. By
Proposition~\ref{prop:unip-tensor} the last sum is
$\dim\ker(A\otimes B-1)$, and rank and nullity give the claim.
\end{proof}

\begin{corollary}[Exact type and multiples]\label{cor:type-exact}
Let $A\in\mathrm{GL}(V)$ be unipotent with $V\ne0$.
\begin{enumerate}
\item The sequence of nonzero values of $\delta_A$ is
nonincreasing with sum $\dim V$, and $A$ has type at least this
sequence, with equality in \eqref{eq:type-dom} for every $t$. Its
first term is $\dim V-\operatorname{rank}(A-1)$.
\item Let $c\ge1$ and let $A^{\oplus c}$ act on $V^{\oplus c}$. If
$A^{\oplus c}$ has type at least $(cn_0,cn_1,\dots)$ then $A$ has
type at least $n$; here $\sum_jn_j=\dim V$, since
$\sum_jcn_j=c\dim V$.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By Lemma~\ref{lem:chains} $\delta_A$ is nonincreasing and
vanishes for large $j$, and $\sum_{j<t}\delta_A(j)=k_A(t)$ equals
$\dim V$ for large $t$. Its values are positive exactly for
$j<s$, where $s$ is the largest chain length. For $t\le s$,
$\dim V-\sum_{j<t}\delta_A(j)=\dim V-k_A(t)=
\operatorname{rank}(A-1)^t$ by rank and nullity, which is
equality in \eqref{eq:type-dom}. For $t=1$ this is
$\delta_A(0)=k_A(1)=\dim V-\operatorname{rank}(A-1)$.
(2) $(A^{\oplus c}-1)^t=((A-1)^t)^{\oplus c}$ has rank
$c\operatorname{rank}(A-1)^t$, and the hypothesis reads
$c\operatorname{rank}(A-1)^t\le c\dim V-c(n_0+\dots+n_{t-1})$;
divide by $c$.
\end{proof}

By Lemma~\ref{lem:chains}, $\dim\ker(A\otimes B-1)$ is the number of
chains in a chain basis for $A\otimes B-1$. By
Proposition~\ref{prop:unip-tensor} and the proof of
Lemma~\ref{lem:intertw} it equals $\sum_{\alpha,\beta}\min(m_\alpha,m'_\beta)$
for the chain lengths $m_\alpha$ of $A-1$ and $m'_\beta$ of $B-1$, in
every characteristic; the individual chain lengths of $A\otimes B-1$,
which depend on the characteristic, are not needed.
\textit{constantterm} \cite{CT} uses the inequality of
Corollary~\ref{cor:type-tensor}, proved there by a filtration
argument; the chain-basis proof above gives the equality of
Proposition~\ref{prop:unip-tensor}, from which the inequality follows.

\subsection{Spherical components of an induced tensor}
\label{sec:seed-exact}

\sectionopening{In this subsection, we prove sphericity for the
cyclic induction in Corollary~\ref{cor:seed-exact} over an arbitrary
number field, without a regularity condition at infinity. Compare
the parahoric argument of Lemma~\ref{lem:induced-parahoric}.}

The congruences of \textit{constantterm} \cite{CT} start from a cuspidal representation
automorphically induced from a Hecke character. We need sphericity
of the tensor at every finite place where both members are spherical.
Here we give another proof using the local conductor.
In this subsection $F$ denotes a
non-Archimedean local field with ring of integers $\OO_F$,
uniformizer $\varpi_F$ and residue field of order $q_F$; additive
characters $\psi$ of $F$ are taken with conductor $\OO_F$, that is,
trivial on $\OO_F$ and not on $\varpi_F^{-1}\OO_F$. For a generic
irreducible representation $\pi$ of $\GL_n(F)$ we write
$\varepsilon(s,\pi,\psi)$ for the factor of the pair $(\pi,1)$ with
the trivial character of $\GL_1(F)$, which is the Godement--Jacquet
factor of $\pi$ \cite[\S5.1 and (5.4), pp.~420--422]{JPSS}.

\begin{lemma}[Unramified extensions]\label{lem:unr-ext}
Let $E/F$ be an unramified extension of degree $f$.
\begin{enumerate}
\item $\{y\in E:\Tr_{E/F}(y\OO_E)\subset\OO_F\}=\OO_E$ and
$\Tr_{E/F}(\OO_E)=\OO_F$. Hence $\psi\circ\Tr_{E/F}$ has conductor
$\OO_E$ whenever $\psi$ has conductor $\OO_F$.
\item $N_{E/F}(\OO_E^\times)=\OO_F^\times$. Hence, if $E/F$ is
cyclic, every character of $F^\times$ trivial on $N_{E/F}(E^\times)$
is unramified.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The residue extension $k_E/k_F$ is separable of degree $f$; let
$\bar\alpha$ generate it, with minimal polynomial $\bar g$, and let
$g\in\OO_F[X]$ be a monic lift of degree $f$ and $\alpha\in\OO_E$ a
root of $g$ lifting $\bar\alpha$, which exists by Hensel's lemma
since $\bar\alpha$ is a simple root of $\bar g$. The elements
$1,\alpha,\dots,\alpha^{f-1}$ are linearly independent over $F$
because their reductions are independent over $k_F$, so they form an
$F$-basis of $E$; by Nakayama's lemma they generate $\OO_E$ over
$\OO_F$, since they generate $\OO_E/\varpi_F\OO_E=k_E$.

The
discriminant $\det(\Tr(\alpha^{i+j}))$ of this basis reduces to the
discriminant of $\bar g$, which is nonzero because $\bar g$ is
separable; so it is a unit and the trace form is a perfect
$\OO_F$-pairing on $\OO_E$. Therefore $y$ with
$\Tr(y\OO_E)\subset\OO_F$ lies in the dual lattice $\OO_E$, and
$\Tr(\OO_E)$ is an ideal of $\OO_F$ not contained in
$\varpi_F\OO_F$, hence equal to $\OO_F$. If $\psi$ has conductor
$\OO_F$, then $\psi\circ\Tr$ is trivial on $\OO_E$; and
$\Tr(\varpi_F^{-1}\OO_E)=\varpi_F^{-1}\OO_F$, on which $\psi$ is
nontrivial, while $\varpi_F$ is a uniformizer of $E$.

(2) On residue fields the norm is $x\mapsto x^{1+q_F+\dots+q_F^{f-1}}$
from $k_E^\times$ to $k_F^\times$; its kernel has at most
$(q_F^f-1)/(q_F-1)$ elements, being contained in the roots of a
polynomial of that degree, so its image has at least $q_F-1$ elements
and the residue norm is surjective. Given $u\in\OO_F^\times$, choose
$z_0\in\OO_E^\times$ whose residue has norm $\bar u$; then
$u_1=u/N(z_0)\in1+\varpi_F\OO_F$. If $u_k\in1+\varpi_F^k\OO_F$ with
$k\ge1$, write $u_k=1+\varpi_F^ka$ and choose $b\in\OO_E$ with
$\Tr(b)\equiv a\bmod\varpi_F$, using (1). Since
$N(1+x)=1+\Tr(x)+(\text{terms of degree}\ge2\text{ in the conjugates
of }x)$, we get $N(1+\varpi_F^kb)\equiv1+\varpi_F^k\Tr(b)
\bmod\varpi_F^{k+1}$, so $u_{k+1}=u_k/N(1+\varpi_F^kb)\in
1+\varpi_F^{k+1}\OO_F$. The product
$z_0\prod_{k\ge1}(1+\varpi_F^kb_k)$ converges in $\OO_E^\times$ and
has norm $u$, by continuity of the norm. For the last claim, a
character trivial on $N(E^\times)\supset N(\OO_E^\times)=\OO_F^\times$
is unramified.
\end{proof}

\begin{lemma}[Spherical generic representations]\label{lem:sph-gen}
Let $\pi$ be a generic irreducible representation of $\GL_n(F)$.
\begin{enumerate}
\item If $n\ge2$, $\pi$ is spherical if and only if
$\varepsilon(s,\pi,\psi)$ is independent of $s$. (The case $n=1$ is not
used.)
\item If $\pi$ is spherical, then $\pi\simeq\chi_1\times\dots\times
\chi_n$ for unramified characters $\chi_i$, and the multiset
$\{\chi_i\}$ is determined by $\pi$.
\item If $\chi_1,\dots,\chi_n$ are unramified and
$\chi_1\times\dots\times\chi_n$ is irreducible, it is spherical.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $\varepsilon(s,\pi,\psi)=\varepsilon(0,\pi,\psi)
q_F^{-ds}$; the integer $d\ge0$ is the conductor of $\pi$, and by
the theory of the essential vector of Jacquet, Piatetski-Shapiro and
Shalika \cite[Thm.~5.1, p.~211]{JPSScond}, with the correction of \cite[Thm.~1, p.~517]{JacCorr}, the
space of vectors fixed by
\[ K_n(m)=\{g\in\GL_n(\OO_F):g_{ni}\equiv\delta_{ni}\pmod{\varpi_F^m},\ 1\le i\le n\} \]
is zero for $m<d$ and a line for $m=d$. Here
$K_n(0)=\GL_n(\OO_F)$. This is the statement recalled in
\cite[Introduction, p.~1]{Mat}. So $\pi$ has nonzero
$\GL_n(\OO_F)$-fixed vectors if and only if $d=0$.

(2) By the spherical classification \cite[(4.1.3), p.~40]{Wed}
(after Casselman) $\pi$ is the Langlands quotient
$Q(\chi_1,\dots,\chi_n)$ of unramified characters, the $\chi_i$
being singleton segments. Since $\pi$ is generic,
\cite[(2.4.4), p.~29]{Wed} gives $\pi\simeq\chi_1\times\dots\times
\chi_n$, and the multiset $\{\chi_i\}$ of segments is determined by
$\pi$ by \cite[Thm.~9.7(b), p.~199]{Zel}.

(3) The function $f(bk)=(\chi\delta^{1/2})(b)$, for $b$ upper
triangular and $k\in\GL_n(\OO_F)$, is well defined because the
$\chi_i$ are unramified and $\delta$ is trivial on the integral upper
triangular matrices, and it is a nonzero $\GL_n(\OO_F)$-fixed vector in
the induced space by the Iwasawa decomposition.
\end{proof}

We recall the local results of Arthur and Clozel that we use. For a
cyclic extension $E/F$ of local fields of prime degree $\ell$, every
irreducible representation $\pi$ of $\GL_n(F)$ has a base change lift
to $\GL_n(E)$ \cite[Ch.~1, Thm.~6.2 and \S6.4, pp.~51,
59--60]{AC}; if $\pi$ is generic and $\Pi$ is its lift, then for
the group $\Xi$ of characters of $F^\times$ trivial on
$N_{E/F}(E^\times)$,
\begin{equation}\label{eq:bc-eps}
\varepsilon(s,\Pi,\psi\circ\Tr_{E/F})=\lambda(E/F,\psi)^{-n}
\prod_{\eta\in\Xi}\varepsilon(s,\pi\otimes\eta,\psi)
\end{equation}
by \cite[Ch.~1, Prop.~6.9(ii), pp.~60--61]{AC}
or by \eqref{eq:lab-eps} with $m=1$ and the
trivial character, which lifts to the trivial character.

Here
$\lambda(E/F,\psi)$, a ratio of $\varepsilon$-factors of characters
\cite[Ch.~1, (6.7)]{AC}, is a nonzero constant. This $\Pi$ is the lift
of \cite[Ch.~1, \S6.4]{AC}, defined through Langlands data. Globally, for a cyclic extension $E/k$ of number fields of prime
degree, a weak base change lift (equality of Hecke eigenvalues
almost everywhere \cite[Ch.~3, (1.1) and Def.~1.1, p.~199]{AC})
between representations induced from cuspidal is a strong lift
\cite[Ch.~3, Thm.~5.1, p.~212]{AC}: at every place $w\mid v$ the
component $\Pi_w$ is a base change lift of $\pi_v$
\cite[Ch.~3, Def.~1.2, p.~199]{AC}.

The proof establishes, at every
place $v$, the identity
\begin{equation}\label{eq:ac-trace}
\operatorname{tr}\pi_v(f_v)=c\,\operatorname{tr}\big(\Pi_v(\phi_v)I_\sigma\big)
\end{equation}
for associated functions $f_v$ on $\GL_n(k_v)$ and $\phi_v$ on
$\GL_n(E\otimes k_v)$, where $\Pi_v=\bigotimes_{w\mid v}\Pi_w$,
$I_\sigma$ intertwines $\Pi_v$ with $\Pi_v\circ\sigma$, and $c\ne0$
\cite[Ch.~3, proof of Thm.~5.1, pp.~212--213]{AC}.

\begin{lemma}[Split places]\label{lem:split-bc}
In this situation let $v$ be a finite place split in $E$.
Then $\Pi_w\simeq\pi_v$ for every $w\mid v$.
\end{lemma}

\begin{proof}
Here $E\otimes k_v=k_v^\ell$, with $\sigma$ acting by
$(x_1,\dots,x_\ell)\mapsto(x_2,\dots,x_\ell,x_1)$, and
$\Pi_v=\Pi_1\otimes\dots\otimes\Pi_\ell$ is irreducible, being a
local component of an irreducible representation. The intertwining
operator $I_\sigma$ of \eqref{eq:ac-trace} gives
$\Pi_v\circ\sigma\simeq\Pi_v$, so $\Pi_{i+1}\simeq\Pi_i$; fix
isomorphisms identifying every $\Pi_i$ with one representation
$(\rho,V)$. The operator $S(v_1\otimes\dots\otimes v_\ell)=
v_2\otimes\dots\otimes v_\ell\otimes v_1$ satisfies
$S\Pi_v(x)=\Pi_v(\sigma x)S$, so by Schur's lemma $I_\sigma=\lambda S$
with $\lambda\ne0$. Let $\phi_1,\dots,\phi_\ell$ be bi-invariant under
a compact open subgroup $K$.

Each $\rho(\phi_i)$ maps $V$ into the
finite-dimensional space $V^K$ and kills the kernel of the projection
$e_K$ onto $V^K$, so $\Pi_v(\phi_1\otimes\dots\otimes\phi_\ell)S$
vanishes on the kernel of $e_K^{\otimes\ell}$ and preserves
$(V^K)^{\otimes\ell}$, which $S$ preserves. In a basis $(e_i)$ of
$V^K$ the coefficient of $e_{i_1}\otimes\dots\otimes e_{i_\ell}$ in
$(A_1\otimes\dots\otimes A_\ell)S(e_{i_1}\otimes\dots\otimes e_{i_\ell})$
is $(A_1)_{i_1i_2}(A_2)_{i_2i_3}\cdots(A_\ell)_{i_\ell i_1}$, so
\[
\operatorname{tr}\big(\Pi_v(\phi_1\otimes\dots\otimes\phi_\ell)S\big)
=\operatorname{tr}\big(\rho(\phi_1)\cdots\rho(\phi_\ell)\big)
=\operatorname{tr}\rho(\phi_1*\dots*\phi_\ell).
\]
By the computation of \cite[Ch.~1, \S5, pp.~48--50]{AC} the twisted
orbital integrals of $\phi_1\otimes\dots\otimes\phi_\ell$ are the
orbital integrals of $\phi_1*\dots*\phi_\ell$, so these two functions
are associated. (The order of the factors in the convolution is irrelevant below,
since all but $\phi_1$ will be equal to $e_K$.) Taking
$\phi_2=\dots=\phi_\ell$ the characteristic
function of $K$ divided by its volume, \eqref{eq:ac-trace} gives
$\operatorname{tr}\pi_v(\phi_1)=c\lambda\operatorname{tr}\rho(\phi_1)$
for every $\phi_1\in C_c^\infty(\GL_n(k_v))$. Since $c\lambda\ne0$ and
characters of non-isomorphic irreducible representations are linearly
independent (the proof of \cite[Ch.~1, Lemma~6.3, p.~52]{AC} with
$\sigma$ trivial), $\rho\simeq\pi_v$.
\end{proof}

Local
components of cuspidal representations are generic
\cite[(2.4.7), p.~30]{Wed}. If $\Pi$ is induced from cuspidal
\cite[Ch.~3, Def.~4.1, p.~202]{AC}, its local components are induced
from generic representations and irreducible, hence generic
\cite[Ch.~3, proof of Thm.~5.1, p.~213]{AC}; directly, $\Pi_w$ is
irreducible because the global induced representation is irreducible
\cite[Ch.~3, Def.~4.1]{AC}, it is the product of the generic local
components of the cuspidal blocks, each a product of segment
representations by \cite[Thm.~9.7(b)]{Zel}, and such a product is
generic by \cite[Thm.~9.7(a), p.~199]{Zel}. The representations of
\cite[Ch.~3]{AC} are unitary; Proposition~\ref{prop:sph-lift} below is
stated for unitary $\pi$, which is the case in its application.

\begin{proposition}[Sphericity under strong lifting]
\label{prop:sph-lift}
Let $E/k$ be a cyclic extension of number fields of prime degree
$\ell$, let $\pi$ be a unitary cuspidal representation of $\GL_n(\A_k)$,
$n\ge2$, and
let $\Pi$, induced from cuspidal, be a weak base change lift of
$\pi$. Let $v$ be a finite place of $k$ unramified in $E$ and
$w\mid v$. Then $\pi_v$ is spherical if and only if $\Pi_w$ is.
\end{proposition}

\begin{proof}
Both $\pi_v$ and $\Pi_w$ are generic by the recollection above. If
$v$ splits, $\Pi_w\simeq\pi_v$ by Lemma~\ref{lem:split-bc}. If $v$ is
inert, $\Pi_w$ is a base change lift of $\pi_v$ by
\cite[Ch.~3, Thm.~5.1 and Def.~1.2]{AC}; more precisely the proof of
that theorem shows $\Pi_w\simeq\Pi^\circ$, the standard module
attached to the lift of the Langlands data of $\pi_v$
\cite[Ch.~3, pp.~212--213]{AC}, so $\Pi_w$ is the lift of
\cite[Ch.~1, \S6.4]{AC} and \eqref{eq:bc-eps} applies.

Let $v$ be
inert, so that $E_w/k_v$ is unramified cyclic of degree $\ell$, and
take $\psi$ of conductor $\OO_v$; then $\psi\circ\Tr$ has conductor
$\OO_w$ by Lemma~\ref{lem:unr-ext}(1), and every $\eta\in\Xi$ is
unramified by Lemma~\ref{lem:unr-ext}(2), say
$\eta=|\cdot|^{z_\eta}$. Replacing $W$ by $W\,|\det|^{z}$ shifts
the variable of the zeta integrals and of the $L$-factor by $z$, hence
that of the $\gamma$-factor \cite[Thm.~2.7]{JPSS} and of the
$\varepsilon$-factor, so
$\varepsilon(s,\pi_v\otimes\eta,\psi)=\varepsilon(s+z_\eta,\pi_v,\psi)
=\varepsilon(0,\pi_v,\psi)q_v^{-d(s+z_\eta)}$ with $d$ the conductor
of $\pi_v$. By \eqref{eq:bc-eps},
$\varepsilon(s,\Pi_w,\psi\circ\Tr)=c\,q_v^{-\ell ds}$ with
$c\ne0$ independent of $s$. By Lemma~\ref{lem:sph-gen}(1), applied to
$\Pi_w$ and to $\pi_v$, $\Pi_w$ is spherical if and only if $d=0$,
if and only if $\pi_v$ is spherical.

If all infinite places split, the same conclusion
follows immediately from Theorem~\ref{th:lab-local}
and Corollary~\ref{cor:lab-conductor}. In particular
the CM application can use the segment argument
without the newvector theorem or the local epsilon
comparison.
\end{proof}

\begin{corollary}[The induced tensor is spherical wherever its
factors are]\label{cor:seed-exact}
Let $E/k$ be cyclic of prime degree $p$, let $\theta$ be a unitary
Hecke character of $E$ with $\tau=\operatorname{AI}_{E/k}(\theta)$
cuspidal, let $\tau'$ be a unitary cuspidal representation of
$\GL_{p'}(\A_k)$ with $p'\ne p$ prime, and let
$A=\operatorname{AI}_{E/k}(\theta\otimes\tau'_E)$ as in
Section~\ref{sec:wild-auxiliary-tensor}, assumed cuspidal. Then
$A_v$ is spherical at every finite place $v$ at which $\tau_v$ and
$\tau'_v$ are spherical.
\end{corollary}

\begin{proof}
Let $\sigma$ generate $\mathrm{Gal}(E/k)$ and $\eta$ be the idele
class character of order $p$ attached to $E/k$. For a cuspidal (or induced from cuspidal)
representation $\Pi_0$ of $\GL_m(\A_E)$ and $B=\operatorname{AI}_{E/k}(\Pi_0)$,
the representation $\Pi_0\times\Pi_0^\sigma\times\dots\times
\Pi_0^{\sigma^{p-1}}$ is induced from cuspidal and is a weak base
change lift of $B$.

Indeed at a place $v$ inert in $E$ where
everything is unramified, the Satake parameter of $B_v$ is the
induction to $W_{k_v}$ of that of $\Pi_{0,w}$ \cite[Ch.~3, (i) before
Def.~6.1, p.~215]{AC}, its restriction to $W_{E_w}$ is the sum of the
conjugates of that of $\Pi_{0,w}$ by Mackey's formula, and restriction
to $W_{E_w}$ of an unramified parameter is the $f_v$-th power of
Frobenius in \cite[Ch.~3, (1.1)]{AC}; at a split place both sides
are the components of $\Pi_0$ at the places above $v$.

When $B$ is
cuspidal it follows from \cite[Ch.~3, Thm.~5.1]{AC} that this is a
strong lift. We apply this to $\Pi_0=\theta$, $B=\tau$, and to
$\Pi_0=\Pi_1=\theta\otimes\tau'_E$, $B=A$, writing $\Pi$ for the
second lift. Further, $\tau'_E$, which is cuspidal as recalled in
Section~\ref{sec:wild-auxiliary-tensor}, is a weak, hence strong, lift
of $\tau'$ by \cite[Ch.~3, Thms.~4.2(a), 5.1]{AC}. Finally
$\tau\simeq\tau\otimes\eta$: at almost every place the Satake
parameters agree, since $\eta_v$ is trivial on $W_{E_w}$ and so
$\operatorname{Ind}(\theta_w)\otimes\eta_v\simeq
\operatorname{Ind}(\theta_w)$, and cuspidal representations that agree
almost everywhere are isomorphic \cite[Thm.~4.4, p.~809]{JS}.

The representations $\tau$, $\tau'$ and $A$ are
unitary cuspidal of ranks $p,p',pp'\ge2$: $\tau'$ by hypothesis, and
$\tau$, $A$ because they are cuspidal with unitary central character,
$\theta$ and $\tau'$ being unitary, so that their cusp forms lie in
$L^2$ of the quotient by the centre. Fix $v$ with $\tau_v$ and
$\tau'_v$ spherical.

\emph{$v$ is unramified in $E$.} Otherwise $\eta_v$ is ramified. Indeed
$\eta$ is a faithful character of $\Gal(E/k)$ composed with the
global Artin map, whose restriction to $k_v^\times$ is the local Artin
map of $E_w/k_v$ \cite[Ch.~V, Prop.~5.2 and Thm.~5.3,
pp.~178--179]{CFT}; so the kernel of $\eta_v$ is $N(E_w^\times)$, of
index $p$ in $k_v^\times$ \cite[Ch.~I, Thm.~1.1(b), p.~20]{CFT}.

If
$\eta_v$ were unramified this kernel would contain $\OO_v^\times$; but
$E_w/k_v$ is then totally ramified of degree $p$, the norm of a
uniformizer of $E_w$ is a uniformizer of $k_v$, and $N(E_w^\times)$
would be all of $k_v^\times$. By Lemma~\ref{lem:sph-gen}(2),
$\tau_v\simeq\chi_1\times\dots\times\chi_p$ with $\chi_i$
unramified, so $\tau_v\otimes\eta_v\simeq\chi_1\eta_v\times\dots
\times\chi_p\eta_v$, a generic irreducible representation whose
segments $\{\chi_i\eta_v\}$ are ramified. Since
$\tau_v\otimes\eta_v\simeq\tau_v$, the uniqueness of segments in
\cite[Thm.~9.7(b)]{Zel} gives
$\{\chi_i\eta_v\}=\{\chi_i\}$ as multisets, which is impossible.

\emph{$\theta$ and $\tau'_E$ are unramified above $v$.} Let $w\mid v$.
By Proposition~\ref{prop:sph-lift} the component at $w$ of the lift
of $\tau$ is spherical. If $v$ is inert this component is
$\theta_w\times\theta_w\circ\sigma\times\dots\times
\theta_w\circ\sigma^{p-1}$, generic and irreducible, so by
Lemma~\ref{lem:sph-gen}(2) and the uniqueness of segments the
characters $\theta_w\circ\sigma^i$ are unramified; if $v$ splits,
the components at the places above $v$ are products of the
$\theta_{w'}$, $w'\mid v$, and the same argument shows that all
$\theta_{w'}$ are unramified. By Proposition~\ref{prop:sph-lift}
applied to $\tau'$ and $\tau'_E$, each $\tau'_{E,w'}$ is spherical.

\emph{Conclusion.} Each $(\Pi_1^{\sigma^i})_w$ is a twist of a
spherical generic representation by an unramified character (at an
inert place it is $(\theta_w\circ\sigma^i)\otimes(\tau'_{E,w}\circ
\sigma^i)$, and $\tau'_{E,w}\circ\sigma^i$ is spherical because
$\sigma$ preserves $\GL_{p'}(\OO_w)$), hence by
Lemma~\ref{lem:sph-gen}(2) a product of unramified characters. So
$\Pi_w$, which is irreducible as recalled before
Proposition~\ref{prop:sph-lift}, is a product of unramified characters
and is spherical by Lemma~\ref{lem:sph-gen}(3). By
Proposition~\ref{prop:sph-lift}, $A_v$ is spherical.
\end{proof}

Corollary~\ref{cor:seed-exact} gives the spherical assertion for
the initial product in the congruence argument. The assumptions
on conjugate self-duality, infinitesimal characters and depth-zero
types at the prescribed places require separate verification.

\subsection{Cyclic descent assuming the local correspondence}\label{sec:wt-descent}

\sectionopening{In this subsection, we descend a weak tensor under the
hypotheses of Proposition~\ref{prop:wt-descent}. We indicate where
this proof uses a previously established local correspondence.}

The argument of \textit{constantterm} \cite{CT} moves weak tensors down solvable towers.
The descent step below follows the same pattern, but it uses Galois
representations attached to automorphic representations. In the
published construction \cite[Thm.~1.2 and proof, pp.~38--39]{BLGHT},
these representations are characterised through the local
Langlands correspondence. For the input cited there as Theorem~3.2.5
of the preprint, see \cite[Thm.~3.2.3(a$^\prime$), pp.~66--67]{CH}
under condition (1.1). The domination of Weil--Deligne
representations there suffices for equality after semisimplification. So this subsection is of class~(c). It is
unnecessary for (WT). Section~\ref{sec:point-descent}
below addresses the same question independently when
the required cuspidal representations have a finite essentially
square-integrable component.

Let $F$ be an imaginary CM field with maximal totally real subfield $F^+$
and complex conjugation $c$. A cuspidal representation $\Pi$ of
$\GL_n(\A_F)$ is RAECSDC \cite[\S1, p.~37]{BLGHT} if two conditions hold.
First, $\Pi^\vee\simeq\Pi^c\otimes(\chi\circ N_{F/F^+}\circ\det)$ for a
continuous character $\chi$ of $\A_{F^+}^\times/(F^+)^\times$ with
$\chi_v(-1)$ independent of $v\mid\infty$. Second, $\Pi_\infty$ has the
infinitesimal character of an irreducible algebraic representation of
$\mathrm{Res}_{F/\Q}\GL_n$.

Fix a prime $l$ and $\iota\colon\overline\Q_l\simeq\C$. For such $\Pi$,
\cite[Thm.~1.2]{BLGHT} gives a continuous semisimple
$r_{l,\iota}(\Pi)\colon\Gal(\overline F/F)\to\GL_n(\overline\Q_l)$. Its
property~1 says that, for $v\nmid l$, the semisimplification of the
restriction to a decomposition group is the semisimplification of the
representation attached, as in \cite[p.~35]{BLGHT}, to
$\iota^{-1}\mathrm{rec}(\Pi_v\otimes|\det|_v^{(1-n)/2})$; the symbol used
for this in \cite[pp.~34--35]{BLGHT} is a single piece of notation. The Artin
map there sends uniformizers to geometric Frobenius elements, as does
\eqref{eq:art}.

So by the unramified case \eqref{eq:sat}, if $\Pi_v$ is
spherical with Satake parameters $\alpha_1,\dots,\alpha_n$, then for every
$g$ in the coset $\Phi_vI_v$ of geometric Frobenius elements,
\begin{equation}\label{eq:rli-sat}
\iota\,r_{l,\iota}(\Pi)(g)\ \text{has characteristic polynomial}\
\prod_{i=1}^n\big(X-q_v^{(n-1)/2}\alpha_i\big).
\end{equation}
(The semisimplification has the same characteristic polynomials.) Here
$\epsilon_l$ denotes the cyclotomic character, so $\epsilon_l(\Phi_v)=
q_v^{-1}$.

\begin{proposition}[One-step descent; class (c)]\label{prop:wt-descent}
Let $E/F$ be a cyclic extension of prime degree $\ell$ of imaginary CM
fields, with generator $\sigma$ and attached idele class character $\eta$
of $F$. Let $\pi,\pi'$ be RAECSDC representations of $\GL_m(\A_F)$ and
$\GL_{m'}(\A_F)$, with $m$ or $m'$ odd. Put $N=mm'$, $k=(m-1)(m'-1)/2$,
\[
R=r_{l,\iota}(\pi)\otimes r_{l,\iota}(\pi')\otimes\epsilon_l^{-k},
\]
and suppose that $R|_{\Gal(\overline F/E)}$ is irreducible. Let $A_1$ be a
RAECSDC representation of $\GL_N(\A_E)$ with $r_{l,\iota}(A_1)\simeq
R|_{\Gal(\overline F/E)}$.

Then there is a RAECSDC representation $A$ of
$\GL_N(\A_F)$ with three properties.
\begin{enumerate}
\item $A_1$ is a weak base change lift of $A$.
\item $A$ is a weak tensor of $\pi$ and $\pi'$: at almost every finite $v$
the Satake parameters of $A_v$ are the products $\alpha_i\beta_j$ of those
of $\pi_v$ and $\pi'_v$.
\item $r_{l,\iota}(A)\simeq R$.
\end{enumerate}
\end{proposition}

\begin{proof}
We use four facts repeatedly.
\begin{itemize}
\item[(a)] Brauer--Nesbitt and Chebotarev. Two continuous semisimple
$l$-adic representations of a Galois group whose characteristic
polynomials agree on the Frobenius cosets of a set of places of density
one are isomorphic.
\item[(b)] Two cuspidal representations whose Satake parameters agree at
almost all places are isomorphic \cite[Thm.~4.4, p.~809]{JS}.
\item[(c)] Clifford. The restriction of a semisimple representation to a
normal subgroup of finite index is semisimple.
\item[(d)] Unitarity up to a twist.

Every cuspidal representation is
$\Pi^u\otimes|\det|^s$ with $\Pi^u$ unitary and $s\in\R$, because its
central character is a unitary character times a real power of $|\cdot|$.
On base change, $|\cdot|_F^s\circ N_{E/F}=|\cdot|_E^s$. So
\cite[Ch.~3, Thm.~4.2]{AC}, stated for unitary representations, applies
to cuspidal representations after such twists. In particular, if a
cuspidal $\pi$ lifts weakly to $\Pi=\Pi^u\otimes|\det|^s$, then
$\omega_\Pi=\omega_\pi\circ N_{E/F}$ almost everywhere by taking
determinants. Comparing absolute values gives $\pi=\pi^u\otimes|\det|_F^s$
with the same $s$, and the uniqueness in \cite[Ch.~3, Thm.~4.2(d)]{AC}
applies to $\pi\otimes|\det|^{-s}$.
\end{itemize}
By \eqref{eq:rli-sat}, for almost every $v$ the characteristic polynomial
of $\iota R$ on $\Phi_vI_v$ is
$\prod_{i,j}(X-q_v^{(m-1)/2+(m'-1)/2+k}\alpha_i\beta_j)=
\prod_{i,j}(X-q_v^{(N-1)/2}\alpha_i\beta_j)$, since
$(m-1)+(m'-1)+2k=N-1$.

In particular, at a place $w$ of $E$ where
everything is unramified, the Satake parameters of $A_{1,w}$ are the
products of those of the base changes of $\pi$ and $\pi'$ at $w$.

\emph{Step 1: $A_1$ is $\sigma$-stable.} Let $(A_1^\sigma)_w=A_{1,\sigma w}$.
Since $R$ is defined on $\Gal(\overline F/F)$ and $\Phi_{\sigma w}$ is
conjugate in $\Gal(\overline F/F)$ to an element of $\Phi_wI_w$,
\eqref{eq:rli-sat} gives the same characteristic polynomial at $w$ and at
$\sigma w$. The polynomial determines the Satake parameters, so
$A_1^\sigma\simeq A_1$ by (b).

\emph{Step 2: descent.} By \cite[Ch.~3, Thm.~4.2(d), p.~202]{AC} and (d)
there is a cuspidal $A^0$ of $\GL_N(\A_F)$ that lifts weakly to $A_1$, and
the cuspidal representations lifting weakly to $A_1$ are exactly the
$A^0\otimes\eta^i$.

\emph{Step 3: $A^0$ is essentially conjugate self-dual.} Write
$\pi^\vee\simeq\pi^c\otimes(\chi_\pi\circ N_{F/F^+}\circ\det)$, similarly
for $\pi'$, and put $\chi=\chi_\pi\chi_{\pi'}$. Comparing Satake
parameters, $A_1^\vee$ and $A_1^c\otimes(\chi\circ N_{E/F^+}\circ\det)$
agree at almost all places, by the product description above. So they
are isomorphic by (b). Since $E$ is CM, $c$ commutes with $\sigma$ on $E$.
Hence $E/F^+$ is abelian with group $\langle\sigma\rangle\times\langle
c\rangle$, the fixed field $E^+$ of $c$ is totally real and cyclic of
degree $\ell$ over $F^+$, $E=FE^+$, and the base change of $(A^0)^c$ is
$A_1^c$.

Hence $(A^0)^\vee$ and $(A^0)^c\otimes(\chi\circ N_{F/F^+}\circ
\det)$ both lift weakly to $A_1^\vee$, so by \cite[Ch.~3, Thm.~4.2(d)]{AC} applied to the $\sigma$-stable cuspidal
$A_1^\vee$, together with (d), they differ by some $\eta^j$. Let $\eta^+$ be a character of $\A_{F^+}^\times/(F^+)^\times
N(\A_{E^+}^\times)$ with $\eta^+\circ N_{F/F^+}=\eta$. It exists by the
compatibility of the Artin maps with norms \cite[Ch.~V, Prop.~5.2 and its
proof, p.~178]{CFT}, because restriction identifies $\Gal(E/F)$ with
$\Gal(E^+/F^+)$. Then
\[
(A^0)^\vee\simeq(A^0)^c\otimes\big(\chi'\circ N_{F/F^+}\circ
\det\big),\qquad \chi'=\chi(\eta^+)^j.
\]
Since $E^+$ is totally real, $\eta^+_v=1$ at every real place $v$, so
$\chi'_v(-1)=\chi_v(-1)$, which is independent of $v$.

\emph{Step 4: $A^0$ is regular algebraic.} Every infinite place $v$ of $F$
is complex and splits in $E$. The weak lift $A^0\to A_1$ is strong at
every place, finite or infinite \cite[Ch.~3, Thm.~5.1, p.~212]{AC},
after the twist of fact~(d). At a split infinite place $v$ the proof of loc.\ cit.\ gives the
character identity (5.1) with $\Pi_v=\bigotimes_{w\mid v}A_{1,w}$. By
$\sigma$-stability all $A_{1,w}$ are isomorphic to one $\Pi_0$, and the
$\sigma$-twisted character of $\Pi_0^{\otimes\ell}$ at $(g_1,\dots,g_\ell)$ is
$\theta_{\Pi_0}(g_1\cdots g_\ell)$.

So $\theta_{A^0_v}=c\,\theta_{\Pi_0}$,
which forces $c=1$ and $A_{1,w}\simeq A^0_v$ for every $w\mid v$. This is
the statement used in \cite[proof of Lemma~1.4, p.~41]{BLGHT}. Hence $A^0_\infty$ has the
infinitesimal character of an algebraic representation, read off from
that of $A_1$ at any choice of places above each $v$. So $A^0$ is
RAECSDC, and $r_{l,\iota}(A^0)$ is defined.

\emph{Step 5: comparison of Galois representations.} At a place $v$ split
in $E$, prime to $l$, where everything is unramified, the Satake
parameters of $A^0_v$ and of $A_{1,w}$ ($w\mid v$) agree
\cite[Ch.~3, (1.1), p.~199]{AC}. By \eqref{eq:rli-sat}, (c) and (a), applied
to $\Gal(\overline F/E)$ and to the places of $E$ of degree one over $F$,
we get $r_{l,\iota}(A^0)|_{\Gal(\overline F/E)}\simeq R|_{\Gal(\overline
F/E)}$, which is irreducible. Hence $r_{l,\iota}(A^0)$ and $R$ are
irreducible, and
$\operatorname{Hom}_{\Gal(\overline F/E)}(r_{l,\iota}(A^0),R)$ is a line
on which $\Gal(\overline F/F)$ acts through a character $\psi$ of
$\Gal(E/F)$. A nonzero vector of this line is an isomorphism
$r_{l,\iota}(A^0)\otimes\psi\simeq R$.

\emph{Step 6: twisting.} Put $\mu=\iota\circ\psi\circ\mathrm{Art}_F$, a
character of $\A_F^\times$ trivial on $F^\times N(\A_E^\times)$, hence a
power of $\eta$, with $r_{l,\iota}(\mu)=\psi$ (for finite-order
characters $r_{l,\iota}(\mu)=\iota^{-1}\mu\circ\mathrm{Art}^{-1}$
\cite[pp.~36--37]{BLGHT}). Let $A=A^0\otimes\mu$. By
Step~2, $A$ is cuspidal and lifts weakly to $A_1$, which is item~1. It is
RAECSDC. Indeed $\mu=(\eta^+)^a\circ N_{F/F^+}$ for some $a$, so
$\mu^c=\mu$ and $A^\vee\simeq A^c\otimes(\chi'(\eta^+)^{-2a}\circ
N_{F/F^+}\circ\det)$, where $\chi'$ is the character of Step~3; the sign
condition at infinity is unchanged because $\eta^+$ is trivial at the real
places, and $A_\infty$ has the same infinitesimal character as
$A^0_\infty$ up to the finite-order twist, which is trivial at the complex
places.

At an unramified
$v$ the Satake parameters of $A_v$ are those of $A^0_v$ times
$\mu_v(\varpi_v)=\iota\psi(\Phi_v)$. So by \eqref{eq:rli-sat} the
characteristic polynomial of $\iota(r_{l,\iota}(A^0)\otimes\psi)$ on
$\Phi_vI_v$ is $\prod_k(X-q_v^{(N-1)/2}\gamma_k)$, where the $\gamma_k$ are
the Satake parameters of $A_v$. Comparing with the polynomial of $\iota R$
computed above gives $\{\gamma_k\}=\{\alpha_i\beta_j\}$ at almost every
$v$. This is item~2. For item~3, by \eqref{eq:rli-sat} the irreducible
$r_{l,\iota}(A^0)\otimes\psi\simeq R$ and $r_{l,\iota}(A)$ have the same
characteristic polynomials on the Frobenius cosets of almost all places, so
by (a) $r_{l,\iota}(A)\simeq R$.
\end{proof}

\proofstep{The conclusion of cyclic descent} Proposition~\ref{prop:wt-descent} produces
a RAECSDC weak tensor downstairs, assuming the published Galois
representations \cite[Thm.~1.2]{BLGHT} (class (c)) and the upstairs
tensor $A_1$, which the chain obtains from automorphy lifting. It does not
show that $A$ is spherical at every place where $\pi$ and $\pi'$ are, nor
that it is unitary, nor that it has the types the chain requires. The
statement of \cite[Lemma~1.4]{BLGHT} assumes $r^\vee\simeq r\otimes\chi$ as
printed. Their Theorem~1.2(2) and their proof indicate that conjugate
self-duality is meant, so we do not use the lemma as stated.

\subsection{Cyclic ascent from products of induced twists}
\label{sec:transfer-up}

\sectionopening{In this subsection, we recover the individual tensor
products of conjugate representations by twisting both inducing
representations. Lemma~\ref{lem:up-split} reduces the comparison to
split places.}

We give an ascent argument for weak tensors. Its starting
point is the construction of \textit{constantterm} \cite{CT} by two
twisted inductions, a product downstairs, base change, and
separation by character operators. We use a finite determinant
of twists and a central character calculation. A separate
argument with functional equations deals with all nonsplit
places at once. In particular the hypothesis on each product
below is an almost-everywhere statement on split places.
Its exceptional set may depend on the two twists.

We first give the analytic argument. For isobaric sums $P,Q$ let
$s_w(P)s_w(Q)$ denote the multiset of all pairwise products.
Use the same convention for lists of characters. A place of
$E$ is called split over $F$ here if the place below splits
completely in $E/F$.

\begin{lemma}[Comparison from split places]\label{lem:up-split}
Let $E/F$ be a finite Galois extension of number fields.
Consider finitely many pairs of isobaric sums $(P_i,Q_i)$
over $E$ and another isobaric sum $A$ there, allowing real
shifts throughout. Suppose
\begin{equation}\label{eq:up-split}
 s_w(A)=\coprod_i s_w(P_i)s_w(Q_i)
\end{equation}
at almost all split places. Then \eqref{eq:up-split} holds
at almost all finite places. More precisely, at any finite
$w$ where all $D_w(P_i),D_w(Q_i)$ consist of characters,
\begin{equation}\label{eq:up-lines}
 D_w(A)=\coprod_i D_w(P_i)D_w(Q_i).
\end{equation}
The same conclusion holds if the right side is empty.
\end{lemma}

\begin{proof}
Chebotarev \cite[Thm.~8.31]{Milne} gives infinitely many
split places. Thus $r(A)=\sum_i r(P_i)r(Q_i)$, dealing
also with rank zero. At the specified $w$ write
$K=E_w$ and $q=q_w$. For a character $\xi$ of $K^\times$
form the ratio
\[
 R(s,\xi)=
 \frac{\Gamma_w(s;D_w(A)\xi,\{1\})}
 {\prod_i\Gamma_w(s;D_w(P_i)\xi,D_w(Q_i))}
\]
in the notation of Section~\ref{sec:wild-auxiliary-tensor}.
We use the local multiplicativity and pole formulas
\cite[\S1.4, p.~589, \S\S2.6, 2.8, pp.~595--596]{Hen}, and the global functional equations
\cite[Thm.~2.1]{Cog}, \cite[Thm.~5.22]{Poonen} for each
cuspidal pair, translated by the sum of the two real shifts.
Only the character calculation is required for finite
spherical factors with an extra character twist. See
\eqref{eq:jp} and the proof in Section~\ref{sec:completed}
for the normalizations. No higher-rank local parameter
comparison is needed.

Put $B=\Gal(E/F)\setminus\{1\}$. For every $g\in B$
choose a finite-order Hecke character $\mu_g$ of $E$,
trivial at infinity, and put
\[
         \delta_g=\mu_g/\mu_g^g,\qquad
         \mu_g^g(x)=\mu_g(g^{-1}x).
\]
We can give the $\delta_{g,w}$ pairwise distinct, arbitrarily
large conductor exponents. Indeed if $g^{-1}w\ne w$,
prescribe $\mu_g$ trivial there and of sufficiently large
conductor at $w$ by Lemma~\ref{lem:char}.
If $g^{-1}w=w$, then $g$ acts nontrivially on $K$, since
it acts nontrivially on $E$. For each $a\ge1$ it moves
some $u\in1+\mathfrak p_K^a$. For example add to $1$ a
sufficiently small rational multiple of an element moved
by $g$.

Choose a character detecting $u/g^{-1}(u)$ on
a finite quotient of the units by deeper units, extend it
trivially on a chosen uniformizer and use the same lemma.
Then $\delta_{g,w}$ has conductor exponent greater than $a$.
This construction also supplies characters of arbitrarily
large conductor in the first case, by detecting a nontrivial
deep unit. Make these choices successively. For $J\subseteq B$
put $\delta_J=\prod_{g\in J}\delta_g$. For $J\ne\varnothing$
the largest local conductor exponent occurs once, so is
the conductor exponent of $\delta_{J,w}$.

Fix a finite-order character $\theta$ at $w$. Take all
the lower bounds above greater than the conductors of
$\theta$, the lines of $D_w(A)$ and the products on the
right of \eqref{eq:up-lines}. For any unramified finite-order
$\zeta$ the functions
\[
                 R(s,\theta\zeta\delta_{J,w}),
                         \qquad J\ne\varnothing ,
\]
have no zeros or poles for finite $s$. Indeed none of the
resulting lines is unramified, and a higher rank
supercuspidal paired with a line has trivial $L$-factor
on both sides of the local functional equation.

Choose a finite set $T$ of finite places containing $w$,
the bad places of all sums, the split exceptions, the
places ramified in $E/F$, those of nonzero additive
conductor and the ramification of all $\mu_g$ and their
conjugates. Only now choose by Lemma~\ref{lem:char} a
finite-order Hecke character $\rho$ trivial at infinity
and on $T\setminus\{w\}$, with $\rho_w=\theta\zeta$.
Take the product with exponents $(-1)^{|J|}$, over all
$J\subseteq B$, of the completed quotients
\[
 \frac{\Lambda(s,A\rho\delta_J\times 1)}
      {\prod_i\Lambda(s,P_i\rho\delta_J\times Q_i)} .
\]
At a split place outside $T$ the local factors cancel
inside each quotient, by the spherical line formulas,
even if $\rho$ is ramified.

Indeed spherical components
are ordered quotients of unramified lines by
\cite[(4.1.3), p.~40]{Wed} and Section~\ref{sec:sat}.
Twisting all the lines preserves the ordering, so
\cite[\S2.8, p.~596]{Hen} gives exactly the twisted line
products. At any nonsplit place $x$
outside $T$ there is a nonidentity $g$ fixing $x$.
The character $\mu_{g,x}$ is unramified and hence invariant
under $g$, so $\delta_{g,x}=1$. Subsets differing by $g$
cancel in pairs at $x$. Both cancellations apply separately
to the Euler factors, the dual Euler factors and the
epsilon factors.

The Euler cancellations hold in the respective half-planes
of absolute convergence and then by meromorphic continuation.
The functional equations therefore give an identity of
gamma factors on $T$ and at infinity, exactly as in the
separation argument of Section~\ref{sec:wild-auxiliary-tensor}.
In particular
\[
              \prod_{J\subseteq B}
              R(s,\theta\zeta\delta_{J,w})^{(-1)^{|J|}}
\]
is independent of $\zeta$, since every other retained local
twist is fixed. This also works for $B=\varnothing$.

As a rational function of $q^{-s}$ at $\zeta=1$, the
displayed expression is invariant under multiplication
of its variable by every root of unity, by the unramified
translation rule. Thus it is a nonzero constant. Only the
empty subset could contribute a nontrivial divisor, so
$R(s,\theta)$ has no zeros or poles for finite $s$.
This holds for every finite-order $\theta$, and hence by
translation for every smooth character $\theta$ of
$K^\times$.

Let $h(s)$ count the lines $a$ of $D_w(A)$ satisfying
$a\theta|\cdot|_K^s=1$, minus the corresponding count for
the right side of \eqref{eq:up-lines}. The order of $R$
at $s$ is $h(s)-h(s-1)$, from the pole at the trivial
character and the dual pole at $1-s$. Hence $h$ has
period one and vanishes for large real part, so is zero.
Taking $s=0$ and varying $\theta$ recovers the entire right
side with its multiplicities. These lines fill the rank,
proving \eqref{eq:up-lines}. At all places outside a finite
set the sums are spherical, so this gives \eqref{eq:up-split}
there as well.
\end{proof}

In particular, two isobaric sums with the same roots at
almost all split places are equal. Apply
Lemma~\ref{lem:up-split} with the trivial character as
second factor and then Theorem~\ref{th:strong}.
This implication applies also to formal differences of isobaric sums by placing
the negative terms on the opposite side.

\proofstep{Separating the conjugate pairs}
Continue with $E/F$ finite Galois. Let $H$ be a subgroup
of $\Gal(E/F)$, $m=|H|$ and $\mathcal I=H\times H$.
For a pair $p=(\alpha,\beta)$ of finite-order Hecke characters
of $E$ trivial at infinity, write
$\lambda_{(g,h)}(p)=\alpha^g\beta^h$.
Use the same transport convention on cuspidal representations, so that
at $w$ the local representation of $X^g$ is transported
from $g^{-1}w$.

Number $H$ by $i(g)=0,\ldots,m-1$ and write
\[
 e(g)=2i(g)-(m-1),\qquad
 j(g,h)=e(g)+m e(h)=2(i(g)+m i(h))-(m^2-1).
\]
These last $m^2$ integers are distinct and have absolute
value less than $m^2$. For a subgroup $\mathcal P$ of
character pairs require the following freedom. At any
split $w$ outside a fixed finite set, and for any finite
order character $\kappa$ of the local units, some
$p\in\mathcal P$ satisfies
\begin{equation}\label{eq:up-digits}
       \lambda_{a,w}(p)|_{\mathcal O_{E_w}^\times}
                          =\kappa^{j(a)}
                 \qquad(a\in\mathcal I).
\end{equation}
For unrestricted pairs prescribe $\kappa^{e(g)}$ on
the transported component of the first character and
$\kappa^{m e(g)}$ on that of the second, for all $g\in H$.

The places $g^{-1}w$ are distinct. Lemma~\ref{lem:char}
allows this even if both characters must be trivial
at a fixed finite set of places, after excluding the
orbits meeting that set. The signed exponents will also
allow twists taken to their inverses by conjugation.

\begin{theorem}[Separation of induced products]\label{th:up-separate}
Let $X,Y$ be isobaric sums over $E$, with arbitrary shifts.
For every $p\in\mathcal P$ suppose there exists an isobaric sum $S(p)$ over $E$ satisfying, at almost all split places,
\begin{equation}\label{eq:up-average}
 s_w(S(p))=\coprod_{a=(g,h)\in\mathcal I}
       \lambda_{a,w}(p)(\varpi_w)\,s_w(X^g)s_w(Y^h).
\end{equation}
Then $X^g,Y^h$ have a unique isobaric weak tensor $C_a$
for every $a=(g,h)$, and
\begin{equation}\label{eq:up-S}
                S(p)=\boxplus_{a\in\mathcal I}
                         C_a\otimes\lambda_a(p)
                \qquad(p\in\mathcal P).
\end{equation}
Each $C_a$ satisfies \eqref{eq:up-lines} for its own pair.
If the isobaric sums $S(p)$ are unitary, so are the $C_a$.
\end{theorem}

\begin{proof}
Put $d=m^2$, $D=d\,r(X)r(Y)$ and $b=\binom d2$.
The rank of every $S(p)$ is $D$. We can assume $D>0$ and
$d>1$, since for $d=1$ the trivial twist and
Lemma~\ref{lem:up-split} give existence, and uniqueness
and \eqref{eq:up-S} then follow from split comparison.

Work in the free abelian group on cuspidal classes,
retaining the real shifts. Write
$\|Z\|=\sum_\pi |n_\pi|r(\pi)$ for $Z=\sum_\pi n_\pi[\pi]$.
A character acts by twisting, denoted by juxtaposition.
For a finite-order character $\tau$, a nonzero formal difference of isobaric sums
fixed by $\tau$ has norm at least $\operatorname{ord}(\tau)$.
Indeed, if the orbit of one of its rank $u$ members has
length $l$, comparison of central characters gives
$\tau^{lu}=1$. All $l$ terms occur with the same nonzero
coefficient.

Consequently the product of $b$ differences
of twists, with each ratio of order greater than
$2^{b+1}D$, kills no nonzero element of norm at most $2D$.
If such an element first becomes zero at one of the factors,
the preceding nonzero element is fixed by its ratio, although
each previous difference at most doubles the norm.

Choose a split $w_0$ outside the exclusions with
$q_{w_0}-1>2d\,2^{b+1}D$, possible by Chebotarev.
By cyclicity of the multiplicative group of the residue
field, take $\kappa_0$ of order $q_{w_0}-1$ on the units.
Take $t\in\mathcal P$ realizing \eqref{eq:up-digits}
there with $\kappa_0$.
Put $L_a=\lambda_a(t)$. For any fixed ordering of $\mathcal I$
form the matrix of commuting twist operators
\[
 V=(L_a^k)_{0\le k<d,\ a\in\mathcal I},\qquad
 \Delta=\det V=\prod_{a<a'}(L_{a'}-L_a),
\]
\[
 (U_a)_a=\operatorname{adj}(V)\,(S(t^k))_{0\le k<d}.
\]
The ratio in each factor of $\Delta$ has order greater
than $2^{b+1}D$ by its restriction at $w_0$.

We claim
\begin{equation}\label{eq:up-adj}
       \Delta S(p)=\sum_{a\in\mathcal I}\lambda_a(p)U_a
                      \qquad(p\in\mathcal P).
\end{equation}
Indeed evaluate formal differences of isobaric sums at a common good split place
as elements $\sum_\alpha n_\alpha[\alpha]$ of
$\Z[\C^\times]$, with $[\alpha][\beta]=[\alpha\beta]$.
An unramified twist acts by multiplication by the class of
its value on a uniformizer. The column $(S(t^k))_k$ thus
evaluates to $V$ times the column whose entries are
$s_w(X^g)s_w(Y^h)$.
Apply the adjugate identity and
\eqref{eq:up-average} for $p$ to get \eqref{eq:up-adj}
at almost all split places for that $p$. The split
comparison above gives the signed identity globally.
This calculation needs no division in $\Z[\C^\times]$.

Choose another split $w_1$ outside the exclusions with
$q_{w_1}-1>2dD$, avoiding the ramification of the finitely
many $L_a$ and all the members of $S(t^k)$ for $0\le k<d$.
Every term of every $U_a$ therefore has unramified central
character at $w_1$. Now choose $u\in\mathcal P$ realizing
\eqref{eq:up-digits} at $w_1$ with a character $\kappa$
of order $q_{w_1}-1$.

For each $a$ project a formal sum onto the cuspidal representations of ranks
$r\le D$ whose central character on the units at $w_1$
is $\kappa^{rj(a)}$. Denote the projection by $e_a$.
These projections have disjoint images on the cuspidal
basis since $r|j(a)-j(a')|<\operatorname{ord}(\kappa)$
for distinct indices. They commute with $\Delta$.
All terms of each $U_a$ have rank at most $D$, since
they are twists of individual members of the $S(t^k)$.

Thus projection in \eqref{eq:up-adj} for $p=u$ gives
\[
 \Delta e_a S(u)=\lambda_a(u)U_a,\qquad
 C_a:=\lambda_a(u)^{-1} e_a S(u),\qquad \Delta C_a=U_a .
\]
In particular each $C_a$ is an isobaric sum with nonnegative multiplicities, and
$\sum_a r(C_a)\le D$. For any $p$, the difference in
\eqref{eq:up-S} has norm at most $2D$, and is killed
by $\Delta$ by \eqref{eq:up-adj}. The norm argument
therefore proves \eqref{eq:up-S}.

Finally take any split $w$ outside the fixed exclusions
where all the $X^g,Y^h,C_a$ are spherical and $q_w>2d$.
Take $p$ satisfying \eqref{eq:up-digits} there with
$\kappa$ of order at least $2d$. The support identity
\eqref{eq:up-lines} for the average gives
\[
  \coprod_{a}\lambda_{a,w}(p)D_w(C_a)
   =\coprod_{a=(g,h)}
       \lambda_{a,w}(p)D_w(X^g)D_w(Y^h).
\]
On either side the lines with unit restriction
$\kappa^{j(a)}$ are exactly the terms at index $a$.
Cancel their common character to obtain the required
identity at $w$ for that index.

This is where we use
the comparison at a prescribed place. The twist was
chosen \emph{after} $w$, so its own exceptional set
in \eqref{eq:up-average} need not miss $w$.
Apply Lemma~\ref{lem:up-split} once more to each
individual sum. Uniqueness follows from
Theorem~\ref{th:strong}, and the construction from
$S(u)$ preserves unitarity.
\end{proof}

\begin{corollary}[A single pair of ranks downstairs]\label{cor:up-ranks}
Let $E/K$ be a solvable Galois extension of number fields
of degree $m$. If every pair of unitary cuspidal representations of ranks
$mn,ml$ over $K$ has an isobaric weak tensor, every pair
of unitary cuspidal representations of ranks $n,l$ over $E$ has one.
Suppose further that $E$ is CM, and $K$ is CM or
totally real. For conjugate self-dual factors over $E$,
it suffices to assume the assertion downstairs for
conjugate self-dual factors when $K$ is CM, and for
self-dual factors when $K$ is totally real.
\end{corollary}

\begin{proof}
We first recall exactly which cyclic transfers are needed.
Set $H=\Gal(E/K)$. For any intermediate subgroup $J\le H$
one can transfer a sum $Z$ on $E$ to $I_J Z$ over $E^J$
by cyclic induction along a series
\[
             1=J_0\triangleleft J_1\triangleleft
                   \cdots\triangleleft J_t=J
\]
of subgroups with cyclic quotients of prime order.
In the reverse direction write $B_J$ for base change
along the same tower. Use on unitary cuspidal representations
\cite[Ch.~3, Thm.~4.2(c)--(e), p.~202,
Def.~6.1 and Thm.~6.2, pp.~215--217]{AC},
extend by sums, and restore real shifts afterwards.

Both $I_J$ and $B_J$ preserve unitary isobaric sums by the
argument in Section~\ref{sec:lab-adjoint}. We only use
the good-place identities. For $v$ of $E^J$, outside a
finite set, they read
\begin{align*}
   \prod_{b\in s_v(I_JZ)}(1-bT)
       &=\prod_{w\mid v}\prod_{a\in s_w(Z)}
                          (1-aT^{f(w/v)}),\\
   s_w(B_J W)&=\{b^{f(w/v)}:b\in s_v(W)\}.
\end{align*}
At one step induction concatenates the sums above a split
place and takes all prime-degree roots with multiplicities
at an inert place. Iteration gives the displayed polynomial
by substitution, since residue degrees multiply. Thus the
sum is independent of the chosen series by
Theorem~\ref{th:strong}. The polynomial also proves
equivariance under automorphisms normalizing $J$ and
compatibility with contragredients, since taking inverse
roots commutes with taking all roots of a given degree.

If $Z$ is a unitary cuspidal representation with trivial stabilizer in $H$,
then $I_H Z$ is cuspidal. Indeed
\[
                   B_J I_J Z=\boxplus_{g\in J}Z^g
\]
by the split case of the formulas and
Lemma~\ref{lem:up-split} over $E^J$.
At the step from $J_i$ to $J_{i+1}$, if $I_{J_i} Z$
were invariant under a nontrivial element of the quotient,
lifting would make the sum of the $J_i$-conjugates invariant
under a representative outside $J_i$, by equivariance of
the power rule and Theorem~\ref{th:strong}. This contradicts
the trivial stabilizer. Starting at $Z$, the free-orbit
case of \cite[Ch.~3, Thm.~4.2(e), p.~202, proof of
Thm.~6.2, pp.~216--217]{AC} therefore gives a cuspidal representation
at every step.

In the unrestricted case put $F=K$ and allow all
finite-order characters trivial at infinity. In the
version with symmetry write $c$ for complex conjugation
of $E$. It commutes with $H$, since every complex
embedding of a CM field intertwines its conjugation
with ordinary complex conjugation. Use characters of
the form $\xi/\xi^c$ with $\xi$ of finite order and
trivial at infinity. We verify \eqref{eq:up-digits}.
\begin{itemize}
\item When $K$ is CM take $F=K^+$, its maximal real
subfield.

Then $E/F$ is Galois with group
$H\times\langle c\rangle$ by restriction to $K$
and the degree. Over any completely split place
of $F$ an $H$-orbit and its $c$-translate are
disjoint. Prescribe $\xi$ as desired on the first
and trivially on the second.
\item When $K$ is totally real take $F=K$. Now
$c\in H$. Number $H$ so that $i(gc)=m-1-i(g)$,
possible since multiplication by $c$ acts without
fixed points.

The exponents $e(gc)=-e(g)$ are
opposite. On each pair of places interchanged by
$c$, prescribe $\xi$ on one and take it trivial
on the other. The quotient gives the prescribed
opposite powers after transport.
\end{itemize}
All the prescriptions on $\xi$ follow from
Lemma~\ref{lem:char} and permit trivial restrictions
at any additional fixed finite set stable under $c$.

Let $X,Y$ be the given cuspidal representations over $E$. Choose a split
place $w$ with all components on its full orbit spherical
for both factors and $q_w>2m$. Use the same preliminary
twist on both cuspidal representations, given by the first character above
whose transported unit restrictions are $\kappa^{e(g)}$
at $w$ for $\kappa$ of order $q_w-1$. These restrictions
are distinct, so the supports at $w$ distinguish all
the $H$-translates of each modified cuspidal representation.

Denote the
two new cuspidal representations by $X',Y'$. Take $\mathcal P$ to consist
of pairs of the allowed characters trivial everywhere
over the place below $w$ in $F$. They satisfy
\eqref{eq:up-digits} outside that fiber. Every $X'\alpha$
and $Y'\beta$ has trivial stabilizer in $H$, and in
the version with symmetry each remains conjugate
self-dual since all twists are inverted by $c$.

Take a weak tensor $A(p)$ over $K$ of the two cuspidal representations
$I_H(X'\alpha)$ and $I_H(Y'\beta)$. Their ranks are
$mn,ml$, and in the version with symmetry conjugation
by $c|_K$ gives their contragredients by the equivariance
and duality proved above. In fact it suffices to
know the prescribed roots of $A(p)$ at almost all
places over completely split places of $F$.
By the split transfer formulas $S(p)=B_H A(p)$ then
satisfies \eqref{eq:up-average} for $X',Y'$.
Theorem~\ref{th:up-separate} for $a=(1,1)$ gives a weak
tensor of $X',Y'$. Untwist by the inverse square of the
preliminary character to obtain the required sum.
\end{proof}

\subsection{Descent by varying the cyclic extensions}
\label{sec:prime-patching}

\sectionopening{In this subsection, we vary the cyclic extension so
that prescribed places split. Proposition~\ref{prop:vary-tower} gives
the resulting descent without the irreducibility assumption of
Proposition~\ref{prop:wt-descent}.}

There is another way to descend the product for the two
applications of Section~\ref{sec:wild-auxiliary-tensor}.
It uses the freedom to realize a fixed list of local extensions
in many different global towers. The argument is modelled on
the quadratic comparison of \textit{constantterm} \cite{CT}. We use it at
\emph{each} prime step, including the steps at which the two
tests acquire Iwahori vectors. This removes the Galois
irreducibility hypothesis of Proposition~\ref{prop:wt-descent}
for this particular descent problem. It changes the hypothesis
upstairs. One needs products for sufficiently many realizations,
as specified below.

For a list $D$ of nonzero complex numbers let $D^{[f]}$
mean the list of their $f$-th powers. Repetitions are retained.
The lift of an isobaric sum along a prime cyclic extension is
obtained by lifting the unitary parts and restoring the

real exponents. Lifts are unique by Theorem~\ref{th:strong}
and have the power rule on spherical roots almost everywhere.
These two assertions use only the partial Rankin--Selberg
theorem there and \cite[Ch.~3, Def.~1.1, Thms.~4.2(c), 5.1,
pp.~199, 202, 212--213]{AC}.

\begin{lemma}[Finite choices in cyclic descent]\label{lem:finite-patch}
Let $F$ be a number field and $G$ a cofinite set of finite
places of $F$. For $v\in G$ fix a multiset $D_v$ of $N$ unramified
characters of $F_v^\times$, and let $T_v$ be their values on a
uniformizer. Suppose that for every finite $B\subset G$, including
the empty set, there are a cyclic extension $L/F$ of prime degree
splitting $B$ completely and an isobaric sum $A_L$ of rank $N$
over $L$ such that
\begin{enumerate}

\item $s_w(A_L)=T_v^{[f(w/v)]}$ for all but finitely many places $w$ of $L$, with $v$ below $w$,
\item for $v\in B$, at every $w\mid v$ the supercuspidal support
of $A_L$ equals $D_v$ under $F_v=L_w$.
\end{enumerate}
The degree may vary with $B$. Then there is a single isobaric sum $A$
over $F$ with support $D_v$ at every $v\in G$. Its spherical
roots are $T_v$ almost everywhere, so it lifts to every $A_L$
in the hypothesis. If the sums upstairs are unitary, so is
$A$. If any one is a single cuspidal representation, then so is $A$.
\end{lemma}

\begin{proof}
The first condition and Theorem~\ref{th:strong} make $A_L$
Galois invariant. Each real exponent is preserved by conjugation.
Thus \cite[Ch.~3, Thm.~4.2(f), pp.~202--203]{AC}, applied
separately to the unitary parts at each exponent, gives an isobaric sum
$Y$ downstairs lifting to $A_L$. The use of multiset equality here follows from Theorem~\ref{th:strong}
applied to the inducing sums. The strong lifting theorem
\cite[Ch.~3, Thm.~5.1, pp.~212--213]{AC} identifies the local
lists of supports at split places, also after restoring the
exponents. In particular $D_v(Y)=D_v$ on $B$.

Fix one solution $L_0,A_{L_0},X$ for the empty set, of degree
$e_0=[L_0:F]$, with defining character $\eta_0$. Let $e,\eta$
be the degree and character of a solution for $B$. We claim
the following equality of multisets of cuspidal representations over $F$.
\begin{equation}\label{eq:double-avg}
 \coprod_{\substack{0\le i<e_0\\0\le j<e}} X\otimes\eta_0^i\eta^j
 =
 \coprod_{\substack{0\le i<e_0\\0\le j<e}} Y\otimes\eta_0^i\eta^j .
\end{equation}
Indeed, at almost all $v$ split in $L_0$ the roots of $X$ are
$T_v$ and $\eta_{0,v}=1$. At the other unramified $v$ outside
a finite set the $e_0$-th powers of the roots are
$T_v^{[e_0]}$, and $\eta_{0,v}(\varpi_v)$ generates the
$e_0$-th roots of unity.

Thus in either case the list of
roots after summing over $i$ is the union of
$\eta_{0,v}(\varpi_v)^iT_v$ over $i$. This argument is valid
with coincidences among the powers since each occurrence of
a power contributes its entire list of roots in the inert
case. Applying the same argument to $Y$ and $j$ proves
equality of the spherical polynomials in \eqref{eq:double-avg}
almost everywhere. Theorem~\ref{th:strong} proves the claim.

Partition all the individual cuspidal representations in this equality into
orbits of the finite group generated by the two twists.
Counting per orbit and dividing by $e_0 e$ shows that $X$
and $Y$ contain equally many entries in each orbit. Pair
the entries in each orbit in any order. For each entry of
$X$ the corresponding entry of $Y$ is its twist by
$\eta_0^{i}\eta^j$ for some $i,j$ depending on the entry.
Retain only the twist by $\eta_0^i$.

The resulting sum has
exactly the same components as $Y$ on $B$, since $\eta_v=1$
there. It belongs to the fixed finite set obtained by twisting
each occurrence of $X$ independently by a power of $\eta_0$.
If no member of this set worked on $G$, selecting one failure
place for each would contradict the conclusion for the finite
set $B$ of those places.

The chosen sum $A$ is spherical at almost every place.
There its support gives exactly $T_v$. Its lift to any $L$
above therefore agrees almost everywhere with $A_L$, and
Theorem~\ref{th:strong} identifies them. Unitarity follows
from the construction when $A_{L_0}$ is unitary. Each
occurrence downstairs contributes at least one occurrence
to the lift, proving the last assertion.
\end{proof}

\begin{corollary}[How many places must split]\label{cor:few-split}
In Lemma~\ref{lem:finite-patch} fix the datum at the empty set,
with a descent $X$ having $r$ cuspidal occurrences. It suffices
to have the stated data for sets $B$ of size at most
$1+N!/(N-r)!$. If $r=1$, two places suffice.
\end{corollary}
\begin{proof}
For a place where $\eta_{0,v}$ is trivial, the singleton test
in the proof of the lemma shows that every candidate works.
If there are any other places, choose one of them, $v_0$.

The singleton test shows that the supports of all occurrences
of $X$ at $v_0$ consist of characters, possibly ramified before
twisting. Indeed the test gives a twist of each occurrence
whose support consists of unramified lines. In each occurrence
select one character. A candidate satisfying this test must send the
$r$ selected lines to $r$ distinct occurrences of $D_{v_0}$.
Each such injection determines all the twisting powers uniquely
since $\eta_{0,v_0}$ has order $e_0$, and there are at most
$N!/(N-r)!$ injections. Use $v_0$ together with, for each remaining
candidate, one place where it fails, if none works.

In the case $r=1$
at any place the allowed powers are a coset of the stabilizer
of the local support, nonempty by the singleton test. Such a
coset in the prime order group is a singleton or the whole
group. Pairwise intersection therefore implies common
intersection.
\end{proof}

\proofstep{Local components at the prescribed split places}
Let $P,Z$ be unitary isobaric sums, and let $A$ be an
isobaric weak tensor. If at one place $w$ both supports
consist of characters $\lambda_i,\mu_j$, then
\begin{equation}\label{eq:two-line-support}
                 D_w(A)=\{\lambda_i\mu_j\}_{i,j}.
\end{equation}
Here these characters need not be unitary. In the two-factor
calculation in the proof of Proposition~\ref{prop:prime-pair},
their absolute values enter only \emph{after} counting the lines.
Explicitly, after twisting by $\xi$, the difference between
the number of lines $a$ of $D_w(A)$ with $a\xi\nu^s=1$ and
the number of pairs with $\lambda_i\mu_j\xi\nu^s=1$ equals
its translate by one.

This follows from the constant gamma
ratio there, which allows real shifts on the product side.
Both counts vanish far to the right. Taking $s=0$ and
varying $\xi$ counts every product line, and these exhaust
the rank. This proves \eqref{eq:two-line-support} even at a
place initially excepted from the weak identity. For
spherical factors it prescribes the support at a split test
place in Lemma~\ref{lem:finite-patch}. The lemma deliberately
requires only supports at these places.

\begin{proposition}[Varying a tower]\label{prop:vary-tower}
Let $P,Z$ be unitary isobaric sums over $F$. Consider a
collection of finite towers starting at $F$, closed under
initial segments. For each tower write $K$ for its final field
and $P_K,Z_K$ for the lifted sums. Suppose that
\begin{enumerate}
\item the collection contains the tower of length zero, its lengths
are bounded, and each step is cyclic of prime degree,
\item for each nonmaximal tower there is a finite set $J$ of finite
places of $K$ such that any finite set of finite places disjoint
from $J$ splits completely in some permitted next step,

\item for each maximal tower the two lifted sums have an isobaric weak tensor.
\end{enumerate}
Then $P,Z$ have an isobaric weak tensor over $F$. It lifts
to the product over every maximal tower. In particular, if
the terminal products are unitary cuspidal representations then the product
over $F$ and all its lifts in the collection are unitary
cuspidal representations.
\end{proposition}

\begin{proof}
We argue by descending induction on the length. For a nonmaximal tower take $G$ to
be the places outside the exceptional set where both factors
are spherical. Use the product of the two local line lists
for $D_v$ at $v\in G$. By induction there is a weak tensor
over each permitted extension. Its spherical roots are the required
powers almost everywhere by the cyclic lifting rule.

At
the chosen split places the two factors are unchanged, so
\eqref{eq:two-line-support} gives the second requirement of
Lemma~\ref{lem:finite-patch}. That lemma supplies the weak
tensor over $K$. Its lift to each permitted extension agrees with the
given product by the same power rule and uniqueness. The assertions
on unitary cuspidal representations follow at each step from the lemma.
\end{proof}

In what follows the enlarged families of
Theorem~\ref{th:wild-conditional} refer to the application
with all places of residue characteristic at most $p'$
split and in $U$. For the variant of the first application
with a smaller $U$, the same preparation requires a
separate unrestricted splitting argument.

\begin{corollary}[Reduction to pairs with Iwahori vectors]
\label{cor:prepared-pairs}
Fix one enlarged pair of tests $\tau,\tau'$ in
Theorem~\ref{th:wild-conditional}, using only the type and weight data, without assuming (WT). Take all places of
residue characteristic at most $M=p'$ to be split and
included in $U$. There is a collection as
in the first two conditions of Proposition~\ref{prop:vary-tower}
with the following properties.
\begin{enumerate}
\item Every field is admissible. The towers split $S_0$
completely, preserve the two cuspidal representations and their prescribed
components there, and satisfy the condition of item~3 on
nonsplit places at each step.

\item Over each maximal tower both factors have Iwahori vectors
away from $S_0$ and are spherical at nonsplit places.
They remain conjugate self-dual with the original steps at
the extended embeddings.
\end{enumerate}
For this pair the existence of a weak tensor is equivalent
to the existence of one over each maximal tower. For the
full conclusion required of the product in (WT) it suffices
that over \emph{one} such tower the product and
the two factors have simultaneous unitary cuspidal lifts,
possibly after further prime cyclic steps satisfying item~3,
with the Iwahori and hook conditions away from $S_0$.

This last assertion assumes the existence of weak products
over all maximal towers.
\end{corollary}
\begin{proof}
Mark $S_0$, the nonspherical places of either factor and
their conjugates. In the construction of the preliminary
tower in Section~\ref{rank:tower}, first make the quadratic
preparation. Prescribe complete splitting in the CM
extension of fields at every marked place, using the
unramified quadratic prescription over its real subplace
if the marked place was inert.

All the prolongations are
now split in the CM sense. Then perform the self-twist
reductions and the removal of ramification of lines off
$S_0$, with trivial prescriptions at $S_0$. The
small-characteristic hypothesis holds by the choice of
$U$ in the first application. We need only mark the
finitely many places just indicated, since sphericity
persists at all others.

For clarity one can first make one such finite tower and
record, at each stage, the extension degree and all the
local prescriptions at the marked places, retaining all
their copies, also after complete splitting. Now allow
\emph{all} realizations by Lemma~\ref{rank:prescribe} of
this finite sequence of prescriptions. At the quadratic
stage use the same choices over the real field. At a
subsequent stage the marked places occur in split pairs,
so that a chosen isomorphism at one member and its conjugate
at the other transport the next local character.

The
completion extensions agree by local class field theory.
When a place splits completely, index the places above it in any order
compatible with conjugation. Thus a matching of marked local
fields extends through the sequence. Strong cyclic lifting
transports the prescribed supports and local components
under these isomorphisms. Equivalently the local character
identity defining the lift is invariant under a field
isomorphism and the lift is unique on the tempered blocks
\cite[Ch.~1, Def.~6.1 and Thm.~6.2, pp.~51--54]{AC}.

For other components use the extension by real twists and
ordered quotients in \cite[Ch.~1, \S6.4, pp.~59--60]{AC}.
In particular the same support reduction works for all
realizations. At each stage any further finite set disjoint
from the marked places splits in an allowed next step, by
adding trivial prescriptions below it. No change to the
number of steps is needed. All the stages preserve
cuspidality by a protected supercuspidal place of $S_0$.
Conjugate self-duality follows from good roots, and the
complex components are preserved by strong lifting at
split places. This proves the assertions about the collection.

One direction of the equivalence follows by lifting the
members of a weak product and the other by
Proposition~\ref{prop:vary-tower}. The resulting product $A$
is a single unitary cuspidal representation by the distinguished types at $u$
in the first application. Now take the tower with hook
control in the statement. The lifts of $A$ are the stated
products by weak matching and uniqueness, so they are
cuspidal along this tower. Indeed a decomposition at an
intermediate stage could not become a singleton at the top.

It remains to check sphericity downstairs at every place $v$
off $S_0$ where both tests are spherical. At the top the
factors are spherical, so the hook for the one-block lists
$(p),(p')$ makes the product spherical. By
\eqref{eq:two-line-support}, $D_v(A)$ consists of unramified
lines. If $A_v$ were nonspherical, the generic classification
would give a segment of length at least two on these lines.
Otherwise it would be an irreducible induction of unramified
characters, hence spherical.

In particular the support would
contain $\lambda,\lambda\nu$ for some line $\lambda$.
On lifting, supports of lines are pulled back by norm,
which preserves this adjacency. The spherical generic
product at the top is an irreducible induction of unramified
lines and admits no such pair by the unlinked criterion.
This is a contradiction. Thus $A$ has all the asserted
properties.
\end{proof}

\proofstep{Disjointness from a prescribed Galois extension}
In fact the hook conclusion just obtained holds along towers disjoint
from \emph{any} prescribed finite Galois extension of the ground field,
even if the original extension fails this condition
(Corollary~\ref{cor:hook-disjoint}). The proof uses a criterion on
the ground field.

At $v\notin S_0$ write the local segments of the two factors and the
product as $[a_j,l_j]$, $[b_k,m_k]$, $[c_t,h_t]$, respectively. Write
$r(a)$ for the rank of a supercuspidal center. For a representation with
segments $[a_j,l_j]$ take the list which repeats $l_j$ exactly $r(a_j)$
times. This list is unchanged on a prime cyclic lift between unitary
cuspidal stages. Indeed the proof of cyclic descent in
Section~\ref{sec:exact-parahoric} replaces $[a_j,l_j]$ by
$[a',l_j]$ for $a'\in B(a_j)$, with multiplicities. Their ranks sum
to $r(a_j)$, and the resulting segments are unlinked. At a terminal
Iwahori place all centers are lines, so the list is the usual length
list.

\begin{lemma}[Weighted hook criterion]\label{lem:weighted-hook}
At a place above $v\notin S_0$ where all three representations have
Iwahori fixed vectors, the hook requirement is equivalent to
\begin{equation}\label{eq:weighted-hook}
 \sum_t r(c_t)\ \ge\
       \sum_{j,k}r(a_j)r(b_k)\min(l_j,m_k).
\end{equation}
\end{lemma}
\begin{proof}
For a length list $(L_i)$ the canonical column sizes
$u_d=\#\{i:L_i\ge d\}$ occur by the zero-one table argument in
Section~\ref{sec:exact-parahoric}. For any other decreasing column
sizes $u'_d$ that occur, $\sum_{d\le e}u'_d\le
\sum_i\min(e,L_i)=\sum_{d\le e}u_d$. Pairing first one column list
and then the other with nonnegative decreasing weights, summation by
parts shows that the maximal dot product occurs at the two canonical
lists.

This maximum is the right side of \eqref{eq:weighted-hook}.
A hook with first column size $H$ occurs exactly when there are at
least $H$ nonempty segments. Use $H$ distinct segments for the first column
and assign each remaining entry its own singleton column. This proves
the equivalence.
\end{proof}

\begin{corollary}\label{cor:hook-disjoint}
The hook conclusion holds along towers disjoint from any prescribed
finite Galois extension of the ground field. Where both factors are
spherical, the weak tensor at the top of such a tower is spherical.
\end{corollary}
\begin{proof}
The original extension gives \eqref{eq:weighted-hook} at every required
$v$. Now repeat the preliminary tower construction for the factors,
imposing the prescribed disjointness by Lemma~\ref{rank:prescribe}.
At each step choose its extra place $u_0$ also outside the nonspherical
set of the current lift of $A$ and its conjugate. The defining character
of the step is ramified at a place above $u_0$ where the lift has
unramified line support. Twisting by any generating power changes
that support, so \cite[Ch.~3, Thm.~4.2(a), p.~202]{AC} preserves
cuspidality of the weak tensor.

At the top, off $S_0$, the two factors
have unramified line support, hence so does the product by
\eqref{eq:two-line-support}. It has an Iwahori vector by the averaging
argument in Section~\ref{rank:tower}. Equation~\eqref{eq:weighted-hook}
transfers the hook to this tower at every prolongation, by
Lemma~\ref{lem:weighted-hook}. In particular, where both factors are
spherical the weak tensor is again spherical.
\end{proof}

\proofstep{Keeping two supercuspidal components of the product}
In using the reduction to formulate a sufficient existence
hypothesis we may prescribe distinguished types for \emph{both}
ranks at two split pairs of $S_0$, chosen outside the avoidance
set. This specifies a particular choice of the initial types
whose existence is asserted in item~2. It imposes no new
condition at the places of $U$.

\begin{lemma}\label{lem:two-sc}
With these prescriptions, every weak product at every stage is a
unitary cuspidal representation $A$ with supercuspidal components at the two marked
pairs, and $A^c\simeq A^\vee$.
\end{lemma}
\begin{proof}
The two components of the factors are preserved at the
marked pairs. The distinct-prime argument of
Section~\ref{sec:wild-auxiliary-tensor} gives a unitary cuspidal representation.
At either pair, on the unramified extension of local degree
$pp'$ used in that argument, the product lines form a single
free orbit. Each entry of the original local support contributes
a nonempty submultiset invariant under the whole local Galois
group. To check invariance, at the first prime step this is the
invariance of $B(a)$ in Lemma~\ref{lem:B}.

The second step
carries conjugate entries to conjugate multisets by equivariance
of the local lift under isomorphisms of the cyclic extension,
as in the proof of Corollary~\ref{cor:prepared-pairs}. Its own
Galois group preserves each such multiset. Thus there is only
one support entry downstairs, proving supercuspidality.
In particular the descent at the empty set at each step has
one occurrence since its lift is a single cuspidal representation. Apply
Corollary~\ref{cor:few-split} in the same downward induction.
The resulting product also satisfies $A^c\simeq A^\vee$ by
the identity on good roots and multiplicity one.
\end{proof}

By Lemma~\ref{lem:two-sc}, in the second condition of
Proposition~\ref{prop:vary-tower} it suffices in this case to allow
the simultaneous specification of just two more split places per
step. Here the weak products must exist at all leaves of the
resulting collection.

In this reduction a terminal pair is still a pair of arbitrary
lifts of the given tests, subject to their local preparations.
The steps must work over the entire collection, and the proof
gives no existence theorem for these terminal products. It
does show that if existence holds uniformly over the prepared pairs,
descent along the preliminary towers requires neither the
representations $r_{l,\iota}$ nor a proof of their
irreducibility. The hypothesis of a product over just one
unspecified solvable extension would not give the freedom
in the second condition of Proposition~\ref{prop:vary-tower}.

\section{Local compatibility and congruences of weak tensors}\label{sec:grp9}

\sectionopening{In this section, we prove compatibility at principal-series places, state hypotheses (T) and (D), and study conjugates and congruences of weak tensors.}

\subsection{Compatibility at principal-series places from unramified
compatibility}\label{sec:ps-compat}

\sectionopening{In this subsection, we deduce local compatibility for
principal series from its unramified case. We state the required tower
and density hypotheses in Theorem~\ref{th:ps-compat}.}

We use the following argument of \textit{constantterm} \cite{CT}.
Compatibility of Frobenius polynomials at spherical places
can be
upgraded to places where the local component is an irreducible principal
series, by cyclic base change, Chebotarev's theorem and traces on the Weil
group. The global existence assertions and the use of Chebotarev
are specified in (T) and (D). The only automorphic theorem needed
is cyclic base change of Arthur and Clozel. We use no local
Langlands correspondence at ramified places, and
the Galois representations enter only through the hypotheses.

We use the reciprocity map $a_K\colon W_K\to K^\times$ of \eqref{eq:art},
which sends geometric Frobenius elements to uniformizers, and the degree
$d$ of \eqref{eq:artnorm}, so that $v(a_K(g))=-d(g)$. For a finite place
$w$ of a number field we write $q_w$ for its residue cardinality and
$\Phi_w$ for a geometric Frobenius element; at an unramified place the
characteristic polynomial of $r(g)$ is the same for every $g$ in the coset
$\Phi_wI_w$ of all such elements. Satake parameters are
normalized as in \eqref{eq:sat}. Fix a prime $l$, an isomorphism
$\iota\colon\overline\Q_l\simeq\C$ and an integer $N\ge2$. For a
finite place $P$ of $K$ we fix an embedding $\overline K\to\overline{K_P}$,
which identifies $\Gal(\overline{K_P}/K_P)$, and hence $W_{K_P}$, with
subgroups of $\Gal(\overline K/K)$.

\proofstep{Hypotheses} Let $K$ be a number field. Suppose that for every finite
extension $K'$ of $K$ we are given a set $\mathcal A(K')$ of unitary cuspidal
representations of $\GL_N(\A_{K'})$ and a set $\Sigma(K')$ of finite places
of $K'$ not above $l$.
\begin{itemize}
\item[(U)] For every $K'$ and every $\Pi\in\mathcal A(K')$ there is a
continuous semisimple representation $r_\Pi\colon\Gal(\overline K/K')\to
\GL_N(\overline\Q_l)$ with the following property.

At every
$w\in\Sigma(K')$ where $\Pi_w$ is spherical with Satake parameters
$\gamma_1,\dots,\gamma_N$, $r_\Pi$ is unramified, and the eigenvalues of
$\iota\,r_\Pi(\Phi_w)$ are $q_w^{(N-1)/2}\gamma_1,\dots,
q_w^{(N-1)/2}\gamma_N$.
\end{itemize}
Let $\pi\in\mathcal A(K)$, and let $P\in\Sigma(K)$ be a place at which
$\pi_P\simeq\chi_1\times\dots\times\chi_N$ is an irreducible principal
series, the $\chi_i$ being characters of $K_P^\times$.
\begin{itemize}

\item[(T)] For every finite abelian extension $L/K_P$ there is a tower
$K=K_0\subset K_1\subset\dots\subset K_r=K'$ with the following properties:
each step $K_{j+1}/K_j$ is cyclic of prime degree; there is a place $w$ of
$K'$ above $P$ with $K'_w\simeq L$ over $K_P$; and the successive weak base
change lifts $\pi_0=\pi,\pi_1,\dots,\pi_r$, which exist by
\cite[Ch.~3, Thm.~4.2, p.~202]{AC}, are unitary cuspidal (by case (a) of
that theorem this amounts to $\pi_j\not\simeq\pi_j\otimes\eta_j$, where
$\eta_j$ is the character attached to $K_{j+1}/K_j$), with
$\pi_r\in\mathcal A(K')$ and $w\in\Sigma(K')$.

\item[(D)] For each such $K'$, the union of the cosets $\Phi_{w'}I_{w'}$
of all geometric Frobenius elements, over all conjugates and over the places
$w'\in\Sigma(K')$ such that $\pi_{r,w'}$ is spherical and $w'$ lies over a
place $v\in\Sigma(K)$ where $\pi_v$ is spherical, is dense in
$\Gal(\overline K/K')$.
\end{itemize}
Hypothesis (T) combines an existence statement for global solvable
extensions with a prescribed completion (of Grunwald--Wang type) with the
requirement of cuspidality at each step. Membership in $\mathcal A(K')$
and $\Sigma(K')$ is required at the top. Hypothesis (D) holds by
Chebotarev's theorem whenever
$\Sigma(K)$ and $\Sigma(K')$ both contain sets of places of Dirichlet
density one, since the places of $K'$ over a set of density zero of $K$
have density zero. In \S\ref{sec:ps-TD} the global parts of (T) and (D)
are proved, leaving the closure condition (T$_{\mathcal A}$) there.

\begin{lemma}[Lifting principal-series data]\label{lem:ps-lift}
Let $E/k$ be a cyclic extension of number fields of prime degree. Let $\pi$
be a unitary cuspidal representation of $\GL_N(\A_k)$, and let $\Pi$, unitary
cuspidal, be a weak base change lift of $\pi$. Let $v$ be a finite place of
$k$ with
$\pi_v\simeq Q(\chi_1,\dots,\chi_N)$, the Langlands quotient attached to
characters $\chi_i$ of $k_v^\times$. Then for every $w\mid v$,
$\Pi_w\simeq Q(\chi_1\circ N_{E_w/k_v},\dots,\chi_N\circ N_{E_w/k_v})$.
\end{lemma}

\begin{proof}
By \cite[Ch.~3, Thm.~5.1, p.~212]{AC} the lift is strong. If $v$ splits,
$E_w=k_v$ and $\Pi_w\simeq\pi_v$ by Lemma~\ref{lem:split-bc}. Otherwise
$E_w/k_v$ is cyclic of degree $[E:k]$, and strong lifting
\cite[Ch.~3, Def.~1.2 and Thm.~5.1, pp.~199, 212]{AC} says that $\Pi_w$
is the local base change lift of $\pi_v$. For irreducible representations
which are not tempered, this lift is the one described in
\cite[Ch.~1, \S6.4, pp.~59--60]{AC}: the lift of $\pi_v=Q(\chi_1,\dots,
\chi_N)$ is the Langlands quotient of the representation induced from the
lifts of its essentially tempered blocks, which are again dominant
(loc.\ cit., p.~59).

Each block is a principal series
$\chi_{i_1}\times\dots\times\chi_{i_k}$ whose characters have a common
absolute value; it is irreducible, being a unitary principal series twisted
by $|\det|^s$ (Bernstein's theorem, as quoted in \cite[Ch.~1, p.~53]{AC}).
Its lift is $(\chi_{i_1}\circ N)\times\dots\times(\chi_{i_k}\circ N)$,
for three reasons:
\begin{itemize}
\item the lift of any character $\chi$ of $\GL_1(k_v)$ is $\chi\circ N$:
for $n=1$ the intertwining operator in \cite[Ch.~1, Def.~6.1, p.~51]{AC}
is the identity, and the defining character identity reads
$\chi(N x)=(\chi\circ N)(x)$;

\item induction from a unitary discrete series representation of a Levi
subgroup commutes with lifting \cite[Ch.~1, proof of Thm.~6.2(a),
pp.~53--54]{AC}; on a Levi subgroup $\GL_1^k$ the lift is taken factor by
factor;
\item twisting by $|\det|^s$ commutes with lifting: this is
\cite[Ch.~1, Prop.~6.8(ii), p.~59]{AC}, which holds for essentially tempered
representations by the remark on p.~60 of loc.\ cit., and in any case
follows from $\det(N_\sigma g)=N_{E_w/k_v}(\det g)$.
\end{itemize}
Lifts of exponents are preserved, since $|\chi\circ N|_{E_w}=
|\chi|_{k_v}\circ N$. Hence $\Pi_w\simeq Q(\chi_1\circ N,\dots,\chi_N\circ
N)$. (The proof of \cite[Ch.~3, Thm.~5.1, pp.~212--213]{AC} also identifies
$\Pi_w$ with a standard module $\Pi^\circ$, which is therefore
irreducible; we do not need this.)
\end{proof}

\begin{lemma}[Recurrence]\label{lem:ps-rec}
Let $\rho,\rho'$ be finite-dimensional complex representations of $W_{K_P}$,
and let $\Phi\in W_{K_P}$ with $d(\Phi)=-1$. If
$\operatorname{tr}\rho(g)=\operatorname{tr}\rho'(g)$ for every $g$ with
$d(g)\le-1$, then the same holds for every $g\in W_{K_P}$.
\end{lemma}

\begin{proof}
Fix $g$ and put $s_k=\operatorname{tr}\rho(g\Phi^k)-\operatorname{tr}
\rho'(g\Phi^k)=\operatorname{tr}(CD^k)$, where $C=\rho(g)\oplus(-\rho'(g))$
and $D=\rho(\Phi)\oplus\rho'(\Phi)$. Let $X^n+c_{n-1}X^{n-1}+\dots+c_0$
be the characteristic polynomial of $D$. By the Cayley--Hamilton theorem,
$s_{k+n}+c_{n-1}s_{k+n-1}+\dots+c_0s_k=0$ for all $k\in\Z$, and
$c_0=\pm\det D\ne0$. Since $d(g\Phi^k)=d(g)-k$, we have $s_k=0$ for all
$k>d(g)$. Solving the recurrence for $s_k$ shows that $s_k=0$ for all $k$.
Take $k=0$.
\end{proof}

\begin{theorem}[Principal-series compatibility]\label{th:ps-compat}
Assume (U), (T) and (D) for $\pi$ and $P$. Then:
\begin{enumerate}
\item $r_\pi$ maps the inertia group $I_{K_P}$ to a finite group;
\item for every $g\in W_{K_P}$,
\[
\iota\operatorname{tr}r_\pi(g)=\sum_{i=1}^N\big(\chi_i\,
|\cdot|^{(1-N)/2}\big)\big(a_{K_P}(g)\big).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
By Zelevinsky's classification (\cite[Thm.~9.7]{Zel}, \cite[(2.4.4)]{Wed}),
the irreducible representation $\pi_P=\chi_1\times\dots\times\chi_N$ is
$Q(\chi_1,\dots,\chi_N)$. Let $U\subset\OO_P^\times$ be the intersection of
the kernels of the restrictions $\chi_i|_{\OO_P^\times}$, an open subgroup.

\emph{Step 1: an extension adapted to $g$.} Let $g\in W_{K_P}$ with
$e=-d(g)\ge1$, and put $x=a_{K_P}(g)$, so that $v(x)=e$. The subgroup
$H=x^{\Z}U$ of $K_P^\times$ is open, of index $e[\OO_P^\times:U]$, and
$H\cap\OO_P^\times=U$, since $x^au$ is a unit only for $a=0$. By the local
existence theorem \cite[Ch.~I, Thm.~1.4, p.~22]{CFT}, $H=N_{L/K_P}(L^\times)$
for a finite abelian extension $L/K_P$. By \eqref{eq:artnorm}, $g$ acts
trivially on $L$, so $g\in W_L$. Moreover
$N_{L/K_P}(\OO_L^\times)\subset H\cap\OO_P^\times=U$, so every
$\chi_i\circ N_{L/K_P}$ is unramified.

\emph{Step 2: the top of the tower.} Take the tower of (T) for $L$, with
$K'$, $w$ and $\pi_r$. Choose $\tau\in\Gal(\overline K/K)$ carrying the
place of $\overline K$ fixed by our embedding to one above $w$. Then
$\tau^{-1}\Gal(\overline{K'_w}/K'_w)\tau$ is a subgroup of
$\Gal(\overline{K_P}/K_P)$ which, since $L/K_P$ is Galois, equals
$\Gal(\overline{K_P}/L)$. Conjugation preserves traces of $r_\pi$.
Changing the identification $K'_w\simeq L$ by
$\delta\in\Gal(L/K_P)$ transports a Weil element $h$ to
$\delta h\delta^{-1}$, using any lift of $\delta$. By equivariance
of reciprocity,
\[
 a_L(\delta h\delta^{-1})=\delta(a_L(h)),\qquad
 N_{L/K_P}(\delta(a_L(h)))=N_{L/K_P}(a_L(h)).
\]
Thus the composite used below is independent of the identification.

So below we identify $W_{K'_w}$
with $W_L\subset W_{K_P}$. By Lemma~\ref{lem:ps-lift} applied step by step,
together with transitivity of norms, the component of $\pi_r$ at $w$ is
$Q(\chi_1\circ N_{L/K_P},\dots,\chi_N\circ N_{L/K_P})$. Its characters are
unramified, so it is spherical with Satake parameters
$\gamma_i=\chi_i(N_{L/K_P}\varpi_L)$ \cite[(4.1.3), p.~40]{Wed}. By (U),
$r_{\pi_r}$ is unramified at $w$, and the eigenvalues of
$\iota r_{\pi_r}(\Phi_w)$ are $q_w^{(N-1)/2}\gamma_i$.

\emph{Step 3: comparison.} Let $v\in\Sigma(K)$ and $w'\in\Sigma(K')$ above
it, with $\pi_v$ and $\pi_{r,w'}$ spherical, and let $f=[k(w'):k(v)]$.
By \cite[(4.1.3), p.~40]{Wed}, $\pi_v=Q(\chi_1',\dots,\chi_N')$ with
unramified $\chi'_i$ and Satake parameters $\chi_i'(\varpi_v)$. By
Lemma~\ref{lem:ps-lift} applied along the tower (at every step, whether or
not the place ramifies), $\pi_{r,w'}\simeq Q(\chi_1'\circ N,\dots,
\chi_N'\circ N)$, whose Satake parameters are $\chi_i'(N\varpi_{w'})=
\chi_i'(\varpi_v)^f$, and $q_{w'}=q_v^f$. An element of $\Phi_{w'}I_{w'}$
lies, for compatible choices of places, in $\Phi_v^fI_v$, and $r_\pi$ is
unramified at $v$.

So by (U) for $\pi$ and for $\pi_r$, the
characteristic polynomials of $r_\pi$ and $r_{\pi_r}$ agree on
$\Phi_{w'}I_{w'}$. By (D) and continuity the traces of $r_\pi|_{\Gal(\overline K/K')}$ and
$r_{\pi_r}$ agree everywhere. In characteristic zero this determines
semisimplifications. Let $S_1,\dots,S_t$ be the pairwise non-isomorphic
simple constituents of either, over the group algebra $B$. By the density
theorem \cite[Ch.~XVII, Thm.~3.2]{Lang} applied to
$S_1\oplus\dots\oplus S_t$, the image of $B$ is
$\prod_i\operatorname{End}_{D_i}(S_i)$, $D_i$ the commutant of $S_i$.

So
there is $e_i\in B$ acting as the identity on $S_i$ and as zero on the
other $S_j$, and the trace of $e_i$ on a semisimple module with multiplicity
$\mu_i$ of $S_i$ is $\mu_i\dim S_i$, with $\dim S_i\ne0$ in characteristic
zero. Hence
$r_\pi|_{\Gal(\overline K/K')}$ and $r_{\pi_r}$ have the same
semisimplification. In characteristic zero the restriction of a
semisimple representation to a subgroup of finite index is semisimple (by
Clifford's theorem for the normal core, then Maschke's averaging over the
finite quotient). So $r_\pi|_{\Gal(\overline K/K')}\simeq r_{\pi_r}$. In
particular they have the same trace, and $r_\pi$ is trivial on the
inertia group of $K'_w$. That inertia group is
open in $I_{K_P}$, which proves item~1.

\emph{Step 4: traces on $W_L$.} Let $h\in W_L$, viewed in $W_{K_P}$ through
$K'_w\simeq L$. Since $r_{\pi_r}$ is unramified at $w$, $r_{\pi_r}(h)=
r_{\pi_r}(\Phi_w)^{-d_L(h)}$, so $\iota\operatorname{tr}r_\pi(h)=
\sum_i(q_w^{(N-1)/2}\gamma_i)^{-d_L(h)}$. On the other hand
$a_L(h)$ has valuation $-d_L(h)$. The characters $\chi_i\circ N_{L/K_P}$
are unramified with value $\gamma_i$ at $\varpi_L$, and
$|\varpi_L|_L=q_w^{-1}$. So this sum equals
$\sum_i\big((\chi_i\circ N_{L/K_P})\,|\cdot|_L^{(1-N)/2}\big)(a_L(h))$.
By Lemma~\ref{lem:art}, $N_{L/K_P}(a_L(h))=a_{K_P}(h)$, and
$|N_{L/K_P}y|_{K_P}=|y|_L$. Hence item~2 holds for every $h\in W_L$, and in
particular for $h=g$.

\emph{Step 5: all of $W_{K_P}$.} By Steps 1--4, item~2 holds for every $g$
with $d(g)\le-1$. Both sides of item~2 are traces of finite-dimensional
representations of $W_{K_P}$: $\iota\circ r_\pi|_{W_{K_P}}$ and
$\bigoplus_i(\chi_i|\cdot|^{(1-N)/2})\circ a_{K_P}$. By
Lemma~\ref{lem:ps-rec}, item~2 holds for all $g$.
\end{proof}

\proofstep{Hypotheses for compatibility} Theorem~\ref{th:ps-compat} assumes
the spherical comparison (U) and the global
existence statements (T) and (D). Given these, the argument uses the base change of Arthur and Clozel,
the classification of irreducible and of spherical representations
(\cite[Thm.~9.7]{Zel}, \cite[(2.4.4), (4.1.3)]{Wed}), local class field
theory, the Brauer--Nesbitt theorem and Clifford theory, and linear
algebra. It does not identify $r_\pi|_{W_{K_P}}$ itself, only its trace,
which determines its semisimplification. It says nothing at places where
$\pi$ is not an irreducible principal series.

The geometric
method of Theorem~\ref{th:first-lines} below also gives
semisimple Weil comparison for arbitrary support consisting
of lines in its family of cuspidal representations. In the argument of \textit{constantterm} \cite{CT} this kind of compatibility, together
with (U) and ordinary compatibility at $l$, is what the automorphy lifting
step uses. Applying a lifting theorem that requires full
local--global compatibility at this point would introduce
a class~(c) theorem. Theorem~\ref{th:any-lift} below constructs
a lifting argument for special marked spaces with split
coefficient places and a local component condition. Its use
in Theorem~\ref{th:aux-transfer} also requires the explicit
geometric and local theorems given there.

\subsection{The hypotheses (T) and (D)}\label{sec:ps-TD}

\sectionopening{In this subsection, we study the two hypotheses in
Theorem~\ref{th:ps-compat} separately and verify the tower condition
in the CM case.}

We show that the global parts of (T) and (D) in
Theorem~\ref{th:ps-compat} follow from Arthur--Clozel base change, global
class field theory and Chebotarev's theorem. What remains is the
requirement that the classes $\mathcal A$ and $\Sigma$ be preserved, which
depends on what these classes are.

\begin{proposition}[Towers with cuspidal base changes]\label{prop:ps-tower}
Let $\pi$ be a unitary cuspidal representation of $\GL_N(\A_K)$, $N\ge2$, let
$P$ be a finite place of $K$, $L/K_P$ a finite abelian extension and $Z$ a
finite set of finite places of $K$ not containing $P$. Then there are a tower
$K=K_0\subset K_1\subset\dots\subset K_r=K'$, each step cyclic of prime
degree, and a place $w$ of $K'$ above $P$ with $K'_w\simeq L$ over $K_P$, such
that the successive weak base change lifts $\pi_0=\pi,\pi_1,\dots,\pi_r$
\cite[Ch.~3, Thm.~4.2, p.~202]{AC} exist and are unitary cuspidal, and such
that every place of $Z$ splits completely in $K'$.
\end{proposition}

\begin{proof}
Since $\Gal(L/K_P)$ is a finite abelian group, there is a chain
$K_P=L_0\subset L_1\subset\dots\subset L_r=L$ with each $L_{j+1}/L_j$ cyclic
of prime degree $p_j$. We construct $K_j$, a place $w_j$ of $K_j$ above $P$
with a $K_P$-isomorphism $K_{j,w_j}\simeq L_j$, and $\pi_j$ unitary cuspidal,
such that the places of $Z$ split completely in $K_j$, by induction on $j$;
$j=0$ is trivial. Suppose $K_j,w_j,\pi_j$ are constructed, and write
$p=p_j$.

\emph{Choice of an auxiliary place.} By Chebotarev's theorem
\cite[Ch.~VIII, Thm.~7.4, p.~259]{CFT} applied to $K_j(\zeta_p)/K_j$,
infinitely many finite places $u$ of $K_j$ split completely in
$K_j(\zeta_p)$, so that $p\mid q_u-1$. Choose such a $u$ which does not lie
over $P$, over $Z$ or over $p$, and at which $\pi_j$ is spherical; then
$p\mid q_u-1$ also when $\zeta_p\in K_j$.

\emph{Choice of the step.} By local class field theory \cite[Ch.~I,
Thm.~1.1 and Cor.~1.5, pp.~20--22]{CFT}, $L_{j+1}/L_j$ corresponds to a
subgroup of index $p$ of $L_j^\times\simeq K_{j,w_j}^\times$, which is the
kernel of a character $\chi_{w_j}$ of order $p$. Since $p\mid q_u-1$, the
cyclic group $k(u)^\times$ has a character of order $p$; composing it with
reduction gives a character $\chi_u$ of $K_{j,u}^\times$, trivial on
$\varpi_u$, of order $p$ and nontrivial on $\OO_u^\times$. At the places
$z$ of $K_j$ above $Z$ let $\chi_z=1$.

By the Grunwald--Wang theorem
\cite[Ch.~VIII, Thm.~2.4, p.~232]{CFT} there is a character $\chi$ of the
idele class group of $K_j$ with these restrictions and of order $p$. (The
exception there requires $2^t\mid p$ for some $t$ with $K_j(\zeta_{2^t})/K_j$
not cyclic; for $t\le1$ the field $K_j(\zeta_{2^t})=K_j$, so prime $p$ is never
exceptional.) Let $K_{j+1}$ be the cyclic extension of degree $p$ attached
to $\ker\chi$ by the global reciprocity and existence theorems
\cite[Ch.~V, Thm.~5.3 and Thm.~5.5, pp.~178--179]{CFT}.

By the compatibility of the
global and local Artin maps \cite[Ch.~V, Prop.~5.2, p.~178]{CFT}, at a place
$w_{j+1}$ above $w_j$ the completion of $K_{j+1}$ corresponds to
$\ker\chi_{w_j}$, so $K_{j+1,w_{j+1}}\simeq L_{j+1}$ over $L_j$ by the
uniqueness part of local class field theory; similarly the places above $Z$
split completely, and $u$ ramifies in $K_{j+1}$. The character $\eta$ of
\cite[Ch.~3, Thm.~4.2]{AC} for $K_{j+1}/K_j$ is a power of $\chi$ generating
the same group, so $\eta_u$ is ramified.

\emph{Cuspidality.} Suppose $\pi_j\simeq\pi_j\otimes\eta$. The component
$\pi_{j,u}$ is spherical and generic, so by Lemma~\ref{lem:sph-gen}(2)
$\pi_{j,u}\simeq\chi'_1\times\dots\times\chi'_N$ with unramified $\chi'_i$,
and $\pi_{j,u}\otimes\eta_u\simeq(\chi'_1\eta_u)\times\dots\times
(\chi'_N\eta_u)$ is irreducible. This representation is isomorphic to
$\pi_{j,u}$, hence spherical and generic, so by Lemma~\ref{lem:sph-gen}(2)
its multiset of inducing characters consists of unramified characters; by
\cite[Thm.~9.7(b)]{Zel} that multiset is $\{\chi'_i\eta_u\}$. So the
$\chi'_i\eta_u$ would be unramified, which is false. So $\pi_j\not\simeq\pi_j\otimes\eta$, and by
\cite[Ch.~3, Thm.~4.2(a)]{AC} the weak lift $\pi_{j+1}$ exists, is unique
among $\sigma$-stable representations, and is cuspidal. It is unitary, since
every representation in \cite[Ch.~3, Thm.~4.2]{AC} is induced from cuspidal
in the sense of \cite[Ch.~3, Def.~4.1, p.~202]{AC}, which includes
unitarity. The places above $Z$
split completely in $K_{j+1}$ by construction. This completes the
induction.
\end{proof}

\begin{proposition}[Frobenius density]\label{prop:ps-dens}
Let $K'/K$ be finite, $\pi$ and $\pi_r$ as in Proposition~\ref{prop:ps-tower},
and suppose that $\Sigma(K)$ and $\Sigma(K')$ each contain all but finitely
many finite places. Then (D) holds for $K'$.
\end{proposition}

\begin{proof}
Let $\Xi$ be the set of places $w'\in\Sigma(K')$ unramified in $K'/K$ such
that $\pi_{r,w'}$ is spherical and $w'$ lies over a place $v\in\Sigma(K)$ at
which $\pi_v$ is spherical. Its complement in the set of finite places of
$K'$ is finite, since $\pi$ and $\pi_r$ are spherical almost everywhere and
only finitely many places of $K'$ lie over a given place of $K$. Let $M/K'$
be a finite Galois extension and $g\in\Gal(\overline K/K')$.

By Chebotarev's
theorem \cite[Ch.~VIII, Thm.~7.4]{CFT} the places of $K'$ unramified in $M$
whose Frobenius class in $\Gal(M/K')$ is that of $g|_M$ have positive density,
so one of them lies in $\Xi$. Some element of its Frobenius coset maps to
$g|_M$, so the union in (D) meets the open set $g\Gal(\overline K/M)$. These
open sets form a basis of the topology.
\end{proof}

\proofstep{The remaining hypothesis in (T)} Propositions~\ref{prop:ps-tower} and
\ref{prop:ps-dens} reduce (T) and (D), when $\Sigma$ is cofinite, to the
closure condition
\begin{itemize}
\item[(T$_{\mathcal A}$)] for each $L$, some tower produced by
Proposition~\ref{prop:ps-tower} has $\pi_r\in\mathcal A(K')$ and
$w\in\Sigma(K')$.
\end{itemize}
For the class of all unitary cuspidal representations and $\Sigma$ the
places prime to $l$, (T$_{\mathcal A}$) holds, but (U) for that class is the
existence of Galois representations for all cuspidal representations, which
is not known and is expected only for algebraic $\pi$.

For classes of
regular algebraic representations over CM fields, for which Galois
representations are available, (T$_{\mathcal A}$) contains genuine further
conditions which Proposition~\ref{prop:ps-tower} does not provide: the steps
must be CM, which constrains the characters chosen by Grunwald--Wang; the
defining properties of the class must pass to the $\pi_j$; and $w$ must lie
in the set $\Sigma(K')$ where unramified compatibility is available, which
may exclude places ramified over $\Q$. We next separate the field
conditions from this last restriction.

\begin{proposition}[CM prescriptions and the family of places]
\label{prop:cm-T}
Let $K/K^+$ be CM and unramified at all finite places, and let
$\pi$ be a regular algebraic conjugate self-dual unitary cuspidal representation,
spherical at the inert places. Mark finitely many split pairs,
and suppose $\pi$ is supercuspidal at two of the marked pairs.
Let $P\nmid l$ be split and outside those markings. For these data
(T) and (D) hold if the family consists of such cuspidal representations over such
fields, with the inherited infinite types and marked components,
and the sets $\Sigma$ contain every split place prime to $l$ outside
the markings.

One can also require that the fields contain the same
imaginary quadratic field, that a given divisor of $[K^+:\Q]$ still
divide the new real degree, that all places over $l$ split completely
in the tower and that the final field be disjoint from any fixed
finite Galois extension of $K$. In the condition on $\Sigma$ one
can further omit the places above rational primes not split in the
fixed imaginary quadratic field, provided the prime under $P$ splits
in that field.
\end{proposition}

\begin{proof}
Factor the prescribed abelian completion as in
Proposition~\ref{prop:ps-tower}. At each stage the selected place is
split over the real subfield, so its completion is that of its real
subplace. Use the character for the next local step there in
Lemma~\ref{rank:prescribe}, with trivial characters below all marked
places and those above $l$. Keep all prolongations of the markings,
and apply the disjointness assertion at each step to the compositum of
the current field and the fixed extension.

At a marked supercuspidal
place the lift has singleton support. By additive base change and
strong lifting it stays cuspidal. The marked representations and
the complex components are copied at the split places. Conjugate
self-duality follows from the power rule and multiplicity one.
Every place still inert lies over an inert place, so remains spherical.
Unramifiedness over the real subfield follows by base change and
the other field conditions are inherited. This proves (T).

For (D), every excluded inert place $w$ of such a CM field $K$, and
every place restricting to an inert prime of a fixed imaginary
quadratic subfield, has $Nw\ge p^2$ for its rational prime $p$. At
most $[K:\Q]$ places lie over $p$, so
\[
 \sum_{w\ \text{excluded}}Nw^{-1}\le[K:\Q]\sum_p p^{-2}<\infty ,
\]
and likewise for their prolongations to a fixed finite extension. Removing
also the finite ramified and nonspherical sets leaves a set meeting
every Chebotarev class in the proof of Proposition~\ref{prop:ps-dens}.
The argument also applies to the density assertion of
Theorem~\ref{th:par-interpolation}.
\end{proof}

\begin{corollary}\label{cor:C1-cm}
Under the field hypotheses above one can arrange (C1) of
\S\ref{sec:pc-cong} at a split $v\nmid l$ outside the markings,
with all the extra splitting and disjointness requirements.
\end{corollary}
\begin{proof}
Take the unramified extension of degree equal to the order of
$q_v$ in $(\Z/l^K)^\times$ in the local construction just given.
The construction of the fields does not require an automorphic
representation. Even an initially inert $v$ can be made split
over the real subfield without changing its completion by the
quadratic preparation of Section~\ref{rank:tower}.
\end{proof}

The distinction between density and compatibility at a prescribed
place is important. In Step~2 of Theorem~\ref{th:ps-compat}, the
place above $P$ must belong to the unramified comparison even if
its completion is ramified over $\Q_p$. Here $p$ denotes the
rational prime under $P$. An unspecified finite exceptional set
in (U) need not avoid this place. Thus the cofinite comparison used
for the earlier construction with multiplicities
\cite[Thms.~5.3, 5.7, pp.~131--132, 142--144]{Clo} does not give this
instance of (U).

\subsection{Conjugating a weak tensor by an automorphism of \texorpdfstring{$\C$}{C}}
\label{sec:wt-conj}

\sectionopening{In this subsection, we examine the normalization of a
weak tensor under an automorphism of $\C$. Proposition~\ref{prop:wt-conj}
records the effect of the half-integral powers of the
norm.}

The argument of \textit{constantterm} \cite{CT} transports the weak-tensor property
along conjugation by automorphisms of $\C$. For the general
statement over a number field we use Clozel's rationality
theorem. For the CM cuspidal representations with a supercuspidal component
used in our applications, Proposition~\ref{prop:direct-conj}
below gives a separate proof by compact forms and quadratic
descent. In this paragraph we describe the general theorem.

Clozel first realizes the finite part in cuspidal cohomology
\cite[Lemmas~3.14--3.15, pp.~114--121]{Clo90}. He then uses
the rational structure on interior cohomology, its injection
into reduced square-integrable cohomology and induction on the
rank to recover cuspidality \cite[Prop.~3.18 and pp.~126--129]{Clo90}.
For general $F$ the coefficient system changes with $\sigma$.
We invoke this theorem in class~(b) of Section~\ref{sec:range},
including the purity input \cite[Lemma~4.9]{Clo90}.
Let $F$ be a number field. Clozel's class $\mathrm{Alg}(n)$
is defined in \cite[Def.~1.8, pp.~89--90]{Clo90}.

It consists of the isobaric
representations $\Pi$ of $\GL_n(\A_F)$ such that, at every infinite place
$v$, the parameter of $\Pi_v$, restricted to $\C^\times$, is a sum of
characters $z\mapsto z^{p_i+\frac{n-1}2}\bar z^{q_i+\frac{n-1}2}$ with
$p_i,q_i\in\Z$. The class $\mathrm{Alg}^0(n)$ consists of its cuspidal members
\cite[Lemma~1.12, p.~93]{Clo90}. Such a $\Pi$ is \emph{regular} if, for every
embedding $\iota$ of $F$ into $\C$, the entries of the type $p_\iota$ of
\cite[\S3.3, pp.~106--107]{Clo90} are pairwise distinct
\cite[Def.~3.12, p.~111]{Clo90}; at a complex place $v$ the two embeddings
give the lists $(p_i)$ and $(q_i)$, so both must consist of distinct
integers.

For $\sigma\in\operatorname{Aut}(\C)$ and
a smooth representation $V$ of a $p$-adic group, ${}^\sigma V=V\otimes_{\C,
\sigma}\C$. Clearly $({}^\sigma V)^K={}^\sigma(V^K)$ for every compact open
subgroup $K$, and ${}^\sigma$ commutes with contragredients of admissible
representations.

The general argument uses two results of \cite{Clo90}.
\begin{itemize}
\item[(R1)] Let $\Pi\in\mathrm{Alg}(n)$ be regular and cuspidal. Then for every
$\sigma\in\operatorname{Aut}(\C)$, ${}^\sigma\Pi_f$ is the finite part of a
representation ${}^\sigma\Pi\in\mathrm{Alg}^0(n)$ with type at infinity
${}^\sigma p$, unique by strong multiplicity one
\cite[Thm.~3.13 and the Remark after it, p.~112; Def.~3.6, p.~107]{Clo90}.
Clozel states the theorem for regular $\Pi\in\mathrm{Alg}(n)$ over an
arbitrary number field; his proof uses \cite[Lemma~4.9]{Clo90}, stated for
$\mathrm{Alg}^0(n)$, so we make cuspidality explicit.

\item[(R2)] For unramified characters $\chi_1,\dots,\chi_n$ of a
$p$-adic field put
$\pi^T(\chi)=\pi(\chi_1|\cdot|^{\frac{n-1}2},\dots,\chi_n|\cdot|^{\frac{n-1}2})$,
where $\pi(\ )$ is the unramified subquotient of the induced
representation. Then ${}^\sigma(\pi^T(\chi))\simeq\pi^T(\sigma\circ\chi)$
\cite[Def.~3.4 and Lemma~3.5(ii), p.~106]{Clo90}. (This is elementary and
checked; we do not use the Remark after Lemma~3.5.)
\end{itemize}
By (R2), if a spherical representation of $\GL_n(F_v)$ has Satake
parameters $\gamma_1,\dots,\gamma_n$, then
$\pi(\gamma)=\pi^T(\chi)$ with $\chi_i(\varpi_v)=q_v^{(n-1)/2}\gamma_i$. So
its $\sigma$-conjugate is spherical, with Satake parameters
\begin{equation}\label{eq:conj-sat}
q_v^{-(n-1)/2}\,\sigma\big(q_v^{(n-1)/2}\gamma_i\big),\qquad i=1,\dots,n.
\end{equation}

\begin{proposition}[Conjugation]\label{prop:wt-conj}
Let $\pi\in\mathrm{Alg}(m)$ and $\pi'\in\mathrm{Alg}(m')$ be regular and
cuspidal, with $m$ or $m'$ odd. Let $A\in\mathrm{Alg}(mm')$ be regular and
cuspidal, and a weak tensor of $\pi$ and $\pi'$. Let
$\sigma\in\operatorname{Aut}(\C)$. Then the following hold.
\begin{enumerate}
\item ${}^\sigma A$ is cuspidal and a weak tensor of ${}^\sigma\pi$ and
${}^\sigma\pi'$.
\item At every finite place $v$, ${}^\sigma A_v$ is spherical if and only if
$A_v$ is. The same holds for $\pi$ and $\pi'$.

\item If $F$ is CM with complex conjugation $c$ and $A^\vee\simeq A^c$, then
$({}^\sigma A)^\vee\simeq({}^\sigma A)^c$.
\item Suppose that at almost all $v$ the multiset
$\{q_v^{(m'-1)/2}\beta_j\}$, where the $\beta_j$ are the Satake parameters of
$\pi'_v$, is stable under $\sigma$. Then ${}^\sigma\pi'\simeq\pi'$. In that case ${}^\sigma A$
is a weak tensor of ${}^\sigma\pi$ and $\pi'$.
\end{enumerate}
\end{proposition}

\begin{proof}
By (R1), ${}^\sigma A$, ${}^\sigma\pi$ and ${}^\sigma\pi'$ are cuspidal, and,
since ${}^\sigma(\bigotimes'_vA_v)\simeq\bigotimes'_v{}^\sigma A_v$ (restricted
product with respect to the $\sigma$-conjugated spherical vectors), at each
finite place their components are ${}^\sigma A_v$, ${}^\sigma\pi_v$ and
${}^\sigma\pi'_v$. Item~2 follows from $({}^\sigma V)^K=
{}^\sigma(V^K)$ with $K$ a maximal compact subgroup.

For item~1, put $N=mm'$ and let $v$ be a place where all three
representations are spherical and the weak-tensor relation holds. Write
$\alpha_i$, $\beta_j$ and $\gamma_{ij}=\alpha_i\beta_j$ for the Satake
parameters of $\pi_v$, $\pi'_v$ and $A_v$. Then
\[
q_v^{(N-1)/2}\alpha_i\beta_j=q_v^{k}\cdot q_v^{(m-1)/2}\alpha_i\cdot
q_v^{(m'-1)/2}\beta_j,\qquad k=\tfrac{(N-1)-(m-1)-(m'-1)}2
=\tfrac{(m-1)(m'-1)}2 .
\]
Here $k$ is an integer because $m$ or $m'$ is odd, so $\sigma(q_v^k)=q_v^k$.
Applying $\sigma$ and \eqref{eq:conj-sat}, the Satake parameters of
${}^\sigma A_v$ are the products of those of ${}^\sigma\pi_v$ and
${}^\sigma\pi'_v$. This holds at almost all $v$.

For item~3, note that $({}^\sigma A)^\vee$ and $({}^\sigma A)^c$ are
cuspidal. At almost every finite place $w$ their components are
${}^\sigma(A_w^\vee)$ and ${}^\sigma(A^c_w)$ (conjugation by $\sigma$ commutes
with transport along $c\colon F_w\to F_{c(w)}$), and these agree because
$A^\vee\simeq A^c$. So they are isomorphic by \cite[Thm.~4.4,
p.~809]{JS}.

For item~4, \eqref{eq:conj-sat} shows that ${}^\sigma\pi'_v\simeq\pi'_v$
at almost all $v$. Hence ${}^\sigma\pi'\simeq\pi'$ by
\cite[Thm.~4.4]{JS}, and item~1 gives the last claim.
\end{proof}

Proposition~\ref{prop:wt-conj} is the automorphic part of the conjugation
step of \textit{constantterm} \cite{CT}. It does not address the conditions that
step also requires: unitarity, the precise infinitesimal
character of ${}^\sigma A$ (determined by its type at infinity
${}^\sigma p$, by \cite[Thm.~3.13, Def.~3.6 and the Remark after Def.~1.8,
p.~90]{Clo90}), and the depth-zero types.

\subsection{Congruences of weak tensor products assuming the local correspondence}\label{sec:wt-move}

\sectionopening{In this subsection, we transfer the product across a
congruence by Proposition~\ref{prop:wt-move}. Corollary~\ref{cor:wt-link}
expresses the residual condition in terms of Hecke polynomials.
We combine this with cyclic descent in Theorem~\ref{th:wt-assembly}.}

The congruence argument of \textit{constantterm} \cite{CT} uses automorphy
lifting theorems formulated with full local--global compatibility
and the Galois representations of
\cite[Thm.~2.1.1]{BLGGT}. These theorems are of class~(c). We record
the precise hypotheses of this argument separately. Neither (WT)
nor any other result of this paper relies on it. Page numbers for
\cite{BLGGT} refer to arXiv version~4.

\proofstep{Conventions} Let $F$ be an imaginary CM field and $l$ an odd prime,
with $\iota\colon\overline\Q_l\simeq\C$. We use the notions of
\cite[\S2.1, pp.~30--35]{BLGGT}: polarized $l$-adic representations
$(r,\mu)$; regular algebraic, cuspidal, polarized automorphic representations
$(\pi,\chi)$ and their representations $r_{l,\iota}(\pi)$
\cite[Thm.~2.1.1, pp.~33--34]{BLGGT}; residual representations
$\bar r_{l,\iota}(\pi)$, the semisimplified reductions; and the notions
\emph{automorphic}, \emph{ordinarily automorphic} and \emph{potentially
diagonalizably automorphic} \cite[pp.~34--35]{BLGGT}. By
\cite[Thm.~2.1.1(2)]{BLGGT}, at a finite place $v\nmid l$ where $\pi_v$ is
spherical with Satake parameters $\alpha_i$, every element of $\Phi_vI_v$
acts through $\iota\,r_{l,\iota}(\pi)$ with characteristic polynomial
$\prod_i(X-q_v^{(n-1)/2}\alpha_i)$; this is \eqref{eq:rli-sat}.

We use one automorphy lifting theorem.
\begin{itemize}
\item[(AL)] \cite[Thm.~4.2.1, p.~53]{BLGGT}. Let $(r,\mu)$ be a regular
algebraic, irreducible, $n$-dimensional polarized representation of
$\Gal(\overline F/F)$, and let $d$ be the maximal dimension of an
irreducible subrepresentation of $\bar r$ restricted to the closed subgroup
generated by the Sylow pro-$l$ subgroups. Suppose that $r$ is potentially
diagonalizable at every $v\mid l$; that $\bar r|_{\Gal(\overline F/F(\zeta_l))}$
is irreducible, $l\ge2(d+1)$ and $\zeta_l\notin F$; and that $(\bar r,\bar\mu)$
is ordinarily automorphic or potentially diagonalizably automorphic.

Then
$(r,\mu)$ is potentially diagonalizably automorphic.
\end{itemize}
Potential diagonalizability at $v\mid l$ holds if $l$ is unramified in $F$,
$r$ is crystalline at $v$ and its Hodge--Tate weights lie in intervals of
length $l-2$ \cite[Lemma~1.4.3(2), p.~29]{BLGGT}, or if $r|_{G_{F_v}}$ is
potentially crystalline and ordinary \cite[Lemma~1.4.3(1), pp.~28--29]{BLGGT}.

\begin{proposition}[Moving a weak tensor; class (c)]\label{prop:wt-move}
Let $(\pi_a,\chi_a)$, $(\pi_b,\chi_b)$ be regular algebraic, cuspidal,
polarized automorphic representations of $\GL_m(\A_F)$, and $(\pi',\chi')$
one of $\GL_{m'}(\A_F)$, with $m$ or $m'$ odd. Put $N=mm'$,
$k=(m-1)(m'-1)/2$, $r_\ast=r_{l,\iota}(\pi_\ast)$, and
\[
R_\ast=r_\ast\otimes r_{l,\iota}(\pi')\otimes\epsilon_l^{-k},\qquad
\ast\in\{a,b\}.
\]
Assume the following.
\begin{enumerate}
\item[(i)] $R_a$ is regular algebraic, that is, for every embedding $\tau$ the
$mm'$ sums $h+h'+k$, with $h$ and $h'$ running over the Hodge--Tate weights
of $r_a$ and of $r_{l,\iota}(\pi')$, are distinct (with the convention
$\mathrm{HT}(\epsilon_l)=\{-1\}$ of \cite{BLGGT}); and $R_a$ is
potentially diagonalizable at every $v\mid l$.

\item[(ii)] $\bar R_a|_{\Gal(\overline F/F(\zeta_l))}$ is irreducible,
$l\ge2(d+1)$ for the $d$ of (AL) attached to $\bar R_a$, and $\zeta_l\notin F$.
\item[(iii)] $\bar r_a\simeq\bar r_b$, and $\bar r_{l,\iota}(\chi_a)$ and
$\bar r_{l,\iota}(\chi_b)$ agree on $\Gal(\overline F/F)$.
\item[(iv)] There is a regular algebraic, cuspidal, polarized
$(A_b,\chi_{A_b})$ of $\GL_N(\A_F)$, with $\chi_{A_b}\circ N_{F/F^+}=
(\chi_b\chi')\circ N_{F/F^+}$, which is a weak tensor of $\pi_b$ and $\pi'$, and which
is $\iota$-ordinary \cite[p.~33]{BLGGT} or has level potentially prime to
$l$ with
$r_{l,\iota}(A_b)$ potentially diagonalizable at every $v\mid l$.
\end{enumerate}
Then there is a regular algebraic, cuspidal, polarized automorphic
representation $(A_a,\chi_{A_a})$ of $\GL_N(\A_F)$, with $\chi_{A_a}\circ
N_{F/F^+}=(\chi_a\chi')\circ N_{F/F^+}$, such that $r_{l,\iota}(A_a)\simeq
R_a$, $A_a$ has level potentially prime to $l$, and $r_{l,\iota}(A_a)$ is
potentially diagonalizable at every $v\mid l$. It is a weak tensor of
$\pi_a$ and $\pi'$, unique up to isomorphism by \cite[Thm.~4.4]{JS}.
\end{proposition}

\begin{proof}
\emph{Polarization.} By \cite[Thm.~2.1.1(1)]{BLGGT}, $(r_\ast,\mu_\ast)$ and
$(r_{l,\iota}(\pi'),\mu')$ are polarized, with $\mu_\ast=r_{l,\iota}(\chi_\ast)
\epsilon_l^{1-m}$ and $\mu'=r_{l,\iota}(\chi')\epsilon_l^{1-m'}$. The tensor
product of the pairings is a pairing for $R_\ast$ with multiplier
$\mu_\ast\mu'\epsilon_l^{-2k}=r_{l,\iota}(\chi_\ast\chi')\epsilon_l^{1-N}$,
since $(1-m)+(1-m')-2k=1-N$. Both factors are totally odd, so the product pairing has sign $+1$ at
every $v\mid\infty$, while the multiplier takes the value $(-1)(-1)=1$ on
complex conjugations. The sign condition $\epsilon_v=-\mu(c_v)$ of
\cite[p.~31]{BLGGT} is restored by multiplying the multiplier by the
quadratic character $\delta_{F/F^+}$, which is trivial on
$\Gal(\overline F/F)$ and so does not change the pairing identity (loc.\
cit.).

Call the result $\mu_{R_\ast}$; it agrees with $r_{l,\iota}(\chi_\ast
\chi')\epsilon_l^{1-N}$ on $\Gal(\overline F/F)$ and takes the value $-1$ on
every complex conjugation. The multiplier $\mu_{A_b}=r_{l,\iota}(\chi_{A_b})
\epsilon_l^{1-N}$ of $r_{l,\iota}(A_b)$ \cite[Thm.~2.1.1(1)]{BLGGT} is totally
odd, so it also takes the value $-1$ on complex conjugations; on
$\Gal(\overline F/F)$ it agrees with $\mu_{R_b}$ by (iv). Since
$\Gal(\overline F/F^+)$ is generated by $\Gal(\overline F/F)$ and one
complex conjugation, $\mu_{A_b}=\mu_{R_b}$.

\emph{Residual automorphy.} By (iv) and \eqref{eq:rli-sat}, $r_{l,\iota}(A_b)$
and $R_b$ have the same characteristic polynomials on the Frobenius cosets
of almost all places, since $(N-1)/2=k+(m-1)/2+(m'-1)/2$. These cosets and their conjugates are
dense by Chebotarev, so the characteristic polynomials agree everywhere, and
so do those of the reductions. By (iii), $\bar R_a$ and $\bar R_b$ have the
same characteristic polynomials. Since $\bar R_a$ is irreducible by (ii),
and $\bar r_{l,\iota}(A_b)$ is semisimple by definition, Brauer--Nesbitt gives
$\bar R_a\simeq\bar r_{l,\iota}(A_b)$. The multipliers satisfy
$\bar\mu_{R_a}=\bar\mu_{R_b}=\bar\mu_{A_b}$: on $\Gal(\overline F/F)$ by (iii),
and on complex conjugations both are $-1$. Thus $(\bar R_a,\bar\mu_{R_a})$ is
ordinarily or potentially diagonalizably automorphic, by (iv).

\emph{Lifting.} $R_a$ is irreducible because $\bar R_a$ is. It is unramified
almost everywhere and de Rham at $l$ by \cite[Thm.~2.1.1(2),(3)]{BLGGT},
since tensor products of de Rham representations are de Rham; with (i) it is
regular algebraic. By (i), (ii) and the previous paragraph, (AL) applies and
gives a regular algebraic, cuspidal, polarized $(A_a,\chi_{A_a})$ of level
potentially prime to $l$ with $r_{l,\iota}(A_a)\simeq R_a$ potentially
diagonalizable at $l$ and $r_{l,\iota}(\chi_{A_a})\epsilon_l^{1-N}=
\mu_{R_a}$; restricting to $\Gal(\overline F/F)$ gives the stated relation for
$\chi_{A_a}$.

\emph{Weak tensor.} At a place $v\nmid l$ where $\pi_a$, $\pi'$ and $A_a$ are
spherical, \eqref{eq:rli-sat} for $A_a$, $\pi_a$ and $\pi'$ gives
$\{q_v^{(N-1)/2}\gamma\}=\{q_v^{(N-1)/2}\alpha_i\beta_j\}$ as multisets,
where the $\gamma$ are the Satake parameters of $A_{a,v}$. So
$\{\gamma\}=\{\alpha_i\beta_j\}$.
\end{proof}

\begin{corollary}[Congruence of the residual representations, class (c)]\label{cor:wt-link}
In Proposition~\ref{prop:wt-move}, assume
$\bar r_{l,\iota}(\chi_a)=\bar r_{l,\iota}(\chi_b)$. At almost all
finite places $v$ where both representations are spherical suppose
the two Hecke polynomials
\[ P_{c,v}(T)=\prod_i\bigl(T-q_v^{(m-1)/2}\alpha_{c,i}\bigr),
\qquad c=a,b, \]
have integral coefficients in a finite extension of $\Q_l$ via
$\iota^{-1}$ and satisfy $\overline{P}_{a,v}=\overline{P}_{b,v}$.
Then hypothesis~(iii) of that proposition holds.
\end{corollary}

\begin{proof}
By \eqref{eq:rli-sat}, $P_{c,v}$ is the characteristic polynomial
of $r_c$ at Frobenius. By Chebotarev density and continuity,
\[ \det(T-\bar r_a(g))=\det(T-\bar r_b(g))\qquad(g\in\Gal(\overline F/F)). \]
The representations are semisimple by definition. The
Brauer--Nesbitt theorem gives $\bar r_a\simeq\bar r_b$.
\end{proof}

\proofstep{Reduction to a congruence} Fix $m'$ and
regular algebraic, cuspidal, polarized representations $\pi'$ of
$\GL_{m'}(\A_F)$ and $\tau$ of $\GL_m(\A_F)$, with $m$ or $m'$ odd. Fix a
prime $l$ and $\iota\colon\overline\Q_l\simeq\C$ for the representation $R$
below, and for every auxiliary prime $l_i$ an isomorphism $\iota_i$.

\begin{theorem}[Cyclic descent and congruences under class (c) hypotheses]\label{th:wt-assembly}
Suppose there are a finite tower of imaginary CM fields $F=F_0\subset
F_1\subset\dots\subset F_s$, each step cyclic of prime degree, and a
sequence $x_0,x_1,\dots,x_t$ of regular algebraic, cuspidal, polarized
automorphic representations of $\GL_m(\A_{F_s})$, such that:
\begin{enumerate}
\item $x_t$ is the base change of $\tau$ to $F_s$, and for every $j<s$ the
successive base changes of $\tau$ and of $\pi'$ to $F_{j+1}$ are cuspidal,
and $R=r_{l,\iota}(\tau)\otimes r_{l,\iota}(\pi')\otimes\epsilon_l^{-k}$ is
irreducible on $\Gal(\overline F/F_s)$;

\item $x_0$ and the base change $\pi'_s$ of $\pi'$ to $F_s$ have a weak tensor
$A_0$ which satisfies the conditions of (iv) of
Proposition~\ref{prop:wt-move} at $(l_0,\iota_0)$;
\item for each $i<t$, Proposition~\ref{prop:wt-move} over $F_s$ with
$(l_i,\iota_i)$ in place of $(l,\iota)$ has its hypotheses (i)--(iii) for
$(\pi_a,\pi_b)=(x_{i+1},x_i)$ and $\pi'_s$ (in particular
$\zeta_{l_i}\notin F_s$), and for $i\ge1$ the weak tensor $A_i$ of $x_i$ and
$\pi'_s$ produced at step $i-1$ satisfies (iv) at $(l_i,\iota_i)$.
\end{enumerate}
Then $\tau$ and $\pi'$ have a weak tensor over $F$, which is RAECSDC.
\end{theorem}

\begin{proof}
By (2), (3) and Proposition~\ref{prop:wt-move} applied $t$ times, $x_t$ and
$\pi'_s$ have a regular algebraic, cuspidal, polarized weak tensor $B_t$ over $F_s$. Put $A_s=B_t$ for the descent.
At our fixed $(l,\iota)$, \eqref{eq:rli-sat} for $A_s$, for the base change
of $\tau$ and for $\pi'_s$ shows that $r_{l,\iota}(A_s)$ and
$R|_{\Gal(\overline F/F_s)}$ have the same characteristic polynomials on the
Frobenius cosets of almost all places and hence on their conjugates. The first is semisimple and the second
irreducible by (1), so they are isomorphic by Chebotarev and
Brauer--Nesbitt.

Polarized
cuspidal representations with regular algebraic infinity type are RAECSDC in
the sense of \S\ref{sec:wt-descent}, with the inverse polarizing character (compare \cite[p.~32]{BLGGT} with
\cite[p.~37]{BLGHT}). By (1), $R$ is irreducible on each $\Gal(\overline F/F_j)$. So
Proposition~\ref{prop:wt-descent}, applied down the tower one step at a time
with $\pi,\pi'$ replaced by the base changes of $\tau,\pi'$ to $F_j$ (whose
Galois representations are the restrictions, by Chebotarev and
Brauer--Nesbitt), gives at each step a RAECSDC weak tensor $A_j$ with
$r_{l,\iota}(A_j)\simeq R|_{\Gal(\overline F/F_j)}$ (item~3 there), which is the
hypothesis for the next step. At $j=0$ this is the claim.
\end{proof}

\proofstep{The remaining assertions} Theorem~\ref{th:wt-assembly} reduces the
existence of a weak tensor to the existence of the tower and of the chain of
congruences $x_0,\dots,x_t$ with the stated local properties, starting
from $x_0$ whose weak tensor is known. When the primes vary, hypothesis~(3)
for $i\ge1$ requires a separate verification. Proposition~\ref{prop:wt-move}
gives potential diagonalizability of the product at $l_{i-1}$,
which suffices if $(l_i,\iota_i)=(l_{i-1},\iota_{i-1})$ and the polarizations are unchanged.

The argument of \textit{constantterm} \cite{CT} starts with automorphic induction
(Section~\ref{sec:seed-exact}). Congruences change the supercuspidal
types at auxiliary places, and Proposition~\ref{prop:wt-conj} transports
weak tensors to $\sigma$-conjugate representations for
$\sigma\in\operatorname{Aut}(\C)$. The argument in
Sections~\ref{sec:kw-change}--\ref{sec:wt-end}
constructs a path at fixed weights and uses a common
auxiliary induction across one congruence at a time.
It does not rely on (AL) or the class~(c) argument in
this subsection. Theorem~\ref{th:wt-assembly} by itself
does not give the full local assertions of (WT).

For the specified
families these are supplied separately by
Corollary~\ref{cor:first-hook} and Lemma~\ref{lem:product-marking}
conditional on weak existence. The Galois-theoretic hypotheses of
Theorem~\ref{th:wt-assembly} still use full local--global
compatibility. A version of (AL) whose hypotheses used only unramified compatibility, the
compatibility of Theorem~\ref{th:ps-compat}, and ordinary compatibility at
$l$ would remove the dependence of (AL) on full local--global
compatibility. Galois representations with the properties
\cite[Thm.~2.1.1(1),(3)]{BLGGT} and the needed properties at $l$ would still
be required. We do not know of a published version of this kind.

\section{Patching and unipotent inertia}\label{sec:grp10}

\sectionopening{In this section, we state a patching criterion with local conditions and obtain unipotent inertia by changing the character.}

\subsection{A patching criterion with local conditions}\label{sec:patch-crit}

\sectionopening{In this subsection, we prove the patching criterion
of Theorem~\ref{th:pc-ihara}. Lemma~\ref{lem:pc-supp} relates the
depth of a module to the irreducible components of its support.}

Taylor's Ihara-avoidance argument~\cite[\S2, \S4]{Tay08}
gives a nilpotent kernel for $R\twoheadrightarrow\mathbb T$.
When $\mathbb T$ is reduced this yields
$R^{\mathrm{red}}\simeq\mathbb T$, which suffices since every
map from $R$ to a field kills nilpotents. Hypotheses
(P1)--(P5) below give all the required properties of the automorphic modules.
The formulation, whose idea is due to \textit{constantterm} \cite{CT}, separates the
commutative algebra from the construction of patched modules. The local--global
compatibility used to build those modules is discussed after
Theorem~\ref{th:pc-ihara}. The
results of this subsection are proved in full (class~(a)).
For the construction from automorphic forms see
\cite[proof of Thm.~4.1, pp.~212--221]{Tay08}. We will return
to the required data in Sections~\ref{sec:tw-local}--\ref{sec:tw-presentation}.

Throughout, $\mathcal O$ is the ring of integers of a finite extension of
$\Q_l$, with uniformizer $\varpi$, maximal ideal $\lambda=(\varpi)$ and
residue field $k$. A finitely generated module $M$ over a Noetherian ring $A$
is \emph{nearly faithful} if $\operatorname{Ann}_A(M)$ is nilpotent,
equivalently if every minimal prime of $A$ lies in $\operatorname{Supp}M$,
equivalently if $\operatorname{Supp}M=\operatorname{Spec}A$
\cite[p.~187]{Tay08}. (The equivalences hold because
$\operatorname{Supp}M=V(\operatorname{Ann}_AM)$ for finitely generated $M$,
and the nilradical is the intersection of the minimal primes.)

\begin{lemma}[{\cite[Lemma~2.2]{Tay08}}]\label{lem:pc-nf}
Let $A$ be a Noetherian local ring and $M$ a finitely generated $A$-module.
\begin{enumerate}
\item If $M$ is nearly faithful over $A$ and $I\subset A$ is an ideal, then
$M/IM$ is nearly faithful over $A/I$. If moreover $J\supseteq I$ is an ideal
such that the action of $A$ on $M/IM$ factors through $A/J$, then
$J\subseteq\sqrt I$.

\item Suppose that $A$ is a local $\mathcal O$-algebra with
$\varpi\in\mathfrak m_A$ such that
$\operatorname{ht}(\mathfrak p/P)+\dim A/\mathfrak p=\dim A/P$ for every
minimal prime $P$ and every prime $\mathfrak p\supseteq P$ (Taylor deduces
this from catenarity), that all
irreducible components of $\operatorname{Spec}A$ have the same dimension,
that every minimal prime of $A$ has residue characteristic zero (that is,
does not contain $\varpi$), and that every prime of $A$ minimal over
$\lambda A$ contains a unique minimal prime of $A$. If $M$ is
$\mathcal O$-torsion free and $M/\lambda M$ is nearly faithful over
$A/\lambda A$, then $M$ is nearly faithful over $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $\mathfrak p\supset I$ be prime. Then $M_{\mathfrak p}\neq0$, and
$(M/IM)_{\mathfrak p}=M_{\mathfrak p}/I M_{\mathfrak p}\neq0$ by Nakayama's
lemma, since $I A_{\mathfrak p}\subset\mathfrak pA_{\mathfrak p}$. For the
second assertion, $J\subseteq\operatorname{Ann}_A(M/IM)$, and every prime
$\mathfrak p\supseteq I$ lies in $\operatorname{Supp}(M/IM)
=V(\operatorname{Ann}_A(M/IM))$, so $J\subseteq\mathfrak p$; hence
$J\subseteq\sqrt I$.

(2) Let $P$ be a minimal prime of $A$; we show $M_P\neq0$. As
$\varpi\notin P$, choose a prime $\mathfrak p$ minimal over $P+\lambda A$.
By Krull's principal ideal theorem in the domain $A/P$, where
$\varpi\neq0$, $\operatorname{ht}(\mathfrak p/P)=1$, so
$\dim A/\mathfrak p=\dim A/P-1$ by the dimension hypothesis. If
$\mathfrak q\subsetneq\mathfrak p$ is any prime, then
$\dim A/\mathfrak q\ge\dim A/\mathfrak p+1=\dim A/P=\dim A$, so $\mathfrak q$
is a minimal prime of $A$ (all components having dimension $\dim A$), and in
particular $\varpi\notin\mathfrak q$.

Hence $\mathfrak p$ is minimal over
$\lambda A$, and by hypothesis the only prime properly contained in
$\mathfrak p$ is $P$. Thus $A_{\mathfrak p}$ has exactly two primes,
$\mathfrak pA_{\mathfrak p}$ and $PA_{\mathfrak p}$. Since $M/\lambda M$ is
nearly faithful, $(M/\lambda M)_{\mathfrak p}\neq0$, so $M_{\mathfrak p}\neq0$
and $\sqrt{\operatorname{Ann}(M_{\mathfrak p})}$ is $\mathfrak pA_{\mathfrak p}$
or $PA_{\mathfrak p}$. Multiplication by $\varpi^r$ is injective on $M$, hence
on $M_{\mathfrak p}$, and $M_{\mathfrak p}\ne 0$, so
$\varpi\notin\sqrt{\operatorname{Ann}(M_{\mathfrak p})}$. Since
$\varpi\in\mathfrak p$, the radical is $PA_{\mathfrak p}$. Therefore
$M_P=(M_{\mathfrak p})_{PA_{\mathfrak p}}\neq0$.
\end{proof}

\begin{lemma}[{\cite[Lemma~2.3]{Tay08}}]\label{lem:pc-supp}
Let $A$ be a Noetherian local ring and $M$ a finitely generated $A$-module
with $\operatorname{depth}_AM\ge\dim A$. Then $\operatorname{Supp}M$ is a union
of irreducible components of $\operatorname{Spec}A$. In particular, if
$M\neq0$ and
$\operatorname{Spec}A$ is irreducible, then $M$ is nearly faithful.
\end{lemma}

\begin{proof}
We give a direct proof. If $\mathfrak p$ is
minimal in the support then $M_{\mathfrak p}$
is a nonzero finite-length module, since the
radical of its annihilator is the maximal ideal.
A nonzero socle element gives an element of $M$
with annihilator $\mathfrak p$. Indeed take a
numerator and multiply by denominators outside
$\mathfrak p$ killing the products by a finite
set of generators of $\mathfrak p$. The element
is still nonzero after localization, so nothing
outside $\mathfrak p$ kills it.

More generally let $\mathfrak p$ be the annihilator
of a nonzero element of $M$, let $x$ in the maximal
ideal be $M$-regular and take $\mathfrak q$
minimal over $\mathfrak p+(x)$. It strictly
contains $\mathfrak p$. Localize at $\mathfrak q$.
The chosen element $v$ survives. Divide it by the
largest possible power of $x$ in $M_{\mathfrak q}$.
Such a power exists since the intersection of all
$x^jM_{\mathfrak q}$ is finitely generated and
equals its multiple by $x$ by injectivity, hence
is zero by Nakayama.

The result still has
annihilator $\mathfrak p A_{\mathfrak q}$.
Its nonzero image modulo $x$ generates a
finite-length module since it is killed by
$\mathfrak p+(x)$ locally. Taking a socle
element and clearing denominators as above shows
that $\mathfrak q$ is the annihilator of a
nonzero element of $M/xM$.

Starting at any minimal prime of the support and
iterating along a regular sequence of length
$\dim A$ gives a strict chain of that length.
The starting prime must therefore be minimal in
$A$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:pc-depth}
Let $S_\infty=\mathcal O[[y_1,\dots,y_r]]$, let $S_\infty\to A$ be a local
homomorphism to a Noetherian local ring, and let $M$ be a finitely generated
$A$-module that is free of positive rank over $S_\infty$. Then
$\operatorname{depth}_AM\ge r+1$, and $M$ is $\mathcal O$-torsion free.
\end{lemma}

\begin{proof}
Write $M\cong S_\infty^{\oplus m}$ with $m\ge1$, and put $x_0=\varpi$,
$x_i=y_i$ for $1\le i\le r$; their images lie in $\mathfrak m_A$. For each
$i$, multiplication by $x_i$ is injective on
$M/(x_0,\dots,x_{i-1})M\cong\bigl(S_\infty/(x_0,\dots,x_{i-1})\bigr)^{\oplus m}$,
because $S_\infty/(x_0,\dots,x_{i-1})$ is a power series ring over $\mathcal O$
or $k$ in which $x_i$ is a variable or $\varpi$. Also
$M/(x_0,\dots,x_r)M\cong k^{m}\neq0$. Thus $x_0,\dots,x_r$ is an $M$-regular
sequence in $\mathfrak m_A$ of length $r+1$. Torsion freeness is the case
$i=0$.
\end{proof}

\proofstep{Patched data}
Fix $r\ge0$ and $S_\infty=\mathcal O[[y_1,\dots,y_r]]$, with augmentation
ideal $\mathfrak a=(y_1,\dots,y_r)$. A \emph{patched pair} consists of:
\begin{itemize}
\item[(P1)] complete Noetherian local $\mathcal O$-algebras $A^{(1)}$ and
$A^{(\chi)}$ with residue field $k$, local $\mathcal O$-algebra maps
$S_\infty\to A^{(1)}$, $S_\infty\to A^{(\chi)}$, and an isomorphism
$\theta:A^{(1)}/\lambda\xrightarrow{\sim}A^{(\chi)}/\lambda$ compatible with
the maps from $S_\infty$;
\item[(P2)] finitely generated modules $M^{(1)}$ over $A^{(1)}$ and $M^{(\chi)}$
over $A^{(\chi)}$, each finite free of positive rank over $S_\infty$, and an
isomorphism $M^{(1)}/\lambda\cong M^{(\chi)}/\lambda$ that is
$\theta$-semilinear;
\end{itemize}
such that:
\begin{itemize}

\item[(P3)] $\operatorname{Spec}A^{(\chi)}$ is irreducible and
$\dim A^{(\chi)}\le r+1$;
\item[(P4)] $A^{(1)}$ satisfies the dimension hypothesis of
Lemma~\ref{lem:pc-nf}(2), all irreducible components of
$\operatorname{Spec}A^{(1)}$ have the same dimension, every minimal prime of
$A^{(1)}$ has residue characteristic zero, and every prime minimal over
$\lambda A^{(1)}$ contains a unique minimal prime of $A^{(1)}$.
\end{itemize}
A patched pair is \emph{attached} to a surjection
$R\twoheadrightarrow\mathbb T$ of complete Noetherian local
$\mathcal O$-algebras and a finite faithful $\mathbb T$-module $H$ if:
\begin{itemize}
\item[(P5)] there is a surjection $A^{(1)}\twoheadrightarrow R$ whose kernel
contains $\mathfrak aA^{(1)}$, and an isomorphism
$M^{(1)}/\mathfrak aM^{(1)}\cong H$ that is linear for
$A^{(1)}\to R\to\mathbb T$.
\end{itemize}

\begin{theorem}[Abstract Ihara comparison]\label{th:pc-ihara}
Let $(A^{(1)},A^{(\chi)},M^{(1)},M^{(\chi)})$ be a patched pair.
\begin{enumerate}
\item $\dim A^{(\chi)}=r+1$ and $M^{(\chi)}$ is nearly faithful over $A^{(\chi)}$.
\item $M^{(1)}$ is nearly faithful over $A^{(1)}$.
\item If the pair is attached to $R\twoheadrightarrow\mathbb T$ and $H$ as in
(P5), then $\ker(R\to\mathbb T)$ is nilpotent. If moreover $\mathbb T$ is
reduced, then $R^{\mathrm{red}}\xrightarrow{\sim}\mathbb T$; in particular
every $\mathcal O$-algebra homomorphism $R\to\overline{\Q}_l$ factors through
$\mathbb T$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Put $B=A^{(\chi)}/\operatorname{Ann}M^{(\chi)}$.
By freeness of positive rank we have inclusions
\[
 S_\infty\ \subseteq\ B\ \subseteq\
           \operatorname{End}_{S_\infty}M^{(\chi)}.
\]
Thus $B$ is finite over $S_\infty$ by Noetherianity
and its dimension is $r+1$. For the lower bound
lift the chain of primes
$(0)\subsetneq(\varpi)\subsetneq\cdots
\subsetneq(\varpi,y_1,\ldots,y_r)$.
Indeed in a finite injective extension one can
lift any prime by localizing there and taking a
maximal ideal above the maximal ideal of the base,
whose extension is proper by Nakayama.

Apply this
successively after quotienting by the two primes
already chosen. The upper bound is (P3). Thus
$\dim A^{(\chi)}=r+1$. The support is closed of
this full dimension in an irreducible spectrum of
finite dimension. A proper closed subset would have
strictly smaller dimension by adjoining the generic
point at the beginning of each chain. This proves (1).

(2) By Lemma~\ref{lem:pc-nf}(1), $M^{(\chi)}/\lambda$ is nearly faithful over
$A^{(\chi)}/\lambda$. Transporting along $\theta$ and the isomorphism of (P2),
$M^{(1)}/\lambda$ is nearly faithful over $A^{(1)}/\lambda$. By
Lemma~\ref{lem:pc-depth}, $M^{(1)}$ is $\mathcal O$-torsion free. Now
Lemma~\ref{lem:pc-nf}(2), with (P4), shows that $M^{(1)}$ is nearly faithful
over $A^{(1)}$.

(3) Let $J=\ker(A^{(1)}\to\mathbb T)$, which contains $I=\mathfrak aA^{(1)}$
by (P5). By (P5) the action of $A^{(1)}$ on $M^{(1)}/IM^{(1)}\cong H$ factors
through $A^{(1)}/J\cong\mathbb T$. By Lemma~\ref{lem:pc-nf}(1), applied to
the nearly faithful $A^{(1)}$-module $M^{(1)}$, we get $J\subseteq\sqrt I$.
As $I\subseteq\ker(A^{(1)}\to R)$, the image of $J$ in $R$, which is
$\ker(R\to\mathbb T)$, consists of nilpotent elements; being finitely
generated, it is nilpotent.
If $\mathbb T$ is reduced, the kernel is the nilradical of $R$. The last
assertion holds because $\overline{\Q}_l$ is reduced.
\end{proof}

\proofstep{Scope of the patching criterion}
Hypotheses (P1)--(P5) say nothing about the Galois representations
attached to automorphic forms. Local--global compatibility is used when one builds,
from spaces of automorphic forms, modules over \emph{specific} deformation
rings. We record what this requires in the settings of \cite{Tay08} and
\cite{Tho12}. This is a description of those papers, not a result of this
one.

The local rings come first. In \cite[proof of Thm.~4.1]{Tay08} the rings
$A^{(\chi)}$ and $A^{(1)}$ are completed tensor products of local lifting
rings, with power series variables adjoined. At the auxiliary places $v\in R$
one assumes $l>n$, $q_v\equiv1\pmod l$, trivial residual restriction
and characters reducing to $1$ \cite[\S3, pp.~195--196]{Tay08}.
The inertia characters are the inverse level characters transported
by local reciprocity. In the two problems
the local factors are $R^{\mathrm{loc}}_v/I_v^{(\theta_{v,1},\dots,\theta_{v,n})}$,
where $\theta_{v,i}=\chi_{v,i}^{-1}\circ\operatorname{Art}^{-1}$
on inertia for the pairwise distinct level characters $\chi_{v,i}$,
and
$R^{\mathrm{loc}}_v/I_v^{(1,\dots,1)}$. The local facts behind (P1), (P3)
and (P4) are \cite[Prop.~3.1, p.~196]{Tay08}, including part~(4) on the
Steinberg quotient, together with the local conditions at $l$ and at the
discrete series places from \cite[\S2.4]{CHTx} (see \cite[p.~218]{Tay08}).
These are statements about Galois deformation rings and use no automorphic
theorem.

To make the Hecke module $H$ a module over the universal ring $R$ of the
deformation problem, \cite[p.~211]{Tay08} uses \cite[Prop.~3.4.4]{CHTx},
which rests on Harris--Taylor. The Galois representations attached to the
forms that occur must satisfy the following:
\begin{itemize}
\item[(i)] unramified compatibility at split places outside the ramification
set, unramifiedness at inert places of hyperspecial level, and the
polarization $r^c\cong r^\vee(1-n)$ (cf.\ \cite[Thm.~6.5(i)--(iii)]{Tho12}),
which is needed for the $\mathcal G_n$-valued extension;
\item[(ii)] at $v\in R$ with the prescribed twisted Iwahori invariants and pairwise distinct characters $\chi_{v,j}$ on units: for
$\sigma\in I_{F_v}$, the characteristic polynomial of $r(\sigma)$ is
$\prod_j(X-\chi_{v,j}^{-1}(\operatorname{Art}^{-1}\sigma))$
\cite[Thm.~6.5(iv)]{Tho12};

\item[(iii)] at $v\in R$ with $\chi_v=1$ and nonzero Iwahori
invariants, inertia acts unipotently;
\item[(iv)] in Taylor's case of a one-dimensional distinguished
block at the Taylor--Wiles places $Q$, the local factor of
$U_0(Q)$ is the parahoric of type $(n-1,1)$. The local factor of
$U_1(Q)$ is the kernel of the map to the diamond group on the last
block. At level $U_1(Q)$ one uses
\begin{itemize}
\item a Weil-group statement \cite[Prop.~3.4.4(8)]{CHTx};
\item the relation of the Frobenius characteristic polynomial to a Hecke
operator, through $P_v(V_\varpi)=0$ on the localized space and
$V_\varpi=A_v$ on the projected space $H_1$ \cite[pp.~215--216]{Tay08}.
\end{itemize}
The inertial characters there are $(\psi,1,\dots,1)$, which are \emph{not}
pairwise distinct for $n\ge3$, and the action of Frobenius is used;
\item[(v)] in Taylor's setting, at the discrete series places $S(B)$: the
Steinberg condition (which involves the Frobenius characteristic polynomial)
and the $\tilde r_v$-discrete series condition.

These rely on Harris--Taylor,
whose construction needs such a place \cite[Prop.~5.1]{Tay08};
\item[(vi)] at split places above $l$ with unramified component, crystallinity and the Hodge--Tate weights
\cite[Thm.~6.5(v)]{Tho12}, together with $l$ large relative to the weights,
for the Fontaine--Laffaille condition.
\end{itemize}
Only at the places $v\in R$ is the compatibility used purely inertial,
with no Frobenius or monodromy condition. Thorne's setting dispenses with
$S(B)$ and obtains the Galois representations from Guerberoff's results
\cite[Thm.~6.5]{Tho12}. For (ii) and (iii) it suffices to use
the restriction to inertia of the semisimplified local
compatibility in \cite[Thm.~6.5(i), (iv)]{Tho12}. The
characteristic polynomial of each inertia element is unchanged
by semisimplification.

For the two-place family considered below, the following parts of
these requirements can be separated from full local compatibility.
\begin{itemize}
\item Proposition~\ref{prop:definite-pair} supplies cuspidal transfer
in both directions with exact matching at split places.
\item Item~(ii) follows for the indicated tame characters by
Proposition~\ref{prop:pc-table} and Theorem~\ref{th:ps-compat}.
The right translation convention and the inverse in the coefficient
convention are specified in Section~\ref{sec:pc-types}.
\item For item~(iii), Theorem~\ref{th:sph-to-par} deduces unipotence
and the sharper parahoric inequalities from spherical comparisons
with multiplicities.

Proposition~\ref{prop:sch-sph} gives a geometric
source in a specified family of CM fields.
\item For item~(i), Theorem~\ref{th:marked-irr} and
Corollary~\ref{cor:marked-tensor} remove multiplicities and prove
polarization under special marked-place hypotheses. Unramifiedness
also at inert spherical places is available under the comparison in
Proposition~\ref{prop:sch-sph}.
\end{itemize}
Theorem~\ref{th:first-lines} and Corollary~\ref{cor:first-tame}
also give the Weil characteristic polynomials in item~(iv)
with the geometric theorems, including supports with repeated
inertial characters. These results do not give every deformation
condition for all forms of the original patching problem.

Theorem~\ref{th:tw-order} supplies the auxiliary operators in
item~(iv) for the marked definite spaces.
Sections~\ref{sec:tw-patch}--\ref{sec:tw-fl} construct the
patched modules for the specified residual systems and
local hypotheses, using marked supercuspidal classes.
Section~\ref{sec:ht-marked} supplies the comparison
at split coefficient primes with spherical level.
The two-place assumption and the type requirements must
hold for the relevant systems.

\subsection{Unipotent inertia at Iwahori level by change of character}\label{sec:pc-cong}

\sectionopening{In this subsection, we vary the characters of the
Iwahori subgroup and prove the unipotence assertion of
Theorem~\ref{th:pc-unip} by specialization.}

Item~(iii) of \S\ref{sec:patch-crit} asks that inertia act unipotently on
the Galois representations attached to forms with Iwahori fixed vectors at an
auxiliary place. This subsection proves a version of (iii) under explicit
hypotheses (C1)--(C5), whose content is described after
Theorem~\ref{th:pc-unip}. The idea is due to \textit{constantterm} \cite{CT}:
\begin{itemize}
\item deform the Iwahori level to a family of levels on which the Iwahori
subgroup acts through characters of $l$-power order;

\item at characters in general position, use the inertial compatibility of
item~(ii);
\item interpolate in the group ring.
\end{itemize}
We first isolate the argument for characteristic polynomials.
Section~\ref{sec:ranktrace} proves the finer bounds on Jordan types
under a hypothesis on actual eigenspaces. The subsequent construction
keeps track of the global hypotheses used to realize these families.

Fix an integer $K\ge1$, let $\Lambda=\mathcal O[\Z/l^K]$, and let $\gamma$
be the image of $1\in\Z/l^K$. Every $\mathcal O$-algebra homomorphism
$\Lambda\to\overline{\Q}_l$ is $\gamma\mapsto\zeta$ for a unique $\zeta$
with $\zeta^{l^K}=1$; we write it $d\mapsto d(\zeta)$. Put
$N=\sum_{i=0}^{l^K-1}\gamma^i\in\Lambda$, and let
$\operatorname{aug}:\Lambda\to\mathcal O$ be $d\mapsto d(1)$.

\begin{lemma}\label{lem:pc-div}
If $d\in\Lambda$ satisfies $d(\zeta)=0$ for every $\zeta\neq1$ with
$\zeta^{l^K}=1$, then $d\in N\Lambda$. In particular
$\operatorname{aug}(d)\in l^K\mathcal O$.
\end{lemma}

\begin{proof}
Identify $\Lambda=\mathcal O[T]/(T^{l^K}-1)$ with $\gamma=T$, and represent
$d$ by a polynomial $\tilde d\in\mathcal O[T]$. The polynomial
$g=1+T+\dots+T^{l^K-1}$ is monic, so $\tilde d=qg+\rho$ with
$q,\rho\in\mathcal O[T]$ and $\deg\rho<l^K-1$. The roots of $g$ are the
$l^K-1$ distinct $\zeta\neq1$ with $\zeta^{l^K}=1$, at which $\tilde d$ and
$g$ vanish. Hence $\rho$ has $l^K-1$ distinct roots, so $\rho=0$. Thus
$d=q(\gamma)N$, and $\operatorname{aug}(d)=q(1)\,l^K$.
\end{proof}

\begin{proposition}\label{prop:pc-cong}
Let $H$ be a finitely generated free $\Lambda$-module, and let
$\mathbb T\subset\operatorname{End}_\Lambda(H)$ be a commutative
$\mathcal O$-subalgebra containing the image of $\Lambda$, such that $\mathbb T$
acts semisimply on $H\otimes_{\mathcal O}\overline{\Q}_l$. Let
$a\in\Z$ and $t_1,\dots,t_n\in\mathbb T$, and for an $\mathcal O$-algebra homomorphism
$x:\mathbb T\to\overline{\Q}_l$ put
$P_x(X)=X^n-x(t_1)X^{n-1}+\dots+(-1)^nx(t_n)$. Suppose that
\[
P_x(X)=\prod_{j=0}^{n-1}\bigl(X-x(\gamma)^{-ja}\bigr)\qquad
\text{whenever }x(\gamma)\neq1.
\]
Then for every $x$ with $x(\gamma)=1$, each coefficient of $P_x(X)-(X-1)^n$
lies in $l^K\overline{\Z}_l$, where $\overline{\Z}_l$ is the integral closure of
$\Z_l$ in $\overline{\Q}_l$.
\end{proposition}

\begin{proof}
For $1\le k\le n$ let $E_k\in\Lambda$ be the $k$-th elementary symmetric
polynomial evaluated at $(1,\gamma^{-a},\dots,\gamma^{-(n-1)a})$, and put
$D_k=t_k-E_k\in\mathbb T$. Then $x(E_k)$ is the $k$-th elementary symmetric
function of $(1,x(\gamma)^{-a},\dots,x(\gamma)^{-(n-1)a})$, so the hypothesis
says $x(D_k)=0$ whenever $x(\gamma)\neq1$, while $x(E_k)=\binom nk$ when
$x(\gamma)=1$. It therefore suffices to show that $x(D_k)\in
l^K\overline{\Z}_l$ when $x(\gamma)=1$.

Choose a $\Lambda$-basis of $H\cong\Lambda^m$, and let $(d_{ab})\in M_m(\Lambda)$
be the matrix of the $\Lambda$-linear map $D_k$. Evaluation at the $l^K$ roots
of unity gives $\Lambda\otimes_{\mathcal O}\overline{\Q}_l\cong
\prod_\zeta\overline{\Q}_l$, hence
$H\otimes_{\mathcal O}\overline{\Q}_l=\bigoplus_\zeta H_\zeta$, where
$H_\zeta=\{h:\gamma h=\zeta h\}\cong\overline{\Q}_l^m$. On $H_\zeta$ the
operator $D_k$ acts by the matrix $(d_{ab}(\zeta))$. Each $H_\zeta$ is
$\mathbb T$-stable, and $\mathbb T$ acts on it semisimply, so $H_\zeta$ is a
sum of simultaneous eigenspaces. On each of these $\mathbb T$ acts through a
homomorphism $x$ with $x(\gamma)=\zeta$.

For $\zeta\neq1$ it follows that
$D_k$ acts on $H_\zeta$ with all eigenvalues $x(D_k)=0$, and semisimply, so
$D_k|_{H_\zeta}=0$, that is, $d_{ab}(\zeta)=0$ for all $a,b$. By
Lemma~\ref{lem:pc-div}, $\operatorname{aug}(d_{ab})\in l^K\mathcal O$ for all
$a,b$. On $H_1$ the operator $D_k$ acts by $(\operatorname{aug}(d_{ab}))
\in l^KM_m(\mathcal O)$. Every homomorphism $x$ with $x(\gamma)=1$ occurs as
an eigencharacter of $\mathbb T$ on $H_1$. Indeed, $\mathbb T$ is
$\mathcal O$-torsion free, so $\mathbb T\otimes_{\mathcal O}\overline{\Q}_l$ acts
faithfully and semisimply on $H\otimes_{\mathcal O}\overline{\Q}_l$, which is therefore
the direct sum of the eigenspaces of the characters of
$\mathbb T\otimes_{\mathcal O}\overline{\Q}_l$.

If the eigenspace of $x$ were zero, the
idempotent of $\mathbb T\otimes_{\mathcal O}\overline{\Q}_l$ attached to $x$ would act by
zero, contradicting faithfulness. Eigenvectors for $x$ lie in $H_1$ because
$x(\gamma)=1$. So $x(D_k)$ is an eigenvalue of a matrix in
$l^KM_m(\mathcal O)$, hence lies in $l^K\overline{\Z}_l$, being $l^K$ times an
eigenvalue of a matrix in $M_m(\mathcal O)$, which is integral over
$\mathcal O$.
\end{proof}

\begin{lemma}\label{lem:pc-trace}
Let $\mathbb T$ be a finite flat reduced $\mathcal O$-algebra, $F'$ a number
field, and $\Sigma$ a finite set of places of $F'$. For each $\mathcal O$-algebra
homomorphism $x:\mathbb T\to\overline{\Q}_l$ let
$r_x:G_{F'}\to\GL_n(\overline{\Q}_l)$ be a continuous representation unramified
outside $\Sigma$. Suppose that for each finite place $u\notin\Sigma$ there is
$T_u\in\mathbb T$ with $x(T_u)=\operatorname{tr}r_x(\operatorname{Frob}_u)$
for all $x$. Then for every $g\in G_{F'}$ there is a unique
$\tau(g)\in\mathbb T$ with $x(\tau(g))=\operatorname{tr}r_x(g)$ for all
$x$. If $l>n$ and $c_k(g)$ denotes the $k$-th coefficient of the
characteristic polynomial of $r_x(g)$ up to sign, then likewise
$c_k(g)$ is given by an element of $\mathbb T$.
\end{lemma}

\begin{proof}
There are finitely many $x$, and all take values in a finite extension
$E$ of $\Q_l$. As $\mathbb T$ is flat over $\mathcal O$, it embeds in
$\mathbb T\otimes_{\Z_l}\Q_l$, a finite reduced $\Q_l$-algebra, hence a product of
fields; so $\iota=(x)_x:\mathbb T\to\prod_xE$ is injective. Its image is a
finitely generated $\mathcal O$-submodule of the finite-dimensional
$\Q_l$-space $\prod_xE$, hence closed. The map
$g\mapsto(\operatorname{tr}r_x(g))_x\in\prod_x\overline{\Q}_l$ is continuous
and conjugation invariant, and it takes $\operatorname{Frob}_u$, for
$u\notin\Sigma$, into $\iota(\mathbb T)$.

By the Chebotarev density theorem \cite[Ch.~VIII, Thm.~7.4,
p.~259]{CFT}, the union of the Frobenius conjugacy classes at
finite places $u\notin\Sigma$ is dense in the Galois group of the
maximal extension of $F'$ unramified outside $\Sigma$, through
which all $r_x$ factor. Hence the whole image lies in
$\iota(\mathbb T)$. Uniqueness follows from injectivity. For the second
assertion, Newton's identities express $c_k(g)$ as a polynomial with
coefficients in $\Z[1/n!]$ in $\operatorname{tr}r_x(g^i)$, $1\le i\le k$,
and $n!\in\mathcal O^\times$ when $l>n$.
\end{proof}

\proofstep{Hypotheses}
Let $F$ be a CM field, $v\nmid l$ a finite place of $F$, and
$r:G_F\to\GL_n(\overline{\Q}_l)$ continuous. Fix $\sigma\in
I_{F_v}$. Consider the following hypotheses, for every $K\ge1$:
\begin{itemize}
\item[(C1)] There are a finite extension $F'/F$ and a place $w\mid v$ of $F'$
with $F'_w/F_v$ unramified and $l^K\mid q_w-1$. (Then
$I_{F'_w}=I_{F_v}$, so $\sigma\in I_{F'_w}$.)
\item[(C2)] There are $H$, $\mathbb T$ as in Proposition~\ref{prop:pc-cong}
for $\Lambda=\mathcal O[\Z/l^K]$, with $\mathbb T$ finite flat and reduced
over $\mathcal O$.

\item[(C3)] There are a finite set $\Sigma$ of places of $F'$,
continuous representations $r_x:G_{F'}\to\GL_n(\overline{\Q}_l)$ for all
$x:\mathbb T\to\overline{\Q}_l$, unramified outside $\Sigma$, and elements
$T_u\in\mathbb T$ for finite $u\notin\Sigma$ with
$x(T_u)=\operatorname{tr}r_x(\operatorname{Frob}_u)$.
\item[(C4)] For some $a\in\Z$ depending on $K,\sigma$ and every $x$
with $x(\gamma)\neq1$, the characteristic polynomial
of $r_x(\sigma)$ is $\prod_{j=0}^{n-1}(X-x(\gamma)^{-ja})$.
\item[(C5)] There is $x_0$ with $x_0(\gamma)=1$ and
$r_{x_0}\cong r|_{G_{F'}}$.
\end{itemize}

\begin{theorem}\label{th:pc-unip}
Assume $l>n$. If (C1)--(C5) hold for every $K\ge1$, then $r(\sigma)$ has characteristic
polynomial $(X-1)^n$. If (C1)--(C5) hold for every $\sigma\in I_{F_v}$, or
for one $\sigma$ whose image generates a dense subgroup of $r(I_{F_v})$, then
$r|_{I_{F_v}}$ is unipotent, that is, $r(g)$ is unipotent for every
$g\in I_{F_v}$.
\end{theorem}

\begin{proof}
Fix $K$, and take the data of (C1)--(C5). By (C2), (C3) and
Lemma~\ref{lem:pc-trace} there are $t_1,\dots,t_n\in\mathbb T$ with
$x(t_k)=c_k(\sigma)$ for all $x$, so $P_x$ is the characteristic polynomial
of $r_x(\sigma)$. By (C4) the hypothesis of Proposition~\ref{prop:pc-cong}
holds. By (C5) and the proposition, the coefficients of
$\det(X-r(\sigma))-(X-1)^n$ lie in $l^K\overline{\Z}_l$. These coefficients
are independent of $K$, so they vanish. For the second assertion,
$r(\sigma)$ is unipotent, hence so is every $r(\sigma)^a$ ($a\in\Z$),
and the unipotent matrices form a closed set containing
$\overline{\langle r(\sigma)\rangle}$.
\end{proof}

\proofstep{Remarks on (C1)--(C5)}
\begin{itemize}
\item \emph{When one $\sigma$ suffices.} If the reduction of $r$ is trivial
on $G_{F_v}$, as at the auxiliary places of \cite[p.~211]{Tay08}, then
$r(I_{F_v})$ lies in a pro-$l$ group, wild inertia maps trivially, and
$r|_{I_{F_v}}$ factors through the maximal pro-$l$ quotient $\Z_l(1)$ of
tame inertia. So one $\sigma$ mapping to a generator of $\Z_l(1)$ suffices.
\item \emph{Tame characters.} At Iwahori level use the weights
$0,\ldots,n-1$ on diagonal units for (C4), taking $a$ to be the
image of the reciprocity unit in the chosen cyclic quotient of the
residue units.

Section~\ref{sec:pc-types} gives the details with
weights $1,\ldots,s$ for a general parahoric. Shifting all the
weights by one has no effect on the augmentation argument.
\item \emph{The tower.} Corollaries~\ref{cor:C1-cm} and~\ref{cor:pc-up}
provide (C1) and preservation of local fixed vectors in the indicated
CM family. The use of a prescribed spherical place in the derivation
of (C4) requires the stronger compatibility explained after
Corollary~\ref{cor:C1-cm}.

\item \emph{An alternative proof of (iii).} Suppose the representation
is a subquotient of the cohomology at Iwahori level of a compact
Shimura variety of Harris--Taylor type, with coefficient prime $l$
different from the residue characteristic and no ramified twist.
For the strictly semistable model in \cite[Prop.~3.4]{TY}, the
weight spectral sequence of \cite[Prop.~3.5]{TY} has trivial
inertia on every term of the first page. Thus inertia acts trivially
on the graded pieces of the abutment, hence unipotently on the
representation. This proof does not use the identification of the
monodromy with the local Langlands correspondence. For the
semistable calculation see Sections~\ref{sec:point-iwahori}
and~\ref{sec:point-full} below.
\end{itemize}

\subsection{Interpolating ranks using traces of products}
\label{sec:ranktrace}

\sectionopening{In this subsection, we interpolate the ranks of powers
of monodromy by using traces of products. Theorem~\ref{th:par-interpolation}
refines the unipotence assertion of Theorem~\ref{th:pc-unip}.}

Characteristic polynomials on inertia are insufficient for a parahoric
bound. Even the identity matrix and a single unipotent Jordan block have
the same traces of all powers. We will use traces on the \emph{global}
group to test ranks of operators on inertia. Write $\mathcal L=\overline
{\Q}_l$, with $|l|_l=l^{-1}$, and
\[
 e_j(D)=[T^j]\det(1+TD).
\]

\begin{lemma}\label{lem:matrix-separation}
Let $r$ be a semisimple representation of a group $G$ on a finite
dimensional $\mathcal L$-space $V$. Put $A=\operatorname{span}_{\mathcal L}
r(G)$. For $D\in A$ and $0\le d<\dim V$ one has
\[
 \operatorname{rank}D\le d
 \quad\Longleftrightarrow\quad
 e_{d+1}(CD)=0\quad\text{for every }C\in A .
\]
\end{lemma}

\begin{proof}
The span $A$ is a unital algebra. Write
$V=\bigoplus_i V_i^{\oplus a_i}$ with $V_i$ pairwise inequivalent simple
$A$-modules. Its image is the entire product $\prod_i\operatorname{End}
(V_i)$ acting identically on repeated copies. Indeed, choose a basis
$(v_{ij})_j$ of each $V_i$. The image of $A\to\bigoplus_{i,j} V_i$,
$C\mapsto(Cv_{ij})_{i,j}$, is a submodule. If proper, it is killed by a
nonzero homomorphism to some $V_i$, since the target is a direct sum of
simple modules. Schur's lemma makes this homomorphism a scalar linear
combination of projections onto copies of $V_i$. Applying it to the image
of $1$ contradicts linear independence.

If the rank is at most $d$, every minor of size $d+1$ in $CD$ vanishes.
Conversely choose $C$ on each $V_i$ by inverting the restriction of
$D$ from a complement of its kernel onto its image, and extending by zero
on a complement of that image. Then $CD$ is a projection of rank
$h=\operatorname{rank}D$ on $V$. Thus $e_{d+1}(CD)=\binom h{d+1}$,
nonzero in characteristic zero if $h>d$.
\end{proof}

\begin{lemma}\label{lem:regular-product-field}
Let $r$ be a continuous representation of $G_F$ on $V$, and let
$A=\operatorname{span}_{\mathcal L} r(G_F)$. There is a finite Galois
extension $X/F$ such that for every finite $F'/F$ linearly disjoint
from $X$, one can choose $g_1,\ldots,g_h\in G_{F'}$ with $r(g_i)$ a
basis of $A$. For fixed $C\in A$ the coordinates in these bases are
bounded in absolute value independently of $F'$.
\end{lemma}

\begin{proof}
Take $h=\dim A$ image matrices forming a basis, and in a fixed coordinate
system on $\operatorname{End}(V)$ select a nonzero $h$-rowed minor of
their column matrix. By continuity its absolute value is unchanged
on replacing the corresponding elements of $G_F$ by sufficiently close
ones. We may take the neighborhoods to be cosets of a common open normal
subgroup $G_X$. Linear disjointness gives surjectivity
$G_{F'}\to\Gal(X/F)$, so we can make all replacements in $G_{F'}$.
The entries of $r$ are bounded by compactness. Cramer's rule for the
chosen minor gives the asserted uniform bound.
\end{proof}

\begin{theorem}[Parahoric rank inequalities]\label{th:par-interpolation}
Assume $r$ in \S\ref{sec:pc-cong} is semisimple as a representation
of $G_F$. Here $l$ is arbitrary and (C2) concerns only the module and algebra. Let $b_1,\ldots,b_s>0$ have sum $n$. For arbitrarily large
$K$ suppose (C1)--(C3) and (C5) hold with $F'$ disjoint from the
field $X$ of Lemma~\ref{lem:regular-product-field}. In (C3) it is enough to
have the trace elements for a set of Frobenius classes dense up to
conjugacy in the common unramified-outside-$\Sigma$ quotient. In
place of (C4), assume that for integers $t_j$ depending on $K,\sigma$
but independent of $x$,
\begin{equation}\label{eq:block-inertia}
 r_x(\sigma)\ \sim\ \bigoplus_{j=1}^s x(\gamma)^{t_j}1_{b_j}
 \qquad (x(\gamma)^{l^c}\ne1)
\end{equation}
for some fixed $c\ge0$.

Here $\sim$ means actual conjugacy and
$1_b$ is the $b$-dimensional identity. The displayed scalars need not
be distinct. Then for every $J\subseteq\{1,\ldots,s\}$,
\begin{equation}\label{eq:rank-from-traces}
 \operatorname{rank}\big((r(\sigma)-1)^{|J|}\big)
 \le n-\sum_{j\in J}b_j .
\end{equation}
In particular $r(\sigma)$ is unipotent, of type at least the decreasing
rearrangement of $b$ in the terminology of \S\ref{sec:unip-tensor}.
\end{theorem}

\begin{proof}
First let $t\in\mathbb T$ vanish at all $x$ with $x(\gamma)^{l^c}\ne1$,
where $K>c$. In the proof of Proposition~\ref{prop:pc-cong} replace $D_k$
by $t$ and the polynomial in Lemma~\ref{lem:pc-div} by
\[
 \frac{T^{l^K}-1}{T^{l^c}-1}.
\]
This monic polynomial has exactly the required simple roots. Every
matrix entry on the free module vanishes at those roots, by semisimplicity.
Division by the monic polynomial and evaluation at $1$ give
\begin{equation}\label{eq:par-div}
 x_0(t)\in l^{K-c}\overline{\Z}_l ,
\end{equation}
since the value at $1$ is $l^{K-c}$ and $x_0(t)$ occurs as an eigenvalue
on the augmentation space.

Fix a nonempty $J$, put $m=|J|$, $d=n-\sum_{j\in J}b_j$ and $p=d+1$.
Take $g_i$ as in Lemma~\ref{lem:regular-product-field}. In the group algebra
$\Lambda[G_{F'}]$ with commuting indeterminates $Z_i$, form
\[
 B=\sum_i Z_i[g_i],\qquad
 P=\prod_{j\in J}\big([\sigma]-\gamma^{t_j}[1]\big).
\]
Extend $\tau$ from Lemma~\ref{lem:pc-trace} by $\Lambda[Z_i]$-linearity
to this algebra, with values in $\mathbb T[Z_i]$. That lemma uses only
the indicated density. Then $\tau((BP)^a)$ specializes under $x$ to
the trace of $(B_x P_x)^a$, where
\[
 B_x=\sum_i Z_i r_x(g_i),\qquad
 P_x=\prod_{j\in J}\big(r_x(\sigma)-x(\gamma)^{t_j}\big).
\]
In particular $p!\,e_p(B_xP_x)$ comes by specialization from a polynomial
in $\mathbb T[Z_i]$. Indeed Newton's identity
$i e_i=\sum_{a=1}^i(-1)^{a-1}e_{i-a}\operatorname{tr}((B_xP_x)^a)$,
with $e_0=1$, gives $i!e_i$ integrally by induction.

Under \eqref{eq:block-inertia}, $P_x$ kills at least the indicated
$\sum_{j\in J}b_j$ dimensions. All $p$-rowed minors of $B_xP_x$ then
vanish identically as polynomials. Apply \eqref{eq:par-div} coefficient
by coefficient and use (C5). Every coefficient of
\[
 p!\,e_p\left(\left(\sum_i Z_i r(g_i)\right)(r(\sigma)-1)^m\right)
\]
has absolute value at most $l^{c-K}$. For any fixed $C\in A$ substitute
its coordinates in the chosen basis for the $Z_i$. If $M_C\ge1$ is
their uniform bound, homogeneity and the ultrametric inequality give
\[
 \left|p!\,e_p\big(C(r(\sigma)-1)^m\big)\right|_l
 \le M_C^p l^{c-K}.
\]
The left side is independent of $K$, so vanishes. Lemma~\ref{lem:matrix-separation}
now proves \eqref{eq:rank-from-traces}. The empty subset is immediate.
Taking all indices gives $(r(\sigma)-1)^s=0$. Taking the largest $m$
block sizes for each $m$ proves the type assertion.
\end{proof}

The proof only needs global semisimplicity at the distinguished system.
Replacing $r|_{I_{F_v}}$ by its semisimplification there would lose the
ranks in question. The factorials also show that the rank argument itself
needs no lower bound on $l$. For instance, if all the representations
are supplied with one common multiplicity $a>0$, apply the argument
in dimension $an$ to $r^{\oplus a}$ and block sizes $ab_j$, then divide
the ranks by $a$. Even the bound $l>an$ is unnecessary. A multiplicity
which varies with the eigensystem would require a separate justification
of the interpolation of the traces.

\subsection{The local representations selected by the character}
\label{sec:pc-types}

\sectionopening{In this subsection, we identify the local
representations with the prescribed compact character.
Proposition~\ref{prop:pc-table} describes the resulting possibilities
for inertia.}

Here is a local check of the geometric generic fibers required by
\eqref{eq:block-inertia}. Write $D$ for a nonarchimedean local field,
$k$ for its residue field of size $q$, $K_d=\GL_d(\mathcal O_D)$ and
$I_d^+$ for the inverse image of the upper unitriangular group in $K_d$.
The Iwahori $I_d$ is the inverse image of the upper triangular group.
Use complex coefficients and transfer character values by $\iota$ when
applying the result to $l$-adic representations.

\begin{lemma}\label{lem:pc-lines}
Every irreducible smooth representation of $\GL_n(D)$ with
$I_n^+$-invariants has supercuspidal support consisting of characters
trivial on $1+\mathfrak p_D$.
\end{lemma}

\begin{proof}
First, in rank $d>1$ no supercuspidal $\rho$ has such invariants.
Write $s_i$ for the adjacent permutation matrix and $u_i(x)$ for the
upper simple root group. On the invariants put
\[
 T_i=\sum_{x\in k}\rho(u_i(\tilde x)s_i).
\]
Lifts can be chosen arbitrarily. These operators preserve invariants,
since modulo the normal kernel of reduction the indicated terms
represent the right cosets of the upper unitriangular subgroup $U$
in $Us_iU$.

Indeed $U\cap s_iUs_i^{-1}$ is given by setting entry
$(i,i+1)$ to zero. In the two by two block one has, for $y\ne0$,
\[
 u(x)s u(y)s
   =u(x+y^{-1})s\,\operatorname{diag}(y,-y^{-1})u(y^{-1}).
\]
Thus on invariants
\[
 T_i^2=q\,1+\sum_{y\in k^\times}\rho(s_iD_y s_i)T_i
\]
where $D_y$ lifts the displayed diagonal pair and is the identity
elsewhere. In particular $T_i$ is injective.

For a uniformizer $\varpi$ let $\omega e_1=\varpi e_d$ and
$\omega e_j=e_{j-1}$ for $j>1$. This matrix normalizes $I_d^+$,
as is seen by cycling the two indices simultaneously and using
$\varpi\mathcal O_D$ below the diagonal. Moving each elementary
unipotent past the preceding permutations gives
\[
 T_1\cdots T_{d-1}\rho(\omega)
   =\sum_{x\in k^{d-1}}\rho(u_{1,*}(\tilde x)t)=T,\qquad
 t=\operatorname{diag}(\varpi,1,\ldots,1).
\]
Here $u_{1,*}$ has the indicated entries $(1,j)$ for $j>1$. Conjugation
by $t$ multiplies its entries by $\varpi$. Hence for any $I_d^+$-fixed
functional $f$ and invariant vector $v$,
\[
 f(T^m v)=q^{m(d-1)}f(\rho(t^m)v).
\]
Indeed all $q^{m(d-1)}$ left unipotent factors are integral.

The
right side vanishes for large $m$ since $t^m$ escapes every compact
set modulo the center, by its unbounded ratio of elementary divisors,
and supercuspidal coefficients are compactly supported modulo the center
\cite[(2.2.7), p.~23]{Wed}. A basis of the dual of the finite dimensional
fixed space extends to fixed smooth functionals by compact averaging.
Thus $T^mv=0$ for large $m$, impossible for $v\ne0$ by injectivity.

Now realize the original representation as a subquotient of induction
from its supercuspidal support \cite[(2.2.3), p.~22]{Wed}. Invariants
under the compact open group are exact by averaging, so this induction
has a nonzero fixed section. Iwasawa decomposition and the finite flag
decomposition give permutation representatives for $P\backslash
\GL_n(D)/I_n^+$, since diagonal units can be moved past the permutation
to the left. Evaluate at a representative where the section is nonzero.

Order the indices in each inducing block by their positions in the
permuted flag. The intersection with the inducing Levi then contains
the product of the $I_{d_i}^+$, by taking block diagonal lifts.
Each inducing representation therefore has those invariants. All
$d_i=1$ by the preceding argument, and $I_1^+=1+\mathfrak p_D$.
\end{proof}

\begin{proposition}\label{prop:pc-table}
Let $b_1,\ldots,b_s$ be positive with sum $n$, let $J_b$ be the
corresponding upper parahoric and let
\[
 \lambda(g)=\prod_{j=1}^s\theta_j(\det\bar g_{jj}),\qquad
 \theta_j:k^\times\longrightarrow\C^\times .
\]
If an irreducible generic representation $\pi$ of $\GL_n(D)$ has a
vector on which $J_b$ acts by $\lambda$, it is the irreducible
induction of unlinked blocks $\St_{h_i}(\eta_i)$ on lines. For any
such induction the dimension of the indicated eigenspace is the
number of matrices $(m_{ij})$ with $m_{ij}\in\{0,1\}$,
$\sum_jm_{ij}=h_i$, $\sum_im_{ij}=b_j$ and
\[
 m_{ij}=1\quad\Longrightarrow\quad
 \eta_i|_{\mathcal O_D^\times}=\theta_j\circ\operatorname{red}.
\]
In particular, for pairwise distinct $\theta_j$ the representation
is an irreducible principal series, with restrictions to units
$\theta_j\circ\operatorname{red}$ repeated $b_j$ times.
\end{proposition}

\begin{proof}
The character is trivial on $I_n^+$. Use Lemma~\ref{lem:pc-lines}
and the generic classification \cite[Thm.~9.7, p.~199]{Zel}.
We justify the character version of the flag calculation of
Section~\ref{sec:exact-parahoric}. If $P$ is the inducing parabolic,
the double cosets $P\backslash\GL_n(D)/J_b$ correspond to the
intersection tables of the two flags over $k$. More explicitly,
a basis adapted to both flags is obtained by taking, in each intersection,
a complement to the sum of the two preceding intersections. The
dimensions of these complements determine the orbit and give all
nonnegative tables with the indicated sums.

At a permutation representative
the intersection projects onto the product over $i$ of the parahorics of
sizes $(m_{ij})_j$ with zeros omitted. Every such tuple lifts by
block diagonal matrices. On each column quotient the determinant
is the product of the determinants on its successive subquotients indexed by $i$.
Consequently $\lambda$ is trivial on the unipotent part of this
intersection and induces the stated characters on the $i$th block.
The modulus is one on the compact intersection. Evaluation gives
a bijection from sections of type $\lambda$ on that double coset to
the tensor product of the eigenspaces for these blocks, by extension by equivariance
and by zero.

For a segment of length $h$ and center $\eta$, the Steinberg twist is the
quotient of the normalized induction of the lines
$\eta\nu^{(1-h)/2+i}$, $0\le i<h$,
by \cite[(2.2.9)(1), (2.2.13), pp.~23, 25--26]{Wed}. Exactness
of compact character projection gives a section of that type in
the line induction whenever the segment contributes. Evaluating at a
permutation and testing diagonal units shows that the character in
every occupied column is $\eta|_{\mathcal O_D^\times}$. Removing
this determinant twist leaves the ordinary parahoric invariants of
$\St_h$.

To see their dimensions directly, set $V=C^\infty(B\backslash
\GL_h(D))$ for the upper Borel and let $W$ be the sum of the analogous
spaces for all simple enlargements of $B$. In the Bruhat cell basis
$e_w$ of $V^{I_h}$, $W^{I_h}$ is spanned by
$e_w+e_{s_iw}$, by averaging and the decomposition of each enlarged
cell into two cells. The quotient is one dimensional, detected by
$e_w\mapsto\operatorname{sgn}(w)$. Thus $V/W$ is nonzero. Since $V$
has finite length and unique irreducible quotient $\St_h$, $V/W$
maps onto $\St_h$.

The Iwahori line survives there by the argument
for unramified line support in Section~\ref{rank:tower}. Invariance
under any larger standard parahoric forces equal coefficients at
$w,ws_i$ for some fixed $i$ and all $w$, hence zero in the sign
quotient. By exactness of invariants, the $i$th eigenspace has dimension one
precisely when every nonzero entry is one, and zero otherwise. This
gives the table formula. Distinct characters allow only one occupied
column for each $i$, so $h_i=1$ for every $i$ in that case.
\end{proof}

\begin{corollary}\label{cor:pc-up}
At a finite place with an Iwahori fixed vector, prime cyclic strong
base change between unitary cuspidal representations preserves the
dimension of the fixed space for every standard parahoric, also at
a ramified step.
\end{corollary}
\begin{proof}
The preceding proposition with trivial Iwahori character gives only
unramified lines in the support. In the lifting calculation in
Section~\ref{sec:exact-parahoric} every segment on a line is lifted
by norm pullback of its center, with length unchanged. Its center
remains unramified and the resulting segments remain unlinked by
the strict center bound there. Thus the tables for trivial character
on either field are identical. At a split step use the identity.
\end{proof}

\proofstep{Choice of generator and character}
Take any surjection $\ell:k_w^\times\to\Z/l^K$ and put
\[
 \delta_K(g)=\sum_{j=1}^s j\,\ell(\det\bar g_{jj}),\qquad
 a_K(\sigma)=\ell\big(\operatorname{red} a_{F'_w}(\sigma)\big).
\]
The first map is onto, even for one block. On vectors fixed by its
kernel let $\gamma$ act by inverse right translation by a lift of $1$.
Then the $\zeta$-eigenspace has \emph{right} character
$\zeta^{-\delta_K}$, since $R(g)f(x)=f(xg)$. If $l>n$ and
$\zeta\ne1$ the characters $u\mapsto\zeta^{-j\ell(u)}$ are pairwise
distinct. Proposition~\ref{prop:pc-table} therefore selects principal
series on generic constituents.

When Theorem~\ref{th:ps-compat}
applies, inertia has finite image, so its individual elements act
semisimply. Apply that theorem to all powers of $\sigma$ and use
Newton's identities. The norm twist is trivial on units, so we get
\eqref{eq:block-inertia} with $t_j=-j a_K(\sigma)$ and $c=0$.
No primitivity condition on the image of $\sigma$ is needed. In
particular the argument works when this image is trivial.

\subsection{Allowing different multiplicities at different systems}
\label{sec:varmultiple}

\sectionopening{In this subsection, we allow the multiplicity of the
Galois representation to depend on the Hecke eigensystem and prove the
variant of Theorem~\ref{th:par-interpolation} stated in
Theorem~\ref{th:varmulti}.}

In this subsection the multiplicity of a cohomological attachment may
depend on the representation and the field. Dividing its trace by the
multiplicity on the whole Galois group need not, just from the good
polynomials, give the trace of a representation. We need this property
only on a normal subgroup generated by a power of the particular inertia
element. We give a criterion using the progressions of characters of
\S\ref{sec:pc-types}.

\begin{lemma}[A power and its conjugates]\label{lem:normalpower}
Let $R$ be a semisimple representation of an abstract group $G$ over
$\mathcal L$ of dimension $an$, with $a,n\ge1$. Assume every element
has characteristic polynomial an $a$-th power. Suppose that for $u\in G$
\[
 R(u)\sim \bigoplus_{j=1}^s z^j 1_{ab_j},\qquad
 \sum_j b_j=n,\qquad b_j>0,
\]
where $z$ has $l$-power order. Take a fixed $l$-power $M>2n^2$ and
let $N$ be the normal subgroup generated by $u^M$. Then $R|_N$ is a
direct sum of $a$ copies of a representation of dimension $n$.
\end{lemma}

\begin{proof}
For an $an$ by $an$ matrix $A$, define $q_0=1$ and, for $1\le j\le n$,
\[
 j q_j=-\sum_{i=1}^j q_{j-i}\operatorname{tr}(A^i)/a,\qquad
 Q_A(T)=\sum_{j=0}^n q_j T^{n-j},\qquad
 f(A)=\operatorname{tr}\big(Q_A(A)^2\big).
\]
The polynomial $q_j$ is homogeneous of degree $j$ in the entries of
$A$, so $f$ has degree at most $2n$ regardless of $a$. On the image
of $G$, $Q_A$ is the monic $a$-th root of the characteristic polynomial
by Newton's identities. Thus $Q_A(A)$ is nilpotent and $f(A)=0$.
This works for matrices with nontrivial Jordan blocks.

If the order of $z$ is at most $M$ then $R(N)=1$. Otherwise work in
the displayed coordinates and put
\[
 T(t)=\bigoplus_{j=1}^s t^j1_{ab_j},\qquad t\in\mathcal L^\times .
\]
Let $H$ be the Zariski closure in $\GL_{an}$ of the subgroup generated
by the $R(G)$-conjugates of this torus. It is a connected
algebraic group: each finite product of these tori is the image of a
connected variety and contains $1$, so their union and its closure
are connected, and the closure of a subgroup is a subgroup.

On any product
$\prod_{i=1}^r R(g_i)T(t_i)R(g_i)^{-1}$ the polynomial $f$ has degree
at most $2ns$ in each separate variable $t_i$. It vanishes when the
$t_i$ range independently over powers of $z$. Their number exceeds
$2ns$, so successive one-variable interpolation makes $f$ identically
zero on the product. Thus $f=0$ on $H$. There is no bound on the length
of the products in this argument.

The group $H$ acts semisimply on the given space. Indeed the distinct
$z^j$ give spectral projections polynomial in $R(u)$, so every
$R(G)$-stable subspace is stable under $T(t)$, its conjugates and $H$.
On any simple $G$-summand the sum of simple $H$-submodules is nonzero
by finite dimension and $G$-stable by normalization, hence is the
whole summand. A sum of simple submodules is semisimple, as one sees
by taking a maximal direct subsum. By
\cite[Cor.~19.18, p.~401]{MilAG} the connected group $H$ is reductive,
since this representation is faithful and semisimple over the
algebraically closed field $\mathcal L$ of characteristic zero.

Choose a maximal torus of $H$ and identify it with a product of copies
of the multiplicative group. Take a point with coordinates distinct
positive rational primes. The distinct weights have distinct positive
rational values there, by unique factorization. Denote these values
by $\alpha_i$ with multiplicities $m_i$, and let $A$ be the corresponding
matrix. Now
\[
            0=f(A)=\sum_i m_i Q_A(\alpha_i)^2
\]
is an equality of rational numbers with nonnegative summands. Hence
every $\alpha_i$ is a root of $Q_A$. In fact there are no other
roots.

To see this without assuming it, let $\beta_h$ be all distinct
roots of $Q_A$ in $\mathcal L$, with multiplicities $d_h$, and put
$m(\beta_h)=m_i$ if $\beta_h=\alpha_i$ and zero otherwise. Newton's
identities and the degree give
\[
       \sum_h\big(d_h-m(\beta_h)/a\big)\beta_h^j=0,
       \qquad 0\le j\le n-1 .
\]
The Vandermonde matrix has independent columns, including if one root
is zero. Thus $a\mid m_i$ for every weight.

Finally use the highest weight theorem
\cite[Thm.~22.2, pp.~463--464]{MilAG}. The group is split over
$\mathcal L$. Each simple constituent has a one-dimensional highest
weight space and all its other weights are smaller, and the highest
weight identifies the simple constituent. A maximal weight present
therefore counts exactly the copies of that constituent. Remove them.
Every remaining weight multiplicity is still divisible by $a$.
Iteration proves divisibility of the entire $H$-representation. Since
$R(N)\subset H$, restriction proves the lemma.
\end{proof}

\begin{theorem}[Interpolation with variable multiplicities]
\label{th:varmulti}
Keep $F,v,\sigma,b$ as in Theorem~\ref{th:par-interpolation}, with no lower bound on $l$.
Let $R$ be a continuous semisimple representation of $G_F$ of
dimension $a_0 n$ for some fixed $a_0\ge1$. There exists a finite
Galois extension $X/F$ with the following property. For arbitrarily
large $K$ take (C1), $F'$ disjoint from $X$, and (C2). Identify
the inertia groups in (C1) using the fixed place of the algebraic
closure, conjugating $F'$ if necessary. Since $X/F$ is Galois this
does not change disjointness.

For each $x$ assume a continuous
semisimple representation $R_x:G_{F'}\to\GL_{a_xn}(\mathcal L)$
with $a_x\ge1$ and the following properties.
\begin{enumerate}
\item On a common set of Frobenius classes dense as in
Theorem~\ref{th:par-interpolation}, its characteristic polynomial is
an $a_x$-th power. For each such place $u$ there is one
$T_u\in\mathbb T$ giving the \emph{normalized} traces
$x(T_u)=\operatorname{tr}R_x(\Phi_u)/a_x$ simultaneously for all $x$.
All $R_x$ are unramified outside a common finite set
for each $K$.
\item If $x(\gamma)^{l^c}\ne1$, then
\[
 R_x(\sigma)\sim\bigoplus_{j=1}^s x(\gamma)^{j t}1_{a_x b_j}
\]
with $t=t(K,\sigma)\in\Z$ independent of $x$ and $c$ fixed.
\item For some $x_0$ with $x_0(\gamma)=1$ we have
$\operatorname{tr}R_{x_0}/a_{x_0}=\operatorname{tr}R|_{G_{F'}}/a_0$.
\end{enumerate}
Then $R(\sigma)$ is unipotent and for every $J\subseteq\{1,\ldots,s\}$
\[
 \operatorname{rank}\big((R(\sigma)-1)^{|J|}\big)
            \ \le\ a_0\left(n-\sum_{j\in J} b_j\right).
\]
\end{theorem}

\begin{proof}
Use the closed-image argument of Lemma~\ref{lem:pc-trace} for the
normalized traces. The $a_x$-th power condition holds on every group
element as well. Indeed the coefficients of the candidate monic
root are the $q_j$ of Lemma~\ref{lem:normalpower}. Equality of its
$a_x$-th power with the characteristic polynomial is closed and
conjugation invariant. These arguments are for one $K$ at a time.

First interpolate $a_0$ times the normalized traces on
$1,\sigma,\ldots,\sigma^{a_0n}$. At $x_0$ these are the traces of
the corresponding powers of $R(\sigma)$. At the characters of item~2
they are the power sums of $x(\gamma)^{jt}$ with multiplicities
$a_0 b_j$. Comparing by integral Newton recursion, as in
Theorem~\ref{th:par-interpolation}, gives, for $1\le i\le a_0n$,
\[
 i!\left(e_i(R(\sigma))-\binom{a_0n}{i}\right)
             \in l^{K-c}\overline{\Z}_l .
\]
Indeed the comparison polynomial in the group ring is formed using
$\gamma^{jt}$ repeated $a_0 b_j$ times, so each difference vanishes
at the characters of item~2 and \eqref{eq:par-div} applies. This
proves unipotence by letting $K$ grow.

Fix $M$ from Lemma~\ref{lem:normalpower}. Let $N$ be the abstract
normal subgroup of $G_F$ generated by $\sigma^M$. The restriction
of $R$ to $N$ is semisimple, by the same simple-submodule argument
as in that lemma. Choose a basis of $A=\operatorname{span}_{\mathcal L}
R(N)$ from images of words in conjugates of $\sigma^{\pm M}$. In
Lemma~\ref{lem:regular-product-field} apply the continuity argument to the
finitely many \emph{conjugating} elements of these words. This fixes
$X$ in advance. Since $\sigma\in G_{F'}$ by (C1), the replacement
words $g_i$ belong to the normal subgroup $N'$ of $G_{F'}$ generated
by $\sigma^M$. Their images still lie in $A$ and give a basis with
the same uniform coordinate bound.

For every $x$ in item~2, Lemma~\ref{lem:normalpower} with
$z=x(\gamma)^t$ gives a degree-$n$ representation $S_x$ of $N'$
such that $R_x|_{N'}\simeq S_x^{\oplus a_x}$. In particular
$S_x(\sigma^M)$ is diagonalizable with the scalars
$x(\gamma)^{Mjt}$ of multiplicities $b_j$, adding multiplicities
if some coincide. On words from $N'$ our interpolated traces
multiplied by $a_0$ are therefore traces of $S_x^{\oplus a_0}$ at
these characters, and of $R$ at $x_0$.

The proof of
Theorem~\ref{th:par-interpolation} now applies verbatim to the
words $g_i$, replacing $[\sigma]$ by $[\sigma^M]$, $t_j$ by $Mjt$
and $d$ by $a_0(n-\sum_{j\in J}b_j)$. No trace at any other
character is used to test vanishing. This gives the required ranks
for $R(\sigma)^M-1$. Since $R(\sigma)$ is unipotent,
$\sum_{i=0}^{M-1}R(\sigma)^i$ is invertible in characteristic zero.
It commutes with $R(\sigma)$, so the ranks for $R(\sigma)-1$ are
identical.
\end{proof}

The conclusion concerns inertia. In particular the proof does not
extract a representation of dimension $n$ on $G_F$ itself. For such
a conclusion, a different argument using regular Hodge--Tate numbers
is Taylor's divisibility argument \cite[Prop.~1, pp.~11--12]{SorDiv}.
The use of connected groups and highest weights above is related to
that argument. The polynomial interpolation gives a connected group
only for the purposes of restriction to the indicated normal subgroup.

\paperpart{Definite unitary groups and residual images}\label{part:definite}

\section{Definite unitary groups at two split places}\label{sec:grp11}

\sectionopening{In this section, we pass through a definite unitary group, control the loss at the fixed places and separate the systems with coefficients.}

\subsection{Passage through a definite unitary group at two split places}
\label{sec:pc-def}

\sectionopening{In this subsection, we realize the prescribed local
conditions on a definite unitary group. The two split places in
Proposition~\ref{prop:definite-pair} will also be used in
Section~\ref{sec:pc-integral}.}

We now construct the spaces in the interpolation argument. The use of
two split places below is essential to the trace comparison we use.
It is available for the enlarged families in
Theorem~\ref{th:wild-conditional}. We first specify the spectral assertion.

\begin{proposition}\label{prop:definite-pair}
Let $F/F^+$ be CM, unramified at finite places, $d=[F^+:\Q]$ and
$n\ge 1$. Write $U$ for the unitary group of the standard positive
definite form in $n$ variables, and $U^*$ for its quasi-split inner
form. Use first projection at each split place, choosing one
extension of each real embedding to $F$ as well. Let $\Pi$ be a
unitary cuspidal representation of $\GL_n(\A_F)$ satisfying
$\Pi^c\simeq\Pi^\vee$, spherical at the inert finite places, and
supercuspidal at two split places over distinct places of $F^+$.

At infinity suppose that the angular lists are
$2(\mu_\phi+\rho)$ for dominant integral weights $\mu_\phi$,
where $\rho_i=(n+1-2i)/2$, $1\le i\le n$, and use
$\mu_{\bar\phi}=-w_0\mu_\phi$. Write $V$ for the representation of
the compact group at infinity of highest weights $\mu_\phi$.
Here, and in Proposition~\ref{prop:direct-conj}, no further
radial condition is needed. Indeed conjugate duality acts on
the inducing characters $(z/|z|)^k|z|^{2s}$ by
$(k,s)\mapsto(k,-s)$. The distinct angular exponents force
$s=0$ throughout.
Then a cuspidal representation $\pi$ of $U(\A_{F^+})$ exists with
\begin{enumerate}

\item infinite part $V$,
\item $\pi_{v^+}\simeq\Pi_v$ at every chosen split place,
\item a hyperspecial fixed vector at each inert finite place,
with unramified stable base change $\Pi_v$.
\end{enumerate}
Conversely every $\pi$ of this infinite type, spherical at the
inert finite places and supercuspidal at the two split places,
gives such a $\Pi$ by base change.
\end{proposition}

\begin{proof}
The quadratic character of $F/F^+$ is unramified at finite
places and is the sign character at every real place. Evaluating
it on the principal id\`ele $-1$ gives $(-1)^d=1$, hence $d\ge2$.

At an inert completion the diagonal lattice admits integral hyperbolic
planes in pairs of coordinates. Take a unit $u$ of norm $-1$
and an integer $z$ of trace $1$. These exist even above $2$.
Indeed the residue norm on units is onto, and on each successive
principal unit quotient the norm induces the surjective residue
trace, so successive lifting and completeness give $u$.

A lift of
a residue element of trace $1$ has unit trace and can be divided
by it to give $z$. Then $e=(1,u)$ and $f=(1,0)-ze$ are isotropic
with pairing one and form an integral basis. There is a single line
left. Thus the finite group identifications $U_{v^+}\simeq U^*_{v^+}$
respect the standard hyperspecial choices.

For odd rank the ascent with exact matching is
\cite[Thm.~2.2.2, p.~21]{HL}. We give the two
directions from the trace identities, since we will
also use the comparison with algebraic weights
permuted and without a parity restriction.

\proofstep{The two traces}
We may conduct the calculation also for even
$n\ge2$. In the preceding lattice calculation
then no line is left over. To use the pinned
involution of \cite[\S1.1, pp.~2--3]{HL}, at an
inert place multiply its skew-hermitian matrix
in even rank by a trace-zero unit $u-\bar u$
for $u$ of residue outside the base residue
field. This gives an integral hyperbolic form
even over a dyadic field and preserves the
involution.

At infinity in even rank the matrix
$J=i\Phi_n$ is a Hermitian involution in $U(n)$,
with equally many eigenvalues of each sign.
The twisted automorphism still has quasi-split
fixed group $U(n/2,n/2)$. Only the implementing
matrix is being normalized. In each parity its inner conjugation
does not change the cochain calculation, as
explained in Lemma~\ref{lem:div-arch}.

Use the twisted general linear group and exchange
coordinates at split places of
Theorem~\ref{th:trace-ascent}. At the compact
infinite group take Haar probability and
$f_V=\overline{\chi_V}$, of trace one on $V$
and zero on all other irreducibles. On the general
linear side take the Lefschetz test divided by $2^{nd}$.
Use cohomology with $E=V^\vee$ on the ordinary side
and $\mathcal F=E\boxtimes E$ with interchange in the twisted
exchange coordinates.

The common stable
transfer is the quasi-split Euler--Poincaré
function for $V$ divided by the size of the
quasi-split packet
\cite[\S4.6, Lemmas~4.4 and 4.6, pp.~31--32]{LabCM},
with the dual convention of
\cite[\S3, pp.~110--111, and Thm.~5.1, p.~114]{CLcorr}.
In fact the multiplier of the orbital integral on
a norm $\gamma$ is $\tr V^\vee(\gamma)$, which is
$\overline{\chi_V(\gamma)}$ on the compact form.
This specifies the dual in the coefficient convention
of the transfer.

The compact packet has size one. On the unitary
generic infinite type of the statement the
twisted trace before division is of absolute
value $2^n$ per infinite place by
Lemma~\ref{lem:div-arch} with $a=\mu+\rho$.
This is the unique contributing unitary generic
infinite type by \cite[Lemma~4.7,
pp.~32--33]{LabCM}. A cuspidal general linear
representation has generic local components.

Suppose given either $\Pi$ or $\pi$ in the
statement. At each of the two specified split
places let $\beta$ be its selected local
supercuspidal on $\GL_n$. Use $f=h^**h$ with
\[
     h(g)=\mathbf1_{\{\operatorname{ord}\det g=0\}}(g)
                       \overline{\langle\beta(g)u,u\rangle}
\]
for a smooth unit vector $u$, as in
Theorem~\ref{th:trace-ascent}. This is positive
on unitary representations, with positive trace
on $\beta$, since the matrix entry of $\beta(h)$
at $u$ is strictly positive. The support test
in Lemma~\ref{lem:nonempty} shows that $f$ acts
by zero outside the unramified twists of $\beta$.

In particular all contributions are supercuspidal
at both prescribed places. For the twisted test
take $f\otimes e_J$ in exchange coordinates,
where $e_J$ is an open compact probability
average for a small right stabilizer of $f$.
Transfer is by convolution, and on a stable
pair the twisted trace is the ordinary trace of
$f$ up to a nonzero scalar by
$\tr((A\otimes B)\operatorname{swap})=\tr(AB)$
for finite rank operators.

We may replace any of these ordinary tests by
$k^**f*k$ for an arbitrary compact Hecke
function $k$, and take the corresponding
factorization on the twisted side. Indeed
convolutions here are finite sums of translates
by local constancy and compactness. Each left or
right translate of $h$ is a coefficient of
$\beta^\vee$ truncated by the indicator of one
determinant valuation. By polarization this
is a linear combination of truncated diagonal
coefficients.

Thus the ordinary and twisted
tests still satisfy the conditions of
\cite[\S1.9 and the split construction,
pp.~14--16]{HL} by linearity, using a common
small right stabilizer for the finitely many
summands. Positivity is retained on the ordinary
side, where the operator is the square of the
absolute value of the operator for $h*k$.

Elsewhere at split places use compact open
averages fixing a vector in each selected local
component with the same twisted factorization,
hyperspecial almost everywhere. We can also
replace them by $k^**f*k$ with matching twisted
test. At inert finite places take spherical units
\cite[Prop.~1.6.1, p.~9]{HL}. The twisted traces
on the selected spherical lines are nonzero,
since the involution preserves these lines.

The ordinary cuspidal trace on $U$ and the twisted
cuspidal trace now coincide. Here are the steps
for general coefficients. The former equals
the ordinary cuspidal trace of the common transfer
on $U^*$ by \cite[Prop.~1.10.5(i), p.~18]{HL}.
At the first place the Jacquet--Langlands
condition is immediate since the groups are
already split. On the twisted side the trace
reduces to the elliptic trace by
\cite[Lemma~1.10.1 and proof of Prop.~1.10.4,
pp.~16--17]{HL}. The first local test is strongly
cuspidal and the second cuspidal, and only
cuspidal members contribute to the discrete trace
because of the supercuspidal component.

By
\cite[Prop.~4.11 and Thm.~4.12,
pp.~36--37,40]{LabCM} this elliptic trace equals
the stable elliptic trace of the common transfer
on $U^*$. Indeed the infinite test is a multiple
of a Lefschetz function and the comparison
constant is one. This uses the full local tests
and the quotient by the single global positive
split subgroup as in \cite[\S1.10, p.~16]{HL}.
The split cuspidal test makes the stable elliptic
trace on $U^*$ equal its ordinary elliptic trace
\cite[proof of Cor.~1.10.3, p.~17]{HL}. The same
two local tests reduce this to the cuspidal
trace there as above.

\proofstep{Separating the systems}
Outside a fixed exceptional set containing the
infinite places, the two prescribed places and
all remaining exceptions to hyperspecial level,
vary general linear spherical tests, using the
spherical transfer homomorphism of
\cite[Thm.~4.2, pp.~29--30]{LabCM} on the unitary side.
Keep every inert finite place outside the exceptional set,
using the standard hyperspecial there throughout.
The nonprincipal terms have already disappeared by
\cite[Thm.~4.12]{LabCM}. Thus no auxiliary character
requires removing an inert place in this separation.
The eigenvalue system attached to a unitary
member here means the system of its base changes,
as in \cite[Thm.~2.2.1, pp.~20--21]{HL}.
At fixed level only finitely many systems
contribute.

On $U$ this follows from compactness
and the specified infinite representation.
On the twisted side the infinite type fixes the
infinitesimal character. At each complex place the compact
type of highest weight $2(\mu+\rho)$ occurs by compact
Frobenius reciprocity in the model of
Lemma~\ref{lem:div-arch}. Hence the fixed-level finiteness
argument of Proposition~\ref{prop:flath}, applied to their
tensor product, gives finiteness on this side too.
At the infinite places only
representations stable under the involution can
contribute to a twisted trace, and they are
unitary and generic on the cuspidal spectrum.
At finite places outside the set every varied
test acts through the same spherical lines.

For each unwanted system on either side take a
spherical operator distinguishing it from the
required system, subtract its value on the
unwanted system and divide by the value of that
difference on the required one. Their product
leaves precisely the trace equality at the
required system. By cuspidal strong multiplicity
one there is at most one twisted general linear
member for that system. If present, it occurs
once by cuspidal multiplicity one. The sign of
its global intertwiner will be immaterial.

Every contributing term on the compact side
is nonnegative, since its infinite trace is one
and its other remaining factors are traces of
positive operators. If starting with $\pi$, its
term is positive. Hence a twisted cuspidal
member $\Pi$ exists for its system. It satisfies
$\Pi^c\simeq\Pi^\vee$ by stability and has the
stated infinite type. If starting with $\Pi$,
its twisted trace is nonzero by all the local
choices, so some $\pi$ contributes on the
compact side. Its infinite type is $V$.

In either direction we now have the exact split
components. Indeed fix a split place and suppose
that its two representations in the selected
pair are inequivalent. Include this place in the
exceptional set, so the same uniqueness on the
general linear side holds by strong multiplicity
one. There is a compact Hecke function $k$
which acts as the identity on the selected
finite level of the unitary-group component
and kills the general linear component at the
chosen extension.

For detail, choose an open
compact subgroup fixing on both sides the local
test $f$ by left and right translation, and let
$e$ denote the averaging idempotent. The fixed
space of each irreducible with such vectors is
a simple module for $e\mathcal H e$, where
$\mathcal H$ denotes the local Hecke algebra.
Indeed every nonzero fixed vector generates and
one can apply $e$ to its translates. Distinct
representations give distinct simple modules.

From a simple module $M$ one recovers the unique
irreducible quotient of
$\mathcal H e\otimes_{e\mathcal H e}M$ by
dividing by the sum of submodules killed by $e$.
All proper submodules are so killed as $M$
is simple and generates. Now use the elementary
matrix separation in the proof of
Lemma~\ref{lem:matrix-separation} on the two simple
modules. If the second fixed space is zero take
$k=e$. Only the image of $k$ on these two
spaces is required to be idempotent.

Use $k^**f*k$ in place of $f$. This function is
fixed on both sides by $e$. At a prescribed
supercuspidal place, average each translated
coefficient occurring in the expansion on both sides
by $e$ before polarization. This leaves the sum
unchanged and replaces both coefficient vectors by
fixed vectors. The determinant valuation is unchanged
by this compact subgroup. Polarization now uses
only fixed vectors, so the common stabilizer in the
twisted factorization can be taken to be this subgroup.

Use the tensor of the replacement with $e$ on the twisted side, and again project to
the required system outside the enlarged set.
The chosen ordinary term stays positive while
the only possible twisted term is zero by the
exchange trace. This contradiction proves exact
split matching, including at the two prescribed
places. At inert finite places there are no
exceptions since at every such place the indicated
hyperspecial subgroup of the standard lattice
was used
and the systems match by the spherical
homomorphism. The assertion at conjugate split
places follows from conjugate self-duality.
\end{proof}

The marked families below use odd rank. In the construction
of Lemma~\ref{lem:point-speh} we also need the ascent in
even rank. In both cases the real-place test eliminates
the other endoscopic term in the comparison.

\begin{proposition}\label{prop:direct-conj}
Let $F$ be a CM field and $\Pi$ a unitary conjugate
self-dual cuspidal representation of rank $n>1$ with angular lists
$2(\mu_\phi+\rho)$ as in
Proposition~\ref{prop:definite-pair}, of either
parity of rank. Suppose that $\Pi$ is supercuspidal
at some finite place. For every $\sigma\in\operatorname{Aut}(\C)$
there is a unique unitary conjugate self-dual
cuspidal representation with finite components $ {}^\sigma\Pi_v$ and
weights $\mu'_\phi=\mu_{\sigma^{-1}\phi}$.
Compact types are carried to their scalar transports.
Consequently Proposition~\ref{prop:wt-conj} holds
without (R1) when all three cuspidal representations have this form
and the parity condition there holds.
\end{proposition}

\begin{proof}
\proofstep{Conjugating the compact space}
First suppose the CM extension unramified at
finite places, all inert components spherical,
and two places as in
Proposition~\ref{prop:definite-pair} available.
Descend to $\pi$ on $U$. Put $\Gamma=U(F^+)$
and $D=U(\A_{F^+,f})$. The multiplicity space
for $V$ at infinity consists of the functions
$A:D\to V^\vee$ of some open compact right
level satisfying
\[
            A(\gamma g)=V^\vee(\gamma_\infty)A(g)
                      \qquad(\gamma\in\Gamma).
\]
Indeed $v\in V$ gives the function
$(x,g)\mapsto A(g)(V(x)v)$ and conversely one
evaluates an intertwiner at $x=1$. Each level
has a finite set of representatives by compactness,
so these functions do give automorphic vectors.

Apply $\sigma$ entrywise to the values of $A$ in
algebraic bases and reconstruct the archimedean
function using the resulting algebraic representation.
For rational points the coefficients of
$V^\vee(\gamma_\infty)$ are evaluations on the
matrices $\phi(\gamma)$. They transform by
$\phi\mapsto\sigma\phi$. Scalar transport of an
algebraic representation preserves its highest
weight since the diagonal weight and upper
unipotent invariance equations are algebraic.
Changing to the opposite projection replaces
$\phi(\gamma)$ by its inverse transpose, by the
defining equation of this unitary group, so
changes a dominant weight to $-w_0\mu_\phi$.
This gives exactly the indicated weights, with
the dual on function values. No continuity of
$\sigma$ is needed.

This operation commutes with finite right
translations and has inverse given by $\sigma^{-1}$.
Hence ${}^\sigma\pi_f$ occurs with the required type,
is irreducible, and has local components
${}^\sigma\pi_v$ (conjugate the spherical vectors). Scalar transport commutes with
unnormalized induction and sends the normalizing
factor to a character of the Levi, so it preserves
supercuspidality at split places. For every compact
type $\tau$ the matrix equations give
\[
 \operatorname{Hom}_J({}^\sigma\tau,{}^\sigma\pi_v)
               ={}^\sigma\operatorname{Hom}_J(\tau,\pi_v).
\]
In particular hyperspecial invariants are preserved.
Ascent gives the required cuspidal representation with the stated
components at split places.

At an inert place write $E/D_0$ for the unramified
quadratic extension. The half-modulus of the
upper Borel of the quasi-split unitary group on
paired entries $a_i,\bar a_i^{-1}$ is
\[
         \prod_{1\le i\le\lfloor n/2\rfloor}
                       |a_i|_E^{(n+1-2i)/2}.
\]
Indeed extending the determinant on the Lie
algebra of the radical to $E$ gives the product
of the upper-root characters of $\GL_n$. The two
paired entries contribute the norm of $a_i$ to
the power $n+1-2i$, and a middle entry has
exponent zero. The formula is rational valued
also in even rank since $q_E=q_{D_0}^2$.

The
same holds for the general linear half-modulus
over $E$. Thus scalar transport just conjugates
the inducing characters on spherical representations,
since the invariant line identifies the unique
spherical subquotient by compact averaging.
The torus formula of \cite[\S1.7, pp.~11--12]{HL}
pulls the character back along $t\mapsto
t\vartheta(t)$, which commutes with conjugation
of the values. This proves the assertion at
inert places as well.

\proofstep{Recovering arbitrary finite components}
We use the finite-choice argument of
Lemma~\ref{lem:finite-patch} on actual local
representations. Suppose that for each finite
set $B$ of finite places of $F$, including the
empty set, there is a CM quadratic extension
$L/F$ splitting them completely and obtained
by adjoining a totally real quadratic extension
of $F^+$. Assume that $\Pi_L$ is cuspidal and
that we know the assertion over $L$ for $\Pi_L$.
Then it holds over $F$.

In fact let $A_L$ be the conjugated cuspidal representation over
$L$. Its good roots at a place over $v$ are
the residue-degree powers of
\[
             q_v^{-(n-1)/2}\,
                    \sigma\bigl(q_v^{(n-1)/2}\alpha_{v,i}\bigr)
\]
by \eqref{eq:conj-sat} and the power rule. This
uses that the positive square root of $q_v^f$
is the $f$-th power of that of $q_v$. Therefore
$A_L$ is Galois invariant by strong multiplicity
one and has a unitary cuspidal descent $Y$ by
\cite[Ch.~3, Thms.~4.2 and 5.1, pp.~202,
212--213]{AC}. Strong lifting gives
$Y_v\simeq{}^\sigma\Pi_v$ at all $v\in B$.
The complex components of $Y$ have the required
weights, since both extensions of each embedding
give the same pulled-back weight even after
permutation by $\sigma$.

Fix one descent $X$ for the empty set with
defining quadratic character $\eta_0$ of its
extension, and write $\eta$ for that of $L/F$.
Formula \eqref{eq:double-avg} applies to $X,Y$
by the displayed good roots alone. Explicitly,
the two multisets of twists of $X$ and $Y$
by $\eta_0^i\eta^j$, $0\le i,j\le1$, have
the same spherical polynomials almost everywhere,
since at an inert unramified place adjoining
the negative roots restores both choices of each
square root. Thus by Theorem~\ref{th:strong},
$Y\simeq X\otimes\eta_0^i\eta^j$ for some $i,j$.

Since $\eta_v=1$ on $B$, one of $X,X\otimes\eta_0$
has the required local representations on $B$.
If both failed globally, taking one failure
place for each would contradict this. The two
possibilities have identical complex components.
The resulting member is conjugate self-dual by
strong multiplicity one, since contragredients
of admissible representations and transport
between conjugate places commute with scalar
transport. This proves the descent assertion.

\proofstep{Providing the extensions}
First suppose there is a supercuspidal component
at a place split over $F^+$. For any $B$ include
that place in $B$. Take $L=F(\sqrt a)$ with
$a\in F^+$ totally positive. Over a place of
$F^+$ split in $F$ below $B$ take $a$ locally
a square. At every nonsplit place below $B$,
at every place ramified in $F/F^+$, and at
every remaining inert place where the component
is nonspherical, take the square class defining
the corresponding local quadratic extension
of $F^+$.

These are compatible finite conditions.
Require also valuation one at some fresh place.
Weak approximation \cite[Thm.~7.20]{Milne}
and openness of square classes give such $a$.
The real quadratic extension is disjoint from
$F$ over $F^+$, and every member of $B$ splits
in $L/F$. At the specified nonsplit places the
two local quadratic fields coincide, so $L/L^+$
is split there. Elsewhere unramifiedness over
the real subfield persists by base change.

All remaining inert components are spherical
by the spherical lifting rule. There are now
two split supercuspidal pairs because the
chosen pair was duplicated. Its unchanged
components force cuspidality, and conjugate
self-duality follows from good roots. Thus the
compact argument applies over $L$, proving the
claim over $F$ in this case.

Finally if the only given supercuspidal place
is nonsplit, include it in $B$ and use the
same construction. It splits over $F$ and is
now also split over the new real subfield.
The lift stays cuspidal and the case just
proved applies upstairs. Another application
of the descent argument proves the general
case. Uniqueness is strong multiplicity one.
The compact type assertion follows from the
same Hom identity as above at every finite
place. The proof of Proposition~\ref{prop:wt-conj}
now applies using this existence statement
in place of (R1).
\end{proof}

This proposition transports a prescribed marked
class to its conjugate. There is no assertion
that an individual character of a finite group
is fixed by $\sigma$. The construction in
Section~\ref{sec:wt-end} keeps the weights fixed
in the congruence path and needs no such
conjugations.

\subsection{Integral forms and a bounded loss at the two fixed places}
\label{sec:pc-integral}

\sectionopening{In this subsection, we compare integral forms at the
two split places of Section~\ref{sec:pc-def}. The bound in
Lemma~\ref{lem:bounded-loss} is uniform as the other levels
vary.}

Keep the hypotheses of Proposition~\ref{prop:definite-pair}. Choose
$l$ different from the residue characteristics of the two selected
places, and let $w\nmid l$ be another split place. As in
\S\ref{sec:pc-types} choose $\delta_K$ when $l^K\mid q_w-1$.
Let $J=\prod J_u$ be a finite level for the definite group, with
$J_{w^+}=J_b$ and hyperspecial factors at inert places. Let $J'$
replace just this factor by $\ker\delta_K$. The quotient
$\Delta=J/J'$ is the cyclic group of order $l^K$.

\begin{lemma}\label{lem:def-free}
After shrinking the level at one other split place, the space of
forms of infinite type $V$ and level $J'$ has a lattice free of
finite rank over $\mathcal O[\Delta]$ for a suitable finite
coefficient field over $\Q_l$. Spherical double cosets away from
$l,w^+$ at the hyperspecial split places preserve the lattice and
commute with $\Delta$. The algebra generated by these operators
and $\Delta$ acts semisimply over $\mathcal L$.
\end{lemma}

\begin{proof}
At an additional split place away from $l$ take a torsion-free
principal congruence subgroup. For example at an odd unramified
rational prime $p$ one can use $1+pM_n(\mathcal O_u)$. If a
nonzero matrix $A$ has minimum entry valuation $j\ge1$, then
$(1+A)^p-1$ has minimum valuation $j+1$ by binomial expansion.
Raising to a positive exponent prime to $p$ does not change $j$.
This proves the assertion about torsion. Such places exist by
Chebotarev. Put $\Gamma=U(F^+)$ and $D=U(\A_{F^+,f})$.

Every $\Gamma\cap gJg^{-1}$, $g\in D$, is finite by discreteness
in the full adeles and compactness at infinity, and hence trivial
by the auxiliary level. There are finitely many double cosets
$\Gamma\backslash D/J$ by compactness of the adelic quotient as
in Lemma~\ref{lem:nonempty}. Consequently $\Delta$ acts freely
on $\Gamma\backslash D/J'$ and its orbits are the fibers over
$\Gamma\backslash D/J$.

Here is the lattice with the coefficient convention made explicit.
An intertwiner from $V$ to forms is given at each finite argument
$g$ by a functional $A(g)\in V^\vee$. Its value on a vector $v$
at $(x,g)$ is $A(g)(V(x)v)$, so
$A(\alpha g j)=V^\vee(\alpha_\infty)A(g)$ for $\alpha\in\Gamma$,
$j\in J'$. The representation $V^\vee$ is algebraic on the
complexification, a product of general linear groups. Transport
the defining algebraic representation through $\iota^{-1}$ on
each chosen embedding to get $W_l$ at the places over $l$.

Then $V^\vee(\alpha_\infty)$ transports to $W_l(\alpha_l)$ on
rational points. This construction is defined over a finite
extension of $\Q_l$, by the finitely many coefficients of the
algebraic actions and the images of the embeddings. The group
$J_l$ preserves a lattice $L$ in $W_l$. Indeed the translates
of any lattice by this compact group are uniformly bounded and
their sum is a lattice.

With $\mathcal O$ the coefficient ring put
\[
       f(g)=W_l(g_l)^{-1}\iota^{-1}(A(g)).
\]
In algebraic bases the integral space $H$ is precisely the functions
$f:D\to L$ with
\[
     f(\alpha g j)=W_l(j_l)^{-1} f(g).
\]
Conversely this formula recovers the original intertwiners after
extension of scalars by undoing the change of variables. Evaluation
on representatives gives independent copies of $L$, since stabilizers
are trivial. Representatives within a $\Delta$-orbit can be taken by
right translation at $w^+$ alone. Thus each orbit contributes a free
$\mathcal O[\Delta]$-module, also for the inverse translation convention.

At a further split place away from $l$ the double coset operator with
level volume one is a sum over right cosets, and in the displayed
coordinates remains a sum of right translations. This proves
integrality. These operators commute by sphericity and commute
with $\Delta$ by disjoint support. In the complex space they and
the translations by $\Delta$ form a commuting family closed under
adjoints for the invariant inner product, since inversion takes
each double coset to another. They are simultaneously diagonalizable.
Transport through $\iota$ gives the claim.
\end{proof}

A small open compact subgroup at either of the two marked places
by itself imposes no supercuspidality on the other forms at that
level. To impose it, fix the two functions $h_i^**h_i$ in the proof
of Proposition~\ref{prop:definite-pair} and use their product operator
$B$. Take the two compact levels small enough for bi-invariance and
give each volume one. We can and do use these same local data over
the towers splitting the marked places, choosing just one copy of
each place.

The positive operator $B$ has some nonzero eigenvalue
$\beta$ on the two components of interest on their fixed spaces.
It is the same at every stage since the groups, representations,
functions and measures are unchanged. With scalars transported by
$\iota^{-1}$ there exists a fixed integer $e\ge0$ such that
$l^eB$ preserves each full lattice $H$. Indeed the functions are
constant on finitely many right cosets with fixed values, the action
away from $l$ is by sums of translates and there are only these
two factors. We may enlarge each coefficient field to contain the
finitely many values and $\beta$.

\begin{lemma}\label{lem:bounded-loss}
Let $\mathbb T$ be the image of the integral algebra of
Lemma~\ref{lem:def-free}, omitting the two marked places,
on $B(H\otimes_{\mathcal O}\mathcal L)$. This is a finite flat
reduced commutative $\mathcal O$-algebra with semisimple generic
action. Suppose $t\in\mathbb T$ vanishes at all characters $x$
with $x(\gamma)^{l^c}\ne1$. If an eigenvector for $x_0$ with
$x_0(\gamma)=1$ has $B$-eigenvalue $\beta\ne0$, then
\[
       |x_0(t)|_l\le |\beta|_l^{-1} l^{e+c-K}\qquad(K>c).
\]
Thus Theorems~\ref{th:par-interpolation} and~\ref{th:varmulti}
remain valid with this image algebra in place of (C2), provided
the same $e,\beta$ work for all $K$.
\end{lemma}

\begin{proof}
The full integral algebra is an $\mathcal O$-submodule of
$\operatorname{End}_{\mathcal O}(H)$, hence finite. Its image is
torsion free, thus flat over the discrete valuation ring. The
operator $B$ commutes with it. The generic action of the image is
diagonalizable and faithful, which proves reducedness. Lift $t$
to an operator $\tilde t$ in the full algebra. On $H_\zeta$ with
$\zeta^{l^c}\ne1$ the operator $\tilde t B$ is zero since $B$ maps
to the simultaneous eigenspaces with the indicated characters.

The endomorphism $l^e\tilde t B$ has entries in $\Lambda$ on the
\emph{full} free module. Division as in \eqref{eq:par-div} shows
that all entries at augmentation are divisible by $l^{K-c}$.
One eigenvalue there is $l^e x_0(t)\beta$. This proves the bound.
Both interpolation proofs use the free module only to obtain
\eqref{eq:par-div} and then let $K$ tend to infinity with a fixed
coefficient bound. The fixed additional factor does not affect
either limit.
\end{proof}

\proofstep{The comparison needed from cohomology}
For the cuspidal representations of Proposition~\ref{prop:definite-pair} use the following
weaker version of (U), for fixed $l,\iota$.
\begin{itemize}
\item[($\mathrm U_{\rm mult}$)]
For each such cuspidal representation $\Pi$ there is a positive integer $a_\Pi$
and a continuous semisimple $R_\Pi:G_F\to\GL_{a_\Pi n}(\mathcal L)$
unramified outside a finite set. For split places $v\nmid l$ outside
the two marked pairs at which $\Pi_v$ is spherical it is unramified
and, under $\iota$, its geometric Frobenius roots are the Satake
roots multiplied by $q_v^{(n-1)/2}$, each repeated $a_\Pi$ times.
\end{itemize}
We require this for the class over the ground field and the CM towers
of Proposition~\ref{prop:cm-T}, allowing the infinite weights and
the two marked supercuspidals to vary.

It suffices to include all
unramified twists of the fixed marked supercuspidals among the possible
marked components. In the presence of a fixed imaginary quadratic
subfield one can impose the rational splitting restriction in that
proposition throughout, including at the place $v$ below.

\begin{theorem}[From spherical comparison to parahoric ranks]
\label{th:sph-to-par}
Assume $(\mathrm U_{\rm mult})$ in this family. Suppose $\Pi$ is
as above and $v\nmid l$ is a split place of the comparison outside
the marked pairs. If $\Pi_v$ has $J_b$-invariants and $l>n$, then
for every $\sigma\in I_{F_v}$, $R_\Pi(\sigma)$ is unipotent and
\[
 \operatorname{rank}\big((R_\Pi(\sigma)-1)^m\big)
 \ \le\ a_\Pi\left(n-\sum_{j=1}^m b_j^\downarrow\right),
 \qquad 1\le m\le s ,
\]
where $b^\downarrow$ is the decreasing rearrangement.
\end{theorem}
\begin{proof}
For $n=1$ we have $J_{(1)}=\mathcal O_v^\times$, so $\Pi_v$
is spherical. By $(\mathrm U_{\rm mult})$, inertia acts trivially
and both sides of the rank bound are zero. Assume $n\ge2$.

Theorem~\ref{th:ps-compat} first extends to
$(\mathrm U_{\rm mult})$ with traces divided by the respective
multiplicities.

Indeed use the towers and the dense set of
Proposition~\ref{prop:cm-T}. At Step~3 compare
\[
   (R_\Pi|_{G_{K'}})^{\oplus a_{\Pi_r}}
       \quad\text{and}\quad
   R_{\Pi_r}^{\oplus a_\Pi}
\]
in the notation of that proof, where $\Pi_r$ is the top cuspidal representation.
The good polynomials have identical multiplicities and the same
argument proves isomorphism. Thus inertia at a principal-series
place still has finite image. In Steps~4--5 divide each trace by
its own multiplicity. This proves the asserted extension, using
the comparison at the prescribed top place in Step~2.

Fix $\sigma$ and take $X$ from Theorem~\ref{th:varmulti} for
$R=R_\Pi$. Use Corollary~\ref{cor:C1-cm} for each $K$, with
disjointness from $X$, and use a fixed prolongation to identify
inertia. Mark just one prolongation of each of the two pairs at
the top. Strong lifting gives a unitary conjugate self-dual cuspidal representation
$\Pi'$ of the same infinite types on the extended embeddings.
Its local fixed space for $J_b$ at $w$ is nonzero by
Corollary~\ref{cor:pc-up}. Proposition~\ref{prop:definite-pair}
gives a definite descent.

Choose the level of
Lemma~\ref{lem:def-free}, using at the two selected places the
fixed levels of Lemma~\ref{lem:bounded-loss}, at $w$ the kernel
level and elsewhere levels fixing vectors, hyperspecial at inert
places. Shrinking an additional split place preserves nonvanishing.
In the resulting space the descended representation has a vector
with eigenvalue $\beta$ under $B$ and with trivial $\Delta$-character,
by taking the corresponding two fixed-space eigenvectors for the
local operators and the parahoric vector at $w$. This gives $x_0$
for the image algebra of Lemma~\ref{lem:bounded-loss}.

For each character $x$ of that algebra choose an automorphic
constituent giving it on the image of $B$. Such a constituent exists
by finite-dimensional diagonalization and the decomposition of the
compact quotient. By the two local tests it is supercuspidal at the
two selected places. By Proposition~\ref{prop:definite-pair} it
lifts to a cuspidal representation $\Pi_x$ with the stated local components, so take
$R_x=R_{\Pi_x}$ and $a_x=a_{\Pi_x}$. Choose $\Pi_{x_0}=\Pi'$.
For every split spherical place $u$ outside the exceptional levels,
the operator of the double coset of $\diag(\varpi_u,1,\ldots,1)$
gives the common integral trace element, by \eqref{eq:sat} with
$j=1$.

At the conjugate place use the inverse double coset since
the component is contragredient. Thus its scalar too is the
corresponding normalized geometric Frobenius trace. The common
set of exceptional places is finite for the finitely many $x$ at
this stage, apart from the density-zero omissions in
Proposition~\ref{prop:cm-T}. This gives item~1 of
Theorem~\ref{th:varmulti}. At $x_0$ the power rule for the good
roots of $\Pi'$ and the same density give item~3, including
when $a_{\Pi'}\ne a_\Pi$.

At $x(\gamma)\ne1$ the selected component at $w$ has the exact
character of \S\ref{sec:pc-types}. Its genericity follows from
cuspidality on the general linear group. By
Proposition~\ref{prop:pc-table} and the principal-series comparison
with multiplicities just proved, item~2 holds with
$t=-a_K(\sigma)$ and $c=0$. Apply Theorem~\ref{th:varmulti} with
Lemma~\ref{lem:bounded-loss} and take the $m$ largest blocks.
\end{proof}

Thus in this two-place setting there is no need to postulate
Galois representations for arbitrary constituents of the full
definite space, nor a uniform multiplicity of the cohomological
systems. The theorem gives upper bounds on the ranks of inertia.
It does not identify the Frobenius operators at arbitrary ramified
places or prove a lifting theorem.

\subsection{Descent and separation with coefficients}
\label{sec:div-sep}

\sectionopening{In this subsection, we include the algebraic
coefficient system in the trace comparison and separate the chosen
local constituents. The conclusion of Corollary~\ref{cor:div-sep} is
used in Section~\ref{sec:first-orbital}.}

We supply the automorphic argument needed at a specified
split prime in the cohomological construction. In particular
we explain the coefficient issue in the proof of
\cite[Thm.~A.5.2(b), pp.~131--132]{CL} and the variation
of the split tests in \cite[pp.~204--205]{HT99}. We first
separate the system attached to a cuspidal representation
by strong multiplicity one for its transfer to the division
algebra. Lemma~\ref{lem:point-speh} applies the same trace
comparison to a residual representation, using discrete
transfer and strong multiplicity one for that transfer.
We use the cited comparisons of traces as external theorems.

Take the following data of \cite[Lemma~8.1, Remark~8.2,
pp.~19--20]{Sch}. Let $F=F^+ B$ with $F^+$ totally real
of even degree over $\Q$ and $B$ imaginary quadratic.
Fix an embedding $B\hookrightarrow\C$ and a real place
of $F^+$. Choose a place $x$ of $F$ over a rational prime
split in $B$ and $n>1$. Let $D$ be the central division
algebra of degree $n$ over $F$, split off $x,x^c$, with
involution $*$ of the second kind and datum $h_0$ as
there.

Write
\[
  G=\{g\in D^\times:gg^*=\nu(g)\in\mathbf G_m\},
  \qquad U=\ker\nu,\qquad
  L=\operatorname{Res}_{F/\Q}\GL_1(D).
\]
Thus $G,U,L$ are groups over $\Q$, and $U$ is the
restriction from $F^+$ of a unitary group. Its signatures
are $(1,n-1)$ and $(0,n)$ at the remaining real places.
It is quasi-split at every finite nonsplit place of
$F^+$. Write $\vartheta(g)=(g^*)^{-1}$ on $L$, which
is the group obtained from $U$ by extension to $B$ and
restriction of scalars. For the similitude group use
$h=h_0^{-1}$ on $\C^\times$. The group $G(\R)$ equals
$\R_{>0}U(\R)$ since the multiplier is positive at the
compact places. The stabilizer for relative cohomology
on $G$ is $\R_{>0}K_{U,\infty}$ with $K_{U,\infty}$
maximal compact in $U(\R)$, as in
\cite[pp.~654--655]{KotSimple}.

We call a representation cohomological for $V$ if its
relative Lie algebra cohomology at infinity with tensor
factor $V$ is nonzero. At a rational prime split in $B$,
choose a place of $B$ above it, and identify
\[
    G(\Q_p)=U(\Q_p)\times\Q_p^\times,\qquad
    L(\Q_p)=U(\Q_p)\times U(\Q_p).
\]
The first isomorphism is the projection to the chosen
factors together with $\nu$; the second identifies the
other factors by $\vartheta$, so that the involution
exchanges the copies. We use this convention at every
split place of $F^+$. At a split matrix pair, equality
in exchange coordinates means a conjugate contragredient
pair in the original coordinates. At the division pair
the identification is the group isomorphism
$D_x^\times\to D_{x^c}^\times$, $g\mapsto(g^*)^{-1}$.
No isomorphism of the two algebras is required.

\begin{lemma}\label{lem:div-parity}
Fix an irreducible algebraic coefficient $V$ on $U$.
For cohomological automorphic representations of $U$
for this coefficient, agreement at almost all rational
primes splitting completely in the normal closure of
$F$ implies common parity of all their nonzero
cohomological degrees. In particular each of their
Euler characteristics is nonzero.
\end{lemma}
\begin{proof}
We give the argument of \cite[Prop.~A.4.3 and
Lemma~A.5.1, pp.~128--131]{CL} for this coefficient.
Extend $V$ to an algebraic representation $\xi$ of
$G$ using
$G_\C=\mathbf G_m\times\prod_{\tau:F^+\hookrightarrow\R}
\GL_n$, choosing the embeddings above the fixed one
of $B$. One may prescribe the same integral exponent
on $\nu$ for both representations. We first verify
the automorphic extension step.

Let $T=\operatorname{Res}_{B/\Q}\mathbf G_m$ act by
scalars, and put $T^1=\ker(N_{B/\Q}:T\to\mathbf G_m)$.
For the given automorphic representation $\lambda$
of $U$ let $\eta$ be its character on $T^1(\A)$.
There is a Hecke character $\mu$ of $B$ with this
restriction and with $\mu_\infty=\xi^{-1}|_{T(\R)}$,
where the inverse denotes the inverse central
character. Indeed on the circle at infinity these
conditions agree by cohomology, since the circle
acts trivially on the tangent space. The image of
$T^1(\A)$ in $J_B^1$ of Lemma~\ref{lem:sim-char}
is the compact image of $b\mapsto b^c/b$ there.

For the equality of images, solve this equation
locally as in that lemma, choosing units almost
everywhere. At unramified inert places one adjusts
the valuation by a rational uniformizer and at split
places one takes one coordinate equal to one. Thus
$\eta$ descends to a continuous character of the
image, since its pullback to $J_B^1$ is continuous
and it kills $T^1(\Q)$. Extend from this compact
image containing the circle by precisely the
finite-index extension in Lemma~\ref{lem:sim-char},
without imposing any additional unit conditions.
Use the prescribed inverse character on the positive
real factor.

For \emph{any} such $\mu$, the representation
$\mu\otimes\lambda$ descends to
$H=T(\A)U(\A)$, an open subgroup of $G(\A)$. Indeed
$H$ is the inverse image under $\nu$ of the idèle
norm subgroup, open by class field theory, and the
product map to $H$ is open. For the latter, locally
the norm on the scalar group is open onto its image
and maps the units onto the units at almost every
prime.

Given a neighborhood of the identity in the
product, first choose its scalar neighborhood small
enough that removing such a scalar from a sufficiently
small element of $G(\A)$ leaves an element in the
prescribed neighborhood whenever the quotient belongs
to $U(\A)$. Then require the multiplier to belong to
the norm of this scalar neighborhood.

By the cyclic
Hasse norm theorem \cite[Ch.~VIII, Thm.~3.1,
p.~234]{CFT},
\[
                   G(\Q)\cap H=B^\times U(\Q).
\]
For an automorphic vector $f$ of $\lambda$ set
$\widetilde f(\gamma z u)=\mu(z)f(u)$ for
$\gamma\in G(\Q)$, $z\in T(\A)$ and $u\in U(\A)$,
and set it to zero off $G(\Q)H$. The intersection
and the common character on $T^1(\A)$ make this
well-defined. The union of cosets and its complement
are open. The extension intertwines the $H$-actions
and is injective by restriction.

This gives an automorphic constituent $\pi$ of $G$
containing $\mu\otimes\lambda$ upon restriction.
More explicitly, the quotient for $G$ is compact
modulo the positive split center and that for $U$
is compact, by anisotropy from the division algebra
as in \cite[\S4, p.~660]{KotSimple} and
\cite[\S4.2, pp.~122--123]{Clo}. The functions just
constructed are smooth and compact-finite, with the
required action on the split center. Finiteness
under the infinitesimal center follows from the
direct sum of the unitary Lie algebra and the
central direction.

Remove the real norm exponent
by a twist through $|\nu|$ to take a nonzero
projection in the discrete Hilbert decomposition,
and undo the twist. The projection intertwines
$H$, hence is injective on the irreducible
representation just constructed. Equivalently one
can use the decomposition of automorphic forms in
\cite[pp.~203--204, 207]{HT99}. At infinity the
relative cochain complexes for $\pi\otimes\xi$ and
$\lambda\otimes V$ identify since the positive split
center belongs to the stabilizer and acts trivially
on the tensor product. This proves occurrence in
the same degrees. At every split rational prime
the $U$-coordinate of $\pi_p$ is $\lambda_p$
because restriction of an irreducible representation
of the displayed direct product to this factor
is irreducible.

We give the field-of-definition detail needed for
\cite[Thm.~1, p.~657]{KotSimple}. For sufficiently
small factorizable level $K$ with $\pi_f^K\ne0$, the
Matsushima formula on p.~655 puts $\pi_f^K$ in the
Hecke module on coefficient cohomology. The latter
is finite-dimensional over a number field of
definition of $\xi$, with its rational double-coset
operators. The image of the level Hecke algebra is
therefore a finite-dimensional algebra over this
field. Its semisimple quotient splits over a finite
extension.

Indeed over the algebraic closure one
can choose matrix units and all the finitely many
coordinates involved lie in a finite extension.
Extending once more if necessary gives a model $M$
of our simple level module. For the full finite
Hecke algebra $\mathcal H$ over that field and
$e=e_K$ recover the absolutely irreducible module by
\[
  P=\mathcal He\otimes_{e\mathcal H e} M,\qquad
  P/\{z:e\mathcal H z=0\}.
\]
The denominator is a submodule, killed by $e$, and
every proper submodule is contained in it since
$eP=M$ is simple and generates.

This construction
commutes with scalar extension: expand an element
in a basis of the extension in the test $e\mathcal Hz=0$.
Simplicity of $\pi_f^K$ follows by generating from one
nonzero vector and averaging by $e$. At good primes the
spherical algebra acts on $M$ by scalars in the same
field, as it does after $\otimes\C$; at the finitely many
others, a further finite extension splits the images of
the local level algebras. The identical construction
locally then supplies the individual local models,
with a choice of vector on each spherical line.
The same construction will also separate finite
local types below.

Now apply \cite[Thm.~1(a),(b), pp.~655--657 and
proof, pp.~663--664]{KotSimple} to each of the two
similitude extensions at one common good prime $p$
split completely in the normal closure of $F$.
Such primes remain after all finite exclusions by
Chebotarev. Their matrix Satake coordinates agree.
On the similitude coordinate the ratio is of finite
order. Indeed the scalar pair $(1,t)\in T(\Q_p)$
has coordinates $(I,t)$, and the two characters
$\mu$ have the same infinity type. Their quotient
has finite image by compactness of the norm-one
idèle class group and triviality at infinity.

The representation of the dual group attached to
the Shimura cocharacter is irreducible
\cite[p.~656]{KotSimple}. The change in the Satake
class is central, hence multiplies its image by
a scalar root of unity. The weight normalization
$p^{\dim\mathrm{Sh}/2}$ is common, the reflex field
being split here. Thus the two nonempty sets of absolute
values of the polynomial roots agree after forgetting
multiplicities.

For a fixed finite part they all
have weights $i+w(\xi)$ with $i$ of one parity,
and each cohomological degree contributes such a
weight by the characteristic polynomial assertion
and Matsushima's formula. The shift $w(\xi)$ is
common. Equality of the absolute values therefore
forces the same parity, without any regularity
condition on the highest weight of $\xi$.
\end{proof}

\begin{lemma}\label{lem:div-arch}
At a complex place let $a_1>\cdots>a_n$ belong
to $(n-1)/2+\Z$, put $\rho_i=(n+1-2i)/2$,
$\lambda=a-\rho$ and write $V_\lambda$ for the
irreducible algebraic module of highest weight
$\lambda$. Use normalized induction $I(a)$ from
the characters $(z/|z|)^{2a_i}$ of $\C^\times$.
In exchange coordinates take the coefficient
$V_\lambda^\vee\boxtimes V_\lambda^\vee$ with the
interchange action. Then the twisted Lefschetz
number of $I(a)$ with this coefficient for the
real form $\mathrm U(r,n-r)$ is nonzero for
either involutive intertwiner. Its absolute value
is $2^n$ for the full Lie algebra relative to
$\mathrm U(n)$, or $2^{n-1}$ on removing the
real split central direction.
\end{lemma}

\begin{proof}
This is the archimedean nonvanishing in
\cite[Prop.~3.5, (3.11)--(3.15), pp.~110--113]{Clo}.
We give a cochain proof to track the signs for
arbitrary $\lambda$. Start with $\vartheta_0(g)
=(\bar g^t)^{-1}$, put $K=\mathrm U(n)$ and
write $T_K$ for its diagonal torus. Then
$\vartheta_0$ fixes $K$ pointwise and acts by
$-1$ on the complexified noncompact tangent
space $\mathfrak p$, the matrices under conjugation
by $K$. It stabilizes $I(a)$ since it reverses
the Borel and preserves each inducing character on
the complex torus.

Here we use the irreducibility
and order independence of unitary induction
as in Lemma~\ref{lem:swap}. On restriction to
$K$ the two coordinates coincide. The relative
cochains are therefore
\[
 \operatorname{Hom}_{K}
 \bigl(\bigwedge^j\mathfrak p\otimes V_\lambda
                \otimes V_\lambda,\ I(a)\bigr).
\]
In the compact model $I(a)|_K$ is induction
from the weight $2a$ of $T_K$. Evaluation at
one identifies the displayed space with the
linear dual of the $2a$ weight space in the
source. Indeed a $T_K$-map $b$ gives the function
$k\mapsto b(kv)$ on a vector $v$.

Evaluate weights on a strictly decreasing diagonal.
In the exterior power the largest possible value
over all degrees is that of $2\rho$, attained
precisely by taking all positive root lines, no
negative ones and an arbitrary wedge of diagonal
vectors. In each $V_\lambda$ the largest value
is attained exactly on the highest line. Since
$2a=2\rho+2\lambda$, equality is necessary in
every factor. Write $d=n(n-1)/2$. We get
$\binom n{j-d}$ cochains, with the usual zero
convention. All the extremal vectors are highest
weight vectors since a positive root operator would
increase the value.

Thus the maps use only the
compact type of highest weight $2a$, which occurs
once in $I(a)$ by the same evaluation argument.
An involutive intertwiner for $\vartheta_0$
acts there by a fixed sign. Interchange acts
trivially on the tensor of highest lines and
$\bigwedge^j\vartheta_0$ contributes $(-1)^j$.
The alternating trace on cochains is consequently
$\pm2^n$, and equals the alternating trace on
cohomology by cancellation of boundaries. With the
split central direction removed the diagonal space
has dimension $n-1$ and the same calculation gives
$\pm2^{n-1}$.

For another signature write the involution as
$\operatorname{Ad}(J)\vartheta_0$ with
$J=\diag(I_r,-I_{n-r})\in K$. With
$W=V_\lambda^\vee$, changing coordinates by
$1\otimes W(J)$ changes interchange to
$(W(J)\otimes W(J))\mathrm{swap}$. The representation
intertwiner becomes $I(a)(J)\mathcal I_0$ for the
original intertwiner $\mathcal I_0$, and the tangent
action acquires $\operatorname{Ad}(J)$. The
additional actions of $J$ on the
argument and value of a $K$-map cancel, by
equivariance. The choice of intertwiner can only
change the overall sign. This proves the assertion.
\end{proof}

Let $C$ be a conjugate self-dual cuspidal
representation of $\GL_n(\A_F)$ with algebraic
infinitesimal character and $C_x$ supercuspidal.
At each complex place above the chosen embedding
of $B$ write $C_\tau=I(a_\tau)$. Indeed $C$
is unitary since conjugate duality negates its
real central exponent. By genericity and
Lemma~\ref{lem:swap} its inducing characters at
a complex place are $z^{a_i}\bar z^{b_i}$ with
$|\Rea((a_i+b_i)/2)|<1/2$ for the real radial exponent.
Both lists consist of distinct elements of
$(n-1)/2+\Z$ by the infinitesimal character, so
$a_i+b_i=0$.

In reading the two lists one uses
normalized induction, as in the infinitesimal
character computation preceding
Proposition~\ref{prop:multiple}. Order $a$ decreasingly
and put
\[
 \lambda_\tau=a_\tau-\rho,\qquad
 A=\sum_{\tau,i}a_{\tau,i},\qquad
 V=\boxtimes_\tau V_{\lambda_\tau}^\vee,
 \qquad \xi=\nu^A\otimes V.
\]
Here $V$ is extended across the similitude coordinate
with exponent zero before twisting. In particular
$A$ is integral. Let $C_D$ be the transfer to $L$.
We use \cite[Thm.~3.3(i),(ii), p.~108]{Clo},
equivalently the cuspidal case of
\cite[Thm.~V.1, pp.~198--200]{HT99}.

The algebra
has just the one division pair and $C$ is square
integrable modulo center at both places by conjugate
duality. Thus $C_D$ agrees with $C$ off the pair,
occurs with multiplicity one, and every automorphic
representation of $L$ agreeing with it almost
everywhere is isomorphic to it. This applies in
particular to $C_D\circ\vartheta$ since the
action off the pair is conjugate inverse transpose
up to inner automorphism.

At good places write $b$ for the map from the
spherical Hecke algebra of $L$ to that of $U$
given by unramified base change. Say that a
representation $\sigma$ of $U$ matches $C_D$
almost everywhere if its spherical character
composed with $b$ is that of $C_D$ off a finite
set. At a split place $b$ is convolution in
exchange coordinates, hence surjective there.

\begin{proposition}\label{prop:div-string}
There exists a $V$-cohomological automorphic
$\sigma$ of $U$ matching $C_D$ almost everywhere.
For \emph{every} such $\sigma$ and at every finite
split place of $F^+$ the two factors of $C_D$ in
exchange coordinates are both $\sigma$ at that
place, including at the division pair.
\end{proposition}
\begin{proof}
Use \cite[Thm.~A.3.1(b), pp.~126--127]{CL}. The
division place is fixed, so no condition on the
test at a split Steinberg place is needed.

Use
at infinity the twisted Lefschetz function and
the associated positive multiple of the ordinary
Euler--Poincaré function of \cite[Cor.~A.1.2,
p.~123]{CL}, using the correction in
\cite[Thm.~5.1, pp.~113--114]{CLcorr} for the twisted
integral and the transfer to the chosen inner form in
\cite[Lemmas~4.4 and 4.6, pp.~31--32]{LabCM}.
We use only the calculation of the
coefficient multipliers on p.~\pageref{step:coeff-multiplier}
in the proof of Proposition~\ref{prop:multiple}. In particular the
twisted multiplier is the trace of the norm on
$V$, and spectral traces are computed with
$V\boxtimes V$ and interchange. The same argument
with the coefficient character multiplies the
common quasi-split transfer, since the character
is constant on stable classes. The ordinary
archimedean trace is a positive constant times
the Euler characteristic with $V$. More explicitly, the
ordinary test is multiplied by $\tr V$ on the group. In
the convention which writes the cohomology with the dual
of the indexing representation, the index is therefore
$V^\vee$ (cf.~\cite[proof of Lemma~4.7, p.~32]{LabCM}).

Here are details of the spectral use of the identity.
Take a finite set $S$ of finite places of $F^+$
containing the division place and all exceptional
places. Use associated functions on $S$. Away
from $S$ vary a spherical function $\varphi^S$
on $L$, with transfer $b(\varphi^S)$, by the
fundamental lemma in \cite[Prop.~1.6.1,
p.~9]{HL}. At fixed levels on $S$ this gives an
identity of finite sums of characters of the
spherical algebra on the $L$ side.

As in
\cite[(4.18)--(4.21), pp.~129--130]{Clo} and
\cite[pp.~130--132]{CL}, on the twisted side
only $\vartheta$-stable classes contribute, with
the trace of the intertwiner on the multiplicity
space included. At infinity a contributing class
has nonzero relative cohomology with the fixed
coefficient, hence prescribed infinitesimal
character. At fixed level the contributing set
is finite as in those formulas. The same finiteness
holds on the ordinary side. More concretely,
the cohomological terms on a compact quotient
modulo the split center lie in finite-dimensional
cohomology at that level.

On the twisted side
use the discrete trace on the quotient by the
single diagonal positive real group $A_{L,\infty}$
as well as $L(\Q)$, with the test integrated
over that real group \cite[\S4.1, pp.~97--98]{LabSt}.
The coefficient is trivial there since the two
exchanged scalar entries have opposite exponents.
The Jacobian of $1-\vartheta$ on its Lie algebra
is two, already included in the comparison constant
one of \cite[p.~127]{CL}. Keep the full local
Lefschetz functions. If the single global split
Lie direction is removed from the cochain
calculation, the answer is divided by two once
by its exterior algebra with involution $-1$
as in \cite[p.~111]{Clo}. We will use only
nonvanishing in this comparison.

First choose the exceptional tests on $L$ so
that the twisted trace of $C_D$ is nonzero.
At a nonsplit place the unitary group is
quasi-split and the algebra split. Thus every
test on the twisted group there has an ordinary
associate by \cite[Lemma~4.1, p.~29]{LabCM}
or \cite[Prop.~1.6.1, p.~9]{HL}. At the good
places the spherical associates are given by the
base change homomorphism
\cite[Thm.~4.2, pp.~29--30]{LabCM}.
For an intertwiner $I$ on the local component,
take a $\vartheta$-stable small compact open $J$
having nonzero invariants.

The Hecke algebra
with unit $e_J$ acts as the full matrix algebra
on those invariants by the simple-module argument
in Lemma~\ref{lem:div-parity} and the proof of
Lemma~\ref{lem:matrix-separation}. Choose a test acting
there as $I^{-1}$. Then the twisted trace is the
positive dimension. At a split place a tensor
$\varphi_1\otimes\varphi_2$ transfers to
$\varphi_1*\varphi_2$, by integration in the
second variable in exchange coordinates
\cite[p.~128]{Clo}. At the division pair this
convolution is on $D_x^\times$.

Its ordinary
transfer to the quasi-split inner form by
\cite[Prop.~1.6.1, p.~9]{HL} therefore serves
for both tests, as required by the definition
of association in \cite[p.~126]{CL}.
The local intertwiner on
a stable pair $\beta\otimes\beta$ can be taken
to be interchange, giving
\[
 \tr\big((\beta(\varphi_1)\otimes
          \beta(\varphi_2))\,\mathrm{swap}\big)
         =\tr\beta(\varphi_1*\varphi_2).
\]
This follows by taking finite matrices on
invariants. Use $\varphi_1=\varphi_2=e_J$ with
$\beta^J\ne0$. In particular this works on the
division factors. The globally induced
intertwiner is a nonzero scalar times the
product of local ones, normalized to fix the
spherical lines off $S$, by multiplicity one
and Schur's lemma. Lemma~\ref{lem:div-arch}
gives the nonzero infinite trace at every factor.

The spherical character of $C_D$ away from $S$
has therefore a nonzero coefficient, since
$C_D$ is alone in its class of agreement almost
everywhere. On the ordinary side the characters
are the compositions with $b$. Isolate the desired
character among the finitely many on both sides.
For each other one choose an algebra element
distinguishing it, then subtract its other value
and divide by the difference. The product has
value one on the desired character and zero on
all the others. Thus some ordinary term has the
desired composition and nonzero Euler characteristic.
This proves existence.

Now fix any $\sigma$ as in the statement.
Enlarge $S$ to include the exceptions for this
$\sigma$ and any desired split places. At the
nonsplit places in $S$ take ordinary averages
over sufficiently small subgroups fixing vectors
of $\sigma$. Here use the reverse direction of
\cite[Lemma~4.1, p.~29]{LabCM}, applicable since
the ordinary group is quasi-split there, to obtain
twisted associates. See also \cite[p.~131]{CL}. At the split places in $S$
take the twisted test $h\otimes e_J$ and ordinary
test $h$, using the product group over these
places, with $J$ small enough to fix vectors
in the split part of $\sigma$.

Vary $h$ in the
algebra with unit $e_J$. The levels and hence
the finite list of possible contributors remain
fixed. Select again the spherical character of
$C_D$ off $S$, on the ordinary side selecting
\emph{all} terms with that composed character.
They agree at almost all completely split
rational primes by surjectivity of convolution.
Their nonzero Euler characteristics have the
same sign by Lemma~\ref{lem:div-parity}.

On the finite list of inequivalent split
representations with $J$-invariants, including
the first half of the split part of $C_D$ if
it has such invariants, choose $h$ acting as the
identity on the module for $\sigma$ and zero on
all the others. This uses the same simple-module
and matrix arguments above. The ordinary
coefficient is nonzero, since all its remaining
terms are positive multiples of the signed Euler
characteristics and $\sigma$ itself contributes.
The twisted side can only come from $C_D$,
and the exchange trace just computed vanishes
unless its split part is the required pair.
This gives the claim with no injectivity
assumption on nonsplit base change.
\end{proof}

\begin{corollary}\label{cor:div-sep}
Put $\omega=\omega_{C_D}|_{\A_B^\times}$.
Choose $\psi$ by Lemma~\ref{lem:sim-char} with
$a=A$, prescribing one orientation $u$ over each
of finitely many rational primes split in $B$.
There exists an automorphic representation
$\pi$ of $G$ cohomological for $\xi$, with
scalar character $\psi^c$ on $T(\A)$ and, at
every rational prime split in $B$, with components
\begin{equation}\label{eq:div-split}
       \pi_p\simeq
        \left(\bigotimes_{w\mid u} (C_D)_w\right)
                        \otimes\psi_u .
\end{equation}
Here the first factors are taken in the $u$-projection
and the last on $\nu$, with $B_u=\Q_p$. The
formula applies with either projection, and $\psi_u$
is unramified in the prescribed ones.

Any other
automorphic representation of $G$ cohomological
for the same $\xi$ with the same components almost
everywhere has all the same split components.
\end{corollary}
\begin{proof}
We have $\omega^c=\omega^{-1}$ by the involution and
$\omega_\infty(z)=(z/\bar z)^A$ by the angular
characters. Moreover $\xi$ on the scalar torus at
infinity is $z^{-A}(z\bar z)^A=\bar z^A$, so
$\mu=\psi^c$ has the required inverse infinity
type. For $\sigma$ of Proposition~\ref{prop:div-string}
let $\eta$ denote its restriction to $T^1(\A)$.
We claim
\[
         \eta(b/b^c)=\omega(b)=\mu(b/b^c)
                       \qquad (b\in\A_B^\times).
\]
The second equality is the character equation.

The first holds at infinity by cohomology, and
at split rational primes by the split description
in exchange coordinates. Indeed the two scalar
entries for $b$ in those coordinates are $b_u$
and $b_{u^c}^{-1}$, contributing the value on
their product. The quotient of the two characters
of $B$ has finite order since its infinity type
is trivial. All but finitely many primes of
absolute degree one in $B$ lie over split primes.
Thus the quotient is trivial by class field theory
and Chebotarev, using the density argument of
Proposition~\ref{prop:cm-T}.

Since $b/b^c$ runs
through $T^1(\A)$ this gives the required agreement.
Apply the extension in Lemma~\ref{lem:div-parity}
to $\mu\otimes\sigma$. The matrix components in
\eqref{eq:div-split} follow from the proposition.
The scalar pair $(1,t)$ above $p$ has coordinates
$(I,t)$ and character value $\psi_u(t)$. This
proves the exact similitude assertion, with
$\psi^c$ on scalars and $\psi$ in the base change
as in \cite[pp.~201--203]{HT99}.

For the final assertion let $\pi'$ be as stated.
Its character on $T(\A)$ agrees with that of
$\pi$ by the same argument with degree-one primes.
We explain the restriction step, since we need
an \emph{automorphic} summand of the restriction.
Choose a nonzero smooth compact-finite form in
$\pi'$. After a finite adelic right translation
its restriction to $U(\A)$ is nonzero. Indeed at
a point of nonvanishing remove the positive real
scalar from the infinite coordinate, leaving an
element of $U(\R)$.

The restricted form generates
a space of automorphic forms of the required
infinite type on $U$. It is smooth, compact-finite
and finite under the infinitesimal center by the
Lie algebra decomposition. Project it nontrivially
onto an irreducible automorphic constituent
$\sigma'$ there. At infinity and at every split
rational prime its types are the restrictions of
$\pi'$ since those restrictions are irreducible.
In particular it is cohomological for $V$.

For almost every rational prime $t$, the unramified
compact subgroups satisfy
$K_{G,t}=T(\Z_t)K_{U,t}$. Indeed remove the unit
multiplier by a scalar unit, possible by
surjectivity of the norm on unramified units.
For the inert case the residue norm is onto
by cyclicity, and on $1+t^i z$ for $i\ge1$ the
norm modulo $t^{i+1}$ is $1+t^i\Tr(z)$.
Surjectivity of the residue trace therefore
lifts a solution successively, and completeness
gives the required unit.
At these primes $\pi_t=\pi'_t$ is spherical
and $T(\Z_t)$ acts trivially by centrality.

Hence the $K_{U,t}$-fixed space in this common
representation is its single spherical line.
The translated form above is fixed by $K_{G,t}$
almost everywhere. The spherical algebra for
$U$ acts on it by the character of that line,
which is also the character on the spherical
line of $\sigma_t$ by the embedding used to
construct $\pi$. Restriction and projection
preserve these eigenvalues. This proves
$\sigma'_t\simeq\sigma_t$ almost everywhere.
In particular no assertion of surjectivity of
$T(\Q_t)U(\Q_t)\to G(\Q_t)$ at inert primes
is needed. Proposition~\ref{prop:div-string}
now gives the desired split components of
$\sigma'$. Together with the scalar character
this determines $\pi'_p$ as in
\eqref{eq:div-split}.
\end{proof}

Applying the corollary to $C=\Pi^\vee$ gives
the descent needed below. For the centered lists
with $a_{\tau,n+1-i}=-a_{\tau,i}$ we have $A=0$,
so $\psi$ has finite order and the matrix highest
weights of $\xi$ are $a_\tau-\rho$. The argument
also applies to lists with successive gaps one.
It uses neither a local parameter of a division
component nor the full statement of global
base change for arbitrary similitude constituents.

\begin{lemma}\label{lem:div-dimension}
Fix the Shimura datum and the algebraic coefficient $\xi$
of Corollary~\ref{cor:div-sep}. Let $\pi_f$ be any finite
part occurring in the cohomology of the canonical Shimura
tower of $G$ with this coefficient. No condition on the
cuspidal or residual origin of $\pi_f$ is imposed.
Let $W_\xi^i(\pi_f)$ be its multiplicity space in
degree $i$, with coefficients extended to
$\overline{\Q}_\ell$ via the fixed identifications. With
$a(\pi_f)$ the signed integer defined by the discrete series
test in \cite[p.~657]{KotSimple}, one has
\begin{equation}\label{eq:div-dimension}
  \sum_i\dim W_\xi^i(\pi_f)=n|a(\pi_f)|>0,\qquad
  \sum_i(-1)^i\dim W_\xi^i(\pi_f)=na(\pi_f).
\end{equation}
In particular every contributing degree has the same parity.
\end{lemma}

\begin{proof}
Fix a sufficiently small factorizable level $K$ with
$\pi_f^K\ne0$ and work over a common number field of
definition as in Lemma~\ref{lem:div-parity}. The multiplicity
spaces at this level for the simple Hecke module $\pi_f^K$
are those of the tower. Indeed taking the $K$-invariants
of the tower gives level $K$ by averaging over the finite
deck groups at smaller normal levels, with characteristic
zero coefficients. On each irreducible summand with these
invariants the level module determines the representation
by the corner argument of the same lemma. Equivalently
one can read the multiplicities directly in Matsushima's
formula \cite[p.~655]{KotSimple}. In particular the
cohomological representation of Corollary~\ref{cor:div-sep}
does contribute.

Apply \cite[Thm.~1(a),(b), pp.~655--657, and proof,
pp.~663--664]{KotSimple}. The datum comes from a division
algebra over $F$ with involution of the second kind and
the specified positive homomorphism $h_0$ with $h=h_0^{-1}$.
Choose one auxiliary rational prime different from $\ell$,
completely split in the normal closure of $F$, outside the
finite exceptional set for this level and its finite Hecke
projector. Part (a) gives $a(\pi_f)\ne0$. The polynomial
$P$ on pp.~656--657 has degree $n$. Indeed at a split prime
the dual group has a single similitude factor in all,
and one rank-$n$ factor for each real place of $F^+$.

The extreme weight specified by
the cocharacter is central in the definite factors. In
the distinguished factor one entry differs by one from
the other $n-1$, by the signature $(1,n-1)$. Its irreducible
representation is the standard representation or its dual
up to a determinant twist, hence has dimension $n$.
The scalar and the weight normalization leave that dimension
unchanged.

By part (b), write $P=\prod_i P_i$ by weights $i+w(\xi)$.
The characteristic polynomial on $W_\xi^i(\pi_f)$ is
$P_i^{|a(\pi_f)|}$. Furthermore $P_i=1$ unless
$(-1)^i=\operatorname{sgn}a(\pi_f)$. Summing degrees
proves both formulas. This argument applies also when
the highest weight has repeated entries.
\end{proof}

\subsection{A source of the comparison and a direct geometric bound}
\label{sec:geo-par}

\sectionopening{In this subsection, we apply the geometric comparison
to the spherical case. Proposition~\ref{prop:sch-sph} gives the
resulting bound with the normalization of Section~\ref{sec:div-sep}.}

We give a version with published geometric theorems. We distinguish
the arguments before the local bijection in \cite{Sch} from the
bijection itself. As in Lemma~\ref{lem:half-weights}, our dependence
on the earlier cohomological results quoted there is of class~(b)
in Section~\ref{sec:range}.

\begin{proposition}\label{prop:sch-sph}
Suppose $F=F^+B$ with $B$ imaginary quadratic and $[F^+:\Q]$ even.
Assume the hypotheses on $\Pi$ of
Proposition~\ref{prop:definite-pair} and that one marked place $x$
lies above a rational prime split in $B$. Then
$(\mathrm U_{\rm mult})$ holds for these cuspidal representations and for the CM
towers used in Theorem~\ref{th:sph-to-par}. In particular the
conclusion of that theorem holds in this setting. It also holds
at a parahoric place $v\nmid l$ for arbitrary $l$, without the
inequality $l>n$, by the direct argument below.
\end{proposition}

\begin{proof}
\proofstep{A spherical calculation}
Let $D$ be any nonarchimedean local field of characteristic zero,
with uniformizer $\varpi$ and residue size $q$. In
\cite[Prop.~2.3, Thms.~2.4--2.6 and the definition
before Thm.~2.7, pp.~7--9]{Sch}
take $\tau$ over a single geometric Frobenius, so $r=1$ there.
Take the spherical unit $h$ with $\GL_n(\OO_D)$ of volume one.
We can take
\begin{equation}\label{eq:unit-test}
 f_{\tau,h}=\mathbf1_{\GL_n(\OO_D)\diag(\varpi,1,\ldots,1)
                                          \GL_n(\OO_D)} .
\end{equation}
Indeed the matching for $r=1$ is ordinary matching over $D$ itself.

The function on the deformation side is supported in the indicated
double coset by definition. At each point in that coset the
level-zero deformation ring is formally smooth and the higher
levels are finite with generic fiber a torsor under
$\GL_n(\OO_D/\varpi^m)$ by \cite[Prop.~2.3]{Sch}. Taking invariants
by the spherical unit in nearby cycles gives the degree-zero
trivial line.

Here are details of that last assertion. In the algebraization
of \cite[Thms.~2.4--2.5 and their proofs]{Sch}, one takes the
sum of the nearby-cycle stalks over the finite inverse image of
the level-zero point. For a finite map this is the stalk at the
point of the nearby cycles of the generic direct image, by proper
base change \cite[Tag 095T]{StProper}. Indeed the two derived
direct images to the base space agree by composition, and
restriction to the special fiber commutes with proper direct
image.

A finite geometric fiber has no higher cohomology.
Over the geometric generic fiber, averaging the direct image
of the constant sheaf for the torsor gives the constant sheaf.
This averaging is a direct summand operation with characteristic
zero coefficients, commuting with nearby cycles. The level-zero
algebraization is smooth at the given point by its formally
smooth completion, so smooth base change
\cite[Tag 0EYU]{StSmooth} gives the claimed line and trivial
Weil action.

The two base changes here are applied first with
torsion coefficients of order a power of a prime different from
the residue characteristic. The finite pushforward and constant
smooth stalk identifications are compatible with reduction and
give the corresponding rational identifications by passage to
the limit. Averaging is done after inverting the coefficient
prime. These identifications are compatible with refinement of
level via the pullback of the constant sheaf. Thus the alternating
trace at level-zero invariants is one, proving \eqref{eq:unit-test}.

In rank one the resulting test on an unramified $\chi$ has
trace $\chi(\varpi)$. In higher rank the trace on a spherical
representation is $q^{(n-1)/2}\sum_i\chi_i(\varpi)$ by
\eqref{eq:sat} with $j=1$. Here we use only the coset count
in that calculation.

\proofstep{Choosing the side of the descent}
In rank one take the character constructed by global reciprocity
above. Suppose $n\ge3$. Put $t=(n-1)/2$. The complex exponents
of Proposition~\ref{prop:definite-pair} give the infinitesimal
character of an algebraic representation. In detail, on a
character of $\C^\times$ write $h$ for its angular exponent
and $z$ for its complex radial exponent. Conjugation sends
$(h,z)$ to $(-h,z)$ and taking the inverse gives $(-h,-z)$.
As the angular exponents are distinct, conjugate self-duality
forces each $z=0$.

The two infinitesimal lists are the shifted
integral list and its negative. The same holds for the dual.
Both components over the division place are square integrable
modulo the center. Apply Corollary~\ref{cor:div-sep}
to $C=\Pi^\vee$ to construct the descent used in
\cite[Thm.~10.5, p.~27]{Sch}. The hypotheses on the division algebra and the
archimedean signatures are those of \cite[\S8, Lemma~8.1]{Sch}.
Write $\pi_f,\xi,\psi$ for the descended finite part, coefficient
and character of $B$ there.

Put
\[
 W=\bigoplus_i W_\xi^i(\pi_f),\qquad
 W_\xi^i(\pi_f)=\operatorname{Hom}_{G(\A_f)}
        \big(\pi_f,H^i_\xi\big),\qquad
 R=(W\otimes\chi_\psi)^{\rm ss},
\]
where $\chi_\psi$ is the Galois character restricted from $B$
with geometric reciprocity, constructed as in the rank-one
argument above. By Lemma~\ref{lem:div-dimension}
only one parity occurs, and $\dim W=an$ for $a=|a(\pi_f)|>0$.
The same sign occurs on the virtual sum and the signed coefficient.

Suppose $v\nmid l$ lies over a rational prime split in $B$,
$v\ne x,x^c$ and the similitude component in the projection $u=v|_B$ is
unramified. For support consisting of unramified lines
$\chi_1,\ldots,\chi_n$, the last assertion of
Theorem~\ref{th:first-powers} gives for every lift $\tau$
of the $j$-th power of geometric Frobenius, $j>0$,
\begin{equation}\label{eq:geo-direct-trace}
          \tr R(\tau)=a\sum_i\bigl(q_v^t\chi_i(\varpi_v)\bigr)^j .
\end{equation}
To apply that theorem take $y=x$ in Lemma~\ref{lem:first-global}.
The hypotheses on the division place, degree, infinitesimal
character and conjugate self-duality have all been checked.
The proof there uses the spherical calculation and definition of
$R$ just given, together with the local calculation of
Section~\ref{sec:first-full}. It uses no other conclusion of the
present proposition.

\proofstep{Varying the rational prime}
The normalized trace $\tr R/a$ is independent of the descent.
Indeed at all but finitely many degree-one places of $F$ the
rational prime splits in $B$ and the formula applies on spherical
components. Their Frobenius lifts and conjugates form a dense
set by Chebotarev, as in Proposition~\ref{prop:cm-T}. Compare
two choices by multiplying by each other's multiplicity.
Continuity gives equality of traces everywhere, and semisimplicity
gives the isomorphism after taking these multiples. We can thus
arrange the unramified similitude component at any one prescribed
split rational prime by
\eqref{eq:div-split}.

For a place $v$ whose rational prime does not split in $B$,
take an imaginary quadratic $B_1$ not in $F$ split at this
rational prime and at the one below $x$. Such fields result
from a negative rational number prescribed to be a square
locally at both primes and to have odd valuation at an
additional odd unramified prime. The CM field $F_1=FB_1$
is quadratic over $F$ with unchanged completions at $v,x$.
It is the compositum of $B_1$ and its maximal real subfield
of even degree.

Strong cyclic base change of $\Pi$ remains
cuspidal by the unchanged supercuspidal at $x$ and the
multiplicity-one theorem preserves conjugate self-duality by
comparison at good places. The angular lists are copied.
Apply the preceding construction using $B_1$. The new
normalized trace and the restriction of the original one
agree on all but finitely many degree-one Frobenius classes
by split base change, hence agree everywhere by the same
argument. This gives \eqref{eq:geo-direct-trace} at the
unchanged completion for the first system as well, interpreted
after dividing out its multiplicity. Neither $x$ nor $x^c$
has unramified line support in this rank.

Consequently for every $v\nmid l$ with the indicated support
the roots of a geometric Frobenius lift on $R$ are
$q_v^t\chi_i(\varpi_v)$ each repeated $a$ times, by the Newton
identities. On any inertia element $g$ the trace is $an$.
Indeed for a geometric Frobenius lift $\Phi$ take the limit
of the traces on $\Phi^{j!}g$ as $j\to\infty$, which are the
same as those on $\Phi^{j!}$, and use $\Phi^{j!}\to1$ in the
profinite group. Apply this also to all powers of $g$ and set
$R_\Pi=R$, $a_\Pi=a$.

Inertia is therefore unipotent. In
Proposition~\ref{prop:monodromy} its finite smooth part is trivial,
since a finite order unipotent matrix in characteristic zero is the
identity. Denote the remaining nilpotent by $N$ and the full
Frobenius by $D_v$. The relation $D_v N D_v^{-1}=q_v^{-1}N$
sends the generalized eigenspace for $\alpha$ into the one for
$q_v^{-1}\alpha$ under $N$. If $\Pi_v$ is spherical then it is
an irreducible unramified principal series by genericity. Thus no
two of its lines differ by $\nu_v$, by
\cite[Thm.~9.7, p.~199]{Zel}. Consequently $N=0$. This proves
actual unramifiedness at every spherical $v\nmid l$, in particular
outside a finite set. All the field and marking conditions persist
in the indicated towers, so this proves the asserted comparison
throughout.

For the direct bound at $J_b$ use Proposition~\ref{prop:pc-table}.
The support consists of unramified lines in unlinked strings of
lengths $h_i$. On each orbit of multiplication by $q_v^{-1}$
index the eigenvalues by integers, so the strings are ordinary
intervals $I_i$ in that orbit, one for each segment. At integer $j$
let $c_j$ count the intervals containing $j$. Then the generalized
eigenspace has dimension $a_\Pi c_j$. On it the rank of $N^m$
is at most $a_\Pi\min(c_j,c_{j+m})$.

The families of intervals
containing $j$ and $j+m$ need not be nested when the points are
far apart. We use all the intervening eigenspaces to obtain the
sharper bound
\[
  a_\Pi\min_{0\le h\le m} c_{j+h}
  =a_\Pi\#\{i:[j,j+m]\subseteq I_i\}.
\]
For the inequality, $N^m$ factors through each intervening
space. For the equality, intervals in the orbit are nested or
disjoint with at least one integer gap, since they are unlinked.
Intervals containing the whole range contribute to every $c_{j+h}$.

Among the others meeting the range take the distinct maximal ones
by inclusion. If there is just one it misses an endpoint, and if
there are at least two there is a gap in the range between
successive maximal ones. If there are none the equality is
immediate. This proves the formula, allowing repetitions.
Summing over starting positions and orbits yields
\[
     \operatorname{rank}N^m
        \le a_\Pi\sum_i\max(h_i-m,0)
        \le a_\Pi\left(n-\sum_{j=1}^m b_j^\downarrow\right).
\]
The last inequality follows by counting the entries in the $m$
largest columns of a table in Proposition~\ref{prop:pc-table},
at most $\min(h_i,m)$ for each $i$. For any inertia element
$\exp(t(\sigma)N)-1$ is a multiple of $N$ in the polynomial
algebra in $N$, giving the stated ranks.
\end{proof}

The direct proof uses the Frobenius spectrum and the monodromy
relation on the global cohomology space at the parahoric place.
The interpolation proof uses only the comparison at spherical
places, including newly spherical places in extensions. Neither
proof identifies the ranks with their upper bounds. For the
globally semisimple attachment in the setting of
Theorem~\ref{th:point-full}, the additional Iwahori
argument there gives the exact monodromy.

\section{Residual images and monomial factors}\label{sec:grp12}

\sectionopening{In this section, we divide the global representation at a tame place, determine residual images and construct an auxiliary monomial factor.}

\subsection{Dividing the global representation at a regular tame place}
\label{sec:regular-tame}

\sectionopening{In this subsection, we use a regular tame local
component to determine multiplicities in the global Galois
representation and prove the irreducibility assertion of
Theorem~\ref{th:marked-irr}.}

When one selected type has a sufficiently large orbit of tame
characters, we can divide the representation on the whole group.
We use a finite order element in place of a Hodge--Tate condition.
We give the argument for disconnected monodromy as well.

\begin{theorem}\label{th:global-power}
Let $R:G\to\GL_{an}(\mathcal L)$ be semisimple and assume every
group element has characteristic polynomial an $a$-th power.
Assume $R(u)$ is diagonalizable with $n$ distinct eigenvalues
$z_1,\ldots,z_n$ and $R(w)$ permutes their eigenspaces in a
single cycle, for some $u,w\in G$. Suppose there are distinct
nonnegative integers $d_1,\ldots,d_n$ with minimum zero such that
for all $c,c'\in\Z_{\ge0}^n$,
\begin{equation}\label{eq:short-weight-relations}
 \sum c_i=\sum c'_i\le 2n,\quad
 \prod z_i^{c_i}=\prod z_i^{c'_i}
 \quad\Longrightarrow\quad \sum d_i c_i=\sum d_i c'_i .
\end{equation}
Then $R$ is a direct sum of $a$ copies of an irreducible representation
of dimension $n$. This representation is irreducible even on
$\langle u,w\rangle$.
\end{theorem}

\begin{proof}
Each eigenspace has dimension $a$. Write $P_i$ for the spectral
projectors and put $T(t)=\sum_i t^{d_i}P_i$. Any homogeneous
polynomial of degree at most $2n$ in matrix entries vanishing
on $R(G)$ vanishes on every word in $R(G)$ and the $T(t)$.
Indeed first substitute independent powers $R(u)^{m_j}$ in the
positions for the $T(t_j)$. In the expansion, each character of
$m_j\in\Z$ is $(\prod_i z_i^{c_i})^{m_j}$ with $\sum c_i$ the
degree of the polynomial. Coefficients after collecting identical
characters in all variables vanish by successive Vandermonde
inversion. By \eqref{eq:short-weight-relations} each collected
group still has one common monomial in the $t_j$ after replacement.
This proves the assertion also for $T(0)$, using $t^0=1$.

Let $H$ be the Zariski closure of the group generated by the
$R(G)$-conjugates of the torus $T(\mathcal L^\times)$. As in
Lemma~\ref{lem:normalpower} it is connected and acts semisimply,
since the $P_i$ are polynomials in $R(u)$ and $R(G)$ normalizes
$H$. The polynomial $f$ of that proof is homogeneous of degree
$2n$, so vanishes on $H$ by the preceding paragraph. The positive
torus evaluation, Vandermonde calculation and highest weight
subtraction there prove that every simple $H$-constituent has
multiplicity divisible by $a$.

Write $P=T(0)$ and $E=\operatorname{im}P$. In the decomposition
into $H$-isotypic summands the $T$-weight zero space $E$ belongs
to a single summand $V\otimes M$, where $V$ is simple, $H$ acts
only on $V$, and $\dim M=a$. Indeed $\dim E=a$ is the sum of the
products of each simple module's zero weight multiplicity for $T$
and its multiplicity in the given representation. Thus $E=L\otimes M$
for a line $L\subset V$, and $P$ on this summand is $p\otimes1$
for a projection $p$ onto $L$.

As $R(G)$ normalizes $H$, every $R(g)$ permutes the isotypic
summands. If it moves this summand then $D_g=P R(g)P|_E=0$.
On the stabilizer $G_1$ write
\[
              R(g)|_{V\otimes M}=A_g\otimes B_g .
\]
Indeed the transport of $V$ by the automorphism of $H$ is equivalent
to $V$ by stability of the summand. After factoring out an intertwiner
on $V$, the remaining action commutes with $H$ and hence acts only
on $M$ by Schur's lemma.

Each $B_g$ is determined up to scalar, and
$B_gB_h$ is proportional to $B_{gh}$. Since any eigenvalue of $A_g$
times the spectrum of $B_g$ occurs in $R(g)$, $B_g$ has at most $n$
distinct eigenvalues. Each nonzero $D_g$ is a nonzero scalar times
$B_g$ in the identification $E\simeq M$. Thus any product of
nonzero $D_g$ is invertible with at most $n$ distinct eigenvalues.

Let $C$ be any such nonempty product extended by zero on the
complementary kernel of $P$. For matrices $D$ let $s_i(D)$ be
the sum of $i$-th powers of all roots of $Q_D$ in the proof of
Lemma~\ref{lem:normalpower}, counted with multiplicity. These are
homogeneous polynomials of degree $i$ by Newton's recursion. The
identities
\[
        \operatorname{tr}(D^i)=a\,s_i(D),\qquad 1\le i\le 2n ,
\]
hold on $R(G)$ and hence for $C$, by the first paragraph.

There are at most $2n$ distinct nonzero numbers among the
eigenvalues of $C$ and roots of $Q_C$. Their powers starting at
one give an invertible Vandermonde matrix after multiplying
each column by its nonzero base. Thus each nonzero eigenvalue of
$C$ has multiplicity divisible by $a$. Since $C$ acts invertibly
on $E$ of dimension $a$, the product on $E$ has a single eigenvalue.

Scale each nonzero $D_g$ to a unipotent $U_g$. For two of them,
$U_g^k U_h$ has one eigenvalue and determinant one for $k\ge0$.
Thus $\operatorname{tr}(U_g^k U_h)$ lies in the finite set $a\mu_a$.
It is a polynomial in $k$ by the binomial theorem applied to $U_g-1$,
so it is constant with value $a$. Consequently $U_g-1$ is orthogonal
under the trace pairing to every $D_h$. These span $P\mathcal A P$
on $E$, where $\mathcal A=\operatorname{span}R(G)$ and $P\in\mathcal A$.

The pairing on the latter corner is nondegenerate. Indeed by
Lemma~\ref{lem:matrix-separation} and its proof, the algebra is a product
of matrix algebras acting on simple modules with multiplicities.
Compression by $P$ gives all endomorphisms of the image on each
simple factor, with trace weighted by the nonzero multiplicity.
Thus $U_g=1$. We have proved $P\mathcal A P=\mathcal L P$.

Finally write the space as the direct sum of $R(w)^i E$,
$0\le i<n$, using the given cycle. Every block of $R(g)$ in
these identifications is the compression of $R(w^{-i}gw^j)$ and
so scalar. Hence $R$ is $a$ copies of the resulting degree-$n$
action. Its $u$-eigenspaces are distinct lines cycled by $w$,
so it is irreducible already on $\langle u,w\rangle$.
\end{proof}

\begin{lemma}\label{lem:no-short}
Let $p$ be prime, $r$ another prime, $q$ of order $p$ modulo $r$
and $\zeta$ a primitive $r$-th root of unity. If $r>(4N)^{p-1}$,
two monomials of equal degree at most $2N$ in
$(\zeta^{q^i})_{0\le i<p}$ have equal value only when all exponents
agree.
\end{lemma}
\begin{proof}
Take $C(X)=\sum_{i=0}^{p-1}(c_i-c'_i)X^i$. It satisfies $C(1)=0$,
$\sum_i|c_i-c'_i|\le4N$ and $C(q)\equiv0\bmod r$. For a primitive
complex $p$-th root $\xi$, the integer $\prod_{j=1}^{p-1}C(\xi^j)$
has absolute value at most $(4N)^{p-1}$. The homomorphism
$\Z[\xi]\to\mathbb F_r$ sending $\xi$ to $q$ kills this product,
so it is zero. Irreducibility of $1+X+\cdots+X^{p-1}$, by Eisenstein
after translation by one, makes $C$ a constant multiple of that
polynomial. Since $C(1)=0$, the multiple is zero.
\end{proof}

\begin{lemma}[Simultaneous choice of marked places]
\label{lem:marked-choice}
Let $F/F^+$ be as in Proposition~\ref{prop:definite-pair} and
$p<p'$ odd primes. For any finite avoidance set and any fixed finite
extension $Y/\Q$, one can select three distinct rational primes $q$
splitting completely in $F$ and $Y$, and for each two primes $r,r'$
of arbitrarily large prescribed lower bounds such that
\[
                \operatorname{ord}_r(q)=p,\qquad
                \operatorname{ord}_{r'}(q)=p'.
\]
All nine primes can be chosen distinct. One may impose also
$q\equiv1\bmod m$ for any fixed positive integer $m$ and an
arbitrarily large lower bound on $q$ depending on the corresponding
$r,r'$.

At each selected place over $q$ there are distinguished
supercuspidal types in the two ranks whose lines after unramified
lifting have characters of orders $r,r'$ on the units.
\end{lemma}
\begin{proof}
Include $\Q(\mu_m)$ and $F$ in a finite Galois enlargement of $Y$.
Choose distinct $r,r'$ unramified in it, sufficiently large, and
congruent to $1$ modulo $p,p'$ respectively, by Chebotarev in
the respective cyclotomic fields. The extension $\Q(\mu_{rr'})$
is disjoint from the enlarged $Y$.

Indeed its inertia groups at
$r,r'$ contain the two respective direct factors of its Galois
group, since the corresponding prime cyclotomic field is totally
ramified by the same Eisenstein argument and the other is unramified
by separable reduction. A subfield unramified at both primes is
thus trivial. Specify arithmetic Frobenius equal to the identity
on the enlarged field and to elements of orders $p,p'$ on these
two factors. Chebotarev \cite[Ch.~VIII, Thm.~7.4, p.~259]{CFT}
provides infinitely many such $q$. Repeat with the growing
avoidance set.

The cyclic construction in
Section~\ref{sec:wild-auxiliary-tensor} applies at the selected split
places using a character of order $r$ of $\mathbb F_{q^p}^\times$,
trivial on a uniformizer, in place of the faithful character
there. Its $p$ conjugates are distinct by the order condition.
Use $r',p'$ for the other rank. The global inducing characters
used to construct the local types require no condition at infinity
beyond Lemma~\ref{lem:char}.
\end{proof}

If desired one can include in $Y$ all extensions of $F$ of bounded
degree unramified outside a fixed finite set. We justify the finiteness
used here below. It is essential that the finite set be fixed
\emph{before} choosing the rational primes.

Indeed \cite[Thm.~8.42, p.~151]{Milne} gives finitely many
isomorphism classes in each degree, and there are finitely many
embeddings of each representative. In particular taking the degree
bound $p'!$, $m$ divisible by $4p^2$ and
$q>p'!rr'(h+1)+1$ for fixed $h$ gives simultaneous splitting
with these numerical conditions. One may prescribe the two local
types at one representative of every split pair over each $q$.

\begin{theorem}[Rank and irreducibility at the selected places]
\label{th:marked-irr}
Let $F,\Pi$ satisfy the hypotheses of
Proposition~\ref{prop:definite-pair}, in rank $p$ an odd prime.
At three marked pairs use the rank-$p$ types of
Lemma~\ref{lem:marked-choice} up to unramified twist, with
$r>(4p)^{p-1}$. For each coefficient prime $l$ in the assertion,
require one pair with $q,r\ne l$ and another with $q\ne l$.
This holds simultaneously for every $l$ if the three $q$ and
the three $r$ are pairwise distinct, since at most one pair
is then excluded. Assume $(\mathrm U_{\rm mult})$ as in
Theorem~\ref{th:sph-to-par} for the fields and markings used below.
Then for every $l$ for which this comparison is available,
\[
              R_\Pi\simeq r_\Pi^{\oplus a_\Pi}
\]
for an irreducible continuous $r_\Pi$ of rank $p$, unique up to
isomorphism.

Its reduction on any stable lattice is absolutely
irreducible. The same conclusions hold over the towers splitting
the three pairs completely. These statements apply in particular
to the fields of Proposition~\ref{prop:sch-sph} with the indicated
choice of rational primes.
\end{theorem}
\begin{proof}
Take a marked place $v$ with $q,r\ne l$ and another marked pair
away from $l$. In the version with the rational splitting
restriction take the selected rational primes split in the fixed
imaginary quadratic field.

We explain the comparison at $v$, which
is initially excluded from the spherical hypothesis. First make a
quadratic step of Lemma~\ref{rank:prescribe} splitting both pairs
completely. Keep one copy of each as the protected pairs and use
a different copy of $v$ for the next step. These markings can be
fixed at the start on the ground field for the first comparison
on good primes. At the spare copy prescribe the unramified degree
$p$ extension, retaining complete splitting at the two protected
pairs. Both lifts stay cuspidal by their singleton supports there,
and both retain the hypotheses on infinite types, self-duality
and sphericity at inert places.

At the prescribed completion the final lift is an irreducible
principal series on the $p$ unitary lines of the distinguished
type, with a common unramified twist. Indeed the downstairs twist
has real exponent zero by unitarity of the central character, and
the unramified lift is the stated series by strong base change.
Its unit characters are pairwise distinct. The normalized version
of Theorem~\ref{th:ps-compat} proved in
Theorem~\ref{th:sph-to-par} therefore gives finite inertia and
the sum of the indicated characters as the normalized trace on
inertia.

As a representation of inertia this is exactly the sum
of these characters each repeated the top multiplicity. To see
this, factor the comparison through the common finite quotient
and use semisimplicity and trace uniqueness. At every step the
original and lifted systems agree after cross multiplication of
multiplicities, by Step~3 of Theorem~\ref{th:ps-compat} on the
dense set of good primes. This comparison uses no principal-series
hypothesis downstairs. The completions in this construction were
unchanged or unramified, so their inertia groups are the same.
Consequently $R_\Pi$ on inertia has just this list with multiplicity
$a_\Pi$. All statements are unaffected by conjugating a chosen
decomposition group.

Let $u$ be an inertia element on which the first character has a
primitive $r$-th root $\zeta$ as value. Then the eigenvalues are
$(\zeta^{q^i})_{0\le i<p}$, using either cyclic ordering of the
orbit. A lift $w$ of arithmetic Frobenius permutes the eigenspaces
transitively by the tame conjugation rule, or equivalently by
equivariance of reciprocity under the unramified Galois action.
The characteristic polynomials on all of $G_F$ are $a_\Pi$-th
powers by the closed condition in Theorem~\ref{th:varmulti} and
density. Lemma~\ref{lem:no-short} with $N=p$ permits $d_i=i$ in
Theorem~\ref{th:global-power}, indexing from zero. This gives the
division, and the resulting representation is continuous since
the proof gives a subrepresentation. Uniqueness follows from
semisimplicity or equality of traces.

For the reduction, all matrices can be taken over a finite
extension of $\Q_l$. Indeed a continuous representation of a
profinite group in $\GL_p(\overline\Q_l)$ has this property.
The countably many finite subextensions cover its matrices
\cite[Prop.~7.64 and Remark~7.65, p.~133]{Milne}, and the inverse images of the corresponding
matrix groups are closed subgroups. By Baire one has nonempty
interior, hence finite index. Adjoin the entries at finitely many
coset representatives. A stable lattice exists by compactness.

The $r$-th roots remain distinct in residue characteristic $l\ne r$
by separable reduction, so the projectors onto the inertia lines,
obtained by Lagrange interpolation in $r_\Pi(u)$, are integral
after harmless extension of scalars. Each image has rank one and
$w$ still permutes the lines in a single cycle after reduction.
Any invariant subspace over an algebraic closure is a sum of
these lines and is zero or the whole space. The same local pair
of elements works after completely split base change. The power
rule on the dense good set also identifies the attachment of a
lift with the restriction whenever that lift is in the family.
\end{proof}

\begin{corollary}[The tensor Galois representation]\label{cor:marked-tensor}
Let $\Pi,\Pi'$ be cuspidal representations in ranks $p,p'$ satisfying
the respective hypotheses of Theorem~\ref{th:marked-irr},
with the three simultaneous choices of Lemma~\ref{lem:marked-choice}.
Arbitrary additional level at other split places is
allowed. Parahoric invariants are required only for
the last, local inequality below.
Take both order bounds large enough for Theorem~\ref{th:marked-irr}
and assume the spherical comparisons there. Put
\[
 N=pp',\qquad k=(p-1)(p'-1)/2,\qquad
 S=r_\Pi\otimes r_{\Pi'}\otimes\epsilon_l^{-k}.
\]
Then $S$ and its reduction are absolutely irreducible.

The same
holds on restriction to the absolute Galois group of any finite
extension having an unchanged completion at a marked place with
$q,r,r'$ prime to $l$. On restriction to $G_{F(\mu_l)}$ it suffices
that at one such place the order of $q$ modulo $l$ be prime to
$pp'$. The latter condition holds for infinitely many $l$, and can
be arranged for any given finite set of coefficient primes before
choosing the markings.

On the common spherical set of the comparison, the geometric roots
of $S$ are $q_v^{(N-1)/2}$ times the pairwise products of the Satake
roots. For any complex conjugation $c$ over $F^+$ there is a
nondegenerate symmetric pairing with
\[
    \langle S(g)v,S(cgc^{-1})w\rangle
          =\epsilon_l(g)^{1-N}\langle v,w\rangle,\qquad g\in G_F .
\]
The multiplier on $G_F$ extends to a totally odd character of
$G_{F^+}$. At a split $v\nmid l$ outside the marks with respective
fixed vectors for parahorics of decreasing block lists $b,b'$,
under Theorem~\ref{th:sph-to-par} for both ranks one has
\begin{equation}\label{eq:marked-hook}
      \dim S^{I_{F_v}}\ \ge\ \sum_j b_j b'_j ,
\end{equation}
where zeros are appended. The same inequality holds under
Proposition~\ref{prop:sch-sph} without a bound on $l$.
\end{corollary}

\begin{proof}
Choose an index with $q,r,r'$ all distinct from $l$ and a second
marked pair away from $l$. By the preceding proof on inertia the
two representations have respective orbits of $p,p'$ characters
of coprime orders $r,r'$. The products are distinct. Indeed equality
of two products makes a character of order dividing both primes
and thus identifies both entries. Frobenius advances both orbits,
hence permutes the product characters transitively by coprimality
of the two lengths. The cyclotomic character is unramified here.

In characteristic zero and after reduction the product lines are
therefore distinct and permuted transitively. This proves absolute
irreducibility by the same projector argument, including at any
unchanged completion. Over $F(\mu_l)$ the extension at this place
is unramified of degree the order of $q$ modulo $l$, since
arithmetic Frobenius acts by the $q$-power on $\mu_l$. The power
of the cycle is still transitive if this degree is prime to $pp'$.

There are infinitely many primes $l\equiv -1\bmod pp'$ by
Chebotarev in $\Q(\mu_{pp'})$. For them $l-1$ is prime to $pp'$.
For an initially prescribed finite set, instead take $m$ in
Lemma~\ref{lem:marked-choice} divisible by all its members and
avoid these primes when making the choices. This verification
does not cover arbitrary coefficient primes chosen later.

The good-root assertion follows from
$(p-1)/2+(p'-1)/2+k=(N-1)/2$. The good roots of $S^c$ and
$S^\vee\otimes\epsilon_l^{1-N}$ agree by conjugate self-duality
of both factors, since the cyclotomic value on geometric Frobenius
is $q_v^{-1}$. The dense comparison and semisimplicity give the
isomorphism as in Step~3 of Theorem~\ref{th:ps-compat}. The resulting
pairing is unique up to scalar by irreducibility. Its transpose
satisfies the same rule, by applying it with $cgc^{-1}$, and
transposing twice gives scalar one. An alternating nondegenerate
form is impossible in odd dimension, hence the sign is positive.
The character $\delta_{F/F^+}\epsilon_l^{1-N}$, with the quadratic
character of $F/F^+$, gives the claimed extension. The identical
argument applies to each single factor with its own rank.

Finally at the parahoric place the two divided representations are
unipotent on inertia and satisfy the corresponding rank bounds by
Corollary~\ref{cor:type-exact}. In Proposition~\ref{prop:monodromy}
take the same surjection $t_0$ for both. Their smooth inertia parts
are trivial and their actions have the form $\exp(t_0(\sigma)N_i)$.
Take an inertia element mapping to a generator of $\Z_l(1)$.
Its powers have dense image under the common parameter, so its
fixed vectors in the tensor are exactly the inertia invariants.
The Tate twist is trivial on this inertia. Apply
Corollary~\ref{cor:type-tensor} to the two actions of this element
to get \eqref{eq:marked-hook}.
\end{proof}

This gives a necessary local bound for a proposed lifting argument.
Even if a weak product is known and has the expected normalized
Galois representation, \eqref{eq:marked-hook} by itself does not
give its automorphic hook. The rank comparison proved above gives
a \emph{lower} bound on the invariant dimension for each parahoric
which occurs. A converse, or an independent argument for the
automorphic local factors, is needed in that direction.

\subsection{Residual image in prime rank}
\label{sec:prime-image}

\sectionopening{In this subsection, we study the residual image in
prime dimension. The criteria in Theorem~\ref{th:prime-image} will be
applied to both factors of a tensor product.}

We give the finite group argument for the selected tame types.
The size of the required prime order is uniform in the coefficient
characteristic. The argument uses a representation supplied by
Larsen and Pink, so the bound here is ineffective.

\begin{theorem}\label{th:prime-image}
For each odd prime $p$ there is an integer $C_p$ with the following
property. Let $k=\overline{\mathbb F}_l$ and $G\subset\GL_p(k)$ be
finite. Suppose $G$ contains a diagonal element
\[
       u=\diag(\zeta,\zeta^q,\ldots,\zeta^{q^{p-1}})
\]
with $\zeta$ of prime order $r>C_p$ and $q$ of order $p$ modulo
$r$. Suppose also that $G$ contains an element cycling the
eigenlines of $u$.

Then either $G$ is monomial in this basis,
or, after a change of basis, for some $Q=l^f\ge23$ one has
\[
  \mathrm{SL}_p(\mathbb F_Q)\ \subseteq G\subseteq
                  k^\times\GL_p(\mathbb F_Q)
 \quad\text{or}\quad
  \mathrm{SU}_p(Q)\ \subseteq G\subseteq k^\times\mathrm U_p(Q).
\]
Here $\mathrm U_p(Q)$ preserves the standard Hermitian form over
$\mathbb F_{Q^2}/\mathbb F_Q$. In the latter two cases write $D$
for the indicated lower group. Then $D$ is perfect, $D/Z(D)$
is nonabelian simple and $G/D$ is abelian of order prime to $l$.
\end{theorem}

\begin{proof}
\proofstep{The uniform test}
Apply \cite[Thm.~0.6, p.~1107]{LP} to the split adjoint group
$\mathrm{PGL}_p$ over $\Z$, of simple type $A_{p-1}$. Fix the
representation $W$ supplied there. One can start with the conjugation action
on $M_p$ over $\Z$. It is faithful on $\mathrm{PGL}_p$ since a matrix commuting with all the matrix units is scalar over
any ring, and one may lift a projective matrix locally for
the faithfully flat topology. By \cite[Prop.~2.3(b) and proof
of Thm.~0.6, pp.~1117--1118]{LP} we can thus take
\[
 W=\bigoplus_i M_p^{\otimes m_i}\otimes
                          (M_p^\vee)^{\otimes n_i}
\]
with a single finite set of exponents. Its pullback to the diagonal
torus of $\GL_p$ has a finite set of weights, each an integral
tuple of sum zero. This one set works in every characteristic.
Indeed in the integral action write the coaction on a basis as
a finite Laurent sum. Comparing coefficients under multiplication
of torus elements shows that the coefficient matrices are pairwise
orthogonal idempotents summing to one, which specialize to the
weight projections. Triviality on scalars gives the zero sums.

In any monomial realization the permutation of the $p$ lines
induced by $u$ is trivial, since $u$ has prime order $r>p$.
These lines must therefore be precisely its distinct eigenlines.

Let $B$ bound the sum of absolute values of each difference of
two such weights. Choose
\[
 C_p\ge\max\{B^{p-1},23^{2p^2},(4p)^{p-1}\}.
\]
Distinct weights remain distinct on $u$. Indeed a difference
$(a_i)$ in the kernel would give $\sum_i a_i q^i\equiv0\bmod r$,
$\sum_i a_i=0$. The cyclotomic norm argument of
Lemma~\ref{lem:no-short} now has bound $B^{p-1}$ and gives all
$a_i=0$. Thus any $G$-invariant subspace of $W_k$ is stable under
the full diagonal torus $T$, since it is the sum of its intersections
with the eigenspaces of $u$. It is consequently stable under the
subgroup generated by $T$ and $G$.

\proofstep{Density in the nonmonomial case}
Write $J=\langle G,T\rangle\subset\GL_p(k)$ and
$\mathfrak d$ for the diagonal matrices. Let $\mathfrak a$ be
the span of $g\mathfrak d g^{-1}$ for $g\in J$. This space is
stable under conjugation by $J$ and closed under brackets. Indeed
for $X\in g\mathfrak d g^{-1}$, $1+tX$ belongs to $J$ for all
but finitely many $t\in k$. For $Y\in\mathfrak a$ the derivative
at zero of $(1+tX)Y(1+tX)^{-1}$ is $[X,Y]\in\mathfrak a$, by
testing linear functionals vanishing on the span. Use bilinearity.

If $\mathfrak a=\mathfrak d$, every $g\in G$ permutes the
simultaneous eigenlines and is monomial. Otherwise a matrix in
$\mathfrak a$ has a nonzero off-diagonal entry. Conjugation by
$T$ has distinct weights on the off-diagonal matrix units and
trivial weight on the diagonal. Thus some $E_{ij}$, $i\ne j$,
belongs to $\mathfrak a$. Index the coordinates modulo $p$ in
the order of the given cycle. Conjugating by powers of that
cycle gives all $E_{i,i+b}$ for a fixed nonzero $b$. Since $p$
is prime, repeated brackets along this cycle give every
off-diagonal unit, by $[E_{ij},E_{jk}]=E_{ik}$ for distinct
indices. Hence $\mathfrak a=M_p(k)$.

This equality implies Zariski density of $J$ even in positive
characteristic. Choose a basis $X_1,\ldots,X_{p^2}$ in the union
of the conjugates of $\mathfrak d$. The polynomial map
\[
                 (t_i)\longmapsto \prod_i(1+t_i X_i)
\]
takes values in $J$ on the open set of invertible factors.
Its linear term at zero is an isomorphism. Thus no nonzero
polynomial on matrices can vanish on this image. Indeed its
lowest nonzero homogeneous term at the identity would remain
nonzero after the invertible linear substitution.

This proves
density and shows that every $G$-invariant subspace of $W_k$
is $\mathrm{PGL}_p$-invariant, since a subspace stabilizer is
closed. By \cite[Thm.~0.6]{LP} the projective image $\bar G$
therefore satisfies
\[
       ((\mathrm{PGL}_p)^F)^{\rm der}\ \subseteq\
             \bar G\ \subseteq\ (\mathrm{PGL}_p)^F
\]
for a Frobenius map $F$ in the sense of \cite[\S3, p.~1120]{LP}.

\proofstep{The two type $A$ forms}
We spell out the passage from that sandwich to matrices. The image
of a maximal torus under $F$ is again a maximal torus. Compose
on the target with an inner automorphism to align the tori. By
\cite[Props.~23.5 and 23.7, pp.~485--486]{MilAG} the pullback
on the character lattice maps roots bijectively up to factors
that are powers of $l$, and determines the isogeny up to conjugation
on the target by a torus element. By ordering the target coordinates
we can arrange positivity.

Indeed evaluate the pulled-back
differences on a strictly dominant cocharacter of the source.
The resulting signs are those of a total ordering, since none
vanishes. The extremal rays of the positive root cone then make
the map a permutation of the simple roots up to those factors.
Two consecutive simple roots have a root as their sum. Their
images must be consecutive with equal factors, since the only
positive roots are sums on contiguous intervals with coefficients
one.

Thus the factor is a common $Q=l^f$, and the permutation
is the identity or reversal. The map is therefore an inner
automorphism followed by the entrywise $Q$-power or its composition
with inverse transpose, absorbing also reversal of the coordinates
into the inner automorphism. We have $f>0$, since a positive iterate
of $F$ is Frobenius over a finite field and cannot be an isomorphism
of varieties.

Write $F=\operatorname{Int}(b)F_0$ with $F_0$ one of these two
maps. It is a finite-field Frobenius on the split or projective
unitary form, respectively. For the latter, descending matrices
from $\mathbb F_{Q^2}$ by the Hermitian involution gives the
action $g\mapsto({}^t g^{(Q)})^{-1}$ on the split group, where
$(Q)$ indicates entrywise powering. Lang's theorem
\cite[Cor.~17.97, p.~383]{MilAG} for this connected form gives
$b=xF_0(x)^{-1}$ in the projective group. Hence conjugation
reduces to $F_0$. Each fixed projective class has a fixed linear
representative.

If $F_0(g)=a g$ on a lift, replace $g$ by $cg$
with $c^{Q-1}=a^{-1}$ or $c^{Q+1}=a$ respectively. These linear
fixed groups are exactly $\GL_p(\mathbb F_Q)$ and $\mathrm U_p(Q)$,
since in the second case $F_0^2$ is entrywise $Q^2$-power.
In particular the parameter $q_F$ of \cite[\S3]{LP} is $Q$ in
both cases. Write $C$ for the corresponding linear group and $D$ for its
determinant-one subgroup. The projective order of $u$ is $r$,
so $r\le |C|\le Q^{2p^2}$. Our choice of $C_p$ gives $Q\ge23$.

\proofstep{The derived group and the lifts}
In the split case elementary transvections generate $D$ by
elimination. In detail a pivot can be made nonzero by addition,
and two-coordinate diagonal matrices with entries $a,a^{-1}$
are products of additions, since
\[
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-a^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
   =\begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}.
\]
Multiply by the inverse of the expression for $a=1$.
Even in $\mathrm{SL}_2(\mathbb F_Q)$ every elementary addition
is a commutator with such a diagonal for $a^2\ne1$, since the
parameter is multiplied by $a^{\pm2}$ under conjugation.
Thus the coordinate copies of $\mathrm{SL}_2$ are perfect.

In the unitary case the two-coordinate special unitary groups
are copies of $\mathrm{SL}_2(\mathbb F_Q)$. In a hyperbolic basis,
rescale the second vector to give Gram matrix
$\left(\begin{smallmatrix}0&z\\-z&0\end{smallmatrix}\right)$
with $z^Q=-z\ne0$. Existence of a hyperbolic basis follows by the
norm and trace argument in Proposition~\ref{prop:definite-pair}
over the residue fields. Since every determinant-one matrix
preserves this alternating matrix under ordinary transpose,
the Hermitian condition amounts to having entries in $\mathbb F_Q$.
These two-coordinate groups generate $D$. Indeed they act
transitively on vectors of any prescribed nonzero norm in their
plane.

Complete each such vector to an orthogonal basis with
prescribed nonzero norm of the complement, using surjectivity
of the finite-field norm. The isometry between the bases can be
adjusted to determinant one by multiplying the complementary
vector by a norm-one scalar. Thus two nonzero coordinates whose
norms have nonzero sum can be reduced to one. For a vector of
norm one with at least two nonzero coordinates, such a pair
exists unless there are at least three nonzero coordinates,
the characteristic is two and all nonzero coordinate norms
are equal.

In this case the first two such coordinates give
a nonzero isotropic vector. In a hyperbolic basis starting with
this vector use $\diag(a,a^{-1})$, $a\in\mathbb F_Q^\times$,
$a^2\ne1$, to change both norms by the same factor $a^2$.
There is now a pair with nonzero sum. Repetition reduces a
unit vector to a coordinate vector, whose position and phase
can be adjusted in a coordinate plane. Applying this to the first
column of an element of $D$ and continuing on its orthogonal
complement proves generation. Hence $D$ is perfect here as well.

In both cases $C/D$ is abelian of order prime to $l$ by the
determinant. Thus the derived group of the projective image of
$C$ is the image of $D$, nonabelian simple by
\cite[Thm.~3.4(a), pp.~1120--1121]{LP}. Its kernel in $D$ is
central and equals $Z(D)$ by simplicity of the nonabelian
quotient. Every element of $D$ can be lifted from its projective
class to $G$ up to a scalar. Commutators eliminate the scalars,
so $D=[D,D]\subseteq G$. Finally $G/D$ is abelian since $G$
is contained in $k^\times C$. It has order prime to $l$ since
the projective quotient does and finite subgroups of $k^\times$
do. This proves the theorem.
\end{proof}

\subsection{The finite group conditions for a tensor}
\label{sec:residual-adequacy}

\sectionopening{In this subsection, we verify the finite group
hypotheses for a tensor product in Proposition~\ref{prop:res-image},
starting from the individual images in Section~\ref{sec:prime-image}.}

Here is the version of adequacy used in this calculation. For a
finite group acting on $V$ over $k=\overline{\mathbb F}_l$ we
ask that
\begin{equation}\label{eq:adequate}
 H^1(G,k)=H^1(G,\operatorname{End}(V)/k1)=0,\qquad
 \operatorname{span}_k\{g|_V:g\in G,\ l\nmid\operatorname{ord}(g)\}
                =\operatorname{End}(V).
\end{equation}
The action on endomorphisms is by conjugation. The spanning condition
implies absolute irreducibility. It also implies the following
projector condition. For each nonzero subspace of endomorphisms
take any nonzero member $X$. By nondegeneracy of the trace pairing
there is an element $g$ of order prime to $l$ with
$\operatorname{tr}(gX)\ne0$. It is diagonalizable, so at least one
of its spectral projections $P$ satisfies $\operatorname{tr}(PX)\ne0$.

For clarity let $U=\operatorname{End}(V)$ and $U^0=\ker\tr$.
The two vanishings in \eqref{eq:adequate} imply $H^1(G,U)=0$.
Indeed subtract a lifted coboundary after projection to $U/k1$,
then use $H^1(G,k)=0$ on the remaining scalar cocycle.
If $l\mid\dim V$, spanning gives $U^G=k1\subset U^0$, so
the exact sequence for the trace gives
\[
  (U^0)^G=k1,\qquad k\hookrightarrow H^1(G,U^0).
\]
In particular the trace-zero conditions of
\cite[Def.~2.3, p.~7]{Tho12} would fail. Proposition~\ref{prop:tw-select}
and Lemma~\ref{lem:any-generators} use the full endomorphism
space and the quotient by scalars as indicated there.

\begin{lemma}\label{lem:plane-adequacy}
Let $n\ge3$ and $Q=l^f\ge23$. Let $D$ be $\mathrm{SL}_n(\mathbb F_Q)$
or $\mathrm{SU}_n(Q)$ on $k^n$. Then
\[
          H^1(D,M_n(k))=H^1(D,M_n(k)/k1)=0,
\]
and the elements of $D$ of order prime to $l$ span $M_n(k)$.
There is no restriction on the prime $l$ relative to $n$.
\end{lemma}
\begin{proof}
A cocycle $c(gh)=c(g)+g\cdot c(h)$ is a coboundary precisely when
the affine action $X\mapsto g\cdot X+c(g)$ has a fixed point.
A point fixed by a subgroup of index prime to $l$ gives a fixed
point for the whole group by averaging its translates over cosets.
In particular we can subtract a coboundary to make a cocycle
zero on any subgroup of order prime to $l$.

First consider $\mathrm{SL}_2(\mathbb F_Q)$ on $M_2(k)$. Make $c$
zero on the split diagonal torus using averaging and put
$u(x)=1+xE_{12}$. The lower left entry of $c(u(x))$ is an additive
function $b(x)$ because conjugation by $u$ preserves that entry.
Equivariance gives $b(t^2x)=t^{-2}b(x)$ for all nonzero $t\in\mathbb F_Q$.
Write $b(x)=\sum_{j=0}^{f-1} b_j x^{l^j}$. Indeed these $f$
polynomials are independent as functions by the degree bound,
and the space of $\mathbb F_l$-linear functions $\mathbb F_Q\to k$
has dimension $f$ over $k$. Thus $b_j\ne0$ would imply
$Q-1\mid 2(l^j+1)$.

For $l\ge3$ the right hand side is at most
$2Q/3+2<Q-1$. For $l=2$ we would have $Q-1\mid 2^j+1$
with $2^j+1\le Q/2+1<Q-1$. This proves $b=0$.
The two diagonal entries are now additive and invariant under
scaling by $t^2$, so they vanish as well. Indeed they vanish on
$(t^2-1)\mathbb F_Q$ for any $t^2\ne1$. The upper right entry is
consequently additive and satisfies $a(t^2x)=t^2a(x)$. In odd
characteristic every element is a difference of squares by taking
the squares of $(y+1)/2$ and $(y-1)/2$.

In characteristic two
every element is a square. Hence $a(x)=x a(1)$.
This cocycle on the upper triangular group is a coboundary, since
conjugating a diagonal matrix by $u(x)$ adds its difference of
diagonal entries times $xE_{12}$. The index of this subgroup is
$Q+1$, as seen on the projective line, so averaging gives vanishing
of $H^1$ for the full two-dimensional group on $M_2(k)$.

Return to $D$ with either coefficient module of the lemma. Let
$T$ be its determinant-one diagonal subgroup. Make a given cocycle
zero on $T$, whose order is prime to $l$. We do not average over
the group permuting the lines. Restrict to a two-coordinate
subgroup $D_{ij}$ of determinant one. By the proof of
Theorem~\ref{th:prime-image} this is $\mathrm{SL}_2(\mathbb F_Q)$
in a suitable basis on the plane in both cases. Its action is
trivial on the other coordinates.

Choose $a$ of order $Q-1$ in
the split case and $Q+1$ in the unitary case, in the respective
groups of diagonal entries. In $T$ put $a$ on $i,j$, $a^{-2}$
on a third coordinate and $1$ elsewhere. This element centralizes
$D_{ij}$, so all values on $D_{ij}$ commute with it, modulo scalars
if those are the coefficients. Since $a\ne1$ and $a^3\ne1$,
this kills all terms between the plane and its complement. Thus
we may use the block diagonal module, possibly modulo scalars.

In the latter case use representatives with entry zero at one
specified diagonal position in the complement. This section is
$D_{ij}$-equivariant. In either case we are left with plane
endomorphisms and trivial modules. The latter have zero first
cohomology by perfectness, and the former were just treated.
It follows that the restriction is of the form $gXg^{-1}-X$,
possibly taken modulo scalars, with $X$ supported on the plane.
As the cocycle is zero on the diagonal of $D_{ij}$, the matrix
$X$ there is diagonal. Indeed a scalar difference supported on
the plane is zero since $n\ge3$, and the two diagonal characters
are distinct.

For each pair set $b_{ij}=X_{jj}-X_{ii}$ for this plane, so
$b_{ji}=-b_{ij}$. On the signed interchange $s_{ij}$ with block
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
the value is $b_{ij}(E_{ii}-E_{jj})$. For distinct $i,j,h$,
$s_{ij}s_{jh}s_{ij}^{-1}$ and $s_{ih}$ differ by an element of
$T$. Their cocycle values therefore agree. Expanding the first
value gives
\[
 \begin{aligned}
   b_{ih}(E_{ii}-E_{hh})
       &= b_{ij}(E_{ii}-E_{jj})+b_{jh}(E_{ii}-E_{hh})
                                    -b_{ij}(E_{hh}-E_{jj})\\
       &=(b_{ij}+b_{jh})(E_{ii}-E_{hh}).
 \end{aligned}
\]
This implies $b_{ih}=b_{ij}+b_{jh}$ also modulo scalars since
$E_{ii}-E_{hh}$ is nonscalar. Take a single diagonal matrix
with entries $0,b_{12},\ldots,b_{1n}$. Its coboundary agrees
on each plane since the differences agree, and hence on $D$, by
the generation proof above, which did not use primality of the
dimension. This proves both vanishing assertions.

Finally let $W$ be the span of the elements of order prime to $l$.
It contains the diagonal projectors by orthogonality of the
distinct coordinate characters on $T$. It is invariant under
conjugation by $D$. The off-diagonal matrix units have distinct
nontrivial weights on $T$. Indeed their exponent differences
$e_i-e_j$ agree on $T$ exactly up to constant vectors modulo
$Q-1$ or $Q+1$, respectively. The difference between two such
vectors has entries of absolute value at most two and sum zero,
so if constant modulo this modulus it is zero.

Conjugating
$E_{ii}$ in a coordinate plane by an elementary addition in the
split case gives a nonzero off-diagonal entry. In the unitary case
use
$\left(\begin{smallmatrix}a&b\\-b^Q&a^Q\end{smallmatrix}\right)$
with $a,b$ nonzero and $a^{Q+1}+b^{Q+1}=1$, possible by surjectivity
of the norm. Projection under $T$ therefore puts each $E_{ij}$
in $W$. This proves spanning.
\end{proof}

\begin{lemma}\label{lem:adequate-product}
Let $\Gamma$ act with finite image on two nonzero $k$-spaces
$V,W$. In a basis of $V$ the first image $A$ lies between $D$
and $k^\times C$ as in Theorem~\ref{th:prime-image}, with
$\dim V\ge3$. Suppose the second image $B$ satisfies
\eqref{eq:adequate}. If some normal subgroup of $\Gamma$ has
nonscalar first image and solvable second image, then the image
on $V\otimes W$ satisfies \eqref{eq:adequate}. The conclusion
also holds after twisting by any finite character.
\end{lemma}

\begin{proof}
Write $L$ for the joint image and $J\lhd L$ for the indicated
normal subgroup's image. Its projection $A_0$ in $A$ contains
$D$. Indeed, for a nonscalar $u\in A_0$ the commutators $[u,d]$,
$d\in D$, are in $A_0\cap D$ and cannot all be scalar. Otherwise
they give a homomorphism from the perfect group $D$ to scalars,
hence are trivial, forcing $u$ scalar by
Lemma~\ref{lem:plane-adequacy}. Simplicity modulo the center
implies $(A_0\cap D)Z(D)=D$ and taking commutators gives the
assertion. Now take sufficiently many successive derived groups
of $J$. The projection to $A$ still contains $D$ and the projection
to $B$ has died. Hence $L$ contains $D\times1$.

Let $K$ be the kernel of $L\to B$. The index of $D\times1$ in
$K$ is prime to $l$. Put $U=\operatorname{End}(V)$,
$U'=\operatorname{End}(W)$. We claim that for either module
\[
                  E=k\quad\text{or}\quad
                  E=(U\otimes U')/k(1\otimes1)
\]
we have $H^1(K,E)=0$. For $k$ use perfectness of $D$ and averaging.
On $D\times1$ the second module is one copy of $U/k1$ and
$\dim U'-1$ copies of $U$, by choosing a vector space basis of
$U'$ starting with $1$. Apply Lemma~\ref{lem:plane-adequacy}
and average over cosets. This works even when $l$ divides one
of the dimensions.

Moreover
\[
          \big((U\otimes U')/k(1\otimes1)\big)^K
                     = (1\otimes U')/k(1\otimes1).
\]
Indeed a representative of an invariant element changes by a
scalar under $K$. These scalars define an additive homomorphism
on $K$ and are zero by the first vanishing. The invariants before
quotienting are $1\otimes U'$ by the matrix spanning assertion for
$D$. After subtracting a coboundary a cocycle on $L$ with values in
$E$ vanishes on $K$.

It is then constant on right cosets of $K$
and its values are $K$-fixed, by normality and the cocycle rule.
Thus it comes from a cocycle for $B$ on $k$ or $U'/k1$ and is a
coboundary. Vanishing descends to the tensor image since a cocycle
there can be pulled back and the same coboundary then works
downstairs.

For spanning, take an element $b\in B$ of order prime to $l$ and
a lift $(g,b)$. Every $(gd,b)$ with $d\in D$ is also a lift.
The prime-to-$l$ elements of $gD$ span $U$. Indeed, up to scalar
this coset consists of matrices of a given determinant in the
split or unitary group. Choose a diagonal matrix of that determinant
by putting it in the first entry. Its translate of $T$ consists
of prime-to-$l$ elements and spans the diagonal matrices.
Conjugation by $D$ preserves the coset, so the last paragraph
of Lemma~\ref{lem:plane-adequacy} applies. Thus the span in the
tensor contains $U\otimes k b$ for every such $b$, which suffices
by the assumption on $B$.

Finally a finite character has order prime to $l$. Adjoining it
to a finite image does not change the two vanishing assertions
since the new kernel has order prime to $l$ and acts trivially
on the modules. Restriction of a cocycle to that kernel gives
the zero homomorphism. Every lift of a prime-to-$l$ element
still has order prime to $l$, and multiplying matrices by nonzero
scalars does not change their span. Passing to the twisted image
gives the claim.
\end{proof}

\begin{proposition}\label{prop:res-image}
Use the hypotheses of Corollary~\ref{cor:marked-tensor}, with
a common marking at which $l\nmid qrr'$, $r>C_p$ and $r'>C_{p'}$.
Let $\Omega$ be $G_F$ or $G_{F(\mu_l)}$. For each factor which
is monomial over $G_F$ assume its image has order prime to $l$
and is absolutely irreducible on $\Omega$. The order condition
is automatic if $l$ exceeds that factor's rank. Then the two
residual images and the residual tensor image on $\Omega$ satisfy
\eqref{eq:adequate}, including after the cyclotomic twist.

In particular when both images are nonmonomial there is no
condition on $l$ beyond the marking requirement.
\end{proposition}
\begin{proof}
By Theorem~\ref{th:prime-image} the subgroup $D$ of a nonmonomial
image remains in the image of $\Omega$, since it is perfect and
the cyclotomic quotient is abelian. Use Lemma~\ref{lem:adequate-product}
with $W$ the trivial line to obtain \eqref{eq:adequate} in this
case.

A monomial group has order prime to $l$ if the dimension is
less than $l$, by its permutation quotient and diagonal kernel.
An irreducible image of order prime to $l$ has the two vanishing
properties by averaging and spans all matrices by the algebra
argument in the proof of Lemma~\ref{lem:matrix-separation}, valid
for that assertion over an algebraically closed field in any
characteristic.

At the chosen place inertia is in $\Omega$ and the twist is
unramified. The joint image contains $(u,1)$ and $(1,u')$ for
the regular elements of Theorem~\ref{th:prime-image}, by the
coprime orders and taking suitable powers. If either factor is
nonmonomial, put it first and apply
Lemma~\ref{lem:adequate-product} with the kernel of the other
factor. In particular in the case of two nonmonomial factors the
joint image contains $D\times D'$ for the two lower groups.

If both are monomial, the joint permutation group on the product
of the two sets of coordinate lines is transitive. Every orbit
projects onto each set by individual irreducibility. The fibers
of each projection have equal size by transitivity on that
factor, so the orbit size is divisible by both $p$ and $p'$.
This forces a single orbit. The marked inertia separates every
tensor line, so a stable subspace is a sum of those lines.
Thus the tensor is irreducible and all image elements have order
prime to $l$. This proves the last case.
\end{proof}

\subsection{Cyclotomic restriction and the permutation field}
\label{sec:tameimage}

\sectionopening{In this subsection, we control permutation quotients
after cyclotomic restriction. The inertia calculation in
Lemma~\ref{lem:inertia-permutation} identifies the possible
ramification.}

Let $K$ be a finite extension of $\Q_l$. For a uniformizer
$\varpi$, write
\[
 \theta_d(g)=\overline{g(\varpi^{1/(l^d-1)})/\varpi^{1/(l^d-1)}}
       \in\mathbb F_{l^d}^{\times},\qquad g\in I_K,
\]
using a single embedding of the algebraic residue field into
$k=\overline{\mathbb F}_l$. The root chosen does not matter because
roots of unity of order prime to $l$ are unramified. The map is
onto by Eisenstein over the maximal unramified extension. For
$d\mid D$ it is $\theta_D^{(l^D-1)/(l^d-1)}$.

Every continuous
character $I_K\to k^\times$ for the discrete topology is a power
of one of these. Indeed wild inertia acts trivially, and each finite
tame inertia quotient is cyclic by
\cite[proof of Cor.~7.59]{Milne}. Taking a common finite quotient
of the character and $\theta_d$ with $l^d-1$ divisible by the
character order proves the assertion.

Call a finite list of such characters \emph{bounded by $h$ up to
twist and duality} if, for a common character $\chi$ and one
common sign $s=\pm1$, all its terms are of the form
\[
         \chi\,\theta_d^{\,s(a_0+a_1l+\cdots+a_{d-1}l^{d-1})},
                  \qquad 0\le a_i\le h .
\]
The levels may vary. We use an integer $h\ge0$. Moving to a
common multiple of the levels repeats the lists of digits.
Changing the residue embedding cyclically rotates each list.

\begin{lemma}\label{lem:inertia-permutation}
Let a finite-image continuous monomial representation of $I_K$
in dimension $n<l$ over $k$ have its characters bounded by $h$
up to twist and duality. If $2h<l-1$, inertia fixes every coordinate
line. The same conclusion holds if the bound is known on $I_{K'}$
for some finite extension $K'/K$ of ramification index prime to $n!$.
\end{lemma}
\begin{proof}
The image has order prime to $l$, by its diagonal kernel and
permutation quotient. Thus it is cyclic.

In the first case take a
common level $D$ also accommodating the twist, and take $g$ with
$\theta_D(g)$ primitive of order $l^D-1$. The eigencharacters
factor through $\theta_D$, so the image of $g$ generates the group.
Identify this primitive value with $\exp(2\pi i/(l^D-1))$ in the
complex roots of unity. This identification concerns only the
multiplicative groups. The eigenvalues lie in a rotated or reflected
arc of length at most $h/(l-1)$ in turns, since
\[
        0\le \frac{\sum_{j=0}^{D-1}a_jl^j}{l^D-1}
                               \le\frac{h}{l-1}.
\]
On a cycle of length $b>1$ the matrix has characteristic polynomial
$X^b-A$, where $A$ is the product of its entries around the
cycle.

Its eigenvalues are a coset of the $b$-th roots of unity,
all distinct. Such a set needs an arc of length at least
$1-1/b\ge1/2$, a contradiction. For the second case the permutation
image has order dividing $n!$ and its kernel contains $I_{K'}$,
of index $e(K'/K)$ in $I_K$. This index formula follows by
dividing $[K':K]$ by the index of the residue Galois groups.
\end{proof}

\begin{proposition}\label{prop:perm-field}
Suppose the marked residual representation of rank $n=p$ or $p'$
over $F$ satisfies the hypotheses of Theorem~\ref{th:prime-image}
at a marking with $l\nmid qr$, using $r$ for its own inertia order.
Here $u$ belongs to the marked inertia image and the cycle belongs
to the marked decomposition group image. In the monomial case let $P$ be the permutation action on those
inertia lines.
\begin{enumerate}
\item In the monomial case restriction of the linear representation
to $G_{F(\mu_l)}$ is reducible exactly when $P$ factors through
$\Gal(F(\mu_l)/F)$.

Then the permutation image is cyclic of order $n$.
If $l>n$, $F$ is unramified at some $v\mid l$, and the condition
of Lemma~\ref{lem:inertia-permutation} holds there, reducibility is
impossible.
\item Let $S$ be a finite set of rational primes. Suppose the
marking splits completely in every extension of $F$ of degree at most
$n!$ unramified outside $S$ at finite places. At each $v\nmid l$
outside $S$ suppose inertia acts with exponent prime to $n!$.
If $l\notin S$, assume also $l>n$ and the condition of
Lemma~\ref{lem:inertia-permutation} at every $v\mid l$.

Then the monomial case is impossible. This assertion includes
$l\le n$ when $l\in S$.
\end{enumerate}
\end{proposition}
\begin{proof}
The marked inertia is in the cyclotomic kernel and distinguishes
the lines. A subspace invariant under that kernel is therefore
a sum of lines. The kernel is normal, and the full group contains
an $n$-cycle, so the orbits of the kernel on the lines have equal
sizes dividing the prime $n$.

Reducibility is equivalent to every
orbit being a singleton. A transitive cyclic permutation group
in degree $n$ is generated by an $n$-cycle. If $F_v$ is unramified
over $\Q_l$, then $F_v(\mu_l)/F_v$ is totally ramified of degree
$l-1$, by the Eisenstein polynomial $((1+X)^l-1)/X$. Hence
inertia there surjects onto the whole cyclotomic quotient and
cannot act trivially on the lines in the reducible case.

For the second assertion let $F_P$ be the field fixed by $\ker P$.
It is Galois over $F$ of degree dividing $n!$. Away from $l$ and
$S$ the order of each permutation in the inertia image divides
$n!$ and is prime to it. At $l$ outside $S$ apply the lemma.
Consequently $F_P$ is unramified at all finite places outside
$S$, so the marked decomposition group acts trivially on the
lines. This contradicts the cycle.
\end{proof}

The exponent hypothesis in part~2 holds at spherical places
with the unramified comparison and at markings with inertia of
prime order greater than $n$, including order one after reduction.
It holds for unipotent inertia when $l>n$, since unipotent matrices
over $k$ have $l$-power order. The splitting requirement can be
imposed by Lemma~\ref{lem:marked-choice} when $F,S$ are given
in advance. After passing to a new base field it must be checked
again if one wishes to use part~2 over that field.

\subsection{An auxiliary monomial factor}
\label{sec:harrisad}

\sectionopening{In this subsection, we adjoin a monomial
representation to the two factors of Section~\ref{sec:residual-adequacy}
and check the required image conditions in Proposition~\ref{prop:three-ad}.}

In congruence arguments the coefficient prime can divide the degree
of an auxiliary induction. In that case one can use an involution
reversing a cycle of length $l$. We give the finite group argument
including the quotient by scalar endomorphisms.

\begin{lemma}\label{lem:dihedral-ad}
Let $B$ be a finite monomial group over $k$ on a set of axes $I$.
Assume its diagonal subgroup separates the axes. The group satisfies
\eqref{eq:adequate} in each of the following cases.
\begin{enumerate}
\item The permutation image is transitive of order prime to $l$.
\item The prime $l$ is odd, $I=\mathbb F_l\times\Z/b\Z$ with
$l\nmid b$, and the permutation image consists of all the maps
\[
              (x,y)\longmapsto(\pm x+a,y+d).
\]
\end{enumerate}
In the second case $B$ is solvable.
\end{lemma}

\begin{proof}
The diagonal kernel $T$ has order prime to $l$. The first case
follows by averaging and irreducibility, since an invariant subspace
is a sum of axes permuted transitively. In the second case the
permutation group $P$ is an extension of the abelian group of
translations by an involution, so is solvable, as is $B$.
The elements with permutation $(x,y)\mapsto(-x+a,y+d)$ have
order prime to $l$, since their permutations do and the kernel
does. Their permutations can take any given axis to any other
one. For a fixed such lift, right multiplication by $T$ and
linear combinations isolate each column by orthogonality of the
distinct diagonal characters. Thus these elements span all
endomorphisms.

For either cohomology problem first kill the cocycle on $T$ by
averaging. It descends to $P$ on the $T$-invariants as in
Lemma~\ref{lem:adequate-product}. For the adjoint quotient these
invariants are the diagonal matrices modulo scalars, by the
separating assumption and averaging. We thus need the two modules
$k$ and $k^I/k\mathbf1$ with $\mathbf1$ the constant function.
Let $\tau$ translate the first coordinate by one and let $s$
negate that coordinate. Then $s\tau s^{-1}=\tau^{-1}$ and the
index of $\langle\tau\rangle$ is $2b$, invertible in $k$.

For
the trivial module a homomorphism has value at $\tau$ equal to
its negative, hence zero. In the other case normalize the cocycle
to vanish on $s$, and lift its value at $\tau$ to $X\in k^I$.
Write $N=1+\tau+\cdots+\tau^{l-1}$. By $\tau^l=1$ we have
$NX=\lambda\mathbf1$. The relation with $s$ says that
$sX+\tau^{-1}X$ is constant. Applying $N$, which kills constants
and commutes with $s$, gives $2\lambda\mathbf1=0$. Thus $NX=0$.
On each orbit of length $l$ the sum of entries of $X$ is zero,
which allows one to solve $X=(\tau-1)Y$ by successive differences
around the orbit. Therefore the cocycle on $\langle\tau\rangle$
is a coboundary, and averaging over cosets proves the claim.
\end{proof}

\begin{proposition}\label{prop:three-ad}
Let $\Gamma=\Omega$ and let $V_1,V_2$ denote the two factors of
Proposition~\ref{prop:res-image}, under its hypotheses. Suppose
$W$ is a finite-image monomial representation of $\Gamma$ of
dimension $c$, with solvable image as in one of the cases of
Lemma~\ref{lem:dihedral-ad}. Let $\Gamma_0$ be the kernel of
the permutation action on the lines of $W$. If there are monomial
$V_i$, suppose the following.
\begin{enumerate}
\item The tensor $V_1\otimes V_2$ remains irreducible on
$\Gamma_0$.

\item Some subgroup of $\Gamma_0$ acts trivially on those
monomial $V_i$ and separates the lines of $W$.
\end{enumerate}
Then each $V_i\otimes W$ and $V_1\otimes V_2\otimes W$ satisfies
\eqref{eq:adequate}, also after any finite twist.
\end{proposition}
\begin{proof}
First tensor together the monomial $V_i$, if any, to obtain
$V_0$. This representation remains irreducible on $\Gamma_0$,
since a proper nonzero stable subspace would yield one for the
original tensor.

On $V_0\otimes W$ a stable subspace splits by
the lines of $W$ by assumption~2. In each summand $\Gamma_0$
acts on $V_0$ up to scalars, so the intersection is zero or the
whole summand. The action on the lines is transitive, proving
irreducibility. In case~1 of Lemma~\ref{lem:dihedral-ad} the
joint image has order prime to $l$. Apply averaging and matrix
spanning.

In case~2 write $A$ for the image on $V_0$, $U=\operatorname{End}(V_0)$
and $P$ for the permutation group on $I$ in that lemma. In the
joint image on $V_0,W$ take the kernel of projection to
$A\times P$. This is a group of order prime to $l$ acting
trivially on $V_0$ and diagonally on $W$. By assumption~2 its
characters on the axes of $W$ are distinct.

Killing the cocycle
on this kernel by averaging leaves a cocycle on a subgroup
$J\subset A\times P$ surjecting onto $P$, on either $k$ or
\[
               U^I/k(1,\ldots,1).
\]
Indeed the invariant endomorphisms are exactly the block diagonal
ones and taking invariants commutes with quotient by the scalar
line by averaging. Here $A$ acts on every entry by conjugation.
As $|A|$ is prime to $l$, $J$ contains $(1,\tau)$, by taking a
power of any lift of $\tau$ killing the first coordinate and
congruent to one modulo $l$.

Its cyclic subgroup has index prime
to $l$ in $J$. A lift of $s$ has order prime to $l$ and inverts
$(1,\tau)$. Kill the cocycle at this lift. The calculation with
$N$ in Lemma~\ref{lem:dihedral-ad} applies verbatim with
$U$-valued entries. The norm of a representative is a constant
scalar matrix, fixed under the extra conjugation, so negation
again forces it to vanish. Successive differences work entry
by entry. The same inversion kills a homomorphism to $k$ on
$(1,\tau)$. Averaging over cosets proves both vanishings, which
descend to the tensor image.

For spanning, for each ordered pair of axes of $W$ choose a lift
of a permutation $(x,y)\mapsto(-x+a,y+d)$ taking the first axis
to the second. Its products on the right by $\Gamma_0$ have
prime-to-$l$ order in the joint image, by their permutation and
the orders of $A$ and of the diagonal kernel in $W$. The matrices
on $V_0$ so obtained span $U$ by assumption~1.

For each such
product we can isolate the block at the given pair by further
multiplication on the right by elements of the separating
subgroup in assumption~2 and character orthogonality. The
nonzero scalar multiplying the block does not affect its span.
All the blocks thus span all endomorphisms. This proof works
also for any nonempty subset of the monomial factors.
If there are none use Lemma~\ref{lem:dihedral-ad} directly for $W$.

Now adjoin one nonmonomial $V_i$ at a time by
Lemma~\ref{lem:adequate-product}. As normal subgroup take the
kernel in $\Gamma$ of the other $V_j$. It has nonscalar image
on $V_i$ by the separated inertia orders and solvable image on
the factors already present, since there only $W$ can contribute
on this kernel. This proves the result.
\end{proof}

For clarity we give the local check of the separation used in
this proposition. Let $M/F$ have degree $c$, with Galois closure
$\widetilde M/F$, and induce a finite-image $k$-valued character
$\theta$ of $G_M$. Assume $\Gamma$ acts transitively on $G_F/G_M$.
Then $\Gamma_0=\Gamma\cap G_{\widetilde M}$. At the chosen
marking let $\mathcal D$ and $\mathcal I$ be the decomposition
and inertia groups. Suppose $\mathcal D$ is transitive on these
cosets, the character on $J=\mathcal I\cap G_{\widetilde M}$
has order dividing $q$, the residue characteristic, and
\[
   g\in\mathcal D\setminus G_M\quad\Longrightarrow\quad
   \theta(g\,\cdot\,g^{-1})|_J\ne\theta|_J .
\]
Here $q\ne l$ and $q$ is prime to $rr'$.

Choose representatives
$g_i\in\mathcal D$. The characters on $J$ of the induced lines
are $\theta(g_i^{-1}\,\cdot\,g_i)$. Equality for $i,j$ would give
invariance under $g_i^{-1}g_j$ since $J$ is normal in
$\mathcal D$, and hence equality of the cosets. Their distinctness
is preserved on the subgroup generated by the $rr'$-th powers
in $J$, as raising to $rr'$ is injective on $q$-th roots. This
subgroup is in $\Gamma_0$ since $\mathcal I\subset\Gamma$, and
it kills both original factors.

The same test works for reduction
of an integral character satisfying the displayed condition in
characteristic zero, since roots of order $q$ remain distinct
modulo $l$. If the Galois closure is linearly disjoint over $F$
from the joint residual field enlarged by $\mu_l$, then
$\Gamma_0$ and $\Gamma$ have the same image on the original
factors, giving assumption~1. Indeed the Galois group of the
compositum is the direct product over $F$. These checks do not
construct a global character with the required weights or prove
a transfer of automorphy.

\subsection{A geometric bound at the coefficient prime}
\label{sec:caruso-image}

\sectionopening{In this subsection, we estimate the tame inertia
weights at the coefficient prime. Theorem~\ref{th:all-image} combines
this bound with the residual image results of Section~\ref{sec:prime-image}.}

The next argument uses the geometric theorems of
Proposition~\ref{prop:sch-sph}. A bound independent of the
auxiliary markings will be important.

\begin{lemma}\label{lem:caruso-bound}
Let $K$ be a finite extension of $\Q_l$ of absolute ramification
index $e$. Suppose $V$ is an $l$-adic representation of $G_K$
over a finite extension of $\Q_l$ which, up to a character twist
and possibly duality, occurs as a subquotient of
$H^j_{\mathrm{\acute et}}(X_{\overline K},\Q_l)$ after scalar
extension. Suppose $X/K$ is smooth proper with a proper semistable
model over $\OO_K$. For every stable lattice of $V$, the characters
on the semisimplification of the residual inertia representation
over $k$ are bounded by $ej$ up to twist and duality in the sense
of Section~\ref{sec:tameimage}.
\end{lemma}

\begin{proof}
By \cite[Thm.~19.2, p.~125]{LEC}, applied over the algebraically
closed field $\overline K$ to the constant flat $\Z_l$-sheaf,
the integral cohomology in degree $j$ is finitely generated and
its reduction modulo $l$ injects into the cohomology with
$\mathbb F_l$ coefficients. Thus the reduction of the lattice given
by the torsion-free quotient is a subquotient of the latter. Scalar
extension of this lattice to a finite coefficient ring of integers
and reduction modulo its maximal ideal just extends the residue
field. For a pair of stable subspaces realizing the given subquotient,
intersect this lattice with the two subspaces and take their quotient.
The intersections are saturated, so this operation still gives
a subquotient on reduction.

The residual composition factors are independent of the chosen
stable lattice. To see this, scale one so that $L'\subset L$ and
write $C=L/L'$. For a coefficient uniformizer $\lambda$ the kernel
of $L'/\lambda L'\to L/\lambda L$ is $C[\lambda]$ and the
cokernel is $C/\lambda C$. These have identical composition
factors by the two exact sequences for multiplication by $\lambda$
on the finite length module $C$. The argument applies directly
on inertia. A continuous character has compact image in the
coefficient field and hence unit values, and a dual lattice reduces
to the dual, so these operations give just the indicated common
twist and sign.

If $ej\ge l-1$, all base-$l$ digits already lie in $[0,ej]$.
Assume therefore $ej<l-1$. Then \cite[Thms.~1.2 and 5.3.1, pp.~3 and 58]{Car}
applies to the \emph{dual} of the mod $l$ cohomology. Its tame
inertia digits are in $[0,ej]$, with fundamental characters
defined by the same uniformizer ratios in \cite[\S5.3, p.~58]{Car}.
Over $k$ the embeddings of each simple constituent's finite field
give the cyclic rotations of its digits. Thus every constituent
of our subquotient satisfies the stated bound, allowing a common
inversion for the dual. This use of torsion cohomology does not
require torsion-freeness of integral cohomology.
\end{proof}

We use only centered arithmetic progressions. Write
$n\ge3$ odd and let the angular list at each complex place $\phi$
be $2d_\phi\rho$ with $d_\phi\ge1$ integral. The list is unchanged
as a multiset on replacing the embedding by its conjugate. Put
\begin{equation}\label{eq:fiber-height}
  m(\Pi)=\sum_{\phi}\sum_{j=1}^n |(d_\phi-1)\rho_j|
        =\frac{n^2-1}{4}\sum_\phi(d_\phi-1),\qquad
  h(\Pi)=2(n-1)+m(\Pi),
\end{equation}
with one embedding per complex place. The first number is
multiplied by the relative field degree on CM base change.

\begin{proposition}\label{prop:geo-height}
Let $F=F^+B$ with $B$ imaginary quadratic and $[F^+:\Q]$ even.
Let $\Pi$ be a unitary conjugate self-dual cuspidal representation of odd rank
$n\ge3$ with the above lists, supercuspidal at a place $x$
over a rational prime split in $B$. Suppose an irreducible
$r_\Pi$ with the normalized good-place rule of
Theorem~\ref{th:marked-irr} is given. Let $w\mid l$ with $l$
distinct from the prime below $x$. Suppose $l$ splits in $B$
and $\Pi_w$ has Iwahori fixed vectors. Then the residual inertia
characters at $w$, after semisimplification on inertia, are bounded
up to twist and duality by
\[
                          e(F_w/\Q_l)\,h(\Pi).
\]
If $\Pi_w$ is spherical one can use a smooth proper model in
Lemma~\ref{lem:caruso-bound}.
\end{proposition}

\begin{proof}
\proofstep{The archimedean coefficient}
Use the division algebra ramified only at $x,x^c$ with unitary
similitude group $G$ of signatures $(1,n-1)$ at one place and
$(0,n)$ elsewhere, as in \cite[Lemma~8.1, p.~19]{Sch} and
\cite[pp.~23--24, Lemma~1.1]{HT99}. Write $\nu$ for the
similitude character. Use the construction of
Corollary~\ref{cor:div-sep} for $\Pi^\vee$ as in the
descent of \cite[Thm.~10.5 and proof, p.~27]{Sch}.
The centered angular lists are unchanged by duality
and the radial exponents vanish by conjugate duality
and distinctness of the angular entries.

We specify which
coefficient is used in its construction, using the numbering
of the public preprint \cite{HT99}. The transfer to the
multiplicative group of the opposite algebra uses
\cite[Thm.~V.1, pp.~198--199]{HT99}. The local components
at both division places are supercuspidal on the split group
by conjugate self-duality, so the discrete-series condition
holds. The resulting representation on the algebra is fixed
by conjugate inverse transpose, by uniqueness away from
$x,x^c$ in that theorem. The infinity representation is unchanged.

Use \cite[Lemma~VI.6, pp.~207--210]{HT99}, taking its $E=B$
and its $u=w|_B$. In the first factor of
\[
      G_{\C}\simeq\mathbf G_m\times\prod_\phi\GL_n
\]
use $\nu$, with the other factors indexed by embeddings over
a chosen embedding of $B$. For the character step use
Lemma~\ref{lem:sim-char} with $\omega$ the central
character of the transferred representation restricted
to the idèles of $B$. The involution gives
$\omega^c=\omega^{-1}$ and the character $\psi$ can
be taken unramified at $u$. Its infinity
exponent is zero since every angular list has sum zero and
the complex parameters are the angular characters.

More
explicitly the two central exponents $a_\phi,b_\phi$ in the
proof on p.~208 are both zero. The highest weights on the
matrix factors of the coefficient $\xi$ are
\[
                         \mu_\phi=(d_\phi-1)\rho .
\]
Indeed the two lists of infinitesimal exponents for the
complex representation are $d_\phi\rho$ and $-d_\phi\rho$,
both giving $d_\phi\rho$ in decreasing order. The proof
on pp.~208--209 matches the infinitesimal character of
$\psi_\infty\times\Pi_\infty^\vee$ with that of
$(\xi\boxtimes\xi)^\vee$ on the two complex factors after
restriction of scalars. Subtracting $\rho$ gives $\mu_\phi$,
unchanged by contragredience since $-w_0\mu_\phi=\mu_\phi$.
The first coordinate of $\xi$ is trivial since the corresponding
coordinate of $\psi_\infty$ is trivial. In particular the choice
of the distinguished complex embedding causes no change to
\eqref{eq:fiber-height}.

By Corollary~\ref{cor:div-sep} and Matsushima's formula,
as in \cite[Thm.~VI.4 and Cor.~VI.5, pp.~206--207]{HT99}
with the split-place rule on pp.~201--202 there, the descent has
finite part $\pi_f$ occurring in the $\xi$-cohomology, with
component at $w$ equal to $\Pi_w^\vee$ and with unramified
$\Q_l^\times$ component. Here the component on the similitude
coordinate is obtained from $\psi_u$ under $B_u=\Q_l$.
This is the prescribed-prime choice in
\cite[Thm.~10.5]{Sch}. These steps are automorphic descent and
the nonvanishing of a multiplicity space. We use no assertion
identifying a parameter on a supercuspidal component.

\proofstep{Occurrence at a suitable finite level}
Use the degree-one identity \eqref{eq:first-good} of
Lemma~\ref{lem:first-global} with $y=x$ and coefficient
prime $l$. For its test place choose an auxiliary good
degree-one place away from $l$ and the division pair, after
the choice of $\pi_f,\xi,\psi$, with unramified similitude
component. The rational prime below it splits in $B$.
The proof of that lemma applies to these multiplicity spaces
and requires only the one supercuspidal pair.

Chebotarev
and equality of traces on the dense set of good degree-one
Frobenius conjugates give
\[
        (W\otimes\chi_\psi)^{\rm ss}
                        \simeq r_\Pi^{\oplus |a(\pi_f)|}.
\]
Indeed the spherical roots on both sides use the factor
$q_v^{(n-1)/2}$ by the calculation of \eqref{eq:unit-test}.
No local parameter has been dualized in this calculation.
Thus up to a single character twist $r_\Pi$ occurs as a
subquotient of some $W^i_\xi(\pi_f)$, $0\le i\le2(n-1)$.
The bound follows from
the complex dimension $n-1$ and Betti comparison
\cite[pp.~58--59]{HT99}.

Choose a level $U$ as in \cite[\S3, pp.~14--15]{TY}, taking
their local prime $p=l$. Use maximal level at $w$ if possible
and Iwahori level there otherwise, with $\Z_l^\times$ on the
similitude coordinate. On the other factors above $l$ take
principal congruence subgroups small enough to fix a vector.
For the self-dual lattice use maximal-order lattices on
the $u$-side and their exact $\Z_l$-duals under the
alternating pairing on the conjugate side. The two sides
are paired perfectly over $\Q_l$, by adjointness of the
conjugate central idempotents.

The integral duals are
stable under the opposite adjoint orders. Taking these
duals includes the codifferent even at ramified places.
Away from $l$ take a sufficiently small level fixing a nonzero
vector, shrinking at a further place to make the level
torsion-free at that place. This is possible by the convergent
matrix logarithm on a sufficiently deep congruence subgroup.
Since passage to the dual preserves fixed vectors by compact
averaging, these choices apply to $\pi_f$.

Evaluation on a
nonzero $U$-fixed vector embeds the multiplicity space in the
cohomology of the canonical finite-level Shimura variety, since
that vector generates $\pi_f$. Here invariants in the tower
give finite-level cohomology by pullback and trace for finite
\'etale level covers, dividing by the degree in characteristic
zero, as in \cite[pp.~56--58]{HT99}.

We use this cohomology as a summand in the cohomology of the
moduli space $X_U$. To separate the two uses of an integral model,
choose an auxiliary rational prime $p_0\ne l$ split completely in
$F$ away from all level, division and lattice exceptions. There
are infinitely many choices by Chebotarev. In particular one may
take $p_0$ odd, with the algebra split, the order maximal and
stable under the positive involution, and a self-dual lattice at
$p_0$.

For the last assertions start with a rational basis and
exclude primes dividing the denominators or discriminants of
the multiplication, involution and pairing. Take hyperspecial
level at $p_0$. Then the full level at $l$ belongs to the
away-from-$p_0$ tower. In this type~A case
\cite[\S\S5--6, pp.~389--393, \S8, pp.~399--400]{Kot92}
identifies the generic fiber over the reflex field with copies
of the canonical variety indexed by $\ker^1(\Q,G)$, compatibly
with this tower and its coefficient sheaves. Here the reflex
field is $F$ by \cite[\S8, p.~20]{Sch}.

At hyperspecial level there is a morphism over $F$ from the
prime-to-$p_0$ moduli problem to the rational isogeny problem.
The determinant condition of \cite[p.~390]{Kot92} is equivalent
in characteristic zero to the trace condition of \cite[p.~56]{HT99}
by Newton identities applied to powers of each endomorphism.
Forget the integral condition on isogenies and take at $p_0$
the orbit specified by the integral Tate lattice and the pairing.
Indeed $p_0$ splits completely. On each pair of conjugate
idempotent summands, choose a basis on one side and the dual
basis on the other, using the matrix units to recover the full
module. All such identifications respecting the pairing up to
a common unit differ by the hyperspecial subgroup. The orbit
is therefore independent of these choices and compatible with
descent and changes of level away from $p_0$.

After extension to $F_{w_0}$ for $w_0\mid p_0$ this morphism
is the isomorphism of \cite[pp.~59--61]{HT99}. Faithful flatness
gives the isomorphism over $F$ at each level, hence also the
identification of the towers giving the coefficient sheaves.
No assertion about the cardinality of $\ker^1$ is needed.
Restrict the resulting
summand in $H^i(X_{U,\overline F},\mathcal L_\xi)$ to $F_w$
before using the integral model at $l$. The descent and level
can be selected before passing to $l$-adic coefficients by the
Betti comparison and its Hecke action \cite[pp.~58--59]{HT99}.
The trace comparison tests primes different from $l$.

\proofstep{Removing the coefficient sheaf with a degree bound}
Let $A\to X_U$ be the universal abelian scheme up to isogeny.
In the defining moduli problem of \cite[pp.~56--57]{HT99}
a level structure trivializes its rational Tate modules up to
the action of $U$ on the underlying vector space of the
division algebra. Passing to successively smaller normal
subgroups of $U$ therefore realizes the rational $l$-adic Tate
module sheaf by this algebraic representation of $G$.

Explicitly,
identifying a fiber by a compatible level, continuation of the
level around a loop replaces it by its composition with the
corresponding element of $U$. The induced action on the fiber is
that element's $l$-component. The similitude sheaf is
$\Q_l(1)$ by the Weil pairing. The first relative cohomology
sheaf is dual to the Tate module by
\cite[Thm.~12.1(a), p.~55]{MilAV}, applied on geometric fibers
in characteristic zero with the canonical maps from multiplication
covers.

Work over a finite splitting field before extending
scalars to $\overline{\Q}_l$. A coefficient lattice stable
under the compact level exists. The orbit of any lattice
is finite since its stabilizer is open, and the sum of
the lattices in this orbit is again a lattice. The algebraic
summand and cohomological projections below are rational.

In the decomposition of $G_{\C}$ above, let $P_\phi$ be the
standard representation on the corresponding matrix factor.
On the underlying algebra the two conjugate summands at $\phi$
are copies of $P_\phi$ and $\nu\otimes P_\phi^\vee$. Indeed
multiplication on a split matrix algebra is the direct sum of
$n$ copies of its column module, using the opposite algebra for
a right action, and the alternating pairing identifies the
conjugate summand with its dual times $\nu$. Thus the first
cohomology sheaf contains the factors $P_\phi^\vee$ and
$P_\phi\otimes\nu^{-1}$ in the coefficient construction.

Write $m=m(\Pi)$. The representation $\xi$ is a summand of
the $m$-fold tensor power of this dual algebra representation
twisted by $\nu^{m/2}$. To see this, at $\phi$ take the tensor
of exterior powers of $P_\phi$ corresponding to the columns of
the partition of positive entries of $\mu_\phi$, and the same
exterior powers of $P_\phi^\vee$. Use the first basis vectors
on the standard side and the last dual vectors on the other
side.

Their tensor is a highest weight vector of weight
$\mu_\phi$. Exterior powers split off tensor powers by
antisymmetrization. There are $m/2$ standard factors in total,
giving exactly the displayed correction for $\nu^{-1}$.
Semisimplicity and highest weight classification
\cite[Thm.~22.2 and Cor.~22.43]{MilAG} apply to this split
reductive group in characteristic zero. This proves the claim,
including $m=0$ with the empty tensor.

For $f:A^m\to X_U$, the $m$-fold fiber power, the relative
K\"unneth decomposition in \cite[\S2, p.~12]{TY} places this
tensor power in $R^mf_*\overline{\Q}_l$. For $m=0$ use the
identity map. The Leray spectral sequence degenerates at its
second page. Indeed simultaneous multiplication by $2$ acts
by $2^j$ on $R^jf_*\overline{\Q}_l$, by the exterior power
description of the fiber cohomology
\cite[Thm.~12.1(b)]{MilAV}. Every differential from the second
page on changes $j$, so is zero. Thus after the twist the
coefficient cohomology occurs as a subquotient of the ordinary
cohomology of $A^m$ in degree $i+m\le h(\Pi)$. This argument
only needs a filtration on the total cohomology.

Finally the maximal-level model over $\OO_{F_w}$ is smooth
projective \cite[\S3, p.~15]{TY} and the Iwahori model is
projective strictly semistable \cite[Prop.~3.4, p.~18]{TY}.
The universal abelian scheme extends over these bases
\cite[\S3, pp.~16 and 20]{TY}. Its fiber powers are smooth
proper over the base models and hence have proper semistable
models, smooth in the first case. Indeed a smooth morphism
\'etale locally adds smooth coordinates to the local equations.
The use of the $l$-adic sheaf was confined to the characteristic
zero generic fiber. In particular we need no extension of that
sheaf as a lisse sheaf in residue characteristic $l$.
Lemma~\ref{lem:caruso-bound} now gives the assertion.
\end{proof}

\begin{corollary}\label{cor:coefficient-transfer}
Suppose $F,\Pi$ satisfy the geometric case of
Theorem~\ref{th:marked-irr} with centered angular lists as above,
and put $n=\operatorname{rank}\Pi$. Let $v\mid l$.
\begin{enumerate}
\item If $\Pi_v$ has Iwahori fixed vectors, on $I_{F_v}$ the
bound of Lemma~\ref{lem:inertia-permutation} is available with
\[
             h=e(F_v/\Q_l)\big(2(n-1)+2m(\Pi)\big)
\]
whenever $l>n$ and $2h<l-1$, in the monomial case.
\item If $v$ is a marking over $q=l$ split completely in $F$,
with orbit of order $r$ on units as in
Lemma~\ref{lem:marked-choice}, the conclusion that inertia
fixes the lines in the monomial case holds for
\[
         l>n,\qquad r>n,\qquad
         2r\big(2(n-1)+nr\,m(\Pi)\big)<l-1 .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
In both cases keep a different marking $x$ with $q_x,r_x$ prime
to $l$. At all extensions used below it is split completely.
Consequently every successive automorphic lift remains cuspidal
by its unchanged supercuspidal component, and the restriction
of $r_\Pi$ remains irreducible by the two local elements at $x$.
The restriction satisfies the normalized comparison for the lifted
cuspidal representation by the good-place power rule. These facts use strong cyclic
lifting, as in Theorem~\ref{th:marked-irr}. Conjugate self-duality
persists by the good-place rule and cuspidal multiplicity one, and
the angular lists are copied.

In the first case choose an imaginary quadratic field $B_1$
split at $l$ and at the prime below $x$, not contained in $F$.
For example take the square root of a negative rational number
which is a square in the two local fields and has odd valuation
at an auxiliary odd prime unramified in $F$, by weak approximation.
Then $F_1=FB_1$ is CM and quadratic over $F$, and has unchanged
completions above $v$ and $x$.

It is the compositum of $B_1$ with
its maximal totally real subfield, still of even degree over $\Q$.
The strong lift is unchanged at those completions, so apply
Proposition~\ref{prop:geo-height} over $F_1$ with $B_1$. The
absolute ramification index is unchanged and $m$ doubles.
Lemma~\ref{lem:inertia-permutation} proves the first assertion.

For the second case $l$ already splits in $B$. Use
Lemma~\ref{rank:prescribe} twice to arrange first the unramified
degree-$n$ extension at $v$, then a totally ramified cyclic
extension of degree $r$ at the resulting place. Both prescriptions
are at split places of CM fields. The latter is possible because
$r\mid q^n-1$. Explicitly take the local class field character
whose restriction to units is one of the $r$-order characters
of the lift and whose value on a uniformizer is one.

This
extension kills the restrictions to units of all the conjugate
characters, since they are powers of the one chosen. The
unramified degree-$n$ step gave unitary lines, and by
Lemma~\ref{lem:B} the second lift has support consisting of their
norm pulls. Those are unramified unitary characters. Their
normalized induction is irreducible since no two differ by the
absolute value, and is spherical. The degree over $F$ is $nr$
and the absolute ramification index at the place is $r$. Apply
Proposition~\ref{prop:geo-height} there. The tame bound is
$r(2(n-1)+nr\,m(\Pi))$, and the inertia index $r$ is prime to
$n!$. Lemma~\ref{lem:inertia-permutation} applies downstairs.
\end{proof}

\begin{theorem}[Uniform residual image with three prescribed primes]
\label{th:all-image}
Fix the geometric fields and ranks of
Corollary~\ref{cor:marked-tensor} and centered steps at infinity.
Fix a finite set $S$ of rational primes including the ramified
primes of $F$ and all primes at most
\[
               \max\{p',\ 1+4(p'-1)+4m_{\max}\},
       \qquad m_{\max}=\max\{m(\Pi),m(\Pi')\}.
\]
Here $m_{\max}$ depends only on the prescribed infinity data.
One can choose three simultaneous markings outside $S$, before
choosing the cuspidal representations or the coefficient prime, with the following
properties.

At each prime of marking require each component over
it to be of the marked type for its rank up to unramified twist
and conjugate duality, or to have Iwahori fixed vectors. The
chosen common pairs themselves must have the marked types.
Outside $S$ and the three rational primes assume Iwahori fixed
vectors everywhere. Throughout retain the geometric cuspidal hypotheses of
Corollary~\ref{cor:marked-tensor}, including sphericity at every
inert place, also outside $S$.
\begin{enumerate}

\item For every $l>p'$ the two residual images on $G_{F(\mu_l)}$
contain the special linear or special unitary lower groups of
Theorem~\ref{th:prime-image}. Their joint image contains the
product of these groups. Both factors and their tensor satisfy
\eqref{eq:adequate} on this Galois group.
\item If all the components required merely to have Iwahori
fixed vectors outside $S$ are spherical, the same conclusions
hold for \emph{every} $l$.
\end{enumerate}
This is a statement about the residual representations. It
does not dispense with any further field or polarization conditions
of a lifting theorem at $l=2$.
\end{theorem}

\begin{proof}
Use Lemma~\ref{lem:marked-choice} with $Y$ containing every
extension of $F$ of degree at most $p'!$ unramified outside $S$
at finite places. Require $r>C_p$, $r'>C_{p'}$, and both greater
than $p'$. Impose the two lower bounds of
Corollary~\ref{cor:coefficient-transfer}(2) on $q$ with the
corresponding orders and steps. This is possible since $r,r'$
are chosen before $q$. Use distinct primes for all nine choices.

Fix $l$ and a common marking with $l\nmid qrr'$. For each rank
apply Proposition~\ref{prop:perm-field}(2) at this marking.
At a place away from $l$ and $S$ with a marked type, inertia in
characteristic zero has exponent dividing the associated prime
order by the unramified lifting argument in the proof of
Theorem~\ref{th:marked-irr}. That calculation applies to any
such place and uses $l\ne q$ for the local comparison.

In
particular one can protect one copy of the place itself and one
copy of a different marking away from $l$ in the split quadratic
step, and use a spare copy of the given place to split its type. The inertia exponent
still divides the given order after reduction, even if the order
equals $l$. In this case we use distinctness at this marking
only in characteristic zero. The protected marking of order
prime to $l$ supplies distinct characters after reduction.
At the other places away from $l$ and $S$, inertia
is trivial in the spherical case and unipotent with $l$-power
exponent after reduction in the Iwahori case by
Proposition~\ref{prop:sch-sph}. Thus under either hypothesis
the exponent is prime to the factorial of the rank.

If $l$ is outside $S$ then $F$ is unramified above $l$.
For Iwahori fixed vectors the first bound in
Corollary~\ref{cor:coefficient-transfer} satisfies $2h<l-1$
by the definition of $S$. At an actual marked type above $l$
use the second bound. Thus all conditions of
Proposition~\ref{prop:perm-field}(2) hold, and neither factor
is monomial. Now use Proposition~\ref{prop:res-image}.
\end{proof}

There are two distinctions concerning uniformity. First, for a
\emph{fixed} prepared pair in this geometric class with sufficiently
large marked orders,
even without the splitting prescription on bounded extensions,
the two images on the cyclotomic kernel are irreducible and the
tensor satisfies \eqref{eq:adequate} for all sufficiently large
$l$. Indeed the nonmonomial case is automatic. For a monomial
factor take $l$ unramified in $F$, above the displayed bound and
away from the finitely many nonspherical rational primes.

Apply
Corollary~\ref{cor:coefficient-transfer}(1) and
Proposition~\ref{prop:perm-field}(1). Second, the bounded-field
exclusion in Theorem~\ref{th:all-image} is uniform in all the
indicated cuspidal representations over the given field, even as their levels vary
within $S$. It does not assert exclusion after a tower chosen
later using the cuspidal representation. A disjointness condition preserving the
joint residual image suffices for a given $l$, as explained after
Proposition~\ref{prop:three-ad}.

\paperpart{Frobenius traces and termination}\label{part:trace}

\section{Termination using one Frobenius step}\label{sec:direct-stop}

\sectionopening{In this section, we use the trace at one geometric
Frobenius to prove Theorem~\ref{th:intro-cyclic}. Retaining inertia
gives the alternative construction of Theorem~\ref{th:intro-trace}.
The first argument requires only a vanishing result. The second
must identify the full Weil character.}

We give a further proof of Lemma~\ref{lem:stop} in all ranks.
Its geometric ingredients come from Harris and Taylor and from
Scholze's proof of the correspondence. We use the construction
of the local test in \cite[\S2]{Sch} and the geometric
formula of \cite[\S\S8--9, Thm.~9.3]{Sch}. The
passage to the selected automorphic trace is proved
below for this application. We need neither
the existence of Scholze's local parameter in Theorem~1.2(a)
nor its compatibility with base change.

The rank drop will follow
from a vanishing statement at \emph{one} geometric Frobenius,
applied over a carefully chosen larger field. The distinguished
$\GL_n(D)$ test is used only at relative residue degree one.
The global comparison itself includes twisted orbital integrals
in absolute degree $[\kappa:\mathbf F_p]$, which can exceed one
\cite[Lemma~7.5 and Thm.~9.3, pp.~17--18 and 25]{Sch}.

Here is the idea. Work provisionally with the whole Galois
multiplicity space in cohomology. Its normalized trace can be
followed up a tower using only split good places. After making
inertia unipotent we can arrange nonzero trace at one Frobenius
by an unramified extension. On the other hand, if the final
local component were still supercuspidal of rank greater than
one, the average of that trace over the lifts of Frobenius
would vanish. We prove the vanishing locally, adapting the
argument of \cite[proof of Thm.~12.1(v), pp.~30--31]{Sch}.
We include the support computation over arbitrary finite extensions
of $\Q_p$ and a direct argument with the Jacquet module.

\subsection{The nonbasic part of the first double coset}

\sectionopening{In this subsection, we compute the contribution from
the nonbasic locus by parabolic descent. Lemma~\ref{lem:first-nonbasic}
explains its vanishing for supercuspidal representations.}

Let $D/\Q_p$ be finite with ring $O$, uniformizer $\varpi$,
residue field $\kappa$ of order $q$, and $n\ge2$. Write
\[
 C=\GL_n(O),\qquad C_m=1+\varpi^m M_n(O)\quad(m\ge1),
 \qquad {\cal B}=C\diag(\varpi,1,\ldots,1)C.
\]
We give $C$ volume one. Write $e_H$ for normalized Haar
averaging over a compact subgroup $H$. Call $g\in{\cal B}$
basic if its reduction is nilpotent. In the deformation
description of \cite[\S2, p.~7 and \S5, p.~13]{Sch} at residue
degree one this means the associated divisible $O$-module is
connected.

Indeed its relative Frobenius is $g$ on the relative
Dieudonn\'e module over $O$ since residue Frobenius acts trivially
on $\kappa$. The \'etale part has invertible Frobenius, while
on the infinitesimal part a power of Frobenius kills the finite
$\varpi$-torsion, as it is connected and finite in characteristic
$p$. These give precisely the invertible and nilpotent blocks
on reduction.

\begin{lemma}\label{lem:first-nonbasic}
If $\pi$ is irreducible supercuspidal on $\GL_n(D)$ and $g\in{\cal B}$
is nonbasic, the operator $e_{C_m}\pi(g)$ is nilpotent on
$V^{C_m}$, where $V$ is the space of $\pi$. In particular the
indicator of $C_m g$ has trace zero on $\pi$.
\end{lemma}
\begin{proof}
Over $\kappa$ factor the characteristic polynomial as $X^d P(X)$,
$P(0)\ne0$. The valuation of the determinant and nonbasicity
give $0<d<n$. Lifting the coprime factors by Hensel's lemma gives
complementary idempotents on the lattice by B\'ezout and
Cayley--Hamilton. Each image is free. By conjugation under $C$,
which normalizes $C_m$, we may take
$g=\diag(A,B)$ with $A^d\in\varpi M_d(O)$ and
$B\in\GL_{n-d}(O)$.

Let $N,\bar N,M$ be the upper block radical, lower block radical
and block diagonal group for this decomposition. Use a subscript
$m$ for intersection with $C_m$, and write $N_j$ for the upper
block with entries in $\varpi^jO$ for any $j\in\Z$. We have
\[
 e_{C_m}=e_{M_m}e_{N_m}e_{\bar N_m},\qquad
 g^{-1}\bar N_m g\subseteq\bar N_m,\qquad g N_mg^{-1}\subseteq N_m .
\]
The first identity follows by block elimination using the
invertible lower right block, which gives a bijection of the
three factors onto $C_m$ also modulo every deeper congruence
subgroup.

The inclusions follow by multiplication by $A$ and
$B^{-1}$ on opposite sides. Since $M_m$ normalizes $N_m$, on
$V^{C_m}$ the operator $T=e_{C_m}\pi(g)$ is therefore
$\int_{M_m} e_{N_m}\pi(sg)\dd s$ with probability measure.
This integral preserves $V^{C_m}$. Each integrand satisfies
$e_{N_m}\pi(sg)e_{N_m}=e_{N_m}\pi(sg)$ by the second
contraction. Consequently on this space
\[
 T^a=\int_{M_m^a}e_{N_m}\pi(s_1g\cdots s_ag)\dd s_1\cdots\dd s_a.
\]
This iteration uses invariance of the integrated operator only.

Write $h=s_1g\cdots s_ag$. The upper diagonal block of $h$ is
divisible by $\varpi^{\lfloor a/d\rfloor}$ since every $d$
consecutive upper blocks of the factors reduce to a product
$\bar A^d=0$. Its lower diagonal block is integral invertible.
Thus $h^{-1}N_mh$ contains $N_{m-\lfloor a/d\rfloor}$ uniformly.
The vanishing of the Jacquet module along $N$ means that every
vector is a finite sum of differences $\pi(u)v-v$ for $u\in N$.
For a basis of the finite dimensional $V^{C_m}$ take a common
$N_j$ containing all the $u$ in these sums.

Its average, and
the average over any compact subgroup of $N$ containing it,
kills that space. Thus $e_{N_m}\pi(h)=\pi(h)e_{h^{-1}N_mh}$
kills it for large $a$. This proves nilpotence. The image of the
coset operator lies in $V^{C_m}$, so its trace is the trace of
$T$ multiplied by the volume of $C_m$.
\end{proof}

\subsection{The basic part and cohomology with supports}

\sectionopening{In this subsection, we study inertia on the cohomology
of the basic locus. We deduce the vanishing used in
Corollary~\ref{cor:first-vanish}.}

Fix a prime $\ell\ne p$ and a lift $\Phi$ of geometric Frobenius.
Under a fixed coefficient identification, take Scholze's function
$f_{\Phi i,e_{C_m}}$ for $i\in I_D$ as the function on the
deformation side itself, as in \eqref{eq:unit-test}. It is zero
off $\mathcal B$. On $\mathcal B$ its value at $\beta$ is
\[
 \tr_{\rm alt}(\Phi i\mid V_{\beta,m}),
\]
where $V_{\beta,m}$ denotes the complex of nearby cycles at
level $m$, summed over the geometric points above the
level-zero point. Here $\tr_{\rm alt}$ takes the alternating
trace on cohomology.

Indeed $e_{C_m}^\vee=e_{C_m}$ for the
transpose-inverse operation of \cite[\S2]{Sch}. At any deeper
level the generic covering down to level $m$ is a torsor under
the intervening finite group. As in the proof of
\eqref{eq:unit-test}, finite pushforward and taking that group's
invariants give the level-$m$ complex. The algebraizations can
be taken together by starting with the larger truncation and
taking both normalizations of its level-zero space. On completion
these give the two level spaces by the argument in
\cite[proof of Thm.~2.4, pp.~7--8]{Sch}. In particular, by
\cite[Thms.~2.4--2.5, pp.~7--8]{Sch}, the displayed value is constant on
each $C_m$ double coset, with the same finite partition for all
$i$.

We use $\operatorname{Av}_{i\in I_D}$ to mean a normalized sum on
any finite quotient through which the trace function factors.
Such a quotient exists by Proposition~\ref{prop:monodromy}.
Indeed the filtration by kernels of powers of the nilpotent is
Weil stable and on each graded piece the inertia action factors
through a finite group. One can use the same quotient for all
double cosets by finiteness. This prescription avoids integrating
arbitrary $\ell$-adic functions against a real measure.

Suppose $\beta$ basic. The geometric fiber consists of one point
by \cite[Prop.~5.1(i), p.~13]{Sch}, since the \'etale quotient
is zero. The point is rational over $\kappa$, which is perfect.
Take the level-$m$ algebraization $X$ over $O$ just described,
let $Y$ be its strict localization at this geometric point and
write $Y_\eta=Y[1/\varpi]$ over the maximal unramified extension
$D^{\ur}$, $Y_{\bar\eta}=Y_\eta\otimes_{D^{\ur}}\overline D$.

\begin{lemma}\label{lem:first-inertia}
In this situation
\begin{equation}\label{eq:first-inertia}
 (1-q)\operatorname{Av}_{i\in I_D}
       \tr_{\rm alt}(\Phi i\mid V_{\beta,m})
  =\tr_{\rm alt}\bigl(\Phi\mid R\Gamma(Y_\eta,\Q_\ell)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
This is the stalk form of \cite[Lemmas~7.7 and 8.1, pp.~15--17]{SchCurve}.
We spell out the descent and the sign. For $\Lambda_j=\Z/\ell^j$
the geometric stalk is $R\Gamma(Y_{\bar\eta},\Lambda_j)$ by
\cite[(1.4), p.~86]{IllNear}, and its cohomology is finite by
the constructibility theorem recalled at the end of \S1.2 there.
The hypothesis holds because $X$ is of finite type over the
trait and the coefficient order is invertible there.
For each $\Lambda_j$ the formal and algebraic stalks agree by
Berkovich's comparison \cite[Thm.~3.1, pp.~374--375]{BerkII}
for the completion along the finite closed subscheme of
the special fiber specified by the algebraization.
Passing to the inverse limit
and inverting $\ell$ gives the comparison of
\cite[Thm.~2.5 and its proof, p.~8]{Sch}.

The map $Y_{\bar\eta}\to Y_\eta$ is the base change of the Galois
cover with group $I_D$. The continuous Hochschild--Serre
sequence \cite[Thms.~2.2 and 3.3, (3.1), pp.~215--217]{JannCont}
therefore computes the right side from the continuous cohomology
of $I_D$ on the geometric cohomology groups. In detail, the
systems of finite geometric groups satisfy Mittag--Leffler.
At finite level the inertia cohomology groups are also finite
and vanish above degree one. Indeed the kernel of the surjection
$t_0:I_D\to\Z_\ell(1)$ in Proposition~\ref{prop:monodromy} has
only finite quotients of order prime to $\ell$, so taking its
invariants is exact by finite averaging on each orbit.

For $\Z_\ell$ with topological generator $u$ the kernel and
cokernel of $u-1$ compute invariants and degree one, the latter
by evaluating a cocycle on $u$. This two-term functor on
discrete $\ell$-primary modules is effaceable in degree
one by embedding the module in continuous functions on
$\Z_\ell$ with translation action. A locally constant function
there has a discrete antiderivative on a sufficiently large
cyclic quotient, since after enough repetitions the sum over
a period is zero.

The snake lemma gives the long exact sequence, so this computes
the derived functors and there are no higher groups. The
arithmetic cohomology with each $\Lambda_j$ is finite, so
$\varprojlim^1=0$. Each geometric limit is a finitely generated
$\Z_\ell$-module: by
$0\to\Lambda_j\xrightarrow{\ell}\Lambda_{j+1}\to\Lambda_1\to0$
and exactness of $\varprojlim$ on finite groups, its reduction
mod $\ell$ embeds into cohomology mod $\ell$, and lifts of
generators generate by successive approximation.
Inverting $\ell$ commutes with continuous
cochains here by compactness of the source and boundedness
of denominators. All comparisons respect Frobenius.

By additivity of alternating traces in the spectral sequence
and along the filtration by kernels just used,
it suffices to take a single module $W$ with finite inertia.
Then the two groups are $W^{I_D}$ and $W^{I_D}(-1)$.
Indeed after taking the prime-to-$\ell$ kernel invariants
the generator acts through a finite cyclic group. Its nontrivial
eigenspaces have zero kernel and cokernel for $u-1$. On the
invariant subspace degree one is continuous homomorphisms from
$\Z_\ell(1)$, giving the indicated twist. Geometric Frobenius
on $\Q_\ell(-1)$ is $q$. Finally averaging the inertia action
projects onto $W^{I_D}$ and commutes with $\Phi$, giving
\eqref{eq:first-inertia}.
\end{proof}

\begin{proposition}\label{prop:first-basic}
Let $\mathcal P_m$ be the finite poset of direct summands of
$A=(O/\varpi^m)^n$, including $0$, ordered by inclusion. Define
$\mu(0)=1$ and $\mu(H)=-\sum_{J<H}\mu(J)$ for $H\ne0$.
For every basic $\beta$ we have
\begin{equation}\label{eq:first-basic}
 \operatorname{Av}_{i\in I_D} f_{\Phi i,e_{C_m}}(\beta)
 =\frac{1}{1-q}\sum_{H\in\mathcal P_m}\mu(H)\,q^{\operatorname{rank}H}.
\end{equation}
In particular this number is independent of $\beta$.
\end{proposition}

\begin{proof}
Use $X,Y$ as above. The elements $a\in A$ give sections of
the pullback of the finite truncated group on the level-zero
algebraization. In fact the generic trivialization gives these
sections on inverting $\varpi$. They extend over the normalization
by integrality, since the coordinates on the finite group are
integral over the base, and the group relations extend by
flatness. This is the normalization construction of
\cite[Thm.~2.4, pp.~7--8]{Sch}. Write $Z_H\subset Y$ for the
closed locus where all the sections indexed by $H$ are zero,
so $Z_0=Y$. Each $Z_H$ is stable under Frobenius since the
elements of $A$ are constant and the sections are defined before
strict localization.

The completed strict local ring is the full Drinfeld level
deformation ring over the completed maximal unramified base,
by \cite[Prop.~2.3, Thm.~2.4 and Prop.~5.1]{Sch}. We use
connectedness and height $n$. Indeed for the Noetherian local
ring $R$ at the given point,
\[
 \widehat{R^{\rm sh}}\simeq
 \widehat{(\widehat R)^{\rm sh}}
\]
by \cite[Lemma~15.47.3]{StHens}. Modulo each power of the
maximal ideal, a finite separable extension of the residue
field is realized by the corresponding unramified extension
of the base. This follows from \cite[Lemma~10.153.7]{StEt}
since each Artinian local quotient is henselian.
The coordinate $x_a$ of each section
is the universal level coordinate in a parameter on the formal
module. Indeed the sections agree on the generic fiber of the
completion by the definition of the level cover and therefore on
the completion by flatness. Apply Drinfel'd
\cite[\S4B, Props.~4.3(1)--(3) and 4.4, pp.~572--573 of the translation]{DrEll}
with height $h=n$ and level index $m\ge1$ (his $n$).
For the product formula see also
\cite[\S3, (3.1), p.~4]{StrLev}.

The $x_a$ for any basis of $A$ form a regular system of parameters,
and
\begin{equation}\label{eq:first-product}
 \prod_{b\in A[\varpi]}(T-x_b)=u(T)[\varpi](T)
\end{equation}
with $u(T)$ invertible. Indeed restriction of the universal
level structure to $A[\varpi]$ is the pullback of level one by Proposition~4.4 there with $P=0$.
By the level-one condition the monic product divides
$[\varpi](T)$. Modulo the maximal ideal the product is
$T^{q^n}$ and $[\varpi](T)$ has order $q^n$ by height.
Hence the quotient has invertible constant term and its
inverse gives $u(T)$. The identification of $A$ with
$(\varpi^{-m}O/O)^n$ is by division by $\varpi^m$. The ideal of
$Z_H$ after completion is generated by the coordinates of a basis
of $H$, by the formal group law. Extend the basis to one of $A$.
Thus $Y$ and $Z_H$ are regular, and the latter has codimension
$d=\operatorname{rank}H$.

Indeed completion of a Noetherian local
ring is faithfully flat and preserves dimension and regularity
in both directions \cite[Lemma~10.97.3, Tag 00MC]{StFaith},
\cite[Tag 07NU, Lemmas~15.45.1 and 15.45.4]{StComp}.
The ideal before completion has $d$ minimal
generators since the dimension of the ideal modulo the maximal
ideal times it is unchanged. Any such minimal system becomes
a part of a regular system of parameters after completion, by
independence in the cotangent space. It is therefore a regular
sequence also before completion by faithful flatness.

For clarity we give the kernel argument of
\cite[Lemma~4.3, p.~8]{MieLev} in these coordinates. At a prime
$\mathfrak q$ in the completed ring put
$J=\{a:x_a\in\mathfrak q\}$. This is a submodule. If $\varpi a$
lies in $J$, evaluating \eqref{eq:first-product} at $x_a$
gives $x_a-x_b\in\mathfrak q$ for some $b\in A[\varpi]$.
Formal subtraction is divisible by the difference of its two
variables, so $a-b\in J$. Hence
$J\cap\varpi A=\varpi J$. Lifts of a basis of $J/\varpi J$
are independent modulo $\varpi$ in $A$ and generate $J$ by
Nakayama.

Extending their reductions to a basis and lifting
gives a basis of $A$, so $J$ is a direct summand.
Comparing the linear terms in \eqref{eq:first-product} expresses
$\varpi$ as a unit times the product of all $x_b$ for nonzero
$b\in A[\varpi]$. Thus $\varpi\in\mathfrak q$ precisely when
$J\ne0$, since any nonzero submodule meets $A[\varpi]$
nontrivially.

Every point of $Y$ has a point of the completed spectrum above it
by faithful flatness, and membership in $Z_H$ is unchanged by
this lift. Consequently the special fiber is the union of the
$Z_H$ with $H\ne0$. Each intersection of these closed supports is
the union of the $Z_L$ for direct summands $L$ containing all its
indices. These assertions concern underlying closed sets. In
particular we do not require a sum of direct summands to split
or a scheme-theoretic intersection to be reduced.

Write $t(Z)$ for the alternating trace of $\Phi$ on
$R\Gamma_Z(Y,\Q_\ell)$. For a single $Z_H$ we have
\[
 R\Gamma_{Z_H}(Y,\Q_\ell)
   \simeq R\Gamma(Z_H,\Q_\ell)(-d)[-2d],
 \qquad t(Z_H)=q^d .
\]
Indeed Gabber's absolute purity theorem
\cite[Exp.~XVI, Thm.~3.1.1, p.~242]{GabPur} applies to the
closed immersion of regular schemes with $\ell$ invertible,
first for $\Lambda_j$. The Gysin isomorphism is canonical and
respects the descent action. Each $Z_H$ is strictly henselian
local, so global sections of an \'etale sheaf there are its
stalk at the closed geometric point, an exact functor. This
follows since each pointed \'etale neighborhood admits a section
through that point. The assertion now follows by passage to the
limit and the effect of geometric Frobenius on the Tate twist.

We justify the inclusion--exclusion computation of $t$.
For two closed supports $Z,Z'$ sections with support in their
union are sums of sections supported in each on every injective
sheaf. To see this, restrict a section to $Y-Z$ and extend the
result together with zero on $Y-Z'$ from the union of these opens
to $Y$. This extension exists by injectivity, using the inclusion
of the constant sheaf on the open extended by zero into the
constant sheaf. Its difference from the given section vanishes
on $Y-Z$.

The kernel of the sum map is the group of sections
with support on the intersection, embedded with opposite signs.
The same restriction argument gives the localization sequence
for the complement. Applied to an injective resolution this gives
additivity by inclusion--exclusion. Finiteness at finite level
for every union used here follows by descending induction on
minimum rank. Remove all redundant members of a union, and take
intersections of two or more remaining supports.

Their indices
are incomparable, so the intersection is a union of strictly
higher ranks by the kernel calculation. This argument starts
with the single closed point of rank $n$ and gives boundedness
as well. Thus passage to the limit preserves the required
exact sequences.

In detail, on the formal set of indices $\mathcal P_m$ let
$U_H=\{L:L\supseteq H\}$. The functions $\mathbf1_{U_H}$ are a
basis of all functions there by triangularity. Define the linear
functional with values $q^{\operatorname{rank}H}$ on these basis
elements. The preceding induction and the identical rule for
intersections of the $U_H$ show that the trace of any union of
the $Z_H$ equals this functional on the indicator of the
corresponding union of the $U_H$. The indicator of $\{0\}$
is $\sum_H\mu(H)\mathbf1_{U_H}$ by definition. Localization
away from the special fiber now gives
$\tr_{\rm alt}(\Phi\mid R\Gamma(Y_\eta,\Q_\ell))
=\sum_H\mu(H)q^{\operatorname{rank}H}$.
Apply Lemma~\ref{lem:first-inertia}.
\end{proof}

\begin{corollary}\label{cor:first-vanish}
For every irreducible supercuspidal $\pi$ of $\GL_n(D)$, $n>1$,
and every $m\ge1$,
\[
       \operatorname{Av}_{i\in I_D}
          \tr\pi(f_{\Phi i,e_{C_m}})=0.
\]
\end{corollary}
\begin{proof}
The averaged function agrees with the constant of
\eqref{eq:first-basic} times $\mathbf1_{\mathcal B}$ except on
nonbasic cosets. That difference has zero trace by
Lemma~\ref{lem:first-nonbasic}, since it is constant on each of
the finitely many $C_m g$ in its support. Basicity is unchanged
on such a coset because $m\ge1$. The full double coset
indicator has image in the spherical vectors. There are none
by \cite[(4.1.3)--(4.1.4), p.~40]{Wed}, since a spherical
representation has support consisting of unramified lines.
Taking traces and finite averages commutes.
\end{proof}

\subsection{The first trace on arbitrary supercuspidal supports}
\label{sec:first-full}

\sectionopening{In this subsection, we express the first trace in
terms of the supercuspidal support. Theorem~\ref{th:first-full}
includes representations obtained by parabolic induction.}

We now strengthen Corollary~\ref{cor:first-vanish}. This will
remove the preliminary local parameter theorem also from the
geometric argument for the initial weak product. We calculate
with all principal congruence levels. The calculation is
motivated by \cite[\S\S5--6]{Sch}, but we give the integration
and the passage to induced representations directly over $D$.

Write $C(d)=\GL_d(O)$, $C_m(d)$ for its principal congruence
subgroup, $G_d(m)=\GL_d(O/\varpi^m)$, and $\mathcal B_d$ for
the double coset in rank $d$. Write $\mathcal B_d^0$ for its
basic subset. Normalize the measure by $\vol C(d)=1$.
For $d=e+f$ let $b_m(d,e)$ be the number of rank-$e$ direct
summands of $(O/\varpi^m)^d$. The following formulas use
$b_m(0,0)=1$ and the trivial groups in degree zero.
\[
 b_m(d,e)=
 \frac{|G_d(m)|}{|G_e(m)|\,|G_f(m)|\,q^{mef}},
 \qquad
 B_m(d_1,\ldots,d_j)=
 \frac{|G_{\sum d_i}(m)|}{\prod_i|G_{d_i}(m)|\,
                         q^{m\sum_{i<h}d_i d_h}} .
\]
The latter counts flags with successive free quotients of
the specified ranks.

Extend adapted bases successively and
count the invertible block upper triangular changes of basis.
In particular these counts are symmetric in the ranks, and
refining any block multiplies the count by the count within
that block. For a finite length admissible $\pi$ in rank $d$
put
\[
 D_m(\pi)=\dim\pi^{C_m(d)},\quad
 A_d(\pi)=\tr\pi(\mathbf1_{\mathcal B_d^0}),\quad
 T_m(\pi)=\operatorname{Av}_{i\in I_D}
               \tr\pi(f_{\Phi i,e_{C_m(d)}}).
\]
All three quantities are additive in exact sequences by
admissibility and exactness of compact averaging. We take
$D_m(1)=1$ on the trivial group. Write $c_{d,m}$ for the
constant \eqref{eq:first-basic} in rank $d\ge1$, also valid
for $d=1$ by the same proof, giving $c_{1,m}=1$.

\begin{theorem}\label{th:first-full}
For every irreducible smooth $\pi$ of $\GL_d(D)$ and every
$m\ge1$,
\begin{equation}\label{eq:first-full}
 T_m(\pi)=D_m(\pi)\,q^{(d-1)/2}
   \sum_{\substack{\chi\in P(\pi)\\
                   \chi\ \mathrm{an\ unramified\ line}}}
                   \chi(\varpi).
\end{equation}
Here $P(\pi)$ is the supercuspidal support with multiplicities,
so the sum can be empty. In particular a Steinberg string
on a line contributes each entry in the string whenever that
line is unramified.
\end{theorem}

\begin{proof}
\proofstep{First step. The Jacquet trace}
Separate the matrices in $\mathcal B_d$ according to the dimension
$k$ of the generalized zero space of their reductions, and put
$s=d-k$. As in Lemma~\ref{lem:first-nonbasic}, after integral
conjugation the matrix has the form $g=\diag(A,B)$ with
$A\in\mathcal B_k^0$ and $B\in C(s)$. By
\cite[Prop.~5.1(i)--(iv), pp.~13--14]{Sch}, the averaged test
at this matrix is
\begin{equation}\label{eq:first-flag}
 b_m(d,k)c_{k,m}|G_s(m)|\,\mathbf1_{C_m(s)}(B).
\end{equation}
Indeed the kernel of a level structure on the \'etale
quotient is a free direct summand of rank $k$.

For each kernel
the remaining choices form the torsor of isomorphisms to the
\'etale module of level $m$. The nearby cycles are the tensor
product of the connected level complex and the regular space
on that torsor. On each component the projection of
\cite[Prop.~5.1(iii)]{Sch} is a formal power series extension
after strict unramified base change and a choice of coordinates.
Algebraize the base by \cite[Thm.~2.4]{Sch} and take its product
with affine $s$-space at the origin. Smooth base change
\cite[Thm.~59.89.2]{StSmooth} and the comparison
\cite[Thm.~3.1 and \S4, pp.~374--375,381--382]{BerkII}
identify nearby cycles by pullback. Apply the comparison
with coefficients $\Z/\ell^a$ after completed unramified
base change, then pass to the limit and invert $\ell$.
At each finite level the cohomology groups with finite
coefficients are finite, so the inverse systems satisfy
the Mittag--Leffler condition.
The pullback map is intrinsic, hence equivariant independently
of the coordinates. In the convention of \cite[Prop.~5.1(iv)]{Sch}
Frobenius acts on the regular space by right multiplication
by ${}^tB\bmod\varpi^m$ and inertia acts trivially on the torsor.

Its trace is $|G_s(m)|$ if the
reduction is the identity modulo $\varpi^m$ and zero otherwise.
This proves \eqref{eq:first-flag}, including the case $k=d$.
It also verifies bi-$C_m(d)$ invariance directly. Modulo
$\varpi^m$ the invertible summand is the stable image of
powers of the matrix, and both its rank and whether the
matrix acts there as the identity are intrinsic.

The integral of a $C(d)$-conjugation invariant function on this
stratum is $q^s$ times its integral on the two diagonal blocks
for the indicated group measures. To see this, first use additive
measures giving integral matrix spaces volume one. There are
$|G_d(1)|/(|G_k(1)||G_s(1)|)$ ordered complementary subspace
pairs in the residue space, and they contribute equally.
For the standard pair every invariant decomposition lifting it
consists of the graphs of two opposite rectangular matrices
with entries in $\varpi O$.

The unique change of basis with
these graph columns and identity diagonal blocks carries the
matrix to $\diag(A,B)$. This is a bijective parametrization by
the two graph matrices and the two diagonal blocks, also modulo
each $\varpi^j$ for $j\ge2$. Indeed the decomposition is forced
by the coprime factors of the characteristic polynomial lifting
the zero and nonzero factors, or by the kernel and image of a
sufficiently high power modulo $\varpi^j$.

The reverse construction
is conjugation by the graph matrix. Thus the graph variables
contribute $q^{-2ks}$ for additive measure. For group measure
in rank $r$ we multiply additive measure by
$q^{r^2}|\det|^{-r}/|G_r(1)|$, by invariance and the chosen
normalization. All the dimension and finite-group factors
cancel since $d^2-k^2-s^2=2ks$. The remaining determinant ratio
is $q^{d-k}=q^s$.

For a bi-$C_m(d)$-invariant test its trace is integrated against
\[
             g\longmapsto \tr(e_{C_m(d)}\pi(g)\mid\pi^{C_m(d)}),
\]
a $C(d)$-conjugation invariant function by normality. For $k<d$
use the upper radical $N$ of block sizes $(k,s)$ and the
notation of Lemma~\ref{lem:first-nonbasic}. Let $p_N$ be the
projection to the unnormalized Jacquet module $V_N$. We claim
that on the fixed space the displayed operator induces the
action of $g$ followed by $M_m$-averaging on $(V_N)^{M_m}$,
and is nilpotent on the kernel of $p_N$. Indeed the calculation
of that lemma gives
\[
 p_N(e_{C_m(d)}\pi(g)v)=e_{M_m}\pi_N(g)p_N(v),
 \qquad v\in V^{C_m(d)}.
\]
The same iteration works on the kernel, since precisely its
vectors are sums of differences for $N$.

For surjectivity onto $(V_N)^{M_m}$ choose an $M_m$-fixed lift of
a given vector by averaging. Put $z=\diag(\varpi 1_k,1_s)$.
High positive powers of $z$ carry this lift to vectors fixed by
$\bar N_m$ as well. Averaging the translates over $C_m(d)$
then has the same image in $V_N$ as the translates themselves.
Thus sufficiently high translates of the given Jacquet vector
lie in $p_N(V^{C_m(d)})$.

This finite dimensional image is
stable under $z$ by the same projection identity, which for
$z$ uses only contraction and the decomposition of $C_m(d)$.
It is therefore stable under the inverse of $z$. This proves
surjectivity. In terms of the \emph{normalized} Jacquet module
we must consequently insert $\delta_P(g)^{1/2}=q^{-s/2}$ in
the trace. For $k=d$ take the identity functor and factor one.

Write $\rho\otimes\tau$ for the constituents of this normalized
Jacquet module, counted with multiplicity, with the cut
$(k,d-k)$ understood. Integrating \eqref{eq:first-flag} gives
\begin{equation}\label{eq:first-cut}
 T_m(\pi)=\sum_{k=1}^d q^{(d-k)/2} b_m(d,k)c_{k,m}
                \sum_{\rho\otimes\tau} A_k(\rho)D_m(\tau).
\end{equation}
In fact $\mathcal B_k^0$ is bi-$C_m(k)$-invariant and the last
factor in \eqref{eq:first-flag} is the normalized projector
on the other block. Applying the same calculation with the
indicator of $\mathcal B_d$ in place of the averaged test gives
\begin{equation}\label{eq:first-cut-unit}
 \tr\pi(\mathbf1_{\mathcal B_d})
     =\sum_{k=1}^d q^{(d-k)/2}
            \sum_{\rho\otimes\tau} A_k(\rho)\dim\tau^{C(d-k)} .
\end{equation}
Here we still take traces on $C_m(d)$-fixed vectors with
$m\ge1$. It is the integration over all $B\in C(s)$ which
produces spherical vectors.

\proofstep{Second step. Three elementary evaluations}
First, $A_k$ vanishes on induction from every proper parabolic.
For $k>1$ a basic matrix has Eisenstein characteristic polynomial,
since its reduction is nilpotent and the valuation of its
determinant is one. It lies in no proper parabolic, as its
characteristic polynomial is irreducible over $D$. Here is
a direct trace argument.

On $C_m(k)$-fixed vectors of the
induction use the compact picture, decomposed according to
the finitely many $P\backslash\GL_k(D)/C_m(k)$ with representatives
$x\in C(k)$. A diagonal entry of the integrated operator could
come only from a $g\in\mathcal B_k^0$ with $xg\in P x C_m(k)$.
This would put $xg c^{-1}x^{-1}\in P$ for some $c\in C_m(k)$.
The latter matrix is still basic of determinant valuation one,
a contradiction.

Second, $A_k$ is zero on any irreducible whose support contains
no unramified line. The left side of \eqref{eq:first-cut-unit}
is zero for this representation by the spherical classification.
Every proper cut in that equation has nonspherical second
factor, since the union of the supports in a Jacquet constituent
is the original support. This follows from the geometric lemma
\cite[Thm.~1.2 and \S\S1.3--1.6, pp.~170--172]{Zel} by writing
the representation as a subquotient of an induction of its
supercuspidals and using exactness. Thus only the uncut term
$A_k$ remains. The same support argument on the first factors
in \eqref{eq:first-cut} gives $T_m=0$ on every such representation.

Third, $A_k(1)=1$ on the trivial representation in each positive
rank. In fact $\vol\mathcal B_d=[d]_q=(q^d-1)/(q-1)$ by the
index-$q$ lattice count in \eqref{eq:sat}. The normalized
Jacquet module of the trivial representation at $(k,d-k)$
is $\nu^{-(d-k)/2}\otimes\nu^{k/2}$. Thus
\eqref{eq:first-cut-unit} reads
\[
                     [d]_q=\sum_{k=1}^d q^{d-k} A_k(1).
\]
Subtract $q$ times the same formula for $d-1$, starting with
$[0]_q=0$. This proves the claim, so for every unramified
determinant character $A_k(\chi\circ\det)=\chi(\varpi)$.

\proofstep{Third step. A finite flag identity}
For $j\ge0$ let $\mu_j$ be the value of $\mu$ in
Proposition~\ref{prop:first-basic} at any summand of rank $j$,
at fixed $m$. This depends only on $j$, since all summands
below it are exactly the summands in that free module.
By definition
\[
 \sum_{j=0}^r b_m(r,j)\mu_j=\mathbf1_{r=0}.
\]
Consequently
\begin{equation}\label{eq:first-flag-sum}
                 \sum_{k=1}^d q^{d-k}b_m(d,k)c_{k,m}=[d]_q.
\end{equation}
Indeed multiply the left side by $1-q$, expand
\eqref{eq:first-basic} and include the $k=0$ term $q^d$.
With $t=k-j$ the resulting sum is
\[
 \sum_{0\le j\le k\le d}
 q^{d-k+j} b_m(d,k)b_m(k,j)\mu_j
   =\sum_{t=0}^d q^{d-t} b_m(d,t)
              \sum_{j=0}^{d-t} b_m(d-t,j)\mu_j=1 .
\]
The rearrangement is the symmetry of the three-block flag
count. Removing $q^d$ and dividing by $1-q$ proves the formula.

Write $\chi[d]=\chi\circ\det$ in rank $d$ for unramified
$\chi$. Twisting the trivial calculation at each cut gives
\[
 T_m(\chi[d])=\chi(\varpi)[d]_q
 = q^{(d-1)/2}\sum_{i=0}^{d-1}
         (\chi|\cdot|^{i-(d-1)/2})(\varpi).
\]
These are the support entries by \cite[Ex.~3.2, p.~181]{Zel}.
The fixed space has dimension one.

\proofstep{Fourth step. Products}
For a normalized induction $\pi_1\times\cdots\times\pi_j$ of
ranks $d_i$ and total rank $d$, compact restriction and
evaluation on each flag give
\[
 D_m(\pi_1\times\cdots\times\pi_j)
    =B_m(d_1,\ldots,d_j)\prod_i D_m(\pi_i).
\]
Indeed the sections are determined by values on the compact
group, and modulo $C_m(d)$ the left parabolic cosets are the
flags counted above. The stabilizer imposed on a value in the
Levi is exactly the product of the principal congruence
groups, because $C_m(d)$ is normal in $C(d)$.

In \eqref{eq:first-cut} use the geometric lemma for normalized
Jacquet modules, with the same reference as above. The cut
distributes $k$ among the factors. If two or more contribute
positive rank, the first block is properly induced, whose
$A_k$ vanishes by the second step. Thus just one factor
$\pi_i$ supplies that entire block. For a cut of size $k$
from it the dimension formula on the remaining block uses
the ranks $(d_1,\ldots,d_i-k,\ldots,d_j)$.

By symmetry and
refinement,
\[
 b_m(d,k)B_m(d_1,\ldots,d_i-k,\ldots,d_j)
    =B_m(d_1,\ldots,d_j)b_m(d_i,k).
\]
Collecting these cuts in \eqref{eq:first-cut} gives
\begin{equation}\label{eq:first-product-trace}
 T_m(\pi_1\times\cdots\times\pi_j)=
 B_m(d_1,\ldots,d_j)\sum_i q^{(d-d_i)/2}
              T_m(\pi_i)\prod_{h\ne i}D_m(\pi_h).
\end{equation}
All operations are additive on finite filtrations, including
when a Jacquet block is itself reducible. In particular the
formula makes no division by a possibly zero fixed dimension.

Finally fix a support. The proof of
\cite[Cor.~7.5, p.~193]{Zel} gives an integral basis for its
Grothendieck group consisting of products of the segment
\emph{submodules} there with precisely that support. For
segments on unramified characters these submodules are the
determinant characters of the third step. Every other segment
has no unramified line, so the second step applies to it.
Hence \eqref{eq:first-product-trace} and the dimension formula
give \eqref{eq:first-full} on every basis product, with the
same support sum throughout. Additivity proves the theorem.
\end{proof}

\section{Orbital measures and towers of Frobenius traces}\label{sec:grp13}

\sectionopening{In this section, we compute orbital measures for one Frobenius and follow the trace up towers of decreasing rank.}

\subsection{Orbital measures for one Frobenius}
\label{sec:first-orbital}

\sectionopening{In this subsection, we fix the orbital measures in the
geometric trace identity and isolate the chosen automorphic
representation by Corollary~\ref{cor:div-sep}.}

In the application of \cite[Lemma~7.5 and
Cor.~9.4]{Sch}, the absolute residue degree of the
distinguished local field can be arbitrary,
even though the test uses just one relative
Frobenius. There can also be a division factor
above the same rational prime. We check the
comparison in this generality, including the
measures in \cite[Prop.~4.3, p.~12]{Sch}.

Let $A$ be a semisimple $\Q_p$-algebra of finite
dimension with an order $\mathcal A$. For $s\ge1$
put $L_s=W(\mathbf F_{p^s})[1/p]$ and use
$\sigma$ for the Witt Frobenius. Write
\[
 H_s=(A\otimes L_s)^\times,\qquad
 U_s=(\mathcal A\otimes_{\Z_p}\OO_{L_s})^\times,
 \qquad H=H_1,\quad U=U_1 .
\]
Use $\breve L=W(\overline{\mathbf F}_p)[1/p]$
and similarly $\breve H,\breve U$. Give $U_s$
volume one in $H_s$ for each $s$. This is the
lattice convention of \cite[p.~432]{Kot92}.

\begin{lemma}\label{lem:orb-lang}
For $\beta\in U_s$ choose $b\in\breve U$ with
$\beta=b^{-1}\sigma(b)$ and set
$\gamma=\sigma^s(b)b^{-1}$. This defines a
bijection of integral twisted conjugacy classes
in $U_s$ and conjugacy classes in $U$. In
particular $\gamma\in U$. The product
\[
 N_s\beta=\beta\sigma(\beta)\cdots\sigma^{s-1}(\beta)
\]
is $H_s$-conjugate to $\gamma$. The twisted
centralizer of $\beta$ is isomorphic to the
ordinary centralizer of $\gamma$, by an
isomorphism of their algebras before taking units.

For a locally constant $U$-class function $h'$ on
$U$ define $\varphi'(\beta)=h'(\gamma)$ on $U_s$.
Extend both tests by zero. They have matching
ordinary and twisted orbital integrals at
semisimple norms, with corresponding centralizer
measures. A class without a corresponding class
on the other side has zero orbital integral.
\end{lemma}
\begin{proof}
For $d=1,s$ the equation $c^{-1}\sigma^d(c)=v$
with $v\in\breve U$ is solvable there.
Modulo $p$ apply Lang's theorem
\cite[Cor.~17.97, p.~383]{MilAG} over
$\mathbf F_{p^d}$.

The unit group of the residue
algebra is connected since it is the nonvanishing
locus of the determinant of left multiplication
in an affine space. A lift of a unit is a unit
by completeness. If
$\sigma^d(c)v^{-1}c^{-1}=1+p^i E$ for $i\ge1$,
replace $c$ by $(1+p^i Z)c$. The new error
modulo $p$ after division by $p^i$ is
$E+\sigma^d(Z)-Z$. Solve coordinatewise over
$\overline{\mathbf F}_p$ and pass to the limit.
Inverting the variable and the target also solves
$\sigma^d(c)c^{-1}=v$. The corrections show
that congruent targets modulo $p^m$ admit
solutions congruent modulo $p^m$ when $m\ge1$.

Since $\sigma^s(\beta)=\beta$, we have
$\sigma(\gamma)=\gamma$, and
$N_s\beta=b^{-1}\gamma b$. Replacing $b$ on
the left by $U$ gives precisely the ambiguity of
its choice for a fixed $\beta$, and replacing it
on the right by $U_s$ gives precisely that for
a fixed $\gamma$. Conversely, given $\gamma\in U$
solve $\sigma^s(b)b^{-1}=\gamma$ and obtain a
$\sigma^s$-fixed $\beta$. This proves the claimed
bijection and local constancy of $\varphi'$.

Conjugacy over $L_s$ follows from conjugacy
over $\breve L$. Indeed the intertwining equation
is linear over $L_s$ and an invertible solution
over an extension makes the determinant of left
multiplication a nonzero polynomial on the
solution space. Over the infinite field $L_s$
it has a nonzero value. Likewise, for elements
$\beta_1,\beta_2\in H_s$ with conjugate products,
the equation
\[
                \beta_1\sigma(g)=g\beta_2
\]
is linear over $\Q_p$ and has an invertible
solution after scalar extension to an algebraic
closure of $\Q_p$.

To see this, decompose the
scalar extension of $L_s$ into $s$ factors on
which $\sigma$ acts by a cyclic permutation.
Choose the first coordinate of $g$ to conjugate
the two products there and solve successively
for the other coordinates. The last equation
holds by the product equality. The same polynomial
argument gives $g\in H_s$. Ordinary stable
conjugacy in $H$ similarly gives conjugacy in $H$.

Write $J_\beta$ and $I_\gamma$ for the twisted
and ordinary centralizers. The map
$z\mapsto bzb^{-1}$ carries the algebra
$\{z\in A\otimes L_s:\beta\sigma(z)=z\beta\}$
isomorphically onto $\{w\in A:w\gamma=\gamma w\}$.
Indeed $\sigma(b)=b\beta$ gives rationality of
the image, and applying $\sigma^s$ gives commutation
with $\gamma$. In reverse, $b^{-1}wb$ is fixed
by $\sigma^s$ and solves the equation. Taking
units identifies $J_\beta$ with $I_\gamma$.
For semisimple norm the groups are unimodular
since their algebras are semisimple, as seen over
the algebraic closure by the eigenspace decomposition.

Consider the sets
\[
 X_\beta=\{gU_s:g^{-1}\beta\sigma(g)\in U_s\},
 \qquad Y_\gamma=\{aU:a^{-1}\gamma a\in U\}.
\]
For a representative $g$ solve
$g^{-1}\beta\sigma(g)=c^{-1}\sigma(c)$ with
$c\in\breve U$. Then $a=bgc^{-1}$ is fixed by
$\sigma$ and $a^{-1}\gamma a=\sigma^s(c)c^{-1}$.
Changing $c$ on the left by $U$ or changing $g,c$
on the right by the same element of $U_s$ leaves
$aU$ unchanged. Conversely for $aU$ solve this
last equation for $c$ and set $g=b^{-1}ac$.
It is fixed by $\sigma^s$. The same ambiguities
give the same $gU_s$. This is an equivariant
bijection $X_\beta\to Y_\gamma$, with matching
test values.

For the ordinary orbital integral use the
quotient measure on $I_\gamma\backslash H$ and
for the twisted one that on $J_\beta\backslash H_s$.
Transport the centralizer measure via the above
identification. The quotient integration formula
on each compact orbit gives
\[
 \begin{aligned}
  TO_{\beta\sigma}(\varphi')
    &=\sum_{gU_s\in J_\beta\backslash X_\beta}
       \frac{\varphi'(g^{-1}\beta\sigma(g))}
       {\vol(J_\beta\cap gU_sg^{-1})}\\
    &=\sum_{aU\in I_\gamma\backslash Y_\gamma}
       \frac{h'(a^{-1}\gamma a)}
       {\vol(I_\gamma\cap aUa^{-1})}
     =O_\gamma(h').
 \end{aligned}
\]
Indeed integrating the indicator of $gU_s$ on
$H_s$ gives one and its integral along each
centralizer fiber over the image is the denominator.
The stabilizers correspond under the bijection.

For finiteness, the ordinary semisimple conjugacy
class is closed. In each matrix factor over a
splitting field it is given by the characteristic
polynomial and annihilation by the square-free
minimal polynomial, and rational conjugacy was
checked above. Its intersection with $U$ is compact.
Each $U$-conjugacy class is open in this intersection.
Indeed for two sufficiently close conjugates $z,z'$
the element
$\sum_\lambda P_\lambda(z')P_\lambda(z)$,
with $P_\lambda$ the spectral projectors for the
distinct eigenvalues, intertwines them and is
close to one.

The projectors can be taken as the
Lagrange polynomials for the common set of
eigenvalues in all factors. The sum is Galois
invariant, so it belongs to $U$ for $z'$ close
enough. Compactness now gives finitely many
classes, exactly the orbits in the second sum.
Finally if either orbital integral is nonzero
there is an integral representative. The integral
bijection and the rational conjugacy tests then
give the corresponding class and reduce to the
case just proved.
\end{proof}

It matters here to keep both the numerator
normalization and the stabilizer denominator.
For instance with $p>2$ the matrix
$\diag(1,1+p)$ preserves the lattice
$\Z_p(1,1)+p\Z_p^2$. Its stabilizer on this
lattice in the diagonal centralizer consists of
unit pairs congruent modulo $p$, of index $p-1$
in the full compact unit group. Thus the assertion
about maximal compact stabilizers in the proof
of \cite[Prop.~4.3, p.~12]{Sch} is unnecessary
and does not hold in general. Moreover extending
a maximal order to $L_s$ need not preserve
maximality.

Take $L_2\oplus L_2 j$ with $j^2=p$ and
$jx=\sigma(x)j$ for $x\in L_2$. In the matrix
realization over $L_2$ take
$x\mapsto\diag(x,\sigma x)$ and
$j\mapsto\left(\begin{smallmatrix}0&p\\1&0\end{smallmatrix}\right)$.
The determinant on $x+yj$ is
$N(x)-pN(y)$ of valuation
$\min(2v_p(x),1+2v_p(y))$, hence the algebra
is division. The integral pairs give a maximal
order, since any element of any order has
integral determinant by integrality of its
eigenvalues. After extension of that order to
$\OO_{L_2}$ the two diagonal entries become
independent by unramifiedness and we get
\[
           \begin{pmatrix}
             \OO_{L_2}&p\OO_{L_2}\\
             \OO_{L_2}&\OO_{L_2}
           \end{pmatrix}.
\]
Its units are a proper subgroup of
$\GL_2(\OO_{L_2})$. With any different ambient
Haar measures one must divide the tests by the
respective volumes of the integral subgroups.

\begin{proposition}\label{prop:first-orbits}
In the notation of \cite[\S\S7--9, pp.~17--25]{Sch}
take $\tau$ over a single geometric Frobenius of
the distinguished local field $D=F_w$. Put
$s=[\kappa:\mathbf F_p]$ for its absolute residue
degree and take $h=e_C$ or $e_{C_m}$.
For the other factors above the chosen $u$ over
$p$ put $A=D'$ and use their maximal order
$\mathcal A$ as in \cite[p.~21]{Sch}. Take
\[
 U(m')=1+p^{m'}\mathcal A,\qquad
             h'=d^{-1} e_{U(m')}\quad(m'\ge1,\ d>0)
\]
where $d$ is an integer. Empty products mean the
trivial group.

The two tests
\begin{equation}\label{eq:orb-one}
 \varphi_{\tau,h,h'}\otimes
                   e_{p^{-1}\OO_{L_s}^\times},
 \qquad
 f_{\tau,h}^\vee\otimes h'\otimes
                   e_{p^{-s}\Z_p^\times}
\end{equation}
have matching twisted and ordinary orbital
integrals at semisimple norms. Here $e$ on a coset denotes translated
probability measure, written as a density, and
$f^\vee(g)=f({}^tg^{-1})$. Every twisted class
meeting the support has rational norm. For each such class
with semisimple norm the twisted centralizer is isomorphic
to the ordinary centralizer of its norm.
\end{proposition}
\begin{proof}
The first test uses the level trace on nearby
cycles at a fixed point. We use the factorization
of the local deformation problem in
\cite[Props.~7.2--7.3 and Cor.~7.4, pp.~17--18]{Sch}.
We verify the three components.

\proofstep{The étale factors}
With the notation of Lemma~\ref{lem:orb-lang}
the integral twisted coordinate is $\beta\in U_s$.
The geometric level-$m'$ generators form a torsor
for $U/U(m')$. Inertia acts trivially, and the
Frobenius permutation, commuting with the level
group, has either every generator fixed or none.
It fixes one precisely when it acts as the identity
on the whole torsion module. In the contravariant
Dieudonné parametrization of \cite[Prop.~4.2 and
proof, pp.~11--12]{Sch} this is equivalent to
\[
                  N_s\beta\equiv1\pmod{p^{m'}}.
\]
Indeed on the left regular module write
$F(z)=\sigma(z)\beta^{-1}$, since the linear
endomorphism acts by right multiplication.

Then
$F^s(z)=\sigma^s(z)(N_s\beta)^{-1}$.
To check the integral comparison, let $T$ be
the geometric Tate lattice of the étale group.
The contravariant Dieudonné module over
$\overline{\mathbf F}_p$ is
\[
          \operatorname{Hom}_{\Z_p}
           (T,W(\overline{\mathbf F}_p))
\]
with $F$ induced by $\sigma$ on the target.
This follows by writing the group geometrically
as $T\otimes_{\Z_p}(\Q_p/\Z_p)$ and using
additivity, contravariance and base change
\cite[Thm.~3.3.2 and following example,
p.~12]{Wein}. In particular its $F$-fixed
lattice is $T^\vee$. Arithmetic descent there
acts by precomposition with geometric Frobenius
on $T$.

In the regular coordinates above the
$F$-fixed elements are $zb$ with $z\in\mathcal A$.
The same descent sends $zb$ to
$z\sigma^s(b)=z\gamma b$. It is trivial modulo
$p^{m'}$ precisely when this is so on the
Tate lattice, since duality detects the identity
modulo $p^{m'}$. Thus the criterion is
$\gamma\in U(m')$, equivalent to the displayed
norm congruence by $N_s\beta=b^{-1}\gamma b$. Averaging on any
finer generator set gives the same permutation
space of level $m'$ by taking invariants.

The
trace with $h'$ is consequently
\[
                 [U:U(m')]\,d^{-1}
                              \mathbf1_{U(m')}(\gamma).
\]
Off the integral units the test is zero. This
is precisely $\varphi'$ of Lemma~\ref{lem:orb-lang}.
The integral basis is important here. For a factor over
$w'\ne w$ on the chosen side the Lie space is
zero, and the opposite Lie space has dimension
$n^2[F_{w'}:\Q_p]$ by the determinant condition
of \cite[p.~21]{Sch}.

Thus by duality the
geometric Tate lattice on the étale side has
that rank over $\Z_p$, the dimension of the
local algebra. In a split matrix factor the
matrix units reduce it to the free rank-$n$
lattice over $\OO_{F_{w'}}$ at one diagonal
idempotent, giving a regular module. In a
division factor it is a lattice in one copy of
the algebra, a principal one-sided fractional
ideal.

Here is the last valuation argument. For a
division algebra $D_0$ over a local field $k$
the valuation of the determinant of left
multiplication divided by $[D_0:k]$ is additive
on products and restricts on every $k[y]$ to
the unique extended valuation. Applying the
triangle inequality to $1+x^{-1}y$ there gives
it for $x+y$. The nonnegative elements form the
maximal order. Indeed they contain a neighborhood
of zero and are bounded, since on a coordinate
unit sphere the determinant has positive minimum
absolute value by compactness.

They therefore
form an order, and every order lies in it by
integrality. A full lattice in $D_0$ over
this ring is generated
as a fractional ideal by an element of least
valuation, since the relevant quotient by it has
nonnegative valuation. The same argument
applies to the dual lattice over the opposite
order. In the split case use the matrix
idempotents on that side. In the division case
the rational dual is again of dimension one
over the opposite division algebra by its
$\Q_p$-dimension, so the integral dual is
principal by the same valuation argument.

In particular no identification of an order
with its trace dual is needed. Thus the étale
integral basis exists geometrically.
Descending a basis
of the corresponding Dieudonné module from
$\breve L$ with its integral lattice to $L_s$
uses the equation for $\sigma^s$ in
Lemma~\ref{lem:orb-lang} on the transition unit.
No maximality after scalar extension is used.

\proofstep{The distinguished factor}
Since $L_s$ is identified with the maximal
unramified subfield of $D$, we obtain $s$
copies of $H_D=\GL_n(D)$ from the restriction
of scalars after extension to $L_s$, and $s$
copies of $C$ integrally. The factors are indexed
by embeddings of the unramified subfield. Order
them cyclically so that
$\sigma(g)_i=g_{i-1}$ with indices modulo $s$.
Write a twisted element as $(B_0,\ldots,B_{s-1})$.

Its twisted class has a representative
\[
               (P,1,\ldots,1),\qquad
               P=B_0 B_{s-1}\cdots B_1,
\]
by eliminating successively the entries with
positive indices. Its product norm is therefore
conjugate to the diagonal rational element
$(P,\ldots,P)$. Its twisted centralizer is the
diagonal centralizer of $P$. Both assertions
also hold for the centralizer algebra calculation
with arbitrary, possibly noninvertible, intertwining
matrices.

By \cite[Prop.~7.2, p.~17]{Sch} the integral
twisted orbits on the support have representatives
$({}^t\alpha^{-1},1,\ldots,1)$ for
$\alpha\in\mathcal B$. Every such $\alpha$
gives the deformation object by \cite[p.~7,
before Def.~2.2]{Sch}, with relative Frobenius
$\alpha\sigma$. In this relative degree
the first test contributes $f_{\tau,h}(\alpha)$
there, since $h^\vee=h$ and the deformation
test itself can be used for $f_{\tau,h}$.
Integral change of basis preserves this trace,
as it gives an isomorphism of the underlying
modules and level problems. In particular the
ordinary test $f_{\tau,h}^\vee$ is invariant
under conjugation by $C$.

In the twisted integral at $(P,1,\ldots,1)$ the
arguments of positive index are
$g_i^{-1}g_{i-1}$. All must lie in $C$. Thus
$g_i C=g_0 C$ at every index, and the entire
right coset modulo $C^s$ is represented by
$(g_0,\ldots,g_0)$. The remaining argument is
$g_0^{-1}P g_0$. The stabilizer in the diagonal
centralizer is exactly the stabilizer of $g_0 C$
in the ordinary one. Using the quotient formula
of Lemma~\ref{lem:orb-lang} therefore gives the
orbital integral of $f_{\tau,h}^\vee$ with no
factor of $s$. The finiteness argument of
that lemma applies with the compact support
of $f_{\tau,h}^\vee$ in place of $U$. The
calculation also shows that there is no restriction on the ordinary norm
class in this factor.

\proofstep{The multiplier}
An element of $L_s^\times$ of valuation $-1$
has norm of valuation $-s$. Conversely every
element of $\Q_p^\times$ of valuation $-s$ is
such a norm by surjectivity on unramified units.
The twisted centralizer is $\Q_p^\times$.
Give its units volume one. The quotient by this
centralizer has volume one because the value
groups agree and both unit volumes are one.
This proves the asserted matching for the
multiplier. Multiplication proves
\eqref{eq:orb-one} and all the centralizer and
norm assertions.
\end{proof}

\proofstep{Use in the global trace}
We apply Scholze's geometric fixed point formula
\cite[Thm.~9.3, p.~25]{Sch} and explain the passage to ordinary
orbital integrals in \cite[Cor.~9.4, p.~25]{Sch} when another factor
over $p$ is a division algebra. The group and datum are those of
Section~\ref{sec:div-sep}. We use the lattice
level $\GL_n(O)\times U\times\Z_p^\times$
and its congruence refinements on the first two
factors, with small enough away level. We
distinguish the virtual coefficient cohomology
$[H_\xi]=\sum_i(-1)^i H_\xi^i$ of the canonical
tower from the cohomology of the full moduli
problem.

\proofstep{Reduction to a single Frobenius element}
We check two details behind this use of the
geometric formula. First keep the full determinant
condition on the Lie algebra of the abelian
scheme in \cite[pp.~21--22]{Sch}, in the
polynomial form of \cite[pp.~389--390]{Kot92}. Over a base
with $p$ locally nilpotent we can use completed
orders in this polynomial identity, by reduction
modulo a sufficiently high power of $p$ locally.
At the distinguished factor put $e=e_{11}$.
For $a\in O$ evaluate the condition on the element
supported in that factor and equal there to $ae$.

For a polynomial variable $t$ it gives
\[
     \det(1+t\,\iota(ae)\mid\operatorname{Lie} A)
                            =1+t\,a .
\]
Indeed the selected complex type has one copy
of the standard simple module at the specified
embedding, zero at the other embeddings on this
side, and $ae$ is zero on the opposite side.
Taking $a=1$ gives rank one on the direct
summand cut out by $e$, by the degree of the
polynomial on each geometric fiber. The same
identity for all $a$ gives the structural action
on that line over the base itself.

This proves
the strict Lie action of \cite[Def.~2.1]{Sch}
even for ramified $D/\Q_p$ and $p\mid n$.
At each other factor on this side the identity
at its idempotent gives Lie rank zero. Hence
these factors are étale. Indeed each finite
torsion group is flat of finite presentation
and has vanishing geometric tangent space at
the identity and therefore at every geometric
point by translation. The polarizations identify
the opposite factors with the corresponding
duals. For the adjoint idempotent $e^*$ the complementary
type has rank $n[D:\Q_p]-1$, since $e$ has rank
$n[D:\Q_p]$ on the full regular module. The polynomial
condition gives this same rank for the opposite Lie
summand. Adding the dimensions for the group and its
Cartier dual gives $\Z_p$-height $n[D:\Q_p]$ on the
$e$-part, hence $O$-height $n$. This gives the height and
Lie conditions used in
Proposition~\ref{prop:first-orbits}.

Second, use a common level $j\ge\max(m,m',1)$
for the two tests, with $m=0$ for $h=e_C$.
By linearity take the away test to be one
normalized double coset. In the diagram of
\cite[pp.~22--23]{Sch} let $X$ be the geometric
special fiber at level zero at $p$ and $Y$ the
analogous one with the intersection of the two
away levels. Both are proper and the correspondence
$(p_1,p_2)$ is defined over $\kappa$. The
second projection is finite étale.

Here we use projectivity and the generic fiber description
of \cite[\S8, pp.~20--22]{Sch}. We explain the role of the
division hypothesis. In the moduli argument of
\cite[p.~391]{Kot92} retain the full polynomial determinant
condition, which is closed by comparing coefficients in a
basis of the order. For finite type we use the
representability assertion of \cite[p.~22]{Sch}.
The reason the level-zero local argument applies even
at a ramified distinguished place is the following.
At a closed point enlarge the residue field so that
the point is rational and take the identity correspondence
away from $p$. By \cite[Lemma~9.2(i), Props.~7.3(i)
and~2.3(i), pp.~24,18,7]{Sch} the completed local
deformation problem is that of the distinguished
one-dimensional group, formally smooth at level zero.
The other half is determined by duality and the
\'etale groups lift uniquely. Here one uses the
determinant equivalence for nilpotent bases of
\cite[p.~21]{Sch}, which is stronger than a calculation
on geometric fibers. Compare \cite[proof of Lemma~5.1,
p.~65]{HT99}.

Thus in the graph construction each nonempty open and
closed piece at level zero meets the generic fiber:
at special points flatness follows from the completed
local description. Only finitely many such pieces occur
since the generic fiber has finitely many components.
This is the finite type argument on p.~392 of
\cite{Kot92} with the local smoothness input just given.

For the valuative criterion use \cite[\S5, pp.~61--62]{HT99}.
It suffices to extend after a finite extension of
the valuation ring as on p.~392 of \cite{Kot92}.
Indeed embed the quasi-projective scheme as an open
in its projective closure. The unique extension to
the closure lands in the open if it does so after
the surjective base change of traits.
After a finite extension
giving semistable reduction, the order acts on the toric
part by functoriality of the N\'eron model. If its rank
$t$ were positive, its rational cocharacter space would
be a nonzero module for the division algebra. Writing
$d_+=[F^+:\Q]$, this would give
\[
 2d_+n^2\le t\le\dim A=d_+n^2 .
\]
Thus the reduction after extension is good. The
polarization and endomorphisms extend and the determinant
identities persist by flatness of the valuation ring.
The prime-to-$p$ and \'etale level structures extend
uniquely on the corresponding finite \'etale schemes.
The distinguished Drinfeld level is finite over level
zero by \cite[Lemma~3.1(6), p.~44]{HT99}. On the other
factors $p^j\OO_{F_w}=\mathfrak p_w^{e_w j}$, where
$e_w$ is the ramification index, so the integral level
there is the frame scheme of this \'etale torsion.
This explains the properness and finiteness used below.

For the generic tower take one auxiliary prime $p_0$
split completely outside the exceptional set of the
finite diagram, as in Proposition~\ref{prop:geo-height}.
The levels at $p$ are then away from $p_0$.
The rational isogeny description in characteristic zero
identifies the tower and its coefficient sheaves with
the copies in \cite[\S8, pp.~399--400]{Kot92}, after
extension to the distinguished completion. This use of
good reduction at $p_0$ imposes no unramified condition
at $p$.

The second projection is \'etale because it
forgets a refinement of the level away from $p$,
up to an isomorphism changing that level
\cite[\S\S5--6, pp.~390--392]{Kot92}. This
description uses only the prime-to-$p$ level
and applies unchanged to the represented moduli
functor in \cite[p.~22]{Sch}.
At sufficiently small level the objects have
no stabilizer acting on the refinements. They
form the finite locally constant sheaf of
cosets of the intersection subgroup in the
given compact open subgroup. One can see this
after trivializing finite prime-to-$p$ torsion,
since an open normal subgroup acting trivially
on those cosets contains a principal level at
the finitely many primes involved.

The deeper level at $p$ enters only through
the complex on $X$ obtained by pushing forward
nearby cycles from level $j$. The Weil and
finite-level actions on this complex give the
cohomological correspondence with projections
$(\operatorname{Fr}_q\circ p_1,p_2)$ of that
diagram, where $q=p^s$. One can work over a
finite extension of $\Q_\ell$ for the fixed
level and coefficient. The complex is bounded
constructible as in \cite[\S9]{Sch}, hence of
finite Tor dimension over this field.
Apply \cite[\S0.2, Notation~2.2.2 and
Thm.~2.3.2(a)--(c), pp.~5,19--20]{Varsh}
with open set $X$ itself, base field of size $q=p^s$
and exponent one.

Every geometric
fiber of $p_2$ is reduced, so its ramification
bound is one. The bound over the empty
complement is also one by the definition using
positive powers of ideals. Thus $q>1$ suffices
for finiteness and for the formula with ordinary
stalk traces. In particular the power of
Frobenius need not increase with the level.
For the finite level map $r$ put $\mathcal F=Rr_*R\Psi$,
including the coefficient sheaf. The map in the fixed
point formula is the composite
\[
 R p_{2!} p_1^* \operatorname{Fr}_q^*\mathcal F
 \xrightarrow{\ \tau\ } R p_{2!} p_1^*\mathcal F
 \longrightarrow R p_{2!} p_2^*\mathcal F
 \longrightarrow\mathcal F .
\]
The middle arrow is the Hecke identification and the
last is the counit since $p_2^!=p_2^*$ for an \'etale
map. Frobenius on the formal deformation problem here
refers to semilinear descent. No endomorphism lifting
the power map on the special fiber is required.
Over a geometric point $\bar x$ the trace
for the resulting endomorphism $T$ is
\[
  \sum_i(-1)^i\tr\bigl(T\mid
  H^0(r^{-1}(\bar x),R^i\Psi)\bigr).
\]
Indeed the geometric fiber is finite, so the higher
cohomology of each sheaf on it vanishes. This retains
all nearby-cycle degrees in the calculation on
p.~24 of \cite{Sch}.
By \cite[Lemmas~9.1--9.2 and the calculation following Lemma~9.2, pp.~23--24]{Sch}
the coefficient term is $\tr\xi(\gamma_0)$
and the remaining stalk trace is the local
deformation test of \eqref{eq:orb-one}.
The global classification and count of fixed
points with their volumes remain part of the
geometric theorem.

\proofstep{The two Frobenius conventions}
First consider the prime-to-$p$ correspondence. For
the away element $g^p$ the intersection subgroup is
$K^p\cap(g^p)^{-1}K^pg^p$. Here Frobenius is on the
first projection and the operator on cohomology uses
the first pullback and second pushforward
\cite[pp.~22--23]{Sch}. This reverses the direction in
\cite[pp.~432--433]{Kot92}. Thus in the notation giving
$K^pg^{-1}K^p$ there we use $g=(g^p)^{-1}$, and the
away test in the count is supported on $K^pg^pK^p$.
See also \cite[p.~28, n.~6 and p.~30]{SchDef}. The coefficient
trace is still $\tr\xi(\gamma_0)$.

At $p$ there is also a cyclic shift of coordinates
which can be invisible in residue degree one.
Kottwitz uses dual crystalline cohomology with
$\Phi=\delta\sigma$, $\Phi^s=\pi^{-1}$ for virtual
Frobenius $\pi$, and the Lie module is
$\sigma^{-1}(\Phi\Lambda/\Lambda)$
\cite[pp.~403,431--432]{Kot92}.
For the contravariant convention, if $M_{\rm cl}$ is
the classical module defined using Witt covectors
over a perfect field, the crystalline module is
$\sigma^*M_{\rm cl}$, compatibly with Frobenius.
In the introduction to their monograph, Berthelot, Breen
and Messing~\cite[pp.~VII--VIII, (3) and the next display]{BBM}
describe the comparison over a perfect field by the
$\sigma$-semilinear coboundary from Witt covectors. Its
linearization sends $b\otimes m$ to $b\,\partial(m)$.
This explains the direction of the pullback in
\[
 W(k)\otimes_{W(k),\sigma}M_{\rm cl}(G)
       \xrightarrow{\ \sim\ } M_{\rm cris}(G).
\]
See \cite[Thm.~5.4.1, p.~9]{Rom} for the statement of
Berthelot--Breen--Messing's Theorem~4.2.14 and
\cite[proof of Prop.~4.3.9, p.~51]{ALB} for the same convention.

\proofstep{The comparison by classifying stacks}
We give a second derivation of the comparison needed here,
using Mondal's calculation in place of the crystalline
Dieudonn\'e comparison theorem. Let $A/k$ be an abelian
variety over a perfect field, $G=A[p^\infty]$ and $W=W(k)$.
Write $BH$ for the classifying stack of a commutative group
sheaf $H$. The isomorphisms we use are
\[
 H^1_{\rm cris}(A/W)
 \simeq H^2_{\rm cris}(BA/W)
 \xrightarrow{\sim} H^2_{\rm cris}(BG/W)
 \simeq \sigma^*M_{\rm cl}(G).
\]
For the first two arrows see \cite[Prop.~3.28 and Lemma~3.33]{MonOne}.
We recall the low-degree argument to distinguish these steps
from Corollary~3.29 there, which uses the very comparison
under consideration.

In the bar spectral sequence for $BA$ the terms in bidegree
$(r,s)$ on the first page are $H^s_{\rm cris}(A^r/W)$.
The constant row has no positive normalized terms.
In degree one the K\"unneth decomposition gives $r$ copies
of $H^1_{\rm cris}(A/W)$. Addition pulls a class back to the
sum of the two projections, as is seen by restricting to
the two axes. Thus the normalized degree-one row is concentrated
in column one. Since $H^2_{\rm cris}(\operatorname{Spec} k/W)=0$,
the term $(1,1)$ is the only contribution in degree two,
and no higher differential can enter or leave it.

For the middle arrow work first over $W_m(k)$ on the syntomic
site. Multiplication by $p$ on $A$ is a syntomic covering.
At a stalk write $D$ for the resulting abelian group.
Then $D/D[p^\infty]$ is uniquely $p$-divisible. Its positive
homology with $\mathbf F_p$ coefficients vanishes. Indeed it is
a filtered union of finitely generated $\Z[1/p]$-modules.
Their finite torsion has order prime to $p$, and
$\Z[1/p]^d$ is the direct limit of $\Z^d$ under multiplication
by $p$, which acts by $p^i$ on the $i$th exterior power.
Bar chains commute with these limits. The homology spectral
sequence for the extension by $D[p^\infty]$ therefore gives
an isomorphism on mod-$p$ homology under the inclusion,
since conjugation is trivial. Filtering $W_m(k)$ by powers of
$p$ gives the same assertion with these coefficients. This is
the bar complex comparison of \cite[Lemma~3.33]{MonOne}.
Applying derived Hom into the crystalline structure sheaf
and taking derived inverse limits gives the middle arrow.

Finally \cite[Prop.~2.2.3 and Cor.~2.2.7, pp.~17--18]{MonTwo}
identifies $H^2_{\rm cris}(BG/W)$ with $\sigma^*M_{\rm cl}(G)$.
At finite level this uses the classical Dieudonn\'e functor
on finite commutative groups of $p$-power order. The passage
to the limit has no $\varprojlim^1$ contribution since
$H^1_{\rm cris}(BG[p^r]/W)=0$ by \cite[Lemma~2.1.8]{MonTwo}.
The two descriptions compute the same cohomology on the
nerves with terms $G[p^r]^i$, which are local complete
intersections, by \cite[Def.~2.1.3 and Rem.~2.1.4]{MonTwo}.
The nerve commutes with the filtered union defining $G$.

The constructions are natural and commute with transport
by the field automorphism $\sigma$. In particular, for the
last comparison written $c_G:\sigma^*M_{\rm cl}(G)\to
H^2_{\rm cris}(BG/W)$, we have $c_{G^{(p)}}=\sigma^*c_G$.
Naturality for the relative Frobenius $F_G:G\to G^{(p)}$
gives
\[
 c_G\circ\sigma^* M_{\rm cl}(F_G)
   =H^2_{\rm cris}(BF_G)\circ\sigma^*c_G .
\]
This is compatibility with linearized Frobenius. The bar
maps have the same naturality, so the full comparison
respects Frobenius, endomorphisms and descent.

\proofstep{Comparison with the prismatic formulation}
The following calculation explains the conventions in
\cite{ALB}. Its use of Proposition~4.3.9 there imports the
classical comparison, so it is separate from the preceding
argument.

For an abelian variety $A$ over the perfect residue field $k$
we spell out the passage to cohomology. Evaluate on the crystalline
prism $(W(k),(p))$, with Witt Frobenius $\sigma$. By
\cite[Thm.~4.5.6 and Cor.~4.5.7, pp.~56--57]{ALB},
the first prismatic cohomology is the prismatic
Dieudonn\'e module of $A[p^\infty]$. Since $A/k$ is smooth
and this prism is bounded, crystalline comparison applies.
The base change by $\sigma$ is exact since $\sigma$ is an
automorphism. Thus \cite[Thm.~1.8(1), p.~4]{BSCompare} and
\cite[Prop.~4.3.9, p.~51]{ALB} give
\[
 \begin{aligned}
 H^1_{\rm cris}(A/W(k))
   &\simeq \sigma^*H^1_{\Delta}(A/W(k))\\
   &\simeq \sigma^*M_{\Delta}(A[p^\infty])
    \simeq \sigma^*M_{\rm cl}(A[p^\infty]).
 \end{aligned}
\]
In \cite[Thm.~4.5.6]{ALB} the edge map to cohomology
is natural in the coefficient sheaf. Hence it commutes with
the Frobenius of $\mathcal O_\Delta$, giving equivariance
also in Corollary~4.5.7 there.
These comparisons respect Frobenius and are functorial for
endomorphisms and descent maps. No lift of $A$ to characteristic
zero is needed. Compare \cite[Rem.~7.3.3, p.~97]{BrCon}
in the liftable case. Scalar pullback
commutes with duality of the free lattices. Thus if
the semilinear operator has matrix $\delta$ on the
dual crystalline side, it has matrix $\sigma^{-1}\delta$
in the corresponding classical coordinates. Here taking
the dual replaces a matrix by its inverse transpose,
as in the passage from $\alpha$ to $ {}^t\alpha^{-1}$
above.

In particular to pass between these indexings in
\cite[Prop.~7.2 and p.~23]{Sch}, the test expressed
in the shifted coordinates has the form
$b\mapsto\phi(\sigma^{-1}b)$. Here $\sigma$ acts on
$L_s$ and fixes the rational algebra. On the distinguished
factor it rotates the embeddings of the unramified
subfield. This changes no twisted orbital integral.
Indeed setting $x'=\sigma^{-1}x$ in the integral at
$\delta$ gives the integral for $\phi$ at
$\epsilon=\sigma^{-1}\delta$. For $u=\epsilon^{-1}$
we have $u^{-1}\delta\sigma(u)=\epsilon$.

On the twisted centralizer the transport
$z\mapsto\sigma^{-1}z$ is $z\mapsto\epsilon z\epsilon^{-1}$,
by $z\delta=\delta\sigma(z)$. Thus it is exactly the
identification for twisted conjugacy, and $\sigma$
preserves the ambient lattice volume. This proves the
invariance also with the deformation test, using the
same $\tau$ and the same level operators throughout.
For the double coset test this is the substitution on
\cite[pp.~432--433]{Kot92}.

\proofstep{Rationality and signs}

First, the two places where the good reduction
calculation of \cite[pp.~420--421]{Kot92}
uses splitting and quasi-splitness at $p$
need justification in this application.
Compare \cite[proof of Prop.~4.5.2,
pp.~31--32]{ChiH}. Their Definition~4.5.1 imposes a
condition on $\kappa(p\delta)$. We use their rationality
criterion here and compute $\kappa(\delta)$ below in the
inverse datum of Scholze. The crucial extra
condition in passing from a fixed point to
a rational semisimple class is conjugacy of
the product norm over $L_s$ to a rational
element. It holds here before taking orbital
integrals. The distinguished factor has cyclic
product, the étale part has an integral
representative and the multiplier has scalar
norm, by the local parametrization above.
We use only this issue in the fixed point
argument of \cite{ChiH}. We use neither its
spectral transfer nor its description by local
Langlands parameters.

Here is a direct local verification for these
data. For the polarized virtual abelian variety
attached to the fixed point the rational
endomorphisms respecting the PEL algebra at $p$
are the algebra of endomorphisms commuting with
semilinear Frobenius, by \cite[Lemma~10.8,
p.~406]{Kot92} and commuting also with the
given algebra action. The Frobenius is semisimple
in the sense of that lemma. Indeed the polarized
virtual object has semisimple endomorphism algebra
by \cite[Lemma~10.9, p.~407]{Kot92} and Frobenius
lies in its center, as in \cite[p.~419]{Kot92}.

In coordinates on the half above $u$, inside
the algebra of endomorphisms of the rational
isocrystal respecting the given algebra action,
the Frobenius commutation equation is
\[
                       Z=\delta\sigma(Z)\delta^{-1}.
\]
Here we use the covariant rational module, or
dually the right multiplication convention
above, with the dual endomorphism algebra
reversed. A scalar $p$ in Frobenius cancels in
this equation. On the distinguished factor this
fixed algebra embeds by projection onto the
initial coordinate after the cyclic reduction.

On the étale factors it embeds by conjugation
by $b$ of Lemma~\ref{lem:orb-lang}. Both maps
land in the original rational local algebras,
even on a division factor. On the opposite
half use the adjoint embeddings. This is
possible because $p$ splits in $B$, so the
involution interchanges the two halves and
the polarized Frobenius is a similitude.
Thus we obtain an embedding respecting the
involution into the local algebra of rational
linear endomorphisms commuting with the PEL
action.

Over an algebraic closure of $\breve L$
this embedding is given by the changes of basis
just described and their duals. The element $b$
itself need not be algebraic over $L_s$. In particular its restriction
to the commutative algebra of the chosen torus
gives both the algebra embedding on p.~420 and
the local embedding respecting the forms on
p.~421 of \cite{Kot92}. For the latter, the
ambient linear representations have the same
multiplicities after splitting, and two such
algebra embeddings are conjugate over the local
field by the linear intertwining test used in
Lemma~\ref{lem:orb-lang}.

Indeed impose the
equations simultaneously on a basis of the
embedded algebra. Existence over the larger
field makes the determinant polynomial nonzero
on the solution space over the field of
definition. The resulting conjugation identifies
the centralizers with their compatible measures.
This settles these
local requirements without a quasi-split
hypothesis at $p$.

The local class constraint on the support
is also explicit. Use $\delta$ as in
\cite[pp.~23,25]{Sch}, with the inverse
Shimura datum, and condition (c) of
\cite[p.~662]{KotSimple}. In the coordinates
of $G(\Q_p)$ the Kottwitz invariant of the
$\sigma$-class is determined by valuations
of the rational characters given by the norms
of the reduced norms in the separate factors
and by $\nu$. Indeed the character group of
the dual center is a permutation lattice with
one basis element per embedding in each matrix
factor and one for the multiplier.

On passing
to coinvariants one gets a free group with
one generator per orbit, detected by the orbit
sums of the dual basis. The valuation rule
on these characters is \cite[(7.4.3)--(7.4.5),
(7.5.1)--(7.5.2), p.~298]{KotIso}.
The distinguished determinant has valuation
$-1$ over $D$, and $D/L_s$ is totally
ramified, so the valuation of its norm in
$L_s$ is $-1$. The other components on this
side are units and the multiplier has
valuation $-1$.

These values are exactly the
sums for the cocharacter of $h_0^{-1}$, which
has one exponent $-1$ on the distinguished
matrix factor, zeros on the others and exponent
$-1$ on $\nu$ by \cite[p.~20]{Sch}. In
particular the norm on the multiplier at
the ordinary prime has valuation $-s$, while
the class constraint before taking the norm
uses $-1$.

\proofstep{Support of the weighted triple sum}
We use the weighted sum of \cite[\S8 and Thm.~9.3,
pp.~20, 24--25]{Sch}. We check the local conditions on contributing
triples explicitly. The corresponding calculation in the unramified
case is \cite[Lemmas~17.2 and 18.1, pp.~435--440]{Kot92}.
The matrix algebra hypothesis of \cite[\S5, p.~387]{Kot92}
need not hold for all factors above $p$ here.
Suppose a triple on the geometric side has nonzero
local contribution. In particular at $p$ we may
take $\delta$ in the indicated support. Write
$\gamma_0$ for its global semisimple class,
$\pi=\gamma_0^{-1}$ and $c=\nu(\gamma_0)^{-1}$.
Then $c>0$ by the compact unitary factor at infinity
and $v_p(c)=s$ by the multiplier calculation. We have
$\gamma_0\gamma_0^*=c^{-1}$ and the obstruction is
trivial by \cite[Lemma~2, p.~658]{KotSimple}, since the
global algebra is division.

For the remaining lattice
condition in Lemma~18.1 take the integral lattice in
these coordinates. We have
\[
                 \Lambda\subset\delta\sigma\Lambda
                                     \subset p^{-1}\Lambda .
\]
Indeed the distinguished elementary divisors are
$1,\ldots,1,\varpi_D^{-1}$, the other factors on
this half are integral units, and the opposite half
acts on the dual lattice by inverse adjoints times
a multiplier of valuation $-1$. The Witt action
preserves the chosen lattice. The same inclusions
hold in the initial coordinates after transporting
the lattice.

In particular $N_s\delta$ has inverse
preserving a lattice, so the roots of $\pi$ are
integral above $p$. Their complex absolute values
are $\sqrt c$ by ellipticity, since division by
$\sqrt c$ puts the archimedean element in a conjugate
of the compact group. These are the $c$-numbers in
the proof on p.~438 of \cite{Kot92}.

For precision, the divisibility condition there can
be verified directly, including at a division place
above $p$. Denote the global division algebra by
$\mathcal D$. The PEL algebra is $\mathcal D^{\rm op}$
and acts on $V=\mathcal D$ by right multiplication
\cite[pp.~20--21]{Sch}. Put $E=F[\pi]$, a field since
$\mathcal D$ is division. Write $d=[E:F]$ and $k=n/d$.
On the $F$-space $V$ every root of the minimal polynomial of $\pi$
over $F$ occurs with multiplicity $n^2/d=nk$.
The centralizer $C=Z_{\mathcal D}(E)$ is a central
simple $E$-algebra of degree $k$.

In fact over an
algebraic closure the $d$ embedding idempotents in
$M_n$ have the same rank by Galois symmetry, hence
each has rank $k$. The centralizer is the product of
the corresponding matrix algebras over the splitting
field. Furthermore $\mathcal D\otimes_F E$ is the
endomorphism algebra of the right $C$-space
$\mathcal D$, by left and right multiplication.
The map is injective by simplicity and the dimensions
agree since $C$ is division and $\dim_C\mathcal D=d$.

Consequently $k$ kills the Brauer class of
$\mathcal D\otimes_F E$. To see this without a period
formula, split $C$ over a finite Galois extension of
$E$. In matrix coordinates the descent actions are
$X\mapsto M_g g(X) M_g^{-1}$, since matrix algebra
automorphisms are inner by taking a basis adapted to
the images of the matrix units. The products
$M_g g(M_h)M_{gh}^{-1}$ are scalar. On the $k$-fold
tensor power the matrices
$(\det M_g)^{-1}M_g^{\otimes k}$ therefore satisfy the
exact cocycle relation, by taking determinants.

The associated semilinear vector space has a fixed
basis. Indeed the sums of all translates of vectors
span over the splitting field, since a linear form
annihilating them also annihilates the sums for
arbitrary scalar multiples of each vector. Linear
independence of distinct field automorphisms then
annuls the form on each vector. This independence
follows by taking a shortest nonzero relation and
evaluating it on $ax$ and $x$ with $a$ distinguishing
two automorphisms. Thus the tensor power descends
as a full matrix algebra. This proves the required
annihilation at every place away from $p$, since
$E$ has no real place.

At $w\mid p$ of $E$, normalize $v_w$ by the value
one on a uniformizer, and write $f_w$ for the
absolute residue degree. The condition of
\cite[pp.~437--438]{Kot92} is
\[
    k\left([E_w:\Q_p]\frac{v_w(\pi)}{v_w(p^s)}
          +\operatorname{inv}_w(\mathcal D\otimes_F E)\right)=0
                    \quad\text{in }\Q/\Z .
\]
The plus sign is due to the opposite PEL algebra,
and the slope uses the inverse of the isocrystal
norm. To verify the first term, first conjugate the
norm to $\gamma_0$ over $L_s$ itself. This is possible
by the linear intertwining argument above.

In fact
the solutions of $(N_s\delta)h=h\gamma_0$ in
$\mathcal D\otimes_\Q L_s$ form an $L_s$-space.
Geometric conjugacy makes the determinant of left
multiplication nonzero somewhere on this space after
extension of scalars. It is therefore nonzero at some
$L_s$-point. Here conjugacy in the ambient algebra
suffices for the calculation. Replacing $\delta$ by
$h^{-1}\delta\sigma(h)$ there gives $N_s\delta=\gamma_0$. Then
$\delta\sigma(N_s\delta)\delta^{-1}=N_s\delta$ shows
that $\delta$ centralizes $E$. Take the reduced norm
in $C$ at $w$ in this product.

We get
\[
 N_{E_w\otimes_{\Q_p}L_s/E_w}
      (\operatorname{Nrd}_{C}(\delta)_w)=\pi^{-k}.
\]
Indeed after splitting this is the determinant of
the product on the $k$-dimensional block. The algebra
$E_w\otimes_{\Q_p} L_s$ is a product of
$\gcd(f_w,s)$ unramified extensions of degree
$s/\gcd(f_w,s)$, by the cycles of residue Frobenius
on the embeddings of $L_s$. Writing $g=\gcd(f_w,s)$ and $a_j$ for the entries
of the reduced norm in those fields $H_j$, this gives
\[
 -k v_w(\pi)=\frac{s}{g}\sum_{j=1}^g v_{H_j}(a_j),
 \qquad
 k[E_w:\Q_p]\frac{v_w(\pi)}{v_w(p^s)}
            =-\frac{f_w}{g}\sum_{j=1}^g v_{H_j}(a_j)\in\Z.
\]
Here $v_{H_j}$ extends $v_w$ and in the second equality
the ramification index cancels.
In particular the calculation does not assume that
all factors above $p$ split.

Thus the supported triples meet the indicated conditions.
We use \cite[Thm.~9.3, p.~25]{Sch} for the weighted sum.
We spell out the rational existence and counting steps
behind this use, in particular where good reduction of the
group at $p$ might otherwise appear necessary.

\proofstep{Rational isogeny classes}
The converse in \cite[\S18, pp.~437--440]{Kot92} concerns
virtual objects up to isogeny. For its applicability without
the unramified matrix hypothesis see also the paragraph
between Proposition~4.5.2 and (4.6) of \cite[p.~32]{ChiH}.
We do not use the vanishing theorem entering (4.6).

\proofstep{Construction from a Weil integer}
We detail the passage to the virtual object in
\cite[Lemmas~10.9--10.13, pp.~407--410]{Kot92}.
In the present case $E=F[\pi]$ is CM. Indeed the
involution on $F$ extends by $\pi\mapsto c/\pi$,
which is complex conjugation at every embedding by
the absolute values proved above. Write
\[
 \mathfrak a=\prod_{w\mid p}\mathfrak p_w^{v_w(\pi)} .
\]
Then $\mathfrak a\overline{\mathfrak a}=(p^s)$.
Choose $h>0$ with $\mathfrak a^h=(z)$ by
\cite[Thm.~4.4]{Milne}, and put
\[
 a=2h,\qquad \pi_0=p^{sh}z/\bar z,\qquad u=\pi^a/\pi_0 .
\]
Thus $(\pi_0)=\mathfrak a^a$ is integral and every
complex absolute value of $\pi_0$ is $p^{sa/2}$.
Also $u$ is a unit at every place over $p$.
By Honda--Tate \cite[Thm.~2.1, p.~79]{MilAV},
\cite[Thm.~I]{ChaiOort}, one may take a simple
$A_0/\mathbf F_{p^{sa}}$ with Frobenius $\pi_0$
and let $E$ act on $X=A_0^{[E:\Q(\pi_0)]}$ through its
regular representation over $\Q(\pi_0)$.

We give also a construction using only the realization
of a CM type and good reduction in Steps~5--6 of
\cite{ChaiOort}. This suffices because we may increase
$a$. Write $E^+$ for the maximal totally real subfield.
Every place of $E^+$ over $p$ splits in $E$, since
$E=E^+B$ and $p$ splits in the imaginary quadratic
field $B$. Choose a totally real extension $K/E^+$
of degree $k$ totally ramified at every place above $p$.
For $k=1$ take $K=E^+$. Otherwise approximate the
coefficients of a monic polynomial of degree $k$,
Eisenstein at each of these finite places and having
$k$ distinct real roots at each real place. Both
conditions are open and weak approximation applies.
Then $L=EK$ is CM and each $w\mid p$ in $E$ has one
extension $v$ in $L$, of local degree $k$.

Put $q=p^{sa}$. For $v\mid w\mid p$ set
\[
 m_v=[L_v:\Q_p]\frac{v(\pi_0)}{v(q)}
      =k[E_w:\Q_p]\frac{v_w(\pi)}{v_w(p^s)} .
\]
These are integers by the divisibility proved above,
since $k$ kills the local Brauer class. They are
nonnegative and $m_v+m_{\bar v}=[L_v:\Q_p]$.
For one place of each conjugate pair choose $m_v$
embeddings into $\overline{\Q}_p$ inducing $v$.
At $\bar v$ take the conjugates of the remaining
embeddings. This defines a CM type as in
\cite[Step~2]{ChaiOort}, even if $\pi_0$ is real.

Realize the type by a CM abelian variety of dimension
$[L:\Q]/2$ with integral $\OO_L$-action and good
reduction $C$ over $\mathbf F_{q^i}$, enlarging the
field to define the action. Its Frobenius $\alpha$
lies in $L$: the rational Tate module away from $p$
is free of rank one over the scalar extension of $L$,
so the centralizer of $L$ in rational endomorphisms
has dimension at most $[L:\Q]$ and contains $L$.
The rank-one assertion follows on the complex fiber
by dimension and the comparison of torsion under
good reduction.

For clarity, the $v$-part of the $p$-divisible group
has height $[L_v:\Q_p]$ by the same rank calculation
on the characteristic-zero fiber and dimension $m_v$
by the Lie type and constancy of the idempotent ranks.
On its dual crystalline homology lattice the index
length for one Frobenius is $m_v$, hence for $sai$
iterations it is $sai\,m_v$. The latter operator is
$\alpha^{-1}$ in the convention of
\cite[pp.~403,431--432]{Kot92}. The rational module
has multiplicity one at each embedding of $L_v$:
Frobenius permutes the unramified factors transitively
and their dimensions sum to $[L_v:\Q_p]$. Taking
determinants therefore gives
\[
 [L_v:\Q_p]\frac{v(\alpha)}{v(p)}=sai\,m_v,
 \qquad v(\alpha)=i\,v(\pi_0).
\]
Away from $p$ both numbers $\alpha$ and $\pi_0^i$
are units and their complex absolute values agree.
All powers of their ratio are algebraic integers of
bounded degree with all conjugates of modulus one.
The coefficients of their minimal polynomials are
therefore bounded, so two powers coincide. Thus
$\alpha^j=\pi_0^{ij}$ for some $j>0$, as in
\cite[Step~7]{ChaiOort}. After extending the residue
field by degree $j$, take $X=C$ with its $E$-action
and replace $(a,\pi_0,u)$ by $(aij,\pi_0^{ij},u^{ij})$.
The relations needed below are unchanged.

Here a unit in the number field need not preserve the
initial integral lattice. The ring
$R=\Z_{(p)}[u,u^{-1}]$ is finite free over $\Z_{(p)}$
by integrality of both generators. Choose a basis
$r_1,\ldots,r_b$ and an integer $D_0>0$ clearing the
denominators of the endomorphisms $r_i$. Set
\[
 Y=\operatorname{im}\bigl(X\longrightarrow X^b,\quad
             x\longmapsto (D_0r_i x)_i\bigr).
\]
This map has finite kernel since $1$ is in the rational
span of the $r_i$. The matrices expressing $r_i u$ and
$r_i u^{-1}$ in the basis have entries in $\Z_{(p)}$.
After multiplication by integers prime to $p$ they
preserve $Y$, by the defining map. Their restrictions
are inverse in the prime-to-$p$ isogeny category before
clearing these denominators. Thus $u$ defines a
prime-to-$p$ quasi-isogeny on $Y$.

Compose the virtual descent with $u$ so that its
Frobenius is $u\pi_0=\pi^a$. Restriction of scalars to
$\mathbf F_{p^s}$ gives the cyclic matrix of
\cite[p.~403]{Kot92}, with identity subdiagonal and
upper right entry $\pi^a$. The first basis vector
is cyclic, so the minimal polynomial of this operator
$U$ over $E$ is $T^a-\pi^a$. Over $\Q$ it is killed
by the product of $T^a-\beta$ over the distinct
conjugates $\beta$ of $\pi^a$. This product is
separable and its roots have modulus $\sqrt c$ at
infinity and are integral at $p$. Thus the restriction
is $c$-polarizable by \cite[Lemma~10.3, p.~405]{Kot92}.
Evaluation at $\pi$ defines a character of $\Q[U]$.
By semisimplicity some simple summand therefore has
virtual Frobenius $\pi$ \cite[Lemmas~10.9 and 10.12,
pp.~407--409]{Kot92}.

\proofstep{The algebra action and multiplicity}
Use the factor $F\otimes_\Q\Q[\pi]\twoheadrightarrow E$
given by multiplication. For the resulting simple
$\mathcal D^{\rm op}$-object $X_\pi$, let $e$ be the
degree over $E$ of its endomorphism division algebra.
Lemma~10.13 of \cite[pp.~409--410]{Kot92} gives its
local invariants
\[
 \operatorname{inv}_w(\mathcal D\otimes_F E)
  +\begin{cases}
    [E_w:\Q_p]v_w(\pi)/v_w(p^s),&w\mid p,\\
    0,&w\nmid p .
   \end{cases}
\]
The opposite algebra accounts for the first sign.
For the second, the isocrystal formula
\cite[Lemma~11.3, pp.~410--411]{Kot92} has negative
slope and $\Phi^s$ acts as $\pi^{-1}$. Thus the
divisibilities above give $e\mid k$ by the local
criterion on p.~437 there. Since
$2\dim X_\pi=n[E:\Q]e$, the power $X_\pi^{k/e}$
has the required multiplicity $ne(k/e)=nk$.
Take the positive involution on the PEL algebra
$\mathcal D^{\rm op}$ tensored with $\pi\mapsto c/\pi$.
The regular trace form of the tensor product is the
tensor product of the positive trace forms, and the
action quotient inherits positivity by taking the
orthogonal complement of the involution-stable kernel.
The polarization $\lambda$ supplied by \cite[Lemma~9.2,
p.~402 and p.~439]{Kot92} consequently satisfies
$\pi^*\lambda=c\lambda$ by the Rosati identity.

The polynomial comparison must distinguish all embeddings
of $F$. In the notation of \cite[pp.~407,424,436--437]{Kot92}
take a primitive element of $E=F[\pi]$ acting on the
virtual object via the center and virtual Frobenius.
Its rational characteristic polynomial on the Tate
and crystalline realizations is the same. Each embedding
of $E$ therefore occurs $nk$ times by the calculation
above, hence $k$ times after Morita equivalence. This
compares the modules over the PEL algebra with Frobenius
on each simple component, even if $\Q[\pi]\ne E$.

For clarity, the comparison at $p$ in this step is rational.
Here $\Phi^s$ acts as inverse virtual Frobenius.
On one half the two Frobenius operators become cyclic maps
on the $s$ factors obtained by splitting $L_s/\Q_p$ over
$\overline{\Q}_p$. On one initial factor their $s$-th powers
are conjugate by semisimplicity and the prescribed polynomial
on each simple component after Morita equivalence. Propagate
an intertwiner around the cycle by Frobenius. The last
equation is just the intertwining equation for the $s$-th
powers. The equations commuting with the algebra and
intertwining the semilinear operators are linear over $\Q_p$,
so the determinant argument above gives an invertible
solution over $\Q_p$. The pairing determines the map on
the opposite half by inverse adjoint. If the two multiplier
representatives differ, their ratio has norm one and a
scalar change by cyclic Hilbert 90 identifies the two
pairing lines. Equivalently the local automorphism group
is a product of the multiplier torus and unit groups of
semisimple algebras on one half, with trivial first
cohomology by Hilbert 90.

At a finite place $\ell\ne p$ the difference class in
$H^1(\Q_\ell,I)$ is represented by the torsor of
isomorphisms from the rational Tate realization to
$V_\ell$ respecting the algebra, the forms up to
similitude and virtual Frobenius on the source and
$\gamma_\ell^{-1}$ on the target. Here $I$ is the
similitude automorphism group of the polarized virtual
object. The module comparison above and the comparison
of forms in \cite[pp.~439--440]{Kot92} give this torsor.
Exclude the primes dividing the order discriminants,
the degrees and denominators of the polarization and
the denominators of the chosen actions. Outside a
further finite set the adelic element and its inverse
preserve the standard lattices, and the order generated
by the center and Frobenius is maximal. After strict
henselization the orders split into matrix factors
exchanged in pairs. By Morita equivalence the lattices
on one half are free of equal ranks, and each
isomorphism extends to the other half by inverse
adjoint, allowing a common unit multiplier. Thus
the integral isomorphism scheme is a torsor under
a smooth group which becomes
$\mathbf G_m\times\prod_{\tau:E^+\hookrightarrow\overline\Q}\GL_k$
over the splitting ring. Its special fiber has a point by Lang's
theorem, which lifts by smoothness. The difference
class is thus neutral almost everywhere. At infinity
take the neutral class.
By \cite[Lemma~15.2, pp.~423--429 and pp.~439--440]{Kot92}
their product on the invariant dual center is trivial:
it is the quotient of the invariant of the prescribed
triple by that of the polarized object. Thus the
localization criterion \cite[Cor.~2.5 and Prop.~2.6]{KotEll}
applied to $I$ as on p.~440 of \cite{Kot92}
gives a global class.
To see its realization as in \cite[Lemma~17.1,
pp.~434--435]{Kot92}, write its cocycle as
$a_g=f^{-1}g(f)$ in the units of the semisimple
algebra of endomorphisms commuting with the PEL
action and Frobenius, by Hilbert 90. Since $a_g$
is a similitude, the line through $(f^{-1})^*\lambda$
is rational. The isomorphism $f$ from the original
object to this new form has cocycle $a_g$. At the
real place neutrality gives a real representative
of the isomorphism, so one of the two rays of the
rational line is positive. Choose a rational generator
on that ray. Commutation with Frobenius preserves
the multiplier $c$.
This supplies the prescribed rational class. The argument uses rational
forms throughout, prior to imposing a lattice.

\proofstep{The weighted orbital integrals}
Fix such a class with automorphism group $I$. The
prime-to-$p$ levels and the crystalline lattices are
described by the two coset conditions of
\cite[pp.~430--434]{Kot92}. On the distinguished half
Morita equivalence reduces freeness to lattices over a
product of discrete valuation rings. On the other factors
use the integral descent in the proof of
Proposition~\ref{prop:first-orbits}. The dual lattices
on the opposite half are then determined by the scalar
lattice of the pairing. This replaces the unramified
lattice transitivity argument.

We check the converse Lie condition for the lattices
at a geometric point. Write $L$ for the lattice on
the chosen half and $L'=\Phi L$. Then
\[
 L\subset L'\subset p^{-1}L,\qquad
 L^\vee\subset p^{-1}(L')^\vee\subset p^{-1}L^\vee
\]
on the two halves, with duals relative to the pairing
lattice. The factor $p^{-1}$ comes from the multiplier.
For the geometric Witt ring $W$ choose a generator of
the pairing lattice. Then $(u,v)\mapsto p\langle u,v\rangle
\bmod W$, valued in $p^{-1}W/W$, gives a perfect pairing of
\[
 p^{-1}(L')^\vee/L^\vee\quad\text{with}\quad p^{-1}L/L'.
\]
Indeed the annihilator of $L'/L$ in the dual of
$p^{-1}L/L$ is precisely $p^{-1}(L')^\vee/L^\vee$.
Use the same inverse Frobenius twist on all these
quotients to obtain the Lie convention above.

Write $P_U(b)=\det(1+t b\mid U)$ on the twisted quotients,
with $b$ a generic linear combination of an order basis.
Duality and the exact sequence for $L'/L$ give
\[
 P_{p^{-1}(L')^\vee/L^\vee}(b)\,P_{L'/L}(b^*)
        =P_{p^{-1}L/L}(b^*).
\]
The right hand side is the reduction of the full
characteristic-zero determinant on this half, computed
on the stable lattice. By the matrix units the strict
line gives exactly the selected standard summand in
$L'/L$, with zero contribution from the \'etale factors.
Cancellation in the polynomial ring therefore gives
the complementary determinant on the opposite half.
This proves the full determinant condition on the
lattices, also when the center is ramified.
For the level and deformation description compare
\cite[Lemmas~9.1--9.2]{Sch} and, in the split local
case, \cite[Props.~6.5--6.6, p.~30]{SchDef}.

Let $K_s$ denote the integral subgroup over $L_s$,
$K^p$ the base level away from $p$, and put
$X_f=G(\A_f^p)\times G(L_s)$. On $X_f$ the weight,
apart from the coefficient trace, is
\[
 W(x,z)=f^p(x^{-1}\gamma x)
       \varphi(z^{-1}\delta\sigma(z)),
\]
where $\varphi$ includes the multiplier test and $f^p$
is initially the characteristic function of the
double coset $K^pg^pK^p$. The integral basis change leaves
the deformation trace invariant. Normalize $K^p$ and $K_s$
to volume one for this calculation.

Let $xK^p$ denote the base coset under $p_2$.
For $a=x^{-1}\gamma x$ its refinement is a
choice of $k\in K^p$ such that $ak\in K^pg^p$, modulo
$K^p\cap(g^p)^{-1}K^pg^p$. If $a=k_1g^pk_2$, the solutions
are precisely $k_2^{-1}(K^p\cap(g^p)^{-1}K^pg^p)$.
Thus each admissible base coset has one refinement and
the away denominator is $\vol(K^p)$, as on p.~22 of
\cite{Sch}. The fixed
points in the class are counted modulo $I(\Q)$ acting
on the left, with the two level groups acting on the
right. At sufficiently small level the stabilizers
are trivial. Thus the weighted count is
\[
 \int_{I(\Q)\backslash X_f} W
 =\vol(I(\Q)\backslash I(\A_f))\,
       O_\gamma(f^p)\operatorname{TO}_{\delta,\sigma}(\varphi).
\]
Indeed the local identifications of $I$ with the respective
centralizers make $W$ left $I(\A_f)$-invariant. Integrating
first along its fibers gives the displayed volume and the
remaining two quotient integrals. For other Haar measures
the coset indicators carry the inverse level volumes,
as in \cite[pp.~432--433 and (19.2), p.~441]{Kot92}.

We recall how the coefficient is normalized in the counting
argument of \cite[\S\S17--19]{Kot92}. For a nonempty fiber
of that classification, with $I_0=Z_G(\gamma_0)$ and inner
form $I$ of automorphisms, the multiplicity is
$|\ker^1(\Q,I)|=|\ker^1(\Q,I_0)|$ by
\cite[(19.2)--(19.4), pp.~440--441]{Kot92}.
Here $\ker^1$ denotes the kernel of localization in
degree one at all places. The same calculation there
expresses this cardinality as
\[
 |\ker^1(\Q,G)|\,
 |\ker(\ker^1(\Q,I_0)\longrightarrow\ker^1(\Q,G))|.
\]
Indeed $Z(G)\subset I_0$, and
$\ker^1(\Q,Z(G))\to\ker^1(\Q,G)$ is onto in case A
by \cite[\S7 and p.~441]{Kot92}. Hence the localization
kernel map in the display is onto. More precisely a central
cocycle representing a given target class multiplies
cocycles of $I_0$ and carries the neutral fiber bijectively
onto that fiber, with inverse given by the reciprocal
cocycle. This proves the cardinality formula even when
the cohomology sets are viewed only as pointed sets.

Finally use the counting convention of
\cite[(19.4)--(19.6), pp.~441--442]{Kot92}.
The order of $\ker^1(\Q,G)$ multiplies both
the trace for a single canonical tower and
the triple sum with the kernel in the volume
factor $c(\gamma_0;\gamma,\delta)$. It cancels
before using Theorem~9.3, as in
\cite[pp.~22,25]{Sch}. Here the generic
identification with copies and the compatibility
of coefficients are used, with no assumption
that this kernel is trivial.

Write $f^p$ for an away test and
$g_p=f_{\tau,h}^\vee\otimes h'\otimes
e_{p^{-s}\Z_p^\times}$. For clarity the
spectral conversion gives
\begin{equation}\label{eq:orb-convert}
 \tr(\tau\times h^\vee\times h'\times
         e_{\Z_p^\times}\times f^p\mid[H_\xi])
   =\sum_{\pi_f} a(\pi_f)\,
                \tr\pi_f(g_p\otimes f^p).
\end{equation}
Indeed use the pseudostabilization in
\cite[(5.1)--(5.3), pp.~661--663]{KotSimple}
in precisely the form of \cite[proof of
Cor.~9.4]{Sch}. To see the replacement for
the good-reduction local step there, fix a
rational semisimple norm class at $p$. Its
stable class is one rational class, by the
linear intertwining test factor by factor.

There is at most one relevant twisted class
by the same test for the cyclic product and
the étale factors, and by Hilbert 90 on the
multiplier, also given by the linear test.
For a twisted class meeting the support, the two
centralizer signs agree by Proposition~\ref{prop:first-orbits}.
For a class disjoint from the support the twisted integral
vanishes regardless of its sign. Thus the
signed sum of twisted integrals at this class
is the signed stable integral of $g_p$,
including for singular semisimple elements.
Zero on one side without a matching class
gives zero on both sides. The support satisfies
condition (c) just checked, so imposing it
does not change the sum. No spherical
fundamental lemma at $p$ is used.

For the other steps the vanishing in
\cite[\S2, pp.~658--659]{KotSimple} applies
to the rational division group, independently
of the choice of $p$. Lemma~3.1 there supplies
the infinite stable integral with its sign,
centralizer volume and $\tr\xi(\gamma_0)$.
Explicitly, for the global inner form $I$ attached
to the triple the product formula for its local
signs is
\[
            e(\gamma)e(\delta)e(I_\infty)=1
\]
with $e(\gamma)$ the product away from $p$ and
infinity and $e(\delta)$ the sign at $p$
\cite[\S4.5.3, p.~33]{ChiH}.

Write $h(H)=|\ker^1(\Q,H)|$ and $\tau(H)$ for the Tamagawa
number. For the present division datum,
\[
 \tau(I)h(I)=\tau(G)h(G)=\gcd(2,n[F^+:\Q]).
\]
Indeed the numerator is the order of the component group
of the Galois-fixed dual center
\cite[pp.~125, 211--212]{HT99}. Inner twisting leaves this
center unchanged. For $I_0$ the matrix rank is $k=n/[E:F]$
over $E=F[\pi]$ as above. The computation of
\eqref{eq:dual-center-parity} gives
$k[E^+:\Q]=n[F^+:\Q]$, the same exponent as for $G$.

Let $v_\infty$ denote the volume of the compact quotient
$A_G(\R)^0\backslash I(\R)$ by the connected split center.
With compatible measures the coefficient of the orbital
integrals is therefore
\[
 c(\gamma_0;\gamma,\delta)
   =\frac{\tau(I)h(I_0)}{h(G)v_\infty}
   =\frac{\tau(G)}{v_\infty},
\]
since $h(I)=h(I_0)$. Compare
\cite[(4.6)--(4.8), pp.~32--33]{ChiH}, here retaining the
localization kernels. Rescaling a centralizer measure
multiplies its volume and divides the orbital integral by
the same factor. This gives the coefficient of (5.1) and
the stable sum (5.2) of \cite[pp.~661--663]{KotSimple}
with finite test $g_p\otimes f^p$. Lemma~4.1 and (4.1)
there give (5.3), and the spectral sum (5.4) is
\eqref{eq:orb-convert} with $a(\pi_f)$ as defined on p.~657.
In particular the
pseudo-coefficient at infinity in this formula
is normalized for $a(\pi_f)$. The alternating
multiplicity space has dimension $n a(\pi_f)$
by Lemma~\ref{lem:div-dimension}, in agreement
with \cite[Lemma~4.2, pp.~660--661]{KotSimple}.

To select the finite part in
Corollary~\ref{cor:div-sep}, choose $m'$ with
$d=\dim(\pi_p^w)^{U(m')}>0$ on the other factors
so $\tr\pi_p^w(h')=1$. Keep a common small
level at $p$ for the two finite tests, and a
sufficiently small away level at which $\pi_f$
has invariants. Only finitely many finite parts
at these levels contribute by finite-dimensionality
of cohomology and \cite[Lemma~4.2]{KotSimple}.
Choose $f^p$ of trace one on $\pi_f^p$ and
of trace zero on the other inequivalent away
modules, by the corner and matrix arguments
of Lemma~\ref{lem:div-parity}.

Linear extension
of \eqref{eq:orb-convert} from rational-valued
away tests permits this choice. Any coinciding
away module belongs to the very same finite
part by Corollary~\ref{cor:div-sep}. Thus
\begin{equation}\label{eq:orb-selected}
 \tr(\tau\mid[W_\xi(\pi_f)])\,\tr\pi_w(h^\vee)
      = a(\pi_f)\psi_u(p^{-s})\,
                         \tr\pi_w(f_{\tau,h}^\vee).
\end{equation}
Here $[W_\xi(\pi_f)]$ is the alternating
multiplicity space. We used the unramified
similitude character at the chosen orientation
and the identity
$\tr\psi_u(e_{p^{-s}\Z_p^\times})=\psi_u(p^{-s})$.
This proves the required special case of
\cite[Cor.~10.1, p.~26]{Sch} from its geometric
trace theorem.

\subsection{Following a trace up a tower}

\sectionopening{In this subsection, we transport the identity of
Proposition~\ref{prop:first-orbits} through a cyclic tower. We keep
track of the local extension and the power of Frobenius at each
step.}

We use the level-zero calculation \eqref{eq:unit-test} and
the definition of the multiplicity spaces in the proof of
Proposition~\ref{prop:sch-sph}. These precede the use there
of the following argument. No conclusion of that proposition
is assumed. Fix one coefficient identification throughout.

\begin{lemma}\label{lem:first-global}
Let $F=TB$ with $T$ totally real of even degree over $\Q$
and $B$ imaginary quadratic. Fix a prime $p$ split in $B$,
a place $v\mid p$ of $F$, and a place $y\ne v,v^c$ of $F$
over a rational prime split in $B$, possibly also $p$.
Let $n>1$ and let $\Pi$ be a conjugate self-dual cuspidal
representation of $\GL_n(\A_F)$ with the infinitesimal
character of an algebraic representation and with
$\Pi_y$ supercuspidal. Fix $\ell\ne p$.

There are a continuous
$\ell$-adic representation $R$ of $G_F$ and an integer $a>0$
with $\dim R=an$, satisfying the test identity
\eqref{eq:first-test} below and having the following two
consequences.
\begin{enumerate}
\item For almost all places $w$ of absolute residue degree one,
every lift $\tau$ of geometric Frobenius at $w$ satisfies
\begin{equation}\label{eq:first-good}
 \frac{\tr R(\tau)}{a}=q_w^{(n-1)/2}
                    \sum_{j=1}^n\alpha_{w,j},
\end{equation}
where $\alpha_{w,j}$ are the spherical roots of $\Pi_w$.
\item If $\Pi_v$ is supercuspidal then, for $D=F_v$,
\begin{equation}\label{eq:first-bad}
 \operatorname{Av}_{i\in I_D}\tr R(\Phi i)=0 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Use the datum of \cite[Lemma~8.1, pp.~19--21]{Sch}
with division pair $y,y^c$ and representation $\Pi^\vee$.
For the conclusion of \cite[Thm.~10.5, p.~27]{Sch}
in this situation, the required descent and
separation follow from Corollary~\ref{cor:div-sep}. Square
integrability modulo center holds at $y$ and the contragredient
still has the required infinitesimal character. The distinguished
place $v$ differs from both division places. This is the precise
splitting requirement on p.~20 of that paper. The other factor
$D'$ on p.~21 may contain a division factor above the very same
rational prime. Arrange unramified similitude component at $p$.

For the resulting $\pi_f,\xi,\psi$ take the sum $W$ of the
actual cohomology multiplicity spaces and put
$R=(W\otimes\chi_\psi)^{\rm ss}$,
$a=|a(\pi_f)|$. Here $\chi_\psi$ is restricted
from $B$ and the superscript denotes global semisimplification,
which does not change traces even at bad places. By
Lemma~\ref{lem:div-dimension} we have $\dim R=an>0$. At $w=v$, and at every $w\nmid\ell$
over a rational prime split in $B$ away from the division pair
with unramified similitude component, the selected
identity \eqref{eq:orb-selected} gives
\begin{equation}\label{eq:first-test}
 \frac{\tr R(\tau)}{a}\tr\Pi_w(h)
        = \tr\Pi_w(f_{\tau,h})
\end{equation}
for every lift of one geometric Frobenius and each normalized
subgroup indicator $h$ used here.

In fact $\pi_w\simeq\Pi_w^\vee$
by \eqref{eq:div-split}. The
transpose-inverse on both tests in Corollary~10.1 therefore
returns the original tests on $\Pi_w$ by
\cite[(2.1.22)]{Wed}. The local character there is the restriction
of $\chi_\psi$ by reciprocity, and the common sign cancels.
Indeed if $w$ has residue degree $f$ over the split
rational prime $t$, the factor $\psi_{w|_B}(t^{-f})$
on the test side becomes $\psi_{w|_B}(t)^f$ on the
Galois side. It is the value on the restriction of
the chosen Frobenius, by Lemma~\ref{lem:art}.
This also explains the use of the dual in the descent.
We use \eqref{eq:first-test} directly. In particular we do
not appeal to \cite[Thm.~10.6, p.~27]{Sch}, which assumes
parts (a) and (b) of the local theorem there.

All but finitely many degree-one places satisfy the required
splitting and unramified conditions and have $\Pi_w$ spherical.
Use the spherical unit, of trace one. Formula
\eqref{eq:unit-test} and the $j=1$ case of the elementary
Satake calculation \eqref{eq:sat} give \eqref{eq:first-good}.
At $v$ use $h=e_{C_m}$ with $m\ge1$ large enough that
$\Pi_v^{C_m}\ne0$. Averaging \eqref{eq:first-test} and using
Corollary~\ref{cor:first-vanish} gives \eqref{eq:first-bad}.
This deduction requires no preliminary local parameter.
For clarity, in the application to termination the infinitesimal
character is that of the trivial coefficient.

For this case
the descent can also be read directly in the public preprint.
Apply \cite[Thm.~V.1, pp.~198--199]{HT99} to transfer $\Pi^\vee$
to the algebra, using square integrability at both $y,y^c$.
Uniqueness gives invariance under the involution denoted by
$\#$ there. In \cite[Lemma~VI.6, pp.~207--210]{HT99} the
two central exponents in the infinity type are zero. Hence
$\psi$ is trivial at infinity and can be chosen unramified
at $v|_B$ by Lemma~\ref{lem:sim-char}.

The corresponding algebraic coefficient is trivial
by its highest weight. Theorem~VI.4 and Corollary~VI.5 there
give occurrence in cohomology, and the formula on pp.~201--202
gives the stated split components. The separation of finite
parts used in \cite[Cor.~10.1]{Sch} is the assertion of
\cite[Cor.~VI.2, p.~205]{HT99} at the split prime.
In the systems used here this is precisely the final
assertion of Corollary~\ref{cor:div-sep}.
\end{proof}

\begin{lemma}\label{lem:first-follow}
Suppose a tower of CM fields over $F$ as in
Lemma~\ref{lem:first-global} is obtained by composing with
prime cyclic totally real extensions of the successive real
subfields. Assume that $y$ splits completely throughout.
For the successive cyclic lifts of $\Pi$, choose the data of
that lemma using any prolongation of $y$ and a fixed chain of
prolongations of $v$. Denote the data at the top by $F',\Pi',R',a'$.
Then
\[
               \frac{\tr R'(g)}{a'}=\frac{\tr R(g)}{a}
                     \qquad(g\in G_{F'}).
\]
\end{lemma}
\begin{proof}
The degree of the real subfield remains even.

By strong cyclic
base change \cite[Ch.~3, Thms.~4.2 and 5.1]{AC} every lift is
cuspidal, since at the preserved place its local support is a
singleton of full rank. More explicitly each lifted isobaric
member would contribute positive rank there. The original
cuspidal representation is unitary since the absolute value of its central character
is a real norm power, which conjugate self-duality makes trivial.
The lifts remain unitary. The complex components are copied,
and conjugate self-duality follows from the good-place rule
and cuspidal strong multiplicity one \cite{JS}.

Away from finitely many rational primes, each absolute
degree-one place $w'$ of $F'$ lies over a degree-one place
$w$ of $F$, both completions are the same rational local field,
and this holds at every intervening step. The place thus splits
at each cyclic step. The spherical components agree by strong
lifting and the two residue sizes coincide. Apply
\eqref{eq:first-good} on both sides to the same lift of geometric
Frobenius. The hypotheses exclude only finitely many further
places.

The resulting conjugacy classes of lifts are dense
in $G_{F'}$. Indeed, for any finite Galois quotient each
class occurs with positive density by
\cite[Ch.~VIII, Thm.~7.4]{CFT}, also for geometric Frobenius
by inversion. The excluded higher degree places have a convergent
sum of reciprocal norms, bounded by $[F':\Q]\sum_r r^{-2}$
over rational primes $r$. Thus every class in every finite
quotient is met. After multiplying through by $aa'$ the
identity follows by continuity in the coefficient field.
In particular the trace at powers of a
good Frobenius was not used.
\end{proof}

\subsection{Unramified entries at all powers of Frobenius}
\label{sec:first-powers}

\sectionopening{In this subsection, we recover the unramified
characters in the local support from the traces at every positive
power of Frobenius. We use the lifted identities of
Lemma~\ref{lem:first-follow}.}

\begin{theorem}\label{th:first-powers}
In Lemma~\ref{lem:first-global} let $\Phi$ be any geometric
Frobenius lift at $v$, with $q=q_v$. Write $S$ for the
submultiset of unramified lines in the supercuspidal support
of $\Pi_v$. Then for every positive integer $j$,
\begin{equation}\label{eq:first-powers}
 \frac1a\operatorname{Av}_{i\in I_{F_v}}\tr R(\Phi^j i)
     =\sum_{\chi\in S}
             \bigl(q^{(n-1)/2}\chi(\varpi_v)\bigr)^j.
\end{equation}
The associated graded of the filtration by the kernels of
powers of the monodromy operator has an inertia-fixed space
of dimension $a|S|$. The roots of $\Phi$ on that space are
the displayed bases, each repeated $a$ times with multiplicities.
In particular, if $|S|=n$, inertia acts unipotently on $R$,
and \eqref{eq:first-powers} holds separately for every $i$
without averaging.
\end{theorem}

\begin{proof}
Any two choices with the good-place identity have identical
normalized traces everywhere by the degree-one density
argument of Lemma~\ref{lem:first-follow} for the trivial tower.
We may therefore use the cohomology space of
Lemma~\ref{lem:first-global} with the prescribed unramified
similitude component. For $j=1$ take $m\ge1$ sufficiently large that
$D_m(\Pi_v)>0$. Average \eqref{eq:first-test} with
$h=e_{C_m(n)}$, apply Theorem~\ref{th:first-full} and divide
by the fixed dimension.

Let $E/D$ be an unramified prime step. Every unramified line
$\eta$ on $E^\times$ is the lift of an unramified line $\eta_0$
on $D^\times$, by taking a root of its uniformizer value.
For a supercuspidal singleton $\sigma$, Lemma~\ref{lem:B} gives
\[
 [B_{E/D}\sigma,\eta]
      =\sum_{\xi\in X_{E/D}}[\sigma,\eta_0\otimes\xi].
\]
Every $\xi$ in this sum is unramified by reciprocity. Thus no
entry other than an unramified line can contribute to the new
unramified lines. Each original unramified line lifts to one
such line by the norm, raising its uniformizer value to
$[E:D]$. This proves the rule with multiplicities for every
unramified tower by induction.

Realize the unramified extension of $F_v$ of degree $j$ along
a chain of prime cyclic steps of CM fields, splitting $y$
completely. At each step apply the construction of
Lemma~\ref{rank:prescribe} with prescriptions only at split
places, giving the unramified character of prime order below
the selected place and the trivial character below the places
over $y$. For this use the original CM field need not be
unramified everywhere over its real subfield.

In the proof
there, use just the real base with the prime-order roots of
unity adjoined as the Kummer field for selecting auxiliary
primes. Its degree over the base is prime to the step degree,
so a power in that field was already a power downstairs by
the norm. No inert prescriptions, conditions on auxiliary
ramification or linear disjointness are needed. The resulting
totally real cyclic extension is automatically disjoint from
the CM quadratic extension over the real field.

At the top the residue size is $q^j$, the inertia group is
unchanged and $\Phi^j$ is a geometric Frobenius lift. Apply
the $j=1$ case there and compare normalized traces by
Lemma~\ref{lem:first-follow}. The rule for unramified lines
gives \eqref{eq:first-powers}.

On the graded space the inertia action factors through a
finite group. Its average projects onto the fixed space and
commutes with $\Phi$. The left side times $a$ thus gives the
power sums of an invertible matrix on this space. Equality
of positive power sums determines the multiset of nonzero
roots even without knowing the dimension. Indeed the matrix
of powers $1,\ldots,h$ of $h$ distinct nonzero numbers is
invertible by Vandermonde. This proves both assertions on the
fixed space. When $|S|=n$ it exhausts the graded space of
dimension $an$. Thus inertia acts trivially on every grade,
giving the last assertion by additivity of traces.
\end{proof}

Here it is essential to use the associated graded for the
averaging statement. Even for a single unramified string the
fixed space in the original representation can be smaller
when monodromy is nonzero. This computation identifies the
roots on the graded invariants and imposes no equality of
monodromy ranks.

\begin{corollary}\label{cor:arbitrary-first}
Let $F$ be CM, $\Pi$ a conjugate self-dual cuspidal representation of
rank $n>1$ with algebraic infinitesimal character and
$\Pi_y$ supercuspidal at one finite place. Let $R$
be a continuous $\ell$-adic representation of $G_F$ of
dimension $an$ with $a$ a positive integer, satisfying
\eqref{eq:first-good} at almost every degree-one place
for all geometric Frobenius lifts there. For any
$v\nmid\ell$ the assertions of Theorem~\ref{th:first-powers}
hold for $R$ at $v$. If $\Pi_v$ is spherical, $R$ is
unramified there, with Frobenius eigenvalues
$q_v^{(n-1)/2}\alpha_{v,i}$ each taken $a$ times.
\end{corollary}

\begin{proof}
We can use Lemma~\ref{lem:first-global} at the given
completion even if $F$ did not initially have the required
form. Choose an imaginary quadratic field $B$ not contained
in $F$ in which the primes below $v,y$ split. Indeed a
negative rational number can be chosen locally a square
at both primes and of valuation one at a new odd prime
unramified in $F$. Pass to $FB$, a CM field of even
real degree $[F:\Q]$. Both places split completely in
this quadratic extension.

The lifted cuspidal representation remains cuspidal
by the unchanged supercuspidal component, and its infinite
types and conjugate self-duality are preserved. The places
we use are now split over the real subfield. If necessary
take one further real quadratic compositum splitting
these places completely, by the same construction with a
positive number and a new unramified prime. We can then
choose a place over $y$ distinct from the selected place
over $v$ and its conjugate, even when $v=y$ or $v=y^c$.

Each step preserves \eqref{eq:first-good} for the
restriction of $R$, since almost all degree-one places
upstairs have the same completions as the places below.
The required local comparison at the selected place is
unchanged. The lift here is strong by
\cite[Ch.~3, Thms.~4.2 and 5.1]{AC}, as in
Lemma~\ref{lem:first-follow}. Compare the restricted
$R$ with the cohomology space supplied over the new
field using the degree-one argument of that lemma.
Their traces divided by their respective multiplicities
agree. Thus \eqref{eq:first-powers} holds for $R$,
and the same graded calculation recovers the dimension
and roots.

For a spherical component the Langlands quotient
description has only singleton segments of unramified
lines by Section~\ref{sec:sat}, also
\cite[(4.1.3), p.~40]{Wed}. Hence smooth
inertia is trivial, since it is finite and acts trivially
on the grades. The component is also generic, so no
two inducing lines differ by $|\cdot|$ by
\cite[(2.2.9), (2.4.4)]{Wed}. The listed eigenvalues
therefore have no ratio $q_v^{-1}$. The monodromy
operator takes each generalized eigenspace to the
one whose eigenvalue is multiplied by $q_v^{-1}$,
hence vanishes. This proves unramifiedness.
\end{proof}

\subsection{All characters in a local support}\label{sec:first-lines}

\sectionopening{In this subsection, we twist the identity of
Theorem~\ref{th:first-powers} to recover ramified characters as well.
We then treat the tame case in Corollary~\ref{cor:first-tame}.}

Traces with character twists recover more than inertia
invariants. In particular, at a place with a vector of
Iwahori type they determine the whole semisimple Weil
action, including Frobenius on every inertial character,
even when the local representation is a proper subquotient
of a principal series.

\begin{theorem}\label{th:first-lines}
Let $F$ be CM and let $\Pi$ be a conjugate self-dual
cuspidal representation of rank $n>1$ with the infinitesimal
character of an algebraic representation. Suppose $\Pi_y$
is supercuspidal at some finite place. Let $R$ be any
continuous $\ell$-adic representation of $G_F$ of dimension
$an$ for $a\in\Z_{>0}$ satisfying \eqref{eq:first-good} at almost
every place of absolute degree one, for every geometric
Frobenius lift there. For $v\nmid\ell$ write $D=F_v$,
$q=q_v$, $\Phi$ for a geometric Frobenius lift, and
$\varpi=a_D(\Phi)$. Write $R_{\rm W}$ for the smooth Weil
action of Proposition~\ref{prop:monodromy} on $R|_{G_D}$.

In the semisimplification of $R_{\rm W}$ the one-dimensional
constituents, with $\iota$ understood, are exactly
\begin{equation}\label{eq:first-lines}
 \coprod_{\substack{\chi\in D_v(\Pi)\\ r(\chi)=1}}
       \big\{(\chi\,|\cdot|_D^{(1-n)/2})\circ a_D\big\}^{\sqcup a}.
\end{equation}
In particular, if the entire support consists of lines,
for every $g\in W_D$ one has
\[
 \iota\det(1-XR(g))
    =\prod_{\chi\in D_v(\Pi)}
       \big(1-X(\chi\,|\cdot|_D^{(1-n)/2})(a_D(g))\big)^a .
\]
In this last case, if no two entries differ by a factor
$|\cdot|_D$, inertia has finite image.
\end{theorem}

\begin{proof}
Make the split quadratic extensions in the proof of
Corollary~\ref{cor:arbitrary-first}. They preserve
the local data and give a separate supercuspidal
place $y$ as required in Lemma~\ref{lem:first-global}.
Denote the new field and data by the old letters.

Fix any smooth character $\theta$ of $\OO_D^\times$.
It has finite order. By Lemma~\ref{lem:char} choose a
finite-order Hecke character $\mu$, trivial at infinity,
with restriction $\theta^{-1}$ on the units at $v$, value
one on $\varpi$ and trivial component at $v^c$. Then
$\xi=\mu/\mu^c$ has the same prescriptions at $v$ and
$\xi^c=\xi^{-1}$. The cuspidal representation $\Pi\otimes\xi$ still satisfies
Lemma~\ref{lem:first-global}, with the same $y$. The
normalized trace of $R\otimes r_\ell(\xi)$ equals that of
the space supplied there for the twisted cuspidal representation. Indeed
the degree-one traces agree by \eqref{eq:first-good} and
global reciprocity. Apply the density argument of
Lemma~\ref{lem:first-follow}. Here $r_\ell(\xi)$ denotes
the finite character in geometric reciprocity, so locally
its value on $\Phi$ is one.

Let $V_\theta$ be the subspace on which smooth inertia acts
by $\theta\circ a_D$. It is stable under $R_{\rm W}(\Phi)$
since this character is invariant under conjugation by $\Phi$.
The projector onto it is the finite average of
$\theta(a_D(i))^{-1}R_{\rm W}(i)$ over inertia. We may
compute this average of traces with $R$ in place of
$R_{\rm W}$ even after multiplication by $\Phi^j$, since
on the filtration by the kernels of powers of the nilpotent
both actions have the same graded action.

Applying
Theorem~\ref{th:first-powers} to $\Pi\otimes\xi$ therefore
gives, for every $j\ge1$,
\begin{equation}\label{eq:theta-powers}
 \frac1a\tr\big(R_{\rm W}(\Phi)^j\mid V_\theta\big)
    =\sum_{\substack{\chi\in D_v(\Pi),\ r(\chi)=1\\
                      \chi|_{\OO_D^\times}=\theta}}
             \big(q^{(n-1)/2}\chi(\varpi)\big)^j .
\end{equation}
Indeed a twist by a character preserves each support rank.
The unramified lines after twisting are precisely the
entries on this right side, and their uniformizer values
have not changed.

By Vandermonde inversion the displayed positive powers
determine the spectrum on $V_\theta$, since the operator is
invertible. Smooth inertia acts there through a scalar, so
triangularizing Frobenius splits the semisimplification
into the asserted lines. Conversely every smooth
one-dimensional constituent of the Weil action comes from
one of these characters on inertia by reciprocity.
Taking the corresponding inertia subspace is exact by
finite averaging, so no such constituent is missed.
This proves \eqref{eq:first-lines}.

If the ranks are
exhausted, the formula for the characteristic polynomial
follows on passing to the associated graded. Finally the
nilpotent preserves each $V_\theta$ and takes a generalized
Frobenius eigenspace of eigenvalue $\alpha$ to that of
eigenvalue $q^{-1}\alpha$ by the monodromy relation.
In the absence of the indicated pairs this makes it zero.
Proposition~\ref{prop:monodromy} gives finite inertia.
\end{proof}

\begin{corollary}\label{cor:first-tame}
In the situation of Theorem~\ref{th:first-lines}, suppose
$\Pi_v$ has a vector transforming on the standard parahoric
of block lengths $b_j$ by
$\prod_j\theta_j(\det\bar g_{jj})$, with $\theta_j$
characters of the residue multiplicative group, possibly
repeated. Then the full semisimple Weil comparison of the
theorem holds. In particular for $i\in I_D$ one has
\[
 \iota\det(1-XR(i))=
     \prod_j(1-X\theta_j(\overline{a_D(i)}))^{a b_j}.
\]
For each $\theta$ the number of Frobenius roots in
\eqref{eq:theta-powers}, including multiplicity $a$, is
$a\sum_{\theta_j=\theta} b_j$, where residue characters
are inflated to the units.
\end{corollary}

\begin{proof}
Local genericity and Proposition~\ref{prop:pc-table} show
that every center is a tame line. A segment of length $h$
contributes $h$ support entries with the same unit
character, one per occupied column for that segment. Reading
the column sums proves both multiplicity assertions by
Theorem~\ref{th:first-lines}.
\end{proof}

In particular, when one block has length one and nontrivial
character and the other block of length $n-1$ has trivial
character, the ramified support entry is isolated. Its
Weil eigenvalues and the action of inertia are fixed by
that single segment, and the monodromy is zero on this character
subspace. Repeated trivial characters may still support
nonzero monodromy. This is the distinction needed when
using the characteristic polynomial at a Taylor--Wiles
place.

\subsection{A tower of prime degrees decreasing the rank}

\sectionopening{In this subsection, we use the first trace to
construct a tower in which the supercuspidal rank decreases.
Theorem~\ref{th:first-stop} proves the termination needed for
Theorem~\ref{th:tower}.}

\begin{lemma}\label{lem:first-cusp}
For every rational prime $r$ and $n>1$ there is a
unitary supercuspidal representation of $\GL_n(\Q_r)$.
\end{lemma}
\begin{proof}
We give a construction to keep the second local
choice independent of the correspondence. Put
$G=\GL_n(\Q_r)$, $C=\GL_n(\Z_r)$,
$C_j=1+r^jM_n(\Z_r)$ for $j\ge1$, and $J=C_1$.
Take a matrix $A$ over $\mathbf F_r$ with irreducible
characteristic polynomial of degree $n$, for instance
multiplication by a generator of the multiplicative
group of the field with $r^n$ elements.

For a
nontrivial additive character $\psi$ of $\mathbf F_r$
set
\[
 \theta(1+rX)=\psi\bigl(\tr(A\overline X)\bigr).
\]
This is a unitary character trivial on $C_2$.
It extends to $ZJ$ for $Z$ the scalar subgroup.
In fact extend its restriction on $J\cap Z$ across
the finite abelian unit group modulo $r^2$, adjoining
one generator at a time and taking roots in the unit
circle, and set its value at $rI_n$ equal to one.

In every basis obtained by $k\in C$, and for every
cut into two positive blocks, $\theta$ is nontrivial
on the elements $1+r kXk^{-1}$ with $X$ supported
in the upper right block. Otherwise the opposite
block of $\overline k^{-1}A\overline k$ vanishes by
the trace pairing and that matrix has a proper
invariant subspace. The same holds for the lower
left block by exchanging the two blocks.
Consider the compact induction from the extended
character, with $G$ acting by right translations.
It is admissible.

Indeed a right $C_j$-fixed
function can be nonzero at $g$ only if the
character is trivial on $ZJ\cap gC_jg^{-1}$.
Write
\[
         g=k_1\operatorname{diag}(r^{a_1},\ldots,r^{a_n})k_2,
  \qquad k_i\in C,\qquad a_1\ge\cdots\ge a_n,
\]
by elementary divisors. If $a_i-a_{i+1}\ge j$,
the intersection contains the lower left block
elements just considered with $k=k_1$ at the cut
$i$, a contradiction. Bounded gaps give finitely
many lists modulo scalars. Compactness of $C$
then gives only finitely many double cosets,
each allowing at most one dimension of functions.

The inducing function supported on $ZJ$ and of
value one at $1$ is cyclic, by the definition of
compact induction. A maximal submodule missing it
exists by the union property for chains, so we
get a simple smooth quotient containing $\theta$.
It is admissible since taking compact invariants
is exact by averaging. No representation parabolically
induced from a proper Levi contains $\theta$.
Indeed a section transforming on the right by
$\theta$ and nonzero at $g$ would force triviality
on $J\cap g^{-1}Ng$ for $N$ the inducing unipotent
radical.

An integral basis adapted to the conjugated
flag exists since its intersections with $\Z_r^n$
are saturated, hence successive direct summands.
The intersection therefore contains the upper
right block elements for a proper cut in that basis.
This is impossible, and exactness of the same
averaging with character excludes all subquotients.
Thus our representation is supercuspidal by
\cite[(2.2.2), p.~22]{Wed}. Its central character
is unitary, so it is unitarizable by compact
support modulo center \cite[(2.2.7), p.~23]{Wed}.
Indeed, for a fixed nonzero smooth functional,
integrate the products of its matrix coefficients
with the conjugate coefficients over $Z\backslash G$.
The resulting invariant positive form has zero
kernel by irreducibility.
\end{proof}

\begin{lemma}\label{lem:first-produce}
Let $F/T$ be CM, unramified at the finite places.
Let $S$ be a finite set of at least two split places
of $T$, and choose a place $z$ of $F$ above each.
For each such $z$ fix a unitary supercuspidal $\beta_z$
of $\GL_n(F_z)$. There is a unitary conjugate
self-dual cuspidal $\Pi$ of $\GL_n(\A_F)$ of trivial
infinitesimal type, meaning the infinitesimal
character of the trivial representation, such
that $\Pi_z$ is an unramified twist of $\beta_z$
at each chosen $z$.

Moreover $\Pi$ may be taken
spherical at every finite nonsplit place.
\end{lemma}
\begin{proof}
Use the two cuspidal trace identities of Harris
and Labesse, with a twisted Euler--Poincaré test
at infinity. We need existence of some global
member, with no prescribed spherical system.

Take the unitary group $U$ of the standard
positive definite form and its quasi-split inner
form $U^*$. At every finite nonsplit place the
integral hyperbolic-plane construction of
Proposition~\ref{prop:definite-pair} makes the
groups isomorphic with their hyperspecial
subgroups. For even rank there is no line left
over. Write $\vartheta$ for conjugate inverse
transpose with the quasi-split inner conjugation
of \cite[\S1.1, pp.~2--3]{HL}. In even rank
the pinned matrix is skew-hermitian. At an inert
place multiply it by the trace-zero unit $u-\bar u$
for $u$ of residue outside the base residue field.

This gives a hyperbolic hermitian matrix with
unit antidiagonal entries, even in residue
characteristic two. At infinity use $i$ times
the pinned matrix in even rank. The resulting
matrix is a compact involution and its inner
conjugation is unchanged. Work on the coset
of $\vartheta$ in the restriction of scalars of
$\GL_n$ with this involution adjoined. We choose
tests on $U$ and on the coset having a common
stable transfer to $U^*$, as follows.

\begin{itemize}
\item At infinity use Haar probability on the
compact group and take the constant function one.
This is its Euler--Poincaré test with trivial
coefficient. On the twisted side take the
Lefschetz test for the trivial coefficient divided
by $2^{n[T:\Q]}$. Both transfer to the quasi-split
Euler--Poincaré test divided by the size of the
quasi-split real packet, by
\cite[\S4.6, Lemmas~4.4 and 4.6, pp.~31--32]{LabCM}.
In particular the twisted test is stabilizing
\cite[proof of Thm.~4.12, p.~40]{LabCM}.
The comparison is for the product at infinity.

The compact packet has size one in every rank.
\item Above $S$ use first projection of $U$ to
$\GL_n(F_z)$ and the test
\[
 h_z(g)=\mathbf1_{\{\operatorname{ord}_z\det=0\}}(g)
             \overline{\langle\beta_z(g)e_z,e_z\rangle}
\]
for a smooth unit vector $e_z$. In exchange
coordinates on the coset take $h_z\otimes e_J$
where $e_J$ is an open compact probability
average with $h_z*e_J=h_z$. The common transfer
is $h_z$ by convolution. These are respectively
a truncated coefficient of the contragredient and
a test constructed from it as in
\cite[\S1.9, pp.~14--16]{HL}.

In particular the
tests are strongly cuspidal.
\item At one more split place use a sufficiently
small compact open average on $U$, and its
tensor square in exchange coordinates. Such
places exist by \cite[Thm.~8.31]{Milne}. At
every remaining finite place take hyperspecial
averages, paired by \cite[Prop.~1.6.1,
p.~9]{HL}.
\end{itemize}

Write $f$ for the ordinary product. The quotient
$X=U(T)\backslash U(\A_T)$ is compact by
Lemma~\ref{lem:defcompact}. With a small enough
subgroup at the extra place, the trace on $X$
is $\operatorname{vol}(X)f(1)>0$. Indeed the
kernel argument of Lemma~\ref{lem:nonempty}
applies in every rank. The operator has finite
rank as it factors through the space on a finite
double quotient by a finite level and the whole
compact infinite group.

For a compact set of
representatives covering $X$, only finitely
many rational elements have conjugates by those
representatives in the initial support. Each
nonidentity element has a compact set of such
local conjugates disjoint from one at the extra
place. Shrinking eliminates all of them at once.
The entire spectrum here is cuspidal by anisotropy.

By \cite[Props.~1.10.4(B) and 1.10.5(i),
pp.~17--18]{HL}, the ordinary and twisted
cuspidal traces both equal the cuspidal trace of
the common transfer on $U^*$. Indeed at the first
chosen split place the ordinary inner form is
already split so the local Jacquet--Langlands
map there is the identity. There is a second
cuspidal place, and the twisted test at infinity
is a scalar multiple of the required one.
These propositions have no oddness hypothesis.

On the general linear side the quotient removes
the single diagonal positive real split subgroup
as in \cite[\S1.10, p.~16]{HL}, with the full
local tests used in the trace. Since the twisted
trace is nonzero some $\vartheta$-stable cuspidal
$\Pi$ contributes. Indeed the coset interchanges
distinct members of any orbit of size two, which
then have diagonal trace zero. Stability gives
$\Pi^c\simeq\Pi^\vee$, and $\Pi$ is unitary as
a cuspidal member of this Hilbert space.

On this member the intertwiner is, up to a
nonzero scalar, the tensor of local intertwiners,
normalized on the spherical lines almost
everywhere, by irreducibility and Schur's lemma.
The split factor in exchange coordinates has two
copies of the same representation and intertwiner
given by interchange. Its trace is therefore
\[
 \tr\bigl((\Pi_z(h_z)\otimes\Pi_z(e_J))
                         \operatorname{swap}\bigr)
              =\tr\Pi_z(h_z*e_J)=\tr\Pi_z(h_z).
\]
The finite-level operators have finite rank, so
this is the elementary matrix trace identity.
In particular $\Pi_z(h_z)\ne0$, and the
determinant-valuation intertwiner argument of
Lemma~\ref{lem:nonempty} gives an unramified
twist of $\beta_z$. The other nonsplit finite
components have hyperspecial invariants.

By the definition preceding \cite[\S4.6, Lemma~4.4, p.~31]{LabCM}
the Lefschetz trace at infinity is an alternating trace on
relative Lie algebra cohomology. Its nonvanishing therefore gives
nonzero cohomology with trivial coefficient, as in \cite[p.~120]{CL}.
For clarity, write $\mathfrak g$ for the
complexified Lie algebra, $K$ for a maximal
compact subgroup and $\mathfrak k$ for its
complexified Lie algebra. The relative resolution
of the trivial module has terms
\[
 P_j=U(\mathfrak g)\otimes_{U(\mathfrak k)}
                 \bigwedge^j(\mathfrak g/\mathfrak k).
\]
For the symmetric complement $\mathfrak p$ to
$\mathfrak k$ the differential is the alternating
sum of right multiplications by each exterior
entry with that entry deleted, since
$[\mathfrak p,\mathfrak p]\subset\mathfrak k$.

It squares to zero by the bracket relation and
Jacobi identity. The filtration by enveloping
degree plus $j$ has as associated graded the
ordinary polynomial Koszul resolution on
$\mathfrak p$ by the Poincaré--Birkhoff--Witt
theorem. Exactness follows by reducing the top
degree of a cycle at each step. The terms are
projective in the category of all $K$-locally
finite $(\mathfrak g,K)$-modules by compact
averaging, since homomorphisms out of them are
just $K$-maps out of the exterior powers.

For a central enveloping element, its action on
this resolution and multiplication by its value
on the trivial representation lift the same
map on the augmentation. They are homotopic,
lifting the difference in degree zero through
$P_1$ by projectivity and then lifting the
remaining difference in each degree through the
next term by exactness. On applying
$\operatorname{Hom}_{\mathfrak g,K}(-,\Pi_\infty)$
to the resolution the first action is also
the infinitesimal character of $\Pi_\infty$.
Nonzero cohomology forces the claimed equality.
\end{proof}

\begin{theorem}\label{th:first-stop}
Let $K/\Q_p$ be finite and $\pi$ irreducible supercuspidal on
$\GL_n(K)$ with $n>1$. There is a tower of prime cyclic extensions
of $K$ on which the successive cyclic lift of $\pi$ ceases to
be supercuspidal. More precisely, after choosing the cohomology
data below, one may take a tower to a finite Galois field $M/K$
killing the finite inertia action of the associated smooth Weil
module of the \emph{global cohomology space}, followed by an
unramified extension of degree at most its dimension, refined
into prime steps.
\end{theorem}

\begin{proof}
First twist $\pi$ by an unramified norm power to make its
central character unitary. It is then square integrable
modulo the center by compact support of coefficients there
\cite[(2.2.7)]{Wed}. An invariant positive inner product is
obtained by integrating products of coefficients with the
same fixed nonzero smooth functional over the quotient by
the center. The kernel is zero by irreducibility. Unramified
twisting changes no question of rank drop by Lemma~\ref{lem:B}.

Choose an imaginary quadratic $B$ split at $p$ by choosing a
negative rational number locally a square there. As at the
start of Lemma~\ref{lem:globalize} choose a totally real $T$
of even degree with two distinct places giving $K$. We can
also arrange that $TB/T$ is unramified at all finite places.
Indeed further adjoin to $T$ the square root of a positive
rational number which is a square at $p$ and belongs to the
square class defining $B$ at each rational prime ramified in
$B$.

This uses weak approximation and openness of square
classes, including at $2$. Retain a place with the original
completion. At the ramified primes the compositum now splits
over the new real field and elsewhere an unramified extension
stays unramified or splits under base change. Write $F=TB$
for the resulting field. Choose $v$ above the selected place
of $T$, so $F_v\simeq K$. By Chebotarev
\cite[Thm.~8.31]{Milne} in the Galois closure,
choose a rational prime $r\ne p$ splitting completely
in $F$ and a place $y\mid r$.

Apply Lemma~\ref{lem:first-produce} to the two
places below $v,y$, prescribing the unitary twist of
$\pi$ at $v$ and a supercuspidal representation from
Lemma~\ref{lem:first-cusp} at $y$. We get a $\Pi$
as in Lemma~\ref{lem:first-global}, with $\Pi_v$
an unramified twist of $\pi$ and $\Pi_y$
supercuspidal. In particular the division pair
$y,y^c$ in that lemma can here be taken away from $p$.

Take $R,a$ of that lemma with some $\ell\ne p$. Restrict $R$ to
$G_K$ via $v$. By Proposition~\ref{prop:monodromy} the filtration
by kernels of powers of the nilpotent has finite inertia on
its associated graded. Choose an open normal subgroup of $G_K$
whose intersection with $I_K$ lies in the kernel of the
finite smooth inertia action, and let $M$ be its fixed field.
This ensures triviality on the graded space. Such subgroups exist by the subspace
topology on inertia. The Galois group of $M/K$ is solvable
by \cite[Cor.~7.59]{Milne}.

Let $\Phi_M\in G_M$ be a lift of
geometric Frobenius. The matrix $R(\Phi_M)$ is invertible, so
for some $1\le d\le an$,
\[
                     \tr R(\Phi_M^d)\ne0.
\]
Otherwise the Newton identities would make even its determinant
zero. Over the unramified extension $L/M$ of degree $d$ we
can use $\Phi_M^d$ as geometric Frobenius. Since $I_L=I_M$
acts trivially on the graded pieces, and $\Phi_M$ preserves
the filtration,
\begin{equation}\label{eq:first-positive}
       \tr R(\Phi_M^d i)=\tr R(\Phi_M^d)\ne0
                        \qquad(i\in I_L).
\end{equation}
This use of powers is purely linear algebra on the original
space.

Refine $M/K$ by a composition series and $L/M$ by a prime
factorization of $d$. Realize these local prime steps in a
CM tower by Lemma~\ref{rank:prescribe}. At the real subplace
of the selected prolongation of $v$ use the character of
the prescribed prime extension given by reciprocity. Here the
local real-subfield completion agrees with the CM completion
since the place is split. Prescribe the trivial character below
all prolongations of $y$ so they split completely. At each
stage the CM quadratic extension remains unramified at finite
places by base change. The prescribed local tower can be
followed inside the chosen algebraic closure by choosing
compatible prolongations at each step.

Use strong cyclic lifting all the way up. By
Lemma~\ref{lem:first-follow} the restriction of $R$ and the
space $R'$ upstairs have equal normalized traces on $G_L$.
If the final component at the place with completion $L$ were
supercuspidal, \eqref{eq:first-bad} for $R'$ would contradict
\eqref{eq:first-positive}. Hence the lift of $\Pi_v$ has
dropped in rank on its supercuspidal support. The support
of this lift is the corresponding iterated $B_*$ by
Lemma~\ref{lem:B} and strong lifting. The same is therefore
true for the starting $\pi$ by the norm twist rule.
\end{proof}

\begin{proposition}\label{prop:one-extension}
In the construction of Theorem~\ref{th:first-stop}
the field $M$ already suffices to make the entire
lifted support a list of unramified lines. More
generally, take any finite list of supercuspidals
over $K$, globalize each of rank greater than one
as in that theorem, and fix their respective spaces
$R$ with coefficient primes different from $p$.
Let $M/K$ be any finite Galois extension on whose
inertia all their smooth inertia actions and those
of the rank-one entries are trivial.

Then along
\emph{every} tower of prime cyclic steps to $M$
each lifted support consists of unramified lines.
\end{proposition}
\begin{proof}
Fix one such tower. The rank-one assertion is
reciprocity. For an entry of higher rank $n$,
realize the tower for its particular globalization
as in Theorem~\ref{th:first-stop}, splitting the
other supercuspidal place completely. By
Lemma~\ref{lem:first-follow} the lifted $\Pi'$
is cuspidal, and its normalized Galois traces are
those of $R/a$ restricted to the upper field.

Take a geometric Frobenius lift $\Phi_M$ at the
chosen place with completion $M$. Inertia $I_M$
is trivial on every grade for the filtration by
kernels of powers of the original monodromy
operator. Since $\Phi_M$ preserves the filtration,
\[
  \tr R(\Phi_M^j i)=\tr R(\Phi_M^j)
                 \qquad(i\in I_M,\ j\ge1).
\]
Thus Theorem~\ref{th:first-powers} upstairs gives
\[
 \tr R(\Phi_M^j)
   =a\sum_{\chi\in S}
      \big(q_M^{(n-1)/2}\chi(\varpi_M)\big)^j
                         \qquad(j\ge1),
\]
where $S$ consists of the unramified lines of
the lifted support. Every root on either side
is nonzero. Vandermonde inversion as in that
theorem gives $an=a|S|$, so these lines exhaust
the full rank. Undoing the pullback of the initial
unramified twist changes none of these conclusions.

We did not identify the global fields used for
different entries. The composite $B_*$ is defined
on local supports for the chosen tower. Each
global calculation proves the assertion for its
own entry under that same composite. This proves
the statement for every tower.
\end{proof}

\begin{corollary}\label{cor:first-all}
Lemma~\ref{lem:stop} and hence Theorem~\ref{th:tower} follow in
every rank without the numerical theorem, the cyclic splitting
theorem of Henniart, the local parameter construction of
\cite[Thm.~1.2]{Sch}, or the auxiliary weak tensor hypothesis.
\end{corollary}
\begin{proof}
One can use Proposition~\ref{prop:one-extension}
directly. Take the intersection of the finitely many
open normal subgroups used in the choice of $M$,
including the kernels on inertia for the rank-one
entries by the same subspace topology argument.
The resulting finite Galois extension admits a tower
by solvability, and the proposition proves the claim.

Alternatively, one can use just the supercuspidal vanishing of
Corollary~\ref{cor:first-vanish} for the rank drop, without
the full support or power formulas. In the finite-list argument in the
second proof of Lemma~\ref{lem:stop} substitute
Theorem~\ref{th:first-stop}
for the invocation of cyclic splitting and refinement.
It already gives a prime chain for each selected entry. The
maximal rank and its multiplicity decrease lexicographically.
After reaching lines take the abelian extensions killing the
unit characters and append a prime tower to the Galois closure
as in that proof. This proves precisely the termination
assertion used in the regular representation argument of
Theorem~\ref{th:tower}.
\end{proof}

This proof also supplies the local prime chains in the
unrestricted simultaneous reduction of
Section~\ref{rank:tower}, since they can be prescribed anew
in that construction. The auxiliary fields used to prove
existence of a local chain impose no splitting conditions on
the fields in which it is subsequently realized.

\proofstep{Geometric hypotheses}
The proof uses the geometric triple formula
\cite[Thm.~9.3, pp.~24--25]{Sch} in the range
of Section~\ref{sec:first-orbital}, including the
identification of the local deformation problem.
The conversion to a selected trace is proved there
using Kottwitz's pseudostabilization. The needed
descent and separation are given by
Corollary~\ref{cor:div-sep} using division transfer,
the compact trace comparison and the cohomological
multiplicity theorem. Lemma~\ref{lem:first-produce}
uses the two cuspidal trace identities, independently
of the globalization in \cite[Cor.~VII.3, p.~214]{HT99}.
These geometric and trace theorems are substantial
external theorems. This is a class~(b) proof in the
terminology of Section~\ref{sec:range}. It does
not give automorphy of the tensors in (WT).

\subsection{Keeping the inertia element in the trace}\label{sec:pointwise}

\sectionopening{In this subsection, we evaluate the trace before
averaging over inertia. In Proposition~\ref{prop:point-W} we construct
a rational Weil class compatible with cyclic restriction.}

There is a second use of the first double coset. We can construct
the supercuspidal correspondence itself as a trace, without
choosing a compatible family of finite matchings. We will prove
integrality and irreducibility at the end, by the finite
induction tests. Until then a positive rational combination of
Weil representations is allowed. This order of proof is important.
An actual representation of dimension $an$ in cohomology need
not \emph{a priori} be $a$ copies of anything.

We work with the test functions of \cite[\S2, pp.~7--9]{Sch}.
The construction and parabolic descent are due to Scholze.
We give the argument needed here at one relative Frobenius,
using only the congruence projectors. We do not assume the
identification in \cite[Thm.~2.7]{Sch} or any assertion there
that the trace is constant on a full supercuspidal support
after division by the dimension of fixed vectors.

\begin{lemma}\label{lem:point-product}
Use the notation of Section~\ref{sec:first-full}. Fix
$\tau\in\Phi I_D$ and $m\ge1$. In relative degree one
we use the deformation function itself as its associate,
as in Section~\ref{sec:first-orbital}. In rank $d$ put
\[
 U_m(\pi)=\tr\pi(f_{\tau,e_{C_m(d)}}),\qquad t_d=(d-1)/2 .
\]
For any smooth character $\chi$ of $D^\times$,
\begin{equation}\label{eq:point-lt}
 U_m(\chi)=D_m(\chi)\,\chi(a_D(\tau)).
\end{equation}
For normalized parabolic induction of finite length admissible
representations $\pi_i$ of positive ranks $d_i$, with
$d=\sum_i d_i$, we have
\begin{equation}\label{eq:point-product}
 q^{-t_d} U_m(\pi_1\times\cdots\times\pi_s)
 = B_m(d_1,\ldots,d_s)\sum_{i=1}^s
   q^{-t_{d_i}}U_m(\pi_i)\prod_{h\ne i}D_m(\pi_h).
\end{equation}
\end{lemma}

\begin{proof}
For the first assertion take any $\beta\in D^\times$ of
valuation one. Use $\beta$ itself as the Lubin--Tate prime.
The series $\beta X+X^q$ defines an $O$-module with this
series as the endomorphism $[\beta]$,
by \cite[Ch.~I, Prop.~2.12 and 2.14--2.15,
Cor.~2.17, pp.~33--34]{CFT}. Its height is one over $O$.
Indeed the iterates are monic of degrees $q^j$, reducing
to $X^{q^j}$, and give finite flat kernels of those degrees.

The map from level $j+1$ to level $j$ is finite flat and
surjective, by adjoining a root of $X^q+\beta X-Y$ over
the level-$j$ coordinate ring with coordinate $Y$. All
roots reduce to zero. This gives the divisible group,
since powers of $p$ are unit multiples of cofinal powers
of $\beta$, with the structural action on the Lie algebra
given by the linear terms.

On the special fibre $[\beta]$ is the $q$-power Frobenius.
Thus the relative Dieudonn\'e operator on the structural
summand is $\beta$, by the description on p.~7 of \cite{Sch}.
Indeed it is the $[\kappa:\mathbf F_p]$-th power of the
ordinary contravariant Frobenius, hence is induced by this
endomorphism, and $O$ acts on the structural summand through
the given embedding. This identifies the special fibre with
the one indexed by $\beta$. There are no deformation variables
in rank one by \cite[Prop.~2.3(i), p.~7]{Sch}.

The geometric
generic points at level $m$ are exactly the generators of
the torsion module $O/\beta^m O$ by the divisor condition
in Definition~2.2 there and \cite[Ch.~I, Prop.~3.4, p.~38]{CFT}.
There is a single geometric special point. In the nearby
cycles we get the permutation representation on these
generators in degree zero, since the map to the base is
finite and generically \'etale.

Write $a_D(\tau)=u\beta$. The arithmetic reciprocity convention
of \cite[Ch.~I, Thm.~3.6, pp.~38--39 and the local Artin map
on p.~40]{CFT} acts by $[u^{-1}]$ on this torsion for the
argument $u\beta$. To verify the identification with
reciprocity, vary the prime $b$ used in this construction.
By \cite[Ch.~I, Thm.~3.9, pp.~40--43]{CFT} the compositum
of the torsion tower with the unramified extension, and
the map to its Galois group, are independent of $b$.

For the argument $b$ itself both maps act by arithmetic
Frobenius on the unramified field and trivially on its
$b$-torsion tower, by the norm assertion in Theorem~3.6(c)
there. All uniformizers together generate $D^\times$.
We use the inverse of this common map. Thus the test at
$\beta$ is $|G_1(m)|$ if $u\equiv1\bmod\beta^m$ and zero
otherwise. As a function of $\beta$ it is the translate
of $e_{C_m(1)}$ by $a_D(\tau)$. This proves
\eqref{eq:point-lt} with the stated direction of reciprocity.

In arbitrary rank put
\[
 H_k(\rho)=\tr\rho\big(
      \mathbf1_{\mathcal B_k^0}\, f_{\tau,e_{C_m(k)}}\big),
\]
using pointwise multiplication. The cut formula needed now is
\begin{equation}\label{eq:point-cut}
 U_m(\pi)=\sum_{k=1}^d q^{(d-k)/2} b_m(d,k)
              \sum_{\rho\otimes\zeta}H_k(\rho)D_m(\zeta).
\end{equation}
The inner sum runs through the normalized Jacquet constituents
of type $(k,d-k)$ with multiplicities, including the uncut term
for $k=d$. Indeed for the two blocks $(A,B)$ of the first
step of Theorem~\ref{th:first-full}, the value is
\[
 b_m(d,k)\,f_{\tau,e_{C_m(k)}}(A)\,
                 |G_{d-k}(m)|\mathbf1_{C_m(d-k)}(B).
\]
In \cite[Prop.~5.1(i)--(iv), pp.~13--14]{Sch} the decomposition
is equivariant for the entire Weil group. Inertia fixes the
level structures on the \'etale part.

Its action on the connected
complex must be retained, which gives exactly the factor
at $A$. This is the only change in \eqref{eq:first-flag}.
The same two-block measure and Jacquet trace calculation gives
\eqref{eq:point-cut}. To see explicitly that one loses no
levels in this application, one can perform the calculation
on $C_{m'}$-fixed vectors at any sufficiently deep $m'\ge m$.
The two block functions are bi-invariant at this deeper level,
so integrating the first block gives its full trace and
integrating the second gives the dimension at $m$.

The functional $H_k$ vanishes on every proper induction.
The matrix argument of the second step of
Theorem~\ref{th:first-full} only required the basic support,
since multiplying by an element of $C_{m'}(k)$ does not
destroy irreducibility of the Eisenstein polynomial. Hence in
the geometric lemma for the induced representation, precisely
as in the fourth step there, only cuts contained in a single
factor contribute. For a cut of size $k$ in factor $i$, the
flag count is $B_m(d_1,\ldots,d_s)b_m(d_i,k)$ and
$q^{(d-k)/2}=q^{t_d-t_{d_i}}q^{(d_i-k)/2}$. Summing over
$k$ gives \eqref{eq:point-product}.
\end{proof}

\proofstep{Cyclic transfer for the unaveraged construction}
We give a version of the local argument in which
only a restricted support rule is needed. In
particular the full equality of norms in
\eqref{eq:gram} is unnecessary for the local
deductions below.

\begin{lemma}\label{lem:point-orbit}
Let $E/K$ be cyclic of prime degree. The
following assertions hold for the local cyclic lift.
\begin{enumerate}
\item A unitary supercuspidal lifts to the
irreducible product of a single multiplicity-free
Galois orbit of unitary supercuspidals. If lifts
of two supercuspidals have a common support entry,
the two original classes differ by a twist in
$X_{E/K}$. For $E/K$ unramified, the only
supercuspidals whose lifts contain an unramified
line are unramified lines.
\item Suppose the lift of an irreducible
representation is a product of unitary
supercuspidals.

Then so is the original
representation. On products of unitary
supercuspidals, and on their common real shifts,
one lifts the factors separately and adds their
supports.
\end{enumerate}
\end{lemma}
\begin{proof}
For the construction of
Section~\ref{sec:ell-separate}, part~1 follows from
Theorem~\ref{th:lab-single}, \eqref{eq:gram} for $\mathcal B$ as proved immediately before Theorem~\ref{th:lab-local}
and Corollary~\ref{cor:lab-conductor}.
For part~2, the segment operation of
Theorem~\ref{th:lab-local} keeps every length
and every real center exponent. The lifted
data have only lengths one and exponents zero,
so the original data do also. Conversely,
products of unitary supercuspidals are
irreducible and tempered, so their data lift
term by term. The twist rule gives the last
assertion. This proves both parts in that
construction without a local lifting theorem.

Here is the separate proof starting with
\cite[Ch.~1, Thm.~6.2, pp.~51--53,
Props.~6.7--6.8, pp.~59--60, and Lemma~6.10,
pp.~62--64]{AC}. In the first assertion the
orbit description follows from the paragraph
before Lemma~6.10 there and its two cases.
The constituents of the orbit have the same
real central exponent, which is zero by the
unitary central character. The lift of a real
twist is the same twist of the lift, since the
absolute value pulls back by the norm. Thus
intersecting lifted supports first require equal
real exponents.

Remove the common twist. Two
intersecting orbits coincide, with multiplicity
one on each entry. The two lifts therefore
coincide and the discrete case of Proposition~6.7
there gives the twisting assertion. An unramified
line is fixed by the Galois group, so an orbit
containing it gives rank one downstairs. For an
unramified extension, norms on units are onto
by reciprocity, proving the last statement of
part~1.

The tempered induction rule is proved on
pp.~52--53 of the same chapter. On general
representations the rule on pp.~59--60 lifts
the tempered blocks of the Langlands data
separately and preserves their real shifts.
If the lift is a product of unitary
supercuspidals, it is tempered, so all real
shifts in these data are zero. Write the
original tempered representation as an
induction of unitary discrete series. Each
such series lifts to a product of unitary
discrete series, which must all be
supercuspidal by uniqueness of the tempered
data. It remains to see that the discrete
series downstairs in this situation was
itself supercuspidal.

Here is a proof of this direction of the
assertion on p.~59 of \cite{AC}. Suppose the
discrete series downstairs were the unitary
generalized Steinberg representation of a
unitary supercuspidal $\sigma$ of rank $a$
and length $d>1$. Let $\theta$ generate
$\Gal(E/K)$. Its lift is $\theta$-discrete
by \cite[Ch.~1, pp.~53, 56 and 62]{AC}.
Under the hypothesis on the lift, it is
therefore induced from just one orbit of
distinct supercuspidals, by
\cite[Ch.~1, Lemma~2.8, p.~17]{AC}.
For the block element constructed below, the contracting
parabolic is proper, standard and $\theta$-stable. The twisted
character of this induced representation vanishes there.

Indeed the
Jacquet module for such a parabolic has no
$\theta$-stable irreducible subquotient. By the
geometric lemma, its possible terms distribute
the orbit among the Levi blocks without
cutting any supercuspidal. Stability would
force the set going to each block to be
invariant, contrary to transitivity. This
argument includes an orbit of size one.
The twisted trace of the Jacquet module is
zero. To see this even for a nonsplit
filtration, take the successive socles of
the finite-length module and its quotients.

They are preserved by the intertwiner and
their isotypic subspaces are permuted without
fixed points. Each twisted trace of a test
function is consequently zero. Now use the
twisted Casselman formula of
\cite[Ch.~1, Prop.~2.3, p.~12]{AC}.
For a proof see
\cite[\S5.10, pp.~82--84]{LemTwist}.
Apply it to the connected reductive group
$\operatorname{Res}_{E/K}\GL_{ad}$, the
automorphism $\theta$ and trivial twisting
character. The representation is admissible
of finite length. Regularity of the norm gives
twisted regularity by
\cite[Ch.~1, Prop.~2.2, pp.~11--12]{AC},
hence quasi-regularity by
\cite[\S5.4, p.~68]{LemTwist}.

The contracting parabolic and Levi may be
read on the norm since the $[E:K]$-th power
of $\operatorname{Ad}(g)\theta$ is the
adjoint action of the product norm
\cite[\S5.6, pp.~71--74]{LemTwist}. For the
block element used below they are standard
and the split center of the Levi is the standard
block scalar torus. The factor of the square
root of the modulus in that formula converts
the normalized Jacquet module to the unnormalized
one.

On the other hand one can choose a regular
elliptic norm $b$ in $\GL_a(K)$ with
$\tr\sigma(b)\ne0$, where the trace denotes
the character value. Indeed the lift of
$\sigma$ is $\theta$-discrete, so its twisted
character does not vanish identically on
the twisted elliptic set by
\cite[Ch.~1, Lemma~2.12(i), p.~19]{AC}.
For arbitrary unitary central character this also follows from
\eqref{eq:ell-W}, since the orbit size is positive.
Apply the lifting character identity. We may
arrange that the product norm of a representative
is $b$ itself by twisted conjugation, since the
regular norm is conjugate over $E$ to its
representative over $K$.

For strictly decreasing
integers $s_1>\cdots>s_d$ the block diagonal
element
\[
        \diag(\varpi_K^{[E:K]s_1}b,\ldots,
                       \varpi_K^{[E:K]s_d}b)
\]
is again a regular norm, using the same
representative multiplied by $\varpi_K^{s_i}$
in block $i$. Each block has all eigenvalues
of the same absolute value by ellipticity.
The indicated order makes the upper block
unipotent group the contracting radical, since
the absolute values strictly increase. By
the ordinary Casselman formula recalled on
p.~12 of \cite{AC} the character downstairs
is the character of its unnormalized Jacquet
module there.

For this parabolic the Jacquet
module is the external product of $d$ norm
twists of $\sigma$, by the segment Jacquet
formula used in \cite[Ch.~1, p.~62]{AC}.
Each block character is nonzero since the
scalar multiples of $b$ only introduce central
characters and norm powers. This contradicts
the vanishing upstairs by the lifting identity.
This proves part~2.
\end{proof}

In particular descent through an arbitrary
number of these steps from a product of
unitary lines requires only the preceding
lemma. This observation concerns the local
deduction once strong cyclic lifting is
available. It makes no assertion about removing
intermediate results from the published proof
of that global theorem.

A finite support $P$ will be called unitary here if every
entry is unitary. For the next argument we allow a common real
shift of such a support. Its product is irreducible by the
unlinked criterion \cite[(2.2.9), pp.~23--24]{Wed}, since
no two entries can differ by a norm shift of one. This remains
true after any tower of prime cyclic lifts. Indeed the lift
of a unitary supercuspidal gives unitary supercuspidals, and
a real norm shift is carried to the same shift, by
\cite[Ch.~1, Thm.~6.2 and Lemma~6.10, pp.~51,62]{AC}
and Lemma~\ref{lem:point-orbit}.

For a finite extension $K/\Q_p$ of residue size $q$, write $K_j$ for
its unramified extension of degree $j$ in the chosen closure.
Choose a factorization into prime steps when $j>1$, and
write $P_j$ for the successive lift of $P$. For $j=1$
put $P_1=P$. Denote the irreducible product of a support
of the indicated kind by $\pi(P)$. For $g\in W_K$ with
$d_K(g)=-j<0$, the element $g$ is a geometric Frobenius
lift over $K_j$. For the empty support set $u_{K,m}=0$.

For $P$ of total degree $n>0$ form
\begin{equation}\label{eq:point-functional}
 u_{K,m}(P,g)=
 q^{-jt_n}
 \frac{\tr\pi(P_j)(f^{K_j}_{g,e_{C_m(n)}})}
      {D_m(\pi(P_j))}.
\end{equation}
The superscript denotes the field of the test, and the fixed
vectors in numerator and denominator are taken at level $m$
over that field. We always take $m$ large enough for the
denominator to be nonzero. The product dimension formula and
Lemma~\ref{lem:point-product} give
\begin{equation}\label{eq:point-add}
 u_{K,m}(P,g)=\sum_{\rho\in P}u_{K,m}(\{\rho\},g).
\end{equation}
This uses additivity of the lift and does not require each
singleton to remain a singleton upstairs.

An unramified twist
by $\eta$ multiplies \eqref{eq:point-functional} by
$\eta(a_K(g))=\eta(\varpi_K)^j$. Indeed $a_K(g)$ is the norm
of $a_{K_j}(g)$ by Lemma~\ref{lem:art}. The determinant has
valuation one over $K_j$ throughout the support of the test.
The twist is trivial on the compact group.

\begin{proposition}\label{prop:point-W}
Fix $\ell\ne p$ and $\iota$ as above. For every supercuspidal
$\rho$ of rank $n$ over $K$ there is a unique positive rational
combination $\mathcal W_K(\rho)$ of irreducible smooth Weil
classes of total dimension $n$ such that
\begin{equation}\label{eq:point-W}
 \tr\mathcal W_K(\rho)(g)=u_{K,m}(\{\rho\},g)
                \qquad(d_K(g)=-j<0).
\end{equation}
This holds for every prime factorization and every $m\ge1$
at which the denominator is nonzero. It commutes with
unramified twists. In rank one it is $\rho\circ a_K$.

Extend $\mathcal W_K$ by addition on supports. In the setting
of Corollary~\ref{cor:arbitrary-first}, suppose that $P=D_v(\Pi)$
is a common real shift of a unitary support, with $K=F_v$.
Then, in the rational Grothendieck group,
\begin{equation}\label{eq:point-global}
 \mathcal W_K(P)=\frac1a
       [\iota R_{\rm W}^{\rm ss}]\otimes\nu^{t_n}.
\end{equation}
For a tower of cyclic prime steps from $K$ to $E$ and
any support $Q$ one has
\begin{equation}\label{eq:point-res}
 \mathcal W_E(B_*Q)=\operatorname{Res}^{W_K}_{W_E}\mathcal W_K(Q)
\end{equation}
with compatible embeddings of closures. In this
formula $B_*$ can simply be defined by extending
the lifts of supercuspidal singletons additively
at each step as in Lemma~\ref{lem:point-orbit}.
\end{proposition}

\begin{proof}
First, traces on these elements determine any semisimple
class with rational multiplicities. Clear denominators.
For each $i\in I_K$, the difference of the traces at
$\Phi^j i$, as a function of $j\in\Z$, satisfies the
recurrence given by the characteristic polynomial of $\Phi$
on the direct sum of the two modules. The constant coefficient
is nonzero, so vanishing for $j\ge1$ implies vanishing for
all $j$ by descending induction. Apply the trace argument
of Proposition~\ref{prop:const}. This also justifies the
use of trace comparisons after any restriction and
semisimplification.

In rank one \eqref{eq:point-lt} and the norm identity
give the result, including \eqref{eq:point-res}. For higher
rank first consider the global data in the proposition.
We claim that the right side of \eqref{eq:point-global} has
trace \eqref{eq:point-functional}. Make the preliminary split
extensions of the proof of Corollary~\ref{cor:arbitrary-first} so
that Lemma~\ref{lem:first-global} applies, preserving the
completion, the component and the restricted representation.
Realize the chosen unramified tower to $K_j$ by the
construction in the proof of Theorem~\ref{th:first-powers},
preserving the other supercuspidal place.

At the selected
place upstairs the strong lift has support $P_j$ and thus
is $\pi(P_j)$. By the degree-one density argument in
Lemma~\ref{lem:first-follow}, including the trivial tower,
the cohomology space there and the restriction of $R$ have
identical traces divided by their respective multiplicities.
Now apply \eqref{eq:first-test} upstairs to $g$ itself.
The trace of the smooth action on $g$ agrees with that
of the continuous action on $g$, since they agree on the
graded space for the kernels of powers of monodromy. Finally
$\nu^{t_n}(g)=q^{-jt_n}$. This proves the claim.

For $\rho$ supercuspidal of rank $n>1$ use exactly the
globalization in the proof of Theorem~\ref{th:first-stop},
up to and including the choice of $R,a$. It gives
$\Pi_v=\rho\otimes\eta$ for an unramified $\eta$, with
another supercuspidal place $y$. Define
\[
 \mathcal W_K(\rho)=
 \frac1a[\iota R_{\rm W}^{\rm ss}]
    \otimes\nu^{t_n}\otimes(\eta^{-1}\circ a_K).
\]
The local twist rule for \eqref{eq:point-functional} proves
\eqref{eq:point-W}. This proves independence of the
globalization and of the tower and level used at each $g$.
It also proves the unramified twist rule and rational
positivity with the asserted dimension. For the general
global support in the proposition, apply the claim and
\eqref{eq:point-add} with $m$ sufficiently large for each
fixed $g$. Uniqueness from traces proves \eqref{eq:point-global}.

To prove \eqref{eq:point-res} it suffices to treat one
supercuspidal at a time. Use the same globalization, now
realizing the given tower to $E$ with $y$ split completely
as in Theorem~\ref{th:first-stop}. The lifted support still
has the required form. Apply \eqref{eq:point-global} at
the top and compare traces by Lemma~\ref{lem:first-follow}.
The norm cancels the pullback of $\eta$ and
$\nu_K|_{W_E}=\nu_E$. This proves \eqref{eq:point-res}.
\end{proof}

\paperpart{Integral local classes and monodromy}\label{part:integralclass}

\section{Integral local classes and conductors}\label{sec:grp14}

\sectionopening{In this section, we construct an integral local class from a second place and compare conductors and scalars before the monomial comparison.}

\subsection{An integral local class from a second finite place}
\label{sec:point-tame}

\sectionopening{In this subsection, we use a second finite place to
prove integrality of the class in Proposition~\ref{prop:point-W}. We
obtain the preliminary bijection in Theorem~\ref{th:point-before}.}

There is a way to remove the rational
multiplicity in Proposition~\ref{prop:point-W}
before constructing any weak match for a
non-normal extension. It uses the following
choice at the auxiliary place. Prescribe a
free orbit of tame characters over an unramified
extension of degree $n$, with residue size
downstairs greater than $n+1$. This separates
one eigenvalue in the $n$-fold tensor power.
The needed polynomial identity has degree $n$,
even if the cohomological multiplicity $a$ is
much larger. This is why the prime can be
chosen before $a$ is known.

We use the versions of cyclic lifting and of
Lemma~\ref{lem:point-orbit} obtained in
Sections~\ref{sec:ell-global}--\ref{sec:lab-adjoint}.
All cyclic towers used to form
\eqref{eq:point-functional}, \eqref{eq:point-global}
and \eqref{eq:point-res} are over totally
imaginary fields. At a place kept split the
supercuspidal component is unchanged by
Proposition~\ref{prop:lab-up}, so the global
lift is cuspidal there in the sense that its
isobaric sum has just one summand. At a
nonsplit place Theorem~\ref{th:lab-local} gives
the actual component, and on unramified lines
the rule is the norm pullback. These are all
the lifting assertions used in
Lemma~\ref{lem:first-follow} and the subsequent
passage to \eqref{eq:point-res}. The point
count and the selected cohomology identities
are retained.

\begin{lemma}\label{lem:point-corner}
Let $R$ be a semisimple representation of a
group $\Gamma$ over an algebraically closed
field of characteristic zero, of dimension
$an$ with $a,n\ge1$. Write
$\mathcal A=\operatorname{span}R(\Gamma)$.
Let $P\in\mathcal A$ be an idempotent of
rank $a$. Suppose every product of the $R(g)$
and $P$ has characteristic polynomial an
$a$-th power. Then the image of $P$ generates
under $\Gamma$ an isotypic summand consisting
of exactly $a$ copies of one irreducible
representation.
\end{lemma}
\begin{proof}
Put $E=PV$ for the representation space $V$.

Each product on $E$ of the operators
$D_g=PR(g)P|_E$ has just one eigenvalue.
Indeed extend it by zero on $\ker P$. Any
nonzero root must have multiplicity at least
$a$, which exhausts $E$. This includes the
identity on $E$, given by $D_1$. These matrices
span $P\mathcal A P$. The trace pairing on this
algebra is nondegenerate. In fact in the
matrix decomposition of the proof of
Lemma~\ref{lem:matrix-separation}, compression by
$P$ gives the full matrix algebra on the image
of the corresponding idempotent in each simple
module. Its trace form is multiplied by the
positive multiplicity of that simple module.

If $D_g$ is singular, every $D_gD_h$ is singular
and therefore has zero trace. Hence $D_g=0$.
Otherwise divide it by its eigenvalue to obtain
a unipotent $U$. All $U^jD_h$ for $j\ge0$ have
one eigenvalue and the same determinant. Their
traces therefore take finitely many values.
Since the binomial expansion of $U^j$ gives
a polynomial in $j$, the traces are constant.
Comparing $j=0,1$ gives $U=1$ by the trace
pairing. Thus $P\mathcal A P$ is one-dimensional.
Exactly one simple module sees $P$ nontrivially,
with rank one there. Its multiplicity is $a$
by the total rank, and the full matrix algebra
on the simple module sends the image of $P$
onto a spanning family in its isotypic summand.
\end{proof}

\begin{lemma}\label{lem:point-degree-n}
Keep $R$ semisimple over $\overline{\Q}_\ell$,
of dimension $an$, and suppose the characteristic
polynomial of every $R(g)$ is an $a$-th power.
Suppose $h\in\Gamma$ acts semisimply with $n$
distinct eigenvalues, including $\beta$, and
the only product of $n$ of these eigenvalues,
repetition allowed, equal to $\beta^n$ uses
$\beta$ at every position. If the translates
of the $\beta$-eigenspace span $V$, then
$R\simeq R_0^{\oplus a}$ for an irreducible
$R_0$ of dimension $n$.
\end{lemma}

\begin{proof}
For any matrix $X$ of size $an$ define
$c_0(X)=1$ and $c_1(X),\ldots,c_n(X)$ by
\[
 \Big(\sum_{i=0}^n c_i(X)T^i\Big)^a
             \equiv\det(1-TX)\pmod{T^{n+1}}.
\]
These are rational polynomials in the entries
since each step requires only division by $a$.
The polynomial $c_i$ is homogeneous of degree
$i$. Put $p_X(Z)=\sum_{i=0}^n c_i(X)Z^{n-i}$.
We claim that the matrix identity
\begin{equation}\label{eq:point-degree-cut}
                         p_X(X)=0
\end{equation}
holds for every $X=R(g)$. It holds at semisimple
matrices whose characteristic polynomial is an
$a$-th power since the degree $n$ root contains
every distinct eigenvalue.

To justify using this
observation even for a disconnected algebraic
monodromy group, identify the coefficient field
abstractly with $\C$. The Zariski closure of
a semisimple group representation is reductive
and contains a Zariski dense compact subgroup
by Serre \cite[\S5.3.1, Prop.~5.13 and its
construction, pp.~66--67]{SerreNX}. The
power condition holds on the closure by
polynomiality, comparing the remaining
coefficients in the displayed congruence.
Elements of the compact subgroup are
semisimple by averaging a Hermitian form.
Hence \eqref{eq:point-degree-cut} holds on the
closure. No topological assertion about the
chosen field identification is used.

Conversely \eqref{eq:point-degree-cut} by itself
forces the characteristic polynomial to equal
$p_X^a$. Every eigenvalue of $X$ is among the
at most $n$ distinct roots of $p_X$. The power
sums for the spectrum of $X$ through degree $n$
agree with those of the roots of $p_X$ counted
$a$ times, by taking formal logarithms in the
congruence. The degree-zero sums agree by
dimension. Vandermonde therefore gives equality
of all multiplicities, including that at zero.
This converse applies also to singular matrices.

Let $P$ be the projection onto the $\beta$-space
along the other eigenspaces. It is a polynomial
in $R(h)$ of rank $a$, since all $n$ eigenvalues
have multiplicity divisible by $a$. By the
separation assumption $P^{\otimes n}$ is the
spectral projection of $R(h)^{\otimes n}$ for
$\beta^n$. In particular
\[
 P^{\otimes n}\in\operatorname{span}
          \{R(h^j)^{\otimes n}:j\ge0\}.
\]
Each entry of \eqref{eq:point-degree-cut} is homogeneous
of degree $n$, hence a linear functional of
$X^{\otimes n}$.

In the tensor power of a word in
the group matrices and $P$, expand every copy
of $P^{\otimes n}$ by this formula. The resulting
terms are tensor powers of group matrices, so
\eqref{eq:point-degree-cut} holds for the original word.
By the converse, all the word polynomials are
$a$-th powers. Apply Lemma~\ref{lem:point-corner}
and the spanning hypothesis.
\end{proof}

\begin{proposition}\label{prop:point-integral}
For every supercuspidal $\rho$ over $K$,
$\mathcal W_K(\rho)$ in Proposition~\ref{prop:point-W}
has nonnegative \emph{integer} multiplicities.
For $n=\operatorname{rank}\rho>1$ there is a
globalization used in that proposition for
which the global semisimple representation $R$
is $a$ copies of an irreducible of dimension $n$.
\end{proposition}
\begin{proof}
The result in rank one is the line calculation.
Otherwise use the field construction at the
start of the proof of Theorem~\ref{th:first-stop}
with the fixed coefficient prime $\ell\ne p$.

At the second place $y$ choose the rational
prime to be different from $p,\ell$, completely
split and greater than $n+1$, by Chebotarev.
Put $D=F_y$, $q=|\OO_D/\pp_D|$, and let $H/D$
be unramified of degree $n$. Choose a character
$\alpha$ of $H^\times$ trivial on a uniformizer
of $D$ and on principal units, and of order
$q^n-1$ on residue units. The latter group is
cyclic. The $n$ conjugates are distinct since
$q^j\not\equiv1\bmod(q^n-1)$ for $0<j<n$.
By Corollary~\ref{cor:lab-Galois} its orbit
is the lift of a single supercuspidal $\tau$
of rank $n$ over $D$. Its real central
exponent is zero by preservation of exponents,
so it is unitary.

Apply Lemma~\ref{lem:first-produce} with the
unitarized $\rho$ at $v$ and $\tau$ at $y$.
Write $\Pi_v=\rho\otimes\eta_v$ and
$\Pi_y=\tau\otimes\eta_y$ for the resulting
unramified twists. Take $R,a$ from
Lemma~\ref{lem:first-global} and semisimplify
globally. We need characteristic polynomials
which are $a$-th powers only on a dense set
of Frobenius classes. Let $x$ run through the
good places of absolute degree one, away from
$\ell$ and the marked primes, over rational
primes split in $B$. This omits only finitely
many places of degree one.

In
Lemma~\ref{lem:first-global} we can choose
$x$ in place of $v$, keeping $y$. The traces
divided by the respective multiplicities agree
on the entire Galois group by
\eqref{eq:first-good} and the degree-one
density argument of Lemma~\ref{lem:first-follow}.
For any $j\ge1$ realize the unramified extension
of $F_x$ of degree $j$ as in the proof of
Theorem~\ref{th:first-powers}, keeping $y$ split.
Over this extension the spherical roots are
$\alpha_{x,k}^j$ by Theorem~\ref{th:lab-local}
on the ordered quotient of the unramified
lines.

Indeed each upstairs uniformizer has
norm of valuation $j$. For any geometric
Frobenius lift $\Phi_x$, use $\Phi_x^j$ as
the single Frobenius upstairs. By
Lemma~\ref{lem:first-follow}, \eqref{eq:first-test},
\eqref{eq:unit-test} and \eqref{eq:sat},
\[
 \tr R(\Phi_x^j)=a\sum_{k=1}^n
                         (q_x^{t_n}\alpha_{x,k})^j .
\]
Newton's identities give the $a$-th power
assertion at $x$. Chebotarev and continuity
imply this at every
element of $G_F$, since the condition is
polynomial as in Lemma~\ref{lem:point-degree-n}.

At $y$ the action on the semisimplified smooth
Weil module, restricted to $W_H$, is given by
\eqref{eq:point-global} and \eqref{eq:point-res}.
To use the former at $y$, interchange $v$
and $y$ in Lemma~\ref{lem:first-global}.
This is allowed since both are supercuspidal
and lie over distinct split primes away from
$\ell$. Thus $v$ is now a division place and
the test is taken at $y$. The new trace
divided by its multiplicity agrees with
$\tr R/a$ on $G_F$ by the same density
argument.

This suffices also for smooth
Weil semisimplification, since taking the
graded space for the kernels of powers of
monodromy preserves traces.
With the unramified twist
$\kappa=(\eta_y\circ a_D)|_{W_H}\,\nu_H^{-t_n}$,
we obtain
\begin{equation}\label{eq:point-orbit-lines}
 \big[\iota R_{\rm W}^{\rm ss}|_{W_H}\big]
      = a\sum_{g\in\Gal(H/D)}[(\alpha^g\circ a_H)\kappa].
\end{equation}
Indeed restriction extends the unramified
twists by the norm, and the upper support
consists of the indicated lines. In particular
the $n$-th power of a chosen Frobenius lift
$\Phi_D$ has only one eigenvalue on the smooth
module, since conjugation is trivial on its
image in the abelianization of $W_H$ under
the generator $\Phi_D$.

This eigenvalue is
nonzero. The nilpotent operator of
Proposition~\ref{prop:monodromy} carries its
generalized eigenspace to one with eigenvalue
multiplied by $q^{-n}$, hence vanishes. The
continuous inertia action is thus the finite
smooth one. The restriction to inertia has
the same multiplicities before and after
semisimplification by averaging over its
finite image.

Take $h$ in the common inertia $I_H=I_D$
mapping under reciprocity to a generator of
the residue units of $H$. This is possible
since inertia maps onto units. Its eigenvalues
on $R$, transported by $\iota$, are
\[
                   z,\ z^q,\ \ldots,\ z^{q^{n-1}},
                \qquad \operatorname{ord}(z)=q^n-1,
\]
each $a$ times, by \eqref{eq:point-orbit-lines}.
The order of the list may reverse with the
choice of Frobenius convention. The Frobenius
action permutes the corresponding inertia spaces
transitively. Every sum of $n$ of the integers
$1,q,\ldots,q^{n-1}$ is between $n$ and
$nq^{n-1}<q^n-1$. Such a sum is congruent to
$n$ modulo $q^n-1$ only if all entries are
one. This verifies separation for $\beta=z$,
and transitivity verifies spanning.

Lemma~\ref{lem:point-degree-n} gives
$R=R_0^{\oplus a}$ with $R_0$ irreducible of
dimension $n$. It is continuous as a summand,
and its defining subspace is defined over a
finite enlargement of the coefficient field
by choosing a basis. Restriction to $G_K$,
passage to the smooth Weil action and
semisimplification respect direct sums. Thus
\eqref{eq:point-global} at $v$ gives
\[
 \mathcal W_K(\rho)=
        [\iota (R_0|_{G_K})_{\rm W}^{\rm ss}]
              \otimes\nu^{t_n}\otimes(\eta_v^{-1}\circ a_K),
\]
which is integral as claimed.
\end{proof}

\begin{lemma}\label{lem:point-equiv}
For every smooth character $\mu$ of $K^\times$
and every supercuspidal $\rho$ over $K$,
\[
       \mathcal W_K(\rho\otimes\mu)
           =\mathcal W_K(\rho)\otimes(\mu\circ a_K).
\]
For $E/K$ cyclic of prime degree, $\mathcal W_E$
commutes with the action of $\Gal(E/K)$ on
supercuspidals and on smooth Weil classes.
\end{lemma}
\begin{proof}
Rank one follows from reciprocity. For the
twist assertion it suffices to take $\mu$
finite-order by the unramified twist rule,
since every smooth character has finite image
on the units and one may take its finite part
trivial on a uniformizer.

Use a globalization as
in Proposition~\ref{prop:point-W}, with $\Pi_v$
an unramified twist of $\rho$, and $v$ distinct
from $v^c$. By Lemma~\ref{lem:char} choose a
finite-order Hecke character $\chi$ of $F$,
trivial at infinity, with component $\mu$
at $v$ and trivial component at $v^c$.
Then $\chi/\chi^c$ is conjugate self-dual,
still has component $\mu$ at $v$ and is
trivial at infinity. Twisting $\Pi$ by this
character preserves all hypotheses including
supercuspidality at the second place.

Twist $R$ by its finite Galois character in
the geometric reciprocity convention.
The good traces \eqref{eq:first-good} for
this representation are those required for
the new cuspidal representation, with the same $a$. At $v$ its
smooth class is twisted by $\mu\circ a_K$
by local compatibility of reciprocity. Apply
\eqref{eq:point-global} to the two cuspidal representations and
cancel the common unramified twist.

For equivariance start with the totally real
field $T$ and $F=TB$ in the proof of
Theorem~\ref{th:first-stop}. Realize $E/K$
as the completion of $F'/F$ with $F'=T'B$
by Lemma~\ref{rank:prescribe} over $T$ using
the character of $E/K$ and the trivial choice
of additional extension. Then $F'/T'$ is CM
and unramified at finite places, $T'$ is
totally real of even degree, and the selected
place $w$ of $F'$ is split over $T'$ and
unique above $v$.

The global cyclic group
identifies with the prescribed local group
and commutes with complex conjugation. A
second split place can be chosen over another
completely split rational prime.
Globalize the given supercuspidal over $E$ up
to unramified twist by
Lemma~\ref{lem:first-produce} over $F'$, and
take $R,a$ there.

For $g\in\Gal(F'/F)$ transport the cuspidal representation by $g$.
It satisfies the same hypotheses, with the
second place transported. For the representation
of $G_{F'}$ take $R^g(h)=R(\tilde g^{-1}h\tilde g)$
using a lift in the decomposition group at $v$.
The degree-one good trace identity is preserved
since conjugation transports Frobenius and
residue size. At $w$ this is exactly the
transport of the local smooth class. Indeed the
inertia filtration and all the traces on the
Weil group are transported by conjugation.
Apply \eqref{eq:point-global} again. The
unramified twist and $\nu^{t_n}$ are fixed by
the field action. This proves equivariance,
independently of the lift since another choice
changes the transported representation by
inner conjugacy.
\end{proof}

\begin{theorem}\label{th:point-before}
For fixed $\ell\ne p$ and $\iota$, the map
$\rho\mapsto\mathcal W_K(\rho)$ is a bijection
from supercuspidals to irreducible smooth
Weil classes, preserving rank, twists and
cyclic restriction as in \eqref{eq:point-res}.
It carries $\mathcal I$ on supports to Weil
induction for the towers of
Corollary~\ref{cor:lab-tower}. The assertion
of bijectivity here precedes any comparison of
epsilon factors with arbitrary Weil classes.
\end{theorem}

\begin{proof}
For each irreducible smooth Weil class $A$ we
prove that precisely one supercuspidal has
$A$ in its image and that this image is
exactly $[A]$. Choose a tower of prime cyclic
extensions killing inertia on $A$, possible by
removing an unramified twist to obtain finite
image \cite[(3.1.3)--(3.1.5)]{Wed} and applying
solvability \cite[Cor.~7.59]{Milne}.
Induct on the tower length, over all base fields.

For length zero, $A$ is an unramified line
and the rank-one assertion gives its preimage
among lines. To exclude higher rank, take
any higher-rank supercuspidal $\rho$ and pass
to the unramified extension $K_j/K$ of each
degree $j\ge1$. By Lemma~\ref{lem:point-orbit}
there is no unramified line in the lifted
support. Average \eqref{eq:point-res} on
$\Phi^j I_K$. Ramified lines contribute zero
by orthogonality. For every higher-rank entry
use \eqref{eq:point-W} over $K_j$ at relative
degree one with level large enough for its
denominator, which is independent of the
inertia variable. Its average vanishes by
Corollary~\ref{cor:first-vanish}. Hence all
positive power traces on
$\mathcal W_K(\rho)^{I_K}$ vanish. Frobenius is
invertible, so this space is zero by Vandermonde.

Suppose the first step is $E/K$ of degree $l$.
Choose one irreducible constituent $D$ of
$A|_{W_E}$. Restriction is semisimple by
translating a simple submodule under the finite
quotient. By induction there is exactly one
$\tau$ over $E$ whose image contains $D$, and
$\mathcal W_E(\tau)=[D]$. The same holds on
their orbits by Lemma~\ref{lem:point-equiv}.
Choose a singleton $\sigma$ over $K$ mapping by
$\mathcal B$ to the orbit of $\tau$, using
Theorem~\ref{th:lab-inverse}. If any $\rho$
has $A$ in its image, then its lifted support
contains $\tau$ by \eqref{eq:point-res} and
positivity. Thus all such $\rho$ must lie
among these singleton preimages.

If $D$ has $l$ distinct conjugates, the same
is true of $\tau$, so $\sigma$ is unique.
The restriction of $\mathcal W_K(\sigma)$
is the sum of the $l$ distinct conjugates of
$D$ with multiplicity one. The induced module
$\Ind_{W_E}^{W_K}D$ is irreducible, since
its restriction is this very sum and the
summands are permuted transitively. Every
irreducible containing $D$ upon restriction
is its quotient by the map sending $g\otimes v$
to $g$ applied to the chosen copy of $v$.
In particular $A$ is this induction. By
Proposition~\ref{prop:point-integral},
$\mathcal W_K(\sigma)$ is an actual semisimple
module. It contains this quotient and has
the same dimension, so is $[A]$.

If $D$ is fixed, $\tau$ is fixed, with $l$
distinct singleton preimages given by twisting
$\sigma$ by $X_{E/K}$. By integrality,
$\mathcal W_K(\sigma)$ is now an actual module
restricting to $D$, hence an irreducible
extension $A_0$. The $l$ extensions $A_0\xi$
are distinct, since any intertwiner between
them must commute with $D$ and therefore is
scalar. They exhaust the irreducibles containing
$D$ on restriction.

Indeed the induced module
is $A_0$ tensored with the regular representation
of the cyclic quotient, by the coset formula,
and each such irreducible is its quotient.
By Lemma~\ref{lem:point-equiv} the $l$ preimages
give exactly these $l$ extensions. This proves
the induction assertion also in this case.
Every image is nonzero of positive dimension,
so choosing a constituent proves the desired
bijection.

Finally \eqref{eq:point-res} identifies the
restriction matrices in the respective
singleton bases. Transposition identifies
induction by Frobenius reciprocity, since the
map just used from $g\otimes v$ is inverse
to restriction of an intertwiner to $1\otimes D$.
Apply transitivity for a tower.
\end{proof}

Here the auxiliary prescription, the finite
inertia calculation and the two cases of cyclic
descent prove bijectivity without a monomial
matching theorem, a numerical count or a
Hodge--Tate comparison. The construction uses
the cohomological theorem of
Lemma~\ref{lem:first-global}. We next settle
the dependence on the field and the coefficients
and then compare local factors.

\begin{proposition}\label{prop:point-rational}
The class in Proposition~\ref{prop:point-W} is independent
of the coefficient prime $\ell\ne p$ and of the
identification $\iota$ with $\C$. It commutes with
isomorphisms of local fields and compatible isomorphisms
of their algebraic closures. For
$\alpha\in\operatorname{Aut}(\C)$ write $ {}^\alpha V$
for transport of coefficients, so that matrix entries in
a transported basis are obtained by applying $\alpha$.
For every supercuspidal $\rho$ of rank $n$ we have
\begin{equation}\label{eq:point-aut}
  \mathcal W_K({}^\alpha\rho)\nu_K^{-t_n}
      ={}^\alpha\!\big(\mathcal W_K(\rho)\nu_K^{-t_n}\big),
          \qquad t_n=(n-1)/2 .
\end{equation}
The same identity holds on all irreducibles if we extend
$\mathcal W_K$ by the segment rule to Weil--Deligne classes.
\end{proposition}

\begin{proof}
\proofstep{The rational test}
Fix $g$ and $j$ as in \eqref{eq:point-functional}.
Put $D=K_j$ and use the same unramified tower in all
comparisons. We are in residue degree \emph{one} over $D$.
Thus we may take the function on the deformation space
itself. With $\GL_n(\OO_D)$ of volume one the function
$e_{C_m(n)}$ is rational, since its nonzero value is
the index of $C_m(n)$. Its transpose-inverse is unchanged.
By \cite[Thm.~2.6, p.~8]{Sch}, the corresponding
$f^D_{g,e_{C_m(n)}}$ is rational valued and independent
of $\ell$.

We recall why the independence theorem applies directly
at this level. On the support of the deformation test its
value is the alternating trace of $g$ on the sum of the
level-$m$ stalks described above, by finite pushforward
and averaging. The projector acts as the identity at
this level. Hence there is no additional automorphism of
the level structure in the trace. The geometric points
in the finite fiber are permuted by one geometric
Frobenius. Only rational points contribute.

For each
such point use the separated flat finite type model
of \cite[Thms.~2.4--2.5, pp.~7--8]{Sch}. Its generic
fiber can be taken smooth of pure dimension $n-1$
near this fiber. Indeed at level zero the completion
at the marked point is the power series ring in $n-1$
variables over $\OO_D$ by \cite[Prop.~2.3]{Sch}.
The model is flat and the relative cotangent
space at this rational point has dimension $n-1$,
the local dimension of the special fiber, as is
seen after completion.

It is smooth there by
\cite[Lemma~29.35.14(4)]{StMorph}.
The level cover on the generic fiber is finite \'etale.
Shrink the level-zero neighborhood to the smooth locus
of that relative dimension and pull it back. The
alternating stalk trace is then an integer independent
of $\ell$ by \cite[Thm.~6.2.2, p.~27]{Mieda}.
Here $g\in W_D^+$ by the geometric convention of
\cite[p.~1]{Mieda}. No relation between \emph{individual}
cohomology groups at different primes is needed.

The complex representations $\pi(P_j)$ used in
\eqref{eq:point-functional} are fixed by the local
lifting rule of Theorem~\ref{th:lab-local}, with
no coefficient choice. The same $m$ works for both
traces, and the positive real $q^{jt_n}$ is fixed
in the definition. Equality on all $g$ of negative
degree proves independence by the recurrence in
Proposition~\ref{prop:point-W}.

\proofstep{Transport of the field}
Transport the uniformizer along the field isomorphism.
The normalized measures and principal subgroups correspond.
The norm and the generator in \eqref{eq:lab-strict} are
transported, so the lifts correspond by the uniqueness
there and the rule on real twists. The same holds for
the unramified tower with a chosen isomorphism of closures.
For the test, the relative Dieudonn\'e operator
$\beta\sigma$ of \cite[\S2, p.~7]{Sch} is carried to the
one with transported matrix, since the residue Frobenius
$\sigma$ commutes with the transport.

The deformation
functor, including the level condition, is identified
by transporting the action of the integers, the
special-fiber identification and the level sections.
Indeed the agreement of the two actions on the Lie
algebra and the equality of Cartier divisors defining
the level are both preserved under isomorphism. Thus
one can transport the same finite type model to
calculate the nearby cycles. The geometric generic
fibers of the strict localizations are identified
with their transported Galois actions. This gives
the same traces in \eqref{eq:point-functional}.

Changing
a uniformizer by a unit does not change the divisible
module or its level functor. The operator $\beta\sigma$
defining it is unchanged, and the kernels of the two
powers of uniformizers coincide, as do the quotients
used to index level sections. Different closure
isomorphisms differ by absolute Galois conjugacy.
This preserves the resulting smooth classes, since
unramified twists are fixed and each irreducible is
an unramified twist of a finite representation of
the absolute Galois group \cite[(3.1.3)--(3.1.5)]{Wed}.

\proofstep{Conjugation of the representation}
Transport of coefficients is an exact equivalence on
smooth representations. It preserves fixed spaces and
vanishing of Jacquet modules, hence admissibility and
supercuspidality. If $P=\{\rho\}$, then at every step
of our tower the two products starting at $\rho$ and
$ {}^\alpha\rho$ are unramified twists of unitary
generic products, by Theorem~\ref{th:lab-single} and
the twist rule. Here one unitarizes the two starting
representations separately. There is no need for
$\alpha$ to preserve the complex absolute value.

These two products are conjugate at every step.
Suppose this is known just before a prime cyclic
step. Use \eqref{eq:lab-whit} for the two lifts.
It applies to the common real shifts as well,
by multiplication with the unramified character
of the determinant and the norm identity. On the
regular norm set each character value can be
computed by a normalized average on a sufficiently
small compact open coset, by local constancy.
With the maximal compact of volume one, all
compact open volumes are rational, by finite
indices.

An ordinary or twisted average on a
coset uses only translation, the intertwiner in
the twisted case and projection to fixed vectors.
The latter projection is a finite average on
each smooth vector. The operator has finite rank
by admissibility. Thus its trace for the
transported representation and intertwiner is
obtained by applying $\alpha$. The transported
intertwiner is nonzero. Its normalization is
immaterial, since two such intertwiners differ
by a nonzero scalar. By local integrability and
independence of twisted characters
\cite[Ch.~1, Prop.~2.2 and Lemma~6.3,
pp.~11--12,52]{AC}, the two upstairs representations
are conjugate. This proves the induction.

Finally the test is a finite rational combination
of compact open cosets, and $D_m$ is an unchanged
integer. The trace quotient in
\eqref{eq:point-functional} therefore transforms by
$\alpha$. This quotient is precisely the trace of
$\mathcal W_K(\rho)\nu_K^{-t_n}$ at $g$, since
$\nu_K(g)=q^{-j}$. The recurrence gives
\eqref{eq:point-aut}.

\proofstep{The normalization on strings}
Let $\eta$ be the unramified character with
$\eta(\varpi_K)=\alpha(\sqrt q)/\sqrt q\in\{1,-1\}$,
also written $\eta$ on the Weil group. Transport
of normalized induction of total rank $n$ carries
each block $\sigma$ of rank $d$ to
$ {}^\alpha\sigma\otimes\eta^{n-d}$.
In fact the exponent of $|\det|$ on that block
in the square root of the parabolic modulus
is half the difference between the ranks after
and before the block, and twice that exponent
is congruent to $n-d$ modulo two. On the function
space defining induction this is the only
correction. For nested inductions the exponents
of $\eta$ add, so the same rule holds on the
individual supercuspidals.

Write a segment using its first term $\sigma$,
of rank $d$, and the terms $\sigma\nu^i$ for
$0\le i<r$. The integer powers $\nu^i$ are rational.
Thus in the ordered quotient construction the
transported segment starts at
$ {}^\alpha\sigma\otimes\eta^{n-d}$ and has
the same length. The condition that no earlier
segment precedes a later one is preserved. Indeed
only terms of the same supercuspidal rank can be
linked, and equality after any integral norm
shift in that rank is preserved in both
directions. Exactness and uniqueness of the
successive quotients now give the assertion
on the representation side by
\cite[(2.2.8)--(2.2.9), pp.~23--24]{Wed}.

The corresponding Weil string has successive terms
$\mathcal W_K(\sigma)\nu_K^i$ with identity maps
to the next term and zero at the end. By the
already proved case in rank $d$,
\[
 \mathcal W_K({}^\alpha\sigma\otimes\eta^{n-d})
   ={}^\alpha\!\mathcal W_K(\sigma)\otimes\eta^{n-1}.
\]
The maps in the string are unchanged and
$ {}^\alpha(\nu_K^{-t_n})=\nu_K^{-t_n}\eta^{n-1}$.
This proves the assertion for the whole parameter,
including its nilpotent operator.
\end{proof}

\begin{corollary}\label{cor:point-before-L}
The bijection of Theorem~\ref{th:point-before}
respects contragredients and central characters,
and identifies the $L$-factors of every
supercuspidal pair. It identifies the epsilon
factors of a pair when each of its two Weil
classes is induced from a character through
a tower of prime cyclic steps, allowing
different towers.
\end{corollary}
\begin{proof}
For duality and determinant the assertion for
lines is clear. In higher rank take the cuspidal representation
and $R_0$ of Proposition~\ref{prop:point-integral}.
Let $\epsilon_\ell$ be the cyclotomic character,
which acts on roots of unity of $\ell$-power
order.

At places away from $\ell$ it is
unramified with value $q_x^{-1}$ on geometric
Frobenius by reduction of these roots of unity.
The good roots of the dual cuspidal representation are the
inverses of the original roots. Hence
$R_0^\vee\otimes\epsilon_\ell^{1-n}$ satisfies
\eqref{eq:first-good} with $a=1$ for $\Pi^\vee$.
At $v$ the two local normalizations by
$\nu^{t_n}$ give
$\nu^{t_n+1-n}=\nu^{-t_n}$. Apply
\eqref{eq:point-global} and remove the
unramified twist of $\rho$ to obtain duality.

The global central character $\omega_\Pi$ is
trivial at infinity since its derivative is
that for the trivial infinitesimal character
and all the infinite multiplicative groups
are connected. It has finite image since it
is finite on the finite units and the ideal
class group is finite. Write $r(\omega_\Pi)$
for its character under geometric reciprocity.
Taking determinants at good places and using
Chebotarev gives
\[
           \det R_0=r(\omega_\Pi)\epsilon_\ell^{-nt_n},
                    \qquad nt_n=n(n-1)/2\in\Z .
\]
The nilpotent exponential does not affect
determinant since it is unipotent. Thus the
normalizing twist at $v$ cancels the cyclotomic
power and gives the central character of
$\Pi_v$. Removing the common unramified twist
gives $\det\mathcal W_K(\rho)=\omega_\rho\circ a_K$.

For a supercuspidal pair $\rho,\sigma$, the
pole multiplicity at $s$ on each side is the
multiplicity of the dual of the second entry
in the first twisted by $\nu^s$, as in
Theorem~\ref{th:recognition}. These agree by
bijection, twisting and duality. Reciprocal
polynomials with constant term one therefore
agree. For the epsilon assertion take the
inducing fields $H,L$ for the two Weil classes.
By Theorem~\ref{th:point-before} the two
supercuspidals are the corresponding
$\mathcal I$-images of the two lines.

First
use Corollary~\ref{cor:local-symmetry} to put
the induction from $H$ second, and move it
across the pairing by \eqref{eq:lab-Ieps} and
Corollary~\ref{cor:lab-tower}. This contributes
$\lambda_{H/K}(\psi)^{[L:K]}$. On the Weil
side the projection formula and
Proposition~\ref{prop:ramind} introduce the
very same lambda power. Over $H$ the remaining
second entries, by \eqref{eq:lab-double} with
$H,L$ exchanged, are the inductions of the
conjugate second lines pulled to the composita.
The Weil decomposition is identical, by
grouping the cosets into orbits of $W_H$.

Move each of these inductions across again.
For each compositum $C$ we get one factor
$\lambda_{C/H}(\psi\circ\Tr_{H/K})$ on both
sides since each local entry before induction
has rank one. The final
comparison over each compositum is the pair
of two lines given by Proposition~\ref{prop:tate}.
Multiplication over the lists proves the claim.
\end{proof}

The argument to this point does not supply
the general epsilon comparison. The auxiliary
place can be imposed while constructing a
globalization for a local class. For a fixed
global cuspidal representation without such a place,
Proposition~\ref{prop:point-integral} does not
divide its multiplicity.

\subsection{Conductors before the monomial comparison}
\label{sec:point-swan}

\sectionopening{In this subsection, we compute the conductor for pairs
under the bijection of Theorem~\ref{th:point-before} and obtain the
partial epsilon comparison in Corollary~\ref{cor:point-tame-root}.}

We prove the equality of all pair conductors using only
the comparison for inductions through cyclic steps,
the preceding bijection and a local integral argument.
The ambiguity left in the epsilon factor is then a
constant. We also bound that ambiguity in a range of
ranks. For comparison, the invariance under tame twists
used below follows from the conductor formula in
\cite[\S5.4, (5.4.1), p.~940]{BHRam}. That formula
expresses the normalized Swan exponent of a pair in
terms of its endo-classes.

The simple character is
unchanged by a tame twist, which is trivial on its
pro-$p$ domain. Indeed by
\cite[pp.~924,933,940]{BHRam} that domain is
contained in $1+\mathfrak P$ for the radical
of a hereditary order, including the trivial case.
It is a pro-$p$ group with determinants in the
principal units, so a tame character is trivial
on it. Hence a fixed simple character also occurs
in the twist, which suffices by uniqueness of the
endo-class.
We give a proof directly from
\eqref{eq:jp}. Its reduction of local integrals is
related to the argument of Kurinczuk and Matringe
\cite[pp.~22--23, Thm.~3.13]{KMRS} on gamma
factors of Whittaker lifts. We will not need
a choice of integral structure on a representation.

Fix a nontrivial additive character $\psi$ of conductor
zero and put $X=q^{-s}$. For supercuspidals $\pi,\tau$
of ranks $n,m$ define
\[
 d_K(\pi,\tau)=\deg_X L(s,\pi\times\tau)^{-1},
 \qquad
 \operatorname{sw}_K(\pi,\tau)=a_K(\pi\times\tau)-nm+d_K(\pi,\tau)
\]
using the conductor of Corollary~\ref{cor:lab-conductor}.
Here the two arguments distinguish $d_K(\pi,\tau)$ from
the Weil degree. By Lemma~\ref{lem:super-pair-pole} (cf.~\cite[(2.5.1.1), p.~32]{Wed}),
$d_K(\pi,\tau)$ counts the unramified characters $\xi$
with $\pi\otimes\xi\simeq\tau^\vee$. Unramified twists
of either variable preserve $a_K$ and $d_K$ by
translation of $s$.

Indeed the determinant of the
embedded matrix in a forward test is $\det g$ and in
the transformed test the twisting character is inverted,
up to a unit determinant on the extra permutation block.
We may therefore give both central characters finite
order. To do this, choose the value of the twisting
character at a uniformizer so that its power of the
appropriate rank cancels the central value there.
The original values on units already have finite image.

\begin{lemma}\label{lem:point-unit-test}
Fix a prime $l\ne p$ and transport to $\C$ the valuation
of $\overline{\Q}_l$ by a field isomorphism. Denote the
valuation ring by $\mathcal O$ and its maximal ideal by
$\mathfrak m$. Suppose $n\ge m$ and both central characters
have finite order. In \eqref{eq:jp} there are
$\mathcal O$-valued tests with $j=0$ in unequal ranks
for which the forward integral is a constant unit and
the dual integral has coefficients in $\mathcal O$
as a Laurent series in $X^{-1}$.

The quotient measure
is normalized as in the proof below.
\end{lemma}
\begin{proof}
\proofstep{Integral functions}
For either representation $\sigma$ of rank $r$, take the
appropriate Whittaker character $\Psi$ of $U_r$ attached
to $\psi$ or its inverse. Give $U_r(\OO_K)$ volume one.
The representation is unitary for some positive form,
by the matrix coefficient embedding of
Theorem~\ref{th:lab-single}. Choose a vector $v$
with nonzero image under a $\Psi$-Whittaker
functional, possible by \cite[Thm.~4.4, p.~454]{BZfirst}.
Use the convention that the form is linear in the
first variable.

Put
\[
 f(g)=\langle\sigma(g)v,v\rangle,\qquad
 W(g)=\int_{U_r}f(ug)\Psi(u)^{-1}\dd u .
\]
The function $f$ has compact support modulo the center
by \cite[(2.2.7)]{Wed}. For fixed $g$ the integral is on
a compact set. Indeed the absolute value of the determinant
bounds the central factor above and below, and $U_r$ is
closed. The same argument works with the first $v$
replaced by any smooth vector. Right translation thus
gives a Whittaker function in the required representation
as soon as $W$ is nonzero.

Exhaust $U_r$ by the increasing compact pro-$p$ subgroups
obtained by conjugating $U_r(\OO_K)$ by the nonnegative
powers of $\diag(1,\varpi,\ldots,\varpi^{r-1})$.
For any one of them, say $H$, the probability average
against $\Psi^{-1}$ gives the orthogonal projection $P_H$
to its $\Psi$-space. In fact it is idempotent by translation
and self-adjoint by inversion. The Whittaker functional
has the same value on $v$ and $P_Hv$. Consequently
$\vol(H)\|P_Hv\|^2$ is positive, and for large enough
$H$ it equals $W(1)$.

The values of $f$ form a finite set by smoothness,
compact support modulo the center and the finite central
character. In $l$-adic coefficients they lie in one
finite extension of $\Q_l$. All values of $\Psi$ are
$p$-power roots of unity. Adjoining these roots leaves
the value group unchanged. Indeed each of their orders
is prime to $l$, so the roots are simple modulo the
maximal ideal and lift over an unramified extension by
Hensel's lemma.

The integrals defining $W$ are finite
sums with volume factors powers of $p$. Hence the
valuations of their nonzero values form a discrete
set bounded below. Translate a value of minimum
valuation to one and divide by that value. This gives
an integral function with $W(1)=1$, supported in
$U_r Z_r C$ for $Z_r$ the center and some compact $C$.
Do this for both entries, writing $W'$ for the second.

\proofstep{A constant forward integral}
Write $K_r(c)=1+\pp^c M_r(\OO_K)$ for $c\ge1$.
Fix $c_0\ge1$ such that $W'$ is right invariant
under $K_m(c_0)$. We cut down $W$ by columns as
in the proof of Proposition~\ref{prop:scalar-converse}.
Identify $G_r$ with the upper left copy in $G_n$.
Starting at $r=1$, continue through $r=m$ if $m<n$
and through $r=m-1$ otherwise. At each step choose
$c_r\ge c_{r-1}$ so large that the current $W$
is right invariant under $K_r(c_r)$. Replace it by
the probability average of
\[
   W\left(\,\cdot\,\left(1_n+\sum_{i=1}^r x_iE_{i,r+1}\right)\right)
            \psi(-x_r),\qquad x\in(\pp^{-c_r})^r.
\]
This preserves integrality since the compact group
of integration is pro-$p$.

It is a finite combination
of right translates, hence also preserves the indicated
support condition for some compact set. At $g\in G_r$
the average multiplies the old value by
$\mathbf1_{e_r g\in e_r+(\pp^{c_r})^r}$, by the
character of the last simple root in this column.
If $m=n$, choose $c_n\ge c_{n-1}$ with the same
invariance and perform the last multiplication using
$\phi=\mathbf1_{e_n+(\pp^{c_n})^n}$ in the test.

After step $r$ the restriction just obtained has
support $U_r H_r$ and value $\Psi(u)$ at $u h$,
where $u\in U_r$, $h\in H_r$ and
\[
   H_1=K_1(c_1),\qquad H_r=\diag(H_{r-1},1)K_r(c_r).
\]
Indeed, if $e_r g\equiv e_r$ at the specified level, right multiply by
$\bigl(1_r+{}^te_r(e_rg-e_r)\bigr)^{-1}\in K_r(c_r)$. The old value
is unchanged. Now clear the last column above its
diagonal by left upper unipotents and apply the
preceding restriction in size $r-1$, with the initial
value one in size zero.

Conversely on $U_rH_r$ the
congruence holds, the $K_r(c_r)$ factor can be discarded
and the same calculation gives the asserted value.
The groups $H_r$ are open pro-$p$ subgroups of
$K_r(c_0)$ since each last factor is normal in
$\GL_r(\OO_K)$ and the depths are nondecreasing.
On $U_mH_m$ the second Whittaker function cancels
the phase and the determinant has absolute value one.

Give $K_m(1)$ volume one on $G_m$ and use the quotient
measure by $U_m$ with the normalization above. The
integral equals $\vol(H_m)/\vol(H_m\cap U_m)$,
a power of $p$. In fact for a compact open subgroup
$J$ the image of $gJ$ in $U_m\backslash G_m$ has
volume $\vol(J)/\vol(U_m\cap gJg^{-1})$, by integrating
the indicator first along $U_m$. For $J$ pro-$p$ the
two volumes are powers of $p$, by intersecting with
the respective groups of volume one and taking finite
indices. This also proves integrality of the integral
of any integral locally constant function of compact
support on the quotient. One can use a common small
right subgroup and a finite disjoint union of its orbits.

\proofstep{The dual series}
Both transformed Whittaker functions are integral and
retain compact support modulo the center and the
upper unipotent subgroup, since inverse transpose
followed by the longest permutation takes the left
upper unipotent action to a left upper unipotent
action. This is preserved by any fixed right
translation. At conductor zero all self-dual additive
volumes of balls are powers of $q$. Hence in equal
rank $\widehat\phi$ is also integral.

For $n>m$ the dual integral has $j=n-m-1$ and
joint compact support in $U_m\backslash G_m$ and
the rectangular matrix variable. Indeed the embedded
matrix fixes $e_n$ on the right, which bounds the central
factor in $U_n Z_n C$ above and below. Apply the
block calculation for $Y_j$ in the proof of
Proposition~\ref{prop:scalar-converse}. For $n=m$
write $g=uzc$ on the support, with $c$ in a compact
subset of $G_n$.

On a fixed determinant shell $z$
is bounded above and below in absolute value.
Moreover $e_n g=z e_n c$ and $\|e_n c\|$ is bounded
away from zero, so the support of $\widehat\phi$
bounds $|z|$ above over all shells. Thus the
determinant valuations are bounded below and each
shell has compact support on the quotient.

It follows that each coefficient is a finite sum of
integral values times the volumes just considered and
powers of $q^{1/2}$, which are units at $l$. We use
the complex Laurent expansion in $X^{-1}$ given by
convergence of the dual integral for $\Rea s$ sufficiently
negative in \eqref{eq:jp}. Only the finite sums defining
its individual coefficients are transported to the
valued field. This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:point-tame-twist}
The exponent $\operatorname{sw}_K(\pi,\tau)$ is invariant
under a tamely ramified twist of either variable.
With finite central characters write
$\eps(s,\pi\times\tau,\psi)=e X^a$. Then $e$ is a unit
for every valuation as in Lemma~\ref{lem:point-unit-test}.
For any character $\xi$ of $l$-power order the gamma
factors of the pair and of its twist by $\xi$ have equal
reductions in $(\mathcal O/\mathfrak m)((X^{-1}))$.
\end{proposition}
\begin{proof}
Take $n\ge m$ by Corollary~\ref{cor:local-symmetry}
and use finite central characters. Write
$P(X)=L(s,\pi\times\tau)^{-1}$ and $P^\vee$ for the
dual polynomial.

All roots are units for the chosen
valuation. Indeed for each unramified matching
character a power of its value on a uniformizer is
fixed by the two finite central characters, hence is
a root of unity. The constant term of each polynomial
is one. The Laurent series at infinity of
\begin{equation}\label{eq:point-top}
 \gamma(X)= e X^a\frac{P(X)}{P^\vee(q^{-1}X^{-1})}
\end{equation}
is integral by \eqref{eq:jp} applied to the tests of
Lemma~\ref{lem:point-unit-test}. In particular $e$ is
integral by its leading term, of degree $a+d_K(\pi,\tau)$.

Do the same for $\pi^\vee,\tau^\vee,\psi^{-1}$ and call
the corresponding quantities $e',a',\gamma'$. Applying
the functional equation twice gives
$\gamma(X)\gamma'(q^{-1}X^{-1})=1$. The two central
signs cancel. On the Whittaker functions the dual
operation squares to the identity, including the fixed
right translation, since its permutation matrix
is orthogonal of square one. In equal ranks the second
Fourier transform uses the inverse character and gives
the original function. Substitution in
\eqref{eq:point-top} gives $a=a'$ and $ee'=q^a$.
Thus $e$ is a unit.

To twist the first entry replace $W(h)$ by
$\xi(\det h)W(h)$. Such a $\xi$ is trivial on
principal units since $l\ne p$. The forward test
remains the same constant, because its support is
$U_mH_m$. Every extra factor on the dual side,
including those at the permutation matrices, is an
$l$-power root of unity and is one modulo
$\mathfrak m$. Thus the dual coefficients have
unchanged reductions by the finite sums in the
lemma.

The same proof works on twisting the second
entry, whose central sign also has unchanged reduction.
By \eqref{eq:jp} the two gamma series have equal
reductions. Their top coefficients are units, so
$a+d_K(\pi,\tau)$ is unchanged. We have used
reduction modulo $\mathfrak m$, which can be
strictly larger than $l\mathcal O$.

An arbitrary tame character is an unramified character
times a character of the residue units extended
trivially across a uniformizer. The latter has order
dividing $q-1$. Apply the result successively to its
prime-power factors, using the corresponding valuations.
This proves the first assertion.
\end{proof}

\begin{theorem}\label{th:point-conductor}
Let $A=\mathcal W_K(\pi)$ and $B=\mathcal W_K(\tau)$
for any two supercuspidals. Then
\[
                  a_K(\pi\times\tau)=a_K(A\otimes B).
\]
In particular
\begin{equation}\label{eq:point-ratio}
 R_K(A,B)=
 \frac{\eps_K(s,\pi\times\tau,\psi)}
      {\eps_K(s,A\otimes B,\psi)}
\end{equation}
is independent of $s$ and of the nontrivial additive
character $\psi$. It is unchanged by unramified twists
of either entry.
\end{theorem}
\begin{proof}
Write $\Delta_K(A,B)$ for the left conductor minus
the right. By Theorem~\ref{th:point-before} this is
defined for every pair of irreducibles.

Extend
$\Delta$ by addition in each variable. By
Corollary~\ref{cor:point-before-L} we have
\[
             d_K(\pi,\tau)=\dim(A\otimes B)^{I_K}.
\]
Thus $\Delta$ is the difference of the Swan exponents.
The positive-index terms of \eqref{eq:cond} are
unchanged by tame twisting since they involve only
wild inertia. By Proposition~\ref{prop:point-tame-twist}
and Lemma~\ref{lem:point-equiv}, $\Delta$ is invariant
under every tame character twist.

Let $E/K$ be a tame cyclic extension of prime degree
$r$, possibly unramified. Put $f=f(E/K)$. Subtract
the Weil analogue of \eqref{eq:lab-cond} from that
identity. On the Weil side it follows by applying
\eqref{eq:ind-cond} to the restriction of
$A\otimes B$ and using
$\Ind\operatorname{Res}(A\otimes B)=
 \bigoplus_{\xi\in X_{E/K}}(A\otimes B)\xi$.
The different terms cancel. On the representation
side the lifted supercuspidals are products of
their lifted support entries, since after separate
unramified twists these are unitary supercuspidals.
The conductor of this pair of products is the sum
of the pair conductors by multiplicativity.
By \eqref{eq:point-res} this gives
\begin{equation}\label{eq:point-delta}
 f\,\Delta_E(A|_{W_E},B|_{W_E})
       =\sum_{\xi\in X_{E/K}}\Delta_K(A\xi,B)
       =r\,\Delta_K(A,B),
\end{equation}
since every character in the sum is tame. The
identity extends by addition to semisimple lists.

After unramified twists let $A,B$ factor through
$\Gamma=\Gal(D/K)$ for a finite extension $D$.
Write $P\subseteq J\subseteq\Gamma$ for wild
inertia and inertia, respectively. The field
$M=D^P$ is obtained first by the unramified
extension $D^J/K$ and then by the tame cyclic
extension $M/D^J$, by \cite[Cor.~7.59]{Milne}.
Each can be refined to prime steps. At the top
both representations factor through the $p$-group
$P$.

We recall why each irreducible representation of
a finite $p$-group is induced from a line along
a chain of prime cyclic steps. Induct on the
order of the group, passing to the quotient by
the kernel when necessary and pulling back the
subgroup chain and the inducing character. This
pullback commutes with induction, since the coset
sets agree. For a faithful representation of a
nonabelian $p$-group choose an element $x$ outside
the center but central modulo it.

Such an element
exists by the class equation in the nontrivial
central quotient. The group generated by $x$ and
the center is normal abelian and does not act by
scalars, by faithfulness. Its eigenspaces are
permuted transitively, since any orbit sum is
invariant. The stabilizer of one eigenspace is
proper and acts irreducibly on it, since a proper
submodule would have translates spanning a proper
submodule of the original space. Taking these
translates realizes the original representation
as induction.

The stabilizer is joined to the
whole group by prime cyclic steps. Indeed for
any proper subgroup $H$ of a $p$-group $G$, the
action of $H$ on $G/H$ has a positive multiple
of $p$ fixed points, counted by $[N_G(H):H]$.
Take the inverse image of a subgroup of order
$p$ in $N_G(H)/H$ and iterate. This proves the
induction, the abelian case being immediate.

By inflation these inductions are Weil inductions
over the corresponding intermediate fields, since
the Weil groups surject onto the finite Galois
groups. Apply Corollary~\ref{cor:point-before-L}
at $M$ to every pair of irreducible entries. We
get $\Delta_M=0$ on the two restricted lists.
Descending \eqref{eq:point-delta} proves
$\Delta_K=0$.

Finally both epsilon factors are monomials with
that common exponent at conductor zero.
Equations~\eqref{eq:scale} and
Lemma~\ref{lem:scalejp} give the same change under
dilation of the additive character since
$\det(A\otimes B)=(\det A)^m(\det B)^n$ and the
central characters correspond. An unramified twist
just translates $s$ on both sides. This proves the
remaining assertions.
\end{proof}

Extend $R_K$ multiplicatively over sums in both variables.
For $E/K$ obtained by a tower of prime cyclic steps one has
\begin{align}
 R_K(A,\Ind_{W_E}^{W_K}D)
    &=R_E(A|_{W_E},D), \label{eq:point-Rind}\\
 R_{K_j}(A|_{W_{K_j}},B|_{W_{K_j}})
    &=R_K(A,B)^j . \label{eq:point-Rur}
\end{align}
In fact the first identity follows from
\eqref{eq:lab-Ieps}, Corollary~\ref{cor:lab-tower}
and \eqref{eq:ind-eps}. On both sides of the
comparison one introduces the same
$\lambda_{E/K}(\psi)^{\dim A\dim D}$ by the projection
formula and Theorem~\ref{th:point-before}. For the
second take $E=K_j$ and $D=B|_{W_{K_j}}$ in the
first. The induced list consists of the $j$
unramified twists through the cyclic quotient and
all give the same ratio. We can exchange the variables
by Corollary~\ref{cor:local-symmetry}.

\begin{corollary}\label{cor:point-tame-root}
Let $t_A,t_B$ count unramified self-twists of
$A,B$ respectively. Put
\[
 h=\operatorname{lcm}(t_A,t_B),\qquad
 N_A=n/t_A,\quad N_B=m/t_B.
\]
If $p\nmid N_A N_B$, let $f$ be the least positive
integer such that
\[
                q^{hf}\equiv1\bmod r
          \qquad\text{for each prime } r\mid N_A N_B .
\]
Then $R_K(A,B)^f=1$. In particular the full equality
of epsilon factors follows at this stage if every
such $r$ divides $q^h-1$.
\end{corollary}
\begin{proof}
An irreducible Weil class $A$ has $t_A$ distinct
irreducible inertia types, each with multiplicity
one.

Indeed the types form one Frobenius orbit since
inertia is normal, and if it has size $t$ the
stabilizer of one type is $W_{K_t}$. The isotypic
space is irreducible over this stabilizer by the
translate argument just given. The inertia type
extends to the stabilizer by choosing an intertwiner
for the $t$-th power of Frobenius. There is no further
relation, since the quotient is infinite cyclic.

After extracting this action the multiplicity space
carries one invertible operator, so irreducibility
forces it to be a line. Thus $A=\Ind_{W_{K_t}}^{W_K}A_0$
from that isotypic space. An unramified twist preserves
$A$ precisely if its value on $\Phi_K^t$ is one, by
restricting an intertwiner to the type and applying
Schur's lemma. The converse also follows immediately
by induction. Hence $t=t_A$. Use the corresponding
description $B_0$ for $B$.

By \eqref{eq:point-Rind} and the double coset
decomposition, $R_K(A,B)$ is the product over
$W_{K_{t_A}}\backslash W_K/W_{K_{t_B}}$ of ratios
over $K_h$ between $A_0$ and conjugates of $B_0$,
restricted to $W_{K_h}$. Indeed the intersection
for every double coset is $W_{K_h}$, and one moves
the two inductions in turn. Each entry has rank
$N_A$ or $N_B$ and stays irreducible even over
$K_{hf}$ because its restriction to inertia is
irreducible.

We give the finite group argument needed over
$K_{hf}$ separately to avoid using the earlier
correspondence in Lemma~\ref{lem:tame}.
Over a field of residue size $Q$ suppose every
prime divisor of an irreducible Weil dimension
$d>1$ divides $Q-1$. Up to an unramified twist
pass to a finite quotient $G$, and write $P,J$
for its wild inertia and inertia. Each constituent
on $P$ has dimension dividing $d$ by transitivity.
It has $p$-power dimension by the $p$-group
argument above, so it is a line. Let $H$ be the
stabilizer of one such character.

If $JH\ne G$, the cyclic quotient $G/JH$ gives
a prime-order character trivial on $H$. If $JH=G$
and $H\ne G$, then $P\subseteq J\cap H$ and
$J/(J\cap H)$ is cyclic of order $[G:H]$ dividing
$d$. Pass to any prime-order quotient of this cyclic
group. The action of $H$ there is trivial, since
arithmetic Frobenius acts on tame inertia by the
$Q$-power and the prime divides $Q-1$. The action
formula follows by applying Frobenius to
$\overline{\sigma(\varpi)/\varpi}$ for
$\sigma\in J$ and a uniformizer upstairs, as in
\cite[proof of Cor.~7.59]{Milne}. Thus $jh$ maps
to the image of $j$ by a well-defined homomorphism
to the prime quotient, trivial on $H$.

In both cases the representation is induced from
the isotypic space over $H$. It is therefore also
induced from the kernel of the prime-order character,
by induction in stages. The intermediate inducing
representation must be irreducible, since induction
preserves direct sums. If $H=G$, wild inertia acts
by scalars, so the image of $J$ is abelian by
cyclicity of $J/P$. The $J$-characters then form
an orbit of size greater than one. Otherwise $J$
would act by scalars, and a Frobenius eigenline
would be invariant.

Now the stabilizer contains
$J$ and the first cyclic quotient argument applies
to it. In all cases the new inducing rank is a
proper divisor of $d$. Every prime divisor of
this new rank still divides the new residue size
minus one, so iteration gives an induction from
a line through prime cyclic steps. The original
unramified twist can be restored by restriction
to the inducing field.

Apply this to both entries over $K_{hf}$. By
Corollary~\ref{cor:point-before-L} each upper
ratio is one. Equation~\eqref{eq:point-Rur} now
gives the $f$-th power assertion over $K_h$,
and multiplication gives the result over $K$.
\end{proof}

The descent of conductors in \eqref{eq:point-delta}
is additive, so we can divide there. The product
formula \eqref{eq:point-Rur} alone allows roots of
unity. The arguments below will identify the
individual constants.

\subsection{The scalar for extensions of wild inertia types}
\label{sec:point-scalar}

\sectionopening{In this subsection, we determine the possible quotient
of the two local constants for extensions of a fixed wild inertia
type. Theorem~\ref{th:point-Rwild} gives the restriction imposed by
twisting.}

We give a further local comparison in the case where
the restrictions of the two Weil representations to
wild inertia remain irreducible. It requires the arithmetic
of the \emph{individual} scalar
\eqref{eq:point-ratio}. We first show that the scalar is
a unit away from $p$ and determine its Galois action.
For the rest of this subsection choose finite-image
representatives $A,B$ by unramified twisting, which
does not change $R$ by Theorem~\ref{th:point-conductor}.
When a finite quotient is prescribed we use representatives
factoring through it.
In particular their corresponding supercuspidals have
finite central characters by Corollary~\ref{cor:point-before-L}.
The additive character has conductor zero unless indicated
otherwise, and $X=q^{-s}$.

\begin{proposition}\label{prop:point-Rarith}
For each $\alpha\in\operatorname{Aut}(\C)$,
\[
 {}^\alpha R_K(A,B)=R_K({}^\alpha A,{}^\alpha B).
\]
The scalar lies in the field generated by the values of
the two finite characters $\tr A,\tr B$. It is a unit
at all finite primes away from $p$ and has absolute
value one at every complex embedding.
\end{proposition}
\begin{proof}
We work with the Laurent coefficients of the gamma
factors. The ratio of these two factors is
\eqref{eq:point-ratio} by Corollary~\ref{cor:point-before-L}.

\proofstep{Weil side}
For $V=A\otimes B$ and $d=\dim V$, use
Lemma~\ref{lem:finite-brauer} in a common finite
quotient to write
\[
 V-d[1]=\sum_i b_i\Ind_{W_{E_i}}^{W_K}
                           (\lambda_i-\lambda'_i)
\]
with $b_i\in\Z$ and finite-order lines. Use
$\gamma=L(1-s,V^\vee)\eps(s,V,\psi)/L(s,V)$.
Writing $\psi_i=\psi\circ\Tr_{E_i/K}$ and
$f_i=f(E_i/K)$ gives
\begin{equation}\label{eq:point-Rbrauer}
 \gamma_K(X,V,\psi)=\gamma_K(X,1,\psi)^d
       \prod_i\left(
       \frac{\gamma_{E_i}(X^{f_i},\lambda_i,\psi_i)}
            {\gamma_{E_i}(X^{f_i},\lambda'_i,\psi_i)}
                         \right)^{b_i}
\end{equation}
by Proposition~\ref{prop:ramind}, since the lambda
constants cancel and duality commutes with induction.
This is an identity entirely on the Weil side, including
when $E_i/K$ admits no tower of cyclic steps.

The rational function of $X$ for a line with additive
conductor zero conjugates coefficientwise to the one for
the conjugated multiplicative and additive characters.
This follows at once from \eqref{eq:gauss}, since the
self-dual measure gives the integers volume one and
all integrals there are finite sums with rational
volumes. In each quotient in \eqref{eq:point-Rbrauer}
we can replace $\psi_i$ by a dilation of conductor zero.
The power of the absolute value in \eqref{eq:scale}
cancels and the remaining character quotient transforms
by $\alpha$.

This proves
\[
  {}^\alpha\gamma_K(X,V,\psi)
       =\gamma_K(X,{}^\alpha V,{}^\alpha\psi).
\]
The coefficient of the highest power at infinity is a
unit away from $p$ by the same formula
\eqref{eq:point-Rbrauer}. Indeed this holds for the
lines by Proposition~\ref{prop:point-tame-twist}
applied in rank one and Proposition~\ref{prop:tate},
and the scaling quotients have finite order.
The inverse identity
$\gamma_K(X,V,\psi)\gamma_K(q^{-1}X^{-1},V^\vee,\psi^{-1})=1$
also follows by \eqref{eq:point-Rbrauer}, by Fourier
inversion on each line.

\proofstep{Automorphic side}
Let $\eta=\alpha(\sqrt q)/\sqrt q$, and also denote
by $\eta$ the unramified character taking that value
on a uniformizer. The additive character
$ {}^\alpha\psi$ is a dilation by a unit. Indeed the
action on the $p$-power roots of unity is by an
element $u\in\Z_p^\times$, and
$ {}^\alpha\psi(x)=\psi(ux)$ by approximation by
integers. With $n\ge m$, the functional equation
gives
\[
 {}^\alpha\gamma_K(X,\pi\times\tau,\psi)=
 \gamma_K(\eta^{n-m}X,{}^\alpha\pi\times{}^\alpha\tau,
                                              {}^\alpha\psi).
\]
To see this use the tests of
Lemma~\ref{lem:point-unit-test}. On the forward side
the determinant exponent $s-(n-m)/2$ gives a factor
$\eta^{(n-m)v(\det g)}$ under conjugation of
coefficients.

The exponent $1-s-(n-m)/2$ on the
dual side gives the same factor. These are exactly
the substitutions $X\mapsto\eta^{n-m}X$ on both
sides since $\eta^2=1$. In equal rank the Fourier
transform with conductor zero is taken with rational
ball volumes. Conjugating the functions gives
Whittaker functions in the transported representations
for the transported characters. The central sign is
rational. Each coefficient calculation is a finite
sum, and the forward test remains a nonzero constant.
This proves the identity without interchanging an
abstract automorphism with an infinite sum.

The parameter of $ {}^\alpha\pi$ is
$ {}^\alpha A\otimes\eta^{n-1}$ by
\eqref{eq:point-aut}, and likewise in rank $m$.
Replacing $X$ by $\eta^{n-m}X$ amounts to one more
unramified twist by $\eta^{n-m}$. Thus the total
sign in the tensor is $\eta^{2n-2}=1$.
Thus the shifted pair has tensor parameter exactly
$ {}^\alpha(A\otimes B)$, the entry in the conjugated
Weil denominator. After forming the ratio we may
remove the individual unramified twists as well as the
change of additive character by
Theorem~\ref{th:point-conductor}.
This proves the asserted equivariance.

The traces of the two finite representations lie in a
cyclotomic field. Every automorphism fixing their field
of values preserves the two representations by trace
uniqueness, hence fixes $R_K(A,B)$. The fixed field of
these automorphisms is their field of values. Indeed any
algebraic element outside it has a distinct conjugate,
and any transcendental element can be included in a
transcendence basis and moved by translation. In both
cases extend to algebraic closures after choosing a basis.

The ratio of the two leading coefficients is a unit for
each valuation away from $p$, by
Proposition~\ref{prop:point-tame-twist} and the Weil
calculation. To take a prescribed valuation on the
number field we can use an embedding in
$\overline{\Q}_l$ defining it and extend the embedding
to a field isomorphism $\C\simeq\overline{\Q}_l$
by transcendence bases. Both algebraically closed
fields have cardinality that of the continuum and
hence transcendence degree that cardinality over
the countable number field. Finally complex conjugation
on finite representations gives their duals, by
averaging a positive form. The two inverse functional
equations therefore give
\[
  \overline{R_K(A,B)}=R_K(A^\vee,B^\vee)=R_K(A,B)^{-1}.
\]
Apply the same argument to each conjugate pair.
\end{proof}

\begin{lemma}\label{lem:point-Rring}
Let $C$ be a finite cyclic quotient of the residue
unit group, of $l$-power order for $l\ne p$. Extend
the quotient map to $K^\times$ by sending a chosen
uniformizer to one. For each valuation as in
Lemma~\ref{lem:point-unit-test} there exists
$F\in\mathcal O[C]^\times$ with
\begin{equation}\label{eq:point-Rinterp}
              \chi(F)=R_K(A\chi,B),\qquad\chi\in\widehat C .
\end{equation}
In particular these scalars are congruent modulo
$\mathfrak m$.
\end{lemma}
\begin{proof}
Evaluation at all characters is injective on
$\mathcal O[C]$ by finite Fourier inversion in
characteristic zero. If all values are units then
the element is invertible over $\mathcal O$. Indeed
the determinant of multiplication is the product
of the values by diagonalization over $\C$, so the
adjugate gives an inverse operator over $\mathcal O$.

In the proof of Proposition~\ref{prop:point-tame-twist}
fix the same forward tests for every $\chi$. If the
twisted entry has smaller rank, first exchange the
two entries. The forward constant is unchanged.
In the coefficient of a fixed power of $X$ in
the dual series each new factor is evaluation by
$\chi$ at the image of a determinant in $C$, or
its inverse. For the larger entry the multiplier is
the character of $\det(w_n)\det(w_{n-m})^{-1}\det(g)^{-1}$,
with the empty block omitted.

For the smaller one
it is the character of $\det(w_m)\det(g)^{-1}$ and
the inverse central sign contributes the character
of $(-1)^{-m(n-1)}$ in \eqref{eq:jp}. The compact pieces in that finite
coefficient sum can be subdivided so these images
are constant, since $C$ is finite and the quotient
map continuous. Thus each coefficient of the
resulting gamma series is evaluation of an element
of $\mathcal O[C]$, by replacing each character
value by the corresponding group element. Its
highest degree is independent of $\chi$ by
Proposition~\ref{prop:point-tame-twist} and the
coefficient there is a unit at every character.
Consequently the leading coefficients are given
by a unit of the group ring.

On the Weil side twist \eqref{eq:point-Rbrauer}
by $\chi$. More precisely, replace the $d$ copies
of $1$ by $\chi$ and in each quotient twist the
two lines by $\chi\circ N_{E_i/K}$. These characters
of $E_i^\times$ are tame and of $l$-power order.
In each quotient we may again dilate the additive
character to conductor zero. This introduces a
fixed root of unity since the two twists cancel.

The same leading-coefficient argument in rank one
applies using the homomorphism $E_i^\times\to C$
induced by the norm. It only requires that the map
be trivial on principal units. In particular its
value on an upstairs uniformizer can be arbitrary.
The corresponding leading coefficients are group
ring units and the degrees are constant. Substitution
of $X^{f_i}$ preserves leading coefficients, and
taking products and inverses preserves this
interpolation. Thus the leading coefficient on
the Weil side is given by a group ring unit as
well. Taking the quotient gives $F$, since the
two gamma factors differ by the constant
\eqref{eq:point-ratio}. Every character of $C$
reduces to the trivial one modulo $\mathfrak m$.
\end{proof}

\begin{theorem}\label{th:point-Rwild}
Suppose $A,B$ are irreducible on wild inertia and the
restriction of $\det(A\otimes B)$ to inertia has
$p$-power order. Take a common finite Galois quotient
$\Gamma$ through which $A,B$ factor. Write $P\subseteq
J\subseteq\Gamma$ for wild inertia and inertia,
$e=[J:P]$, and let $d$ be the order of $q$ modulo
$e$, with $d=1$ for $e=1$. Write $d_p$ for the largest
$p$-power dividing $d$. Then
\[
 R_K(A,B)^{\,2d_p}=1 .
\]
If $p=2$ or $[\Gamma:P]$ is odd, we have the stronger
conclusion $R_K(A,B)^{d_p}=1$.

In particular there
is full comparison for such pairs if the latter
parity hypothesis holds and $p\nmid d$.
\end{theorem}
\begin{proof}
\proofstep{The field of the scalar}
Put $p^a=|P|$ and $F=\Q(\mu_{p^a})$. Both ranks are
powers of $p$ by the finite $p$-group argument of
Theorem~\ref{th:point-conductor}. For any $\alpha$
fixing $F$, the restrictions of $A$ and
$ {}^\alpha A$ to $P$ have the same character and
are irreducible. Identify them on $P$.

For $g\in\Gamma$
the two operators giving its action implement the
same conjugation on $P$, hence differ by a scalar.
These scalars form a character of $\Gamma/P$.
Thus $ {}^\alpha A=A\xi$ and $ {}^\alpha B=B\xi'$
for two such characters. On $J$ the values of
$\det(A\otimes B)$ lie in $F$, since their orders
are $p$-powers dividing $|J|=p^a e$.

Consequently $(\xi\xi')^{nm}$ is trivial there.
Since $J/P$ has order prime to $p$, $\xi\xi'$ is
unramified. Twisting can be transferred between
the entries of $R$ since the tensor twist and the
Rankin--Selberg twist depend only on the product.
For the latter, in \eqref{eq:jp} moving a character
from the first to the second Whittaker function
leaves the forward integral unchanged and multiplies
the dual integral by the ratio of the character
values at the permutation determinants.

If $n\ge m$
this ratio is the character evaluated at
\[
 (-1)^{\binom m2-\binom n2+\binom{n-m}2}
                  =(-1)^{m(n-m)} .
\]
The central sign changes by the character evaluated
at $(-1)^{m(n-1)}$, the same since $m(m-1)$ is even.
The forward and dual ideals are unchanged. This
also handles equal ranks. By
Theorem~\ref{th:point-conductor} and
Proposition~\ref{prop:point-Rarith} we conclude
that $R_K(A,B)$ belongs to $F$.

There is only one prime of $F$ above $p$, since
for $a>0$ the cyclotomic polynomial of order $p^a$
becomes Eisenstein at $p$ after translation by one.
Indeed modulo $p$ it becomes a power of the variable
and its constant term is $p$. Thus complex conjugation
preserves that prime. The inverse identity in
Proposition~\ref{prop:point-Rarith} forces valuation
zero there as well. Every conjugate has modulus one,
so the scalar is a root of unity. For clarity, the
monic integral polynomials formed from all conjugates
in $F$ of its successive positive powers have bounded
coefficients and fixed degree. This leaves finitely
many roots, so two powers agree.

The order of this root is a power of $p$ times
at most a factor of two for $p$ odd. Indeed $F$
is unramified at every prime $l\ne p$, as all
$p^a$-th roots of unity lift from the residue
algebraic closure there. A primitive root of
order $l^b$ generates a totally ramified extension
of $\Q_l$ of degree $\varphi(l^b)$ by the same
Eisenstein calculation. For $b>0$ this degree
can be one only at $l^b=2$.

\proofstep{The subgroup with abelian tame quotient}
The integer $d$ divides $[\Gamma:J]$, since
Frobenius acts on $J/P$ by the $q$-power or
its inverse. Let $\Gamma_d$ denote the image of
$W_{K_d}$. The quotient $\Gamma_d/P$ is abelian.
Indeed it is generated by $J/P$ and one element
which acts trivially on it. Let $P'$ be the
inverse image in $\Gamma_d$ of the Sylow
$p$-subgroup of this abelian quotient. Thus
$P'$ is a normal $p$-group and
$\Gamma_d/P'$ is abelian of order prime to $p$.

Choose a chain from $\Gamma_d$ down to $P'$
with cyclic successive quotients of prime order.
Over the fixed field of $P'$ the ratio is one by
Corollary~\ref{cor:point-before-L} and the
$p$-group argument. At each preceding subgroup
the restrictions of $A,B$ to $P$ stay irreducible,
the inertia image is a subgroup of $J$, and its
wild inertia image is $P$. In fact the fields
in the chain are contained in the extension
fixed by $P$, which is tame. The result on roots
of unity in $F$ just proved applies at every step.

For a step $L'/L$ of degree $l\ne p$ write $R_L,R_{L'}$
for the two ratios of the restrictions. By
\eqref{eq:point-Rind} and decomposition of the regular
representation of the quotient,
\[
 R_{L'}=\prod_{\xi\in X_{L'/L}}
 R_L\big((A|_{W_L})\xi,B|_{W_L}\big)
             \equiv R_L^l\pmod{\mathfrak m}.
\]
Indeed the characters have order dividing $l$ and
are tame. Discard their unramified factors by
Theorem~\ref{th:point-conductor} and apply
Lemma~\ref{lem:point-Rring} to the residue unit
quotient. If $R_{L'}=1$, the reduction of $R_L$
is one, and if $R_{L'}^2=1$ the reduction of
$R_L^2$ is one.

Reduction of roots of unity
of order prime to $l$ is injective, by simplicity
of the roots of that order in the residue field.
Thus in the first case $R_L=1$ for odd $l$, and
in either case $R_L^2=1$ for every $l\ne p$,
by the order bound in $F$.

It follows that $R_{K_d}^2=1$, and $R_{K_d}=1$
if $p=2$ or $[\Gamma:P]$ is odd, since then
every step has odd degree. Now
$R_{K_d}=R_K(A,B)^d$ by \eqref{eq:point-Rur}.
The order bound in $F$ proves the first assertion.
In the stronger case, for odd $p$ the integer $d$
is odd as well, so the possible sign disappears.
For $p=2$ the order is already a power of two.
This proves the theorem.
\end{proof}

The next observation controls a whole family of twists
when complex conjugation fixes the primes above $p$ in
the relevant cyclotomic field. The integrality in
Lemma~\ref{lem:point-Rring} is important because the
Fourier inversion formula divides by the size of the
group.

\begin{proposition}\label{prop:point-Rresidue}
Retain the hypotheses of Theorem~\ref{th:point-Rwild}.
Let $C$ be the cyclic quotient of the residue units of
order $r\mid q-1$, with characters extended trivially
on a uniformizer. Assume that $p^u\equiv-1\bmod r$
for some $u\ge1$. There is a single $c\in C$ such that
\begin{equation}\label{eq:point-Rresidue}
            R_K(A\chi,B)=R_K(A,B)\chi(c)
                       \qquad(\chi\in\widehat C).
\end{equation}
If $e\mid r$, then $c^{[\Gamma:P]}=1$.
\end{proposition}
\begin{proof}
For each $\chi$ the scalar on the left belongs to
$F(\mu_r)$, where $F=\Q(\mu_{|P|})$.

In fact for
an automorphism fixing this field the comparison on
$P$ in Theorem~\ref{th:point-Rwild} gives two
characters with unramified product, and $\chi$ is
fixed. Apply Proposition~\ref{prop:point-Rarith}.
Every prime of $F(\mu_r)$ above $p$ is fixed by
complex conjugation. To see this, choose the
corresponding embedding into $\overline{\Q}_p$.
The $p$-power cyclotomic extension is totally
ramified, the one generated by $\mu_r$ unramified.

Their local intersection is trivial over $\Q_p$,
so their Galois actions can be prescribed separately.
Take inversion on the $p$-power roots and the $u$-th
power of arithmetic Frobenius on $\mu_r$. This
acts by inversion on both groups and gives complex
conjugation in the decomposition group. By
Proposition~\ref{prop:point-Rarith} the scalar and
its conjugate are inverse, so its valuation at
each such prime is zero. It is thus an algebraic
unit of modulus one at all embeddings, hence a
root of unity as above.

Put $b_\chi=R_K(A\chi,B)/R_K(A,B)$ and form
\[
       b_x=\frac1r\sum_{\chi\in\widehat C}
                            b_\chi\chi(x)^{-1},
                         \qquad x\in C .
\]
These coefficients are integral away from the
primes dividing $r$. Fix $l\mid r$, choose any
valuation over $l$, and write $C=C_l\times C'$
with $C_l$ its Sylow $l$-subgroup. For each
$\chi'\in\widehat{C'}$ first invert over $C_l$.
By Lemma~\ref{lem:point-Rring} for $A\chi',B$
these partial coefficients are integral. Indeed
they are the coefficients of the group ring
element divided by the unit $R_K(A,B)$.
Inverting over $C'$ only divides by an $l$-unit.
Thus every $b_x$ is an algebraic integer.

For each complex embedding,
$\sum_{x\in C}|b_x|^2=1$ by character orthogonality
and $|b_\chi|=1$. This holds after any embedding
since it permutes the characters in the Fourier
matrix and the conjugated $b_\chi$ are still roots
of unity. Any nonzero $b_x$ therefore has modulus
one in every embedding, since its absolute norm
is a positive integer and every modulus is at most
one. There is exactly one such $x=c$, and
$b_c=1$ since $b_\chi=1$ for the trivial character.
This proves \eqref{eq:point-Rresidue}.

If $e\mid r$ then $\Gamma/P$ is abelian, since
Frobenius acts trivially on the cyclic group $J/P$.
Let $M$ be the field fixed by $P$. By
\eqref{eq:point-Rind},
\[
 \prod_{\xi\in\widehat{\Gamma/P}} R_K(A\chi\xi,B)
       =R_M\big((A\chi)|_{W_M},B|_{W_M}\big)=1.
\]
For the last equality the restrictions before twisting
are induced from lines along cyclic steps through the
$p$-group $P$. Twisting by the restriction of $\chi$
preserves this property by pulling it to the inducing
field.

Each $\xi$ has residue character of order
dividing $e$, hence factoring through $C$. To check
this, reciprocity sends units to inertia, and the
characters are trivial on $P$. After removing an
unramified factor we can therefore apply
\eqref{eq:point-Rresidue} to both $\chi\xi$ and
$\xi$. Divide the product by that for the trivial
$\chi$ to get $\chi(c)^{[\Gamma:P]}=1$ for every
$\chi$, as required.
\end{proof}

\begin{theorem}\label{th:point-wide}
Suppose $A,B$ factor through a finite Galois
quotient $\Gamma$ with $P,J,e$ as above and put
$t=[\Gamma:P]$. Assume that either $p=2$ or $t$
is odd, and that for some $r,u\ge1$
\[
        e\mid r,\qquad r\mid q-1,\qquad
        p^u\equiv-1\bmod r,\qquad
        \gcd(r,t)\mid r/e .
\]
Then $R_K(A,B)=1$. No irreducibility on wild
inertia or condition on the determinant is required.
\end{theorem}
\begin{proof}
We may start with irreducible $A,B$. As
$\Gamma/P$ is abelian, we first reduce to both
restrictions to $P$ being irreducible.

Indeed if $A|_P$ is reducible then
$\operatorname{End}_P(A)$ has dimension greater
than one. Conjugation on it factors through
$\Gamma/P$, and the invariant subspace consists
of the scalars. A nontrivial character eigenspace
gives a nonzero intertwiner with a character twist,
necessarily invertible. Taking a power we obtain
a self-twist of prime order. Over its kernel $H$
we can see the inducing representation directly.
Scale the intertwiner to have order that
prime, possible by Schur's lemma. Its eigenspaces
are permuted regularly by $\Gamma/H$, since
conjugation multiplies the eigenvalues by the
self-twist character. Taking the translates of
one eigenspace gives $A$ as induction from $H$.

Move this induction across by
\eqref{eq:point-Rind}. Over the field fixed by
$H$ decompose the restricted $B$. The group $H$
still contains $P$, with the same wild inertia
group and with inertia $J\cap H$. The new $e,t$
divide the original ones. The residue size is a
power of $q$. Thus all hypotheses hold with the
same $r,u$, and induction on $t$ proves the claim
in this case. The case with $B|_P$ reducible is
symmetric. At $t=1$ the assertion already holds
by the $p$-group argument.

Now $n,m$ are powers of $p$. Factor the character
$\det(A\otimes B)$ of $\Gamma$ into its $p$-power
and prime-to-$p$ parts by taking powers. Choose a
power $\xi$ of the latter such that $\xi^{nm}$
cancels it, possible since $nm$ is a $p$-power.
Then $A_0=A\xi$ has the same restriction to $P$
as $A$, and $\det(A_0\otimes B)$ has $p$-power
order. As $e\mid q-1$, Theorem~\ref{th:point-Rwild}
gives $R_K(A_0,B)=1$.

The character $\xi^{-1}$ on the units has order
dividing $e$ and factors through $C$. By
Proposition~\ref{prop:point-Rresidue} for $A_0,B$
the change in $R$ is its value at an element $c$
of order dividing $\gcd(r,t)$. Such an element
belongs to $C^e$, the subgroup of $e$-th powers,
since that subgroup has order $r/e$. The character
is trivial there. Unramified factors have no
effect, proving $R_K(A,B)=1$.
\end{proof}

For example suppose $[\Gamma:P]=l$ is an odd
prime other than $p$, and $e=l$. If $l^2\mid q-1$
and the order of $p$ modulo $l$ is even, take
$r=l^2$. The order modulo $l^2$ is still even and
its halfway power gives $-1$, the only nonidentity
square root of one modulo $l^2$. Thus the theorem
applies. In particular $p=2$, $q=64$ and $l=3$
satisfy the hypotheses. If $l$ divides $q-1$
only once, the argument with $C$ of order $l$
can still leave a character $\chi\mapsto\chi(c)$
of order $l$.

There is another way to remove this last ambiguity
in the presence of a field symmetry. In
Proposition~\ref{prop:point-Rresidue} suppose a
topological automorphism of $K$ acts on $C$ by
$x\mapsto x^b$ and preserves the pair up to
interchange and twists with unramified product.
All local factors commute with this transport
by substitution in the test integrals and by
Proposition~\ref{prop:const}. The transported
supercuspidals correspond by
Proposition~\ref{prop:point-rational}. Thus
transporting the twists, with unramified changes
allowed on the uniformizer, shows that $c^b=c$
by separation by the characters of $C$. If
$\gcd(b-1,r)=1$, this forces $c=1$. We do not
assume the existence of such an automorphism
for a general pair.

\subsection{From monomial tests to integral local parameters}
\label{sec:point-monomial}

\sectionopening{In this subsection, we use monomial representations to
determine the remaining local constants. The marked-place argument of
Proposition~\ref{prop:point-marks} and the simultaneous argument of
Theorem~\ref{th:point-correspondence} give two comparisons.}

We now give the good-place theorem and the local identification
for the same induction tests, using no pre-existing
correspondence. The following substitution is useful if one
wants a single cohomological construction throughout.

\begin{lemma}\label{lem:point-good}
In the conjugate self-dual twist argument of
Proposition~\ref{prop:multiple}, the attachment
\eqref{eq:multi-roots} follows from
Lemma~\ref{lem:first-global} and the spherical test
in every rank $n>1$.
In particular the proof with a positive multiplicity can be
made without \cite[Thms.~5.3, 5.7]{Clo}.
\end{lemma}
\begin{proof}
Let $\pi,\lambda,\eta_0$ be as there. Set $C=\pi\otimes\lambda$,
$t=t_n$. Its complex exponents have the form
$(p_i+t,-p_i-t)$ with the $p_i$ distinct integers. Ordering
the first exponents decreasingly and subtracting $\rho$
gives a dominant integral weight, since consecutive gaps
are at least one and $2t=n-1$.

The second list has the same
property. This is precisely the algebraic infinitesimal character
condition, by the highest weight calculation in the proof of
Proposition~\ref{prop:cyc}, which uses no attachment.
The cuspidal representation $C$ is conjugate self-dual and still supercuspidal
at $x$. In Lemma~\ref{lem:first-global} take $y=x$ and use as
auxiliary place any place over a different rational prime
split in $B$ away from $\ell$, available by Chebotarev.
The hypotheses on the field hold without a parity restriction
on $n$.

Write $R_C,a$ for the resulting representation and multiplicity.
At each spherical $w\nmid\ell$ the entire support
of $C_w$ consists of unramified lines with roots
$\alpha_{w,i}(C)$. We spell out the
shorter calculation for these places. Use the
split extensions at the start of the proof of
Corollary~\ref{cor:arbitrary-first}, preserving
the selected completion and a separate supercuspidal
place. This step allows us to change the imaginary
quadratic field and the distinguished place.

Compare
the restriction of $R_C$ with the cohomology representation
over the resulting field before proceeding further.
At almost every absolute degree-one place the completions
remain unchanged throughout these extensions. Thus
\eqref{eq:first-good} for both representations gives
the same trace after division by the respective
multiplicities. The density and continuity argument
in the proof of Lemma~\ref{lem:first-follow} gives
this identity on the whole new Galois group.

For any $j\ge1$ realize an unramified
extension of the selected completion of degree
$j$ by the prescription in the proof of
Theorem~\ref{th:first-powers}, keeping that other
place split. The spherical lift is spherical
with roots $\alpha_{w,i}(C)^j$. Indeed the
quotient rule of Theorem~\ref{th:lab-local},
or \cite[Ch.~1, pp.~59--60]{AC},
lifts the ordered quotient of the lines to the
ordered quotient of their norm pullbacks. The
calculation before \eqref{eq:sat} identifies this
as the spherical constituent, even for reducible
induction. An upstairs uniformizer has norm of
valuation $j$.

Apply \eqref{eq:first-test}
upstairs with the spherical unit, then
\eqref{eq:unit-test} and \eqref{eq:sat}. The
comparison of Lemma~\ref{lem:first-follow}
transports this value back to $R_C$, since
$\Phi_w^j i$ is a lift of one geometric
Frobenius upstairs for every $i\in I_{F_w}$.
Thus
\[
         \tr R_C(\Phi_w^j i)
                   =a\sum_k(q_w^t\alpha_{w,k}(C))^j .
\]
Passing to the graded space for the kernels
of powers of monodromy preserves these traces.
Inertia has finite image there. Its average
therefore shows by Vandermonde that the invariant
space already has all $an$ eigenvalues, with
the stated multiplicities.

Smooth inertia is
trivial. The original spherical $C_w$ is generic
by cuspidality. Its singleton segments are therefore
pairwise unlinked by \cite[(2.4.4), (2.4.7), pp.~29--30]{Wed}.
No two original roots have ratio $q_w^{-1}$,
so the monodromy operator is zero as at the end
of Corollary~\ref{cor:arbitrary-first}. This gives
unramifiedness and the full root list.
Now put
\[
 R=\big(R_C\otimes r_\ell(\lambda|\cdot|_F^{-t})^{-1}\big)^{\rm ss}.
\]
The character in parentheses has infinite exponents $(0,1-n)$.
Its value on a good geometric Frobenius is
$\lambda_w(\varpi_w)q_w^t$. At the same places
$\alpha_{w,i}(C)=\lambda_w(\varpi_w)\alpha_{wi}$,
where $\alpha_{wi}$ refers to $\pi$. Both multipliers
therefore cancel. This proves \eqref{eq:multi-roots} and allows the single cyclic twist
argument there to proceed unchanged.

For clarity, this proof uses only the coefficient multiplier
calculation from the proof of Proposition~\ref{prop:multiple}
in the division comparison, together with the separate
division transfer \cite[Thm.~3.3]{Clo}. It uses the
multiplicity spaces defined in the proof of
Proposition~\ref{prop:sch-sph}, without its conclusion.
The unramified calculation uses the split extensions,
spherical cyclic lifting and the test at relative
degree one, independently of any
monomial match or termination lemma. We have no need here
of the character twists recovering ramified lines.
\end{proof}

\begin{proposition}\label{prop:point-marks}
In the situation of Proposition~\ref{prop:multiple}
there is a unitary cuspidal weak match $\Pi_\theta$
with $\Pi_{\theta,x}$ supercuspidal. At each
complex place its inducing characters are the
components of $\theta$ at the places above it,
using the embeddings over the chosen embedding
of the base. At \emph{every}
finite place $w$ of $F$ the entries of its support
are unitary and
\begin{equation}\label{eq:point-marks}
  \mathcal W_{F_w}(D_w(\Pi_\theta))
   =\sum_{z\mid w}
      \left[\Ind_{W_{L_z}}^{W_{F_w}}(\theta_z\circ a_{L_z})\right].
\end{equation}
The local representation is the irreducible product
of the support and the corresponding nilpotent operator
is zero. The proof can use the cyclic comparison of
Sections~\ref{sec:ell-global}--\ref{sec:lab-adjoint}
and the geometric theorem of Lemma~\ref{lem:first-global}.
It needs no preliminary comparison of general epsilon
factors.
\end{proposition}

\begin{proof}
Here is a second proof of weak induction in these
hypotheses. In particular the choice of cyclic twist
can now be made at the marked place alone. In this
argument we use the bijection of
Theorem~\ref{th:point-before}, its restriction rule
and its compatibility with all character twists.
These were proved before the monomial comparison.

\proofstep{Following a component to the Galois field}
Let $D/F$ be the given solvable Galois extension
containing $L$. Suppose a unitary cuspidal representation over $F$ lifts
through a fixed tower of prime cyclic steps to the
unitary isobaric sum
\begin{equation}\label{eq:point-cosets}
    \mathop{\boxplus}_{i:L\hookrightarrow_F D}
                   (\theta\circ i^{-1})\circ N_{D/iL}.
\end{equation}
The lifts here are formed on each cuspidal summand
by Proposition~\ref{prop:lab-up}. All fields are
totally imaginary, so every step splits at infinity.

Choose any $w$ and follow one prolongation along the
tower. At split steps the component is copied. At
nonsplit steps Theorem~\ref{th:lab-local} carries the
whole support by $\mathcal B$, also for isobaric sums
by additivity. Each individual supercuspidal entry
has a nonempty image of the same real exponent by
Theorem~\ref{th:lab-single} and the twist rule.
At the top every entry is a unitary line. Therefore
each original entry has real exponent zero. In
particular if the original support is a singleton
of full rank at $x$ its parameter there is irreducible.

For an arbitrary $w$, the unlinked criterion
\cite[(2.2.9), pp.~23--24]{Wed} shows that the
local representation is the irreducible product.
Indeed the supercuspidal support determines a
parabolic induction having that representation as
a subquotient, and no two unitary entries can
differ by a norm shift of one. This proves the
assertion about the nilpotent operator for such
a lift.

\proofstep{The global induction}
Induct on $[D:F]$ as in Proposition~\ref{prop:multiple}.
The rank $[L:F]$ may stay constant under this induction.
We use Proposition~\ref{prop:lab-up} and
Corollary~\ref{cor:lab-free} for cyclic descent.
The base case $L=F$ is the given Hecke character.
In higher degree take $F'/F$ of prime cyclic
degree inside $D$, and use the inductive assertion
over $F'$ with $LF'$ and the norm pullback of
$\theta$.

The distinct weights are retained in each fiber. Put
$G=\Gal(D/F)$, $H=\Gal(D/L)$ and $N=\Gal(D/F')$.
At the unique prolongation of $x$ to $D$ the character pulled
back to $D_x^\times$ is unchanged by transitivity of norms.
Its stabilizer in $N$ is $H\cap N$. If $F'\subset L$, then
$H\subset N$ and the $N$-orbits on $G/H$ are the fibers of
$G/H\to G/N$. Otherwise $NH=G$ by primality of the index,
and there is one orbit. Induction gives a unitary cuspidal representation
$\pi'$ with the required prescribed infinity type
and $\pi'_x$ supercuspidal. We choose the coefficient
prime away from $x$ and any additional place under
consideration, which is possible at the start of each
induction step.

If $F'\subset L$, the conjugates of $\pi'_x$ are
distinct, as can be seen by restricting their Weil
parameters to $W_{D_x}$. By induction those restrictions
are the disjoint sets of lines in the different
fibers of $L\hookrightarrow D$ over $F'$, by the
stabilizer assumption and the local norm rule
of Lemma~\ref{lem:art}. Thus the global conjugates
are distinct. Take the cuspidal descent of their
sum by Corollary~\ref{cor:lab-free}. At a good split
place its roots concatenate the respective lists.

At a good inert place raising the roots to the
extension degree gives the required upper list
repeated that many times. Since the descending
cuspidal representation is invariant by the cyclic character group,
each upper root contributes its entire set of
roots of that degree downstairs, with multiplicities.
These are the good roots for the original induction,
by induction in stages and \eqref{eq:bc}. At infinity
the components concatenate since the places are split.

If $F'\not\subset L$, restriction to $G_{F'}$
is transitive on the embeddings. In fact the image
of $G_L$ in the prime quotient $\Gal(F'/F)$ is
nontrivial. The good lists for $\pi'$ are therefore
invariant by this quotient, as is seen by extending
its automorphisms to $LF'$ fixing $L$. By cuspidal
strong multiplicity one \cite[Thm.~4.4, p.~809]{JS}
the cuspidal representation itself is invariant. Take an arbitrary
cuspidal descent by Proposition~\ref{prop:lab-up}.
The prescribed infinity type is preserved by
splitting. A choice among the possible finite
twists remains to be made.

In both cases write $\pi$ for the descent. At $x$
the support of the lift is one orbit without
multiplicity, the singleton orbit in the second
case. Each entry of $D_x(\pi)$ contributes a
nonempty invariant list by Theorems~\ref{th:lab-single}
and~\ref{th:lab-local}. Transitivity forces a single
entry, so $\pi_x$ is supercuspidal. Moreover the
lift of $\pi$ to $D$ is \eqref{eq:point-cosets}
in both cases. This follows by lifting first to
$F'$ and then to $D$. At good places the roots
are the same by the power rule and the decomposition
of the restricted induction into the embedding
lines. Apply Theorem~\ref{th:strong} to the unitary isobaric sums. In particular the first paragraph of the proof
applies to $\pi$ before the correcting twist.

\proofstep{Selecting the twist}
Continue in the case $F'\not\subset L$. Let
$S=\Ind_{G_L}^{G_F}r_\ell(\theta)$ for a coefficient
prime away from $x$. The character $\theta$ is
algebraic by the specified integer exponents.
The restriction $S|_{G_{F'}}$ is irreducible by
transitivity on the distinct characters over $D$.
Their distinctness follows already at $x$. The
same reasoning gives irreducibility of the
restriction of $S$ to $W_{F_x}$ and even to
$W_{F'_x}$. Indeed the prolongation of $x$ to
$D$ is unique, so the local Weil groups have
the full corresponding images in $\Gal(D/F)$.
The lines over $D_x$ are distinct by the exact
stabilizer condition and reciprocity away from
$\ell$.

As in Proposition~\ref{prop:multiple}, the lift of
$\pi^\vee$ equals that of $\pi^c$ because $\pi'$
is conjugate self-dual by its good roots and
cuspidal strong multiplicity one. The descents
differ by an element of the cyclic character group
by Proposition~\ref{prop:lab-up}. All fields here
are composita with the same imaginary quadratic
field, so this character is pulled back by the
norm from the totally real field. This gives the
hypothesis for the construction of $\lambda$ and
$C=\pi\otimes\lambda$ in
Proposition~\ref{prop:multiple}.

Apply
Lemma~\ref{lem:point-good} and put
\[
          R=(R_C\otimes r_\ell(\lambda|\cdot|_F^{-t_n})^{-1})
                          ^{\rm ss},\qquad n=[L:F].
\]
Its restriction to $G_{F'}$ is $a$ copies of
$S|_{G_{F'}}$ by equality of the good polynomials
there, density and semisimplicity on restriction
to this open normal subgroup. The isomorphism
given by evaluation on
$\operatorname{Hom}_{G_{F'}}(S,R)$ in the proof of
Proposition~\ref{prop:multiple} gives
\[
        R=\bigoplus_{\xi\in\widehat{\Gal(F'/F)}}
                   (S\otimes\xi)^{\oplus m_\xi},
           \qquad \sum_{\xi}m_\xi=a,\quad m_\xi\ge0.
\]

At $x$ we have a single supercuspidal entry,
so \eqref{eq:point-global} for $C$ gives
\[
     \frac1a[\iota (R|_{G_{F_x}})_{\rm W}^{\rm ss}]
                           =\mathcal W_{F_x}(\pi_x).
\]
Indeed the rank-one factor removed from $R_C$ at $x$
is $(\lambda_x\circ a_{F_x})\nu^{-t_n}$, since
$x\nmid\ell$. The twist by $\lambda_x$ on the
automorphic side cancels by Lemma~\ref{lem:point-equiv}.
Testing the component at the original division place
is allowed in \eqref{eq:point-global} through the
split extensions of Corollary~\ref{cor:arbitrary-first}.
Passing first to global semisimplification does
not change local traces.

The graded space for
the kernels of powers of monodromy has the same
traces, so the smooth semisimple comparison follows
by trace uniqueness. The right side is irreducible.
The constituents $S|_{W_{F_x}}\otimes\xi$ on the left are irreducible
and pairwise distinct. In fact any intertwiner is
scalar on $W_{F'_x}$ by irreducibility there,
and the map of $W_{F_x}$ onto $\Gal(F'/F)$ is
surjective. It follows that one $m_\xi=a$ and all
others vanish. Twist $\pi$ by the Hecke character
of $\xi^{-1}$ using geometric reciprocity. This
preserves the archimedean components and
supercuspidality at $x$ and corrects all good
polynomials by \eqref{eq:multi-roots}. The lift
to $D$ is unaltered since $\xi$ is trivial there.

\proofstep{All finite places}
We have obtained a weak match $\Pi_\theta$.
Its good polynomials give conjugate self-duality
by cuspidal strong multiplicity one. For a given
$w$ choose $\ell$ away from both $w$ and $x$ and
apply Lemma~\ref{lem:point-good} with $\eta_0=1$
and a new $\lambda$ for this corrected cuspidal representation.
As in the calculation at $x$ the representation
$R$ after removing the rank-one factor has good
roots those of $S$, each repeated $a$ times.
Thus $R\simeq S^{\oplus a}$ by Chebotarev and
trace uniqueness. At $w$ the local support of
$\Pi_\theta$ is unitary by \eqref{eq:point-cosets}.
Apply \eqref{eq:point-global} to the twisted cuspidal representation
and cancel its local twist. This identifies the
left side of \eqref{eq:point-marks} with the
restriction of $S$ to $W_{F_w}$.

Finally the orbits of this Weil group on the
embeddings of $L$ are the places $z$ over $w$,
each stabilizer being a copy of $W_{L_z}$, by
\cite[Prop.~8.2]{Milne} and density on finite
sets. On the corresponding line the character
of $G_L$ restricts to $\theta_z\circ a_{L_z}$
by the rank-one formula away from $\ell$.
Summing the translates of each line gives exactly
\eqref{eq:point-marks}.

Each summand is smooth with
finite inertia image and unitary by the orthogonal
sum of the norms on the finitely many coset lines,
so is already semisimple. No condition on the
ramification of $\lambda_w$ enters the cancellation
by Lemma~\ref{lem:point-equiv}. This completes the
induction, including the assertion needed for the
next induction step. Independence of the chosen
$\ell$ here also follows from
Proposition~\ref{prop:point-rational}.
\end{proof}

\begin{corollary}\label{cor:point-pairwise}
The bijection of Theorem~\ref{th:point-before}
identifies the epsilon factors of every pair.
For this conclusion the use of weak monomial matches
can be confined to \emph{two} field characters at a
time, together with the trivial pair. The common
ground field may vary with the two characters.
\end{corollary}
\begin{proof}
Take any two irreducible Weil classes $A,B$ of $K$.
Use the quotient in \eqref{eq:point-ratio} as
a meromorphic function of $s$ for now. We need
neither the conductor calculation nor the arithmetic
of this quotient.

After unramified twists take
finite image and write
in their Grothendieck groups
\[
   [A]=\sum_i a_i[U_i],\qquad [B]=\sum_j b_j[V_j],
 \qquad
 U_i=\Ind_{W_{E_i}}^{W_K}\chi_i,\qquad
 V_j=\Ind_{W_{H_j}}^{W_K}\eta_j
\]
using Lemma~\ref{lem:finite-brauer} and local
reciprocity. Here $a_i,b_j$ may be negative.
For any one $i,j$, globalize just
$(E_i,\chi_i),(H_j,\eta_j)$ by the field and
character construction in Lemma~\ref{lem:globalize}.
For the two matches use
Proposition~\ref{prop:point-marks}.
Thus \eqref{eq:point-marks}, followed by the
individual unramified corrections of
Lemma~\ref{lem:globalize}, identifies the two
supports with $\mathcal W_K^{-1}(U_i)$ and
$\mathcal W_K^{-1}(V_j)$. The inverse on sums
is well defined by the bijection. In particular
neither support can depend on the globalization
chosen for the other entry.

Apply Lemma~\ref{lem:common} to these two matches
and the trivial line. It compares their gamma
products exactly at the common marked place,
including the unramified corrections just made.
Indeed the local separation uses only the two
global functional equations, the calculation of
the constants over the field factors of the tensor
algebra and the high-conductor identity. It does
not use Theorem~\ref{th:sim}. The $L$ and dual
$L$ products agree by Corollary~\ref{cor:point-before-L}
and multiplicativity. Thus $R_K(U_i,V_j)=1$
for this choice of $i,j$, identically in $s$.
The comparison at the trace character gives it
for every additive character by \eqref{eq:scale},
Lemma~\ref{lem:scalejp} and the determinant
identity of Corollary~\ref{cor:point-before-L}.

The epsilon factors in these ratios are
nonzero meromorphic functions. Hence multiplication on
positive sums extends uniquely to division on
formal differences, in each variable. It follows
that
\[
                 R_K(A,B)=\prod_{i,j}
                         R_K(U_i,V_j)^{a_i b_j}=1 .
\]
Undo the unramified twists by translating $s$.
This proves the assertion. In particular the order bounds on
the scalar in Section~\ref{sec:point-scalar}
are independent additional calculations and
are not used to infer its value here.
\end{proof}

Together Theorem~\ref{th:point-before},
Proposition~\ref{prop:point-rational} and
Corollaries~\ref{cor:point-before-L}
and~\ref{cor:point-pairwise} prove
Theorem~\ref{th:point-correspondence}. This first proof uses the free tame
orbit and degree-$n$ calculation in
Section~\ref{sec:point-tame}. We retain a
second proof which starts from finite lists of
weak matches and avoids that calculation.
It uses the original twist selection in
Proposition~\ref{prop:multiple} and the original
proof of Proposition~\ref{prop:point-monomial}
below, independently of
Proposition~\ref{prop:point-marks}.

\begin{proposition}\label{prop:point-monomial}
Let $\Pi_\theta$ be one of the individual weak matches
constructed by Lemma~\ref{lem:globalize} via
Proposition~\ref{prop:multiple}. Write $v$ for the chosen
place, $K=F_v$, $E=L_v$, $P=D_v(\Pi_\theta)$ and $n=[E:K]$.
Then each entry of $P$ is unitary and
\begin{equation}\label{eq:point-monomial}
 \mathcal W_K(P)=[\Ind_{W_E}^{W_K}(\theta_v\circ a_E)].
\end{equation}
In particular, for the test with arbitrary character $\chi$
of $E^\times$ and $\chi/\theta_v=|\cdot|_E^z$, the support
$P\otimes\nu_K^z$ maps to $[\Ind_{W_E}^{W_K}(\chi\circ a_E)]$.
\end{proposition}
\begin{proof}
Rank one follows from reciprocity. In higher rank the match
is cuspidal by the supercuspidal place $x$.

It is conjugate
self-dual since the good polynomials have this property by
$\theta^c=\theta^{-1}$, the extension is obtained by base
change from totally real fields, and cuspidal strong multiplicity
one applies. In Lemma~\ref{lem:point-good} therefore take $\eta_0=1$
and a fresh character $\lambda$, now chosen unramified at
$v$. Indeed $v$ is split over the real field. By
Lemma~\ref{lem:char} multiply any such $\lambda$ by
$\mu/\mu^c$ with $\mu$ of finite order, trivial at infinity
and at $v^c$, and having the inverse unit restriction at $v$.
This changes neither its infinite type nor its restriction
to real idèles.

Let $C=\Pi_\theta\otimes\lambda$ and use $\ell\ne p$.
Comparison at good places gives
\begin{equation}\label{eq:point-induced}
 (R_C\otimes r_\ell(\lambda|\cdot|_F^{-t_n})^{-1})^{\rm ss}
       \simeq \big(\Ind_{G_L}^{G_F}r_\ell(\theta)\big)^{\oplus a}.
\end{equation}
Indeed the Frobenius permutation on the right is that in
the coset calculation in the proof of Proposition~\ref{prop:cyc}.
On $G_D$ the induction is a sum of characters. For any
$G_F$-stable subspace average a $G_D$-equivariant projection
onto it over $G_F/G_D$. In characteristic zero this gives a
$G_F$-equivariant projection, proving semisimplicity without
a restriction on the auxiliary prime at $x$.
Chebotarev gives the assertion. This proof of
\eqref{eq:point-induced} uses the already constructed weak
match and takes place \emph{after} any correcting cyclic
twist in that construction.

At $v$ the decomposition group is transitive on $F$-embeddings
of $L$ because there is just one place above $v$. The
stabilizer of the selected embedding is the local group of
$E$. Restriction of the induced module to $W_K$ thus gives
the local induction in \eqref{eq:point-monomial}, by using
the same coset representatives in the dense Weil subgroup.
At any finite place away from $\ell$, even a ramified one,
the local restriction of the character construction in
Proposition~\ref{prop:multiple} is the local character composed
with reciprocity, because the $\ell$-adic correction involves
only the components over $\ell$.

Consequently, with
$\iota$ understood, the normalized smooth class
\[
       \frac1a[(R_C)_{\rm W}^{\rm ss}]\otimes\nu^{t_n}
\]
at $v$ is the local induction twisted by $\lambda_v\circ a_K$.
This follows on traces and hence is unaffected by
semisimplification before restriction. The local induction
is unitary, by summing the squared norms in the finite
coset model. Its inertia image is finite by smoothness.

We verify unitarity of the individual entries of $P$.
Return to the solvable Galois overfield $F_3/F$
of Lemma~\ref{lem:globalize}, containing $L$. Choose a
tower of cyclic prime steps from $F$ to $F_3$. It need
not pass through $L$. The decomposition group at $v$
is the whole group, so all steps have a unique
prolongation at the selected place and retain their
degrees on completion. Lift $\Pi_\theta$ successively
as unitary isobaric sums using
\cite[Ch.~3, Thm.~4.2(c), p.~202]{AC}. These lifts
need not be cuspidal.

The last one is
\[
   \mathop{\boxplus}_{\sigma:L\hookrightarrow_F F_3}
       (\theta\circ\sigma^{-1})\circ N_{F_3/\sigma L}.
\]
Indeed at good places restriction of the local coset
action fixes every embedding line over $F_3$, with
the indicated character by Lemma~\ref{lem:art}.
This restriction raises the geometric Frobenius roots
to the residue-degree power, which is also the weak
lifting rule. Apply Theorem~\ref{th:strong} in the
unitary case. Strong lifting
\cite[Ch.~3, Def.~1.2 and Thm.~5.1, pp.~199,212--213]{AC}
identifies the actual component of the last
lift with the product of those unitary lines
at $v$, even at ramification.

Descend one step
at a time. At an intermediate field the lift
of each unitary cuspidal summand contributes
its actual local representation under normalized
induction. Its support is a submultiset of the
family of unitary supercuspidal representations already obtained
upstairs, so its local lift is itself a product
of unitary supercuspidals by the unlinked
criterion. By Lemma~\ref{lem:point-orbit} the
local representation of the summand downstairs
is such a product as well. This argument works
for isobaric sums since every local summand
has positive rank and the supports add.
Induction down the tower proves that every
entry of $P$ is unitary. The unitary twist by
$\lambda_v$ preserves this conclusion for $C$.

We may now use \eqref{eq:point-global} for $C$. Cancel the
unramified $\lambda_v$ by Proposition~\ref{prop:point-W}.
This proves \eqref{eq:point-monomial}. The last assertion
follows by the projection formula and the unramified twist
rule. In particular no global prescription of the value of
$\chi$ on a uniformizer was required.
\end{proof}

\begin{theorem}\label{th:point-correspondence}
The class $\mathcal W_K(\rho)$ in
Proposition~\ref{prop:point-W} is one irreducible representation
with multiplicity one. The resulting map is a bijection
from supercuspidal to irreducible Weil classes. Its inverse
satisfies all the conclusions of Theorem~\ref{th:sim},
with the same normalizations for all additive characters.
The map is independent of $\ell,\iota$. In particular
\eqref{eq:point-global} identifies the complete semisimple
Weil action, including inertia, under the stated local
hypothesis on the entries of the support.
\end{theorem}

\begin{proof}
Fix $\ell,\iota$ throughout the construction. Use finite
lists of Brauer expressions and weak matches as at the
beginning of the proof of Theorem~\ref{th:sim}, using
Lemma~\ref{lem:point-good} for the attachment. We use the
finite comparisons before numerical exhaustion. In
Proposition~\ref{prop:point-W} the globalization in the proof
of Theorem~\ref{th:first-stop} stops with the choice of $R,a$.
The spherical calculation uses \eqref{eq:sat} before the
identification with Weil parameters. Thus far we have used
neither the numerical theorem nor cyclic termination nor the
local correspondence in higher rank.

For a prescribed irreducible Weil class $A$ clear the signs
in its Brauer expression by moving negative terms to the
other side. The difference of the corresponding supports
has squared norm one and positive degree, by
Lemma~\ref{lem:common} and Theorem~\ref{th:recognition}.
It is therefore a positive singleton $\rho_A$ of rank
$\dim A$. Apply $\mathcal W_K$ to this difference, by linearity
on the free group on supercuspidal classes. Each monomial
term has the required image by
Proposition~\ref{prop:point-monomial}, so
\begin{equation}\label{eq:point-single}
                     \mathcal W_K(\rho_A)=[A].
\end{equation}
The argument uses only unramified twists of the monomial
terms and signs. No compatibility with ramified twists is
assumed. Distinct $A$ in this construction yield distinct
singletons.

We first record a consequence of simultaneity. For any
\emph{finite} set of twists $\xi$ we can choose the
preceding singletons for $A$ and all $A\xi$ in one
construction. In this construction
\begin{equation}\label{eq:finite-orbit}
        \rho_{A\xi}\simeq\rho_A\otimes\xi .
\end{equation}
Indeed the right side is paired with $A\xi$ by twist
closure of the collection of Lemma~\ref{lem:common}.
The isometry forces it to be the singleton constructed
for $A\xi$. Formula \eqref{eq:point-single} holds for
these chosen singletons separately by their Brauer
expressions. This proves \eqref{eq:finite-orbit} without
assuming any ramified twist rule for $\mathcal W_K$.

\proofstep{Descending uniqueness of a constituent}
For an irreducible smooth Weil class $A$ put
\[
 \mathcal T_K(A)=
 \{\rho\text{ supercuspidal over }K:
                [\mathcal W_K(\rho):A]>0\}.
\]
It contains the singleton just constructed. We prove
that it contains nothing else, even though the other
members under consideration might a priori have
different ranks and rational multiplicities.

Choose a tower of prime cyclic steps
$K=K_0\subset K_1\subset\cdots\subset K_d$
such that $A$ is trivial on $I_{K_d}$. Such a tower
exists by removing an unramified twist to reach finite
image and refining a finite Galois splitting field by
solvability. We induct on $d$, over all base fields,
keeping $\ell,\iota$ fixed. For $d=0$ the irreducible
$A$ is an unramified line. A higher-rank supercuspidal
has no unramified line in its image. To see
this let $\rho$ be such a supercuspidal.

Restrict
\eqref{eq:point-res} to the unramified extension
$K_j/K$ for any $j\ge1$. The lifted list has no
unramified line by Lemma~\ref{lem:point-orbit}
at each step. Average the trace at $\Phi^j i$
over the unchanged inertia group. Each ramified
line contributes zero by character orthogonality.
For a higher-rank member $\sigma$ over $K_j$ use
\eqref{eq:point-W} at relative degree one, with
$m$ large enough that $D_m(\sigma)>0$, separately
for each $j,\sigma$.

The factor
$q_{K_j}^{-t_{\operatorname{rank}\sigma}}/D_m(\sigma)$
is fixed during this average. The trace of
the deformation test on $\sigma$ has average
zero by Corollary~\ref{cor:first-vanish}.
Thus all positive power traces of Frobenius
on $\mathcal W_K(\rho)^{I_K}$ vanish. Clearing
denominators gives an actual representation
by positivity. Frobenius is invertible, so
Vandermonde implies zero invariant dimension.
The rank-one rule now gives the assertion.

Suppose $d>0$, put $E=K_1$ and choose just one
irreducible constituent $D$ of $A|_{W_E}$. Its restriction
to the final inertia is trivial, so $\mathcal T_E(D)$
has exactly one member by induction. Choose $\rho_A$
using \eqref{eq:finite-orbit} for all characters in
$X_{E/K}$. If $\rho\in\mathcal T_K(A)$, then
\eqref{eq:point-res} and positivity show that both
\[
        B_{E/K}\{\rho\},\qquad B_{E/K}\{\rho_A\}
\]
contain the unique member of $\mathcal T_E(D)$.

Indeed
each image under $\mathcal W_E$ contains $D$ with
positive coefficient and is the sum of the images of
the individual support entries. The orbit intersection
in Lemma~\ref{lem:point-orbit} now gives
$\rho\simeq\rho_A\otimes\xi$ for some $\xi\in X_{E/K}$.
By \eqref{eq:finite-orbit} and \eqref{eq:point-single},
$\mathcal W_K(\rho)=[A\xi]$. Since this contains $A$,
we have $A\xi\simeq A$, whence $\rho\simeq\rho_A$.
This proves the assertion at $K$.

Every $\mathcal W_K(\rho)$ is positive of nonzero
dimension, so choose any one constituent $A$. The
assertion and \eqref{eq:point-single} show that
$\mathcal W_K(\rho)=[A]$ with multiplicity one.
This proves integrality, irreducibility and injectivity.
Surjectivity is \eqref{eq:point-single}. In particular
this argument requires neither the regular tests
$C_M$ nor the adjunction for automorphic induction.
The tower was chosen for a single known Weil class.
No condition on termination of a tower of automorphic
lifts has been imposed.

\proofstep{Independence of coefficients}
Fix one finite Brauer construction for $A$ including
the complex characters, fields and unramified corrections.
The actual weak matches are independent of any auxiliary
coefficients in their construction, by equality of the
good root multisets and Theorem~\ref{th:strong}. In
particular we may keep these same representations when
changing $\ell\ne p$ or $\iota$. An auxiliary rational
test prime in Lemma~\ref{lem:point-good} may be chosen
afresh.

Keep each $q^{1/2}$ positive in $\C$, transporting
it by the current $\iota^{-1}$ when needed. For each new
choice apply Proposition~\ref{prop:point-monomial} to those
matches. The representation in \eqref{eq:point-induced}
is constructed afresh and compared at good places for
that choice. The supporting difference on the group
side is unchanged and maps to $[A]$ again. Thus the
unique inverse image of every $A$ is unchanged.

Finally take any finite list of Weil arguments, including
the desired twists and duals, and form their Brauer
expressions simultaneously. The singletons in this
construction are now known to be the unique inverse
images under $\mathcal W_K$. As in the finite part of
the proof of Theorem~\ref{th:sim}, twist and dual
closure and the isometry give the two compatibilities.
Lemma~\ref{lem:weak-det} gives the central characters.
The isometry proof gives both Euler factors and the
normalization in Lemma~\ref{lem:common} gives the pair
epsilon factors. Lemma~\ref{lem:scalejp} and
\eqref{eq:scale} extend the identities to every
additive character. No local converse theorem is
needed for this construction or its independence of
coefficients.
\end{proof}

\section{Residual induction and local components}\label{sec:grp15}

\sectionopening{In this section, we treat residual induction, remove a common multiplicity and determine the local components at the exceptional places.}

\subsection{Residual induction and arbitrary local supports}
\label{sec:point-residual}

\sectionopening{In this subsection, we pass from the supercuspidal
case of Theorem~\ref{th:point-correspondence} to arbitrary local
supports, using the residual spectrum to identify the inducing
data.}

It remains to justify passing from a trace identity on an
induced representation to the individual constituents.
The product identity alone would leave an undetermined
value on a segment. We compute that value using the
residual globalization of Harris and Taylor
\cite[Lemma~VII.4, pp.~214--217]{HT99}. The additional
observation is to follow the trace of the \emph{smaller}
cuspidal representation through residual induction. This gives the value
for a segment directly. We give the construction, including
the weight choice and division comparison, to make precise
which hypotheses are needed.

Use $\nu$ also for the absolute value of the determinant.
For a unitary supercuspidal $\rho$ of $\GL_d(K)$ and $h\ge2$
write
\[
 s_j=(h-1)/2-j,\quad 0\le j<h,\qquad n=dh,\qquad
 Z_h(\rho)=J(\rho\nu^{s_0},\ldots,\rho\nu^{s_{h-1}}),
\]
where $J$ is the irreducible quotient in decreasing order.
Equivalently this is Zelevinsky's segment submodule for
the increasing order \cite[\S\S3.1--3.3, pp.~180--181]{Zel}.
We will need this representation itself at a finite place
of a discrete automorphic representation. At infinity the
following calculation takes the place of the computation
for a cuspidal transfer.

\begin{lemma}\label{lem:point-arch}
Let $P$ in $\GL_n(\C)$ have $d$ blocks of size $h$. Put
$r_i=(d+1-2i)/2$ and $\zeta_i(z)=(z/|z|)^{2hr_i}$, with
the usual complex modulus here. The normalized induction
\[
             J_{d,h}=\mathop{\times}_{i=1}^d
                              (\zeta_i\circ\det_{\GL_h})
\]
is irreducible. Its twisted Lefschetz number with trivial
coefficient is nonzero for the involutions of
Lemma~\ref{lem:div-arch}. This holds also after removing
the split central direction.
\end{lemma}
\begin{proof}
Irreducibility is the unitary induction assertion used in
Lemma~\ref{lem:swap}. The involution $\vartheta_0$ there
carries $P$ to its opposite and preserves the inducing
characters.

The induced representations are isomorphic
by order independence. Use $K_\infty=\mathrm U(n)$ and
$H=\mathrm U(h)^d$. On $H$ the inducing character is
\[
             \delta=\boxtimes_{i=1}^d\det^{\,h(d+1-2i)} .
\]
Evaluation at one in the compact model identifies the
degree-$j$ cochains with
$\operatorname{Hom}_H(\bigwedge^j\mathfrak p,\delta)$,
where $\mathfrak p=M_n(\C)$ under conjugation.
Write $\mathfrak n$ for the upper off-diagonal blocks and
$\mathfrak m$ for the block diagonal.

Evaluate weights on a diagonal constant within each block
and strictly decreasing between blocks. The greatest value
in the exterior algebra is attained precisely on
\[
 \bigwedge^{\mathrm{top}}\mathfrak n\otimes
                       \bigwedge^\bullet\mathfrak m .
\]
All positive root lines for this diagonal are required and
no negative ones are allowed. The first factor transforms
by $\delta$. Indeed a block $(i,k)$ with $i<k$ contributes
$\det_i^h\det_k^{-h}$. Thus the weight of $\delta$ on this
diagonal is the maximum. The $\delta$-isotypic space is the
first factor tensored with the $H$-invariants of the
second, and it is nonzero already with exterior degree
zero on $\mathfrak m$.

Every vector of that isotypic space is highest for
$K_\infty$. Raising operators within a block kill the
character, and the others would increase the maximum.
Consequently only the compact type with highest weight
given by $\delta$ contributes to the cochains. That
type occurs once in the compact model. Indeed restriction
to $H$ contains $\delta$ on its highest line, since all
entries of the weight within each block are equal, and
the corresponding torus weight has multiplicity one.
Apply compact induction reciprocity.

The intertwiner
for $\vartheta_0$ therefore acts on this type by a single
sign when normalized to square to one. Its action on the
exterior argument contributes $(-1)^j$, so the alternating
trace has absolute value the sum of the cochain dimensions.
Removal of the scalar direction just removes one invariant
line from $\mathfrak m$ and leaves the degree-zero choice
there. For another signature the additional compact matrix
cancels by equivariance exactly as in
Lemma~\ref{lem:div-arch}. This proves the claim.
\end{proof}

\begin{lemma}\label{lem:point-speh}
For $K,\rho,d,h$ as above, choose $F=TB$, $v,y$, and
$\ell\ne p$ as in the globalization of
Theorem~\ref{th:first-stop}. In particular $F_v=K$, $y$
lies over a different rational prime split in $B$, and
$F/T$ is unramified at finite places. There are
\begin{enumerate}
\item a unitary conjugate self-dual cuspidal representation
$C$ of rank $d$ over $F$, of algebraic infinitesimal
character, supercuspidal at $y$, with $C_v$ an unramified
twist of $\rho$,
\item a unitary character $\phi$ with $\phi^c=\phi^{-1}$
and $\phi_v$ unramified,

\item a conjugate self-dual member $\Sigma$ of the
discrete spectrum in rank $n$ with local components the
residual quotients of
\[
       \mathop{\times}_{j=0}^{h-1}
                   (C_w\otimes\phi_w)\nu_w^{s_j},
\]
in particular $\Sigma_v=Z_h(C_v\otimes\phi_v)$.
\end{enumerate}
For $\Sigma$ there are a continuous $\ell$-adic representation
$R_\Sigma$ and $a_\Sigma>0$ satisfying
\eqref{eq:first-good} at almost all absolute degree-one
places and \eqref{eq:first-test} at $v$, with $\Pi$ replaced
by $\Sigma$. Moreover $\phi|\cdot|_F^{s_j+t_d-t_n}$ is
algebraic for each $j$.
\end{lemma}

\begin{proof}
\proofstep{The lower cuspidal representation and the parity adjustment}
Set $\epsilon=1$ if $d$ and $h$ are both even and
$\epsilon=0$ otherwise. At every embedding above the
chosen embedding of $B$ take the compact highest weight
\[
                \mu_i=(h-1)r_i-\epsilon/2,\qquad
                     r_i=(d+1-2i)/2 .
\]
Its entries are integral because
$(h-1)(d-1)\equiv\epsilon\bmod 2$. They are decreasing
with gaps $h-1$ for $1\le i<d$. At a conjugate embedding
use $-w_0\mu$. The dual coefficient has highest weight
$(h-1)r_i+\epsilon/2$. Thus in the decreasing convention
of p.~215 of \cite{HT99} the required inequality reads
$x'_i-x'_{i+1}\ge h-1$ for $1\le i<d$. This corrects
the reversed inequality and index range on that page,
as follows also from dominance of the upper weight on
p.~216.

For $d>1$ prescribe $\rho$ at $v$ and a unitary
supercuspidal of Lemma~\ref{lem:first-cusp} at $y$,
using just one member of each pair. To see that these
prescriptions can be used with the indicated weight,
take the ordinary compact group and finite tests of
Lemma~\ref{lem:first-produce}, changing the infinite
test to the conjugate character of the compact module of
highest weights $\mu$. It has positive value at the
identity and trace one on this module and zero on every
other.

The same shrinking at the extra split place gives
trace $\vol(X)f(1)>0$. The operator still has finite
rank, since on the finite set of finite-level classes
only a single finite-dimensional compact type remains.
Thus some ordinary member has this type, hyperspecial
vectors at all nonsplit finite places and the two
desired split components up to unramified twists by
Lemma~\ref{lem:nonempty}. Apply the ascent of
Proposition~\ref{prop:definite-pair}, including the
even-rank calculation in its proof. This gives $C$ with
angular list $2(\mu_i+r_i)=2hr_i-\epsilon$ and zero
radial exponents. In rank one take $C=\kappa/\kappa^c$
with $\kappa$ of finite order, trivial at infinity
and at $v^c$ and inducing the required unit restriction
at $v$, by Lemma~\ref{lem:char}. This works since
$\epsilon=0$ when $d=1$.

Take $\phi=1$ for $\epsilon=0$. For $\epsilon=1$ use
the character-extension proof in
Proposition~\ref{prop:multiple} with angular exponent one
and restriction to the real-field idèles equal to the
quadratic character for $F/T$. This gives $\phi\phi^c=1$.
Extend $\phi_v^{-1}|_{\OO_K^\times}$ to $K^\times$ by
giving a uniformizer value one. By Lemma~\ref{lem:char} take
a finite-order Hecke character $\kappa$ trivial at infinity
with this component at $v$ and trivial component at $v^c$.
Replace $\phi$ by $\phi\kappa/\kappa^c$. This makes
$\phi_v$ unramified, preserves the restriction to $\A_T^\times$
and changes no infinite exponent. Consequently the
angular list of $C\otimes\phi$ is $2hr_i$. At the lower
rank the cohomological cuspidal representation to be used is $C$ itself.
Indeed
\begin{equation}\label{eq:point-parity}
 s_j+t_d-t_n=-\frac{(d-1)(h-1)}2-j ,
\end{equation}
so both infinite exponents
$s_j+t_d-t_n\pm\epsilon/2$ of the character in the
statement are integral, including when the angular
twist alone has half-integral exponents.

\proofstep{The residual quotient}
The discrete quotient theorem of M\oe glin and Waldspurger
\cite[pp.~605--606, \S I.11 and \S II.3]{MWres} applies to
$h$ copies of the unitary cuspidal representation $C\otimes\phi$ over the
number field $F$. Its local components are unitary and
generic by cuspidality, as required for their local
description of the quotient. The resulting discrete
representation $\Sigma$ has the stated components and
is conjugate self-dual. In fact conjugation gives the
construction for the dual cuspidal representation. This is also
the contragredient of the residual representation.

Indeed both the cuspidal representation and the residual representation
are unitary, so their contragredients are their complex
conjugates. Complex conjugation preserves quotients
and the real shifts in the induction. At $v,y,y^c$ the inducing component is a
unitary supercuspidal, so the quotient is $Z_h$ of
that component. At a spherical place the roots are
the union, over $j$, of the roots of $C_w$ multiplied
by $\phi_w(\varpi_w)q_w^{-s_j}$ when both factors are
spherical. Indeed the spherical vector survives in
the Langlands quotient. In the description of
\cite[\S I.11]{MWres} each line gives a determinant
character on $\GL_h$, and their irreducible product
is spherical.

At infinity the same description gives $J_{d,h}$
of Lemma~\ref{lem:point-arch}. For a single line the
quotient of the decreasing induction is the determinant
character, by dualizing the embedding of constants in
the increasing normalized induction and twisting.
The product over the lines is irreducible by unitary
induction. In particular the infinitesimal list, indexed
by $1\le i\le d$ and $0\le j<h$, is
\[
            hr_i+s_j=(n+1)/2-((i-1)h+j+1).
\]
The second list is its negative up to order. Thus the
coefficient upstairs is trivial. The dual of $J_{d,h}$
is again $J_{d,h}$ by reversal of the blocks.

\proofstep{Division transfer and selection of the trace}
Take the division algebra of Section~\ref{sec:div-sep}
at $y,y^c$, and transfer $\Sigma^\vee$ to its multiplicative
group $L$. Here we use the discrete version of division
transfer \cite[Thm.~V.1(1),(3),(4), pp.~198--200]{HT99}.
In part (3) the local image condition concerns the component
of the discrete representation denoted there by $\pi$.
At $x=y,y^c$ put $\beta_x=(C_x\otimes\phi_x)^\vee$.
In the notation of that theorem start its string at
$\beta_x\nu_x^{-(h-1)/2}$. Its exponents then run through
$-(h-1)/2,\ldots,(h-1)/2$, giving precisely the Langlands
quotient $Z_h(\beta_x)$ after ordering. For the image and
uniqueness we can use directly
\cite[criterion before (3.10), p.~20 and Thm.~5.1(a)--(c),
p.~27]{BadGlob}. The algebra has degree $dh$ and is
split at every infinite place. At either division place
the local index is $dh$ and the representation to be
transferred is $u(\beta_x,h)$ in that notation. With
$(l,k)=(1,h)$ the relevant integer is
\[
          s=\min\{r\ge1:dh\mid dr\}=h.
\]
Thus $s\mid k$ at both places. All other finite places
are split for the algebra, so there is no further image
condition. We give the comparison proving the required
case, including its multiplicities.

\proofstep{The character at a division place}
Write $N=dh$, $\beta=\beta_x$ and let $D_x$ be the local
division algebra. Denote by $\eta_x$ the ordinary
Jacquet--Langlands correspondent on $D_x^\times$ of
$\mathrm{St}_h(\beta)$. For matching regular elliptic
elements $g,g'$ we claim
\[
 \Theta_{Z_h(\beta)}(g)
   =(-1)^{h-1}\Theta_{\mathrm{St}_h(\beta)}(g)
   =(-1)^{N+h-2}\Theta_{\eta_x}(g').
\]
The second equality is the classical local theorem of
Deligne--Kazhdan--Vign\'eras and Rogawski
\cite[\S2.3, Thm.~2.2, pp.~7--8]{BadGlob}, with inner rank
one and division degree $N$. We derive this direction
below before using it in the global comparison.
For the first, put $t_i=i-(h+1)/2$ for $1\le i\le h$ and
$\Delta_{[a,b]}=\mathrm{St}_{b-a+1}(\beta)\nu_x^{(t_a+t_b)/2}$.
For consecutive interval decompositions $\mathcal P$ of
$[1,h]$ the following identity holds in the Grothendieck group:
\[
 [Z_h(\beta)]=\sum_{\mathcal P}(-1)^{h-|\mathcal P|}
       \left[\mathop{\times}_{I\in\mathcal P}\Delta_I\right].
\]
Take normalized Jacquet modules in blocks of size $d$.
Write $i$ for $\beta\nu_x^{t_i}$. Each term gives the shuffles
of the decreasing strings on its intervals, each with
multiplicity one, by \cite[\S1.6 and Prop.~9.5, pp.~172,198]{Zel}.
For a permutation $w$ of the letters, the possible internal
edges of the intervals are exactly the subsets of
\[
 D(w)=\{i:w^{-1}(i+1)<w^{-1}(i)\}.
\]
Thus its coefficient is $(1-1)^{|D(w)|}$, equal to one for
the increasing word and zero otherwise. The increasing word
is precisely the Jacquet module of the indicated quotient
\cite[\S3.1, pp.~180--181]{Zel}. All constituents occur in
the induction of the singletons, by exactness and reordering.
Their word sets are nonempty and pairwise disjoint by
\cite[Thm.~1.9, Prop.~2.1 and \S2.2, pp.~174,176]{Zel},
so this calculation proves the identity. On the elliptic
regular set every proper induction has zero character,
leaving the single interval. This also covers $h=1$.

\proofstep{Comparison on the discrete spectrum}
We first obtain the equality of discrete traces without
using the local character relation. Work modulo
the connected positive split center, restoring its unitary
character afterwards. Use equal tests at split places and
equal orbital integrals at $y,y^c$, with regular semisimple
support there and zero on unmatched classes. The split tests
there can be taken with elliptic support. These are the
ordinary comparison tests, before the twisted descent.
Take identical measures on the split factors, with
hyperspecial volume one at unramified places. On each
local field torus at a division place give its maximal
compact subgroup volume one and transport this measure
along the field identifications. This choice varies
locally constantly on each regular field type. Use the
induced quotient measures in the raw orbital integrals.
For any regular test on the division side one may take
a matching test on the split side. Indeed the orbital
integral descends to a locally constant function on the
regular characteristic polynomials with compact support
in the elliptic locus. Partition that support into finitely
many compact open pieces admitting local sections of the
conjugacy submersion. On each piece multiply the prescribed
value by a compactly supported function in the orbit
coordinates of integral one, normalizing by the locally
constant Jacobian. This gives the required test
\cite[\S4 and Prop.~7.7]{BadLocal}.

\proofstep{From truncation to the invariant distributions}
Here are the steps in passing from the two kernel
expansions to the identity used below. Apply the
construction over $\Q$ to $\operatorname{Res}_{F/\Q}\GL_N$.
Write $k_{\mathfrak o}^T$ and $k_\chi^T$ for the
modified kernels indexed by geometric classes and
cuspidal data respectively. For sufficiently regular
$T$ in the positive chamber the identity and estimates
of \cite[Prop.~5.3 and Thm.~7.1, pp.~938,942]{ArKernel}
and \cite[Thm.~2.1 and Lemma~2.2, pp.~98--99]{ArTrunc}
give, on the automorphic quotient of the norm-one group,
\[
 \sum_{\mathfrak o} k_{\mathfrak o}^T(x)
   =\sum_\chi k_\chi^T(x),\qquad
 \sum_{\mathfrak o}\|k_{\mathfrak o}^T\|_1
        +\sum_\chi\|k_\chi^T\|_1<\infty .
\]
The alternating sum over parabolics is taken inside
each kernel before estimating it. Integration gives
the equality of the two sums of $J_*^T(f)$.

By \cite[Prop.~2.3 and (2.5), pp.~16--18]{ArPoly}
each summand is polynomial in $T$ with a common
degree bound $r$. Choose $H$ inside the positive
chamber and $r+1$ distinct large $s_i>0$. Then
\[
 J_*(f)=\sum_{i=0}^r J_*^{T_0+s_i H}(f)
                    \prod_{j\ne i}\frac{-s_j}{s_i-s_j}.
\]
The finite linear combination preserves absolute
summability on both sides. This proves the equality
at $T_0$ without integrating the original diagonal
kernel there.

For either index, grouping the Levi data by their
ambient index, use \cite[(2.1)--(2.4), p.~507]{ArGlobal}:
\[
 I_*^G(f)=J_*^G(f)-
 \sum_{L\subsetneq G}\frac{|W_0^L|}{|W_0^G|}
        \widehat I_*^L(\phi_L(f)).
\]
Here $\phi_L$ is the weighted character transform and
the hat denotes evaluation on the transform using
character support. In the sum over indices, the
subtracted expressions on the two sides agree for
each $L$ by its invariant formula. This yields the
invariant equality at $G$. Ordinary constant term
vanishing alone would not remove these weighted
corrections.

\proofstep{Character support in the invariant formula}
We record the order of the arguments underlying the
two-place formula. The distributions $I_M^L$ in a proper
ambient Levi $L$ are already supported on characters by
induction on the dimension of the ambient group. Thus
the splitting formulas apply to those distributions by
\cite[Thm.~6.1 and Cor.~9.3, pp.~352--354, \S9]{ArInv}.
This is the induction hypothesis used for the geometric
and spectral expansions in \cite[Prop.~3.1, Thms.~3.3,
4.4 and Cor.~4.5, pp.~509--523]{ArGlobal}.

At the current rank fix a local test whose character
transform is zero. In the descent for $I_M^G$ one retains
the term with ambient group $G$ until its vanishing is
proved, as explained after \cite[Cor.~8.5, pp.~367--368]{ArInv}.
The second induction runs from larger Levi subgroups
down to $M$. Lemma~5.2 of \cite[pp.~524--526]{ArGlobal}
first gives spectral vanishing for a global product
containing this local test. It uses spectral splitting
and expansion in standard characters. Rational orbit
isolation in the geometric expansion then gives the
local assertion, Theorem~5.1 and Corollary~5.3 there.

For split general linear groups one can make the last
isolation explicit. Consider an $M$-elliptic,
$G$-regular semisimple element in a block Levi $M$.
Its block polynomials are distinct separable irreducible
polynomials. Work over a number field with the specified
completion and choose a second, finite place. Approximate
the block polynomials by monic rational polynomials over
this number field, simultaneously imposing separability,
irreducibility and pairwise disjoint roots at the second
place. This is possible by weak approximation and openness
of these conditions. For the complex completion all blocks
are of size one. Companion matrices represent the required
classes, so continuity on the regular set reduces the
assertion to the rational elements thus obtained.

In (5.3)--(5.5) of \cite[pp.~527--529]{ArGlobal} the
second test can be shrunk inside a fixed compact set
without enlarging the finite set of contributing classes.
Take it on the regular locus with the specified local
factor degrees. A Levi contributing there must contain
a conjugate of $M$, by grouping irreducible factors.
The induction on larger Levis leaves only conjugates
of $M$. Shrink further to exclude the finitely many
other characteristic polynomials. Equality of the
remaining polynomials at this one place implies equality
over the number field.

At the first place each of the irreducible factors
must belong to a single block. There are as many
factors as blocks, so each block contains just one.
Thus all surviving elements are conjugate by the
Levi and permutations of equal blocks. By the Weyl
equivariance used on p.~529 their invariant integrals
at the first place agree. Choose the other tests
nonnegative with positive orbital integrals at the
given element, taking compact averages at infinity.
Then (5.5) is this common value times a strictly
positive sum of torus volumes and orbital integrals.
The common value must vanish. This proves the
isolation without a local-to-global conjugacy
assumption for general reductive groups.

For clarity, at complex places the passage from regular
to singular orbital integrals on p.~524 there has the
following published justification. By \cite[(2.3),
p.~333]{ArInv} in the case $G_\sigma\subset M$, the
local expression near the semisimple part $\sigma$
is an ordinary orbital integral on $M$. For a product
of complex general linear groups, multiply its test
by a smooth cutoff in the coefficients of the block
characteristic polynomials, one near those of $\sigma$
and supported sufficiently close to them. Indeed the
nearby roots group into clusters about the eigenvalues
of $\sigma$ and the off-diagonal entries of each
Jordan block can be made arbitrarily small by diagonal
conjugation. Thus these classes have representatives
in the prescribed neighborhood in $\sigma M_\sigma$.

If the original expression vanishes on $G$-regular
semisimple classes, the cut-off test has zero orbital
integrals on all $M$-regular semisimple classes by
continuity, since disjointness of the block spectra
is dense there. By \cite[Cor.~3.3.2(a), p.~582]{BouOrb}
the regular orbital measures span a weakly dense
subspace of the invariant distributions. The test
therefore also has zero singular orbital integrals.
The cutoff is one on the target class. This argument
uses density of orbital measures directly, without
appealing to density of tempered characters.

\proofstep{The two cuspidal places}
We give the specialization of the invariant trace formula
used here. Put $G=\GL_N$ over $F$ in this calculation.
For every proper parabolic $P=MU$, each $v=y,y^c$ and
each $k\in G(F_v)$,
\[
 \int_{U(F_v)} f_v(k^{-1}mu k)\,du=0\qquad(m\in M(F_v)),
\]
since the characteristic polynomial factors according to
the blocks of $M$. In particular both tests are cuspidal
in the invariant sense of \cite[\S7, pp.~538--539]{ArGlobal}.

On the spectral side first fix the norm $t$ of the
imaginary part of the infinitesimal character, using
the representative of minimal norm modulo central
translations. In \cite[(4.6)--(4.7), pp.~522,529]{ArGlobal}
the outer series $\sum_t I_t(f)$ is absolutely convergent.
We simplify the fixed-$t$ expression before summing:
no joint absolute convergence of the several integrals
and series is required. One cuspidal place leaves the
discrete distribution by \cite[Thm.~7.1(a)]{ArGlobal}. For a proper
Levi the remaining intertwining traces are combinations
of characters of constituents of unitary inductions.
At the finite place $y$ each such induction from irreducible
unitary data is irreducible by Bernstein's theorem, as
used in \cite[p.~541]{ArGlobal}. Its trace is zero by
the preceding integral. Thus Corollary~7.3 there leaves
the trace on the full discrete spectrum, including the
residual spectrum.

On the geometric side the two cuspidal places remove
the proper Levi terms by Theorem~7.1(b) there.
Indeed split the set of places into two parts with
one cuspidal test in each. In the splitting formula for
$I_M$ on p.~539 the terms indexed by $L_1,L_2\supset M$
vanish by constant terms unless $L_1=L_2=G$.
For this pair the coefficient can be nonzero only if
\[
 \dim\mathfrak a_M^G
       =\dim\mathfrak a_M^{L_1}+\dim\mathfrak a_M^{L_2}
       =2\dim\mathfrak a_M^G ,
\]
so $M=G$. Here $\mathfrak a_M^G$ is
the real space of block coordinates modulo the diagonal.
For $\GL_N$ a rational element whose semisimple part has
more than one primary factor preserves the corresponding
direct sum decomposition. A primary polynomial of repeated
multiplicity is also excluded here by regular elliptic
support at $y$. Thus only regular elliptic terms remain
by \cite[Cor.~7.4 and Cor.~7.5, pp.~540--541]{ArGlobal}.
On the division side unfold the kernel trace on the
compact quotient modulo the positive split center.

\proofstep{The positive split center}
Write $H(g)=\log|\det g|_{\A_F}$, using the reduced norm
on the inner form, and $A$ for the common positive
scalar ray. Arthur's distribution uses restriction to
$\ker H$ \cite[pp.~504,506]{ArGlobal}. To recover the
operator of a product test $f$ on representations extended
trivially across $A$, take $b\in C_c^\infty(\R)$ with
$b(0)=1$ and use the full test
\[
 F_b(g)=b(H(g))\int_A f(ag)\,da .
\]
Indeed $G(\A_F)=A\times\ker H$ with product measure, and
$F_b|_{\ker H}$ gives exactly that operator. The integral
has compact support modulo $A$, so $F_b$ is compactly
supported. On the finite support only finitely many
determinant norms occur. Partition each exceptional finite
test according to these values. For each resulting product
the remaining scalar integration and cutoff affect only
the infinite test and preserve finiteness under the maximal
compact subgroup. This yields a finite sum of admissible
tests. The partition agrees on matching classes, and both
elliptic supports are preserved. Thus we may compare the
two restrictions term by term.

Only regular elliptic rational classes contribute. Their
common characteristic polynomial defines a field $M/F$
of degree $N$, still a field at each division place.
At those places it embeds by local matching
\cite[Ch.~2, \S\S3--5, pp.~26--28]{BadTrace}, so it
splits the algebra locally: left multiplication and
right field multiplication realize the scalar extension
as the full matrix algebra by dimension. At every other
place the algebra was already split. Global injectivity
\cite[Ex.~2.14(e), p.~139]{CFT} gives splitting over $M$.
The resulting simple module $M^N$ has rank one over
the division algebra by dimension, so the scalar action
embeds $M$ in the opposite algebra and hence in the algebra.
Uniqueness of the simple matrix module gives conjugacy
of any two embeddings. Conversely each contributing division class
has its split companion matrix. This is the embedding
argument of \cite[\S\S6--7.1, pp.~11--13]{BadLocal}.
The centralizer on either side is $\operatorname{Res}_{M/F}
\mathbf G_m$, so its global volume is identical. Equality
of the orbital integrals, also for every common scalar
translate, proves equality of the discrete traces.

One can alternatively use \cite[Ch.~2, pp.~76--79,
131--134, Thm.~B(ii) and (17.7)--(17.8), pp.~197--198]{AC}.
There the extension is trivial, the unprimed group is
the inner form and the primed group is split. The extension
degree in (17.8) is one, and the comparison fixes the norm
of the imaginary part of the infinitesimal character.
This route already uses tempered local transfer in (1.2)
of that chapter, so we use the preceding geometric
comparison for the local construction below.
There is no proper parabolic on the inner side. On the
split side a proper Levi term has equal blocks permuted
in a single cycle, since the permutation fixes only the
diagonal in the space of block coordinates. A nonzero trace
requires identical discrete factors around that cycle.
At $y$ their normalized induction is irreducible by U(0)
in the proof of Lemma~\ref{lem:swap}. Its self-intertwiner
is scalar, and its character vanishes on the elliptic
support. Thus every such term vanishes, as in
\cite[Lemma~5.2]{BadGlob}.

\proofstep{Separation at the finite and infinite places}
Fix a finite set $S$ containing infinity, the division pair
and the ramified places. Separate the spherical characters
outside $S$ as on pp.~30--31 of \cite{BadGlob}.
Indeed for fixed tests in $S$ the sums define finite
atomic measures on the closure of the
unitary eigenvalue tuples in
$\prod_f\{z:|z|\le\|f\|_1\}$, indexed by spherical tests
outside $S$. Their total variations are bounded by the
trace norms with the spherical unit outside $S$, since it
projects onto the spherical lines. The discrete operator
is trace class by \cite[Thm.~4.1, p.~20, term $M=G$]{FLM}.
On the compact inner quotient this also follows by factoring
a smooth convolution through sufficiently high Sobolev
order at fixed finite level.
Compare \cite[Ch.~2, \S11 and Ch.~3, Lemma~0.1,
pp.~48--54]{BadTrace}.
The coordinates are closed under conjugation and products
by adjoint and convolution, and contain the constant one.
Stone--Weierstrass therefore gives equality on each atom.

Within an atom we must still separate the entire infinite
representation. On the direct sum of the two atom spaces
let $T$ be the trace class test operator on the split
summand and the negative of the inner operator on the other.
Write $U$ for the common action of the infinite group,
extended trivially on the positive ray. Convolving the
infinite test on the left gives
$\tr(U(h)T)=0$ for every smooth compactly supported
maximal-compact-finite $h$. These functions are dense
in $L^1$ by compact group approximation on both sides.
Continuity of the trace coefficient therefore gives
$\tr(U(g)T)=0$ for every $g$.

By a singular value expansion write
$\tr(AT)=\langle A^{(\infty)}u,v\rangle$ for bounded $A$,
where the superscript denotes a countable diagonal sum
and the two vectors absorb the square roots of the singular
values. Thus $v$ is orthogonal to the closed span of the
orbit of $u$. The projection onto this span commutes with
$U^{(\infty)}$, hence has zero blocks between inequivalent
irreducibles by Schur's lemma. It therefore commutes with
each isotypic projection $P^{(\infty)}$. Consequently
$P^{(\infty)}u$ belongs to that span and $\tr(PT)=0$.
This proves the comparison separately at each infinite
isomorphism class.

Now all places outside the \emph{finite} places of $S$
are fixed. The central character is fixed as well:
the ratio of two such characters is supported on the
remaining finite places and is trivial on the dense
diagonal image of $F^\times$ there by weak approximation.
The inner spectrum is cuspidal since there
are no proper parabolics. Hence only finitely many inner
representations remain by \cite[Thm.~1.1, p.~1]{BadFinite}.
In particular we have not inferred this finiteness from
a bound on the infinitesimal character alone.

For the atom of any split discrete representation $R$
the only split member is $R$, with multiplicity one. Indeed
by \cite[pp.~605--606, \S I.11 and \S II.3]{MWres} its
members have the roots of \eqref{eq:lab-list} with $m=1$.
For length $r$ and unitary cuspidal base, the largest
$\log_{q_w}|\alpha|$ of these roots at a good place $w$
lies in $[(r-1)/2,r/2)$ by the unitary central character
and Lemma~\ref{lem:swap}(1) applied to the generic base.
Hence $r$ is determined. The roots with logarithm greater
than $(r-2)/2$, divided by $q_w^{(r-1)/2}$, recover exactly
the base roots. Now apply \cite[Thm.~4.4, p.~809]{JS}
to the cuspidal bases.

\proofstep{Construction of the local character}
We now recover the direction of classical Jacquet--Langlands
needed above by the method of Deligne--Kazhdan--Vign\'eras
\cite[\S\S7.1--7.3]{BadLocal}. At $x$ in the pair prescribe
a unitary discrete series $\Delta$ of $\GL_N(F_x)$ and
at the other place $x'$ prescribe the ordinary Steinberg
representation. A split cuspidal $R$ realizes these data
up to unitary unramified twists. Indeed repeat the proof
of Lemma~\ref{lem:lab-globalize} over $F$ with the two
generalized pseudo-coefficients at $x,x'$ in place of the
two tests at $v,u$ there. Take the
supercuspidal type and the shrinking level at two further
distinct places. No extension of $F$ is required. The
product at one is positive, the type kills every proper
induced term and the resulting cuspidal components are
generic. Hence both traces force the prescribed unramified
orbits. A global imaginary determinant power removes the
twist at $x$. In applying the comparison we restore
the same imaginary norm power on both sides, using the
reduced norm on the inner side. Write the resulting
twist at $x'$ as $\chi\circ\det$.

For this $R$ first separate the spherical and infinite
representations as above. By independence of the finitely
many remaining split characters we may then require agreement
at every split place in $S$. At $x'$ the elliptic character
is $(-1)^{N-1}\chi(\det g)$, by the interval identity
above for the trivial quotient of length $N$. The matching
division character is therefore, up to this sign,
$\chi\circ\operatorname{Nrd}$. Weyl integration has equal
discriminants and torus measures on matching classes.
By independence of characters at $x'$ we can retain just
this character. Thus on matching regular classes at $x$
\[
 (-1)^{N-1}\Theta_\Delta(g)
       =\sum_{\eta} m_\eta\Theta_\eta(g'),\qquad
                     m_\eta\in\mathbf Z_{\ge0}.
\]
Here the coefficients are inner multiplicities. The
distribution equality gives pointwise equality by local
constancy and the regular orbital tests constructed above.
Central characters agree by weak approximation, since
the global characters agree outside a finite set.

For the elliptic scalar product with this central character,
normalize each elliptic torus modulo the center to volume
one. The norm squared on the split side is
\[
 \sum_{T}\frac1{|W(T)|}
       \int_{T^{\rm reg}/Z}|D(t)|\,|\Theta_\Delta(t)|^2\,d\bar t=1
\]
by \cite[(6.5)--(6.7), Cor.~6.2 and Cor.~6.3,
pp.~114--118]{ArEll}. Here $T$ runs over elliptic tori
up to conjugacy, $W(T)$ is the rational Weyl group and
$|D(t)|$ is the absolute Weyl discriminant. In Arthur's
notation the split central torus is $Z$, the inducing
Levi is the whole group, and $\sigma=\Delta$. Thus
$R_\sigma=1$ and the determinant in (6.7) is taken on
the zero space. The measure on $T/Z$ is probability
measure \cite[pp.~75,81]{ArEll}.

\proofstep{The local inner product formula}
We explain how the diagonal identity used here enters
Arthur's local argument. The starting equality is
\cite[Thm.~12.2, (12.9)--(12.10), pp.~91--94]{ArLoc},
obtained by comparing the geometric and spectral
expansions of the truncated kernel in Propositions~6.1
and~11.3 there. We spell out how the constant term
is extracted in the nonarchimedean case.

The geometric and spectral approximations to the
truncated kernel differ by a function tending to zero
in a sufficiently regular cone, by \cite[Prop.~4.5,
Lemmas~10.1, 10.5 and~11.1]{ArLoc}. On a fixed chamber
the difference has the form (11.5) there,
\[
                  \sum_{\chi}\chi(T)P_\chi(T),
\]
with finitely many finite-order lattice characters.
Restrict to any coset of a common period sublattice.
Along $T=T_1+mH$ with $H$ a sufficiently regular
interior vector of that sublattice the expression is
polynomial in the integer $m$. Since it tends to zero,
the polynomial vanishes, including at $m=0$. Varying
$T_1$ shows that the polynomial on the coset vanishes
identically, since each coset is Zariski dense.
Fourier inversion on the finite quotient now gives
$P_\chi=0$ separately. Thus the trivial-frequency
polynomials have equal values at zero. In particular
one need not evaluate a truncation estimate at zero.

For the convergence in this comparison, consider a
compact part of a regular torus together with its
possible singular limit points. Write $D$ for the
Weyl discriminant. On a compact subset $C$ of the
torus there are constants $c,C_1>0$ such that
\[
 \operatorname{vol}\{t\in C: |D(t)|\le q^{-m}\}
                       \le C_1 q^{-cm}\qquad(m\ge0).
\]
Indeed over a finite splitting field $D$ is a product
of root factors. At a zero of $1-\alpha$ a scalar
coordinate of its differential is nonzero, since
the field has characteristic zero and $\alpha$ is
a nontrivial root. Use that coordinate as a local
analytic parameter. A finite covering, boundedness
of the other coordinates and the union bound over
the root factors give the estimate. Consequently
every power of $|\log |D||$ is locally integrable
and its tail beyond a positive multiple of the
truncation norm decays exponentially. This is the
logarithmic estimate used with bounded normalized
orbital integrals in \cite[Lemma~4.3, pp.~31--32]{ArLoc}.

On the spectral side it is the normalized families
and the analytic ratios in \cite[Cor.~10.4, (10.12),
pp.~76--78]{ArLoc} which enter the compact unitary
integrals. Corollary~11.2 extracts the constant
coefficient, and the common family (12.12) gives
the proper parabolic corrections in (12.13) and
(12.16). These cancel by the lower Levi identity
(12.11), leaving (12.9)--(12.10).

\proofstep{Invariant local distributions}
In \cite[Prop.~3.1, Cor.~3.2 and
Prop.~4.1, pp.~95--100]{ArEll} the discrete terms are
written using normalized intertwiners. Only the analytic
normalizations of p.~85 there are needed.
Theorem~4.2 and Corollary~4.3 there give the invariant
identity and its cuspidal specialization (4.15),
initially using support on characters in proper Levi
subgroups. Theorem~5.1 and Corollary~5.3 on pp.~106--109
then establish support at the current rank by localization
on regular classes. This local induction precedes the
orthogonality assertion.

More explicitly take a polynomial $\theta$ on the
unitary unramified orbit of $\Delta$, extended by zero
off this discrete orbit. Trace Paley--Wiener provides
a cuspidal test whose transform at $\tau$ is
$|d(\tau)|\theta(\tau^\vee)$ as in
\cite[pp.~93--94,112--113]{ArEll}. Here $d(\tau)$
is Arthur's determinant on the quotient of split
Lie algebras. We give a direct verification of the
wave packet identity on the elliptic regular set.
Write $f$ for this test, $\mathcal O$ for the unitary
orbit of $\Delta$ and $\Phi(\sigma,t)=|D(t)|^{1/2}
\Theta_\sigma(t)$. For every $f'$ supported on the
elliptic regular set all its proper constant terms
vanish. Thus (4.15) of \cite[p.~105]{ArEll}, with
the substitution $\sigma=\tau^\vee$, gives
\[
 \int_{\Gamma_{\rm ell}} I_G(t,f')I_G(t,f)\,dt
       =\int_{\mathcal O}\theta(\sigma)
                    \tr\sigma(f')\,d\sigma .
\]
Here the measure on classes includes the reciprocal
Weyl orders and $I_G$ is the orbital integral times
$|D|^{1/2}$. Apply Weyl integration to $\tr\sigma(f')$.
The support is compact in the regular set and the
twisting orbit is compact, so the two integrals can
be interchanged. The right side becomes
\[
 \int_{\Gamma_{\rm ell}} I_G(t,f')
        \left(\int_{\mathcal O}\theta(\sigma)
                   \Phi(\sigma,t)\,d\sigma\right)dt .
\]
The orbital tests constructed above vary arbitrarily
on small regular neighborhoods. Local constancy
therefore identifies $I_G(t,f)$ with the inner integral.
Now apply (4.15) again with $f'=\bar f$. Unitarity
gives $\tr \sigma^\vee(\bar f)=\overline{\tr\sigma(f)}$.
This yields (6.4) for this packet directly from the
cuspidal identity, without needing the full character
expansion at the current rank.

Use $v_x\circ\det$ as the height, so the height lattice
is $\mathbf Z$ and the central lattice is $N\mathbf Z$.
If $e$ is the number of unitary unramified self-twists
of $\Delta$, then $e\mid N$ by the central character.
The stabilizer in the unramified circle consists of the
$e$-th roots of unity. Its annihilator is $e\mathbf Z$,
and the character vanishes at regular elements of height
outside this lattice, by self-twisting. On the dual of
$e\mathbf Z$ take the trigonometric polynomial whose
Fourier coefficients are
\[
 \widehat\theta(m)=\mathbf 1_{\{0,e,\ldots,N-e\}}(m).
\]
In (6.6) of \cite[pp.~115--116]{ArEll} the weight is
$\sum_{k\in\mathbf Z}|\widehat\theta(m+Nk)|^2=1$ on
$e\mathbf Z$. Put $b=[e\mathbf Z:N\mathbf Z]=N/e$.
In the measures of \cite[pp.~79--81,115--116]{ArEll}
the full unramified circle has mass $N$ and its quotient
by the self-twists has mass $b$. Thus relative to
probability Fourier coefficients the wave packet has
a factor $b$, and its squared integral a factor $b^2$.
Writing $J$ for the weighted integral (6.6), the two
sides of (6.4) give
\[
 b^2 J=b\sum_{m\in e\mathbf Z}|\widehat\theta(m)|^2 .
\]
Since the character vanishes off the indicated lattice,
$J$ equals the full squared norm. Dividing by $b^2$ gives
\[
 [e\mathbf Z:N\mathbf Z]^{-1}
       \sum_{m\in e\mathbf Z}|\widehat\theta(m)|^2
         =\frac{e}{N}\frac{N}{e}=1.
\]
In particular there is no additional self-twist factor.

On the division side take probability measure modulo
the center. The elliptic tori on both sides correspond
to degree $N$ fields, with the same automorphism groups
and the same root values after splitting. Weyl integration
therefore identifies the displayed norm with the integral
of $|\sum_\eta m_\eta\Theta_\eta|^2$ on $D_x^\times/Z$.
The integrand descends since all central characters are
the same and unitary. To see orthogonality, average
$A\mapsto\eta(g)A\eta'(g)^{-1}$ on
$\operatorname{Hom}(V_{\eta'},V_\eta)$ over this compact
quotient. The spaces are finite dimensional by smoothness
and compactness modulo center. The average projects onto
the intertwiners and has trace $\mathbf 1_{\eta=\eta'}$
by Schur's lemma. Taking the trace inside the integral
gives the character pairing, hence
$\sum_\eta m_\eta^2=1$. Exactly one term occurs with
coefficient one. This proves the local assertion with
its sign for $\Delta=\mathrm{St}_h(\beta)$, including
$h=1$. We have used neither the converse direction of
the bijection nor any identification of Weil parameters.

\proofstep{Application to the residual quotient}
Take $R=\Sigma^\vee$.
By Weyl integration the two local character signs multiply
to $(-1)^{2(N+h-2)}=1$. Thus for the inner tests $f'_x$
the comparison becomes
\[
 \sum_{\rho'}m(\rho')\prod_{x\in S}\tr\rho'_x(f'_x)
 =\prod_{x\in S\setminus\{y,y^c\}}\tr\Sigma_x^\vee(f'_x)
   \prod_{x=y,y^c}\tr\eta_x(f'_x).
\]
The sum is over the inner discrete representations with
the prescribed spherical and infinite components.
The regular tests suffice at the division places since
every regular class there matches and characters are
determined on the regular set. Linear independence on the
finite product gives precisely one representation $C_D$,
of multiplicity one, with the displayed local factors.
Any other inner representation agreeing almost everywhere
can be included by enlarging $S$ and isolating its infinite
component. The same comparison forces a split member, necessarily
$\Sigma^\vee$ by the preceding argument, hence the same
inner representation. Here the central characters agree
by weak approximation on the finitely many omitted places.

Consequently $C_D$ is stable under $\vartheta$ by testing
off the division pair. This argument also applies to a
cuspidal source supercuspidal at the pair by taking $h=1$.

Here is the rest of the descent in detail to indicate
the scope of the trace argument. In the proof of
Proposition~\ref{prop:div-string} use this $C_D$ and
$V=1$. The twisted component at infinity has nonzero
Lefschetz trace by Lemma~\ref{lem:point-arch}. For the
product of infinite places the removal of the single
positive split direction deletes one scalar line from
the sum of the block diagonals, still leaving the
degree-zero exterior choice there. At a finite
exceptional place the intertwiner tests in that proof
need only irreducibility, admissibility and stability.

The division group is anisotropic modulo center, so
the same comparison of discrete traces by
\cite[Thm.~A.3.1(b), pp.~126--127]{CL} applies. The
nonzero coefficient on the twisted side is isolated by
the spherical character since $C_D$ is unique with
multiplicity one. On the ordinary side
Lemma~\ref{lem:div-parity} gives the common sign, which
allows the split tests to be varied exactly as in
Proposition~\ref{prop:div-string}. This gives existence
and exact matching at every split place. No genericity
of $\Sigma$ is used.

The restriction of $\omega_{C_D}$ to the scalar torus of
$B$ has trivial infinite type, since $\sum_i r_i=0$.
Repeat the proof of Corollary~\ref{cor:div-sep} with
$A=0$, $\xi=1$. Choose $\psi$ by Lemma~\ref{lem:sim-char}
for this central character, unramified at the place of $B$
below $v$. Its order is finite. In the restriction to the
unitary group and the return to similitudes, use the
matching and separation just proved for $C_D$ in place of
the cuspidal case of Proposition~\ref{prop:div-string}.
In particular
the scalar character is $\psi^c$ and the chosen
similitude component is $\psi_{v|_B}$. The descended
finite part $\pi_f$ is cohomological with this
coefficient, and equality away from the split
rational prime implies equality at the prime as well.

For the actual sum of its multiplicity spaces use
$R_\Sigma=(\bigoplus_i W_\xi^i(\pi_f)\otimes
 r_\ell(\psi)|_{G_F})^{\rm ss}$ and
$a_\Sigma=|a(\pi_f)|$. The parity and dimension
argument of Lemma~\ref{lem:first-global} gives
$\dim R_\Sigma=na_\Sigma>0$. Indeed the finite
part occurs in cohomology by Matsushima, and
Lemma~\ref{lem:div-dimension} applies to every such
finite part for this group and coefficient.
Equation~\eqref{eq:orb-selected} gives
\eqref{eq:first-test} at $v$ because the component
used there is $\Sigma_v^\vee$ and transpose-inverse
returns $\Sigma_v$. At almost all absolute degree-one
places it gives \eqref{eq:first-good} by the spherical
unit. This calculation is independent of the cuspidal
hypothesis in \cite[Thm.~10.5]{Sch}.
\end{proof}

\begin{proposition}[The cohomological trace for discrete series and
generalized Speh representations]\label{prop:sch-geometric-input}
Let $K/\Q_p$ be finite, $n>1$, and $\pi$ an essentially
square-integrable representation of $\GL_n(K)$ or a generalized
Speh representation $Z_h(\rho)$ as above. There exists a
nonnegative rational combination $V_\pi$ of smooth irreducible
Weil representations of total dimension $n$ such that
\[
 \tr\pi(f_{\tau,b})=\tr V_\pi(\tau)\,\tr\pi(b)
 \qquad
 \bigl(\tau\in\Phi_K^j I_K,\ j\ge1,\ 
       b\in C_c^\infty(\GL_n(\OO_K))\bigr).
\]
Here $\Phi_K$ is a geometric Frobenius lift. The same $V_\pi$
works for every $j,\tau,b$.
\end{proposition}

\begin{proof}
This is the input of \cite[Lemma~3.2(ii), p.~10 and
Remark~10.4, p.~26]{Sch}. We construct the finite part
and isolate its trace before using any preliminary assignment
of Weil representations. In particular we will use only the
automorphic construction in Lemma~\ref{lem:point-speh},
not the identification of its local Weil character.

\proofstep{Choice of places}
Use the field construction at the beginning of the proof of
Theorem~\ref{th:first-stop}. Thus $F=TB$, $T$ is totally
real of even degree, $B$ is imaginary quadratic split at $p$,
$F/T$ is unramified at finite places and $F_v=K$.
Fix $\ell\ne p$ and $\iota:\overline{\Q}_\ell\simeq\C$.
Choose $y,z$ over distinct rational primes different from
$p$ and the coefficient prime $\ell$, completely split in
the normal closure of $F$, by \cite[Thm.~8.31]{Milne}.
We take the division pair at $y,y^c$. In particular all
factors above $p$ are split matrix algebras. Use the
orientation $u=v|_B$ and the trivial algebraic coefficient.

\proofstep{Essentially square-integrable representations}
Choose a unitary discrete series $\delta$ in the unramified
twist orbit of $\pi$. Repeat the proof of
Lemma~\ref{lem:first-produce} with $S$ consisting of the places
of $T$ below $y,z$. At these places take the truncated
coefficients of the supercuspidals of Lemma~\ref{lem:first-cusp}.
At the additional split place below $v$, outside $S$,
use the generalized pseudo-coefficient $h_v$ for $\delta$
constructed in the proof of Lemma~\ref{lem:lab-globalize}
from \cite[Thm.~3.6 and Prop.~3.24]{Choiy}. Only that
local construction is needed. It gives $h_v(1)>0$. The
extension from tempered representations to unitary generic
ones uses the standard-module calculation there. Indeed
the standard module for a generic representation is already
irreducible \cite[(2.4.4), p.~29]{Wed}. Thus the trace on
unitary generic irreducibles is the indicator of the
unramified orbit of $\delta$. On the twisted group use
$h_v\otimes e_J$ in exchange coordinates, choosing $J$
sufficiently small. The ordinary transfer is the convolution
$h_v*e_J=h_v$.

The two cuspidal places required by
\cite[Props.~1.10.4(B) and 1.10.5(i), pp.~17--18]{HL}
are still $y,z$. Shrink the level at a fourth split place.
As in Lemma~\ref{lem:first-produce}, the compact trace is
$\operatorname{vol}(X)f(1)>0$ since the new factor has
positive value at one. A stable cuspidal member $\Pi$ of
the twisted trace therefore contributes, of trivial
infinitesimal type and supercuspidal at $y,z$. Its component
at $v$ is unitary by the Hilbert space realization and
generic by \cite[Cor.~4.1.2, p.~33]{CogFields}.
The local factor of the
twisted trace is, up to a nonzero scalar,
\[
 \tr\bigl((\Pi_v(h_v)\otimes\Pi_v(e_J))\operatorname{swap}\bigr)
       =\tr\Pi_v(h_v)\ne0 .
\]
Hence $\Pi_v\simeq\pi\otimes\chi$ for some unramified $\chi$.
Apply Corollary~\ref{cor:div-sep} to $\Pi^\vee$ as in
Lemma~\ref{lem:first-global}. This gives a cohomological
finite part $\lambda_f$ with
$\lambda_v\simeq(\pi\otimes\chi)^\vee$ and unramified
similitude character $\psi_u$.

\proofstep{Generalized Speh representations}
Here use $\Sigma$ of Lemma~\ref{lem:point-speh} with the given
unitary $\rho$. Its component at $v$ is
$Z_h(C_v\otimes\phi_v)\simeq\pi\otimes\chi$ with $\chi$
unramified. The transfer of $\Sigma^\vee$ in that proof gives
the same two assertions about $\lambda_v$ and $\psi_u$.
The representation at the division places is a residual
quotient. Its transfer uses the discrete image criterion,
and the nonzero twisted trace at infinity uses
Lemma~\ref{lem:point-arch}. Neither step requires genericity
of $\Sigma_v$. The separation proved there for this finite
part is essential, since agreement outside $p$ alone does
not formally determine the local trace.

\proofstep{Selection at every positive degree}
Write $W^i=W^i_1(\lambda_f)$ for the cohomology multiplicities,
$W=\bigoplus_iW^i$ and $a=a(\lambda_f)$. By
Lemma~\ref{lem:div-dimension},
\[
              [W_1(\lambda_f)]=\operatorname{sgn}(a)[W],
              \qquad \dim W=n|a|>0 ,
\]
where the left side denotes the alternating class.
Put $s=j[\kappa_K:\mathbf F_p]$ with $\kappa_K$ the residue
field. We use the full identity of \cite[Cor.~9.4, p.~25]{Sch}.
The selected formula \eqref{eq:first-test} by itself would
only give degree one and the specified projectors. Here $p$
splits in $B$, the algebra splits at $v$, and $\ell\ne p$.
The setup in \cite[pp.~20,22--23]{Sch} allows ramification
of $K/\Q_p$. In the fixed point calculation the second
projection is finite \'etale, as in
Section~\ref{sec:first-orbital}. Base change the untwisted
correspondence to $\mathbf F_{p^s}$ and apply
\cite[Thm.~2.3.2(a)--(c), p.~20]{Varsh} with exponent one.
The ramification bound is one and $p^s=|\kappa_K|^j>1$.
The action of $\tau$ supplies the map from the Frobenius
pullback of the nearby-cycle complex to the complex itself.
This works for each $\tau$ of the indicated degree without
extracting a $j$-th root in the Weil group. At $p$ the required
matching is \cite[Lemma~7.5, p.~18]{Sch}, including the
finite-level test. A spherical identity alone would not
give this assertion.

\proofstep{The local comparison at relative degree $j$}
We derive the form of the corollary used here from the
weighted triple formula \cite[Thm.~9.3, p.~25]{Sch}.
Write $f=[\kappa_K:\mathbf F_p]$, $E=K L_s$, where
$L_s/\Q_p$ is unramified of degree $s=fj$, and let
$\theta$ be arithmetic Frobenius of $E/K$. The maximal
unramified subfield of $K$ has degree $f$, whence
\[
 K\otimes_{\Q_p} L_s=E^f,\qquad [E:K]=j.
\]
The same decomposition holds integrally by unramified
base change. Transport coordinates so that
$\sigma(g)_i=g_{i-1}$ for $i>0$ and
$\sigma(g)_0=\theta(g_{f-1})$. Successive twisted
conjugation takes $(B_i)$ to
\[
 (P,1,\ldots,1),\qquad P=B_0\theta(B_{f-1}\cdots B_1)
\]
with empty product one. The stabilizer is diagonal with
group $J_P(K)=\{u\in\GL_n(E):P\theta(u)=uP\}$.
The product norm has each coordinate
$Q=P\theta(P)\cdots\theta^{j-1}(P)$.
Since $\theta(Q)=P^{-1}QP$, its invariant factors are
defined over $K$. Hence $Q$ is conjugate over $E$ to
$\gamma\in\GL_n(K)$, unique up to rational conjugacy.
There is just one twisted class over this norm by
\cite[Ch.~1, Lemma~1.1, pp.~3--4]{AC}.

Set $C_E=\GL_n(\OO_E)$. By \cite[Prop.~7.2 and
Cor.~7.4, pp.~17--18]{Sch} the positive coordinates
on the support are units. In the orbital integral
$g_i^{-1}g_{i-1}\in C_E$ thus forces $g_i=g_0c_i$,
$c_i\in C_E$. Integral changes of basis identify the
deformation problems equivariantly for the level action,
even for noncentral $b$. Removing the $c_i$ therefore
leaves the distinguished integral
\[
 \int_{J_P(K)\backslash\GL_n(E)}
   \varphi_{\tau,b}\bigl({}^t(g_0^{-1}P\theta(g_0))^{-1}\bigr)
       \,d\dot g_0 .
\]
Indeed $J_P(K)$ acts only on $g_0$ in these variables,
and each compact integration has mass one. Transpose-inverse
commutes with $\theta$ and preserves compact volume.

For semisimple $\gamma$ write $I_\gamma=Z_{\GL_n}(\gamma)$.
With compatible inner form measures on the centralizers,
\cite[Ch.~1, Prop.~3.1 and Lemma~3.6, pp.~20,26--27]{AC}
give
\[
 O_\gamma(f_{\tau,b}^\vee)
 =(-1)^{\operatorname{rk}_K I_\gamma-\operatorname{rk}_K J_P}
      \operatorname{TO}_{P,\theta}(\varphi_{\tau,b}^\vee),
\]
and zero off norms. Here $I_\gamma$ is a product of
restrictions of scalars of general linear groups, hence
the displayed sign is $e(J_P)$. The isomorphism of
centralizers in Proposition~\ref{prop:first-orbits}
is special to degree one on this factor. For example,
for $j=2$ and $P=\left(\begin{smallmatrix}0&\varpi_K\\1&0
\end{smallmatrix}\right)$ the norm is scalar, whereas
the commuting algebra consists of matrices
$\left(\begin{smallmatrix}a&\varpi_K\theta(c)\\c&\theta(a)
\end{smallmatrix}\right)$ with $a,c\in E$. Every nonzero
such matrix is invertible since the valuations of the two
nonzero determinant terms have opposite parity.

For the torus embedding in Section~\ref{sec:first-orbital}
only the commutative separable algebra $A=\prod_i K_i$
generated over $K$ by the chosen torus is needed.
In the distinguished coordinate $P\theta$ commutes
with $A$. Thus the multiplicities of the geometric
idempotents are invariant under $\mathrm{Gal}(\bar K/E)$
and a lift of $\theta$, hence constant, say $m_i$, on
the embeddings of each $K_i$. Realize $A$ on
$\bigoplus_i K_i^{m_i}$ over $K$. Its dimension is $n$,
and after extension to $E$ the two actions are conjugate
by the linear intertwining argument of
Section~\ref{sec:first-orbital}. Use the dual action
on the opposite half. This avoids embedding the entire
twisted centralizer algebra into $M_n(K)$.

\proofstep{Passage to the ordinary trace}
On the other factors Lemma~\ref{lem:orb-lang} applies
with absolute degree $s$, as does the scalar norm calculation
in Proposition~\ref{prop:first-orbits}. On the support,
$E/L_s$ is totally ramified and
$v_{L_s}(N_{E/L_s}\det P)=-1$. The other matrix valuations
are zero and the multiplier has valuation $-1$ before
taking the norm and $-s$ afterwards. These are precisely
the values for condition (c) in
Section~\ref{sec:first-orbital}. The lattice inclusions
there still hold since only one coordinate has an inverse
uniformizer among its elementary divisors. The reduced
norm divisibility argument there uses the absolute
degree $s$ throughout.

Thus the signed twisted sum at $p$ is the ordinary stable
orbital integral, including at singular semisimple norms.
In the passage from (5.1) to (5.2) of
\cite[pp.~661--663]{KotSimple} the factor $e(\delta)$
is exactly the sign just computed. The volume calculation,
infinite orbital integral and spectral expansion leading
to \eqref{eq:orb-convert} are unchanged. They give the
ordinary spectral sum with coefficients $a(\pi_f)$ and
local test $f_{\tau,b}^\vee\otimes b'\otimes e_s$,
where $e_s=e_{p^{-s}\Z_p^\times}$. Its alternating
cohomological trace is $n$ times that sum by
Lemma~\ref{lem:div-dimension}. This proves the required
comparison from the weighted sum, without using the
local correspondence.

\proofstep{Isolation of the finite part}

Write $\lambda'_p$ for the representation on the remaining
matrix factors, with product maximal order $\OO'$. Choose
$m\ge1$ so that $J'=1+p^m\OO'$ satisfies
$d'=\dim(\lambda'_p)^{J'}>0$ and set $b'=e_{J'}/d'$.
The corresponding operator has trace one. For an empty
product take $b'=1$. For each $\tau,b$ take a common level
at $p$ fixing nonzero vectors of $\lambda_p$ and making
both tests below bi-invariant. At a sufficiently small away
level with $\lambda_f^p$-invariants, only finitely many
cohomological finite parts occur. The matrix algebra argument
preceding \eqref{eq:orb-selected} gives an away test $f^p$
of trace one on $\lambda_f^p$ and zero on every other
inequivalent away module in this finite set. In both branches
of the proof, separation at $p$ now leaves just $\lambda_f$.
We may use complex $f^p$ by linear extension from rational
double coset tests. Likewise decompose $b$ into a finite
linear combination of rational tests, choosing matching
functions linearly.

With $e=e_{\Z_p^\times}$ and $e_s=e_{p^{-s}\Z_p^\times}$
the identity is
\[
 \begin{aligned}
 n\,\tr(\tau\times b^\vee\times b'\times e\times f^p\mid[H_1])
 &=\tr(f_{\tau,b}^\vee\times b'\times e_s\times f^p\mid[H_1]).
 \end{aligned}
\]
On the left the similitude factor has trace one, and on
the right it has trace $\psi_u(p^{-s})$. The signed
multiplicity on the right is $na$, so cancellation of $n$
gives
\[
 \tr(\tau\mid[W_1(\lambda_f)])\tr\lambda_v(b^\vee)
   =a\psi_u(p^{-s})\,\tr\lambda_v(f_{\tau,b}^\vee).
\]
This is the calculation of \cite[Cor.~10.1, p.~26]{Sch}.
Transpose-inverse changes $\lambda_v$ to $\pi\otimes\chi$
by \cite[(2.1.22)(3)]{Wed}. The restriction of $\tau$ to
$B_u=\Q_p$ has geometric degree $s$. Since $\psi_u$ is
unramified, the corresponding Weil character has value
$\psi_u(p)^s$. Thus
\[
 \frac{\tr(\tau\mid[W_1(\lambda_f)])}{a\,\psi_u(p^{-s})}
 =\frac{\tr(\tau\mid W)}{|a|}\,\psi_u(p)^s .
\]
With $R=W\otimes r_\ell(\psi)|_{G_F}$ we obtain
\[
 \tr(\pi\otimes\chi)(f_{\tau,b})
       = |a|^{-1}\tr R(\tau)\,\tr(\pi\otimes\chi)(b).
\]
There is no division by $\tr\pi(b)$.

Take the smooth Weil semisimplification $R_{\rm W}^{\rm ss}$
at $v$ by Proposition~\ref{prop:monodromy}. The filtration
by kernels of powers of monodromy shows that this operation
preserves traces. The norm of the support of the twisted
test has determinant valuation $j$, since the original
determinant has valuation one over the unramified extension
of degree $j$. Cutting $f_{\tau,b}$ to this valuation
therefore preserves all matching orbital integrals and
hence all representation traces \cite[pp.~2--3,9]{Sch}.
The twist scales the left side by $\chi(\varpi_K)^j$ and
leaves the trace of $b$ unchanged. We may take
\[
 V_\pi=\frac{1}{|a|}\,[\iota R_{\rm W}^{\rm ss}]
                      \otimes(\chi^{-1}\circ a_K).
\]
This gives the required dimension and nonnegative rational
multiplicities with a single cohomology space for all tests.

For clarity, in the notation $\lambda_v=\pi^\vee\otimes\eta$
of \cite[proof of Cor.~10.3, p.~27]{Sch}, one has
$\eta=\chi^{-1}$. The transpose-inverse acts on the two
Hecke tests. The preceding calculation therefore uses $W$
with the similitude character and the twist $\eta\circ a_K$.
We have derived this convention directly from Corollary~9.4,
independently of the dual and inverse characters in the
display on p.~27 of that version.
\end{proof}

The proposition replaces the uses of
\cite[Cor.~10.1 and Thm.~10.2]{Sch} in verifying the local
condition. It permits the choice of the global field and the
auxiliary places. It does not prescribe the finite part on an
arbitrary fixed global datum. The rank-one trace is the
Lubin--Tate calculation of \cite[\S11 and Thm.~12.1(i)]{Sch}.
The remaining induction and integrality arguments in
\cite[Lemma~3.2, Thm.~6.4 and Cor.~11.5]{Sch} are separate.
In particular this argument does not invoke the bijectivity
theorem of that paper.

\begin{theorem}\label{th:point-all}
Let $\pi$ be any irreducible smooth representation of
$\GL_n(K)$ with supercuspidal support $P$. For every
$m\ge1$ and $\tau\in\Phi I_K$,
\begin{equation}\label{eq:point-all}
 \tr\pi(f_{\tau,e_{C_m(n)}})=
       q^{t_n}D_m(\pi)\tr\mathcal W_K(P)(\tau).
\end{equation}
Consequently, in Theorem~\ref{th:first-lines} at every
$v\nmid\ell$, with $K=F_v$,
\begin{equation}\label{eq:point-lgc}
   \iota R_{\rm W}^{\rm ss}\ \simeq\
       \left(\bigoplus_{\rho\in D_v(\Pi)}
           \mathcal W_K(\rho)\otimes\nu^{-t_n}\right)^{\oplus a}.
\end{equation}
There is no restriction here on the supercuspidal support
at $v$. The representation on the right is defined by
Theorem~\ref{th:point-correspondence}. The assertion is
about the semisimple Weil action. It does not determine
the nilpotent operator.
\end{theorem}

\begin{proof}
For a supercuspidal of rank greater than one,
\eqref{eq:point-all} holds at every level by the
globalization in Proposition~\ref{prop:point-W}. Indeed
\eqref{eq:first-test} applies before division by the
fixed dimension. The unramified twist multiplies both
sides by the same nonzero scalar. The character case
is \eqref{eq:point-lt}.

Take the data of Lemma~\ref{lem:point-speh}. For $d>1$
let $R_C,a_C$ be the data of Lemma~\ref{lem:first-global}
for $C$, using $v,y$ there. For $d=1$ use $r_\ell(C)$
and $a_C=1$. Put
\[
               \lambda_j=\phi|\cdot|_F^{s_j+t_d-t_n}.
\]
By \eqref{eq:point-parity} these are algebraic Hecke
characters. For every $g\in G_F$ we have the trace equality
\begin{equation}\label{eq:point-speh}
 \frac{\tr R_\Sigma(g)}{a_\Sigma}
      =\frac{\tr R_C(g)}{a_C}
                       \sum_{j=0}^{h-1}r_\ell(\lambda_j)(g).
\end{equation}
To prove it, use good geometric Frobenius elements of
absolute degree one.

At such a place $w$ the unramified
component of $\Sigma$ gives the multiple of
$\sum_{\alpha\in s_w(C)}\alpha$ by
\[
 q_w^{t_n}\phi_w(\varpi_w)\sum_j q_w^{-s_j}
      =q_w^{t_d}\sum_j\lambda_{j,w}(\varpi_w)
\]
in the normalized trace. Here $s_w(C)$ is the multiset
of spherical roots. This proves the equality there by
\eqref{eq:first-good}. Conclude by the density argument
of Lemma~\ref{lem:first-follow}. In particular, the
comparison uses the smaller cohomological cuspidal representation before
any possibly nonalgebraic angular twist.

At $v$ put $\rho'=C_v\otimes\phi_v$. The local action
of $r_\ell(\lambda_j)$ is $\lambda_{j,v}\circ a_K$
under $\iota$. Apply \eqref{eq:point-global} to $C_v$
in rank $d>1$, or reciprocity if $d=1$. On multiplying
\eqref{eq:point-speh} by $\nu^{t_n}(g)$ for $g\in W_K$
we obtain
\[
 \nu^{t_n}(g)\frac{\iota\tr R_\Sigma(g)}{a_\Sigma}
     =\sum_{j=0}^{h-1}
                \tr\mathcal W_K(\rho'\nu^{s_j})(g).
\]
Indeed $\nu^{t_n-t_d}$ cancels exactly the extra exponent
in $\lambda_j$, and $\phi_v$ is unramified. Evaluate at
$g=\tau$ and use \eqref{eq:first-test} for $\Sigma$.
This gives \eqref{eq:point-all} for $Z_h(\rho')$.
Every segment submodule of length $h$ is an unramified
twist of such a representation for a suitable $\rho$.

To see this, center its string at the midpoint and remove
a real norm twist from the center to make it unitary, as
in Theorem~\ref{th:first-stop}. The construction changes
this unitary center only by an unramified twist. The
determinant valuation of the test is one. Thus the formula
holds on every segment submodule.

For a product of segment submodules,
\eqref{eq:point-product} and the fixed dimension formula
give precisely \eqref{eq:point-all} with the sum of the
supports. This uses no division by fixed dimensions.
At each fixed support the classes of these products are
an integral basis by \cite[proof of Cor.~7.5, p.~193]{Zel}.
On this group both sides of \eqref{eq:point-all} are
additive, since the trace of the support on the right
is now a fixed scalar. This proves the identity for
every irreducible subquotient.

Finally fix $g\in W_K$ with $d_K(g)=-j<0$. As in the
proof of Proposition~\ref{prop:point-W} pass to the
split situation and then to the unramified tower to
$K_j$, preserving an auxiliary supercuspidal place.
The actual lifted component has support $B_*D_v(\Pi)$
by strong lifting. Apply \eqref{eq:point-all} to that
component at any level of nonzero fixed dimension.
Compare with \eqref{eq:first-test} there, using
Lemma~\ref{lem:first-follow}. As $q_{K_j}=q^j$, this gives
\[
 \nu^{t_n}(g)\frac{\iota\tr R(g)}a
   =\tr\mathcal W_{K_j}(B_*D_v(\Pi))(g)
   =\tr\mathcal W_K(D_v(\Pi))(g),
\]
where the last equality is \eqref{eq:point-res}.
The recurrence argument of Proposition~\ref{prop:point-W}
proves \eqref{eq:point-lgc}.
\end{proof}

\subsection{Removing a common multiplicity by a Hodge--Tate projection}
\label{sec:point-divide}

\sectionopening{In this subsection, we isolate one Hodge--Tate weight
to remove the common multiplicity in the Galois representation of
Theorem~\ref{th:point-all}.}

The division by a positive integer in the global construction
can also be carried out before restriction to any finite place.
We first prove the linear algebra required. The algebraic
monodromy group can be disconnected. One extreme weight
cuts out a corner on which every product has only one
eigenvalue.

\begin{lemma}\label{lem:point-divide}
Let $\Gamma$ be a group, $V$ a semisimple representation over
$\overline{\Q}_\ell$ of dimension $an$ with $a,n>0$ and matrix
action $R$. Suppose
\begin{enumerate}
\item each $R(g)$ has characteristic polynomial an $a$-th power,
\item for a homomorphism $G_D\to\Gamma$ from the Galois group
of a finite extension $D$ of $\Q_\ell$, the action on $V$ is
continuous, defined over a finite coefficient field, and
for some finite extension $D'/D$ containing that field
the semilinear action $v\mapsto R(g)g(v)$ of $G_{D'}$
in this coefficient basis over $\mathbf C_\ell$ is
\[
                  \bigoplus_{i=1}^n\mathbf C_\ell(b_i)^a
\]
with distinct integers $b_i$.
\end{enumerate}
Then $V\simeq V_0^{\oplus a}$ for a semisimple representation
$V_0$ of dimension $n$, unique up to isomorphism.
\end{lemma}

\begin{proof}
We can work over $\mathbf C_\ell$ for the algebraic group
action, since the irreducible factors and multiplicities of
a semisimple representation over an algebraically closed
field are unchanged on extending scalars. This follows by
extending the product of matrix algebras in the proof of
Lemma~\ref{lem:matrix-separation}. Throughout the local argument
use $G_{D'}$, acting by the indicated matrices and the
action on scalars. In particular this group fixes all
matrix entries of the original representation.
Its distinct twist lines are pairwise nonisomorphic by
\cite[Thm.~2.2.7, p.~15]{BrCon}.

Here and below several
copies of a single twist form one weight space. Every
semilinear invariant subspace is the sum of its intersections
with the weight spaces. Indeed the lines are simple modules
for the ring generated by scalars and semilinear operators,
and a submodule of their finite direct sum is semisimple.
A simple submodule has nonzero projections only to isomorphic
summands. This also proves the same assertion for a quotient
or tensor power, grouping equal weights there.

Let $P$ be projection onto the space $E$ for the largest
$b_i$. For every $k\ge1$ we claim
\begin{equation}\label{eq:point-power}
 P^{\otimes k}\in
 \operatorname{span}_{\mathbf C_\ell}
          \{R(g)^{\otimes k}:g\in\Gamma\}.
\end{equation}
Indeed it suffices to take the local group in the span.
Regard the matrices of the tensor power as lists of columns
in the original coefficient basis. The span for the local
group is stable under columnwise semilinear action. On each
generating matrix the scalar action fixes its entries, and
left multiplication just acts on the group argument by left
translation. Project the identity matrix in this span onto
the weight $k\max b_i$ column by column. By extremality this
is $P^{\otimes k}$, proving the claim.

The property of being an $a$-th power characteristic
polynomial is given by homogeneous polynomial identities
in the matrix entries. Indeed in
$\det(1-XT)=1+\sum c_i(T)X^i$ solve successively through
degree $n$ for the coefficients of the root with constant
term one. At step $i$ the new coefficient is the difference
of $c_i$ and a polynomial in preceding coefficients, divided
by $a$, so is homogeneous of degree $i$. Impose equality
in degrees $n+1,\ldots,an$. Every homogeneous polynomial
of degree $k$ on matrices is a linear functional on their
$k$-fold tensor powers. Applying \eqref{eq:point-power}
at each occurrence of $P$ in a word shows that these
identities still hold for every product of the $R(g)$
and $P$.

Apply Lemma~\ref{lem:point-corner} over
$\mathbf C_\ell$. Some irreducible representation
occurs precisely $a$ times. This is a multiplicity
over $\overline{\Q}_\ell$ by the matrix algebra
description at the start of this proof.
Remove its full isotypic summand over $\overline{\Q}_\ell$.
The characteristic polynomial condition persists by
division. After enlarging the local coefficient field to
define the individual copies, their intertwiners
and the complement, the weight multiplicities left are
multiples of $a$ between zero
and $a$, by the semilinear decomposition in the first
paragraph. Here a further finite local extension does not
merge distinct twists, by the same theorem of Tate and Sen.
Induct on dimension. The simple multiplicities divided by
$a$ give the asserted uniqueness.
\end{proof}

\begin{proposition}\label{prop:point-attach}
Let $F=TB$, with $T$ totally real of even degree and $B$
imaginary quadratic, and let $\Pi$ be a conjugate self-dual
cuspidal representation of rank $n>1$ with algebraic infinitesimal character.
Suppose $\Pi_y$ is supercuspidal over a rational prime
split in $B$. Use the weights of Section~\ref{sec:div-sep}
for $C=\Pi^\vee$, in particular the integer
$A=\sum_{\tau,i}a_{\tau,i}$. Suppose $A$ is even. Then
for every $\ell,\iota$ there is a continuous semisimple
representation of $G_F$ satisfying \eqref{eq:first-good}
with $a=1$.
\end{proposition}

\begin{proof}
\proofstep{Weight zero on the positive center}
In Section~\ref{sec:div-sep} take the division pair at
$y,y^c$. For the similitude character, denoted by $\nu_G$
here to distinguish it from local norm powers, replace the
three data $\xi,\pi,\psi$ in Corollary~\ref{cor:div-sep}
by
\[
 \xi_0=\nu_G^{-A/2}\otimes\xi,\qquad
 \pi_0=\pi\otimes|\nu_G|_\A^{A/2},\qquad
 \psi_0=\psi|\cdot|_B^{A/2}.
\]
The restriction of $\xi_0$ to a scalar $z\in B_\infty^\times$
is $z^{-A}(z\bar z)^{A/2}$. In particular it is trivial on
the positive real center. The twist of $\pi$ cancels the
coefficient twist there and on the whole real group,
since the multiplier is positive.

The finite-component
description \eqref{eq:div-split} now uses $\psi_0$ and
the same matrix factors. Twisting back proves the same
separation statement for these data. The infinity type
$(\bar z/z)^{A/2}$ of $\psi_0$ is algebraic, and $\psi_0$
is unitary. Indeed its modulus is trivial at infinity
and hence factors through the compact norm-one idèle
class group.

Let $W=\bigoplus_j W_{\xi_0}^j(\pi_{0,f})$. By
\eqref{eq:orb-selected} at good degree-one primes and the
argument of Lemma~\ref{lem:first-global} we obtain
\[
        R=(W\otimes r_\ell(\psi_0)|_{G_F})^{\rm ss},
       \qquad \dim R=an,\quad a>0,
\]
satisfying \eqref{eq:first-good}. Here only almost all
good primes are needed. We may use a spare split prime
away from $\ell$ and the given pair in the construction.
Theorem~\ref{th:first-lines} therefore gives $a$ copies
of the required roots at all spherical places away from
$\ell$. In particular the characteristic polynomial of
$R(g)$ is an $a$-th power for every $g\in G_F$, by
Chebotarev and the closed coefficient identities in
Lemma~\ref{lem:point-divide}. This property is unchanged
on removing the scalar character and holds for $W^{\rm ss}$.

\proofstep{The multiplicities of the weights}
We detail the changes to the proof of
Theorem~\ref{th:ht-marked} needed here. No good reduction
at $\ell$ will be required. First, $W$ occurs in degree
$n-1$. Indeed the coefficient has weight zero on the
positive center and the character has absolute value
one. At a good prime used in Lemma~\ref{lem:ht-crys}
the degree-$j$ eigenvalues have absolute value $q^{j/2}$
by \cite[p.~661]{KotSimple}. On the other hand every
good eigenvalue has absolute value strictly between
$q^{(n-2)/2}$ and $q^{n/2}$ by generic unitarity, as
in that lemma. Only its degree argument is being used.

For the highest weights in
Lemmas~\ref{lem:ht-packet} and~\ref{lem:ht-coherent}
take the weights of $\xi_0^\vee$, namely
$\lambda_\tau=a_\tau-\rho$ on the matrix factors
and $-A/2$ on $\nu_G$. The coefficient on cohomology
is the dual of this module throughout. At all compact
factors the automorphic type is the dual of the
coefficient, so that the Hom spaces in that proof
still match. On the noncompact unitary factor use
the prescribed central character, which is now
possibly nontrivial on its compact center.

To verify
the passage from the special unitary calculation,
restrict the integral weight $\lambda_\tau$ to the
diagonal determinant-one torus. Its compact types
and chamber inequalities are those used there,
since evaluation on roots and all differences of
weights are unchanged by the scalar part. On the
central circle use exponent $\sum_i\lambda_{\tau,i}$.
These actions agree on the intersection, the scalar
$n$-th roots of unity. Indeed the minimal compact
weight in each chamber differs from a permutation
of $\lambda_\tau$ by roots, hence gives exactly
this character there.

This gives the extensions
and fixes them uniquely. Conversely every candidate
has that same central character in the trace calculation
with the prescribed coefficient. Thus the exclusion
of noncompact Levi factors by concentration in degree
$n-1$ applies unchanged, as does the signed
pseudo-coefficient comparison for the fixed finite
part. All $n$ discrete series occur with multiplicity
$a$, since the total dimension of $W$ is $an$.

The coherent calculation uses the full weights just
specified. In particular the irreducible Levi module
with weight $w(\lambda+\rho)-\rho$ has the same central
character as $\xi_0^\vee$. It is trivial on the
positive split center. Thus the finite Hecke correction
of \cite[(1.7), p.~9]{SuCoh} acts trivially, and the
weight inequalities and the exterior monomial in
Lemma~\ref{lem:ht-coherent} are unchanged. The
Hodge--Tate comparison \eqref{eq:ht-bgg} is the one
for the canonical variety in characteristic zero
\cite[Thms.~6.2.3 and 6.2.9, pp.~54--56]{LLZ}.
It applies at a neat level fixing vectors in $\pi_{0,f}$,
which may be arbitrarily small at $\ell$.

Choose the
local embedding at the distinguished place as in the
proof of Theorem~\ref{th:ht-marked}, passing to a finite
extension of the local reflex field over which the
coefficient, bundles and Hecke projector are defined.
More explicitly, choose a finite field of coefficients
$L/\Q_\ell$ defining also $W$ and $\pi_{0,f}^K$, and
a finite extension $k$ of the local reflex field inside
$\mathbf C_\ell$ containing the chosen image of $L$ and
the fields of definition just specified. Use the summand
for multiplication $L\otimes_{\Q_\ell} k\to k$.

On $W_L\otimes_L\mathbf C_\ell$ the action of $g\in G_k$
is $z\otimes c\mapsto R_W(g)z\otimes g(c)$. Thus the
calculation is for one embedding of the coefficients.
The finite Hecke projector gives at least
$a\dim\pi_{0,f}^K$ dimensions on each of the $n$
coherent terms, and the total dimension is
$an\dim\pi_{0,f}^K$. As in that proof, after dividing
by the fixed dimension the Hodge--Tate weights of
$W$ are consequently
\[
                 a_{\tau,i}+t_n-A/2,\qquad 1\le i\le n,
                        \quad\text{each repeated }a\text{ times}.
\]
Indeed the exceptional entry of the cocharacter is
$-1$ and its similitude exponent is $-1$.

Including
$-A/2$ in the highest weight therefore subtracts
$A/2$ from the previous formula for the negative
pairing. As a check on the sign, the similitude character
alone gives $\Q_\ell(1)$ by the Weil pairing in
Lemma~\ref{lem:weighted-coeff}, and the same formula
in degree zero gives weight $-1$. The $n$ numbers are
distinct integers. The argument uses the comparison on $W$ itself,
before any assertion that a multiplicity can be
removed. It uses neither the already divided
representation in \eqref{eq:ht-good} nor its
crystallinity.

The same twist multiplicities hold for $W^{\rm ss}$.
In fact a finite filtration realizing global
semisimplification yields a filtration after local
restriction and extension of scalars. Pass to a
finite local extension containing the coefficients
of its subspaces. The semilinear representation after
scalar extension is a sum of twist lines, so passing
to this associated graded preserves its multiplicities
as in Lemma~\ref{lem:point-divide}. Apply that lemma
to $W^{\rm ss}$, using the negatives of the displayed
weights for the twist exponents. Tensor one of the $a$
identical copies by $r_\ell(\psi_0)|_{G_F}$. This gives
the desired representation.
\end{proof}

\subsection{A representation over the original CM field}
\label{sec:point-patch}

\sectionopening{In this subsection, we descend the representations in
Proposition~\ref{prop:point-attach} to the original CM field and
compare the descents at the common good places.}

The following descent is related to the patching lemma of
Sorensen \cite[Lemma~1, pp.~1--2]{SorPatch}. Here we use
biquadratic fields and give the argument. One finite induced
representation controls all subsequent restrictions.

\begin{theorem}\label{th:point-patch}
Let $F$ be any CM field. Let $\Pi$ be a conjugate self-dual
cuspidal representation of $\GL_n(\A_F)$ of algebraic
infinitesimal character with a supercuspidal component at a
finite place $y$. Fix $\ell$ and
$\iota:\overline{\Q}_\ell\simeq\C$. There is a unique
continuous semisimple representation $R_\Pi$ of $G_F$
up to isomorphism of dimension $n$ satisfying
\eqref{eq:first-good} with $a=1$. For every $v\nmid\ell$,
writing $K=F_v$, it satisfies
\begin{equation}\label{eq:point-patched}
 \iota\big((R_\Pi|_{G_K})_{\rm W}^{\rm ss}\big)
 \simeq \bigoplus_{\rho\in D_v(\Pi)}
                     \mathcal W_K(\rho)\otimes\nu^{-t_n}.
\end{equation}
In particular it is unramified at every spherical $v\nmid\ell$,
with the spherical roots multiplied by $q_v^{t_n}$.

If one
supercuspidal place is away from $\ell$, $R_\Pi$ is
irreducible.
\end{theorem}
\begin{proof}
Rank one is the character construction of
Proposition~\ref{prop:multiple}, with the prescribed
local restriction at all places away from $\ell$.
For higher rank we use the following family of extensions
$E/F$. Choose an imaginary quadratic field $B$ and
a real quadratic field $B'$ over $\Q$ and put $E=FBB'$.
We can require the following simultaneously.
\begin{enumerate}
\item $E/F$ is biquadratic and linearly disjoint from
any one given finite Galois extension of $F$.

\item The rational prime below $y$ and any prescribed
finite set of rational primes split in both $B,B'$.
\end{enumerate}
Indeed choose a negative rational number locally a square
at the prescribed primes and with valuation one at a new
odd prime unramified in the given extension. Its square
root gives $B$. Make the same choice with a positive
rational number at another new prime unramified in the
enlarged extension to obtain $B'$. This is weak
approximation using open square classes and the fact
that odd valuation stays odd in an unramified extension.

Lift $\Pi$ successively through $FB$ and $E$.
At each step the lift stays cuspidal since $y$ splits
completely, and the component there is unchanged by
strong lifting. The complex types are copied and
conjugate self-duality is preserved, as in
Lemma~\ref{lem:first-follow}. The field $E$ is CM with
$E=E^+B$ and $[E^+:\Q]$ even. The sum $A$ in
Proposition~\ref{prop:point-attach} for this lifted cuspidal representation
is even, since each embedding of $FB$ above the chosen
embedding of $B$ gives two identical lists over $E$.
Thus there is a continuous semisimple representation
$R_E$ of $H_E=G_E$ of dimension $n$ as in that proposition.

For two choices $E,L$ we have
\begin{equation}\label{eq:point-intersection}
          R_E|_{G_{EL}}\simeq R_L|_{G_{EL}} .
\end{equation}
Indeed at almost every absolute degree-one place of $EL$
both completions and that of $F$ agree. The good traces
are therefore the same by the prime power rule for lifting.
The degree-one density argument of
Lemma~\ref{lem:first-follow} applies over $EL$.
Restrictions to the open normal subgroup are semisimple
by the translate argument in Proposition~\ref{prop:cyc}.
This proves \eqref{eq:point-intersection}.

Fix one $E_0$ and put
$U=\Ind_{H_{E_0}}^{G_F}R_{E_0}$. This finite induction
is semisimple. On $H_{E_0}$ it is a sum of conjugates
and one can average a splitting of any invariant subspace
over the finite quotient. There is a finite Galois
extension $M/F$ containing $E_0$ such that whenever
$L/F$ is Galois and disjoint from $M$,
\begin{equation}\label{eq:point-span}
 \operatorname{span} U(G_L)=\operatorname{span} U(G_F).
\end{equation}
To prove this, choose a basis of the right hand side
consisting of matrices of group elements.

By continuity
and a nonzero minor the matrices remain independent
when the elements vary in sufficiently small open
neighborhoods. Take $M$ large enough that their cosets
modulo $G_M$ lie in those neighborhoods. Since $G_L$
surjects onto $\Gal(M/F)$ it meets every chosen coset.
This proves the assertion.

For any chosen $E$ disjoint from $M$, restriction of $U$
to $H_E$ is induction from $G_{EE_0}$ of the restriction
of $R_{E_0}$. Indeed $G_F=H_{E_0}H_E$, so restricting
the functions in finite induction to $H_E$ gives this
isomorphism. By \eqref{eq:point-intersection} this
induction contains $R_E$. Explicitly, for an intertwining
isomorphism $b$ of the restrictions, send a vector $z$
to the function $h\mapsto b(R_E(h)z)$ for $h\in H_E$.
This is injective by evaluation at one. By
\eqref{eq:point-span} its image is a $G_F$-submodule.
It therefore gives a continuous semisimple extension
$V_E$ of $R_E$, inside $U$.

Fix one such $E_1$ and put $R_\Pi=V_{E_1}$. For any
further $E$ disjoint from $ME_1$, the compositum
$EE_1$ is disjoint from $M$ by multiplication of
degrees. An intertwiner between $V_E$ and $V_{E_1}$
on $G_{EE_1}$ is already a $G_F$-intertwiner by
\eqref{eq:point-span} on the common ambient space.
Thus $R_\Pi|_{H_E}\simeq R_E$ for all these $E$.

For each spherical $v\nmid\ell$ choose such an $E$
also splitting the rational prime under $v$ completely
in $B,B'$. At the chosen completion the component is
unchanged. Theorem~\ref{th:first-lines} applied over $E$
shows that $R_\Pi$ has the required roots and is unramified
there, by the unlinked argument of
Lemma~\ref{lem:point-good}. This separate choice for each
$v$ gives \eqref{eq:first-good} on the original field,
without any uniformity assumption on exceptional sets for
the $R_E$. Uniqueness follows from degree-one density
and semisimplicity. Apply Theorem~\ref{th:point-all}
on $F$ to get \eqref{eq:point-patched}. If $\Pi_v$ is
supercuspidal at $v\nmid\ell$, this last semisimple
Weil action is irreducible. A proper nonzero global
summand would give a decomposition on restriction
and semisimplification, a contradiction.
\end{proof}

\subsection{Local components at the exceptional places}
\label{sec:first-shape}

\sectionopening{In this subsection, we compare the Frobenius weights
at exceptional places. Proposition~\ref{prop:first-temp} gives the
temperedness used in the study of weak products.}

We give two further consequences of the preceding calculation.
They concern the actual local representations in the weak tensor
question. They use the same geometric theorems as
Corollary~\ref{cor:first-all} and the integrality of weights
used in Lemma~\ref{lem:half-weights}.

\begin{proposition}\label{prop:first-temp}
Let $F$ be a CM field and $\Pi$ a unitary conjugate self-dual
cuspidal representation of $\GL_n(\A_F)$ with the infinitesimal
character of an algebraic representation. Assume that at some
finite place $y$ the representation $\Pi_y$ is supercuspidal.
Then $\Pi_v$ is tempered at every finite place $v$.
\end{proposition}

\begin{proof}
Rank one is immediate. For $n>1$ the places $y,y^c$ already
have unitary supercuspidal components. Fix any other $v$. We
explain the argument in arbitrary rank, including even ranks.

Choose an imaginary quadratic $B$ disjoint from $F$ in which
the rational primes below $v,y$ split, by choosing a negative
number in the local square classes at those primes with odd
valuation at another odd prime unramified in $F$. Set $F_1=FB$.
It is CM since complex conjugation acts simultaneously on both
factors, with totally real fixed field, of degree $[F:\Q]$
over $\Q$. Both $v$ and $y$ split completely in $F_1/F$.
The cyclic lift remains cuspidal by the unchanged component at
$y$ and retains conjugate self-duality and the infinite types.
Now the selected places are split over the real subfield and
lie over rational primes split in $B$.

Take the local prime chain of Lemma~\ref{lem:stop} given by
Corollary~\ref{cor:first-all} for the support at $v$.
Realize it from $F_1$ as in Theorem~\ref{th:first-stop},
splitting the places over $y$ completely throughout. The
version of the prescription argument in the proof of
Theorem~\ref{th:first-powers} uses only split prescriptions
and works for ramified local characters as well. In particular
we need no assumption on finite ramification over the real
subfield. At each step preserve cuspidality at a place over
$y$, the infinitesimal character at infinity, conjugate
self-duality and unitarity as in Lemma~\ref{lem:first-follow}.

At the selected top place the support consists of unramified
lines. Choose $\ell$ different from the residue characteristic at
$v$. Theorem~\ref{th:first-powers} identifies their values,
multiplied by $q^{(n-1)/2}$ for the top residue size $q$, with
the Frobenius roots on the cohomology space up to common
multiplicity. By the weight argument of
Lemma~\ref{lem:half-weights} each has absolute value a
half-integral power of $q$. That part of the argument uses
only smooth proper cohomology, the algebraic coefficient and
the extra algebraic character, valid also for even $n$ by
the even real degree in \cite[Lemma~8.1]{Sch}.

In detail,
the algebra ramifies over one finite place of
the top real subfield $T$. For even $n$ this
count is congruent to $1+\frac n2[T:\Q]$
modulo two since $[T:\Q]$ is even, as required in
\cite[\S2, pp.~9--10]{TY}. The construction of
Lemma~\ref{lem:weighted-coeff} has no condition
on the weights of $\xi$ beyond algebraicity.

At every prime step the replacing support entries of a
unitary supercuspidal are unitary by the tempered lifting and
splitting rule \cite[Ch.~1, Thm.~6.2 and Lemma~6.10,
pp.~51 and 62]{AC}. Thus by Lemma~\ref{lem:B} every entry
of the original support has the same real exponent as any
of its descendants, since the norm pullback of the absolute
value is the new absolute value. Each original exponent is
therefore half-integral. A segment center differs from each
of its entries by a half-integer. Its real exponent is
strictly between $-1/2$ and $1/2$ by generic unitarity,
and hence zero. This proves temperedness.
\end{proof}

\section{Monodromy and full compatibility}\label{sec:grp16}

\sectionopening{In this section, we recover monodromy from purity and prove full local-global compatibility.}

\subsection{Recovering monodromy from purity}
\label{sec:point-purity}

\sectionopening{In this subsection, we show how purity recovers the
nilpotent operator from the semisimple Weil representation. We use
this in Theorem~\ref{th:point-full}.}

We now give the additional argument needed to recover $N$ in
Theorem~\ref{th:point-patch}. We follow Taylor and Yoshida
\cite[\S\S1,3--4]{TY}. Two substitutions are important here.
Proposition~\ref{prop:point-attach} provides the
cohomological multiplicity. The strict bounds of generic
unitarity suffice for the weight comparison even before
temperedness has been established. We calculate directly with the reduction map on
ordinary Steinberg inductions, using the trace theorem of
Harris and Taylor before the construction of the local
correspondence.

Fix $\iota$ and apply it to coefficients. For a local Galois
representation at residue characteristic different from $\ell$,
write $\WD^{\rm F\text{-}ss}$ for Proposition~\ref{prop:monodromy}
followed by Frobenius semisimplification as in
Section~\ref{sec:wd}. Both operations respect a filtration by
subrepresentations and induce on its graded pieces the operations
for those pieces. Indeed the logarithm on a common sufficiently
small inertia subgroup determines $N$ on each piece. Removing
the exponential then gives the smooth action. The semisimple
and unipotent parts of Frobenius act on the pieces by their own
Jordan decompositions, by uniqueness.

Restriction to a finite
extension gives the restricted parameter. To see this use the
same tame homomorphism on the smaller inertia subgroup, where
it is still nonzero. If the new lift is $\Phi^f\tau$, $\tau\in I$, one conjugates
the restricted smooth action by $\exp(t(\tau)N/(q^f-1))$
as in Proposition~\ref{prop:monodromy}. The unipotent part removed at
a lift of residue degree $f$ is the $f$-th power of the original
one, since it centralizes inertia and the remaining Weil action
is semisimple on every element.

For an integer $b$ let $V_j$ be the sum of Frobenius eigenspaces
of absolute value $q^{(b+j)/2}$ in a Frobenius-semisimple
parameter. We call it \emph{pure of weight $b$} for this embedding
if $V=\bigoplus_{j\in\Z}V_j$ and
\begin{equation}\label{eq:point-pure}
                  N^j:V_j\xrightarrow{\ \sim\ } V_{-j}
                           \qquad(j\ge1).
\end{equation}
Here $N$ lowers $j$ by two. Each $V_j$ is a Weil submodule.
Indeed we may define it by a fixed positive power of Frobenius
centralizing inertia, raising the prescribed modulus to the
same power.

For $\Phi'=\sigma\Phi^f$, $\sigma\in I$, a further
common power gives $r(\Phi')^a=r(\Phi)^{fa}$, by first taking
a centralizing power and then killing the remaining finite
inertia element. Thus the spaces do not change on restriction
since the new residue size is $q^f$. This proves both ascent
and descent of purity. Direct sums are pure of weight $b$ exactly
when each summand is.

\begin{lemma}\label{lem:point-pure}
For fixed $b$ the underlying semisimple Weil action determines
a pure parameter up to isomorphism. If $U$ is a subparameter of
a pure parameter $V$ of weight $b$, and
\[
           |\det(\Phi\mid U)|=q^{b\dim U/2},
\]
then $U$ and $V/U$ are pure of weight $b$.
\end{lemma}
\begin{proof}
These are the parts of \cite[Lemma~1.4, pp.~6--7]{TY}
we need. For $j\ge0$ put $P_j=\ker(N^{j+1}|_{V_j})$.
Then $V_j=P_j\oplus N V_{j+2}$.

Indeed $N^{j+1}$ maps
the second subspace isomorphically to $V_{-j-2}$ by
\eqref{eq:point-pure}. The Weil class of $P_j$ is
therefore $[V_j]-[V_{j+2}\otimes\nu]$. Successive substitution
gives the nonnegative degrees of the strings
$P_j,NP_j,\ldots,N^jP_j$, and \eqref{eq:point-pure}
gives the negative ones. Each string with its maps is determined
by $P_j$, since $N^k$ identifies $P_j\otimes\nu^k$ with
its image for $0\le k\le j$. Complete reducibility proves
uniqueness.

For $U_j=U\cap V_j$ we have $U=\bigoplus_j U_j$ and
$\dim U_j\le\dim U_{-j}$ for $j>0$ by injectivity.
The determinant condition says
$\sum_{j>0} j(\dim U_j-\dim U_{-j})=0$. All the inequalities
are equalities. The isomorphisms restrict to isomorphisms
and hence induce isomorphisms on the quotient.
\end{proof}

\begin{lemma}\label{lem:point-determinant}
Let $W$ be the actual Galois multiplicity space in the proof of
Proposition~\ref{prop:point-attach}, before semisimplification.
If its local parameter at $w\nmid\ell$ is pure of weight $n-1$,
so is that of its \emph{global} semisimplification at $w$.
\end{lemma}
\begin{proof}
We give the determinant argument of \cite[pp.~8--9]{TY}
with the coefficients explicit. Let $Z$ be any global simple
subquotient, $d=\dim Z$, and $\delta=\det Z$.

We show that
for every $w\nmid\ell$,
\begin{equation}\label{eq:point-det-weight}
          |\iota\delta(\Phi_w)|=q_w^{(n-1)d/2}.
\end{equation}
Work over a finite extension $L/\Q_\ell$ defining the
cohomology summands and subquotients. This is possible by
choosing bases over $\overline{\Q}_\ell$ in a finite level
realization over a finite field of coefficients. Each change
of basis uses finitely many algebraic elements. The action
on the resulting subquotients is continuous.

At \emph{every} place over $\ell$ the underlying $\Q_\ell$-space
of $Z$ is Hodge--Tate. Indeed $W$ occurs in the cohomology
at a sufficiently small level with $\pi_{0,f}^K\ne0$. By
Lemma~\ref{lem:weighted-coeff} this cohomology is a subquotient
of the cohomology of a smooth projective variety with constant
coefficients, with a Tate twist. Apply Faltings's comparison
\cite[Thm.~2.2.3, p.~13]{BrCon} at the given completion.
Extending a constant field of coefficients gives copies over
$\Q_\ell$. Subquotients remain Hodge--Tate since the semilinear
twist lines after extension to $\mathbf C_\ell$ are simple, as
in Lemma~\ref{lem:point-divide}. The same holds for $\delta$.
Indeed $\bigwedge_L^d Z$ is a quotient of the tensor power
over $\Q_\ell$ by multilinearity over $L$ and alternation,
and tensor products of twist lines are twist lines.

By Tate's local algebraicity criterion
\cite[Appendix~B, Def.~B.1 and the paragraph following, p.~32]{ConLoc},
$\delta$ composed with local reciprocity is algebraic near
$1$ at each of these places. We use geometric reciprocity,
which inverts the exponents relative to arithmetic reciprocity.
After extending coefficients to split the restriction of scalars
tori, their characters are integral monomials. Thus there are
integers $m_\tau$, indexed by $\tau:F\hookrightarrow\C$, such
that for finite id\`eles supported on sufficiently small unit
subgroups above $\ell$ we have
\[
 \delta(\Art_F(x))=M(x),\qquad
 M(x)=\prod_{\tau}(\iota^{-1}\tau)(x_{w(\tau)})^{m_\tau},
\]
where $w(\tau)$ is the place defined by $\iota^{-1}\tau$.

At all other finite places together, $\delta\circ\Art_F$
has open kernel on the product of unit groups. To see this
first take the preimage of a torsion-free pro-$\ell$ open
subgroup of the units of $L$, available by the local logarithm.
This preimage contains full unit groups except at finitely many
places, and open principal units at those places. The pro-$p$
principal units at $p\ne\ell$ map trivially. For the remaining
full unit groups the image at each place is thus finite and
hence trivial. Density of the direct sum gives the claim.

It follows that
\[
 \theta(x,y)=
     \iota\big(\delta(\Art_F(x))/M(x)\big)
            \prod_{\tau}\tau(y)^{m_\tau},
 \qquad x\in\A_{F,f}^{\times},\quad y\in F_\infty^\times ,
\]
is continuous, even though $\iota$ need not be continuous.
Here $\tau(y)$ denotes the indicated complex projection or
its conjugate. It is trivial on $F^\times$ by reciprocity,
since $F$ is CM and $M$ cancels the infinite factor on
principal id\`eles. This reverses the character construction
in Proposition~\ref{prop:multiple}. At $w\nmid\ell$ its value
on the local uniformizer has modulus $|\iota\delta(\Phi_w)|$,
since the local units have finite image.

By compactness of
norm-one id\`ele classes \cite[pp.~33,35--36]{Poonen},
$|\theta|$ is a single real power of the id\`ele norm. At one
good prime of Proposition~\ref{prop:point-attach}, all roots
on $W$ have modulus $q^{(n-1)/2}$ by the degree calculation
there. This forces the power to be $-(n-1)d/2$ and proves
\eqref{eq:point-det-weight}.

Take a global composition series for $W$. On restriction and
formation of $\WD^{\rm F\text{-}ss}$ its first simple factor
has the required determinant by \eqref{eq:point-det-weight},
since the removed unipotent part has determinant one.
Lemma~\ref{lem:point-pure} gives purity for that factor and
for the quotient. Induction gives purity for all the factors,
and hence for the direct sum. No semisimplicity of the original
global cohomology is required.
\end{proof}

\subsection{Iwahori strata and the reduction formula}
\label{sec:point-iwahori}

\sectionopening{In this subsection, we calculate the terms of the
reduction formula at Iwahori level and deduce the purity assertion of
Proposition~\ref{prop:point-iwpure}.}

Use the notation of Proposition~\ref{prop:point-attach}
over $F=TB$. Fix $w\ne y,y^c$ over $p\ne\ell$ split in
$B$, put $u=w|_B$, $K=F_w$, $q=p^f=\#k(w)$, and
write $\varpi$ for a prime element of $K$. Choose $\psi$
by prescribing $u$ at $p$ in Lemma~\ref{lem:sim-char}.
Thus $\psi_{0,u}$ is unramified and unitary. Suppose
$C_w=\Pi_w^\vee$ has support on unramified characters.

By the generic classification it has the form
\begin{equation}\label{eq:point-iw}
 C_w=\mathop{\times}_{i=1}^t\St_{s_i}(\chi_i),\qquad
 \phi_i=\chi_i\nu^{-t_{s_i}},\qquad
 d_I=\dim C_w^{I_n}=\frac{n!}{\prod_i s_i!}.
\end{equation}
Here $I_h$ denotes the upper Iwahori of $\GL_h(K)$ in
this subsection, $I_0=1$, $\chi_i$ are unramified
characters with $|\chi_i(\varpi)|=q^{-x_i}$,
$\sum_i s_i=n$, and $t_r=(r-1)/2$. We initially use only
$|x_i|<1/2$ by generic unitarity.
The dimension follows from Proposition~\ref{prop:pc-table}
with singleton columns. We distinguish the low endpoint
$\phi_i$ of the increasing string from the center $\chi_i$.

\proofstep{The model and the cohomology selected}
Take the \emph{full} PEL variety with the data of
Section~\ref{sec:div-sep}. In \cite[\S2, pp.~9--10]{TY}
use $B,T,D^{\rm op}$ for their imaginary field, real field
and algebra. Indeed, for $s\in D^\times$ with $s^*=-s$
sufficiently close to $h_0(i)$, take the positive involution
$x\mapsto sx^*s^{-1}$ and their $\beta=s$.
Conjugation of this involution by $\beta$ in the opposite
algebra recovers $*$, and cyclic invariance of reduced
trace gives the pairing $\Tr_{F/\Q}\tr_{D/F}(xsy^*)$
of \cite[pp.~20--21]{Sch}. The signatures and quasi-split
conditions are those in Section~\ref{sec:div-sep}. For
even $n$, the one finite ramified place over $T$ satisfies
$1\equiv 1+n[T:\Q]/2\pmod 2$. At $w$ the algebra splits.

Use the flag model of \cite[pp.~14--16, Prop.~3.4,
pp.~18--20]{TY} over $\OO_K$ at level
\[
 U=U^p\times U_p^w(m)\times I_n\times\Z_p^\times ,
 \qquad
 U_p^w(m)=\prod_{w'\mid u,\ w'\ne w}
 \ker\big(\OO_{D,w'}^\times\longrightarrow
              (\OO_{D,w'}/\pp_{w'}^{m_{w'}})^\times\big),
\]
with positive, sufficiently large depths fixing vectors
in the other factors of $\pi_{0,p}$ and sufficiently
small $U^p$ fixing vectors away from $p$. Here the orders
are maximal, paired with the conjugate orders by the
positive involution as in \cite[pp.~26--27]{HT99}.

Division factors at $w'\ne w$ are allowed. In particular
nothing forces $y$ and $w$ to have different residue
characteristics. In the moduli condition on the distinguished
rank-$n$ Lie summand the two $\OO_T$-actions agree, including
when $K/\Q_p$ is ramified. This is the integral flag model
itself. It is proper and strictly semistable of relative
dimension $n-1$.

Let $X$ be its geometric generic fiber and let $Y_i$,
$1\le i\le n$, be the indexed smooth divisors of its special
fiber. The possibly disconnected intersections
$Y_S=\bigcap_{i\in S}Y_i$ for nonempty $S$ are smooth of
pure dimension $n-|S|$ when nonempty. Write $Y_S^0$ for
the complement in $Y_S$ of the remaining divisors. Cohomology
on the special fiber is always geometric. The coefficient
$\mathcal L=\mathcal L_{\xi_0}$ extends as a lisse sheaf
and the prime-to-$p$ action preserves each $Y_i$
\cite[p.~20]{TY}.

In particular
\begin{equation}\label{eq:point-strwt}
 \text{every root of $\Phi_w$ on $H^j(Y_S,\mathcal L)$
 has modulus }q^{j/2}.
\end{equation}
Indeed apply the tensor construction of
Lemma~\ref{lem:weighted-coeff} on each closed intersection.
The universal abelian scheme up to prime-to-$p$ isogeny
and its pairing give the same summand in relative cohomology
because $\ell\ne p$. In that lemma's notation
$2b+m_+-m_-=0$ by the positive scalar weight of $\xi_0$,
so $2(m_++b)=m$. After Leray the degree is $j+m$ on
the smooth projective abelian power and the twist is $m/2$.
Projectivity follows from the projective base model and
finite map of \cite[pp.~15--17, Prop.~3.4(2)]{TY}, and from the
polarization. Deligne's theorem
\cite[Thm.~(1.6), p.~277]{DelWeil} gives \eqref{eq:point-strwt}.

At this level let the subscript $\lambda$ denote selection
of the simultaneous generalized eigenspace for the spherical
Hecke system of $\pi_{0,f}$ outside a fixed finite set of
rational primes containing $p,\ell$, the level and all
ramification exceptions. Use the same selection for all
levels varying only at $p$. This is exact. On each
finite-dimensional space the image of the commutative algebra
is finite dimensional. The primary decomposition, applied
to the direct sum of the terms of a short exact sequence,
is obtained by idempotents in that image.

It commutes with
all equivariant maps and with Frobenius and inertia. It is
also exact on the union over $p$-levels since averaging
makes fixed vectors exact, and the primary decompositions
are compatible with inclusion. Equivalently one may first
take the class of the fixed away-level vectors and then
perform the selection in the locally finite Grothendieck
group of \cite[Appendix~I, pp.~181--182]{HT99}. At each
fixed $p$-level only finitely many simple constituents with
those fixed vectors contribute. This operation commutes with
a reduction at $p$ on these classes, as it retains exactly
the simple away factors with the indicated character.

In fact only terms visible at the single level $U$ can
enter the specialized reduction below. Indeed a contributing
Jacquet constituent $\alpha\boxtimes\beta$ has $\alpha$
supported on unramified lines by
\cite[Lemma~IV.4(1), p.~195]{HT99}, since the testing
discrete series is an unramified twist of Steinberg.
Also $\beta^{I_h}\ne0$ forces unramified line support.
To see this, in the last paragraph of the proof of
Lemma~\ref{lem:pc-lines} use $I_h$ in place of its
pro-unipotent radical. All inducing ranks are one by that
lemma, and permutation of a full diagonal unit group
preserves it.

Evaluation forces triviality on all those
units. The original support is the union of the two
supports by the Jacquet filtration of parabolic induction
\cite[\S\S1.3--1.6]{Zel}. Thus the original matrix factor
has $I_n$-invariants by the embedding and averaging argument
in Section~\ref{rank:tower}. All remaining compact
invariants at $p$ are already imposed. Finiteness at $U$
therefore suffices even before selection. Restricting the
remaining commuting actions to Frobenius is then exact
on finite-dimensional spaces.

On the generic fiber at varying $p$-level use the automorphic
decomposition in \cite[Lemma~4.1 and preceding calculation,
pp.~58--59]{HT99}. Every contributing finite part has the
same $p$-component as $\pi_0$, by
Corollary~\ref{cor:div-sep} after untwisting the similitude.
Indeed the spherical Hecke characters identify all the
factors outside the finite set. After taking $U_p^w(m)$
invariants the still varying group is $\GL_n(K)\times\Q_p^\times$.
Hence in each degree its selected representation is a sum
of copies of $C_w\boxtimes\psi_{0,u}$. There are finitely many
copies since each has $d_I>0$ fixed vectors at the remaining
level.
We can work with the Euler class here. Concentration of
the selected cohomology will also follow from the spectral
sequence.

Put
\[
          \Delta=\sum_j(-1)^{n-1-j}\dim H^j(X,\mathcal L)_\lambda .
\]
The signed class of the representation with the last two
factors still varying is
$(\Delta/d_I)[C_w\boxtimes\psi_{0,u}]$ since taking the
remaining invariants multiplies its multiplicity by $d_I$.
The actual $W$ in Lemma~\ref{lem:point-determinant} occurs
as a local Galois summand of $H^{n-1}(X,\mathcal L)_\lambda$.
Indeed the canonical summand and its coefficients are
identified over the reflex field by the auxiliary good
prime argument of Lemma~\ref{lem:weighted-coeff}, and one
may keep that auxiliary prime outside the Hecke tests by
including it among the exceptions.

At the chosen level
$\pi_{0,f}^U\ne0$. Its isotypic summand is
$\pi_{0,f}^U\otimes W$ by the finite Hecke decomposition
with commuting Galois action. All copies of the canonical
variety enter $\Delta$. No assertion about the number of
copies on an individual closed intersection is needed.

\proofstep{The reduction theorem}
We work in the Grothendieck group of finite-dimensional
spaces with an invertible operator $\Phi_w$, or equivalently
with formal sums of nonzero Frobenius roots. For $k=|S|>0$ put
\[
 [H_S]=\sum_j(-1)^{n-k-j}[H^j(Y_S,\mathcal L)_\lambda].
\]
Denote by $\mathrm{Red}_h$ the following specialization of
the Harris--Taylor reduction of the representation
$C_w\boxtimes\psi_{0,u}$, for $0\le h<n$. Use the trivial
division-algebra coefficient, take $I_h$-fixed vectors on
the remaining $\GL_h$ and restrict to geometric Frobenius.
Then
\begin{equation}\label{eq:point-red}
 n d_I[H_S]=
 \Delta\sum_{h=0}^{n-k}(-1)^{n-k-h}
                 \binom{n-k}{h}\mathrm{Red}_h .
\end{equation}

Here is the deduction, including the normalization. For
$T'\supseteq S$ of size $n-h$, the open stratum
$Y_{T'}^0$ has compact-support cohomology that of the
height-$h$ Igusa space with the \'etale flag, by
\cite[Lemma~4.1 and Cor.~4.2, pp.~24--25]{TY}. The finite
map in that lemma gives the first isomorphism by geometric
stalks, and passing from the full \'etale basis to the associated flag
takes invariants of the finite upper Borel. Thus at varying
levels the latter operation gives $I_h$-invariants, including
the trivial operation for $h=0$.

These isomorphisms commute
with Frobenius and the away action. Use the trace theorem
\cite[Thm.~10.4, p.~138, with the definition on
pp.~130--131]{HT99}, in the form of the two displays
preceding the definition of the local map on
\cite[p.~25]{TY}. The hypotheses here are the above simple
division datum, splitting at $w$ over a split $p$, prime-to-$p$
coefficients, and the trivial representation of the local
division group of degree $n-h$.

The $\Z_p^\times$-invariants
in the theorem are on the similitude factor. They leave
$\psi_{0,u}$ unchanged. Taking $U^p$, $U_p^w(m)$ and $I_h$
invariants, and making the indicated selection, gives
\[
 n\sum_j(-1)^{h-j}[H^j_c(Y_{T'}^0,\mathcal L)_\lambda]
               =(\Delta/d_I)\mathrm{Red}_h .
\]
On the generic fiber the sign in this formula is $(-1)^{n-1-j}$.
This is an identity of Euler classes, with no identification
of a local Galois parameter in its hypotheses.

For a check on the trace normalization in that preprint,
the same volume constant occurs in both formulas
\cite[pp.~125, 128--129, Prop.~9.5, and p.~138]{HT99}.
We check the parity since the two cases in Proposition~VII.1
on p.~210 are interchanged. On the generic side the numerator
of the volume is the order of the component group of the
Galois-fixed dual center of the centralizer
\cite[pp.~211--212]{HT99}. Put $L=F(a)$, $d=[L^+:\Q]$ and
$r=n/[L:F]$. The division algebra centralizer has degree $r$
over $L$. Over a splitting field the similitude centralizer
has one multiplier coordinate and $d$ matrix factors of rank
$r$, one per embedding of $L^+$. The subgroup fixing the
imaginary quadratic field $B$ permutes these factors transitively.
Its invariants in the dual center are therefore $(z_0,z,\ldots,z)$.
Conjugation on the original group sends each matrix to its
inverse transpose times the multiplier, up to inner conjugation.
On the invariant dual center this gives
\[
 (z_0,z)\longmapsto (z_0 z^{rd},z^{-1}).
\]
Indeed each determinant contributes the $r$th power of the
multiplier. Thus $z^2=z^{rd}=1$, with $z_0$ free, and
\begin{equation}\label{eq:dual-center-parity}
 \kappa_B=\gcd(2,rd)=\gcd(2,n[T:\Q])
          =\gcd(2,[D:\Q]/2).
\end{equation}
This agrees with the special fiber formula. Both the
factor $n$ and the coefficient trace in that proposition
must be carried through the intermediate orbital sums on
p.~138, where they are suppressed in part of the display.
The sign
remaining in its last sum is positive, since
$(n-h)[F(a):F]=n[F(a)_{\widetilde w}:F_w]$ by the definition
of the pairs there on p.~126.

The exceptional case $T=\Q$
is excluded by even degree. In particular the factor $n$
is retained, as also in \cite[pp.~25,27]{TY}.
Finally additivity for the locally closed decomposition
of $Y_S$ gives the extra sign $(-1)^{n-k-h}$. The number
of $T'$ containing $S$ with size $n-h$ is
$\binom{n-k}{h}$. This proves \eqref{eq:point-red} directly
and specifies both the factor $n$ and the summation over
generic cohomological degrees suppressed in the displayed
Lemma~4.3 of \cite[p.~26]{TY}.

\proofstep{The local calculation}
Put $r=n-h$. On the $\GL_n(K)$ factor take the normalized
Jacquet module for the \emph{lower} parabolic with diagonal
block sizes $(r,h)$ and multiply by
$\delta_{P_h}^{1/2}=\nu_r^{h/2}\boxtimes\nu_h^{-r/2}$,
where $P_h$ is upper and $\nu_j=|\det|_K$ on $\GL_j(K)$.
For a resulting term $\alpha\boxtimes\beta$, the reduction
of \cite[pp.~130--131]{HT99} pairs $\alpha$ with the
pseudo-coefficient of the transfer of
$\eta\circ\operatorname{Nrd}$ for unramified $\eta$ on $K^\times$
with matching central character. Here $\operatorname{Nrd}$
is the reduced norm of the local division algebra $D_r$ of
degree $r$.

The transfer is $\St_r(\eta)$, in centered
notation. Indeed on elliptic regular elements the Steinberg
character is $(-1)^{r-1}$ times the character of the trivial
representation, by the alternating parabolic resolution.
Twist by $\eta$ and use matching of determinant and reduced
norm, as in \cite[Lemma~6.7 and Cor.~6.8, p.~19]{MieJL}.
Only this elliptic character identity is needed.

Divide the trace of the pseudo-coefficient by
$\vol(D_r^\times/K^\times)$ in associated measures. This
pairing is zero on a proper induced representation, and on
a twisted Steinberg is one for the indicated Steinberg and
zero for the others
\cite[p.~191, Lemma~IV.4(1)--(2), pp.~195--196]{HT99}.
If the common central character is nonunitary, twist $\alpha$
and $\St_r(\eta)$ by the same real power of $|\det|_K$ making
it unitary. The reciprocal twist on the test function preserves
the trace pairing, and twisting commutes with induction.
In particular there is no further character-identity sign.
The vanishing for this purpose concerns the trace on
parabolic induction, and does not require vanishing of the
Steinberg character on nonelliptic elements.

The pairing
is multiplied by $\dim\beta^{I_h}$. For that $\eta$ the
remaining Frobenius scalar is
\[
                         \eta(\varpi)^{-1}\psi_{0,u}(p)^{-f}.
\]
Indeed Frobenius acts by $(1,p^{-f},-1,1,1)$ in the
product with similitude quotient, normalized division
valuation and remaining matrix and division factors
\cite[p.~25]{TY}. The normalized valuation is the valuation
of reduced norm. This explains both inversions, also when
$K/\Q_p$ is ramified.

We spell out the cuts of \eqref{eq:point-iw}. Before the
modulus correction, take $r_i$ terms from the low end of
the $i$-th increasing string, $0\le r_i\le s_i$ and
$\sum_i r_i=r$. The first block is the product of these
initial strings and the second the product of their tails,
with zero sizes omitted. Each cut is counted once. This
is the Jacquet formula for products and the segment formula
\cite[\S\S1.3--1.6, Prop.~9.5, p.~198]{Zel}, using the
block interchange to take the opposite parabolic. In
\cite[Lemmas~IV.3 and IV.8, pp.~194--195,197--198]{HT99}
the factors are printed in the order $(h,r)$, and the
tail sizes must include zero as observed in
\cite[p.~27]{TY}. For $h=0$ this simply takes the whole
product on the first block.

All terms with two or more positive $r_i$ disappear by
proper induction on the first block. If $r_i=r$ the
surviving first factor after the modulus correction is
\[
            \St_r(\phi_i\nu^{t_r+h/2})
                      =\St_r(\phi_i\nu^{t_n}).
\]
Thus $\eta=\phi_i\nu^{t_n}$, independent of $h$.
In the notation of \cite[pp.~26--27]{TY} the uncorrected
$\mathrm{Sp}_r(\phi_i)$ is $\St_r(\phi_i\nu^{t_r})$. Hence
\[
 \eta^{-1}=\phi_i^{-1}\nu^{-t_r-h/2}
           =\phi_i^{-1}\nu^{(1-n)/2},
\]
which already includes the norm power in their formula.
The second factor is induced from the string of length
$s_i-r$ starting at $\phi_i\nu^r$ and all other whole
strings, up to the unramified modulus twist.

Its Iwahori
dimension is $h!/((s_i-r)!\prod_{j\ne i}s_j!)$, because
the compact-picture flag calculation in the proof of
Proposition~\ref{prop:pc-table} computes the invariants
of the full induction, regardless of reducibility. With
$[z]$ denoting a single root, we obtain
\begin{align}
 z_i&=q^{t_n}\phi_i(\varpi)^{-1}\psi_{0,u}(p)^{-f}
     =q^{(n-s_i)/2}\chi_i(\varpi)^{-1}\psi_{0,u}(p)^{-f},
          \label{eq:point-root}\\
 \mathrm{Red}_h&=\sum_{i:\ s_i\ge n-h}
    \frac{h!}{(s_i+h-n)!\prod_{j\ne i}s_j!}\,[z_i].
          \label{eq:point-local-red}
\end{align}
In particular the sign and the scalar twist agree with the
use of $C_w=\Pi_w^\vee$ and $W\otimes r_\ell(\psi_0)$.

For $s_i<k$ the $i$-th summand cannot enter
\eqref{eq:point-red}. For $s_i\ge k$ its coefficient
in the alternating sum there, before multiplication by
$\Delta$, is
\[
 \frac{(n-k)!}{(s_i-k)!\prod_{j\ne i}s_j!}
      \sum_{a=0}^{s_i-k}(-1)^{s_i-k-a}\binom{s_i-k}{a},
       \qquad a=h-(n-s_i).
\]
Only $s_i=k$ survives. Substitution of $d_I$ gives
\begin{equation}\label{eq:point-str}
               n\binom nk [H_S]
                        =\Delta\sum_{i:\ s_i=k}[z_i].
\end{equation}
This calculation is valid with repeated strings and repeated
roots. For instance, a single string of size $n$ contributes
only at the full intersection, with signed multiplicity
$\Delta/n$.

Since $|z_i|=q^{(n-s_i)/2+x_i}$, the weights
$2\log_q |z_i|$ on the right of \eqref{eq:point-str}
lie in the \emph{open} interval $(n-k-1,n-k+1)$.
On the left, \eqref{eq:point-strwt} gives a different
integral weight in each degree. There is no cancellation
between degrees, and the only possible weight in the
interval is $n-k$. Consequently
\begin{equation}\label{eq:point-str-van}
       H^j(Y_S,\mathcal L)_\lambda=0\qquad (j\ne n-|S|).
\end{equation}
This is the concentration argument of
\cite[Prop.~4.4, pp.~26--28]{TY}. We have used only
the explicit characters in \eqref{eq:point-root} in
the final weight comparison.

\begin{proposition}\label{prop:point-iwpure}
Under the hypotheses at the beginning of
Section~\ref{sec:point-iwahori}, both $W$ and $W^{\rm ss}$
have pure local parameter of weight $n-1$ at $w$.
Moreover all the $x_i$ in \eqref{eq:point-iw} vanish.
\end{proposition}
\begin{proof}
The weight spectral sequence at the level above is
\begin{equation}\label{eq:point-rz}
 E_1^{i,j}=
 \bigoplus_{\substack{a\ge\max(0,-i)\\|S|=i+2a+1}}
       H^{j-2a}(Y_S,\mathcal L)_\lambda(-a)
       \quad\Longrightarrow\quad H^{i+j}(X,\mathcal L)_\lambda .
\end{equation}
The monodromy operator has bidegree $(2,-2)$ and on
repeated terms is the identity after matching Tate twists.
Here we use the strictly semistable formula of
Rapoport and Zink as given in
\cite[Prop.~2.2.3 and Cor.~2.2.4, pp.~20--22]{SaiWt},
compare \cite[Prop.~3.5, pp.~21--23]{TY}. The irreducible components of each smooth
$Y_i$ are disjoint. Thus the intersections indexed by $S$ collect
the corresponding disjoint summands of the stratum of index
$|S|-1$ in Saito's convention.

To pass to the
lisse coefficients, tensor the nearby cycles and their
filtration by the restriction of the extended sheaf to
the special fiber. The projection formula here follows
\'etale locally for each finite coefficient quotient, where
the sheaf is constant, and then by passage to the compatible
system and inversion of $\ell$. Tensoring is exact for
these locally free coefficients. The nearby cycle inertia
operator acts on the first factor.

Its logarithm induces
on adjacent graded terms the same map as $T-1$ for an
inertia element $T$ of tame $\ell$-component one in the
chosen coordinates, since higher powers lower the filtration
further. Thus the formula gives the operator of
Proposition~\ref{prop:monodromy}. Prime-to-$p$ changes of
level preserve the indexing of the flags and act by \'etale level
correspondences and compatible maps of the lisse sheaves.
The construction commutes with their pullbacks and traces,
as one sees after \'etale trivialization of a finite level
cover. One can therefore take the exact selection above
on the spectral sequence.

By \eqref{eq:point-str-van} every nonzero term satisfies
$j-2a=n-(i+2a+1)$, so $i+j=n-1$. All differentials
vanish. Each term has weight $j$ by \eqref{eq:point-strwt}
and the twist. For every $d>0$,
\[
       N^d:E_1^{-d,n-1+d}
                   \longrightarrow E_1^{d,n-1-d}(-d)
\]
is an isomorphism. The summand at $a\ge d$ goes to the
same intersection at $a-d\ge0$, with the same cohomological
degree and total twist. All summands on the right occur
in this way.

To see explicitly what this says on cohomology, use the
generalized eigenspaces of the chosen geometric Frobenius
lift before semisimplifying. Each modulus
$q^{(n-1+d)/2}$ occurs in just the column $-d$, if it
occurs at all. Hence the corresponding generalized
eigenspaces of the abutment map isomorphically to those
of that graded piece, by exactness of primary decomposition.
The monodromy relation carries them down by weight two
at each application. Thus the isomorphisms on graded pieces
give \eqref{eq:point-pure} after Frobenius semisimplification.

This proves purity on the selected generic cohomology and
on its Galois summand $W$. In particular $\Delta$ is now
the dimension of the selected cohomology in degree
$n-1$ and is positive. For each $i$ take $|S|=s_i$ in
\eqref{eq:point-str}. Its right side contains $[z_i]$
with positive coefficient. Thus $2\log_q|z_i|=n-s_i$
and $x_i=0$. Finally Lemma~\ref{lem:point-determinant}
gives purity after global semisimplification.
\end{proof}

\subsection{Full compatibility away from the coefficient prime}
\label{sec:point-full}

\sectionopening{In this subsection, we combine the support comparison
of Theorem~\ref{th:point-all} with purity to identify the full
Weil--Deligne parameter away from the coefficient
prime.}

\begin{theorem}\label{th:point-full}
Let $F,\Pi,\ell,\iota,R_\Pi$ be as in
Theorem~\ref{th:point-patch}. At every $v\nmid\ell$ write
$K=F_v$ and write the tempered component $\Pi_v$ as
an induction of $\St_{s_i}(\rho_i)$ with unitary
supercuspidal centers. Then
\begin{equation}\label{eq:point-full}
 \iota\,\WD^{\rm F\text{-}ss}(R_\Pi|_{G_K})
    \simeq \left(\bigoplus_i\mathcal W_K(\rho_i)\otimes S_{s_i}\right)
                           \otimes\nu^{-t_n}.
\end{equation}
In particular the parameter, including $N$, is pure of
weight $n-1$ for $\iota$. The assertion includes
$y\mid\ell$ in the hypotheses on the auxiliary
supercuspidal place.
\end{theorem}
\begin{proof}
The semisimple Weil actions agree by
\eqref{eq:point-patched} and the twist rule in
Theorem~\ref{th:point-correspondence}. The right side
is pure.

Indeed Proposition~\ref{prop:first-temp} gives
unitary centers. By the determinant identity each
irreducible $\mathcal W_K(\rho_i)$ has determinant of
absolute value one and hence bounded image by
Section~\ref{sec:wd}. The centered string $S_{s_i}$ has
weights $s_i-1,s_i-3,\ldots,1-s_i$ with successive maps
isomorphisms. The last twist adds $n-1$ to the weights.
If $\Pi_v$ is supercuspidal, the left side also has
$N=0$ by irreducibility of the underlying Weil action.
This treats rank one as well as $y$ and $y^c$ when
applicable.

Otherwise choose the biquadratic $E=FBB'$ in the proof
of Theorem~\ref{th:point-patch} with the rational primes
below $v$ and $y$ split in both quadratic fields. Both
components are unchanged at the chosen prolongations.
Over $E$ the real degree and the weight sum $A$ are even.
At the place over $v$ choose a finite Galois extension of
$K$ killing the inertia action on all the finitely many
$\mathcal W_K(\rho_i)$. This is possible since the kernel
on inertia is open and the full Galois group is profinite.

Its Galois group is solvable by \cite[Cor.~7.59]{Milne}.
A composition series gives a tower of prime cyclic steps.
Realize the chain by cyclic
extensions of the real subfields, preserving complete
splitting above $y$, exactly as in the proof of
Proposition~\ref{prop:first-temp}. This is a tower with
split prescriptions, since the rational primes in question
split in $B$. At each step every infinite list for the
projection fixed by $B$ is copied as many times as the
degree of the step. Thus $A$ stays even. The lifted cuspidal representation
remains cuspidal and conjugate self-dual by
Lemma~\ref{lem:first-follow}.

Write $F'$ for the top field, $\Pi'$ for this cuspidal representation and
$w$ for the selected place over $v$. By \eqref{eq:point-res}
and the bijection of Theorem~\ref{th:point-correspondence},
the support at $w$ consists entirely of unramified lines.
Indeed the restricted Weil action is semisimple, with
trivial inertia, hence a sum of characters of the infinite
cyclic unramified quotient. Choose a division pair over
$y,y^c$ and prescribe $w|_B$ in the similitude character.
The place $w$ avoids that pair, even if the underlying
rational primes agree. Apply
Proposition~\ref{prop:point-iwpure} over $F'$.

For these choices there is a global isomorphism
\begin{equation}\label{eq:point-top-ss}
 W^{\rm ss}\otimes r_\ell(\psi_0)|_{G_{F'}}
                 \simeq (R_\Pi|_{G_{F'}})^{\oplus a}
\end{equation}
for the positive integer $a$ of
Proposition~\ref{prop:point-attach} over $F'$.
Indeed restriction to finite index preserves semisimplicity.
For the normal core of the subgroup the translates of a
simple submodule of an irreducible space are simple and
span it. A projection equivariant for the core onto any
subspace stable under the subgroup can then be averaged
over the finite quotient of the subgroup by the core.

This proves the assertion even for a nonnormal tower.
Compare traces at absolute degree-one places away from
the finite bad set, as in Lemma~\ref{lem:first-follow}.
Such places have degree one at every stage. Outside the
ramification set they split at every cyclic step, including
the two initial quadratic steps. The spherical components
are unchanged, so \eqref{eq:first-good} and density give
\eqref{eq:point-top-ss}.

The scalar in \eqref{eq:point-top-ss} is unramified of
absolute value one at $w$. Thus the left side is pure at
$w$, and hence so is the right side. Pass to one summand
and descend purity from $F'_w$ to $K$ by
Section~\ref{sec:point-purity}. Lemma~\ref{lem:point-pure}
now gives \eqref{eq:point-full}.
\end{proof}

The proof uses the Iwahori geometry and Igusa trace comparison
for $\ell\ne p$ only. It requires a finite supercuspidal
component and makes no assertion here about the monodromy
of an arbitrary global attachment specified merely by good
Euler factors without these automorphic hypotheses.

\begin{corollary}\label{cor:point-every}
For any continuous representation $R$ as in
Theorem~\ref{th:first-lines}, even without semisimplicity,
the local Frobenius-semisimple parameter at every $v\nmid\ell$
is $a$ copies of \eqref{eq:point-full}. In particular
\[
        \operatorname{rank} N^j
              =a\sum_i r(\rho_i)\max(s_i-j,0)
                   \qquad (j\ge0).
\]
If $\Pi_v$ has just one essentially discrete block at any
$v\nmid\ell$, the rank-$n$ representation $R_\Pi$ is
irreducible globally.
\end{corollary}
\begin{proof}
By the degree-one density argument
$R^{\rm ss}\simeq R_\Pi^{\oplus a}$ globally. Each of its
global simple summands gives a pure parameter of weight
$n-1$ at $v$, since purity passes to direct summands.

Purity of a fixed weight also passes to extensions in the
following direction. For an exact sequence with pure outside
terms, on applying the exact functors of
Section~\ref{sec:point-purity} the middle term has no other
absolute weights. Taking its weight spaces is exact. For
every $j>0$ the map $N^j$ between the two short exact
sequences in degrees $j,-j$ is an isomorphism on the ends,
hence in the middle.

Apply this argument to a global
composition series. Lemma~\ref{lem:point-pure} gives the
isomorphism and each string gives the displayed rank.
Finally a single string with irreducible core is indecomposable,
since its kernel of $N$ is irreducible and every nonzero
summand must meet this kernel. Global semisimplicity then
proves irreducibility of $R_\Pi$.
\end{proof}

\subsection{A single discrete-series place}
\label{sec:point-ds}

\sectionopening{In this subsection, we prove the analogue of
Theorem~\ref{th:point-full} with a single discrete-series component
and check the division algebra comparison at that
place.}

\begin{theorem}\label{th:point-ds}
In Theorem~\ref{th:point-patch} it suffices that at
some finite $y$ the component $\Pi_y$ be square integrable
modulo center. With this hypothesis the attachment,
temperedness at every finite place,
Theorem~\ref{th:point-full} and
Corollary~\ref{cor:point-every} all hold.
\end{theorem}
\begin{proof}
We detail the changes, including how to test the place
$y$ itself. Suppose $n>1$, since the character case has
already been proved.

\proofstep{Preserving cuspidality}
A prime cyclic lift splitting $y$ completely remains
cuspidal. At any copy of $y$ the strong lift is the
original component. If the global lift had at least
two members, their unitary generic local components
would contribute at least two blocks. Indeed each list
of real segment centers lies in $(-1/2,1/2)$ and their
concatenation is unlinked. On an integral norm orbit
equal lengths force equal centers, and for distinct
lengths the difference of centers is zero or a half
step and is at most half the difference of lengths.

Thus the full induction is irreducible, with exactly
the concatenated blocks by
\cite[Thms.~9.3 and 9.7, pp.~198--199]{Zel}. This
contradicts the single block at $y$. The same argument
applies at every subsequent split step and after unitary
character twists. Conjugate self-duality gives the
square-integrability condition at $y^c$ too.

\proofstep{The trace and the degree}
In the division data take $x=y$ when $y$ is over a
rational prime split in the auxiliary imaginary field.
The global transfer in Section~\ref{sec:div-sep} applies
since the cuspidal representation is square integrable at the division pair
\cite[Thm.~3.3(i)--(ii), p.~108]{Clo},
\cite[Thm.~V.1, pp.~198--200]{HT99}. Thus it gives
the same multiplicity one and uniqueness off the
pair. The comparison in Proposition~\ref{prop:div-string}
uses the fixed division place and the exchange of the
two division factors. It has no supercuspidal
matrix-coefficient condition at that place.

The
separation in Corollary~\ref{cor:div-sep} consequently
still applies. At any other chosen $w\ne y,y^c$ over
a split rational prime, the proof of
Lemma~\ref{lem:first-global} through \eqref{eq:first-test}
and \eqref{eq:first-good} now applies verbatim.
In particular one has the positive multiplicity,
the one-step test with arbitrary inertia and the
normalized good traces. At the other factors over the
same rational prime the argument selecting
\eqref{eq:orb-selected} needs only a vector at some
finite level, including on either division factor.

We explain why this gives the complete semisimple
local assertion for any representation with the
normalized good traces. Given $v\nmid\ell$, take the
two quadratic extensions as in
Theorem~\ref{th:point-patch}, with $v$ and $y$ both
split completely. Of the four places above $y$ choose
one distinct from the selected prolongation of $v$
and its conjugate. Use that pair for division.
In the subsequent tower require complete splitting
only at this spare pair among the places above $y$.

In particular we are free to prescribe an extension
at the selected copy when $v=y$.
For any $g$ of degree $-j<0$
at $v$, pass up the unramified local extension of
degree $j$ by successive global prime cyclic steps
as in Theorem~\ref{th:first-powers}. At each step
the preceding cuspidality argument applies, and the
degree-one density proof of Lemma~\ref{lem:first-follow}
identifies the normalized global traces with the
restrictions of the original ones. At the top $g$
is a one-step lift.

Use \eqref{eq:point-all} and
\eqref{eq:first-test} at any level with nonzero
invariants and \eqref{eq:point-res} on the lifted
support. This gives exactly the last trace identity
in the proof of Theorem~\ref{th:point-all}, including
when $v=y$. The recurrence there gives
\eqref{eq:point-lgc}. The local identity
\eqref{eq:point-all} is already proved for all
irreducibles over the local field and makes no
assumption about this new global cuspidal representation.

When the real degree and $A$ are even, the resulting
semisimple formula gives $a$ copies of the spherical
roots with the normalizing power, exactly as required
in Proposition~\ref{prop:point-attach}. The degree
argument there tests a good prime. The multiplicity
and Hodge calculations use the same finite part after
separation, the same infinity coefficients and the
same Hecke projector. They are independent of the
length of the block at the division place. Thus
Lemma~\ref{lem:point-divide} gives the rank-$n$
attachment on each biquadratic field of
Theorem~\ref{th:point-patch}. Its patching proof uses
only these attachments, the copies of $y$ and the
good traces. We obtain $R_\Pi$ over $F$, uniquely by
density, with \eqref{eq:point-patched} everywhere away
from $\ell$.

\proofstep{Purity and the original strings}
For each $v\nmid\ell$ make the same biquadratic choice
of a spare division place, \emph{also} for $v=y,y^c$.
This time use the tower killing smooth inertia in
the proof of Theorem~\ref{th:point-full}. The lifted
support consists of unramified lines by
\eqref{eq:point-res}. The division data satisfy the
same hypotheses for the Iwahori model, including
splitting at the selected top place. The only theorem
from the division place in the computation of
\eqref{eq:point-red} is the separation just verified.
Consequently Proposition~\ref{prop:point-iwpure} applies,
using only generic unitarity before its weight calculation.
The comparison \eqref{eq:point-top-ss} follows again by
density, so purity of weight $n-1$ descends to $v$.

Tensor this local parameter by $\nu^{t_n}$. It is
pure of weight zero. The primitive spaces in the proof
of Lemma~\ref{lem:point-pure} give strings with bounded
centers. Indeed a primitive summand of weight $j$ has
center obtained by twisting it by $\nu^{j/2}$, so that
all its roots have modulus one. Its irreducible centers
correspond to unitary supercuspidals by the determinant
rule. Their unlinked segments have exactly the support
of $\Pi_v$ by \eqref{eq:point-patched}.

The actual
component is generic and unitary, so its segments too
are unlinked. Uniqueness of the generic multisegment
at a given support identifies the two lists. This
proves temperedness and \eqref{eq:point-full} together.
Changing $\ell$ proves temperedness also at the places
over the original coefficient prime. The proof of
Corollary~\ref{cor:point-every} is unchanged.
\end{proof}

\section{Tensor parameters of regular products}\label{sec:grp17}

\sectionopening{In this section, we deduce the consequences for weak tensor products and the full tensor parameter of a regular product.}

\subsection{Consequences for weak tensor products}

\sectionopening{In this subsection, we determine the lengths of the
local segments in a weak product by comparing twisted factors.
Theorem~\ref{th:first-shape} uses the temperedness of
Proposition~\ref{prop:first-temp}.}

For a finite local generic list $P$ with segments $[a_i,l_i]$
write $\mathcal L(P)$ for the multiset in which $l_i$ occurs
$r(a_i)$ times, with $r(a_i)$ the rank of the supercuspidal
center. For two length lists define
\begin{equation}\label{eq:first-lengths}
 \mathcal L\star\mathcal M
   =\coprod_{l\in\mathcal L,\ h\in\mathcal M}
      \coprod_{j=0}^{\min(l,h)-1}\{l+h-1-2j\}.
\end{equation}

\begin{theorem}\label{th:first-shape}
Let $P,Q$ be two cuspidal representations over the same CM field $F$, each satisfying
the hypotheses of Proposition~\ref{prop:first-temp}, possibly with different
supercuspidal places. Suppose $A$ is any isobaric weak tensor
of $P,Q$, allowing initially arbitrary real exponents.
Then $A$ is a unitary isobaric sum. Every local member of this sum
at a finite place is tempered. For each such place $v$,
\begin{equation}\label{eq:first-shape}
   \mathcal L(A_v)=\mathcal L(P_v)\star\mathcal L(Q_v).
\end{equation}
For every smooth character $\chi$ of $F_v^\times$ and every nontrivial
additive character $\psi_v$ we have
\[
\begin{aligned}
 L(s,A_v\otimes\chi)&=L(s,(P_v\otimes\chi)\times Q_v),\\
 \eps(s,A_v\otimes\chi,\psi_v)&=\eps(s,(P_v\otimes\chi)\times Q_v,\psi_v).
\end{aligned}
\]
If $P_v,Q_v$ are spherical, so is $A_v$, with the pairwise products
of their Satake roots.
\end{theorem}

\begin{proof}
At common unramified places the roots of $P$ and $Q$ have modulus one
by Proposition~\ref{prop:first-temp}. Hence each member of $A$
has roots of modulus one there. If such a member is a unitary
cuspidal representation of rank $d$ with real shift $t$, the absolute value of
the product of its roots is $q^{-dt}$ by its central character.
Thus $t=0$.

For clarity we first justify the twisted factor assertion.
The gamma comparison applies to any two unitary isobaric sums and any unitary weak product. The separation of poles
below uses a bound only at the place under comparison.
The global central character identity
$\omega_A=\omega_P^{r(Q)}\omega_Q^{r(P)}$ follows from the
good roots and strong multiplicity one for characters.
By the separation of local variables in
Section~\ref{sec:exact-parahoric}, using
Lemma~\ref{lem:char}, the quotient of the two gamma products
is constant at $v$, independently of $s$ and the twisting
character.

Multiply the global functional equations over all members
or pairs; extra finite ramification cancels at good places,
and one finite-order twist leaves the ratio unchanged.
Unramified finite-order twists make the rational function
invariant under $X\mapsto\zeta X$ for all roots of unity
$\zeta$, hence constant, and translation by norm powers
extends this to every smooth twist. Proposition~\ref{prop:autstab} on all pairs of support
entries and on the entries of $A_v$ against the trivial line
identifies this constant as one. Indeed the central characters
above give identical scalar factors for a common sufficiently
ramified twist and the total ranks agree. The scaling rule
then allows every nontrivial additive character.

At the place $v$ let $c_P,c_Q$ be the largest absolute
values of the real exponents of segment centers in
the two isobaric sums. Assume just $c_P+c_Q<1/2$, as holds
here with both zero. In particular one tempered isobaric sum
at $v$ suffices since all local components in the
other sum are generic unitary. For a twist of real
exponent $z$, forward poles of the twisted pair product
have real part at most $c_P+c_Q-z$ by the segment
formula, and reflected dual poles have real part at
least $1-c_P-c_Q-z$.

For $A$ the two sets lie respectively strictly to the left
and strictly to the right of $1/2-z$ by the strict unitary
bounds on each segment center. Hence the positive orders
of the common gamma product give exactly the forward pole
multiset on each side and the negative orders determine the
reflected poles. This identifies the inverse polynomials by
constant term one, and leaves equality of epsilon factors.

For spherical factors the untwisted right side has degree the
full product rank. A standard polynomial contributes at most
one per segment, and then only from a segment with unramified
line center. Thus every product segment is a singleton on an
unramified line. Genericity makes each member spherical, with
the asserted roots.

Fix a finite place $v$. Apply Corollary~\ref{cor:first-all}
to the combined support of $P_v,Q_v,A_v$. Realize the
resulting local chain by a tower of global prime cyclic
extensions along one prolongation of $v$: at each step apply
the prime-degree prescription in the proof of
Theorem~\ref{th:first-powers} to the character of the local
extension. That proof works over any number field, with
the Kummer auxiliary field obtained by adjoining roots of
unity of the prime order, and trivial components at infinity. Strong lifting
summand by summand gives unitary isobaric sums. The weak product relation
persists, since at good places taking powers commutes with
multiplication.

We recall why no segment length is lost at a step, even for
a list which becomes longer. Replace $[a,l]$ by the blocks
$[b,l]$ for $b\in B(a)$. By the twist and degree rules the
result has the required support and the same length list with
rank repetitions. All real center exponents are unchanged.
For the strings on any one integral norm orbit, the strict
unitary center bound implies they are unlinked, as in the
descent argument of Section~\ref{sec:exact-parahoric}.

Equivalently, equal lengths there give equal strings, and
for unequal lengths the center separation is at most half
the length difference, so the shorter is contained in the
longer. This also applies across different unitary members.
Indeed concatenate the actual segment lists of all lifted
cuspidal components. These too have strict center bounds and
hence are mutually unlinked. Both lists thus give irreducible
generic normalized inductions with the same support. Uniqueness
of the generic constituent and of its unlinked multisegment
identifies the two lists. In particular both factors are tempered at all
finite places at every stage, so the factor comparison just
proved applies upstairs.

At the chosen top place all centers are unramified lines.
For each pair of initial blocks $[a,l],[b,h]$ the segment
formula \cite[\S\S2.6, 2.8, pp.~595--596]{Hen}, recentered
at $a,b$, gives one linear term of the inverse Euler polynomial
per $j$ in \eqref{eq:first-lengths},
with root in the Euler-factor convention
\[
                a(\varpi)b(\varpi)\,q^{-(l+h-2-2j)/2}.
\]
Here the centers are unitary, and $\varpi,q$ belong to this
top place. A block $[c,t]$ of the lifted product contributes exactly the
root $c(\varpi)q^{-(t-1)/2}$.

By equality of polynomials
$x(c)+(t-1)/2$ is half-integral, where $x(c)$ is the real
exponent of $c$. Thus $x(c)=0$ by the strict unitary bound.
The modulus of the root now determines $t$, giving exactly
\eqref{eq:first-lengths} at the top. Every original center
has a descendant of the same real exponent, and the lists
with rank repetitions are unchanged. This proves both
conclusions downstairs.
\end{proof}

\begin{corollary}\label{cor:first-hook}
In the enlarged two test families of
Theorem~\ref{th:wild-conditional}, suppose that the stated pair
has an isobaric weak tensor. Then that tensor satisfies all the
requirements on the product in (WT). In fact one has equality
in \eqref{eq:weighted-hook} at every finite place, and the
tower there may be taken disjoint from any prescribed finite
Galois extension as in item~3.
\end{corollary}
\begin{proof}
Both factors have the infinitesimal characters prescribed in
the families, are unitary and conjugate self-dual, and have
a supercuspidal component at the common distinguished place
$u$.

The distinct-prime orbit argument of
Proposition~\ref{prop:prime-pair} makes the product a
single cuspidal representation. Theorem~\ref{th:first-shape} applies. Counting
entries of the two sides of \eqref{eq:first-shape} gives
\[
                \sum_t r(c_t)
       =\sum_{i,j}r(a_i)r(b_j)\min(l_i,h_j)
\]
for the two initial lists $[a_i,l_i],[b_j,h_j]$ and the
centers $c_t$ of the product. In particular the criterion
\eqref{eq:weighted-hook} is met. Sphericity where both
factors are spherical was proved in the theorem.

Use only the preliminary tower constructed in the first part of the proof of Corollary~\ref{cor:prepared-pairs}
with the prescribed disjointness. In each prime step choose
the extra ramified place in Lemma~\ref{rank:prescribe} where
all the current cuspidal representations are spherical, avoiding their finitely
many nonspherical places. Any nontrivial defining twist is
ramified there and changes the support. Thus all three lifts
stay cuspidal by \cite[Ch.~3, Thm.~4.2(a), p.~202]{AC}.
At the top off $S_0$ the factors have unramified line supports.
There the untwisted pair polynomial has degree
$\sum_{i,j}\min(l_i,h_j)$, now counting the blocks upstairs.

By \eqref{eq:first-shape} this is the number of segments of the
weak tensor counted with rank repetitions. Each
segment contributes at most one to the standard degree and
only a segment on an unramified line contributes at all.
Equality forces every center to be an unramified line.
Thus the product has Iwahori invariants as well, and is
spherical at nonsplit places since the factors are. The length lists are unchanged,
so the flag criterion following \eqref{eq:weighted-hook}
supplies the hook for every indicated pair of invariant
parahorics.
\end{proof}

Accordingly, relative to the geometric theorems the existence
of the initial products alone implies even the original
parahoric version of (WT). The statement concerns every
pair at the chosen weights. It gives no way to infer
existence for a family from a single pair.

\subsection{The full tensor parameter of a regular product}
\label{sec:point-strong}

\sectionopening{In this subsection, we combine the segment lengths
of Theorem~\ref{th:first-shape} with the full local comparison
of Theorem~\ref{th:point-full} to identify the tensor parameter
of a weak product of the two regular tests at every place.}

For an isobaric sum $X$ write $\mathcal D_v(X)$ for
the direct sum of the actual local parameters, with the
quotient convention of Theorem~\ref{th:llc}. Its finite
Weil action after forgetting $N$ will be denoted
$\mathcal U_v(X)=\mathcal W_{F_v}(D_v(X))$. Thus both
symbols retain multiplicities. The correspondence here
can be taken throughout from
Theorem~\ref{th:point-correspondence} and the block
calculation in Section~\ref{sec:llc}.

\begin{theorem}\label{th:point-strong}
Let $P,Q$ be conjugate self-dual cuspidal representations over a CM field
$F$ of distinct odd prime ranks $p=2n+1$, $p'=2n'+1$,
with the respective centered weights of
Section~\ref{sec:wild-auxiliary-tensor} and
$d'_\phi\ge p d_\phi$ everywhere. At one common split
finite place $u$ suppose they have the distinguished types of
that section up to unramified twists. For any isobaric
weak tensor $A$ of $P,Q$, allowing arbitrary real shifts,
$A$ is one conjugate self-dual unitary cuspidal representation of algebraic
infinitesimal character, supercuspidal at $u$. At
\emph{every} place
\begin{equation}\label{eq:point-strong}
            \mathcal D_v(A)\simeq
                   \mathcal D_v(P)\otimes\mathcal D_v(Q).
\end{equation}
\end{theorem}

\begin{proof}
We recall the orbit argument so as to specify the local
conclusion at $u$. After the unramified extension of
degree $N=pp'$ the two supports are unitary lines in orbits
of sizes $p,p'$. The lists are inflated by norms from
their respective degree-$p$ and degree-$p'$ subfields.
Their products form a free orbit. A nonidentity stabilizer
would contain an element of prime order, moving just one
entry of a pair, which cannot preserve the product.

The distinctness in each list survives the further
norm because the extension is unramified and the norm
is onto on units. Realize both local steps by global cyclic
extensions of the indicated prime degrees as in
Section~\ref{sec:wild-auxiliary-tensor}. The extension at
$u$ has full degree, so there is one place above $u$.
By \eqref{eq:two-line-support} the support of the product
upstairs is exactly that orbit. Each original support
entry contributes a nonempty invariant submultiset,
by \eqref{eq:point-res} applied twice and normality of the
local extension. Transitivity with multiplicity one permits
just one entry. Thus $A$ is cuspidal and $A_u$ supercuspidal.
Its real shift is zero by Theorem~\ref{th:first-shape}.
The good roots and cuspidal strong multiplicity one give
$A^c\simeq A^\vee$.

At a complex place the character comparison of
Section~\ref{sec:paired-conductors} applies to these two
tests. Indeed the finite twisted gamma identities needed
there hold by Theorem~\ref{th:first-shape}. Varying the
angular twists individually therefore gives exactly
the product inducing list, with angular integers
\[
       2(d_\phi i+d'_\phi j),\qquad
                -n\le i\le n,\quad -n'\le j\le n'.
\]
This proves \eqref{eq:point-strong} at infinity.
The integers $d_\phi i+d'_\phi j$ are distinct, since
$(p-1)d_\phi<d'_\phi$. In decreasing order, subtracting
the rank-$N$ half sum of positive roots gives a dominant
integral list. The conjugate list has the corresponding
opposite exponents. This proves the required algebraicity
in exactly the infinitesimal character convention of
Theorem~\ref{th:point-patch}.

Fix a finite $v$ and choose $\ell$ away from both $v$ and
$u$. Put $b=(p-1)(p'-1)/2$ and write $\epsilon_\ell$
for the cyclotomic character. By the degree-one density
argument and $t_N=t_p+t_{p'}+b$,
\[
 R_A\simeq
   (R_P\otimes R_Q\otimes\epsilon_\ell^{-b})^{\rm ss}.
\]
Indeed $\epsilon_\ell(\Phi)=q^{-1}$, so the factor gives
exactly $q^b$ at good primes. The left side is irreducible
at the global level by the place $u$. Hence the tensor on
the right is already irreducible, and we can remove the
semisimplification.

Proposition~\ref{prop:monodromy}
commutes with tensor products, since the two nilpotents
in separate factors commute and their exponentials multiply.
Frobenius semisimplification does too by multiplying the
commuting semisimple and unipotent parts in separate
factors. Apply Theorem~\ref{th:point-full} to the three
cuspidal representations. The common $\nu^{-t_N}$ cancels, giving
\eqref{eq:point-strong} at $v$. The freedom to choose
$\ell$ proves it at all finite places.
\end{proof}

\subsection{Essential conjugate duality and descent of the attachment}
\label{sec:point-descent}

\sectionopening{In this subsection, we allow a character in the
conjugate self-duality relation. Corollary~\ref{cor:point-polar-step}
gives a trace criterion for descent of conjugate self-duality. We
treat tensor products in Corollary~\ref{cor:point-tensor-step}.}

We use the definition of regular algebraic essentially
conjugate self-dual cuspidal representations in
Section~\ref{sec:wt-descent}. The following construction
in the presence of a discrete-series component is independent
of the general attachment invoked there.

\begin{theorem}\label{th:point-essential}
Let $F$ be CM and $\pi$ a cuspidal representation over $F$ of rank $n$
with algebraic infinitesimal character,
\[
         \pi^\vee\simeq\pi^c\otimes(\chi\circ N_{F/F^+}),
\]
where $\chi$ is a Hecke character of $F^+$ and
$\chi_v(-1)$ is independent of the real place. Assume
$\pi_y$ essentially square integrable at some finite
place $y$. Write $\pi=\pi^{\rm u}|\det|^t$, with $t$
real and $\pi^{\rm u}$ unitary. Then $2t\in\Z$ and
$\pi^{\rm u}$ is tempered at every place.

For every
$\ell,\iota$ there is a unique continuous semisimple
$R_\pi$ of dimension $n$ up to isomorphism with the
normalized good traces \eqref{eq:first-good} for $a=1$.
At every finite $v\nmid\ell$ the local parameter is
\begin{equation}\label{eq:point-essential}
    \iota\,\WD^{\rm F\text{-}ss}(R_\pi|_{G_{F_v}})
        \simeq \mathcal D_v(\pi)\otimes\nu^{-t_n},
\end{equation}
pure of weight $n-1-2t$. Here $\mathcal D_v$ denotes the
parameter formed using $\mathcal W_{F_v}$ on supercuspidal
centers and the centered strings $S_s$ on the blocks.
\end{theorem}

\begin{proof}
At a complex place write the inducing characters as
$\chi_{h_i,u_i}$ in the notation of
Section~\ref{sec:paired-conductors}. The numbers
$u_i\pm h_i/2$ lie in $t_n+\Z$ by algebraicity. In
particular $u_i$ is real and $2u_i$ is integral.
For $\pi^{\rm u}$ the exponents are $u_i-t$,
of absolute value strictly less than $1/2$ by
Lemma~\ref{lem:swap}. The list for the unitary
representation agrees with its Hermitian dual, which
keeps the angular integer and negates this real
exponent. Thus each $u_i$ is paired with $u_j=2t-u_i$
having $h_j=h_i$. Then $u_i-u_j$ is integral of
absolute value less than one. Hence $u_i=u_j=t$.
This proves the assertions at infinity.

Let $\omega$ denote the central character of $\pi$.
Evaluating $\omega\omega^c=(\chi\circ N_{F/F^+})^{-n}$
at a complex place gives $\chi_v(x)=x^{-2t}$ on
$x>0$ at the real place below. Indeed the $n$-th
powers agree and $\R_{>0}$ is connected. Let $\delta$
be the quadratic Hecke character of $F^+$ for $F/F^+$.
Choose $e\in\{0,1\}$ so that
$\chi_v(-1)(-1)^e=(-1)^{2t}$ at every real place.
Choose one embedding from each complex pair. There is
an algebraic Hecke character $\lambda$ of $F$ with
\[
       \lambda|_{\A_{F^+}^\times}=\chi\delta^e,\qquad
       \lambda_\phi(z)=z^{-2t}
\]
in the chosen orientations. We include the extension
argument.

Divide the prescriptions by the restriction
and infinity components of $|\cdot|_F^{-t}$, respectively.
They become unitary and agree on the real infinite
components. On the finite units of $F$ take a
conjugation-stable open subgroup $U$ containing no
nontrivial global root of unity, whose intersection
with the finite units of $F^+$ is in the kernel of the
unitary prescription. Require triviality on $U$.
In a relation with a principal element $a\in F^\times$
the finite component of the real id\`ele is $a u$ for
some $u\in U$, after inversion if necessary.

Then
$a/a^c=u^c/u$ is a global unit of absolute value one
at every embedding, hence a root of unity by
\cite[Prop.~5.12, proof]{Milne}. It belongs to $U$,
so $a\in(F^+)^\times$. The relation is respected by
the character law over $F^+$ and agreement at infinity.
The prescribed subgroup has finite index by ray class
finiteness. Extend by taking roots for successive
coset generators and restore the removed norm power.
This proves the claim, including continuity since $U$
is open in the finite id\`eles.

Now $\lambda\lambda^c=\chi\circ N_{F/F^+}$ since
$\delta$ kills norms. Consequently $\Pi=\pi\otimes\lambda$
is conjugate self-dual. It is unitary, has algebraic
infinitesimal character by the integral shift at infinity
and is square integrable modulo center at $y$. Apply
Theorem~\ref{th:point-ds}. The unitary character
$\lambda|\cdot|_F^t$ relates $\Pi$ to $\pi^{\rm u}$,
proving temperedness. Put
\[
                    R_\pi=R_\Pi\otimes r_\ell(\lambda)^{-1}
\]
using the character construction in
Proposition~\ref{prop:multiple}. At every $v\nmid\ell$
that character restricts under $\iota$ on the Weil group
to $\lambda_v\circ a_{F_v}$, including on units.

Indeed the correction at the coefficient places in the
id\`ele formula is trivial on this local factor. Thus
\eqref{eq:point-essential} follows by the twist rule.
The inverse character has geometric Frobenius modulus
$q_v^{-t}$, proving the weight assertion. Uniqueness
by density removes any dependence on the choices of
orientations or extension of the character.
\end{proof}

\begin{theorem}\label{th:point-step}
Let $E/F$ be a cyclic extension of CM fields of prime
degree. Fix $\ell,\iota$, an integer $m$ and a continuous
rank-$n$ representation $R$ of $G_F$ whose restriction
to $G_E$ is irreducible. Suppose $A_E$ is a cuspidal representation over
$E$ of algebraic infinitesimal character with an
essentially square-integrable component at a finite
place. Suppose that for a Hecke character $\chi$ of $F^+$
with common real sign,
\[
 A_E^\vee\simeq A_E^c\otimes(\chi\circ N_{E/F^+}).
\]
At almost all finite places $w$ of $E$ assume that
$R|_{G_E}$ has roots $q_w^{t_n+m}s_w(A_E)$ at
every geometric Frobenius lift at $w$.

Then there is a unique cuspidal descent $A$ with
\[
                  R\simeq R_A\otimes\epsilon_\ell^{-m}.
\]
It is essentially conjugate self-dual with multiplier
induced from $F^+$ of the same real sign, and is
essentially square integrable below the indicated place.
At all finite places where the extension is unramified
and the components above are spherical, the component
of $A$ is spherical. These assertions allow residue
characteristic $\ell$ at any of the specified places.
\end{theorem}

\begin{proof}
At good places the roots are invariant under
$\Gamma=\Gal(E/F)$ by conjugation inside $G_F$.
Strong multiplicity one gives invariance of $A_E$.
Use \cite[Ch.~3, Thms.~4.2(d) and 5.1,
pp.~202,212--213]{AC} on the unitary part, restoring
the real shift. Obtain a cuspidal descent $D$ unique
up to a character of $\Gamma$ viewed as a Hecke
character by geometric reciprocity. Its infinity lists
are the same under the extended embeddings.

We justify the discrete-series hypothesis downstairs.
By strong cyclic lifting the support over each finite
place is the lift of the support below. In the unitary
parts replace each segment $[\rho,s]$ below by
$[\rho',s]$ for the entries $\rho'$ of the cyclic lift
of $\rho$. The real exponent of the center is unchanged
by Lemma~\ref{lem:B} and unitary lifting of unitary
supercuspidals \cite[Ch.~1, Thm.~6.2 and Lemma~6.10]{AC}.

The resulting lists are unlinked by the strict center
bound, have the required support, and hence are the
actual segments by uniqueness of the generic constituent.
This includes the identity lift at a split place.
Every original block contributes at least one block.
One block upstairs forces one downstairs. Restoring
the shift proves the assertion for $D$.

Both $D^\vee$ and $D^c\otimes(\chi\circ N_{F/F^+})$
lift to $A_E^\vee$ by their good roots. Their difference
is therefore a character $\theta$ of $\Gamma$.
More precisely,
\[
        D^\vee\simeq
               D^c\otimes(\chi\circ N_{F/F^+})\otimes\theta .
\]
Complex conjugation commutes with $\Gamma$, since any
embedding of CM fields commutes with conjugation.
Thus $E=FE^+$ and restriction identifies $\Gamma$ with
$\Gal(E^+/F^+)$. By reciprocity and the norm diagram
\cite[Ch.~V, proof of Prop.~5.2, p.~178]{CFT},
$\theta=\theta^+\circ N_{F/F^+}$ with $\theta^+$
trivial at the real places since $E^+$ is totally real.
Thus Theorem~\ref{th:point-essential} applies to $D$
with $\chi\theta^+$, also for a quadratic step.
It applies to $A_E$ with $\chi\circ N_{E^+/F^+}$.

Set $S=R_D\otimes\epsilon_\ell^{-m}$. By the good
power rule and density, $S|_{G_E}\simeq R|_{G_E}$.
We used preservation of semisimplicity on restriction
to finite index as proved for \eqref{eq:point-top-ss}.
Schur's lemma gives one dimension for
$\operatorname{Hom}_{G_E}(R,S)$. Its action
$f\mapsto S(g)fR(g)^{-1}$ is a character $\xi$ of
$\Gamma$. Therefore $S\simeq R\otimes\xi$.
With $\xi$ also denoting the corresponding finite
Hecke character put $A=D\otimes\xi^{-1}$.
This is still a descent. Its multiplier has been
modified by $\xi\xi^c$, again induced from $F^+$
with trivial real components. The good roots give
the desired isomorphism by density and uniqueness.
Conversely those roots determine $A$ by cuspidal
strong multiplicity one.

Finally take any auxiliary coefficient prime distinct
from the residue characteristic of a given finite
place $v$ of $F$. For the attachments with this
coefficient prime we have
$R_A|_{G_E}\simeq R_{A_E}$ by the same comparison
of good roots. Theorem~\ref{th:point-essential}
and restriction of local parameters identify the
normalized parameter upstairs with the restriction
of the one downstairs. For an unramified extension
the inertia groups agree and restriction preserves
the nilpotent up to nonzero scaling. Sphericity
upstairs forces trivial inertia and zero nilpotent
downstairs. By the block rule this gives sphericity
of $A_v$, including when $v\mid\ell$.
\end{proof}

\begin{corollary}\label{cor:point-polar-step}
In Theorem~\ref{th:point-step} suppose $A_E$ is
conjugate self-dual and put $e=t_n+m$. Assume that
for a lift of complex conjugation $c$ and all $g\in G_F$
\begin{equation}\label{eq:point-tr-pol}
   \epsilon_\ell(g)^{2e}\tr R(cgc^{-1})=\tr R(g^{-1}).
\end{equation}
Then the selected descent $A$ is itself conjugate
self-dual. If the specified discrete-series place of
$A_E$ is away from $\ell$, the restriction irreducibility
hypothesis may be dropped. Thus in odd rank the result
applies to every integer $e$, with a single finite
supercuspidal place away from $\ell$ and the prescribed
good roots.

There is no condition on the weight being
zero or the coefficient places splitting.
\end{corollary}
\begin{proof}
Take $\chi=1$. When the indicated place is away from
$\ell$, the good traces and density identify the
semisimplification of $R|_{G_E}$ with
$R_{A_E}\otimes\epsilon_\ell^{-m}$. This is irreducible
by Corollary~\ref{cor:point-every} and
Theorem~\ref{th:point-ds}, so the restriction itself
is irreducible. Apply Theorem~\ref{th:point-step}.
For a good geometric Frobenius $g$ at $v$, conjugation
by $c$ gives one at $v^c$. Apply \eqref{eq:point-tr-pol}
also to every positive power of $g$. The common factors
$q_v^{-ej}$ at the $j$-th power cancel and the resulting
power sums identify the spherical lists of $A^c$ and
$A^\vee$. This proves the claim by strong multiplicity
one.
\end{proof}

\proofstep{An odd-rank formula by determinants}
There is even a direct formula for the desired descent
in odd rank. Let $D^\vee\simeq D^c\otimes\theta$
as in the proof with $\chi=1$ and put
\[
    U=\det R\,\epsilon_\ell^{en},\qquad
    \kappa=r_\ell(\omega_D)U^{-1}.
\]
The central character is algebraic because the sum of
the coordinates of the half sum of positive roots is
zero. The normalized determinants at good places over
$E$ give $\kappa|_{G_E}=1$. Equation~\eqref{eq:point-tr-pol}
applied to powers gives $UU^c=1$.

Thus as characters
of $\Gamma$, which are invariant under $c$, we have
\[
   \kappa^2=\kappa\kappa^c=\theta^{-n},\qquad
   \lambda=\kappa^{-1}\theta^{-t_n},\qquad
   \lambda^2=\theta,\qquad \kappa\lambda^n=1 .
\]
Here the middle expression defines $\lambda$. The
last two identities follow from $n-2t_n=1$ and
$\kappa\lambda^n=\kappa^{-2t_n}\theta^{-nt_n}$.
So $D_0=D\otimes\lambda$ is a conjugate self-dual
descent with $r_\ell(\omega_{D_0})=U$. This works
also when $\Gamma$ has order two, in which case
it forces $\theta=1$.

Indeed $S_0=R_{D_0}\otimes\epsilon_\ell^{-m}$ has
the same determinant as $R$ by the good roots and
density. It also satisfies \eqref{eq:point-tr-pol} by
conjugate self-duality at good primes and density.
As before $S_0\simeq R\otimes\xi$ for a character of
$\Gamma$. Determinants give $\xi^n=1$. Comparing the
two trace polarizations gives $R\simeq R\otimes\xi^2$
by semisimplicity and $\xi^c=\xi$. Any such
intertwiner is scalar on the irreducible restriction,
so $\xi^2=1$. Since $n$ is odd this forces $\xi=1$.
In particular $A=D_0$.

In the supercuspidal case the
formula needs only the good attachment of
Theorem~\ref{th:point-patch}, if restriction
irreducibility is assumed. Spherical descent at an
unramified step follows there already from
\eqref{eq:point-res}. Trivial smooth inertia upstairs
gives trivial smooth inertia downstairs, and two
support lines differing by the norm would still
differ by the norm upstairs. Thus the unramified
principal series downstairs is unlinked and spherical.

\begin{corollary}\label{cor:point-tensor-step}
In Proposition~\ref{prop:wt-descent} assume in addition
that $\pi,\pi'$ and $A_1$ each have an essentially
square-integrable component at some finite place, which
may be different for the three cuspidal representations. Then the conclusion
follows using Theorem~\ref{th:point-essential} for the
three attachments, without the general Galois attachment
of Section~\ref{sec:wt-descent}.
\end{corollary}
\begin{proof}
Use $R$ of that proposition with the attachments just
constructed. Since $t_N=t_m+t_{m'}+k$, the good
roots over $F$ are the products times $q_v^{t_N}$.

For $A_1$ its given restriction identity gives the
same rule over $E$ with both given lists raised to
the appropriate residue degree. Thus the good roots
and strong multiplicity one give
$A_1^\vee\simeq A_1^c\otimes(\chi\circ N_{E/F^+})$
for $\chi=\chi_\pi\chi_{\pi'}$.
Apply Theorem~\ref{th:point-step} with its integer
shift zero. The resulting $A$ has precisely the required
good product roots after removal of $q_v^{t_N}$ and
the desired attachment.
\end{proof}

\begin{theorem}[Descent in both parities]\label{th:point-both}
Let $E/F$ be a tower of cyclic extensions of prime
degree of CM fields. Let $\pi,\pi'$ be RAECSDC cuspidal representations
of ranks $m,m'$ over $F$. Suppose that each has an
essentially square-integrable component at some finite
place. Write $N=mm'$ and put
\[
 h=\frac{(m-1)(m'-1)}2,\qquad
 b=\lfloor h\rfloor,\qquad \delta=h-b .
\]
Thus $\delta=1/2$ if both ranks are even and $\delta=0$
otherwise. Suppose that an isobaric weak tensor $A_E$
of the lifts of $\pi,\pi'$ is a single cuspidal representation with an
essentially square-integrable component at a finite place.
Assume that at each embedding the $N$ sums of the
infinitesimal coordinates of the two factors are distinct.
Equivalently, $B_E=A_E|\det|_E^\delta$ has algebraic
infinitesimal character.

Then there is a unique cuspidal weak tensor $A$ over $F$.
It lifts to $A_E$ along this tower. Writing $B=A|\det|_F^\delta$,
one has $B$ RAECSDC with a finite essentially
square-integrable component and, for every coefficient choice,
\begin{equation}\label{eq:point-both}
          R_B\simeq R_\pi\otimes R_{\pi'}\otimes
                         \epsilon_\ell^{-b}.
\end{equation}
At every place $v$ of $F$ one has
$\mathcal D_v(A)\simeq\mathcal D_v(\pi)\otimes
\mathcal D_v(\pi')$. No irreducibility condition on the
restricted Galois tensor is required.
\end{theorem}

\begin{proof}
First remove the real central shifts $t,t'$ of the
two factors. Strong cyclic lifting of the unitary parts
gives unitary isobaric sums at every stage with the
power rule for good roots and the original components
at every extended complex place
\cite[Ch.~3, Thms.~4.2, 5.1]{AC}. These sums are
tempered at every finite place by
Theorem~\ref{th:point-essential} and the local lifting
rule for strings in Theorem~\ref{th:point-step}.
The real shift of $A_E$ is $t+t'$ by the absolute
value of its central character at a single good place.

Consequently the argument for twisted finite factors in
Theorem~\ref{th:first-shape} applies to these two sums
and the unitary part of $A_E$. The archimedean comparison
in Section~\ref{sec:paired-conductors} then gives exactly
the product of the inducing characters at each complex
place. Indeed the unitary factors have all radial exponents
zero, and those of the unitary product have real parts of
absolute value less than $1/2$. These are the bounds needed
to separate the zero multisets in that proof. Restore the
shifts. This already proves the local identity at infinity
upstairs.

At an embedding the coordinates of $B_E$ are thus
$a_i+a'_j+\delta$, where $a_i\in t_m+\Z$ and
$a'_j\in t_{m'}+\Z$ are the original coordinates.
Since
\[
       t_m+t_{m'}+\delta=t_N-b ,
\]
they lie in $t_N+\Z$. They are the coordinates of an
algebraic infinitesimal character exactly when distinct.
In descending order subtraction of the half sum of
positive roots then gives a dominant integral weight.
This proves the equivalence at both embeddings of each
complex place. In particular repeated coordinates cannot
be separated by changing the character twist.

Take $\chi=\chi_\pi\chi_{\pi'}|\cdot|_{F^+}^{-2\delta}$.
It has a common sign at all the real places. By the
power rule and cuspidal strong multiplicity one,
\[
              B_E^\vee\simeq B_E^c\otimes
                           (\chi\circ N_{E/F^+}).
\]
Choose $\ell$ different from the residue characteristic
of the indicated discrete-series place of $B_E$.
Put $S=R_\pi\otimes R_{\pi'}\otimes\epsilon_\ell^{-b}$.
At every geometric Frobenius lift at a good place $w$
of $E$ above $v$, the roots of $S|_{G_E}$ are
\[
     q_w^{t_m+t_{m'}+b}
       \big\{(\alpha_i\beta_j)^{f(w/v)}\big\}_{i,j}
        =q_w^{t_N}s_w(B_E),
\]
where $\alpha_i,\beta_j$ are the good roots over $F$.

Indeed $t_m+t_{m'}+b=t_N-\delta$. The semisimplification
of this restriction is $R_{B_E}$ by density. The latter
is irreducible by Theorem~\ref{th:point-essential} and
the discrete-series place. A direct sum decomposition
would split the single local string into two nonzero
summands, contradicting irreducibility of its kernel
of monodromy. Thus the restriction itself is irreducible.

At each intermediate field $K$ the restriction $S|_{G_K}$
is likewise irreducible. Apply Theorem~\ref{th:point-step}
at the last step with integral shift zero. At the new
level the good roots are exactly the same formula with
$K$ replacing $E$. They give the required polarization
by $\chi\circ N_{K/F^+}$ again by strong multiplicity
one. Thus this procedure iterates regardless of the
individual descent characters. We reach $B$ over $F$
with $R_B\simeq S$. Untwist by $|\det|_F^{-\delta}$.
The good roots give the weak tensor assertion and
cuspidal strong multiplicity one gives uniqueness.

For any other coefficient choice the good roots of
$B$ give \eqref{eq:point-both} after semisimplification.
The right side is already semisimple by Chevalley's
theorem \cite[assertion~(*), p.~513]{SerreTensor}
for two finite-dimensional semisimple representations
of a group in characteristic zero. For the infinite
components use the computation upstairs and splitting
at infinity. At any finite $v$ choose coefficients
of different residue characteristic. Apply
\eqref{eq:point-essential} to the three attachments
in \eqref{eq:point-both}. The compatibility with
tensor products used in Theorem~\ref{th:point-strong}
gives
\[
 \mathcal D_v(A)\otimes\nu^{\delta-t_N}
   \simeq \mathcal D_v(\pi)\otimes\mathcal D_v(\pi')
                              \otimes\nu^{-t_m-t_{m'}-b}.
\]
The two powers agree, as required.
\end{proof}

\paperpart{Hecke algebras and patching}\label{part:hecke}

\section{A finite Hecke criterion for each prepared pair}
\label{sec:finite-wt}

\sectionopening{In this section, we reduce weak product existence to a
calculation with finitely many Hecke operators. We use the regular
local comparison in Theorem~\ref{th:point-strong}.}

We now reduce the weak product problem for fixed prepared
representations to the vanishing of one determinant on a finite space
of forms on a definite unitary group. The test set is chosen
before choosing any candidate for the product. Only the first
spherical Hecke operator at places of absolute degree one is
needed. This is a reduction of an existence problem. Finiteness
of each test does not imply that all the determinants vanish.

\subsection{The prescriptions at the three protected places}

\sectionopening{In this subsection, we specify the local
representations at three places and determine the corresponding Galois
conditions in Lemma~\ref{lem:product-galois}.}

Fix a field $F$ of Section~\ref{sec:wild-auxiliary-tensor}.
In particular $F=F^+B$ with $B$ imaginary quadratic and
$[F^+:\Q]$ even. Use two odd primes $p<p'$ and put
\[
                 N=pp',\qquad k=(p-1)(p'-1)/2 .
\]
Choose as the common half-set of the initial two types three
places over separate rational primes $q$ split completely in
$F$ as in Lemma~\ref{lem:marked-choice}, avoiding the given
finite set. Take the nine primes $q,r,r'$ in the three triples
pairwise distinct. Use the simultaneous distinguished types with
\[
                   r>(4N)^{p-1},\qquad r'>(4N)^{p'-1}.
\]
Write $S_0$ for these places and their conjugates.

Keep these
choices under the towers of Corollary~\ref{cor:prepared-pairs},
using all copies of the marked pairs, and now denote the top
field by $F$ again. Over a fixed maximal tower let $P,Q$ be
the two lifted tests of ranks $p,p'$. They are unitary
conjugate self-dual cuspidal representations, spherical at inert places and with
Iwahori fixed vectors off $S_0$. At every copy of every
marked place they have the specified two supercuspidal
classes up to unramified twists.

Their angular lists are
centered as below, with positive integral steps satisfying
$d_\phi=d_{\bar\phi}$, $d'_\phi=d'_{\bar\phi}$ and
$d'_\phi\ge p d_\phi$. We also allow an initial pair already
satisfying all these conditions. We call such a pair prepared
in this section. Fix throughout a common prime $\ell$
different from all nine $q,r,r'$ for cohomological comparison.

\begin{lemma}\label{lem:product-marking}
At every marked pair the two local types determine, independently
of the unramified twists, a supercuspidal class $\beta$ of rank
$N$ up to unramified twist. After successive unramified
extensions of degrees $p$ and $p'$, of total degree $N$,
its lift has the product orbit of character lines, up to a common
unramified twist. Every isobaric weak tensor of $P,Q$ is a
unitary cuspidal representation with this local class up to unramified twist.
\end{lemma}

\begin{proof}
Work at one representative $v$ of the pair. Let $L/F_v$ be
unramified of degree $N$. Pull the two local orbits to $L$
by the respective norms. Each orbit retains its distinct
unit restrictions. The $N$ products have pairwise distinct
unit restrictions since the two character orders $r,r'$
are distinct primes. Frobenius permutes them in one cycle,
since $p,p'$ are coprime.

For existence of a local model realize the two unramified
prime extensions as the completions of two cyclic extensions
of $F$ by Lemma~\ref{rank:prescribe}. Their compositum is
cyclic of degree $N$ with completion $L$ and only one place
above $v$. On this compositum take a finite-order Hecke
character with unit restriction at that place equal to that
of one product, using Lemma~\ref{lem:char}. Induce down in
the two prime steps \cite[Ch.~3, Thm.~6.2, pp.~215--217]{AC}.

Use induction of unitary isobaric sums as in Lemma~\ref{lem:adjoint}.
The lift back to the top is the isobaric sum of all conjugates of
the character, by the same good-place calculation and
multiplicity one. At $L$ this gives the indicated product
list up to a common unramified twist, since unramified
characters are invariant under the Galois group.

Each support entry at $v$ contributes a nonempty invariant
submultiset of that orbit after lifting. Indeed the first
lift is invariant under its Galois group, and the next
lift carries conjugate entries to conjugate multisets.
Indeed transport by an isomorphism of extensions preserves the
cyclic character identity. Uniqueness on tempered blocks gives
equivariance there, and real twists and ordered quotients commute
with transport \cite[Ch.~1, Def.~6.1, Thm.~6.2 and \S6.4,
pp.~51--54, 59--60]{AC}.
This gives invariance under the whole cyclic group at the
top, since all lifts of the first-step automorphisms are
allowed and the second-step lifts are invariant under its
kernel. One orbit of distinct lines permits just one entry at $v$,
so the induced representation is cuspidal with a supercuspidal
component $\beta$.

For an arbitrary weak product of $P,Q$,
lift both factors and the proposed product along the same
tower. Equation~\eqref{eq:two-line-support} gives the product
list at $L$. The same invariant submultiset argument proves
cuspidality and the singleton assertion. For this single
cuspidal representation $A$ the good roots identify the central character
\[
                  \omega_A=\omega_P^{p'}\omega_Q^p
\]
by strong multiplicity one in rank one. It is unitary.
Any real shift $a$ of a unitary cuspidal representation in rank $N$
would give absolute central character $|\cdot|^{Na}$,
so $a=0$. This proves unitarity without any
temperedness assertion about the product.

An unramified twist at the top lifts from an unramified
character below (take an $N$-th root of its value at a
uniformizer). After such a twist two candidate singletons
have lifts meeting at the top. By Lemma~\ref{lem:B} at the
second step the intermediate entries differ by an unramified
character, which again lifts from the bottom; then the
first-step lifts meet, and Lemma~\ref{lem:B} identifies the
bottom singletons up to unramified twist. This proves the claimed uniqueness.
At the conjugate place take the transported dual, which has
the required orbit since lifting preserves duals.
\end{proof}

\begin{lemma}\label{lem:product-galois}
Let $A$ be a cuspidal representation of rank $N$ satisfying the hypotheses of
Proposition~\ref{prop:definite-pair} and having the types of
Lemma~\ref{lem:product-marking} at the marked places. It need
not be a weak tensor. Fix a prime $\ell$ distinct from all the
chosen $q,r,r'$. Then the cohomology representation furnished
by Proposition~\ref{prop:sch-sph} is a direct sum of copies
of an irreducible representation $r_A$ of dimension $N$.
In particular $r_A$ is unramified wherever $A$ is spherical
away from $\ell$, with geometric Frobenius roots the spherical
roots times $q_v^{(N-1)/2}$.
\end{lemma}

\begin{proof}
Use the proof of Theorem~\ref{th:marked-irr} through its inertia
comparison. We give the changes needed in composite rank.
Choose a marked place and a second protected pair. In a
quadratic step completely splitting these pairs protect one
copy of each. At a spare copy of the first place prescribe
unramified extensions of degrees $p$ then $p'$, keeping the
protected places completely split. The lifts stay cuspidal,
with the two protected components unchanged, and are
spherical at inert places.

At the selected top completion the
support is the full orbit of $N$ unitary lines, up to a unitary
unramified twist, by the assumed type. The twist is unitary
by the product of absolute values of the central characters,
or by tempered lifting. These lines are pairwise distinct
on units and their normalized induction is irreducible.

The comparison with multiplicities in the first paragraph
of the proof of Theorem~\ref{th:sph-to-par}, obtained from
Proposition~\ref{prop:cm-T} and Theorem~\ref{th:ps-compat},
thus gives the inertia characters
there, with a common repetition equal to the cohomology
multiplicity. Only the principal-series comparison is
needed, without the later bound on $\ell$ for a parahoric
estimate. Here the two protected pairs make the prescribed
place available for the principal-series comparison and the
chosen rational prime splits in $B$. Proposition~\ref{prop:sch-sph}
supplies the spherical comparisons in every field involved.

The trace restriction argument of Lemma~\ref{lem:first-follow}
brings this inertia calculation back down, since the extensions
at the selected place were unramified. More explicitly, after
multiplying each representation by the other's multiplicity
the semisimple global representations agree upon restriction
and semisimplification. Restriction to a finite-index normal
subgroup preserves semisimplicity by Clifford theory, and we
apply this at each cyclic step. Thus the original representation
has finite inertia there, with all $N$ characters repeated
its own multiplicity.

An inertia element $u$ can be chosen to give primitive values
$\zeta,\zeta'$ on the two initial characters, since the unit
orders are coprime. Its eigenvalues are
\[
                   z_{ij}=\zeta^{q^i}(\zeta')^{q^j},
           \qquad 0\le i<p,\quad 0\le j<p'.
\]
Arithmetic Frobenius permutes the eigenspaces transitively.
For two monomials of equal degree at most $2N$ in these
numbers, equality implies equality of the two prime-order
factors separately. By Lemma~\ref{lem:no-short} the exponent
arrays have equal sums in each index separately.

Consequently their weighted sums with weights $i+pj$ agree.
These weights are distinct and have minimum zero.
The perfect-power condition on characteristic polynomials
holds on all group elements by density from the degree-one
spherical places, as in Theorem~\ref{th:marked-irr}.
Theorem~\ref{th:global-power} now divides the common
multiplicity. The spherical conclusion is the one already
proved in Proposition~\ref{prop:sch-sph}.
\end{proof}

\subsection{An explicit finite set of degree-one places}

\sectionopening{In this subsection, we choose finitely many Frobenius
elements that determine the representations in Lemma~\ref{lem:product-galois},
using only places of degree one.}

We give the linear argument underlying the test. This is
Faltings' finite comparison method, as in
\cite[Lemma~7.2.1, p.~140]{AlpFalt}. We include the variant
where only a field containing the traces is bounded in advance.

\begin{lemma}\label{lem:falt-first}
Let $S$ be a finite set of finite places of a number field
$F$, including those above $\ell$. Let $n,D$ be positive
integers. Choose a finite set $\mathcal W$ of places of
absolute degree one outside $S$ such that for every Galois
extension $L/F$ unramified outside $S$ with
\[
                           [L:F]\le \ell^{2n^2D},
\]
every conjugacy class occurs as geometric Frobenius at some
member of $\mathcal W$. Such a set exists and one may omit
any further fixed finite set of places.

Suppose $R_1,R_2$ are continuous semisimple $\ell$-adic
representations of $G_F$ of rank $n$, unramified outside $S$.
Suppose the traces of both lie in a common finite extension
$E/\Q_\ell$ of residue degree at most $D$. If their traces
agree on $\mathcal W$, their characteristic polynomials agree
on all of $G_F$.
\end{lemma}

\begin{proof}
The field list is finite by \cite[Thm.~8.42, p.~151]{Milne}.
The degree-one density argument of Lemma~\ref{lem:first-follow}
gives the places. Write $R=R_1\oplus R_2$ and let $\mathcal A$
be the $\overline\Q_\ell$-span of all $R(g)$. This algebra
has dimension $b\le2n^2$ since its elements are block diagonal.
Its trace form $(X,Y)\mapsto\tr(XY)$ is nondegenerate. Indeed
by the algebra argument in Lemma~\ref{lem:matrix-separation} it
is a product of full matrix algebras, on which the form is
the sum of the ordinary trace forms with the positive integral
multiplicities of the simple constituents.

Choose a basis $R(g_i)$ of $\mathcal A$. Its trace Gram
matrix is invertible over $E$. Pairing $R(g)$ with the basis
and solving shows its coordinates lie in $E$ and are uniformly
bounded, since all the pairings are traces on a compact group.
Thus the $\OO_E$-span $\mathcal R$ of all $R(g)$ is contained
in a fixed multiple of $\OO_E^b$. It is a free module of rank
$b$, closed under multiplication and containing the identity.
The map $g\mapsto R(g)$ is continuous also in this lattice
by the coordinate calculation.

Write $\lambda$ for the maximal ideal of $\OO_E$.
The image in $(\mathcal R/\lambda\mathcal R)^\times$ has size
at most $\ell^{bD}$. Its fixed field, meaning the fixed field
of the kernel, is unramified outside $S$. Thus the images
of all conjugates of Frobenius elements at $\mathcal W$ give
every group image modulo $\lambda\mathcal R$. They span
$\mathcal R/\lambda\mathcal R$ and their lifts span $\mathcal R$
by Nakayama. The difference of the traces on the two blocks
vanishes on these lifts by the hypothesis and conjugacy
invariance, hence on every $R(g)$. Applying this also to powers
of $g$ proves the claim by Newton's identities.
\end{proof}

The reduction in this lemma takes place in the span of
the group image. Reducing the matrices in a larger order
can destroy precisely the spanning property used in the
argument.

\subsection{The finite spaces and their operators}

\sectionopening{In this subsection, we define the automorphic forms
and Hecke operators at the primes of Lemma~\ref{lem:falt-first}.
Lemma~\ref{lem:joint-degree} bounds the degree of the Hecke
field.}

Keep the prepared pair $P,Q$ and the three kinds of types above.
Let $R$ now denote a finite conjugation-stable set of split
places outside $S_0$ containing every nonspherical place of
either factor outside $S_0$. Use the standard definite unitary
groups of ranks $d=p,p',N$ over $F^+$. Specify the following
spaces of algebraic forms as in
Section~\ref{sec:pc-integral}.

At each complex place write the given angular lists as
$2d_\phi i$ for $-(p-1)/2\le i\le(p-1)/2$ and
$2d'_\phi j$ for $-(p'-1)/2\le j\le(p'-1)/2$.
For rank $N$ use the list
\begin{equation}\label{eq:target-angular}
                    2(d_\phi i+d'_\phi j)\qquad (i,j).
\end{equation}
The half-angles are distinct integers since
$d'_\phi\ge p d_\phi$. In each rank, order the half-angles
decreasingly and subtract $\rho$ to give the compact highest
weight. This is dominant integral by the gap of at least one,
and the list at the conjugate embedding has the required dual
weight by symmetry. Denote the resulting representation at
infinity by $V_d$.

At inert places use hyperspecial level. At the places below
$R$ use the standard Iwahori, and at the remaining places
away from the markings use the standard maximal compact.
At each marking choose first projection to the specified
member of the pair. In each rank take the prescribed unitary
supercuspidal representative $\beta_d$, using
Lemma~\ref{lem:product-marking} in rank $N$. Choose a unit
smooth vector $b$ of it and a principal congruence subgroup
fixing $b$ for the level.

At that place define
\[
  h_d(g)=\mathbf1_{\det g\in O^\times}
              \overline{\langle\beta_d(g)b,b\rangle},
\]
with inner product linear in the first variable.
These functions are compactly supported by supercuspidality
and the determinant restriction. They are bi-invariant under
the chosen levels. In the full space $H_d^0$ of forms with
the indicated infinite type and finite level, put $H_d$
equal to the image of the product of these convolution
operators over the markings. Write
$h_d^0=\max(1,\dim H_d^0)$.

These full spaces are finite dimensional by
Lemma~\ref{lem:defcompact}. Indeed evaluation on the finitely
many double cosets identifies them with a direct sum of
subspaces of $V_d^\vee$ fixed by finite stabilizers, as in
Lemma~\ref{lem:def-free}. The argument here allows nontrivial
finite stabilizers. The filtered space $H_d$ sees exactly
the cuspidal systems meeting the indicated local conditions,
with arbitrary unramified twists of the indicated types at
the markings. Indeed the local intertwining calculation in
the proof of Lemma~\ref{lem:nonempty} gives zero action of
$h_d$ outside the prescribed unramified twist class and
nonzero action on it.

Bi-invariance means this operator
factors through the level invariants with image in them.
Thus in the finite level space the local image is nonzero
exactly as asserted. A nonzero tensor product of these images
is available in every occurring representation of the specified
types. The exact passage in both directions between these
systems and the cuspidal representations of general linear groups is
Proposition~\ref{prop:definite-pair}. Its two supercuspidal
places and inert sphericity are part of the construction.

For every absolute degree-one place $w$ outside the markings,
$R$ and the places over rational primes ramified in $F$,
the rational prime splits in $B$, so $w$ is split over $F^+$.
Let $T_{d,w}$ be the spherical double coset with diagonal
$(\varpi_w,1,\ldots,1)$ in the split coordinate, normalized
as in \eqref{eq:sat}. At the conjugate place use the opposite
coordinate, hence the adjoint double coset by transpose
inverse. These commuting normal operators preserve all the
$H_d$, since they and their adjoints commute with the marking
operators. Their eigenvalues are
\[
                  \lambda_{\Pi,w}
                = q_w^{(d-1)/2}\sum_{\alpha\in s_w(\Pi)}\alpha
\]
for the corresponding cuspidal representations of general linear groups $\Pi$. In particular
the two given factors supply eigenvalues in $H_p,H_{p'}$.

We specify a bound before selecting any joint eigenvector in
rank $N$. Fix a common coefficient identification
$\iota:\overline\Q_\ell\to\C$. Choose a finite extension
$E_0/\Q_\ell$ defining the coefficient representations and
containing the images under $\iota^{-1}$ of the embeddings of
$F$. In algebraic bases such a field exists, as in
Lemma~\ref{lem:def-free}. The spaces $H_d^0$ and all $T_{d,w}$ have simultaneous
models over $E_0$: the finite stabilizers impose linear
equations with coefficients in the algebraic action on
rational matrices, and each Hecke operator is a finite sum
of right translates. No rational choice of the truncated
coefficients $h_d$ is needed.

\begin{lemma}\label{lem:joint-degree}
The eigenvalues of a simultaneous eigensystem in rank $d$
generate an extension of $E_0$ of degree at most $h_d^0$.
\end{lemma}
\begin{proof}
The commuting operators have a common eigenbasis after
extension of scalars. Their algebra is generated by finitely
many of them by finite dimensionality. Each eigenvalue is
algebraic, and every field embedding gives another joint
eigenstring on the full space, by conjugating the equations
for a nonzero eigenvector. Distinct embeddings give distinct
strings, of which there are at most $\dim H_d^0$ whenever the
space is nonzero. This proves the bound.
\end{proof}

\subsection{The determinant and the remaining existence question}

\sectionopening{In this subsection, we express the criterion of
Theorem~\ref{th:finite-positive} by a determinant and then by traces
of powers.}

Put
\[
 \begin{split}
    S &= S_0\cup R\cup
     \{w:w\mid\ell\ \text{or the rational prime below } w
                         \text{ ramifies in }F\},\\
    D &= [E_0:\Q_\ell]\,h_p^0h_{p'}^0 h_N^0.
 \end{split}
\]
Choose $\mathcal W$ by Lemma~\ref{lem:falt-first} for
$F,S,n=N,D$. Define the scalar and operator
\begin{equation}\label{eq:finite-positive}
 \begin{split}
   t_w&=q_w^k\lambda_{P,w}\lambda_{Q,w},\\
   \mathcal D_{P,Q}
      &=\sum_{w\in\mathcal W}
       (T_{N,w}-t_w\,1)^*(T_{N,w}-t_w\,1)
                               \quad\text{on }H_N .
 \end{split}
\end{equation}
The adjoint is for the positive definite inner product of
the compact quotient. The determinant on a zero space is one.

\begin{theorem}\label{th:finite-positive}
For the prepared pair $P,Q$ an isobaric weak tensor exists
if and only if
\[
                         \det\mathcal D_{P,Q}=0 .
\]
In particular the set of first Hecke operators used in the
test is independent of the proposed product. The same finite
set works for all initial pairs in $H_p,H_{p'}$ with the fixed
levels, infinite types and marking prescriptions.
\end{theorem}

\begin{proof}
Suppose first that a weak tensor $A$ exists. It is a unitary
cuspidal representation with the prescribed marked components by
Lemma~\ref{lem:product-marking}. At almost every place conjugate
self-duality of both factors gives equality of the spherical
polynomials for $A^c$ and $A^\vee$. Hence $A$ is conjugate
self-dual by cuspidal strong multiplicity one.
Theorem~\ref{th:first-shape} gives sphericity off $S_0\cup R$,
including every inert place. At $R$ both supports consist of
unramified lines by the Iwahori criterion of
Proposition~\ref{prop:pc-table}. Hence the product has that
property by \eqref{eq:two-line-support}, so has an Iwahori
vector by Section~\ref{rank:tower}.

The complex components have the product lists
\eqref{eq:target-angular} by the calculation with independent
angular twists in Section~\ref{sec:paired-conductors}.
Indeed the finite gamma equality used there holds for all
twists by Theorem~\ref{th:first-shape}, both factors have
radial exponents zero, and the product satisfies the strict
unitary bound. These are exactly the conditions used in the
angular calculation. Thus the descent of
Proposition~\ref{prop:definite-pair} provides a nonzero
eigenvector in $H_N$ after filtering. At each $w\in\mathcal W$
the spherical conclusion of Theorem~\ref{th:first-shape}
and the equality
\[
       (N-1)/2=(p-1)/2+(p'-1)/2+k
\]
give its eigenvalue $t_w$. Hence $\mathcal D_{P,Q}$ has a
nonzero kernel.

Conversely a nonzero kernel vector is an eigenvector with
each specified eigenvalue, by taking its inner product with
its image under the positive sum in \eqref{eq:finite-positive}.
Decompose the finite space into joint eigenspaces of the
spherical operators at split places outside $S$, and take a
nonzero component of the vector in one of them, supported on an
irreducible automorphic summand (the space is a finite sum of
such summands, and the marking filters preserve them). By
Proposition~\ref{prop:definite-pair}, ascent gives a unitary
conjugate self-dual cuspidal representation $A$ with this system, the prescribed
infinite type, and the specified supercuspidal classes at the
markings. It is spherical outside $S$. We must prove the weak
matching from the finite tests.

Use the two rank-$N$ representations
\[
       R_1=r_P\otimes r_Q\otimes\epsilon_\ell^{-k},
              \qquad R_2=r_A ,
\]
where $\epsilon_\ell$ denotes the cyclotomic character.
The first is supplied by Corollary~\ref{cor:marked-tensor}
using Proposition~\ref{prop:sch-sph}, the second by
Lemma~\ref{lem:product-galois}. They are semisimple and
unramified outside $S$. Their traces lie in a common field
of residue degree at most $D$. Indeed take the compositum
over $E_0$ of the three fields of eigenvalues bounded above.

At all degree-one places outside $S$ the spherical calculation
gives both traces in this field, since geometric Frobenius
acts on $\epsilon_\ell^{-k}$ by $q_w^k$. Conjugates of those
Frobenius elements are dense by the argument of
Lemma~\ref{lem:first-follow} and the field is closed in
$\overline\Q_\ell$. This proves the assertion for all group
elements. No bound on the fields of definition of the matrices
themselves is required.

The equality on $\mathcal W$ is exactly the equality of these
two traces. Lemma~\ref{lem:falt-first} gives equality of the
characteristic polynomials everywhere. Now use the spherical
comparison at every $w\notin S$, including the comparison for
primes nonsplit in $B$ in the proof of
Proposition~\ref{prop:sch-sph}.
The common factor $q_w^{(N-1)/2}$ cancels and the resulting
multiset for $A_w$ is the pairwise product list. This proves
the weak tensor assertion. All choices of places and upper
bounds used only the full spaces and the indicated arithmetic
data, proving uniformity for these levels.
\end{proof}

\begin{corollary}\label{cor:finite-moments}
Let $U_w=q_w^k T_{p,w}\otimes T_{p',w}$ on
$H_p\otimes H_{p'}$, and write $T_w=T_{N,w}$ on $H_N$.
The existence conclusion for every initial system in these
two spaces is equivalent to the following finite matrix
inequality. For every complex polynomial $f$ in variables
indexed by $\mathcal W$ of total degree at most $\dim H_N$,
\begin{equation}\label{eq:finite-moments}
 \tr\bigl(f(U)^* f(U)\bigr)
 \ \le\  (\dim H_p)(\dim H_{p'})
                \tr\bigl(f(T)^* f(T)\bigr).
\end{equation}
\end{corollary}
\begin{proof}
Both tuples are commuting normal operators.

If every joint
eigenvalue tuple on the left occurs on the right, every
squared modulus in the left trace is bounded by the right
trace before multiplication by the dimensions. This gives
the inequality. If some left tuple $u$ is missing, for each
distinct right tuple $t$ choose a coordinate $w(t)$ where
$u$ and $t$ differ. Take the product of
$X_{w(t)}-t_{w(t)}$ over these tuples, with empty product one.
Its degree is at most $\dim H_N$. It vanishes on the right
and has nonzero value at $u$, contradicting the inequality.
Theorem~\ref{th:finite-positive} identifies inclusion of
these finite sets with the desired conclusion.
\end{proof}

For example, in the monomial basis of the indicated degree,
the two matrices in \eqref{eq:finite-moments} have entries
$\tr((U^\alpha)^*U^\beta)$ and
$\tr((T^\alpha)^*T^\beta)$, respectively, with the dimension
factor on the latter. Here $\alpha,\beta$ are multi-indices.
The former trace factors as
\[
 \Big(\prod_w q_w^{k(\alpha_w+\beta_w)}\Big)
 \tr\big((T_p^\alpha)^*T_p^\beta\big)
 \tr\big((T_{p'}^\alpha)^*T_{p'}^\beta\big).
\]
The statement is that the difference of the two Hermitian
matrices, larger side first, is positive semidefinite.
For just one prepared pair the same criterion uses the rank-one
matrix $\overline{t^\alpha}t^\beta$ on the left and no dimension
factor on the right, by the same interpolation argument.

\proofstep{Scope of the reduction}
For the initial choice of types with these three markings,
Corollary~\ref{cor:prepared-pairs} and
Proposition~\ref{prop:vary-tower} apply to each original
enlarged pair. Over each maximal tower one may use
the determinant of Theorem~\ref{th:finite-positive} for that
pair. Necessity follows by lifting a weak tensor. Sufficiency
uses the products over the maximal towers to descend a weak
tensor, and then Corollary~\ref{cor:first-hook} supplies (WT)
for the original pair with its local requirements.

Thus for
this choice of initial types the determinant reduction
leaves the vanishing of the indicated determinants for all these
pairs and towers, with the steps chosen before the pairs and
above each prescribed lower bound. The uniform matrix test
on the entire two spaces is sufficient at a terminal level.
It may include additional systems which are not lifts of
the original pairs. Neither the number of terminal fields nor the levels away
from the markings is bounded here. For the markings of
Theorem~\ref{th:wt-test} and steps satisfying also
$p\nmid d_{\phi_0}$ and $p'\nmid d'_{\phi_1}$ for some
$\phi_0,\phi_1$, that theorem and cyclic lifting give the
individual vanishings for the initial pairs. This supplies
no uniform inequality for the extra systems.

\subsection{Descent from a single prepared field}\label{sec:one-prepared}

\sectionopening{In this subsection, we descend from one extension by
imposing a condition on the residue degree at one place.
Theorem~\ref{th:one-descent} gives the descent used in
Corollary~\ref{cor:one-determinant}.}

One can replace the collection of fields by \emph{one}
field for each pair. The proof follows the cyclic descent strategy of
\textit{constantterm} \cite{CT}. Instead of an attachment with all local
comparisons as in Section~\ref{sec:wt-descent}, we use an
attachment with multiplicity at good places. We use geometry
to identify the inertia at one marked place on the two factors
by Theorem~\ref{th:first-lines}. No compatibility at a ramified place is
required of the attachment to a candidate descent.

Write $K=K^+B$ for the initial CM field with $B$ imaginary
quadratic, $[K^+:\Q]$ even and $K/K^+$ unramified at
finite places. Take unitary conjugate self-dual cuspidal representations
$P_0,Q_0$ with the stated angular lists and step inequalities.
For descent it suffices to impose the simultaneous types at
\emph{one} marking $x$ over a rational prime $q$ with
$K_x=\Q_q$. Indeed $B_{x|_B}\subset K_x$ implies that
$q$ splits in $B$, hence every place of $K^+$ over $q$
splits in $K$. We impose no degree condition at the other
places of $K$ over $q$. The two unit orders are distinct
primes $r>(4N)^{p-1}$ and $r'>(4N)^{p'-1}$ with
$\operatorname{ord}_r(q)=p$ and
$\operatorname{ord}_{r'}(q)=p'$. There is no restriction
on the two cuspidal representations at inert places.
Fix $\ell\ne q$. The two initial test families and the
enlarged families with the three prescriptions are special
cases. We use geometric Frobenius for the comparisons.

\begin{lemma}\label{lem:one-anchor}
There is a continuous semisimple representation $S$ of $G_K$
of dimension $N$ with Frobenius roots at almost every $v$
equal, under $\iota$, to
\[
        q_v^{(N-1)/2}\alpha\beta,\qquad
        \alpha\in s_v(P_0),\quad\beta\in s_v(Q_0).
\]
At $x$ there are $u\in I_{K_x}$ and $w\in G_{K_x}$ such
that $S(u)$ has the $N$ distinct eigenvalues $z_{ij}$ of
Lemma~\ref{lem:product-galois} and $S(w)$ permutes their
lines transitively. In particular $S$ is irreducible upon
restriction to $G_L$ for any finite extension $L/K$ having
a place above $x$ with unchanged completion.
\end{lemma}

\begin{proof}
Only the selected completion enters the inertia computation.
For the global attachment we need splitting in $B$ at the
rational prime under a split discrete series place. This
weaker condition persists over the CM extensions used below
since they contain $B$.
Let $J$ be a CM extension of $K$. Let $D$ be a unitary cuspidal representation
of odd rank $d\ge3$ over $J$ with distinct even angular
entries summing to zero and zero radial exponents at each
complex place. Suppose $D$ is supercuspidal at a split
place over a rational prime split in $B$, and
\[
       D^\vee\simeq D^c\otimes\theta,\qquad\theta^c=\theta
\]
for a finite-order Hecke character $\theta$ trivial at
infinity. The following variant of the construction for
\eqref{eq:multi-roots} uses only finite-order twists.

The central character $\omega_D$ is trivial at infinity
by the assumptions on the lists. Its finite part is of
finite order by finiteness of the ray class groups, and
$\omega_D\omega_D^c=\theta^{-d}$. For $t=(d-1)/2$ put
\[
        \lambda=\omega_D^{-1}\theta^{-t},\qquad
        \lambda\lambda^c=\theta^{d-2t}=\theta .
\]
Then $D\otimes\lambda$ is conjugate self-dual, with the
same complex components and a split discrete series
component. Its exponents after the $|\det|^{-t}$ twist
at infinity are the pairs $(h-t,-h-t)$ with $h$ the
distinct integral half-angles. Thus the algebraicity,
regularity, conjugate self-duality and discrete-series
conditions of \cite[Def.~5.2 and Thms.~5.3, 5.7,
pp.~131--132, 142--144]{Clo} hold.

Indeed $J=J^+B$ has
even real degree, and taking the CM type above one
embedding of $B$ gives partial-trace field $B\subset J$
as in Proposition~\ref{prop:multiple}. With the same
trace comparison and coefficient convention used there,
the good roots are $q_v^t\lambda_v(\varpi_v)s_v(D)$
with a common positive multiplicity $a_D$. Equivalently
apply Lemma~\ref{lem:first-global} to $D\otimes\lambda$
at an auxiliary split prime away from the given place and
$\ell$, and Theorem~\ref{th:first-lines} at spherical places,
as in Lemma~\ref{lem:point-good}. The infinitesimal character
is algebraic since $d$ is odd and the half-angles are distinct
integers. For either construction undo only
$r_\ell(\lambda)$ and semisimplify. This gives a
continuous $R_D$ with roots $q_v^ts_v(D)$ repeated
$a_D$ times at almost all $v$. In particular it satisfies
\eqref{eq:first-good}.

Apply this construction to the two factors with $\theta=1$.
We show how to read the inertia of $R_{P_0}$ without
preparing any of the other finite places. Make a quadratic
CM step splitting $x$ completely. Keep one copy of $x$
unchanged and at the other copy make the unramified
degree-$p$ step by Lemma~\ref{rank:prescribe}, using trivial
prescriptions at the protected copy. The successive lifts
are unitary conjugate self-dual cuspidal representations since the protected
component stays supercuspidal.

At the selected top copy
the support consists of the $p$ lines of the marked orbit
up to common unramified twist. The restriction of $R_{P_0}$
satisfies \eqref{eq:first-good} for the top cuspidal representation with
multiplicity $a_{P_0}$ by the degree-one power rule.
Apply Theorem~\ref{th:first-lines}. No two lines differ
by a norm power since their unit restrictions are distinct.
Inertia thus has finite image with precisely the prescribed
characters repeated $a_{P_0}$ times. The inertia group
is unchanged in the chosen local tower, so this describes
the original inertia. The calculation for $Q_0$ uses
$p'$ instead. Use compatible embeddings for both.

The characteristic polynomials of $R_{P_0},R_{Q_0}$ are
powers of the required orders everywhere by closedness
and density as in Theorem~\ref{th:marked-irr}. Arithmetic
Frobenius cycles the respective inertia eigenspaces by
the tame conjugation rule. Theorem~\ref{th:global-power},
with Lemma~\ref{lem:no-short} in each rank, writes each
representation as copies of one irreducible, say $r_{P_0}$
and $r_{Q_0}$. Set
\[
           S=r_{P_0}\otimes r_{Q_0}\otimes\epsilon_\ell^{-k}.
\]
This gives the stated normalization. At $x$ the cyclotomic
character is unramified.

The two prime orders on inertia
are coprime, so the same $u$ can be used in both orbits
with primitive initial values. Arithmetic Frobenius acts by
simultaneous cycling, giving one orbit by coprimality of
$p,p'$. A stable subspace is a sum of eigenlines of $S(u)$
and hence, if nonzero, contains all of them. For an extension
with unchanged completion use the corresponding conjugate
decomposition group. This proves the lemma.
\end{proof}

\begin{lemma}[Persistence of a marking]\label{lem:one-residue}
Let $L/K$ be a tower of prime cyclic extensions of CM
fields and $x_L$ a place above $x$ satisfying
\[
                        (f(x_L/x),N)=1 .
\]
Along that prolongation, at every intermediate field
$J$ of the tower, the base changes of both original representations
are cuspidal and supercuspidal at $x_J$. On the local
unramified extension of degree $N$ at $x_J$ their supports
are the two original orbits pulled back by norm from
the unramified extension of $K_x$ of degree $N$.

Their unit characters have orders $r,r'$ as before.
Any isobaric weak product over $J$ consists of a single
cuspidal representation, supercuspidal at $x_J$. Moreover $S|_{G_J}$ is
irreducible and has the spectral data of
Lemma~\ref{lem:one-anchor} at $x_J$, possibly with new
primitive roots.
\end{lemma}

\begin{proof}
Write $e_J,f_J$ for the local ramification index and
residue degree relative to $K_x$. Then $f_J$ is prime
to $N$. We claim $e_J$ is prime to $rr'$. A local
step of ramification index $r$ would be totally ramified
cyclic of that prime degree. By reciprocity there would
be a character of order $r$ on the units of the preceding
field. Since $r\ne q$, it would factor through the residue
units and force $r\mid q^{f}-1$, with $f$ the preceding
residue degree. But $\operatorname{ord}_r(q)=p$ and
$p\nmid f$. Likewise $r'$ cannot divide any step index.

Choose a cyclic compositum $M/K$ as in
Lemma~\ref{lem:product-marking}, unramified of degree $N$
at $x$. For each $J$, the local compositum at the chosen
place is unramified of degree $N$ over $J_{x_J}$ since
$(N,f_J)=1$. Thus $MJ/J$ has degree $N$ already locally,
so it is cyclic of that degree, and the tower $MJ/M$ has
the same prime step degrees as $J/K$. Lifting a representation
first to $J$ and then to $MJ$, or first to $M$ and then
to $MJ$, gives the same sum.

Both paths give the same
residue powers at good places by strong cyclic lifting,
so Theorem~\ref{th:strong} applies. At the selected place
the second path gives the original orbits of character
lines followed by norm pullback. This uses only lifting
of supports and the norm rule on lines. The local step
from $M_x$ to the compositum has ramification index $e_J$
and residue degree $f_J$.

Its unit norm on residue fields
is the residue norm followed by the $e_J$-th power:
indeed on the quotient of its integers by the downstairs
uniformizer, multiplication by a unit has a filtration
with $e_J$ residue-field factors. Taking determinants gives
the formula. The residue norm is onto. Both prime orders
therefore survive. Frobenius advances each orbit by $f_J$
positions and is transitive on their products as well.

Each support entry at $x_J$ contributes an invariant
nonempty submultiset over the degree-$N$ extension, as in
Lemma~\ref{lem:product-marking}. This proves the two singleton
claims for the factors. For a proposed product lift its
sum as well. The support over the extension is the
orbit of all product lines by \eqref{eq:two-line-support}.
Hence it too has just one entry downstairs, as asserted.

Finally, local inertia at $x_J$ has index $e_J$ inside
inertia at $x$. Thus its image on the two orbits still
has order $rr'$, since the index of its image divides
$e_J$. A generator gives eigenvalues of the form
$\zeta^{q^i}(\zeta')^{q^j}$ for primitive $\zeta,\zeta'$.
A lift of arithmetic Frobenius at $x_J$ advances the
indices by $f_J$ up to the choice of cyclic orientation.
The same eigenline argument gives irreducibility.
\end{proof}

\begin{theorem}[Descent with one residue degree condition]
\label{th:one-descent}
Take the initial factors and marking $x$ of
Lemma~\ref{lem:one-anchor}. Let
\[
         K=K_0\subset K_1\subset\cdots\subset K_b=L
\]
be any tower of prime cyclic extensions of CM fields such
that one prolongation of $x$ to $L$ has residue degree prime
to $N$.
An isobaric weak tensor exists over $K$ if and only if one
exists for the two lifted factors over $L$. No product on a
second tower is required.
\end{theorem}

\begin{proof}
In one direction lift the weak tensor and use the good-prime
power rule. Conversely Lemma~\ref{lem:one-residue} gives
cuspidality for the given lifts and for the proposed weak
product, with a supercuspidal component at the selected
prolongation. The given lifts are unitary and conjugate
self-dual, with the original angular lists at the extended
embeddings. As in Lemma~\ref{lem:product-marking}, the
good roots now identify the central character of
the cuspidal weak product with the product of the
two unitary central characters raised to the opposite
ranks, so this cuspidal representation too is unitary.

Its conjugate self-duality
follows from good roots. The angular calculation used in
Theorem~\ref{th:finite-positive} gives the distinct even
angular entries \eqref{eq:target-angular} and zero radial
exponents. All these statements also hold for any weak
product obtained at an intermediate stage. Indeed
Lemma~\ref{lem:one-residue} and the same central character
argument give unitarity at that stage. For the angular
calculation use only the gamma comparison in the proof of
Theorem~\ref{th:first-shape} through the scaling rule. It uses
the unitary sums, their good roots, the functional equations
and Proposition~\ref{prop:autstab}, before any separation
of poles or further cyclic splitting.

Write $E/J$ for one step, $\eta$ for its defining Hecke
character on $J$, and $A_E$ for the weak tensor already
obtained. Its good roots are invariant under $\Gal(E/J)$,
by their description as products of the lifted roots.
By strong multiplicity one $A_E$ is invariant. By
\cite[Ch.~3, Thms.~4.2(d) and 5.1, pp.~202, 212--213]{AC}
it has a unitary cuspidal descent $D$, unique up to the
powers of $\eta$. Strong lifting at infinity gives the
same complex lists.

At the selected place $D$ must be
supercuspidal, since every support entry has nonempty lift
and the lifted support is a singleton. Both $D^\vee$ and $D^c$ lift
to $A_E^\vee$ by good roots, so
\[
                        D^\vee\simeq D^c\otimes\eta^j
\]
for some $j$. Here and below twists of automorphic
representations use the determinant. The group generated
by $\Gal(E/J)$ and complex conjugation $c$ is their direct
product since every embedding of CM fields respects
conjugation. Its order is $[E:J^+]$, so $E/J^+$ is Galois
with that group.

In particular $\eta^c=\eta$. The restriction map
$\Gal(E/J)\to\Gal(E^+/J^+)$ is an isomorphism, since
$E=JE^+$ and $J\cap E^+=J^+$. Thus $\eta^j$ is pulled
back by the norm from a character of $J^+$ trivial at
infinity, by the norm--restriction diagram
\cite[Ch.~V, proof of Prop.~5.2, p.~178]{CFT}. This also
covers a quadratic step without taking a square root of
a quadratic Galois character.

Apply the good-place construction in the proof of
Lemma~\ref{lem:one-anchor} to $D$, in rank $N$, obtaining
$R_D$ of dimension $aN$. Over $G_E$ one has
\begin{equation}\label{eq:one-rest}
               R_D|_{G_E}\simeq(S|_{G_E})^{\oplus a}.
\end{equation}
Indeed at a good place of $E$ above a good place of $J$,
restriction raises the roots of both systems to the
residue degree. The factor $q^{(N-1)/2}$ becomes the
corresponding factor upstairs, and the remaining terms are
the roots of $A_E$ on both sides. Chebotarev and trace
uniqueness apply since $R_D|_{G_E}$ is semisimple by
Clifford theory and $S|_{G_E}$ is irreducible by
Lemma~\ref{lem:one-residue}.

It is important that \eqref{eq:one-rest} describes the
whole restriction. Choose the decomposition group inside
$G_E$ using the given prolongation. By
Lemma~\ref{lem:one-residue}, $R_D$ has there the spectral
data of $u,w$ of Lemma~\ref{lem:one-anchor}, with the
possibly changed primitive roots and multiplicity $a$. The calculation of both sums in
Lemma~\ref{lem:product-galois} verifies
\eqref{eq:short-weight-relations} with $d_{ij}=i+pj$.
At every element of $G_J$ the characteristic polynomial
is an $a$-th power by the closed condition and the good
roots of $D$. Theorem~\ref{th:global-power} therefore gives
$R_D\simeq r_D^{\oplus a}$, with $r_D$ irreducible of
dimension $N$.

Thus $r_D|_{G_E}\simeq S|_{G_E}$.
The one-dimensional space
$\operatorname{Hom}_{G_E}(S,r_D)$ carries an action of
$\Gal(E/J)$ by $T\mapsto r_D(g)TS(g)^{-1}$. For its
character $\xi$ this gives
\[
                         r_D\simeq S|_{G_J}\otimes\xi .
\]
Take the finite-order Hecke character corresponding to
$\xi^{-1}$ by geometric reciprocity and twist $D$ by it.
This twist still lifts to $A_E$. Its good roots are exactly
the products for the factors over $J$, after cancelling the
common $q^{(N-1)/2}$. This completes the step. Repeating
proves the theorem.
\end{proof}

\begin{corollary}\label{cor:one-determinant}
Return to all three simultaneous markings. Fix the initial
pair and choose any one preparation by a tower splitting
the markings. For an enlarged pair one can use
Corollary~\ref{cor:prepared-pairs}. For arbitrary initial
tests the unrestricted preliminary tower of
Section~\ref{rank:tower} is available by
Corollary~\ref{cor:first-all}. All the lifts stay cuspidal
by the unchanged marked components. Denote the prepared
pair by $P,Q$. Then the existence of a weak tensor
for the initial pair is equivalent to the vanishing of the
single determinant \eqref{eq:finite-positive} for $P,Q$.

For the enlarged pairs of Theorem~\ref{th:wild-conditional}
this is equivalent to the existence of a product with
the additional properties in (WT).
\end{corollary}
\begin{proof}
Apply Theorems~\ref{th:one-descent} and~\ref{th:finite-positive}.
For the enlarged pairs use Corollary~\ref{cor:first-hook}
downstairs, including its assertion on disjointness. The
chosen preparation need not have that disjointness.
\end{proof}

The orders and step inequalities are imposed before choosing
either cuspidal representation. For each such pair a single preparation now
suffices. Neither the fields nor the levels in this argument
are bounded uniformly over the cuspidal representations at these weights. Nor
does this reduction alone prove that the determinants vanish.
For the markings and steps of Theorem~\ref{th:wt-test} this
vanishing follows under the hypotheses of that theorem.

\section{Integral Hecke actions at a marked place}\label{sec:order}

\sectionopening{In this section, we construct Galois representations
over the integral Hecke algebra and study their local deformations. We
use the three prescribed places of Section~\ref{sec:finite-wt}.}

This section proves two further results for the families
above. First, the characteristic-zero representations can
be assembled over the integral algebra generated by the
first Hecke operators, before any localization at a
residual system. Second, after enlarging the finite set of
test places we can restrict \eqref{eq:finite-moments} to
linear polynomials with no constant term. The two arguments
use the same projections at a single marked place.

\subsection{From traces to matrices over the order}

\sectionopening{In this subsection, we pass from the traces of
Frobenius to a matrix representation over the Hecke algebra.
Proposition~\ref{prop:order-pol} gives the symmetric polarization.}

Let $\mathcal O$ denote the integers of a finite extension
$E/\Q_\ell$, with maximal ideal $\lambda$. Let $\Gamma$
be a profinite group. Fix a nonempty finite set $X$ and
continuous representations
\[
              r_s:\Gamma\longrightarrow
                     \GL_d(\overline\Q_\ell),\qquad s\in X.
\]
Suppose the traces of these representations are contained
in a finite extension of $E$. Put
\[
       t(g)=(\tr r_s(g))_{s\in X},\qquad
       \mathbb T=\mathcal O[t(g):g\in\Gamma]
                \subset\prod_{s\in X}\overline\Q_\ell .
\]
This is a finite free $\mathcal O$-module.

Indeed for fixed
$g$ all positive and negative powers of each $r_s(g)$ stay
bounded by compactness. Every eigenvalue is therefore a
unit, so the traces are integral. The algebra is a submodule
of a finite product of rings of integers of a fixed finite
extension. Its lattice topology agrees with the subspace
topology, by compactness.

\begin{proposition}\label{prop:order}
Suppose $u,w\in\Gamma$ and $z_0,\ldots,z_{d-1}\in\mathcal O$
satisfy the following two conditions.
\begin{enumerate}
\item The differences of distinct $z_i$ are units. For
every $s$, $r_s(u)$ has these $d$ distinct eigenvalues.
\item For each $s$, $r_s(w)$ takes the $i$-th line of
$r_s(u)$ to the next line in the same cyclic ordering.
\end{enumerate}
There is a continuous representation
$\rho:\Gamma\to\GL_d(\mathbb T)$ specializing to the $r_s$
in suitable bases. The following identities of
$\mathcal O$-modules hold, with ordinary finite sums:
\begin{equation}\label{eq:order-span}
      \sum_{g\in\Gamma}\mathcal O\,\rho(g)=M_d(\mathbb T),
      \qquad
      \sum_{g\in\Gamma}\mathcal O\,t(g)=\mathbb T .
\end{equation}
In particular the representation is absolutely irreducible
at every residue field of $\mathbb T$.
\end{proposition}

\begin{proof}
In each $s$ choose a nonzero vector $v_0$ on the first line
and set $v_i=r_s(w)^i v_0$ for $0\le i<d$.
Write $\rho$ for the tuple of matrices in these bases. Let
\[
           P(Z)=\prod_{i=1}^{d-1}\frac{Z-z_i}{z_0-z_i}
                    =\sum_b c_bZ^b\in\mathcal O[Z].
\]
Then $P(\rho(u))$ is the same matrix unit $E_{00}$ for
every $s$. In this basis,
\begin{equation}\label{eq:order-coeff}
              \rho(g)_{ij}
     =\sum_b c_b\,t(u^b w^{-i}g w^j).
\end{equation}
Indeed on taking the trace after multiplication by $E_{00}$
one reads the $00$ entry. The linear form $e_0^{\rm t}\rho(w)^{-i}$
is projection onto the $i$th coordinate, with no scalar, by
our choice of bases. This proves the formula. Thus the entries
are continuous with values in $\mathbb T$ and the same is
true of the inverse by using $g^{-1}$.

The left side of the first identity in
\eqref{eq:order-span} is an algebra and contains
\[
                 E_{ij}=\rho(w)^i E_{00}\rho(w)^{-j}.
\]
Consequently it contains
$\sum_i E_{0i}\rho(g) E_{i0}=t(g)E_{00}$ for every $g$.
Multiplying and taking sums gives all of $\mathbb T E_{00}$,
and the matrix units give the full matrix algebra. Taking
ordinary traces gives the second identity, since the trace
of $aE_{00}$ is $a$, even if $\ell$ divides $d$. The
images span the full matrix algebra after every residue
field specialization and scalar extension, proving absolute
irreducibility.
\end{proof}

It follows directly from \eqref{eq:order-coeff} that on
quotients of this same order, equality of all traces for two
$\mathcal O$-algebra specializations implies equality of all the matrices in the
chosen bases. All formulas commute with restricting the set
$X$ and with reduction modulo arbitrary ideals.

\begin{proposition}\label{prop:order-pol}
Retain the hypotheses of Proposition~\ref{prop:order}.
Suppose now $d$ is odd, $\Gamma=G_F$ for a CM field $F$,
and $c$ is a complex conjugation over $F^+$. Write
$\mu=\epsilon_\ell^{1-d}$ and assume
\[
                   t(cgc^{-1})=\mu(g)t(g^{-1}).
\]
There is a symmetric invertible matrix $C$ over $\mathbb T$
such that
\begin{equation}\label{eq:order-pol}
          \rho(cgc^{-1})^t C\rho(g)=\mu(g)C.
\end{equation}
It is unique up to multiplication by a unit. In the convention
of \cite[\S2.1, p.~7]{CHTx} the representation extends to
$G_{F^+}$ with values in $\mathcal G_d(\mathbb T)$ and
multiplier $\delta_{F/F^+}\epsilon_\ell^{1-d}$.
\end{proposition}

\begin{proof}
Set $\rho'(g)=\mu(g)\rho(cgc^{-1})^{-t}$, denoting
inverse transpose by the exponent $-t$. It has the same
traces as $\rho$. The rule $\rho(g)\mapsto\rho'(g)$ defines
a $\mathbb T$-algebra automorphism of $M_d(\mathbb T)$.
Indeed if a linear combination of the $\rho(g)$ is zero,
multiply it by each $\rho(h)$ and take traces. The same
equations hold for the primed combination. The $\rho'(h)$
span by \eqref{eq:order-span}, since they are unit multiples
of transposes of the original matrices with the index
permuted. Pairing with matrix units makes the primed
combination zero. This also proves the converse, and
multiplicativity holds on the group elements.

Write $E'_{ij}$ for the images of the matrix units. The
summands $E'_{ii}\mathbb T^d$ are mutually isomorphic by
the $E'_{ij}$ and sum directly to the full module. In
particular the $00$ summand has dimension one after
reduction at every maximal ideal. There are finitely many
such ideals, since they all contain $\lambda\mathbb T$
by integrality. By the Chinese remainder theorem choose
a vector in this summand nonzero in each such reduction.

Its translates by $E'_{i0}$ form a basis, since the
determinant is a unit at each maximal ideal. Taking them
as the columns of $C$ gives $E'_{ij}=CE_{ij}C^{-1}$,
hence $\rho'=C\rho C^{-1}$. This is \eqref{eq:order-pol}.
Uniqueness up to a scalar unit follows by commuting with
all matrix units. Transposing and replacing $g$ by
$cgc^{-1}$ shows $C^t=aC$ for a unit $a$. Thus $a^2=1$
and determinants give $a^d=1$. Oddness gives $a=1$.

Finally $\mathcal G_d$ is generated by $\GL_d\times\GL_1$
and an involution $j$ with
$j(A,z)j^{-1}=(z A^{-t},z)$. Its multiplier is $z$
on $(A,z)$ and $-1$ on $j$. Map $g\in G_F$ to
$(\rho(g),\mu(g))$ and $c$ to $(C^{-1},1)j$. Symmetry
gives the square relation and \eqref{eq:order-pol} gives
the conjugation relation. This defines the asserted
extension and its multiplier since $\mu(c)=1$.
\end{proof}

\subsection{A spanning set of first Hecke operators}\label{sec:span-first}

\sectionopening{In this subsection, we prove that first Hecke
operators span the algebra in Proposition~\ref{prop:order} and
reformulate product existence as preservation of linear
relations.}

Return to the fixed field, levels and three simultaneous
markings of Section~\ref{sec:finite-wt}. Retain $\ell$, $S$,
$\iota$ and $E_0$ there, enlarging $E_0$ to include the
$rr'$-th roots of unity for one chosen marking. Use
$\mathcal O$ for its integers. Write
\[
 \begin{split}
         H&=H_N\oplus(H_p\otimes H_{p'}),\\
         Z_w&=T_{N,w}\oplus U_w,\qquad
         U_w=q_w^kT_{p,w}\otimes T_{p',w},\\
         M&=h_N^0+h_p^0h_{p'}^0 .
 \end{split}
\]
Here $w$ ranges over all absolute degree-one places outside
$S$. Consider the eigenvalue tuples on this direct sum,
including both kinds of systems, even if we do not yet know
whether any two tuples on different sides agree.

We assume
$H\ne0$ and write $X$ for a finite indexing list, allowing
repetitions, obtained by using all the automorphic summands
occurring on each side. For the product space take pairs of
such summands. Write $\mathbb T$ for the $\mathcal O$-algebra
generated by the eigenvalue tuples of $Z_w$, transported
by $\iota^{-1}$. We also denote these tuples by $Z_w$.

\begin{theorem}\label{th:span-first}
This algebra is free over $\mathcal O$ of rank at most $M$
and carries a continuous representation
$\rho:G_F\to\GL_N(\mathbb T)$ with the polarization
of Proposition~\ref{prop:order-pol}. It specializes on the
first summand to the Galois representations of the rank-$N$
candidates, and on the second to the normalized tensors of
the two given representations, whether or not automorphic.

Choose a finite set $\mathcal V$ of degree-one places
outside $S$ meeting all Frobenius classes in every finite
Galois extension of $F$ unramified outside $S$ of degree
at most
\begin{equation}\label{eq:order-bound}
                  \ell^{[E_0:\Q_\ell]MN^2} .
\end{equation}
Then
\begin{equation}\label{eq:order-v}
                   \mathbb T=\sum_{w\in\mathcal V}\mathcal O Z_w.
\end{equation}
The same holds with the corresponding bounds and ranks
for a single space $H_d$ in place of $H$, omitting the
tensor product.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:product-galois} each system on $H_N$
comes from an irreducible rank-$N$ representation.
For each pair of given systems take the representation
in Corollary~\ref{cor:marked-tensor}. The unramifiedness
in the proof of Proposition~\ref{prop:sch-sph} shows that
all these systems are unramified outside $S$, including
at the inert places outside $S$. Their trace tuples
at the indicated geometric Frobenius elements are exactly
$Z_w$. They obey the polarization trace identity by
conjugate self-duality at good places, density and
$\mu(\Phi_v)=q_v^{N-1}$. At the chosen marking their
inertia orbits are identical.

Indeed the prescribed
character of the unramified extension is fixed on units,
independently of all unramified twists. Thus the same
inertia element $u$ has the $N$ eigenvalues $z_{ij}$
of Lemma~\ref{lem:product-galois} for every system, and
one lift of arithmetic Frobenius cycles all these lists
in the same order. Distinctness persists after reduction
since $\ell\nmid rr'$. The cyclotomic twist on the
product side is unramified here.

The $Z_w$ have coordinates in a common finite extension
of $E_0$ by the full-space argument in
Section~\ref{sec:finite-wt} and finiteness of $X$. They
are integral by compactness of the Galois images. Their
algebra is a finite $\mathcal O$-module and hence closed.
By the density argument of Lemma~\ref{lem:first-follow}
it contains the tuple of traces of every group element.
It is thus exactly the order of Proposition~\ref{prop:order}.
The latter proposition and Proposition~\ref{prop:order-pol}
give the asserted representation and polarization.

For the rank bound, use the corresponding operators on
$H_N^0\oplus(H_p^0\otimes H_{p'}^0)$ before applying any
filter. They are defined over $E_0$ and simultaneously
diagonalizable over an extension. Hence their $E_0$-algebra
has dimension at most that of this full space, which is
at most $M$. Restricting to the specified tuples gives a
quotient of that algebra after inverting $\ell$ in
$\mathbb T$. This gives the bound without requiring
$E_0$ to contain the eigenvalues.

Existence of $\mathcal V$ follows as in
Lemma~\ref{lem:falt-first}. Reduce the representation
modulo $\lambda\mathbb T$. The image has order at most
\[
         |\mathbb T/\lambda\mathbb T|^{N^2}
                \le\ell^{[E_0:\Q_\ell]MN^2}
\]
and its kernel cuts out an extension unramified outside
$S$, by the coordinatewise unramifiedness. Every trace
modulo $\lambda\mathbb T$ is thus represented at a place
of $\mathcal V$. By \eqref{eq:order-span} these traces span
the entire quotient over the residue field. Nakayama
gives \eqref{eq:order-v}. This reduction uses the actual
order, which may have nonreduced special fiber. The proof
for the individual spaces is the same, using the single
marked orbit in each rank, with bound
$\ell^{[E_0:\Q_\ell]h_d^0d^2}$.
\end{proof}

\begin{corollary}[A linear test]\label{cor:linear-wt}
The existence of a weak tensor for every pair on the
given $H_p,H_{p'}$ is equivalent to the following
implication for complex scalars $a_w$:
\begin{equation}\label{eq:linear-wt}
       \sum_{w\in\mathcal V}a_w T_{N,w}=0
       \quad\Longrightarrow\quad
       \sum_{w\in\mathcal V}a_w U_w=0 .
\end{equation}
Equivalently, one has an inequality of Hermitian matrices
indexed just by $\mathcal V$:
\begin{equation}\label{eq:gram-wt}
 \big(\tr(U_v^*U_w)\big)_{v,w}
 \ \le\  (\dim H_p)(\dim H_{p'})
                   \big(\tr(T_{N,v}^*T_{N,w})\big)_{v,w}.
\end{equation}
For a fixed pair replace the left-hand matrix in
\eqref{eq:gram-wt} by $(\overline{t_v}t_w)_{v,w}$ and
omit the dimension factor. In \eqref{eq:linear-wt} replace
$U_w$ by $t_w$ for that pair.
\end{corollary}

\begin{proof}
The complex span of the $Z_w$ for $w\in\mathcal V$
is the unital algebra of all first Hecke operators on
the direct sum. Indeed \eqref{eq:order-v} puts the
identity and every product of operators in that span on
the joint eigenbasis, using $\iota$ on coefficients.
Suppose a tuple of a pair on the second summand does not
occur on the first. The interpolation polynomial in
Corollary~\ref{cor:finite-moments} separates it from all
tuples on the first summand.

One can use the full list
of good degree-one places, as only finitely many
coordinates are required. Evaluating the polynomial on
the direct sum gives a linear combination of the $Z_w$
for $w\in\mathcal V$. Its first component vanishes and
its second is nonzero at the specified pair. This
contradicts \eqref{eq:linear-wt}. Hence every tuple
occurs on the first summand. By Theorem~\ref{th:finite-positive},
using its own test set among all degree-one places,
this implies weak matching.

Conversely every actual weak product occurs on $H_N$
with the entire required tuple by the forward proof of
Theorem~\ref{th:finite-positive}. Inclusion of the tuples
gives \eqref{eq:gram-wt} by summing squared absolute values
as in Corollary~\ref{cor:finite-moments}, and the matrix
inequality immediately implies \eqref{eq:linear-wt}.
The proof for a single pair uses the same direct sum
and tests the second component on that pair only.
\end{proof}

\subsection{Two different reduction tests}\label{sec:two-res}

\sectionopening{In this subsection, we distinguish reduction in the
given Hecke algebra from reduction at a second prime.
Proposition~\ref{prop:second-prime} gives the latter
criterion.}

The first test allows any of our fixed auxiliary primes
$\ell$, including small ones. It uses a quotient in which
nilpotents have to be retained.

\begin{corollary}\label{cor:order-mod}
Enlarge $E_0$ to a finite field of coefficients containing
the entries of every $Z_w$ in the joint eigenbasis. Let
$\mathcal O'$ be its integers and $\lambda'$ their maximal
ideal. Write $\mathbb T'$ for the $\mathcal O'$-algebra
\emph{of the actual tuples} and $\mathbb T'_N$ for its
projection to the first summand, allowing the zero algebra.
Then \eqref{eq:linear-wt} is equivalent to injectivity of
\[
           \mathbb T'/\lambda'\mathbb T'
                  \longrightarrow
           \mathbb T'_N/\lambda'\mathbb T'_N .
\]
In particular the exact test at this prime is whether every
relation modulo $\lambda'\mathbb T'_N$ between the images of
the $Z_w$ for $w\in\mathcal V$ already holds modulo
$\lambda'\mathbb T'$.
\end{corollary}

\begin{proof}
The finite coefficient field exists by the full-space
construction. The tuples for $\mathcal V$ still span, now
over $\mathcal O'$, by \eqref{eq:order-v}. Projection is
surjective and its target is free over $\mathcal O'$ by
torsion freeness and finiteness. Hence the kernel is a
direct summand as an $\mathcal O'$-module. Injectivity
modulo $\lambda'$ is equivalent to vanishing of the kernel
by Nakayama. This is equivalent to injectivity after
inverting $\ell$. Over the enlarged field this last
assertion says exactly that every given tuple occurs on
the first summand, since the separating interpolation
polynomials have coefficients in this field. Apply
Corollary~\ref{cor:linear-wt}.
\end{proof}

It matters here to take the image on the specified tuples
after enlarging coefficients. Over a smaller field, two
distinct conjugate tuples need not be separated by a
polynomial defined over that field. It also matters to
retain the quotients of the orders. For example the image
of $\mathcal O'[X]$ under evaluation at $0,\pi'$ with
$\pi'$ a uniformizer has basis $(1,1),(0,\pi')$.
Modulo $\pi'$ times this order the second basis vector
is a nonzero square-zero element, although its two
coordinate reductions are zero.

Alternatively, choose a new prime and use ordinary residual
eigensystems.
Keep the finite $\mathcal V$ already selected. It will
not depend on this new prime.

\begin{proposition}\label{prop:second-prime}
Use algebraic models of the three full spaces over a
number field containing the images of $F$. For each
$w\in\mathcal V$ form the monic squarefree part $P_w$
of the characteristic polynomial of $Z_w$ on the
\emph{full} direct sum. Choose a finite place $\mathfrak l$
of this number field where every $P_w$ is integral with
unit discriminant. One can avoid any additional fixed
finite set. Extend the place to a common splitting field
and denote its integers locally by $\mathcal O_1$,
with residue field $k_1$. For the filtered rank-$N$ space take
the $\mathcal O_1$-algebra $\mathcal B_N$ of eigenvalue
tuples generated by the $T_{N,w}$ for $w\in\mathcal V$.

A prepared pair $P,Q$ has a weak product if and only if
there is an $\mathcal O_1$-algebra homomorphism
$\mathcal B_N\to k_1$ carrying each $T_{N,w}$ to the
reduction of $q_w^k\lambda_{P,w}\lambda_{Q,w}$.
\end{proposition}
\begin{proof}
The number field models exist by the same double coset
calculation as over $E_0$, using the algebraic group
representations in algebraic bases. Only finitely many
places are excluded by the coefficients and nonzero
discriminants. At the chosen place all roots are integral
and any two distinct roots of the same $P_w$ differ by
a unit, since the squared product of those differences
is the discriminant. This holds also for the subset
coming from filtered spaces, without any integrality
assertion for the filters.

An actual weak product gives the homomorphism by reduction.
Conversely, any such homomorphism agrees on the generators
with a reduced rank-$N$ tuple. Otherwise for each rank-$N$
tuple choose one generator whose coordinate differs
after reduction. The product over these tuples of that
generator minus its coordinate in this tuple vanishes in the
algebra but maps to a nonzero element of $k_1$, an
impossibility. This includes the empty product if the
rank-$N$ space is zero. Separation by the discriminants
now gives a rank-$N$ tuple agreeing in characteristic
zero with the fixed pair on $\mathcal V$. By
\eqref{eq:order-v} it agrees at all degree-one places
outside $S$. Theorem~\ref{th:finite-positive} applies.
\end{proof}

Thus at a suitably selected new prime it suffices to
construct one residual eigensystem on the indicated
rank-$N$ algebra. The reduction of the tensor Galois
representation by itself does not give this occurrence.
At a fixed small prime the stronger test of
Corollary~\ref{cor:order-mod} retains the additional
integral relations. Neither test establishes universal
occurrence.

\subsection{The auxiliary operator at a split place}
\label{sec:tw-local}

\sectionopening{In this subsection, we calculate the auxiliary Hecke
operator and the projection onto the required eigenspaces. We use
these in the construction of Theorem~\ref{th:tw-order}.}

We treat the local operator needed at a Taylor--Wiles
place, allowing a repeated residual Frobenius eigenvalue.
Compare \cite[pp.~212, 215--216]{Tay08} and
\cite[\S5, esp.\ Cor.~5.7, Props.~5.8--5.9 and 5.12,
pp.~23--30]{Tho12}. Taylor's selected root is simple.
Thorne uses the last block and assumes $\ell$ odd for
the integral argument. We give a direct calculation,
putting the selected block first and using right translation.
All the general linear representations occurring in the
application have odd rank. None of the following projection
arguments requires division by the multiplicity of the root.

Let $D$ be nonarchimedean with integers $O$, residue field
$k_D$ of order $q$ and uniformizer $\varpi$. Let
$q\equiv1\bmod\ell$. Write $G=\GL_n(D)$, $K=\GL_n(O)$,
$1\le b<n$, and let $J$ be the inverse image in $K$ of
the upper block parabolic of shape $(b,n-b)$. Take an
$\ell$-power quotient $\Delta$ of $k_D^\times$. Let
$\delta:J\to\Delta$ be given by the determinant of the
first diagonal block modulo the maximal ideal, and
$J_1=\ker\delta$. On $J_1$-invariants use the action of
$\Delta$ by the given representation, without inversion.

For the class of a unit $a$ use $\diag(a,1,\ldots,1)$.
Scaling the whole first block would give the $b$-th
power of the intended class. Use also the operators
\[
       t_j=\diag(\varpi I_j,I_{n-j}),\qquad
       V_j=[J_1t_jJ_1],\qquad
       B_j=q^{j(j-1)/2}V_j,\qquad 1\le j\le b .
\]
A bracket acts by the sum over right cosets, meaning the
cosets $gJ_1$. The operators commute with $\Delta$ since
diagonal unit representatives commute with $t_j$. On
$J$-invariants $V_j$ is the corresponding $J$ double
coset. Indeed for $h\in J\cap t_jJt_j^{-1}$ the first
block determinants of $h$ and $t_j^{-1}ht_j$ coincide.
The stabilizer thus maps onto $\Delta$ by the diagonal
units, with kernel $J_1\cap t_jJ_1t_j^{-1}$, giving
the required bijection of cosets.

Let $\pi$ be irreducible generic with $\pi^{J_1}\ne0$.
By Proposition~\ref{prop:pc-table} its support consists
of tame characters $\chi_i$. Choose an ordering and set
\[
       \beta_i=q^{(n-1)/2}\chi_i(\varpi),\qquad
       P(X)=\prod_{i=1}^n(X-\beta_i).
\]
As usual we may work over $\overline\Q_\ell$ by transport
of scalars. We use $e_j$ for an elementary symmetric
polynomial. For $1\le j\le b$ write
\[
       P_j(X)=
       \prod_{\substack{H\subset\{1,\ldots,n\}\\ |H|=b}}
                   (X-e_j(\beta_i:i\in H)).
\]
Its coefficients are integral polynomials in the
coefficients of $P$ by symmetric polynomials.

\begin{lemma}\label{lem:tw-coset}
The $B_j$ commute on $\pi^{J_1}$ and $P_j(B_j)=0$.
If $\pi^J\ne0$, their simultaneous triangular diagonals
on $\pi^J$ are obtained from a sublist of the $b$-element
subsets $H$, using all $e_j(\beta_i:i\in H)$ together.
On a nonzero eigenspace for a nontrivial character
$\theta$ of $\Delta$, the representation is an irreducible
principal series. The eigenspace has dimension one and
$B_j$ acts by $e_j(\beta_i:\chi_i|_{O^\times}=\theta)$,
inflating $\theta$ to the units.
\end{lemma}

\begin{proof}
First suppose $\pi^J\ne0$. Its support is unramified by
Proposition~\ref{prop:pc-table}. It is an induction of
blocks of lengths one and two, since there are two
columns. It is a quotient of an unramified normalized
principal series $I(\chi_1,\ldots,\chi_n)$ by presenting
each length-two block as the quotient of its two lines
in the order $\eta\nu^{-1/2},\eta\nu^{1/2}$. Invariants
under $J$ are exact in characteristic zero.

We first prove commutativity on $J$-invariants. Let $A$
be an integral $b$ by $b$ matrix of nonzero determinant
and $K_b=\GL_b(O)$. For
$[J\diag(A,I_{n-b})J]$ a set of right coset representatives
is
\[
       \begin{pmatrix} C&Y\\0&1\end{pmatrix},
       \quad C\in K_b A K_b/K_b,\qquad
       Y\in L_0/C L_0,\qquad L_0=M_{b,n-b}(O).
\]
Indeed the image of $O^n$ projects onto the last
$O^{n-b}$, its intersection with the first block has
lattice $C O^b$, and the graph of lifts of the last block
gives $Y$.

For a left factor in $J$ with blocks $a,b_0,c,d$
the intersection lattice has basis $(a-b_0d^{-1}c)A$,
of the required elementary divisors. Conversely the
displayed representatives lie in the given double coset.
Equality of image lattices is sufficient for equality of
right cosets: each representative or element $g$ of this
double coset satisfies
\[
           g\Lambda_1=gO^n\cap\Lambda_1,\qquad
                \Lambda_1=O^b\oplus\varpi O^{n-b},
\]
and $J$ stabilizes the two lattices. This identity holds
first for the block diagonal element and is preserved by
both $J$ actions.

In multiplying two such sums, the new graph coordinate
$Y+CY'$ runs once through $L_0/CC'L_0$ for each $C,C'$,
by the filtration $L_0\supset C L_0\supset CC'L_0$.
Thus multiplication has the same structure constants as
for the corresponding spherical double cosets on $\GL_b$.
They commute since transpose is an anti-involution preserving
each such double coset by elementary divisors and preserving
Haar measure normalized by $K_b$. This proves commutativity
on $J$-invariants.

On the principal series the $J$-fixed functions have
coordinates $f(w)$ at permutation matrices, indexed by
$H=w\{1,\dots,b\}$ by the flag calculation in
Proposition~\ref{prop:pc-table}. Write $F_i$ for the span
of the first $i$ standard vectors over $k_D$, and $U_H$
for the coordinate $b$-plane of $H$. For $V_j f(w)$ the
lattices $wgO^n$ with $g\in Jt_jJ/J$ are the inverse
images of all codimension-$j$ subspaces $L$ of $k_D^n$
such that $L+U_H=k_D^n$. Indeed these are precisely
the $wJw^{-1}$-orbit of the reduction of $wt_jO^n$,
as follows by extending bases in $L\cap U_H$, $U_H$
and $L$. The preceding lattice criterion counts each once.

Write $S$ for the omitted pivots of $L$ in the flag $F_i$,
so $\dim(L\cap F_i)=i-|S\cap[1,i]|$. Then
$wg=u_L t_S k_L$ where $t_S$ scales just the coordinates
of $S$ by $\varpi$, $k_L\in K$ and $u_L$ is upper
unitriangular with residue parameters in positions
\[
                 (a,h),\qquad a\in S,\quad h\notin S,
                                      \quad a<h .
\]
This is just column echelon form with a pivot at the last
nonzero position of each basis vector. The space $L$
is spanned by the columns of $\bar u_L$ outside $S$.

The relative position $H'$ for $k_L$ satisfies
\begin{equation}\label{eq:tw-flag}
   |H'\cap[1,i]|=|S\cap[1,i]|+\dim(L\cap U_H\cap F_i)
                              \ \ge\ |H\cap[1,i]|.
\end{equation}
Indeed $wg\Lambda_1$ is the intersection of $wgO^n$
with the preimage of $U_H$. Applying $(u_L t_S)^{-1}$
and reducing, the resulting $b$-plane is the direct sum
of the coordinate space on $S$ and
$\bar u_L^{-1}(L\cap U_H)$ in the coordinates outside $S$.
This proves the equality. The inequality is the dimension
bound for intersections in $F_i$. Equality for every $i$
requires $(L\cap F_i)+(U_H\cap F_i)=F_i$ for every $i$.
If $i\in S\setminus H$ both spaces lie in $F_{i-1}$.
Conversely $S\subset H$ suffices by using the pivot vectors
outside $S$ and the coordinate vectors of $S$. Thus the
matrices are triangular in a common order.

For $S\subset H$ all echelon parameters are free, giving
$q^{\sum_{i\in S}(n-i)-\binom j2}$ terms. On each term
the upper triangular multiplier is
\[
       \delta_{\rm Bor}(t_S)^{1/2}\prod_{i\in S}\chi_i(\varpi)
          =q^{-\sum_{i\in S}(n+1-2i)/2}\prod_{i\in S}\chi_i(\varpi)
\]
by normalized induction. The product with the number of
terms and with $q^{\binom j2}$ is $\prod_{i\in S}\beta_i$.
This gives the asserted simultaneous diagonal and
$P_j(B_j)=0$ by Cayley--Hamilton. A quotient inherits
these identities and the images of the common filtration
give a sublist of the simultaneous diagonals.

Now suppose a nontrivial $\theta$ occurs. On its space
the two column characters are $\theta,1$. The table
criterion gives only segments of length one, with $b$ restrictions
equal to $\theta$ and the others trivial. It gives one
table, hence a line, and the representation is the
irreducible principal series. Order the $\theta$ entries
first, using irreducibility and the unlinked criterion.
A vector of type $\theta$ is determined by $f(1)$.
In evaluating $V_j f(1)$ use $J$ right cosets lifted
to $J_1t_jJ_1$ as above.

Here $S\subset[1,b]$. Take
representatives $u_L t_S w_S$ with $w_S$ a signed
permutation in the first block of determinant one carrying
$[1,j]$ to $S$. They belong to $J_1 t_j J_1$, since
$u_L\in J_1$ and $t_S w_S=w_S t_j$. Also $f(w_S)=f(1)$.
The very same count and modulus yield the claimed scalar.
Since the $\Delta$-spaces exhaust $\pi^{J_1}$ in
characteristic zero, this proves all assertions.
\end{proof}

\begin{lemma}\label{lem:tw-project}
Assume the $\beta_i$ are $\ell$-adic units. Let the
reduction of $P$ have a root $\alpha$ of multiplicity
exactly $b$. Choose a finite coefficient field with
integers $\mathcal O$ and maximal ideal $\lambda$,
large enough to contain the $\beta_i$ and all data of the
principal-series models used below. Write $Q$ for the
cardinality of its residue field. Choose arbitrary lifts
$c_j\in\mathcal O$ of $\binom bj\alpha^j$ and set
\[
         U=\prod_{j=1}^b\big(1-(B_j-c_j)^{Q-1}\big),
             \qquad e=\lim_{m\to\infty} U^{m!}.
\]
Then $e$ is an idempotent.

On $\pi^J$ it is zero unless
$\pi$ is spherical, in which case it has rank one.
On a nontrivial $\Delta$ character line of type $\theta$
it is nonzero exactly when the $b$ roots belonging to
$\theta$ reduce to $\alpha$. On every surviving line,
$B_j$ acts by the $j$-th elementary symmetric function of
the $b$ roots reducing to $\alpha$.

For spherical $\pi$, let $v_K$ be its spherical vector
and $\mathcal N=\sum_{g\in K/J}g$ the trace to $K$.
The scalar on $v_K$ of $\mathcal N e$ is an $\ell$-adic
unit congruent to one.
\end{lemma}
\begin{proof}
The operators preserve a common lattice over a large
enough finite extension, by commutation and the monic
integral equations in Lemma~\ref{lem:tw-coset}. Indeed
apply the finitely generated $\mathcal O$-module of
bounded monomials in these operators to a lattice.
In each finite endomorphism ring modulo a power of the
maximal ideal, positive powers of $U$ are eventually
periodic.

Thus $U^{m!}$ is eventually a constant
idempotent there. The limit exists and is compatible
with stable subspaces and quotients. On the simultaneous
triangular diagonal it selects exactly the subsets $H$
with
\[
           e_j(\bar\beta_i:i\in H)=\binom bj\alpha^j
                 \qquad (1\le j\le b).
\]
Indeed in the residue field the product defining $U$
is one precisely then and zero otherwise. These equalities
are equivalent to equality of two monic polynomials,
one of them $(X-\alpha)^b$. With multiplicities counted
there is exactly one such subset $H_\alpha$. This argument
still works if some binomial coefficients vanish in the
residue field.

It follows that on the unramified inducing principal
series with its $J$-invariants the rank is one. To track
this line through the quotient, use the lattice of integral
permutation values. In these coordinates $B_j$ is diagonal
\emph{modulo} $\lambda$, after extension of coefficients
as needed. To see this, in the formula for $V_j f(w)$
let the diagonal residue torus act on $L$. The sum is
constant term by term along each orbit, because left
multiplication by diagonal units leaves the unramified
section unchanged.

If a nonzero off-diagonal echelon
parameter occurs, the stabilizer is in the kernel of
the corresponding coordinate ratio. Its orbit size is
divisible by $q-1$, hence vanishes modulo $\lambda$.
All summands are integral since the $\beta_i$ are units.
For a coordinate subspace one has $S\subset H$ and
$H'=H$. The diagonal already calculated now proves that
the reduction of $e$ is the projection to the single
coordinate $H_\alpha$.

If one length-two block occurs, its adjacent pair of
indices has congruent $\beta$ values since the ratio is
$q^{\pm1}$. Thus $H_\alpha$ contains both or neither.
The basis vector of that coordinate belongs to the kernel
of the quotient to $\pi^J$. Indeed in those two positions
the normalized induction contains the line $\eta\circ\det$
killed by the Steinberg quotient. Inducing with this
line gives the sections with equal values on subsets
interchanged by that adjacent transposition. This follows
also by evaluation on the compact group.

The rank-two
Levi acts there by the trivial character on its integral
points, so the two indices form a single block in
the double coset calculation. The single coordinate in
question is fixed by the transposition. Its projection
under $e$ is nonzero by reduction, hence spans the image
of $e$ on the inducing space. The entire projected image
therefore dies in the quotient. In the absence of
length-two blocks the principal series is already
irreducible and spherical by genericity. The assertion
on the nontrivial character lines follows immediately
from Lemma~\ref{lem:tw-coset}. In either surviving case
the common filtration gives the stated exact eigenvalues.

For spherical $\pi$ normalize $v_K$ to have constant value
one on $K$. The function $ev_K$ reduces on permutation
coordinates to the indicator of $H_\alpha$. To calculate
$\mathcal N ev_K$ at one, sum $ev_K$ over the Grassmannian
of $b$-planes. Diagonal residue torus orbits again contribute
zero modulo $\lambda$ except at coordinate planes, by the
same echelon argument. Each coordinate plane occurs once
and precisely one contributes one. This proves the unit
assertion.
\end{proof}

\begin{corollary}\label{cor:tw-level}
Suppose a finite-dimensional characteristic-zero space
at level $J_1$ is a direct sum of the $\pi^{J_1}$ above,
with any finite multiplicities, and its spaces at levels
$J$ and $K$ are the corresponding invariant spaces. Require
the decompositions after scalar extension to respect all
level maps, traces and Hecke actions. Assume
the hypotheses of Lemma~\ref{lem:tw-project} with a common
residual polynomial, and suppose the levels have full
$\mathcal O$-lattices $M_1,M_J,M_K$ with the following
properties, including stability of $M_1$ under $\Delta$:
\[
 \begin{gathered}
    M_K\subset M_J=M_1^\Delta,\qquad
    \mathcal N M_J\subset M_K,\qquad B_j M_1\subset M_1 .
 \end{gathered}
\]
Then $e:M_K\to eM_J$ is an isomorphism.

If $M_1$ is
free over $\mathcal O[\Delta]$, so is $eM_1$, and the
group norm identifies its coinvariants with $eM_J$.
In this case the rank of $eM_1$ over $\mathcal O[\Delta]$
is the rank of $M_K$ over $\mathcal O$.
\end{corollary}

\begin{proof}
The integral limit $e$ commutes with $\Delta$ and restricts
to the indicated idempotent on $M_J$. The determinant of
$\mathcal N e$ on $M_K$ is a unit by the spherical calculation
on every characteristic-zero summand. Thus $e$ on $M_K$
is split injective with left inverse
$(\mathcal N e|_{M_K})^{-1}\mathcal N$ on $eM_J$.
The ranks agree by the same lemma, hence it is an
isomorphism. The group ring is local: modulo the maximal
ideal of $\mathcal O$ its augmentation ideal is nilpotent
since $\Delta$ is an abelian $\ell$-group, and all maximal
ideals contain $\lambda$.

A direct summand of a finite
free module over this local ring is free, by lifting a
basis modulo the maximal ideal and applying Nakayama
to the split kernel. For a free module the map
$\sum_{\delta\in\Delta}\delta$ identifies coinvariants
with invariants as seen on each regular summand.
Finally $(eM_1)^\Delta=eM_J$ since $e$ is idempotent
and commutes with $\Delta$.
\end{proof}

The statements extend to $b=n$, with $J=K$ and
$\delta$ induced by the determinant on $K$. Indeed a
$\theta$-isotypic vector becomes spherical after a
determinant twist by the inverse of the inflated character,
extended trivially on the uniformizer. The irreducible
generic representation is thus an irreducible principal
series whose support lines all have the same restriction
to units. The eigenspace is one-dimensional and no other
character occurs. The formula for $B_j$ is the spherical
formula, also given by the preceding echelon count with
$H=[1,n]$. All the $\beta_i$ reduce to $\alpha$ in this
case, so $e=1$ and the trace from $J$ to $K$ is the
identity. The argument with the group norm is unchanged.

\subsection{The level module and the inertia character}
\label{sec:tw-global}

\sectionopening{In this subsection, we vary the level at an auxiliary
place and relate the action of the level group to inertia in
Theorem~\ref{th:tw-order}.}

We now construct the lattices of Corollary~\ref{cor:tw-level}
with the marked local conditions. In particular this requires
no integral projection by the truncated matrix coefficients.
Return to the definite groups of Section~\ref{sec:finite-wt}
in any one of the three ranks $n=p,p',N$. Keep the complex
weights, the three prescribed classes and the fixed $\ell$
away from the marking primes and the orders. Keep
hyperspecial level at the inert places. At split places
away from the markings use arbitrary compact open level,
standard maximal compact almost everywhere.

Let $\mathcal Q$
be a finite set of additional split places away from the
markings and $\ell$, one per conjugate pair, at which we
vary the standard maximal compact as above. Use the first
projection at these places. At each $v\in\mathcal Q$
assume $q_v\equiv1\bmod\ell$ and specify $1\le b_v\le n$,
with the resulting levels $K_v$,
$J_v$, $J_{1,v}$ and quotient $\Delta_v$. Write
$\Delta=\prod_{v\in\mathcal Q}\Delta_v$.

At a marking $x$ use the maximal compact $K_x$ in the
chosen general linear group with a smooth irreducible
representation $\sigma_x$ cutting out exactly the prescribed
unramified twist class there. Specifically,
\begin{equation}\label{eq:tw-type}
  \operatorname{Hom}_{K_x}(\sigma_x,\pi_x)\ne0
       \quad\Longleftrightarrow\quad
  \pi_x\simeq\beta_n\otimes(\chi\circ\det),\qquad
                         \chi\ \text{unramified}.
\end{equation}
This is the existence assertion of Pa\v{s}k\=unas
\cite[Defs.~1.1--1.2, p.~3, \S\S2.4.5--2.5.2, pp.~11--13,
Prop.~3.1, pp.~15--16]{PasType}. It applies to smooth
complex irreducible supercuspidals of $\GL_n$ over a
nonarchimedean local field, with $n>1$. All our marked
classes are supercuspidal. The existence proof uses maximal
simple types of Bushnell and Kutzko.

Given such a type in
$\beta_n$, place its group in the indicated maximal compact
by choosing a lattice, and induce the type to that compact.
Frobenius reciprocity and the maximal simple type property
give \eqref{eq:tw-type}. In fact one can take any irreducible
summand of that compact induction occurring in $\beta_n$ for this purpose. Neither
unicity of the compact type nor its interpretation by a
Weil parameter is used. Each $\sigma_x$ factors through a
finite quotient by smoothness and compactness.

Take the space of intertwiners into automorphic forms for
the specified infinite type and all the $\sigma_x$, with
invariants for the level elsewhere. Its characteristic-zero
systems outside the specified places are exactly those
obtained by imposing the same conditions by truncated
coefficients, by \eqref{eq:tw-type} and the local argument
of Lemma~\ref{lem:nonempty}. Here we compare the sets of
systems, allowing different dimensions of their spaces.
Let $M_1,M_J,M_K$ denote the lattices constructed below,
with all the varying places at levels $J_{1,v},J_v,K_v$
respectively. We also use intermediate choices at any
subset of these places.

\begin{lemma}\label{lem:tw-free}
There are compatible full lattices at these levels
satisfying the inclusions and trace and operator conditions
of Corollary~\ref{cor:tw-level} place by place. Suppose
also that at the level with all $J_v$ every double coset
stabilizer has order prime to $\ell$. Then $M_1$ is
finite free over $\mathcal O[\Delta]$ and $M_1^\Delta=M_J$.
The stabilizer condition is automatic if
$[F(\mu_\ell):F]>n$. It also holds after imposing a
torsion-free compact level at an extra split place.
\end{lemma}

\begin{proof}
Enlarge the finite coefficient field to realize the
representations of the finite quotients and choose
lattices stable under them, by summing translates.
One can use algebraic models here. The regular
representation of each finite group over $\overline\Q$
splits into irreducibles and these remain irreducible over
$\C$ by character orthogonality. Use for $L$ the tensor
product of the dual type lattices with the lattice in
$W_\ell$ of Lemma~\ref{lem:def-free}. Write $\Gamma=U(F^+)$ and
$D_f=U(\A_{F^+,f})$ for the definite group and let $B_0$
denote any of the compact levels, with $K_x$ at the
markings.

In the coordinates of that lemma take all
functions $f:D_f\to L$ satisfying
\[
   f(\gamma g h)
      =\left(W_\ell(h_\ell)\otimes
                 \bigotimes_x\sigma_x^\vee(h_x)\right)^{-1} f(g),
       \qquad \gamma\in\Gamma,\quad h\in B_0 .
\]
Indeed a right translation by $h_x$ acts on the test
vector of the intertwiner by $\sigma_x(h_x)$, hence on
the functional by the inverse dual. Evaluation at finitely
many double cosets gives a sum of fixed submodules of
$L$ under the finite stabilizers.

These are free over
$\mathcal O$, and they span the full fixed spaces by
clearing denominators. This proves the lattice assertion.
The varying places act on no coefficient factor. Thus
the required inclusions, invariants, trace maps and
integrality of the double cosets follow by sums of right
translations. In particular no index is divided out.

At the smaller level with all $J_{1,v}$ the action of
$\Delta$ on the finite set of double cosets is free under
the stated stabilizer assumption. Indeed the stabilizer
in $\Delta$ is the image of the stabilizer at the larger
level, under the product of the maps $\delta_v$. That
image has order both prime to $\ell$ and a power of
$\ell$. Transport along each orbit identifies its
contribution with the tensor product of the corresponding
fixed lattice and the regular module.

This proves freeness.
An element of order $\ell$ in $\Gamma$ would give a
matrix over $F$ with an eigenvalue of order $\ell$,
impossible when $[F(\mu_\ell):F]>n$. Cauchy's theorem
gives the first sufficient condition. For the other use
the torsion-free congruence subgroup of
Lemma~\ref{lem:def-free}. Adding this level enlarges the
permitted ramification set and is not an assertion of
level lowering.
\end{proof}

Take the first spherical operators at all degree-one
places outside a fixed finite set containing the
nonspherical levels, the markings, $\mathcal Q$, their
conjugates, the places above $\ell$ and the rational
ramification of $F$. Let $\mathbb T_1$ denote their
$\mathcal O$-algebra on $M_1$. Enlarge the coefficient
field at the outset to contain the marked roots and the
eigenvalues of these operators, as well as those of
Frobenius at the places of $\mathcal Q$ on the finitely
many Galois representations used below.

The former
eigenvalues are in a finite extension by finite dimensionality
of the algebra and the lattice just constructed. The latter
require only finitely many additional algebraic elements.
For each $v\in\mathcal Q$ use a geometric Frobenius lift
$\Phi_v$ and $\varpi_v=a_{F_v}(\Phi_v)$.

\begin{theorem}\label{th:tw-order}
Under the stabilizer condition of Lemma~\ref{lem:tw-free},
let $\mathfrak m$ be a maximal ideal of $\mathbb T_1$.
There is a continuous
$\rho:G_F\to\GL_n((\mathbb T_1)_{\mathfrak m})$
with the good-place normalization and the polarization
of Theorem~\ref{th:span-first}. Suppose for each
$v\in\mathcal Q$ the characteristic polynomial of
$\bar\rho(\Phi_v)$ has a root $\alpha_v$ of multiplicity
exactly $b_v$, where $\bar\rho$ denotes reduction modulo
$\mathfrak m$. Put
\[
       e=\prod_{v\in\mathcal Q}e_v,\qquad
       H_1=e(M_1)_{\mathfrak m},\qquad
       H_0=e(M_J)_{\mathfrak m},
\]
using the projections of Lemma~\ref{lem:tw-project}
for these roots. Then
\begin{enumerate}
\item $H_1$ is finite free over $\mathcal O[\Delta]$.

The $\Delta$-norm induces an isomorphism
$(H_1)_\Delta\simeq H_0$ and $e$ induces an isomorphism
$(M_K)_{\mathfrak m}\simeq H_0$, equivariantly for the
operators away from the varying places.
\item Suppose $H_1\ne0$. Let $\mathbb T_e$ be the image of
$(\mathbb T_1)_{\mathfrak m}$ on $H_1$ and $\rho_e$ the
corresponding representation. At each $v\in\mathcal Q$
the restriction to the decomposition group splits over
$\mathbb T_e$ as
\[
                    \rho_e|_{G_{F_v}}=s_v\oplus t_v,
                       \qquad \operatorname{rank} t_v=b_v.
\]
Here $t_v$ is the Frobenius summand for the factor reducing
to $(X-\alpha_v)^{b_v}$, the complement $s_v$ is unramified,
and inertia acts on $t_v$ by a scalar character.

For
$i\in I_{F_v}$ this scalar acts on $H_1$ by the element of
$\Delta_v$ represented by $\overline{a_{F_v}(i)}$.
\item On $H_1$ the coefficients of $\det(1-Xt_v(\Phi_v))$
are $(-1)^j B_{v,j}$ in degree $1\le j\le b_v$. In
particular the diamond operators and these $B_{v,j}$
belong to the image of the algebra away from
$\mathcal Q$. For $b_v=1$ one has $V_{v,1}=t_v(\Phi_v)$.
\end{enumerate}
\end{theorem}

\begin{proof}
The compact quotient decomposition and
Proposition~\ref{prop:definite-pair} give general linear
cuspidal representations for all the characteristic-zero constituents.
In fact all markings meet \eqref{eq:tw-type} and inert
components are spherical. The two-place assumption in
the transfer is satisfied. The Galois representations in
Theorem~\ref{th:marked-irr} and Lemma~\ref{lem:product-galois}
are available since those results impose no Iwahori
condition at other split places. As in the proof of
Theorem~\ref{th:span-first}, the tuple of their traces at
all group elements lies in $\mathbb T_1$, which identifies
with its image on eigenvalue tuples by torsion freeness and
simultaneous diagonalization. The same marking works for
every system. Propositions~\ref{prop:order}
and~\ref{prop:order-pol} now give $\rho$ after localization,
with absolutely irreducible reduction.

The algebra $\mathbb T_1$ is finite free over $\mathcal O$.
Localization at $\mathfrak m$ is projection by an idempotent.
For example the finite rings modulo powers of $\lambda$
decompose into their local factors by the Chinese remainder
theorem. The corresponding idempotents are compatible by
uniqueness of their reductions on these factors and converge
by completeness. They commute with every level map in
Lemma~\ref{lem:tw-free} and with $\Delta$. Thus
$(M_1)_{\mathfrak m}$ remains free over the local group
ring. The other levels are stable subspaces for the same
algebra, via inclusion into $M_1$.

Fix $v\in\mathcal Q$. At each characteristic-zero
summand, Corollary~\ref{cor:first-tame} identifies the
polynomial of $\rho(\Phi_v)$ with $P$ in
Lemma~\ref{lem:tw-coset}. Here the local components are
generic, and restriction to the abelian quotient
$J_v/J_{1,v}$ decomposes the local vectors into the
required character spaces. The roots are units by
continuity and compactness of the Galois image. The
polynomials reduce to the same polynomial in this local
factor of the Hecke ring. Indeed every evaluation on a
characteristic-zero summand induces the same map to
the residue field after reduction, since the algebra
is local with residue field the chosen coefficient
residue field.

Thus Lemma~\ref{lem:tw-project} and
Corollary~\ref{cor:tw-level} apply. Different places
commute and the characteristic-zero local decompositions
are tensor products. Applying the level isomorphism at
each place gives $e:(M_K)_{\mathfrak m}\simeq H_0$.
The image under the product idempotent is still free over
$\mathcal O[\Delta]$, so the norm assertion follows as
for a single place.

The image $\mathbb T_e$ is finite local and torsion free
over $\mathcal O$. It embeds in the product of the
coefficient fields of the surviving systems, because
elements acting by zero after inverting $\ell$ already
act by zero on $H_1$. Factor the characteristic
polynomial of $\rho_e(\Phi_v)$ into monic factors
$P_\alpha P_0$, with the first reducing to
$(X-\alpha_v)^{b_v}$ and the second relatively prime
to that factor after reduction. This is Hensel lifting:
at each power of the maximal ideal correct the two factors
by polynomials of smaller degrees.

The linear map on
corrections $(A,B)\mapsto A\bar P_0+B\bar P_\alpha$
is invertible by coprimality and the degree bounds.
Completeness holds since a power of the maximal ideal
lies in $\lambda\mathbb T_e$ by finiteness of the
reduction. The same coprimality gives a B\'ezout
identity over $\mathbb T_e$, by invertibility of the
correction matrix. Cayley--Hamilton therefore gives
complementary kernels for the two factors evaluated on
$\rho_e(\Phi_v)$. They are free over the local algebra
with ranks $b_v,n-b_v$ respectively, as one sees after
reduction from the ordinary primary decomposition.

It remains to check that these summands are stable and
have the asserted actions. Work first at a surviving
characteristic-zero system. For the trivial local
$\Delta_v$ character it is spherical by
Lemma~\ref{lem:tw-project}. Its Galois action is unramified
by Proposition~\ref{prop:sch-sph}. For a nontrivial
$\theta$ it is an irreducible principal series by
Lemma~\ref{lem:tw-coset}. Thus there is no pair of
support lines differing by the norm, by the unlinked
criterion. Theorem~\ref{th:first-lines} gives finite
inertia and Corollary~\ref{cor:first-tame} gives the
inertia characters $1,\theta\circ a_{F_v}$ of
multiplicities $n-b_v,b_v$, inflating $\theta$ from
the quotient of residue units.

Thus the trivial character
is absent for $b_v=n$. They are invariant under
conjugation by $\Phi_v$. Inertia acts semisimply, and
\eqref{eq:theta-powers} shows that the eigenvalues on
the $\theta$-space are precisely the $b_v$ selected roots
by Lemma~\ref{lem:tw-project}. Thus the two kernels are
stable under inertia and Frobenius, and hence under the
full decomposition group by continuity. The first kernel
carries the diamond character on inertia, and the second
has trivial inertia. The calculation is valid with
generalized Frobenius eigenspaces.

These matrix equalities hold over $\mathbb T_e$ since
they hold in every surviving coordinate. In particular,
in free bases of the summands the off-diagonal blocks
on inertia vanish, as do the off-diagonal entries and
all differences of diagonal entries within the selected
block. A diagonal entry gives the common scalar without
dividing by $b_v$. This scalar and the specified right
translation agree on every constituent of $H_1$ and hence
integrally. The same argument with the exact eigenvalue
formula in Lemma~\ref{lem:tw-project} gives the polynomial
identity in item~3. This completes the proof.
\end{proof}

For this family Theorem~\ref{th:tw-order} gives the
auxiliary level and Frobenius assertions of item~(iv)
in Section~\ref{sec:patch-crit}, using the stated
geometric theorems. If the group action is defined by
inverse right translation, the last identification on
inertia must use the inverse diamond element. This
calculation is independent of the existence of a product
cuspidal representation for a pair of given systems. We next choose the
auxiliary places and calculate the resulting local and
global deformation conditions.

\begin{corollary}\label{cor:tw-fixed}
Fix the level and coefficient modules away from the
auxiliary places, using maximal compact level at the places
allowed to vary. Fix a geometric residual system in the
resulting base space $M_K$. Retain the stabilizer and
residual-root hypotheses at each varying level.
In Theorem~\ref{th:tw-order} one can
use a single coefficient ring for all auxiliary sets and
all their levels, for the maximal ideals given by this
system away from the varying set.

The rank over the group
ring is the rank of the localized base space, independent
of the auxiliary set and levels.
\end{corollary}
\begin{proof}
Fix $\mathcal O$ containing the initial integral models
and the marked roots $z_i$ of Proposition~\ref{prop:order},
large enough to split the base Hecke action in characteristic
zero and with residue field $\kappa$ containing all roots
of every matrix of the fixed finite residual Galois image.
At any varying level the good operators away from its
enlarged exclusion set restrict onto the original algebra
on $M_K$.

In fact their traces are dense among all group
traces in the sense of the proof of
Theorem~\ref{th:span-first}, and the generated
$\mathcal O$-module of traces is closed as a submodule of
a finite free module. Thus deleting any finite set of
good places does not change the base algebra. Pull back
the fixed maximal ideal under restriction. Its residue
field is $\kappa$, and \eqref{eq:order-coeff} identifies
the residual matrices with those on the base in common
marked bases.

For each individual enlarged level, diagonalization and
principal-series computations may be done in a further
finite extension. The algebra in the original integral
endomorphism ring remains finite free and closed.
Formula~\eqref{eq:order-coeff} uses only the fixed marked
roots, so the Galois matrices are already defined over
this algebra. In the localized module every residual
Frobenius polynomial at the varying places is split over
$\kappa$. In Lemma~\ref{lem:tw-project} take $Q=|\kappa|$
and $c_j$ in the fixed $\mathcal O$. This gives the very
same projector after extension.

Indeed all the reduced
joint diagonal values are elementary symmetric functions
of roots in $\kappa$, so the test for the desired tuple
is unchanged by this choice of $Q$. On each simultaneous
generalized eigenspace the limiting idempotent is zero
or one according to this test. Its defining integral
limit exists over the fixed ring. The norm and splitting
argument of Corollary~\ref{cor:tw-level} thus applies
there. The remaining matrix identities may be checked
after extension because the lattices are torsion free.
This proves the assertions including uniformity of rank.
\end{proof}

\section{Auxiliary places and patching}\label{sec:grp18}

\sectionopening{In this section, we select auxiliary places, bound generators and relations and patch over the unrestricted local algebra.}

\subsection{Selection of auxiliary places and the scalar exception}
\label{sec:tw-select}

\sectionopening{In this subsection, we choose the auxiliary places for
the comparison of deformation rings with Hecke algebras. We treat the
scalar case separately in Proposition~\ref{prop:tw-select}.}

Here and in the next two subsections let $\ell$ be odd. Write
$\kappa$ for a finite field of characteristic $\ell$ and use a
polarized residual representation $\bar\rho:G_F\to\GL_n(\kappa)$
as in Proposition~\ref{prop:order-pol}, with $n$ odd. We only
need the pairing and continuity at this point. Enlarge $\kappa$
once to contain the eigenvalues of all elements in the finite
residual image. Take $\Sigma$ a finite set of finite places of
$F^+$ containing those above $\ell$, those ramified in $F$ and
those below ramification of $\bar\rho$.

Use $G_{F^+,\Sigma}$ for
the Galois group allowing ramification there and at infinity.
Write $\mathfrak g=M_n(\kappa)$, with $G_F$ acting by conjugation
via $\bar\rho$ and $c$ by
\[
                       X\longmapsto-C^{-1}X^tC .
\]
Here $C$ is the residual pairing matrix. This is the action
on the Lie algebra at fixed multiplier, by the description
of $\mathcal G_n$ following \eqref{eq:order-pol}. The perfect
pairing $\operatorname{tr}(XY)$ is invariant, so the twisted
dual is $\mathfrak g(1)$, with the additional action by the
modulo $\ell$ cyclotomic character $\bar\epsilon_\ell$.
In particular the scalar line in $\mathfrak g(1)$ has character
$\delta_{F/F^+}\bar\epsilon_\ell$.

We use the detection argument of
\cite[Prop.~4.4, pp.~17--18]{Tho12}. We give details for the
image hypothesis \eqref{eq:adequate} over $F(\mu_\ell)$ and
retain the exceptional classes when $\mu_\ell\subset F$.
Write
\[
 G_m=G_{F(\mu_{\ell^m})},\qquad
 A_m=G_{F^+}/G_m,\qquad H=\bar\rho(G_1)       \qquad(m\ge1).
\]
These groups are taken before imposing any ramification
condition. Define $E_m\subset H^1(G_{F^+,\Sigma},\mathfrak g(1))$
to be zero if $\mu_\ell\not\subset F$. Otherwise take the
classes of all cocycles $g\mapsto f(gG_m)I_n$ with
$f\in\operatorname{Hom}(A_m,\kappa^+)$, where $\kappa^+$
denotes the additive group. They are unramified away from
the allowed places.

\begin{proposition}\label{prop:tw-select}
Suppose $H$ satisfies \eqref{eq:adequate}. Let $D$ be any
subspace of $H^1(G_{F^+,\Sigma},\mathfrak g(1))$. Given
$m\ge1$, put $d_m=\dim_\kappa D/(D\cap E_m)$.
For any $t\ge d_m$ there are $t$ places $v$ of $F$ over
distinct rational primes outside any prescribed finite set,
of absolute degree one, over split places of $F^+$ outside
$\Sigma$, and with $q_v\equiv1\bmod\ell^m$, such that the
following holds. Each $h_v=\bar\rho(\Phi_v)$ is semisimple
and has a chosen eigenvalue $\alpha_v$.

Denote by $P_v$
the projector onto its full $\alpha_v$-eigenspace. The map
\begin{equation}\label{eq:tw-detect}
            D\longrightarrow \kappa^t,\qquad
       [z]\longmapsto\bigl(\operatorname{tr}
                    (P_v z(\Phi_v))\bigr)_v
\end{equation}
has kernel $D\cap E_m$, of dimension at most one.
When $t=d_m$ it is onto. If the elements of $H$ with
distinct eigenvalues span $\mathfrak g$, all the $h_v$
may be taken with distinct eigenvalues.
\end{proposition}

\begin{proof}
All cohomology here is continuous. It is finite in degree one
for the indicated global group and coefficients. Indeed a
cocycle, together with the action, is a homomorphism into
a fixed finite semidirect product. The fields of its kernels
have bounded degree and bounded ramification set, hence form
a finite list by \cite[Thm.~8.42, p.~151]{Milne}. The assertion
follows from finiteness of the possible maps on each quotient.
We may inflate to $G_{F^+}$ since this preserves and detects
coboundaries.

The image of $G_m$ is still $H$. The quotient of $H$ by
this image is an abelian $\ell$-group, hence trivial by
$H^1(H,\kappa)=0$. Also $H^1(H,\mathfrak g)=0$. Subtract
a coboundary after projecting a cocycle modulo scalars,
lifting its defining matrix arbitrarily. The remaining
scalar cocycle vanishes by the other vanishing assertion
in \eqref{eq:adequate}. The assertions over the algebraic
closure descend to $\kappa$ by linear algebra, since the
cocycle and coboundary calculations for $H$ involve only
finite matrices. The invariants of $G_m$ on $\mathfrak g(1)$
are precisely the scalars since $H$ spans all matrices.

Let $B_m=G_m\cap\ker\bar\rho$. The kernel of restriction
to $B_m$ on our cohomology group is precisely $E_m$.
In fact a cocycle zero there factors on $G_m$ through $H$,
so we may make it zero on $G_m$ by the preceding vanishing.
Comparing $z(gu)$ and $z((gug^{-1})g)$ for $u\in G_m$
shows that it descends to $A_m$ with values in the scalar
line. Conversely, two such descended cocycles differ by a
coboundary upstairs only if they do downstairs, as the
defining matrix must be fixed by $G_m$.

The group $A_m$
is abelian, being a subgroup of
$\operatorname{Gal}(F/F^+)\times(\Z/\ell^m)^\times$.
For a nontrivial character $\chi$ of an abelian group a
cocycle in its line is a coboundary by
\[
                 (\chi(g)-1)z(h)=(\chi(h)-1)z(g)
\]
with one $\chi(g)\ne1$. Here the character is trivial
exactly when $\mu_\ell\subset F$, since its restriction
to $G_F$ is cyclotomic and its value at $c$ is one.
In this case the space of homomorphisms has dimension
at most one. Indeed the $\ell$-part of $A_m$ embeds into
$1+\ell\Z/\ell^m$, cyclic since $1+\ell$ has order
$\ell^{m-1}$ by the binomial theorem. This proves the
kernel assertion for restriction.

For $[z]\notin E_m$ take $\tau\in B_m$ with $X=z(\tau)\ne0$.
Use \eqref{eq:adequate} and the trace pairing to choose
a semisimple $h\in H$ with $\operatorname{tr}(hX)\ne0$.
We may use the smaller spanning set in the last assertion
if available. Some spectral projector $P$ of $h$ satisfies
$\operatorname{tr}(PX)\ne0$. Take a lift $\sigma\in G_m$
of $h$. Either $\operatorname{tr}(Pz(\sigma))\ne0$ or
the same is true on replacing $\sigma$ by $\tau\sigma$,
which preserves $h$ and adds $X$ to the cocycle value.

Apply Chebotarev \cite[Thm.~8.31]{Milne} over $F$ to the
finite quotient recording $\bar\rho$, the cyclotomic
character modulo $\ell^m$ and the cocycle with its action.
Choose geometric Frobenius in the conjugacy class of the
chosen element, using the inverse class for arithmetic
Frobenius. We can use places of absolute degree one,
since those of higher degree have convergent sum of inverse
norms, and avoid any finite set of rational primes. These
places split over $F^+$ by the residue degree and the
exclusion of ramification.

Choose the prolongation to give
the selected representative. The cyclotomic condition gives
$q_v\equiv1\bmod\ell^m$. At such a place \eqref{eq:tw-detect}
is independent of the cocycle representative, since $P_v$
commutes with $h_v$ and the cyclotomic character there is
trivial modulo $\ell$. The value is unchanged on changing
the lift modulo inertia. It vanishes on $E_m$ as
$\Phi_v\in G_m$. Starting with $D$, apply this construction
to any class outside $E_m$ left in the current kernel. Each
step decreases its dimension by one. Further places can be
added using any one element of the specified spanning set,
without a cocycle test. This proves all assertions.
\end{proof}

The distinction about $E_m$ is necessary even for an
absolutely irreducible representation. If $\mu_\ell\subset
F$ and $[F(\mu_{\ell^m}):F]$ is divisible by $\ell$,
then $E_m$ has dimension one. Its class cannot be detected
by any place splitting in $F(\mu_{\ell^m})$ over $F^+$.

\begin{corollary}\label{cor:tw-simple}
For the residual tensor of Corollary~\ref{cor:marked-tensor}
in the prepared family of Section~\ref{sec:finite-wt}, suppose
$\ell>p'$ and at one common marking
\[
       r>C_p,\quad r'>C_{p'},\qquad
       \gcd(\operatorname{ord}_\ell q,N)=1 .
\]
Then Proposition~\ref{prop:tw-select} applies with all
eigenvalues distinct. In particular the auxiliary places
can use $b_v=1$ in Theorem~\ref{th:tw-order} when its
residual representation is this tensor.
\end{corollary}

\begin{proof}
Irreducibility over $F(\mu_\ell)$ for each individual
factor follows already from the marked inertia lines
and the transitive action of a power of Frobenius, as
in Corollary~\ref{cor:marked-tensor}. Thus
Proposition~\ref{prop:res-image} applies. The residual
polarization is obtained either by
Proposition~\ref{prop:order-pol} or by scaling the pairing
until its reduction is nonzero and using irreducibility.

We prove the additional spanning assertion using only the
decomposition group at the selected marking. In the residual
tensor take the inertia element $u$ as in the proof of
Lemma~\ref{lem:product-galois}. Its eigenvalues
$z_{ij}=\zeta^{q^i}(\zeta')^{q^j}$ remain pairwise
distinct because $\ell\nmid rr'$. Let $W$ be the action
of arithmetic Frobenius raised to $a=\operatorname{ord}_\ell q$.
Then $u,W\in H$ and $W$ permutes these lines in a single
cycle, shifting both indices by $a$ or both by $-a$
according to the indexing. The matrix $W^N$ is a nonzero
scalar $\lambda$, the product of the successive coefficients
in the cycle.

For every $0\le j<N$ consider the matrices
\[
                      u^h W^j,\qquad 1\le h\le N .
\]
They span all matrices supported on the permutation of
$W^j$ by the Vandermonde determinant in the $N$ distinct
nonzero eigenvalues of $u$. The supports partition the
matrix positions. It remains to check simplicity of spectra.
For $j=0$ use $N<\min(r,r')$. For $j$ coprime to $N$ the
matrix is a weighted cycle of length $N$ and its polynomial
is $X^N$ minus a nonzero scalar, separable since $\ell\nmid N$.

If $p\mid j$ and $j\ne0$, the cycles have length $p'$ and
are indexed by the fixed first coordinate $i$. On such a
cycle the product of the coefficients is
\[
                  \lambda^{j/p}\zeta^{h p' q^i}.
\]
Indeed the contribution of the second coordinate is one
since $1+q+\cdots+q^{p'-1}\equiv0\bmod r'$. These products
are distinct because $r$ is prime to $hp'$ and $q$ has
order $p$ modulo $r$. The $p$ separable cycle polynomials
are therefore pairwise coprime. For $p'\mid j$ and $j\ne0$
the analogous products are
$\lambda^{j/p'}(\zeta')^{hp q^{i'}}$ indexed by the
second coordinate $i'$, distinct by the corresponding
order condition modulo $r'$. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:tw-ell-choice}
For any fixed finite extension $Y/\Q$ and any finite set
of rational primes $q_i$ different from $p,p'$, there are
infinitely many $\ell$ split completely in $Y$ with
$\gcd(\operatorname{ord}_\ell q_i,N)=1$ for every $i$.
\end{lemma}
\begin{proof}
Replace $Y$ by its normal closure. Write
$Y_a=Y(\mu_{N^a})$, $Y_\infty=\bigcup_a Y_a$.
The ramification indices over each $q_i$ in these fields
are bounded by $[Y:\Q]$, since the roots of unity adjoined
are unramified there. Thus if
$\prod_i q_i^{x_i}\in Y_\infty$ for rational $x_i$ of
denominator dividing a power of $N$, the normalized
valuation at $q_i$ bounds the denominator of $x_i$ by
$[Y:\Q]$.

We use positive real roots. Modulo integral
exponents only finitely many such products can occur,
so they all lie in $Y_a$ for sufficiently large $a$.
Take $a$ also large enough that both next cyclotomic
layers are independent over $Y_a$, with group of order
$pp'$. Indeed the intersection of $Y$ with the union
of the cyclotomic fields stabilizes in a finite layer,
and the assertion over $\Q$ follows from the Chinese
remainder theorem for the cyclotomic groups.

Put $M=N^a$ and $L=Y_a(q_i^{1/M}:i)$. Then
$L\cap Y_\infty=Y_a$. To prove this, monomials in the
chosen radicals span $L$ over $Y_a$ and are eigenvectors
of $\operatorname{Gal}(L/Y_a)$. Average them over
$\operatorname{Gal}(L/(L\cap Y_\infty))$. Each average
is zero or the original monomial, and in the latter
case the monomial lies in $Y_a$ by the exponent bound.
Since these averages span the intersection, this proves
the claim.

Choose Frobenius trivial on $L$ and nontrivial in each
next cyclotomic layer. These prescriptions are compatible
by the intersection calculation, and occur infinitely
often by \cite[Thm.~8.31]{Milne}. At such a prime $\ell$
the exact $p$- and $p'$-parts of $\ell-1$ are $p^a$
and $(p')^a$. Each $q_i$ is an $M$-th power modulo
$\ell$, so its order divides $(\ell-1)/M$ as required.
\end{proof}

In particular one can impose the splitting used for
coefficient places independently of the order condition in
Corollary~\ref{cor:tw-simple}. For fixed $F$ one can also
avoid $\mu_\ell\subset F$ by taking $\ell>[F:\Q]+1$.

\subsection{The auxiliary local ring and its annihilator}
\label{sec:tw-annihilator}

\sectionopening{In this subsection, we calculate the local ring at an
auxiliary place and determine the annihilator used in the patching
argument of Section~\ref{sec:tw-patch}.}

Let $v$ be a place selected in Proposition~\ref{prop:tw-select}
and $K=F_v$. We identify a decomposition group at the place
below it with $G_K$ using the chosen split place. Write
$\Phi=\Phi_v$, $h=h_v$, $\alpha=\alpha_v$, $P=P_v$ and
$b=\operatorname{rank} P$. Fix the cyclic quotient
$\Delta_v$ of order $\ell^m$ of the residue units, and let
$\delta_v:G_K\to\Delta_v$ be given by
$\overline{a_K(i)}$ on inertia and by $1$ on $\Phi$.
Indeed the map on $K^\times$ given by reduction on
units and triviality on $a_K(\Phi)$ gives this quotient by
Lemma~\ref{lem:art} and profinite completion. It maps inertia
onto $\Delta_v$.

Take $\mathcal O$ a coefficient ring as in
Section~\ref{sec:patch-crit} with residue field $\kappa$.
Work over local Artinian $\mathcal O$-algebras $A$ of
residue field $\kappa$, with maps inducing the identity
there. A framed lift is a continuous matrix representation
reducing to the given one in the chosen basis. The auxiliary condition requires a stable
splitting as in Theorem~\ref{th:tw-order}, with the
selected summand cut out by the lifted Frobenius factor
above $(X-\alpha)^b$. Inertia is trivial on the complement
and acts on this summand via $\chi\circ\delta_v$ for some
$\chi:\Delta_v\to A^\times$. There is no determinant
condition at this split place. Fixing the multiplier
prescribes the other member of the pair after choosing
the pairing.

\begin{lemma}\label{lem:tw-local-ring}
The auxiliary functor of lifts with a chosen basis is represented by
\[
                      \mathcal O[\Delta_v]
                       [[X_{ij}:1\le i,j\le n]].
\]
Its augmentation quotient in the group variable represents
the functor of unramified lifts with a chosen basis. In $H^1(G_K,\mathfrak g)$
the image $L_v$ of the tangent space satisfies
\begin{align}
 L_v & = H^1_{\rm ur}(G_K,\mathfrak g)
                  \oplus\kappa [\tau P],\label{eq:tw-tangent}\\
 L_v^\perp & =
 \left\{[z]\in H^1_{\rm ur}(G_K,\mathfrak g(1)):
                 \operatorname{tr}(Pz(\Phi))=0\right\}.
                    \label{eq:tw-orth}
\end{align}
Here $\tau$ is $\delta_v$ followed by any nonzero additive
character into $\kappa$, the subscript denotes classes
trivial on inertia, and the annihilator uses cup product
with the trace pairing.

In particular
$\dim L_v=\dim H^0(G_K,\mathfrak g)+1$.
\end{lemma}
\begin{proof}
Choose any matrix lift $U$ of $h$. It is invertible and
determines an unramified representation with geometric
Frobenius $U$, since $A$ is finite and the unramified
quotient is procyclic. The characteristic polynomial has
a unique monic coprime factorization lifting the indicated
partition, also if the second factor is $1$. To see this,
lift one successive square-zero layer at a time.

Modulo
the maximal ideal the map on corrections $(s,t)\mapsto
sg+ft$ for the coprime factors $f,g$, with
$\deg s<\deg f$ and $\deg t<\deg g$, is injective by
coprimality and onto by dimension. Use the same map
on each graded layer. The Chinese remainder idempotent
$P(U)$ at the first factor, evaluated at $U$, gives the
projector by Cayley--Hamilton. The summands are free of
the desired ranks by lifting residual bases.

Multiplying the unramified representation at $g_0\in G_K$
by
\[
               1+(\chi(\delta_v(g_0))-1)P(U)
\]
gives the desired lift since the projector commutes with
$U$. Conversely the Frobenius and inertia matrices determine
the representation by continuity. The scalar recovers
$\chi$ since $b\ge1$. Every character of $\Delta_v$
reduces to $1$. The entries of $U$ minus a fixed lift and
the universal group character now give the asserted ring
and specialization.

Put $T=\operatorname{Ad}(h)$. A first-order lift over
$\kappa[\eta]/\eta^2$ is $(1+\eta z)\bar\rho$ for a
cocycle $z$, with changes of lifting basis giving
coboundaries. The displayed construction gives exactly
\eqref{eq:tw-tangent}. In fact the unramified classes are
parametrized by $z(\Phi)$ in $\mathfrak g/(T-1)\mathfrak g$.
Every value is possible, by sending the procyclic generator
to the corresponding element of the finite semidirect
product. This proves the dimension formula.

The twist is trivial locally since $q_v\equiv1\bmod\ell$.
In either coefficient module all classes are sums of an
unramified class and $[\tau Y]$ with $Y\in\ker(T-1)$.
Indeed restriction to inertia is a homomorphism. Its image
together with that of $\tau$ is cyclic of exponent $\ell$
by \cite[Cor.~7.59]{Milne}, hence restriction is a multiple
of $\tau$ by a single matrix $Y$. Equivariance gives
$TY=Y$ and the term $\tau Y$ extends as a cocycle. Subtract
it to get the desired decomposition.

Two unramified classes have zero cup product, since every
continuous central extension of $\widehat{\Z}$ by a finite
trivial module coming from a continuous cocycle splits.
Indeed the extension is profinite and choosing a lift of the
generator gives a continuous section by taking powers.
Let $\omega$ be the unramified additive character into
$\kappa$ with $\omega(\Phi)=1$. The product of the unramified
class of $X$ with $[\tau Y]$ under cup and trace equals
\[
                 \operatorname{tr}(XY)[\omega\cup\tau],
\]
since pairing the first cocycle with the fixed matrix $Y$
gives exactly $\operatorname{tr}(XY)\omega$. In the other
order the sign reverses, by taking the coboundary of
$g\mapsto\omega(g)\tau(g)$.

For completeness $[\omega\cup\tau]\ne0$. Otherwise there
would be a continuous map $a:G_K\to\kappa$ with
$a(gg')=a(g)+a(g')+\omega(g)\tau(g')$. The upper unitriangular
matrices with entries $\omega,a,\tau$ in positions
$(1,2),(1,3),(2,3)$ would give a representation into a
finite $\ell$-group. Its inertia image is cyclic and
$\tau$ identifies that image with a group of order $\ell$,
since matrices there have square-zero difference from the
identity. Conjugation must preserve $\tau$ and hence fix
the inertia image pointwise. But the commutator of $\Phi$
and an inertia element $i$ has upper right entry $\tau(i)$,
which can be nonzero. This contradiction proves the claim.

The trace pairing identifies the dual of
$\mathfrak g/(T-1)\mathfrak g$ with $\ker(T-1)$ by
invariance and nondegeneracy. Orthogonality to all
unramified classes therefore forces the second class to
be unramified, and orthogonality to $[\tau P]$ is exactly
the equation of \eqref{eq:tw-orth}. In particular this is
one independent condition even if $\ell\mid b$. Indeed, in a
basis diagonalizing $h$, take a diagonal matrix unit $E_{ii}$
in the selected eigenspace. Then $\tr(PE_{ii})=1$, so the
functional on the unramified quotient is nonzero.
\end{proof}

\begin{corollary}\label{cor:tw-dual}
Impose any fixed linear local conditions on
$H^1(G_{F^+,\Sigma},\mathfrak g(1))$ at $\Sigma$ and call
the resulting subspace $D$. Enlarge the ramification set
by the places below those of Proposition~\ref{prop:tw-select},
using \eqref{eq:tw-orth} at them and keeping the original
conditions elsewhere. The new space equals the inflation
of $D\cap E_m$. In particular its dimension is bounded by
$\dim H^0(G_{F^+},\mathfrak g(1))$.
\end{corollary}
\begin{proof}
By \eqref{eq:tw-orth} a cocycle in the new space vanishes
on inertia at every new place, since inertia acts trivially
on the coefficients there.

Hence it vanishes on the closed
normal subgroup generated by these inertia groups and
descends to the original Galois group. The additional
conditions on the descended class are just
\eqref{eq:tw-detect}. Finally the global invariants are
among the scalars and have dimension one precisely when
$\mu_\ell\subset F$, by the calculation in
Proposition~\ref{prop:tw-select}.
\end{proof}

\subsection{The number of global generators and relations}
\label{sec:tw-presentation}

\sectionopening{In this subsection, we bound the generators and
relations of the global deformation ring by Galois cohomology. The
bounds enter Theorem~\ref{th:tw-patch}.}

Suppose now that $F/F^+$ is unramified at every finite
place and every place in $\Sigma$ is split. Choose one
place of $F$ above each, including every pair at $\ell$.
Here $\Sigma$ is the set for the deformation problem.
The finite set omitted in a density argument can be larger
and can include inert places. At an inert place away from
$\ell$, trivial inertia on the $G_F$-representation gives
trivial inertia for the extension to $G_{F^+}$ because
the two inertia groups agree.

In the prepared family one
can take $\ell$ split in $B$ and include in $\Sigma$ all
markings and all split places with nonmaximal level, as
well as the places above $\ell$. For the spherical
comparisons one uses the hypotheses of
Theorem~\ref{th:marked-irr} or Lemma~\ref{lem:product-galois}.
In particular $\Sigma$ is nonempty.

Impose \eqref{eq:adequate} on $H$ as in
Proposition~\ref{prop:tw-select}. Fix an auxiliary set
$\mathcal Q$ of $t$ chosen split places as in that
proposition and use the notation $\mathcal Q$ also for
their places below. Allow $t=0$ when discussing a general
presentation. Write $T=\Sigma\cup\mathcal Q$ and
$d=[F^+:\Q]$. Denote by $G_{F,T}$ the group with the
corresponding ramification set over $F$. It is the index
two subgroup for $F$ in $G_{F^+,T}$, as one sees by taking
normal closures. We fix the multiplier of
Proposition~\ref{prop:order-pol}. Thus on $G_{F,T}$ use
$\mu=\epsilon_\ell^{1-n}$ and take lifts satisfying
\begin{equation}\label{eq:tw-tracepol}
       \operatorname{tr}\rho(cgc^{-1})
             =\mu(g)\operatorname{tr}\rho(g^{-1}).
\end{equation}
At $\mathcal Q$ require the condition of
Lemma~\ref{lem:tw-local-ring}. Initially impose no
restriction at $\Sigma$.

Take strict equivalence of lifts, that is, conjugacy by
matrices reducing to $1$. To choose bases at $\Sigma$,
include a matrix $f_v$ reducing to $1$ for every $v\in\Sigma$,
so the actual local lift is $f_v\rho|_{G_{F_v}}f_v^{-1}$.
Under global conjugation by $U$ replace each $f_v$ by
$f_vU^{-1}$. The pairing matrix is omitted from the
data. This accounts for the term $-1$ in the relative
generator count. Compare the group-valued convention of
\cite[\S\S2.1--2.2]{CHTx} and \cite[\S4]{Tho12}.

\begin{lemma}\label{lem:tw-functors}
The two problems, without and with bases at $\Sigma$, have universal
complete Noetherian local $\mathcal O$-algebras $R_{\mathcal Q}$
and $R_{\mathcal Q}^{\square_\Sigma}$ of residue field
$\kappa$, with a choice of isomorphism
\[
    R_{\mathcal Q}^{\square_\Sigma}\simeq
                  R_{\mathcal Q}[[Z_1,\ldots,Z_f]],
       \qquad f=n^2|\Sigma|-1 .
\]
Both carry a map from $\mathcal O[\prod_{v\in\mathcal Q}
\Delta_v]$ with augmentation specialization the corresponding
ring for the empty auxiliary set. The ring with bases at $\Sigma$ is an
algebra over the completed tensor product $R_{\rm loc}$
over $\mathcal O$ of the universal local lifting rings at
$\Sigma$.

Restricting the original local lifts to closed
conditions invariant under strict conjugacy replaces the
ring with local bases by the corresponding completed base change,
and the same free variables for the bases still work.
\end{lemma}
\begin{proof}
We give details to specify the deformation problem even
on rings with nilpotents. Every lift satisfying
\eqref{eq:tw-tracepol} has a symmetric invertible pairing
matrix lifting the fixed residual $C$, unique up to a unit
congruent to $1$. Indeed the residual matrices span the
matrix algebra, hence so do their lifts, by lifting a basis.

The dual twisted matrices have the same property.
The trace-pairing argument and the construction with matrix
units in Proposition~\ref{prop:order-pol} apply verbatim
over the local ring. Scaling fixes the reduction, and
fixing one specified unit entry gives a unique choice.
Adding the choice of lifting pairing to these data
gives the problem of $\mathcal G_n$-valued lifts over $G_{F^+,T}$
with fixed multiplier, sending $c$ to $(C_A^{-1},1)j$
for the lifted pairing $C_A$. The square and conjugation
relations give exactly symmetry and \eqref{eq:order-pol}.
In this equivalence the component map is fixed by reduction.

For actual matrix lifts it suffices to consider a
topologically finitely generated quotient. Indeed the
kernel $J$ of the residual representation maps into a
finite $\ell$-group on every Artinian coefficient ring
by the successive congruence filtration. Divide by the
characteristic kernel of its largest pro-$\ell$ quotient.
This quotient of $J$ is topologically finitely generated
because $\operatorname{Hom}_{\rm cont}(J,\mathbb F_\ell)$
is finite. For global $J$ use the finiteness proof of
Proposition~\ref{prop:tw-select} over the residual field
extension, and for the local problem use
\cite[I, Cor.~2.3, p.~28]{MilADT} over the finite extension
cut out by the residual representation.

To see the
generator assertion, lift a basis of the maximal elementary
abelian quotient. A proper closed subgroup generated by
these lifts would have proper image in a finite
$\ell$-group and so be killed by a nonzero homomorphism
to $\mathbb F_\ell$, a contradiction. Adjoin lifts of
generators of the finite residual image to finish.

Assign universal matrix lifts to these generators in a
power series ring and impose all profinite relations.
More explicitly the matrices give a continuous map from
the free profinite group by passing to the finite quotients
of the coefficient ring. Kill the entries of each relation
minus the identity. The resulting quotient represents
actual continuous lifts by the universal property at
every Artinian level.

Impose the trace equations and at
each auxiliary place the inertia and Frobenius equations
of Lemma~\ref{lem:tw-local-ring}, adjoining the finite
character variables there. These are closed equations
and the character is recovered uniquely, so the resulting
complete local ring represents the required lifts. This
also proves the assertion on augmentation since trivial
inertia descends to the original ramification set.

For the quotient by strict equivalence choose $n^2-1$
entries of finitely many group matrices whose commutators
with $X$ give independent linear forms on $\mathfrak g/\kappa I_n$
at the residual representation. They exist since the
centralizer is scalar. Fix lifts of those entries in
$\mathcal O$ and impose these values. Each strict orbit
has exactly one representative on this slice. Over each
successive layer $\mathfrak m_A^i/\mathfrak m_A^{i+1}$
conjugation by $1+X$ gives the indicated linear map, so
there is a unique correction modulo scalar matrices.

For uniqueness, a conjugator between two normalized lifts
is scalar modulo each successive power by the same argument,
removing its previous scalar part before the next step.
This proves the assertion functorially. After this
normalization the bases are arbitrary up to common
scalar, so fix one diagonal entry of one basis matrix equal to
$1$. This leaves exactly $f$ variables. Use the same
elements lifted to $G_F$, matrix entries and prescribed
lifts of their values, prolongations at $\Sigma$, and
distinguished matrix entry for all auxiliary sets.

After augmentation the representative satisfies the
original slice conditions and therefore equals the
original representative by uniqueness. The local maps
are now given by the indicated restrictions in these bases. The
completed tensor product and the base change assertions
follow by imposing the local equations in these bases.
Invariance makes them independent of the remaining basis
variables. All the constructions commute with reduction
of coefficients and passage to complete local rings by
inverse limits.
\end{proof}

For a $G_{F^+,T}$-module $M$ over $\kappa$, write $h^i(M)$
and $h^i_v(M)$ for the global and local dimensions, using
ordinary cohomology. Set $M=\mathfrak g$ and $M'=\mathfrak g(1)$.
In degree one impose $L_v=0$ at $\Sigma$ and
\eqref{eq:tw-tangent} at $\mathcal Q$, with $L_v^\perp$
on the dual side. Write $s$ and $s'$ for the dimensions
of these global subspaces. In particular the dual problem
at $\Sigma$ has no local conditions.

\begin{theorem}\label{th:tw-gen}
The minimal number of topological generators of
$R_{\mathcal Q}^{\square_\Sigma}$ over $R_{\rm loc}$ is
\begin{equation}\label{eq:tw-gen}
          t-1-d\binom n2+s'-h^0(M').
\end{equation}
In particular for every
$t\ge\dim H^1(G_{F^+,\Sigma},M')$ and every $m\ge1$ the
places can be chosen to give a surjection
\begin{equation}\label{eq:tw-surj}
       R_{\rm loc}[[X_1,\ldots,X_g]]
              \longrightarrow R_{\mathcal Q}^{\square_\Sigma},
       \qquad g=t-1-d\binom n2,
\end{equation}
which remains surjective after the local restrictions of
Lemma~\ref{lem:tw-functors}.
\end{theorem}
\begin{proof}
We spell out the duality calculation. We use
\cite[I, Cor.~2.3, Thm.~2.8, pp.~28, 31, Lemma~4.9 and
Thm.~4.10, pp.~56--57, Thm.~5.1 and Remark~5.2, pp.~67--68]{MilADT}.

The set of places for those results is $T$ together with
all infinite places, hence the order of $M$ is a unit
in the ring of integers outside that set. The modules are
finite and the local fields at finite places have
characteristic zero. The dual of $M$ in those statements
identifies with $M'$ by the matrix trace followed by
$\operatorname{Tr}_{\kappa/\mathbb F_\ell}$ and the
cyclotomic twist. The field trace pairing is perfect by
separability. Thus the annihilators of $\kappa$-subspaces
are the computed ones, since one can multiply the first
argument by every scalar before taking the field trace.
At real places positive degree and Tate cohomology vanish
as $\ell$ is odd.

Write $P=\bigoplus_{v\in T}H^1_v(M)$, $L=\bigoplus L_v$
and let $A$ be the global image in $P$. Write $\mathcal K^i$
for the kernel of localization in degree $i$ at the
specified places, using Tate cohomology at infinity.
By Poitou--Tate the global image on the dual side is
$A^\perp$. Thus $s=h^1(M)-\dim A+\dim(A\cap L)$ and
$s'=\dim\mathcal K^1(M')+\operatorname{codim}_P(A+L)$, giving
\[
          s-s'=h^1(M)-\dim\mathcal K^1(M')-\dim P+\dim L .
\]
The degree-two part and the kernel pairing give
\[
 h^2(M)-\dim\mathcal K^1(M')=\sum_{v\in T}h^2_v(M)-h^0(M').
\]
The global and local Euler characteristics give respectively
\begin{align*}
 h^1(M)&=h^0(M)+h^2(M)+dn^2-\sum_{v\mid\infty} h^0_v(M),\\
 \dim P&=\sum_{v\in T}\bigl(h^0_v(M)+h^2_v(M)\bigr)+dn^2 .
\end{align*}
In the second line only places above $\ell$ contribute
to the last term, with local degrees summing to $d$.

At each real place the image of conjugation is $(U,1)j$
with $U$ symmetric since the multiplier is $-1$ and the
square is $1$. The fixed Lie algebra has dimension
$\binom n2$ by identifying it with skew matrices, using
$X\mapsto U^{-1}X$. By Lemma~\ref{lem:tw-local-ring}
the formulas reduce to
\[
 s-s'=h^0(M)-h^0(M')-\sum_{v\in\Sigma}h^0_v(M)
                    +t-d\binom n2 .
\]

Compute the tangent space over the closed point of
$R_{\rm loc}$, temporarily keeping the pairing. First-order
group-valued lifts are given by a global cocycle $z$ with
values in $M$ by multiplying the residual lift on the left
by $1+\eta z$. The group law gives the cocycle relation
including the negative transpose action. At a place with a chosen basis
the local matrix must be constant, so writing $f_v=1+\eta X_v$
requires $z(g)=gX_v-X_v$ there.

Thus the cocycle class must
belong to the space of dimension $s$. Passing to cocycles
adds $n^2-h^0(M)$, and choosing local bases adds
$\sum_{v\in\Sigma} h^0_v(M)$. Strict global changes of
basis act freely because a basis has been chosen, subtracting
$n^2$. Forgetting the pairing subtracts exactly one
dimension by Lemma~\ref{lem:tw-functors}, since a fixed
representative with local bases has trivial stabilizer. The result
is \eqref{eq:tw-gen}.

For a local map $R_{\rm loc}\to B$ with common residue
field this tangent space is dual to
$\mathfrak m_B/(\mathfrak m_B^2+\mathfrak m_{\rm loc}B)$.
Indeed after killing the latter ideal the ring is $\kappa$
plus the indicated square-zero vector space. Lifting a
basis suffices by Nakayama and successive approximation
in powers of $\mathfrak m_B$, and any generating set
must span the quotient. This proves minimality.
Now apply Proposition~\ref{prop:tw-select} to the entire
initial dual group. Corollary~\ref{cor:tw-dual} gives
$s'\le h^0(M')$, proving \eqref{eq:tw-surj}. In particular
the stated lower bound on $t$ forces $g\ge0$. The final
assertion follows by completed base change.
\end{proof}

\begin{proposition}\label{prop:tw-rel}
For $\mathcal Q=\varnothing$ and $\mu_\ell\not\subset F$
take a minimal presentation
\[
              A=R_{\rm loc}[[X_1,\ldots,X_a]]
                     \longrightarrow B=R_{\varnothing}^{\square_\Sigma}.
\]
Its kernel $J$ is generated by at most $a+1+d\binom n2$
elements. The same upper bound holds after imposing closed
local restrictions on both rings as above, using the
induced presentation.
\end{proposition}
\begin{proof}
Here $h^0(M')=0$, so by \eqref{eq:tw-gen}
\[
              a+1+d\binom n2=\dim H^1(G_{F^+,\Sigma},M').
\]
We give the obstruction argument. Let $V=J/\mathfrak m_AJ$
and $\widetilde B=A/\mathfrak m_AJ$, an extension of
$B$ by $V$ with square-zero kernel killed by the maximal
ideal. Work with the universal representation over $B$,
its local bases, and any lifting pairing as above to
give a homomorphism into $\mathcal G_n(B)$.

Write $C^\bullet$ for the ordinary continuous inhomogeneous
cochains of $G_{F^+,\Sigma}$ with coefficients in $M$,
$C^\bullet_{\rm loc}$ for the sum at the places of $\Sigma$,
and $r$ for restriction. Form the complex
\[
     D^i=C^i\oplus C^{i-1}_{\rm loc},\qquad
     \partial(x,y)=(dx,rx-dy)
\]
with negative terms zero. Lift the homomorphism to a
continuous set map $\tilde r$ into $\mathcal G_n(\widetilde B)$
with the prescribed multiplier. Such lifts exist entrywise.
For continuity choose an open ideal meeting $V$ trivially,
use its inverse map on the image and choose lifts on the
finitely many other cosets. The component is fixed and
the multiplier specifies the second coordinate. Also
choose matrix lifts $\tilde f_v$ of the basis matrices.

Define $x(g,h)$ by
$\tilde r(g)\tilde r(h)=(1+x(g,h))\tilde r(gh)$.
At each split place let $\rho_v$ be the prescribed local
matrix over $\widetilde B$ from $R_{\rm loc}$, and define
$y_v(g)$ by
\[
       \tilde f_v\,\tilde r(g)\,\tilde f_v^{-1}
                           =(1+y_v(g))\rho_v(g)
\]
on the matrix coordinate. All errors lie in $M\otimes V$,
with conjugation given by the residual action because
$\mathfrak m_A V=0$. Associativity gives $dx=0$ and
multiplying the last equations gives $rx=dy$.

Changing
the set lift on the left by $1+u(g)$ and the basis matrices on
the left by $1+w_v$ changes $(x,y)$ by
$(du,ru-dw)$. We obtain a class in $H^2(D^\bullet)\otimes V$.
After any quotient of $V$, its vanishing gives a genuine
group-valued lift with the desired local matrices by
the same correction formulas.

The induced map $V^\vee\to H^2(D^\bullet)$ is injective.
Indeed for a nonzero functional with vanishing image we
would get a lift with bases to $A/J_0$ where $J_0$ is the
inverse image of its kernel in $J$. Forgetting the pairing
gives an $R_{\rm loc}$-algebra section of $A/J_0\to B$ by
universality. Subtract the composite of $A\to B$ and this
section from $A\to A/J_0$. The result is a derivation
over $R_{\rm loc}$ into $J/J_0\simeq\kappa$ since the
kernel is square-zero. It kills
$\mathfrak m_A^2+\mathfrak m_{\rm loc}A$, which contains
$J$ by minimality. On $J$ it is the nonzero quotient map,
a contradiction.

Finally the short exact sequence of complexes defining
$D^\bullet$ gives
\[
 \dim H^2(D^\bullet)=
     \dim\operatorname{coker}\big(H^1(M)\to
                  \textstyle\bigoplus_{v\in\Sigma}H^1_v(M)\big)
                       +\dim\mathcal K^2(M).
\]
By \cite[I, Thm.~4.10(a),(b), pp.~56--57]{MilADT}
the first term is the dimension of the localization
image for $H^1(M')$, and the second is the dimension of
its kernel. Thus the sum has the required value. Apply
Nakayama to $J$ and then take the local quotient to
obtain the two claims.
\end{proof}

\subsection{Patching over the unrestricted local algebra}
\label{sec:tw-patch}

\sectionopening{In this subsection, we patch over the local algebra
before imposing the additional local conditions. We apply the
presentation of Section~\ref{sec:tw-presentation}.}

We give the limiting construction with two different
choices of local conditions at $\Sigma$. It is useful to
perform the patching before taking either local quotient.
In particular, only a containment of closed sets on the
special fibers is needed for the comparison. Compare
Taylor's proof \cite[Thm.~4.1, pp.~212--221]{Tay08}.
We retain the odd prime, polarization, splitting and
image assumptions of Section~\ref{sec:tw-presentation}.

Fix $t\ge\dim H^1(G_{F^+,\Sigma},M')$ and set
\[
       g=t-1-d\binom n2,\qquad f=n^2|\Sigma|-1,\qquad
       r=f+t,\qquad A=R_{\rm loc}[[X_1,\ldots,X_g]] .
\]
For every $m\ge1$ choose a set $\mathcal Q_m$ as in
\eqref{eq:tw-surj}. Identify the product of the auxiliary
cyclic groups with $\Delta_m=(\Z/\ell^m)^t$ by choosing
generators. Write
\[
   R_m=R_{\mathcal Q_m},\qquad B_m=R_m[[Z_1,\ldots,Z_f]],
   \qquad R_0=R_{\varnothing},
\]
with $B_m$ the algebra with bases of
Lemma~\ref{lem:tw-functors}. The base problem uses no
auxiliary primes. Let $\mathfrak b_m$ denote the group
augmentation ideal.

Let $I_1,I_\chi\subset R_{\rm loc}$ give two choices
of closed local conditions, invariant under change of
lifting basis. Use the same letters for their extensions
to $A$. Denote by $R_0^{(1)}$ the corresponding unframed
local restriction of $R_0$ on the first side. Write
$A_i=A/I_i$ for $i=1,\chi$. Suppose
\begin{equation}\label{eq:tw-rad}
    V(I_1+\lambda A)\ \subseteq\ V(I_\chi+\lambda A)
                                  \quad\text{in }\operatorname{Spec}A .
\end{equation}
Assume $A_\chi$ has irreducible spectrum of dimension
at most $r+1$ and $A_1$ satisfies (P4) of
Section~\ref{sec:patch-crit}. Here as before $\lambda$
is the maximal ideal of $\mathcal O$.

\begin{theorem}\label{th:tw-patch}
Suppose at every $m\ge1$ we have finite modules
$H_m^{(i)}$ over the unrestricted $R_m$, for $i=1,\chi$,
satisfying the following conditions.
\begin{enumerate}
\item Both are free over $\mathcal O[\Delta_m]$ via
the maps of Lemma~\ref{lem:tw-functors}, of the same
positive rank $h$ independent of $m$.
\item There is an $R_m$-linear isomorphism
$H_m^{(1)}/\lambda \simeq H_m^{(\chi)}/\lambda$.
\item On $H_m^{(i)}[[Z_1,\ldots,Z_f]]$ the $B_m$-action
kills the image of $I_i$ under the local map in the chosen basis.

\item There is a fixed finite free $\mathcal O$-module
$H_0$ with $R_0^{(1)}$-action and isomorphisms
\[
             H_m^{(1)}/\mathfrak b_m H_m^{(1)}
                              \simeq H_0
\]
over $R_m/\mathfrak b_m R_m=R_0$.
\end{enumerate}
Then the kernel of $R_0^{(1)}\to\operatorname{End}_{\mathcal O}(H_0)$
is nilpotent. In particular every characteristic-zero
point of $R_0^{(1)}$ factors through the image algebra.
If $I_1=I_\chi$ and $\operatorname{Spec}A_1$ is
irreducible of dimension at most $r+1$, a single system
with items~1, 3 and~4 suffices, without (P4).
\end{theorem}

\begin{proof}
Put
\[
   S_\infty=\mathcal O[[Z_1,\ldots,Z_f,Y_1,\ldots,Y_t]],
        \qquad S_m=\mathcal O[\Delta_m][[Z_1,\ldots,Z_f]] .
\]
Map $S_\infty$ to $S_m$ by sending $1+Y_j$ to the
$j$-th group generator. The kernel is generated by
$(1+Y_j)^{\ell^m}-1$. Indeed in the quotient the indicated
group elements define an inverse homomorphism from $S_m$,
and both maps are continuous in the maximal ideal
topologies. These relations lie in $\mathfrak m_{S_\infty}^{m+1}$
by induction, since taking an $\ell$-th power of $1+x$
raises the order of its difference from $1$ by at least
one when $x$ lies in the maximal ideal.

For each $m$, choose one surjection $\phi_m:A\to B_m$
as in \eqref{eq:tw-surj}. Lift the map
$S_\infty\to S_m\to B_m$ to a local map
$\gamma_m:S_\infty\to A$ by lifting the variables.
Compose $\phi_m$ with setting the variables for the bases to zero and
augmenting the group, then project to $R_0^{(1)}$.
Call the resulting surjection $\beta_m:A\to R_0^{(1)}$.
It kills $I_1$ and its composite with $\gamma_m$ is
the augmentation. Choose bases of the modules in item~1
corresponding modulo $\lambda$ under item~2.

This is
possible by lifting a basis and using the determinant
test over the local group ring. Extending in the basis
variables, we obtain actions
\[
                u_m^{(i)}:A\longrightarrow M_h(S_m)
\]
via $\phi_m$. They agree modulo $\lambda$ and the
composites with $\gamma_m$ are the scalar quotient map.
After all variables are augmented, item~4 identifies
the first action with the action through $\beta_m$
on $H_0$ by a matrix $D_m\in\GL_h(\mathcal O)$, in a
fixed basis of $H_0$.

We detail the passage to a limit because the auxiliary
sets need not be nested. Modulo any fixed power $j$ of
the maximal ideal the rings $S_m$ are canonically the
same as $S_\infty$ for $m\ge j$. Consider the reductions
of $\gamma_m,\beta_m,u_m^{(i)}$ and $D_m$ modulo the
$j$-th maximal ideal powers of their respective targets,
using the coefficient ring for the matrices. There are
only finitely many choices. Indeed the rings have finite
residue fields, and the maps are continuous and determined
by finitely many topological generators.

For the module
actions, continuity also follows because a finite module
over the local ring $A$ is killed by some power of its
maximal ideal when the underlying set is finite, by
stabilization and Nakayama. Successively take infinite
subsequences with constant reductions, and use a diagonal
subsequence. This gives maps
\[
   \gamma:S_\infty\to A,\qquad \beta:A\to R_0^{(1)},\qquad
   u^{(i)}:A\to M_h(S_\infty)
\]
and $D\in\GL_h(\mathcal O)$. The map $\beta$ is surjective
because it is so modulo each power and its image is
compact.

The composite identities persist. In fact at
each precision the outer map eventually has a fixed open
kernel after reduction, so one can use sufficiently high
precision in the inner map. The actions kill the respective
$I_i$, agree modulo $\lambda$ and give the scalar action of
$S_\infty$ via $\gamma$. The matrix $D$ still gives the
first augmented identification.

Write $M_i$ for the resulting $A_i$-modules, each free
of rank $h$ over $S_\infty$. These are finite over $A_i$
because the scalar action factors through $A_i$.
The image of $A_\chi$ on $M_\chi$ contains
$S_\infty$ and is a finite submodule of
$\operatorname{End}_{S_\infty}M_\chi$ over it.
Thus $M_\chi$ has full support on $A_\chi$
by the dimension argument in the proof of
Theorem~\ref{th:pc-ihara}(1). Viewed over $A$, the common
reduction has support $V(I_\chi+\lambda A)$ by
Lemma~\ref{lem:pc-nf}(1). This support contains
$V(I_1+\lambda A)$ by \eqref{eq:tw-rad} and lies in it
since the common reduction is also an $A_1/\lambda A_1$-module.
Thus the two closed sets agree.
Use (P4), torsion freeness and Lemma~\ref{lem:pc-nf}(2)
to obtain full support of $M_1$ on $A_1$. With a single
irreducible spectrum the same dimension argument gives
this assertion.

Let $\mathfrak a\subset S_\infty$ be generated by all
the variables. The map $\beta$ factors through
$A_1/\mathfrak a A_1$, and $M_1/\mathfrak aM_1$
is identified with $H_0$ for this action. By
Lemma~\ref{lem:pc-nf}(1) its annihilator in $A_1$
is contained in $\sqrt{\mathfrak a A_1}$. Hence its
image in $R_0^{(1)}$ is nilpotent by Noetherianity,
proving the claim.
\end{proof}

The dimension required above has a useful numerical form.
If the restricted local algebra $R_{\rm loc}/I_\chi$ has
dimension at most $1+n^2|\Sigma|+d\binom n2$, the predicted
upper bound after adjoining $g$ variables is
\[
                   1+n^2|\Sigma|+d\binom n2+g=1+f+t.
\]
We now construct the modules at every finite level of this
argument for the marked family.

\subsection{Construction from the marked spaces}
\label{sec:tw-modules}

\sectionopening{In this subsection, we construct the modules of
Theorem~\ref{th:tw-patch} from automorphic forms with the prescribed
components and prove their compatibility under change of
level.}

Use the definite group and the marked types of
Section~\ref{sec:tw-global}. Keep the hypotheses there
on the field, weights and cohomological comparisons in
rank $n=p,p'$ or $N$, take $\ell$ split in $B$ and use
maximal compact level at every place above $\ell$. At
a finite set $R$ of other split places away from the
markings take Iwahori level. Use maximal compact level
everywhere else except at the markings and at the varying
places.

Let $\Sigma$ consist exactly of the places below
$R$ and the markings, and all places above $\ell$.
Here $R$ and the
markings are written with one representative per pair.
Assume that all stabilizers at the base level have order
prime to $\ell$, for instance $[F(\mu_\ell):F]>n$.
This persists on passing to every smaller level in use.

For the first system require Iwahori invariants at $R$.
For the second take on right translation the characters
\begin{equation}\label{eq:tw-iwchi}
               g\longmapsto\prod_{j=1}^n
                         \chi_{v,j}(\bar g_{jj}),\qquad v\in R ,
\end{equation}
where each $\chi_{v,j}$ is a character of the residue
units of $\ell$-power order. Thus in the function model
of Lemma~\ref{lem:tw-free} one tensors the coefficient
lattice with the inverse character. One may choose the
$n$ characters at $v$ pairwise distinct if the $\ell$-part
of $q_v-1$ is at least $n$. Include the finitely many
values in $\mathcal O$.

Fix a residual eigensystem occurring in the first base
module. Use the associated $\bar\rho$ and assume its
image on $G_{F(\mu_\ell)}$ satisfies \eqref{eq:adequate}.
This is an assumption of residual occurrence, distinct
from constructing a residual representation on the Galois
side. In particular, when working in rank $N$ with the
residual tensor this occurrence has to be supplied.

We describe the closed local conditions at the markings
and at $R$. For a marking $x$, prescribe the action of
inertia to be conjugate to the direct sum of the $n$
fixed tame characters of the marked orbit. This uses
the order prime to $\ell$ and its distinct characters
even after reduction. At $v\in R$ require the equations
\begin{equation}\label{eq:tw-iwring}
      \det(1-X\rho(i))=\prod_{j=1}^n
             \big(1-X\chi_{v,j}(\overline{a_{F_v}(i)})\big)
                              \qquad (i\in I_{F_v})
\end{equation}
on the second side, and use all $\chi_{v,j}=1$ on the
first. In particular the local equations reduce to the
same equations over $\kappa$.

\begin{lemma}\label{lem:tw-markring}
The marked condition is closed on the local lifting
functor with a chosen basis. Its ring is a power series ring in $n^2$
variables over $\mathcal O$. Every characteristic-zero
constituent of either system at every auxiliary level
satisfies the stated conditions at the markings and $R$.
\end{lemma}
\begin{proof}
For the second assertion use the inertia computation in
Theorem~\ref{th:marked-irr} and Lemma~\ref{lem:product-galois}
at the markings, and Corollary~\ref{cor:first-tame} at
$R$. The former computation gives actual finite inertia
and the direct sum of the specified characters, independent
of the unramified twist.

The latter gives characteristic
polynomials, which are unchanged upon semisimplifying.
Both computations hold with the arbitrary further split
levels in use and use the hyperspecial inert levels and
the other protected places. The residual representation
at $x$ thus has the prescribed inertia and a cyclic action
of Frobenius on the lines. In fact the characters are
separated by the element $u$ used in
Proposition~\ref{prop:order}, with differences units.
Its projectors are therefore integral and the identities
on each projector descend to the lattice and then to
the residue field.

Choose a residual basis on these lines, and write the
inertia characters as $\theta_j$ and their values at
$u$ as $z_j$. Impose the characteristic polynomial
$\prod_j(X-z_j)$ at $u$ and the equations
\[
         \rho(i)=\sum_j\theta_j(i)
                \prod_{k\ne j}\frac{\rho(u)-z_k}{z_j-z_k}
                        \qquad (i\in I_{F_x}).
\]
These are closed equations and give exactly the marked
condition. The idempotents split off rank-one summands
over every Artinian ring. Each summand has a unique
generator reducing to the given basis vector whose own
coordinate equals one. Their remaining entries give
$n(n-1)$ arbitrary variables in the maximal ideal.

Order the characters cyclically so that
$z_{j+1}^{q_x}=z_j$. A lift of arithmetic Frobenius
takes each generator to a unit times the next, with
fixed nonzero reduction. The $n$ units
contribute $n$ more independent variables. Conversely
all such choices give a continuous representation.
The chosen Frobenius lift splits the procyclic quotient,
and its action by conjugation on the inertia matrices
is correct by the permutation of the prescribed
characters. It suffices to check this on the generator
by continuity. This proves the ring assertion.
\end{proof}

At each $v\mid\ell$ allow any one closed local quotient
invariant under strict conjugacy, common to both sides.
So far we require only that every characteristic-zero
Galois representation occurring after localization at
the indicated system, at the base and at each auxiliary
level on both sides, satisfy this quotient. This statement
about integral points means that in the chosen residual
basis the map to the integers of a sufficiently large
coefficient field kills the prescribed ideal. One can
always take the unrestricted quotient for the construction
of modules. The dimension and component requirements
of Theorem~\ref{th:tw-patch} are separate.

\begin{proposition}\label{prop:tw-modules}
With these choices the restricted local ideals
$I_1,I_\chi$ satisfy \eqref{eq:tw-rad}. The marked
spaces give modules satisfying all four numbered
conditions of Theorem~\ref{th:tw-patch}. The image of
$R_0^{(1)}$ on $H_0$ is the localized first spherical
Hecke algebra.
\end{proposition}
\begin{proof}
The local ideals are generated by the given local
conditions, so the equality of their reductions follows
from \eqref{eq:tw-iwring}. The module construction uses
the \emph{same} auxiliary sets and residual roots on both
sides. We explain why this is possible.

Before localization the two lattices at each level have
canonically identified reductions after fixing a generator
of the additional coefficient line. Indeed all characters
of \eqref{eq:tw-iwchi} reduce to one. Evaluation on
representatives gives fixed modules under stabilizers,
and taking these fixed modules commutes with reduction
by averaging since their orders are units. Equivalently
one obtains all functions satisfying the common reduced
transformation law. The identification commutes with
good Hecke operators, group actions, the $B_{v,j}$ and
the level maps since they are defined by the same right
translations at places where the coefficients do not vary.

Take first the two base lattices. Use the simultaneous
good operators on their direct sum, with either of
the finite omission sets allowed in
Corollary~\ref{cor:tw-fixed}. They generate the same
algebra for every such omission by density on the
direct sum. Localize at the specified residual system.
The reduction isomorphism persists because localization
is projection by a common idempotent. Both summands
remain nonzero by Nakayama. In particular the same
residual system occurs on the second side.

At level
$\mathcal Q_m$ pull back the maximal ideal along the
surjection of the common good algebra onto that at
base level, again on the direct sum. There is a single
Galois representation over this localized algebra, by
the proof of Theorem~\ref{th:tw-order}. Indeed all
constituents have the same marked inertia roots and
the same cycling of their lines, so the construction in
\eqref{eq:order-coeff} applies simultaneously. It gives
the same residual matrices as at the base. Use
Corollary~\ref{cor:tw-fixed} with the coefficient ring
chosen for both base systems.

Take $H_m^{(1)},H_m^{(\chi)}$ to be the two projected
modules of Theorem~\ref{th:tw-order}. Their reductions
are identified since the limit projectors coincide on
reduction. They are free of fixed positive rank over
the group ring by that theorem and
Corollary~\ref{cor:tw-fixed}, with equal ranks by the
base reduction. Write $\mathbb T_{e,m}$ for the image
of the common localized algebra on their direct sum.
By Theorem~\ref{th:tw-order} the action on both modules
comes from a single homomorphism
\[
                      R_m\longrightarrow\mathbb T_{e,m}.
\]
Indeed the representation over the image is polarized,
unramified outside $T$ and satisfies the auxiliary condition
at every chosen place.

For the latter use the full
Frobenius summand and the diamond action on inertia.
Its group ring map is precisely right translation. The
homomorphism is onto because the traces at good places
are the generating first Hecke operators in the fixed
normalization. The two reductions already intertwine the
common algebra. This proves item~2 for the entire $R_m$,
including its action through nonreduced quotients.

For item~3, first set all basis matrices to the identity.
For $i=1,\chi$ replace $\mathbb T_{e,m}$ by its image on
$H_m^{(i)}$. Only the coordinates of this image enter the
verification of the local equations for $i$. They hold on each
characteristic-zero constituent by
Lemma~\ref{lem:tw-markring} and the coefficient-place
hypothesis. In the universal slice, specialize the representation
over the order to each coordinate; the result is strictly
equivalent to the slice representative, and the equations
are invariant. Since the order injects into the product of
its characteristic-zero coordinates, the equations vanish
on it. No reducedness of the deformation ring is needed.
Formal changes of basis preserve this by invariance modulo
every power of the maximal ideal.

For item~4 take $H_0$ to be the localized first base
lattice. Its $R_0^{(1)}$-action is obtained in just the
same way, with image the good algebra. The norm followed
by the inverse base-level isomorphism of
Theorem~\ref{th:tw-order} identifies the coinvariants
with this lattice and respects the good operators away
from $\mathcal Q_m$. It respects the full $R_0$-action
as well. Indeed after taking coinvariants the auxiliary
representation is unramified at $\mathcal Q_m$ and
its good traces act as the base traces. All group
traces therefore agree by continuity and density.
Formula~\eqref{eq:order-coeff} gives identical matrices
in the common marked basis, hence the same deformation
over the base image algebra. This proves the claim.
\end{proof}

\section{Lifting in the Fontaine--Laffaille range}\label{sec:grp19}

\sectionopening{In this section, we prove a lifting theorem in the Fontaine--Laffaille range and determine the components at the unipotent places.}

\subsection{A lifting theorem in the Fontaine--Laffaille range}
\label{sec:tw-fl}

\sectionopening{In this subsection, we apply the patched module of
Proposition~\ref{prop:tw-modules} to a crystalline lift in the
Fontaine--Laffaille range and prove Theorem~\ref{th:tw-autom}.}

Use the convention that the Hodge--Tate weight of
$\Q_\ell(1)$ is $-1$, so the weights of a crystalline
representation are the filtration indices on its de Rham
module. For each embedding $\phi$ inducing one of the
chosen places over $\ell$, let $2h_{\phi,i}$ be the
angular exponents in rank $n$, in strictly decreasing
order as $i$ runs from $1$ to $n$. For the product type
use all sums of the two given lists. Set
\begin{equation}\label{eq:tw-ht}
             \mathcal H_\phi=
             \big\{(n-1)/2+h_{\phi,i}:1\le i\le n\big\}.
\end{equation}
We take $\ell$ split completely in $F$. Hence there is
one such embedding at each chosen place. The local assertion
below is independent of the construction of the
automorphic Galois representations.

\begin{lemma}\label{lem:tw-cris}
Suppose $\mathcal H_\phi$ is regular, with diameter
strictly less than $\ell-1$, and there is a crystalline
lift of this type of the specified local residual
representation. The crystalline quotient for lifts with a chosen basis of this
type is isomorphic to a power series ring over $\mathcal O$
in $n^2+\binom n2$ variables.
\end{lemma}
\begin{proof}
Use Booher and Levin \cite[Def.~1.1.1, Thm.~A,
Remark~1.1.2, Example~1.1.3, pp.~1--3, Fact~2.4.2,
p.~9, Thm.~6.4.4 and Remark~6.4.5, pp.~36--37]{BooLev}. Their coefficient
group here is the split group $\GL_n$ and the local
field is $\Q_\ell$.

Its derived group is simply connected
and the adjoint group's algebraic fundamental group has
order $n$. The $n$ distinct integral weights have diameter
at least $n-1$, so $\ell>n$. The pairing of the Hodge
cocharacter with each root is a difference of these
weights, strictly less than $\ell-1$. The condition
also holds in the opposite sign convention. The lift
gives nonemptiness. By regularity, condition~(i) of
\cite[Thm.~6.4.4]{BooLev} is automatic, as explained in
\cite[Remark~6.4.5(1)]{BooLev}. Thus one need not assume
separately that the cocharacter is a potential Hodge type.
The given lift supplies (iii). Let $\mu$ be the dominant
representative of the Hodge type. The projective Kisin resolution
is an isomorphism after inverting $\ell$
\cite[Prop.~3.3.8(ii)--(iii), p.~14]{BooLev}. Lift the
characteristic-zero point to this resolution and extend it
over the valuation ring by properness. Reduction gives a Kisin
lattice of dominant shape $\mu^\prime\le\mu$, hence of type at most $\mu$, possibly over a finite residue
extension. Since the derived group is simply connected and the
root pairings are in the Fontaine--Laffaille range,
\cite[Cor.~6.1.12, p.~31]{BooLev} gives a single reduced point
after residue extension. The structure morphism is therefore
an isomorphism by faithfully flat descent. In particular its unique
rational point gives the dominant shape $\mu^\prime\le\mu$
over the given residue field as required in
\cite[Thm.~6.4.4]{BooLev}. This proves (ii).

Thus
the ring of lifts with a chosen basis is formally smooth. Its relative dimension
is $n^2$ plus the flag dimension $\binom n2$ since the
parabolic is a Borel. This quotient is characterized by
the crystalline condition on characteristic-zero points
and flat closure, hence is invariant under strict
conjugacy. In particular no determinant has been fixed.

For clarity, choose a presentation by a power series
ring $P$ using a basis of the relative cotangent space.
The kernel is contained in $\mathfrak m_P^2+\lambda P$.
If nonzero let $e\ge1$ be the least maximal ideal order
of its nonzero members. Formal smoothness lifts the
induced map from the quotient to $P/\mathfrak m_P^e$
through $P/\mathfrak m_P^{e+1}$. Comparing the resulting
map on $P$ with the natural projection gives a derivation
into $\mathfrak m_P^e/\mathfrak m_P^{e+1}$ vanishing on
$\mathfrak m_P^2+\lambda P$. This contradicts the choice
of $e$. Thus the ring is a power series ring, and its
relative dimension gives the number of variables.
\end{proof}

\begin{theorem}\label{th:tw-autom}
In the situation of Section~\ref{sec:tw-modules} suppose
$\ell$ is completely split and the diameters in
\eqref{eq:tw-ht} are strictly less than $\ell-1$.
Suppose the localized systems in that construction are
crystalline of those types at the chosen places above
$\ell$, as proved in Theorem~\ref{th:ht-marked} below.
Take the local conditions there to be the
corresponding crystalline quotients. If $R\ne\varnothing$,
assume the dimension and component hypotheses of
Theorem~\ref{th:tw-patch} on $A_1,A_\chi$.
For $R=\varnothing$ no such hypotheses are necessary.

Then any continuous lift of $\bar\rho$ to the integers
of a finite extension of the coefficient field satisfying
\eqref{eq:tw-tracepol}, unramified outside the places
above $\Sigma$, with the prescribed marked inertia,
unipotent inertia at $R$ and the stated crystalline types,
is attached to a cuspidal system in the first base space.
Here attachment means isomorphism of Galois representations
over $\overline{\Q}_\ell$ and the good-place normalization
of Theorem~\ref{th:span-first}.
\end{theorem}
\begin{proof}
Here the stabilizer condition follows automatically.

Since $\ell$ splits completely in $F$, the local degree
of adjoining $\mu_\ell$ is $\ell-1$ by Eisenstein and
so is the global degree. This exceeds $n$ since
$\ell>n$ and both are odd. The crystalline quotients
are nonempty because of the fixed base system, which occurs in characteristic zero
after localizing the torsion-free lattice. To see the
factorization through an integral quotient it suffices
to check the condition after inverting $\ell$ on the
individual coordinates, since the integers of each
coefficient field inject into the field.

For
$R=\varnothing$ use one system. Each marking contributes
$n^2$ local variables by Lemma~\ref{lem:tw-markring},
and each place above $\ell$ contributes
$n^2+\binom n2$ by Lemma~\ref{lem:tw-cris}. Thus $A_1$
is a power series ring over $\mathcal O$ in exactly $r$
variables, an integral domain of dimension $r+1$.
The dimension calculation here and above follows by
successively removing the regular power series variables
\cite[Lemma~10.60.13]{StDim}.
In either case Theorem~\ref{th:tw-patch} and
Proposition~\ref{prop:tw-modules} give nilpotent kernel
for the map from $R_0^{(1)}$ onto the base Hecke algebra.

For a lift with values in a larger coefficient ring
$\mathcal O'$ one can first use
$\mathcal O+\mathfrak m_{\mathcal O'}$. This is a
complete local ring of residue field $\kappa$, finite
over $\mathcal O$, and contains the entries since the
specified residual matrices are over $\kappa$. Membership
in the local quotients can be checked in $\mathcal O'$.
The lifting point therefore factors through the base
Hecke algebra. Every such characteristic-zero character
is the character of a constituent.

Indeed the algebra
embeds after scalar extension in the product of the
finitely many coordinate fields, and a character
differing from each coordinate contradicts the vanishing
of the product of elements killing them one at a time.
Equivalently, over a common splitting field the algebra
is a finite product of copies of that field. The
specialization of the universal representation has
the same strict class as the given lift. By
Proposition~\ref{prop:definite-pair} the constituent
transfers to a cuspidal representation with the specified split local
conditions and hyperspecial inert level. This proves
the assertion.
\end{proof}

\subsection{The components at the unipotent places}
\label{sec:tw-ihara}

\sectionopening{In this subsection, we determine which components at
the unipotent places meet the support of the patched module. The
conclusion of Proposition~\ref{prop:tw-ihara} complements
Theorem~\ref{th:tw-autom}.}

We remove the local component hypotheses of
Theorem~\ref{th:tw-autom} when the residual representations
at $R$ are trivial. We give the argument for the whole
completed product at once. For a single place the result
is Taylor's \cite[Prop.~3.1(1)--(3), pp.~195--197]{Tay08}.
We include details about specialization of the commuting
matrices and irreducibility after completion.

\begin{proposition}\label{prop:tw-ihara}
In Theorem~\ref{th:tw-autom}, suppose that at each $v\in R$
the restriction of $\bar\rho$ to the whole decomposition
group is trivial and that the $\ell$-part of $q_v-1$ is
at least $n$. Choose the characters in
\eqref{eq:tw-iwchi} pairwise distinct at each such place.
Then the dimension and component hypotheses there hold.
\end{proposition}
\begin{proof}
We may take $R$ nonempty and $\ell>n$ by the weight
condition, with $n>1$. By Lemmas~\ref{lem:tw-markring}
and~\ref{lem:tw-cris} all variables other than those of
the local factors at $R$ give a power series algebra in
\[
                c_0=g+n^2(|\Sigma|-|R|)+d\binom n2
\]
variables over $\mathcal O$. Thus $c_0+|R|n^2=r$.

\proofstep{The finite type model}
At one place put $q=q_v$, take \emph{arithmetic}
Frobenius for the matrix $U$ and a generator of the tame
pro-$\ell$ inertia quotient for $S$. Write $\alpha_i$
for the prescribed values at this generator, evaluated
by reciprocity as in \eqref{eq:tw-iwring}. Inertia
surjects onto residue units and the $\ell$-primary
quotient factors through the tame pro-$\ell$ parameter.
Thus the generator maps to a generator of this quotient,
so distinct characters give distinct values.

The local factor is the completion at $(I_n,I_n)$ in the
special fiber of the scheme of invertible matrices
\begin{equation}\label{eq:tw-matrices}
        USU^{-1}=S^q,\qquad
         \det(T-S)=\prod_{i=1}^n(T-\alpha_i).
\end{equation}
Indeed a lift over an Artinian test ring has trivial
reduction, so its image lies in a finite
$\ell$-group. The inertia action factors through the
single pro-$\ell$ parameter of the proof of
Proposition~\ref{prop:monodromy}. The Frobenius action
there gives exactly the displayed relation. Conversely
powers of any such pair give the lift on the semidirect
product because both matrices have finite $\ell$-power
order and the chosen Frobenius splits the unramified
quotient.

The characteristic polynomial determines
those of all positive powers by integral symmetric
polynomials, hence the inertia equations by continuity.
The completed product is consequently the completion of
the product of these schemes and $\mathbb A^{c_0}_{\mathcal O}$
at the indicated point, with affine coordinates zero.
This follows also by the identical description on Artinian
test rings.

Write $X_1,X_\chi$ for the two finite type products,
and $Y=S-I_n$ locally. Their common special fiber is given
at every place by $Y$ of characteristic polynomial $T^n$
and $U$ invertible commuting with $Y$. Indeed $Y^n=0$
and $(1+Y)^{q-1}=1$ in the special fiber. In $X_\chi$
even over $\mathcal O$ the equation is commutation with
$S$, since the polynomial with the distinct $\alpha_i$
divides $T^{q-1}-1$ over $\mathcal O$ and we may use
Cayley--Hamilton.

\proofstep{The unipotent product}
On $X_1$ stratify by the Jordan partition of $Y$ at each
place. Use the constant-rank loci of the powers of $Y$,
with the nilpotent orbits of \cite[Lemma~2.5,
pp.~191--193]{Tay08} as locally closed bases. For the
component calculation we may pass to reduced structures.
For a partition $\sigma$ the orbit is smooth over
$\mathcal O$ of relative dimension $n^2-z_\sigma$ where
$z_\sigma$ is the dimension of the centralizer, and
locally $Y$ is conjugate to the fixed Jordan matrix.

The invertible centralizer is open in affine space of
dimension $z_\sigma$. There is a fixed conjugator of
the Jordan matrix to $(1+Y)^q-1$. In each Jordan block
$\mathcal O[t]/t^b$ with $Y$ multiplication by $t$, use
substitution $t\mapsto(1+t)^q-1$, invertible since $q$
is a unit. Hence the choices of $U$ form locally a
translate of that centralizer. Each stratum in the
product is smooth with geometrically integral fibers
of dimension $r$. Geometric irreducibility follows also
by conjugating the fixed Jordan matrices with their
centralizer translates over an algebraic closure.

Take the reduced closures of the strata. They are
irreducible since the strata are flat with integral
generic fiber. Each meets both fibers, so every component
of its special fiber has dimension $r$ by
\cite[Lemma~33.19.2]{StVal}. The strata in the ambient
special fiber themselves all have dimension $r$, with
distinct closures since they are disjoint locally closed
irreducible sets. Their closures are all its components.
We show that each such component lies in exactly the
corresponding horizontal closure.

It suffices to check one coordinate at a time. At type
$\sigma$ the characteristic roots of $U$ are strings
\[
              a,\ q^{-1}a,\ \ldots,\ q^{1-b}a,
                         \qquad b\text{ a part of }\sigma ,
\]
one string per part. In fact the spaces
$L_j=\ker Y\cap\operatorname{im}Y^{j-1}$ form a decreasing
$U$-stable filtration and
$Y^{j-1}:\ker Y^j/\ker Y^{j-1}\to L_j$ is an isomorphism
intertwining $U$ on the source with $q^{1-j}U$ on the
target. This follows from
$UYU^{-1}=qY+\text{higher powers of }Y$.

The dimensions of $L_j/L_{j+1}$ count blocks of size $j$,
which gives the strings. This is a closed condition on
monic polynomials with invertible constant term. The map
from ordered nonzero roots to polynomial coefficients is
finite, as the roots and their inverses satisfy monic
equations, and the string equalities on ordered roots
are closed.

At a geometric generic point of a special stratum of
type $\sigma$ with $b_0$ parts, $U$ has $b_0$ distinct
eigenvalues of multiplicities the parts of $\sigma$.
The string assertion gives the upper bound, and distinct
block scalars exhibit equality. Having fewer distinct
roots is closed by the same finite map. If a horizontal
stratum of type $\tau$ specializes there, semicontinuity
of $\dim\ker Y$ gives $\#\tau\le b_0$. Conversely its
strings give at least $b_0$ parts since $q=1$ in the
residue field. Equality and the multiplicities give
$\tau=\sigma$. This proves the claimed uniqueness.
In particular each horizontal closure has just one
special component, generically reduced in that closure
because its own stratum is smooth and open there.

Thus the horizontal closures are precisely the
components of $X_1$, with distinct special components,
nonempty generic fibers of the same dimension and
generically reduced special fibers. Taylor's completion
lemma \cite[Lemma~2.7, pp.~193--195]{Tay08} applies to
the finite type product at the chosen closed point.
It gives horizontal minimal primes of the completion,
the chain condition with dimension $r+1$ and a unique
minimal prime under each prime minimal over $\lambda$.
The dimension identity in (P4) follows by concatenating
maximal chains below and above a prime on a fixed
component. This proves (P4).

\proofstep{Lifting the commuting matrices}
We show first that the reduction of $X_\chi$ in the
sense of killing nilpotents has no vertical components.
For this it suffices to lift a dense set of geometric
closed points of each special stratum to characteristic
zero. In the argument at \cite[p.~199]{Tay08} one must
allow a polynomial in each Jordan block for the commuting
matrix. For example the generic invertible matrix commuting
with a single block $J_2$ has form $aI+bJ_2$ with
$b\ne0$. Conjugation retaining $J_2$ cannot make it scalar.

Take a special point at which $U$ has as many distinct
eigenvalues as $Y$ has Jordan blocks, at every place.
These points form a dense open in each stratum by the
preceding argument. Decompose into the generalized
eigenspaces of $U$. Each is stable under $Y$ and gives
at least one Jordan block for $Y$. Hence it gives exactly
one. In a basis for this block $Y=J_b$ and $U=P(J_b)$
for a polynomial $P$ with nonzero constant term. Indeed
a commuting operator is determined by the image of a
cyclic vector. All choices at a geometric closed point
can be made over a finite residue extension.

Over the integers of the corresponding unramified
coefficient extension lift $S$ on this block to
\[
                  \widetilde S=
            \operatorname{diag}(\alpha_{i_1},\ldots,\alpha_{i_b})
                           +J_b ,
\]
using upper triangular Jordan matrices and distributing
the $n$ prescribed roots among the blocks once each.
Lift $U$ to $\widetilde P(\widetilde S-I_b)$ by arbitrary
coefficient lifts. It is invertible by reduction, commutes
with $\widetilde S$ and has the required reduction.
Lift the change of basis and all extra affine coordinates
as well. These choices give a simultaneous lift in
$X_\chi$ since $\widetilde S^{q-1}=1$. This proves density
of the generic fiber in the total scheme.

Consequently $\ell$ is a nonzero divisor after killing
nilpotents, since the reduced ring injects into its
product of horizontal component domains. This persists
under completion at the specified point by flatness
\cite[Lemma~10.97.3]{StFaith}. Completing the original
ring instead adds at most a nilpotent ideal, because the
nilradical of a Noetherian ring is nilpotent and completion
commutes with finite quotients. Thus all minimal primes
of $A_\chi$ are horizontal. Its dimension is at most
$r+1$ by \cite[Lemma~10.60.13]{StDim} since the special
fiber has dimension at most $r$ after completion by
\cite[Lemma~15.45.1]{StComp}.

\proofstep{One component after completion}
We finish by a simultaneous contraction in
$A_\chi[1/\ell]$. Compare \cite[Lemmas~3.3--3.4,
pp.~200--205]{Tay08}. At the point $x_0$ given by
$U=I_n$, $S=\operatorname{diag}(\alpha_i)$ at each
place, with all affine coordinates zero, the completed
local ring in this generic spectrum is a power series
ring over the fraction field of $\mathcal O$. Indeed,
translate the matrix variables to this point before
inverting $\ell$, which is allowed since the differences
from the special origin lie in $\lambda$.

After inversion
and completion in the translated variables the ambient
ring is the power series ring over the field, as one
sees modulo each power of the variables. The same
calculation with the polynomial equations imposed
computes the completed local quotient. Now the
$\alpha_i$ have invertible differences. The eigenlines
of $S$ have the normalized generators of the proof of
Lemma~\ref{lem:tw-markring}, and $U$ is arbitrary diagonal
in this eigenbasis, reducing to the identity at $x_0$.
This gives independent parameters and proves the assertion.
By faithful flatness of completion the local ring itself
is a domain, so just one component contains $x_0$.

By \cite[Lemma~2.6, p.~193]{Tay08} the closed points of
$A_\chi[1/\ell]$ are dense and each is realized over a
finite coefficient extension $L$ by integral matrices
congruent to the identity and extra coordinates in the
maximal ideal of $\mathcal O_L$. Indeed the contracted
quotient is a finite local order in $L$, and its maximal
ideal maps to the maximal ideal of $\mathcal O_L$.
Fix any one such point. Simultaneously triangularize
each commuting pair in an integral basis with the
diagonal of $S$ in the prescribed order.

Over the field
use the flag of its ordered eigenlines. Intersect the
flag with the lattice, giving saturated submodules,
and take an adapted basis. After rescaling a column by
a unit we may take the change of basis $P$ in
$\mathrm{SL}_n(\mathcal O_L)$. Write the upper triangular
pair in this basis as $U',S'$.

There is a polynomial $P(z)\in\mathrm{SL}_n(\mathcal O_L[z])$
going from $I_n$ at zero to $P$ at one. Indeed Gaussian
elimination over the local ring with unit pivots
expresses $P$ as a product of elementary matrices.
Signed swaps and paired unit scalings are allowed since
\[
 \begin{pmatrix}0&a\\-a^{-1}&0\end{pmatrix}
   = (I+aE_{12})(I-a^{-1}E_{21})(I+aE_{12})
\]
and multiplication by the same expression for $-1$
gives the paired scaling. Multiply the parameter of
each elementary factor by $z$. Put
$D(z)=\operatorname{diag}(z^{n-1},z^{n-2},\ldots,1)$.
Conjugate the pair
\[
         I_n+zD(z)(U'-I_n)D(z)^{-1},
                   \qquad D(z)S'D(z)^{-1}
\]
by $P(z)$.

The entries are polynomials by upper
triangularity. They give the original pair at $1$ and
the pair at $x_0$ at $0$. The characteristic polynomial
condition and $U(z)S(z)=S(z)^qU(z)$ hold as polynomial
identities, first with $z$ inverted and thus everywhere.
Modulo the maximal ideal both matrices are identically
$I_n$. Their determinants therefore have inverses by
geometric series in the restricted power series ring below.
Multiply all extra coordinates by $z$.

Substitution defines a homomorphism from $A_\chi$ into
the ring of restricted power series $\mathcal O_L\langle z\rangle$,
whose coefficients tend to zero. Indeed the translated
variables at the original special point go to polynomials
with coefficients in the maximal ideal. Thus the formal
series converge in the coefficient-adic completion of
$\mathcal O_L[z]$. This ring is a domain as a subring
of $\mathcal O_L[[z]]$ and both evaluations are defined.
After inverting $\ell$ the kernel is prime and is
contained in both point ideals. Hence the closed point
belongs to the unique component through $x_0$. Density
proves irreducibility after inversion. Since all minimal
primes are horizontal, this gives irreducibility of the
whole spectrum, as required.
\end{proof}

In particular no specification of the Jordan ranks on
the first side is needed for this lifting conclusion.
The first system may have any unipotent monodromy
permitted by its local equations. The argument assumes
that the full residual local representations, including
Frobenius, have been made trivial at these places.

\section{Crystalline comparison for the marked cuspidal representations}
\label{sec:ht-marked}

\sectionopening{In this section, we determine the crystalline weights
at the coefficient prime for the marked cuspidal representations. We
apply Theorem~\ref{th:ht-marked} to residual products in
Section~\ref{sec:ht-product}.}

We prove the remaining coefficient-place assertion of
Theorem~\ref{th:tw-autom}. We use the cohomological
construction with multiplicity, the spherical bound
from generic unitarity and the comparison theorems for proper smooth schemes and for
Shimura varieties. The issue about multiplicity includes
the case of a singular highest weight of the coefficient
representation.

\begin{theorem}\label{th:ht-marked}
Let $\Pi$ be one of the cuspidal representations occurring in the marked
construction of Section~\ref{sec:tw-global}, with the
specified centered infinity type and rank $p,p'$ or $N$.
Let $\ell$ be split completely in $F$ and distinct from
the marking primes and character orders. If $\Pi_w$ is
spherical at $w\mid\ell$, then $r_\Pi|_{G_{F_w}}$ is
crystalline, with Hodge--Tate multiset
\eqref{eq:tw-ht} for the embedding inducing $w$.
This holds at arbitrary further split levels away from
$\ell$ retaining the prescribed supercuspidal
classes at the protected pairs. No diameter bound is
needed in this theorem.
\end{theorem}

\subsection{The geometric realization and the degree}

\sectionopening{In this subsection, we specify the geometric
realization of the global Galois representation in
Theorem~\ref{th:ht-marked} and determine its cohomological
degree.}

Fix $\iota:\overline{\Q}_\ell\simeq\C$ as in the
good-place calculation. For an embedding
$\phi:F\hookrightarrow\overline{\Q}_\ell$ inducing $w$,
take the distinguished real place of $F^+$ and the
embedding of $B$ from $\iota\phi$. Choose a division
place $x$ at one of the markings. The group $G$,
its datum, descent $\pi_f$, coefficient $\xi$ and
character $\psi$ are those of
Proposition~\ref{prop:geo-height}. Write $t=(n-1)/2$
and $\rho_i=t+1-i$. For all complex places use
$h_{\tau,i}$ as in \eqref{eq:tw-ht}, with embeddings
transported by $\iota$. The lists are strictly
decreasing, integral, and satisfy
$h_{\tau,n+1-i}=-h_{\tau,i}$. This includes the
product list. Between consecutive groups of sums the smallest
possible separation of sums is
$d'_\tau-(p-1)d_\tau\ge1$.

Here is the coefficient calculation for these more
general symmetric lists. On the matrix factors over
$\C$ use the dominant weights
\[
          \lambda_{\tau,i}=h_{\tau,i}-\rho_i .
\]
Take weight zero on the similitude coordinate.
Dominance follows from the integral strict gaps and
each $\lambda_\tau$ is self-dual with sum zero.
The infinitesimal characters of $\Pi^\vee$ are exactly
the two lists with dominant representative
$\lambda_\tau+\rho$. Thus the argument using
\cite[Lemma~VI.6, pp.~207--210]{HT99} in
Proposition~\ref{prop:geo-height} gives this $\xi$.
The corresponding $\psi$ is trivial at infinity and
unramified at $u=w|_B$. It has finite order since it
factors through a ray class group. The local system
has weight zero on the central weight cocharacter.

For the cohomology of the canonical Shimura variety put
$W^j=W_\xi^j(\pi_f)$, $W=\bigoplus_jW^j$ and
$a=\dim W/n$. By the good trace calculation
\eqref{eq:geo-direct-trace} and the multiplicity
separation of Theorem~\ref{th:marked-irr} and
Lemma~\ref{lem:product-galois},
\begin{equation}\label{eq:ht-good}
                  (W\otimes\chi_\psi)^{\rm ss}
                             \simeq r_\Pi^{\oplus a},
                                \qquad a>0 .
\end{equation}
This identity is global. In particular changing the
distinguished place and repeating the construction gives
the same $r_\Pi$, by comparison at degree-one primes,
after accounting for the two multiplicities. The
isomorphism $\iota$ stays fixed.

\begin{lemma}\label{lem:ht-crys}
The representation $W|_{G_{F_w}}$ is crystalline, and
$W^j=0$ for $j\ne n-1$.
\end{lemma}
\begin{proof}
Take a sufficiently small neat level $K$ with
$\pi_f^K\ne0$, using the maximal compact factor at $w$
and the maximal compact similitude factor, as in
Proposition~\ref{prop:geo-height}. Neatness can be
ensured by shrinking at an additional odd prime. In a
faithful representation take a principal congruence
subgroup of depth two there. Eigenvalues, hence all
their products and inverses, lie in $1+p^2\overline{\Z}_p$
for that prime $p$, which contains no nontrivial torsion
by the convergent logarithm and exponential.

The smooth proper realization in that proposition applies
with $m=\sum_{\tau,i}|\lambda_{\tau,i}|$ in place of
\eqref{eq:fiber-height}. Indeed the multiset of negative
entries is the negative of the positive multiset at
every $\tau$. Thus the same exterior powers place
$\xi$ in degree $m$ with twist $m/2$.
The level choice, the occurrence of the canonical
cohomology in the moduli cohomology and the Leray
argument there use no progression assumption.
Consequently each $W^j$ occurs as a subquotient of
cohomology in degree $j+m$ of an abelian fiber power
with smooth proper model over $\mathcal O_{F_w}$,
twisted by $m/2$. The maximal compact condition is
used here through \cite[\S3, pp.~14--16, 20]{TY}.

Apply Bhatt--Morrow--Scholze
\cite[Thm.~14.6(i), pp.~121--122]{BMS} to the formal
completion of this proper smooth model over a complete
discrete valuation ring with perfect residue field.
By properness, the adic generic fiber of the completion
is the analytification of the algebraic generic fiber
\cite[Remark~4.6(i)--(iv), especially (iv)(d),
pp.~543--544]{HubFormal}. For comparison of the resulting
geometric \'etale cohomology with algebraic cohomology use
\cite[Lemma~5.1, (5.3), pp.~48--49]{LLZ}. The crystalline
comparison supplies an invariant basis after extending
scalars to $B_{\rm cris}$. This property passes to
subquotients by Lemma~\ref{lem:pd-fixed}, whose proof uses
only scalar period rings. It passes to tensor products and
duals by taking the corresponding bases. The periods
$t^{\mp1}$ give invariant bases for the twists $\Q_p(\pm1)$,
where $p$ here denotes the coefficient prime.
A finite unramified character
is a summand of the degree-zero cohomology of a finite
unramified extension, after enlarging coefficients.
These arguments with rational coefficients apply after
a finite coefficient extension by restriction of scalars
and projection to direct summands. This proves crystallinity
including after twisting by $\chi_\psi$.

For the degree assertion use one good degree-one place
of $F$ away from $\ell$. By
\cite[\S\S1, 5, pp.~654--655, 661]{KotSimple} the
geometric Frobenius roots in $W^j$ there have absolute
value $q^{j/2}$. In detail, the group in that calculation
is the group of a division algebra with an involution
of the second kind, with one rational similitude and
the inverse of the homomorphism defined by the positive
involution. These are precisely the data in
\cite[Lemma~8.1, pp.~19--20]{Sch}. The coefficient has
zero central weight as above.

Take the prime outside
the finite set for the level, group and Hecke projector.
The purity statement in \cite[p.~661]{KotSimple}
applies to the whole cohomology in this degree, hence
to the multiplicity space, without any assertion about
its dimension. Choose the prime also good for
\eqref{eq:geo-direct-trace}. The finite twist
does not change absolute values. Every root on the
left of \eqref{eq:ht-good} has absolute value
$q^{(n-1)/2}|\alpha|$ for a spherical root $\alpha$
of $\Pi$ there, by the power traces.

A local component
of a unitary cuspidal representation is generic and unitary. By
Lemmas~\ref{lem:sph-gen}(2) and~\ref{lem:swap}(1),
the Langlands blocks here are characters with
exponents strictly between $-1/2$ and $1/2$. Hence
\[
       q^{(n-2)/2}<q^{j/2}<q^{n/2}
                 \qquad\text{if }W^j\ne0.
\]
This forces $j=n-1$ without using a temperedness
theorem.
\end{proof}

In particular $r_\Pi|_{G_{F_w}}$ is crystalline.
Indeed the global composition factors in \eqref{eq:ht-good}
remain subquotients upon restriction, whether or not
the local representations are semisimple. Crystalline
representations are de Rham, the de Rham functor is
exact with its filtration and commutes with tensor
products, and finite extension of the local field
extends that filtration by scalars
\cite[Props.~6.3.3, 6.3.8, pp.~77, 80]{BrCon}.
For the de Rham assertion extend the invariant basis as in
Lemma~\ref{lem:pd-fixed}. It follows that to compute
the weights of $r_\Pi$ we may compute those of $W$ after
finite local extension and divide the multiplicities
by $a$. In particular the finite twist makes no
contribution.

\subsection{Archimedean multiplicities for a fixed finite part}
\label{sec:ht-mult}

\sectionopening{In this subsection, we keep the finite part fixed and
count the archimedean constituents in the cohomology used in
Lemma~\ref{lem:ht-crys}.}

We compute them even when some successive $h_{\tau,i}$
differ by exactly one. In that case one cannot use the
regular-highest-weight shortcut of
\cite[p.~658]{KotSimple}.

The group at infinity is the product of the positive
real scalar group, $\mathrm U(n-1,1)$ and compact unitary
groups. Indeed the multiplier is positive by the compact
signatures and one can remove its positive square root.
All these groups are connected. Write $K_\infty$ for
the stabilizer of the datum, including the real center,
and $\mathfrak g_\infty,\mathfrak k_\infty$ for the
complexified Lie algebras. The central character dual
to that of $\xi$ is trivial.

The compact factors with
the requisite infinitesimal and central characters are
uniquely forced to be the duals of the corresponding
factors of $\xi$. The remaining calculation can be made
on $\mathrm{SU}(n-1,1)$ since it and the central circle
generate the noncompact unitary group and that circle
acts trivially. We can thus use the usual compact
diagonal Cartan and weights of sum zero. Write
$\mathfrak s$ for the complexified noncompact tangent
space of dimension $2(n-1)$.

In the noncompact factor fix positive roots for the
compact group and a positive system extending them.
Write $\lambda$ temporarily for the highest weight at
this factor. There are $n$ ways to order the coordinates
keeping the compact order, by inserting the distinguished
coordinate in one of $n$ positions. Index these chambers
by the permutations $w$ taking the given chamber to
each of them. Denote by $\mathfrak b_w$ the corresponding
Borel subalgebra and by $\mathcal B_w$ the set of its positive
noncompact roots. All these Borels are stable under
the Cartan involution. Set
\[
         \lambda_w=w\lambda,\qquad
         \rho_w=w\rho,\qquad
         \mu_w=\lambda_w+\sum_{\alpha\in \mathcal B_w}\alpha .
\]

\begin{lemma}\label{lem:ht-packet}
Among the archimedean representations with the
infinitesimal and central characters of $\xi^\vee$
occurring with $\pi_f$, there are exactly the $n$
discrete series modulo center with noncompact factor
\[
                        D_w=A_{\mathfrak b_w}(\lambda_w).
\]
Each occurs with multiplicity $a$ and contributes one
dimension of relative Lie algebra cohomology in degree
$n-1$.
\end{lemma}
\begin{proof}
We first recall the cohomological induction facts in
the form needed here. Use
\cite[(5.1)--(5.2), Thms.~5.3, 5.5, 5.6, 6.16,
pp.~73--75, 81--83]{VZ}. For the Borel the character
$\lambda_w$ is integral and dominant in its chamber,
hence admissible.

The module $D_w$ contains the compact
type of highest weight $\mu_w$ and every compact highest
weight in it is of the form
\begin{equation}\label{eq:ht-cone}
           \mu_w+\sum_{\alpha\in \mathcal B_w}m_\alpha\alpha,
                          \qquad m_\alpha\in\Z_{\ge0}.
\end{equation}
Its infinitesimal character is the orbit of
$\lambda+\rho$. It is discrete series by the parameter
description of \cite[Thm.~6.16]{VZ}, since the Levi
is a compact Cartan so that the split component in that
description is trivial. Its center on the special unitary
factor acts trivially by the sum-zero integral compact
type. Thus it extends with the required central character.
Its cohomology with coefficient $\xi$ is a line in
degree $n-1$ by \cite[Thm.~5.5]{VZ}, since the coefficient
has lowest weight $-\lambda_w$ for this chamber.

The $D_w$ are distinct. In fact let $H_w$ be a real
diagonal functional strictly ordered in chamber $w$.
All weights in \eqref{eq:ht-cone} have value at least
$\mu_w(H_w)$. Let $\rho_c$ be the half-sum of positive
compact roots. For $w'\ne w$,
\[
 \mu_{w'}=w'(\lambda+\rho)+\rho_{w'}-2\rho_c .
\]
Each of the two permuted lists on the right takes
strictly smaller value at $H_w$ than for $w$, by
strict rearrangement. Hence $\mu_{w'}$ cannot occur as
a compact highest weight in $D_w$.

Conversely the representations in the statement are
unitary since the automorphic central character at
infinity is trivial and the quotient is compact modulo
the split center. For the noncompact factor the dominant
infinitesimal character $\lambda+\rho$ is real and
strongly regular, because subtracting $\rho$ leaves
a dominant weight. Apply Salamanca-Riba's theorem~\cite{SalR}
in the form of \cite[Defs.~1.2--1.3, (1.1), Prop.~2, pp.~2--3]{PPS}.
The module is Hermitian by unitarity. On restriction to
$\mathrm{SU}(n-1,1)$ it remains irreducible, since this group and
the central circle generate the unitary group and the latter
circle acts by scalars. The theorem gives $A_{\mathfrak q}(\gamma)$
for a Cartan-involution-stable parabolic
$\mathfrak q=\mathfrak l+\mathfrak u_{\mathfrak q}$ and a Levi
character satisfying
\[
 \langle\gamma,\alpha^\vee\rangle\ge0\qquad
 (\alpha\text{ a root of }\mathfrak u_{\mathfrak q}).
\]
We extend the differential by zero on the central direction.
All comparisons may be made on the derived group, since the
central circle acts trivially on the given representation.

Choose the compact Cartan and a chamber adapted to the
parabolic, preserving the positive compact order after
compact conjugation. This is possible by diagonalizing
the defining compact element in the two compact blocks
and refining its weak order. For this positive system
the inducing character vanishes on Levi coroots and is
nonnegative on the remaining positive coroots. Thus (5.1)
of \cite{VZ} holds. By \cite[Thm.~5.3]{VZ} the infinitesimal
character is represented by $\gamma+\rho_w$, strictly dominant
in this chamber. The unique dominant representative of the
given orbit is $\lambda_w+\rho_w$, whence $\gamma=\lambda_w$.
Now \cite[Thm.~5.5]{VZ} gives nonzero cohomology
in degree
\[
        R_{\mathfrak q}=\dim(\mathfrak u_{\mathfrak q}\cap\mathfrak s)
              = n-1-\tfrac12\dim(\mathfrak l\cap\mathfrak s).
\]
Indeed in that degree the Levi term is its degree-zero
cohomology with trivial coefficients.

By Matsushima's formula \cite[p.~655]{KotSimple},
this degree must occur in $W$ for each such automorphic
constituent with finite part $\pi_f$. Lemma~\ref{lem:ht-crys}
forces $\mathfrak l\cap\mathfrak s=0$. In this case all
positive noncompact roots are in the nilradical.
The three characterizing properties of
\cite[Thm.~5.3]{VZ} for this module are exactly those
for $\mathfrak b_w$, including \eqref{eq:ht-cone}.
Its uniqueness assertion gives $D_w$.

Finally let $f_w$ be the signed pseudo-coefficient for
$D_w$ and $f_{\rm av}=n^{-1}\sum_v f_v$.
Use \cite[p.~657, Lemmas~3.1, 3.2, 4.1 and 4.2,
pp.~659--661]{KotSimple} with the group, algebraic
coefficient and finite level of Lemma~\ref{lem:ht-crys}.
The real points are connected. At the finite places
choose a level-$K$ test of trace one on $\pi_f$ and zero
on the finitely many competing finite parts, as on p.~661.
This is possible by linear independence of the characters
of the distinct simple Hecke modules of fixed vectors.

The stable orbital integrals of $f_w$ and $f_{\rm av}$
agree by Lemma~3.1 there. Lemma~4.1 gives equality of
global traces. Writing $m_X=m(\pi_f\otimes X)$, we obtain
\[
 \sum_X m_X\tr X(f_w)
 =\sum_X m_X\tr X(f_{\rm av})
 =\frac1n\sum_X m_X\,\mathrm{EP}(X\otimes\xi),
\]
where $\mathrm{EP}$ denotes the alternating dimension of
relative Lie algebra cohomology. The last equality is
Lemma~3.2 there. Only the specified infinitesimal and
central characters enter. By the preceding argument the
left side is $(-1)^{n-1}m_{D_w}$, allowing multiplicity
zero. By Matsushima and \eqref{eq:ht-good} the right side
is $(-1)^{n-1}na/n$. Thus $m_{D_w}=a$ for every $w$.
\end{proof}

\subsection{The coherent automorphic bundle}

\sectionopening{In this subsection, we identify the coherent bundle
contributing to the Hodge filtration. We use the archimedean
multiplicities of Lemma~\ref{lem:ht-packet}.}

Take as the original chamber in
Section~\ref{sec:ht-mult} the one giving the
filtration parabolic $\mathfrak p$ of the Shimura
datum, with
$\mathfrak p=\mathfrak k_\infty+\mathfrak u$,
so $\mathfrak u$ has root set $\mathcal B=\mathcal B_{\rm id}$ in
the noncompact factor. The other factors
have no noncompact roots. For each $w$ put
\[
              \nu_w=w(\lambda+\rho)-\rho
\]
and let $E_w$ denote the compact Levi representation
of highest weight $\nu_w$, restoring the other
coefficient factors unchanged. Thus the expressions
are understood on the full group with $w$ acting
only at the distinguished factor. Write $l(w)$ for
its permutation length. The sets $\mathcal B_w$ have $n-1$
roots, and exactly $l(w)$ of the signs of $\mathcal B$ change
in $\mathcal B_w$.

\begin{lemma}\label{lem:ht-coherent}
For $D_w$ with the prescribed compact factors the complex
computing
$H^\bullet(\mathfrak p,K_\infty;D_w\otimes E_{w'}^\vee)$
has zero cochains unless $w'=w$ and the degree is
$n-1-l(w)$. In that case the cochain space is nonzero.
\end{lemma}
\begin{proof}
The coefficient is inflated from the Levi, so the
degree $j$ space is
\[
             \operatorname{Hom}_{K_\infty}
                    (E_{w'}\otimes\textstyle\bigwedge^j\mathfrak u,D_w).
\]
The compact factors outside the distinguished one match
since the weights are self-dual. Use $H_w$ from the
proof of Lemma~\ref{lem:ht-packet}.

A compact highest
weight $\beta$ of a common type in this Hom space must
satisfy
\[
 \mu_w(H_w)\le\beta(H_w)
      \le \nu_{w'}(H_w)
                 +\sum_{\alpha\in \mathcal B\cap \mathcal B_w}\alpha(H_w).
\]
Indeed the first inequality is \eqref{eq:ht-cone},
while $\nu_{w'}$ maximizes the functional on the
compact representation and the positive summands in
the exterior algebra are exactly those displayed.
By strict rearrangement the right side is maximized
only at $w'=w$. Its value then equals $\mu_w(H_w)$,
because
\[
           \sum_{\alpha\in \mathcal B\cap \mathcal B_w}\alpha
                    =\rho+\rho_w-2\rho_c,\qquad
           \nu_w+\rho+\rho_w-2\rho_c=\mu_w.
\]

Equality requires the exterior monomial of exactly
these positive root spaces, as all evaluations of
noncompact roots are nonzero and all root spaces are
one-dimensional. This gives $j=n-1-l(w)$. Conversely
that exterior monomial tensored with a highest weight
vector in $E_w$ is a compact highest weight vector.
It maximizes the functional and all compact raising
operators strictly increase it. Its weight is $\mu_w$,
which occurs in $D_w$ by \cite[Thm.~5.3(a)]{VZ}.
This proves nonvanishing, and concentration of cochains
in one degree implies nonvanishing in cohomology.
\end{proof}

\proofstep{A second proof of the multiplicity calculation}
For Theorem~\ref{th:ht-marked} only the constituents contributing
to cohomology or to the signed discrete series traces are needed.
We show directly that these are the $D_w$ with the multiplicities
of Lemma~\ref{lem:ht-packet}. This argument uses only the
calculation for the $D_w$ in that lemma and the compact types
of Lemma~\ref{lem:ht-coherent}. It does not require the
classification of all strongly regular unitary modules.

Work on the noncompact factor with the infinitesimal and
central characters fixed as above. Write $K_c$ for its maximal
compact subgroup and $\mathfrak s=\mathfrak u\oplus\mathfrak u^-$
for the two opposite summands. On finite length modules set
\[
 L_w(X)=\sum_j(-1)^j
   \dim\operatorname{Hom}_{K_c}
       (E_w\otimes\textstyle\bigwedge^j\mathfrak u,X).
\]
We claim that this additive functional is a nonzero multiple
of the signed pseudo-coefficient trace for $D_w$. By
\cite[p.~657]{KotSimple} it suffices to compare on standard
modules, where that trace vanishes except on $D_w$.

Indeed the regular character excludes singular limits of
discrete series. The compact Cartan gives the $D_v$ indexed by
the chambers modulo the compact Weyl group. Since the derived
group has real rank one, the remaining standard modules are
principal series from $MAN$ with $M$ compact and $A$ the
one-dimensional split factor in the derived group
\cite[Thm.~6.1, pp.~32--34, (15.1d)--(15.1f), pp.~96--97]{AVTV}.
The projection of $\operatorname{Lie}(A)$ to $\mathfrak u$ is
nonzero, since conjugation exchanges the two summands.
Its complex span is fixed by $M$. Splitting off this trivial
line makes $\sum_j(-1)^j[\bigwedge^j\mathfrak u]$ zero on $M$.
Compact Frobenius reciprocity gives $L_w=0$ on these inductions.
On $D_v$, Lemma~\ref{lem:ht-coherent} gives $L_w(D_v)=0$ for
$v\ne w$ and $L_w(D_w)\ne0$, proving the claim.

Now put $r=l(w)$. There is an inclusion of compact modules
\[
 E_w\ \subset\ \xi^\vee\otimes\textstyle\bigwedge^r\mathfrak u^- .
\]
In fact an extremal vector of weight $w\lambda$ tensored with
the exterior monomial of roots $-\alpha$ for
$\alpha\in\mathcal B\setminus\mathcal B_w$ maximizes $H_w$.
It is a compact highest vector of weight
$w\lambda+\rho_w-\rho=\nu_w$. Consequently a nonzero term of
$L_w(X)$ gives, by compact semisimplicity,
\[
 \operatorname{Hom}_{K_c}
   (\textstyle\bigwedge^{r+j}\mathfrak s,X\otimes\xi)\ne0.
\]
For a unitary automorphic constituent the Casimir scalar agrees
with that of $\xi$, since the infinitesimal character is that
of $\xi^\vee$. Thus this Hom space gives nonzero cohomology by
\cite[Prop.~5.4(a),(c), p.~74]{VZ} on the special unitary group.

For every contributing constituent we may now use
\cite[Thm.~5.6, p.~75]{VZ}. Its module is
$A_{\mathfrak q}(\gamma)$ and the Levi acts on the line
$\xi/\mathfrak u_{\mathfrak q}\xi$ with differential $-\gamma$.
In an adapted chamber $v$ the lowest weight vector survives
in this quotient, so $\gamma=\lambda_v$. Theorem~5.5 of
\cite{VZ} and Matsushima's formula give a contribution in degree
$n-1-\frac12\dim(\mathfrak l\cap\mathfrak s)$.
Lemma~\ref{lem:ht-crys} forces this to be $n-1$, hence
$\mathfrak l\cap\mathfrak s=0$ and the module is $D_v$ by
\cite[Thm.~5.3]{VZ}. The signed trace comparison at the end
of Lemma~\ref{lem:ht-packet} now gives equal multiplicities,
whose sum is $na$. This proves the required calculation.

\begin{proof}[Proof of Theorem~\ref{th:ht-marked}]
We now relate these cochains to the Hodge filtration.
For this division group the center consists of scalars
in $F$ with rational norm to $F^+$. It is isogenous
to the product of the rational split scalar group and
the restriction from $F^+$ of the norm-one torus of
$F/F^+$. Indeed their multiplication has finite kernel
and is surjective over an algebraic closure by extracting
the square root of the similitude. Thus the real and
rational split ranks of the center are both one. In the
notation of \cite[\S5.1, pp.~52--53]{DLLZ} we have
$G^c=G$, and the split center assumption in
\cite[\S1.1, pp.~6--9]{SuCoh} holds.

Use the canonical projective Shimura variety at the
neat level $K$ of Lemma~\ref{lem:ht-crys}. There are
no boundary terms. The datum in \cite[p.~20]{Sch}
uses $h^{-1}$, whereas the displayed cocharacter
there is obtained from $h$. For the Hodge cocharacter
in \cite[(5.2.9), p.~54]{DLLZ} take the inverse.
In the distinguished matrix factor it has one entry
$-1$ and the others zero. Put the exceptional entry
last for the dominant order. All other matrix
coordinates vanish and the similitude exponent is
$-1$. Write $H$ for this cocharacter as a coweight.

The parabolic $P$ stabilizing the decreasing filtration
stabilizes the hyperplane of exponent zero. Its
nilradical has roots $e_i-e_n$, $1\le i<n$, of
value one on $H$, just the positive noncompact roots
used in the lemma. This gives a representative over
$\overline\Q$ as required in \cite[\S6.1, p.~51]{LLZ}.
Indeed we can split the algebra over $\overline\Q$,
diagonalize the Hermitian forms in algebraic bases
and put last the one-dimensional $z$-eigenspace of
$h_0(z)$ at the distinguished embedding, using the
order of signatures in \cite[Remark~8.2, p.~19]{Sch}.
The $n$ permutations $w$ are the minimal left coset
representatives for the compact Weyl subgroup, since
$w^{-1}$ preserves positivity of the compact roots.

The coefficient is $\xi\simeq V_\lambda^\vee$ since
it is self-dual. The dual Bernstein--Gelfand--Gelfand
decomposition of Lan, Liu and Zhu
\cite[\S6.1, pp.~50--53, Thms.~6.2.3, 6.2.9 and
(6.2.10), (6.2.12), pp.~54--56]{LLZ} is Hecke
equivariant. It applies over a finite extension of
the local reflex field containing a field of definition
of the coefficient. Here the embedding of the reflex
field is $\phi$ by \cite[p.~20]{Sch} and our choice
of distinguished place.

In cohomological degree $n-1$
its terms are the coherent cohomologies
\begin{equation}\label{eq:ht-bgg}
     H^{n-1-l(w)}(\mathrm{Sh}_K,\mathcal E_w^\vee)
                         \otimes\mathbf C_\ell(\nu_w(H)),
\end{equation}
after transport of the algebraic spaces to
$\overline{\Q}_\ell$ and scalar extension to its completion
$\mathbf C_\ell$. Here $\mathcal E_w$ is the automorphic
bundle from $E_w$. The twist in \eqref{eq:ht-bgg}
contributes weight $-\nu_w(H)$, with the convention of
\cite[Def.~6.2.8]{LLZ}.

We may apply the same finite Hecke operator cutting out
the $\pi_f^K$-isotypic summand on both sides. To justify
this, the automorphic decomposition at infinity gives
a finite semisimple sum of finite Hecke modules on
cohomology at level $K$. Each irreducible with nonzero
$K$-vectors gives a simple module, and inequivalent
ones give distinct modules by the compact idempotent
argument. Indeed a nonzero $K$-vector generates the
representation, and taking $K$-invariants by averaging
generates the module. Conversely a simple module over
the corner algebra gives at most one irreducible
representation generated by it.

Induce it by tensoring
with the left ideal of the compact idempotent and
divide by the sum of all submodules killed by this
idempotent. Any proper submodule is so killed since
the corner module is simple and generates. Matrix
algebra separation as in Lemma~\ref{lem:matrix-separation}
now gives the desired projector. The isomorphism
\eqref{eq:ht-bgg} is over the completed field, but
the operator may be chosen over $\overline{\Q}_\ell$
via $\iota^{-1}$, as in \cite[Def.~6.2.8]{LLZ}.
We enlarge the finite comparison field to contain the
models of the coefficient and Levi representations
and the finitely many coefficients of this projector.

More explicitly, $\mathcal E_w^\vee$ comes from the
homogeneous bundle $G_\C\times^P E_w^\vee$ on the
compact dual, by pullback to the domain and descent
at level $K$. By Su \cite[(1.2), (1.7), (1.9)--(1.11),
pp.~7--10, Thm.~5.7, p.~55]{SuCoh}, the
coherent cohomology of this bundle is computed by
relative Lie algebra cohomology on automorphic forms.
The split central direction is removed on both sides
of the relative complex in that formulation. Here the
coefficients are trivial on that direction, so the
complex on a matching constituent is the one in
Lemma~\ref{lem:ht-coherent}.

In (1.7) there the finite
action on the coefficient is through $a_g^{-1}$ in
the positive split center. It acts trivially since
$\nu_w$ has sum zero on each matrix factor and zero
similitude exponent, so there is no extra Hecke twist.
Each copy of $\pi_f\otimes D_w$ contributes a direct
summand. Indeed the quotient modulo the split center
is compact, and orthogonal projection onto an automorphic
copy commutes with the group action, preserving smooth
vectors and compact-finite vectors.

It commutes with
differentiation on smooth vectors, so also preserves
finiteness under the infinitesimal center. It thus
projects the relative cochain complex. These copies are
in the automorphic forms used in Su's theorem, and
the finite part gives the factor $\pi_f^K$.

By Lemmas~\ref{lem:ht-packet} and~\ref{lem:ht-coherent}
each projected coherent term has dimension at least
$a\dim\pi_f^K$. The projected \'etale side has dimension
exactly $na\dim\pi_f^K$ by \eqref{eq:ht-good}.
These $n$ lower bounds therefore exhaust the dimension.
This also proves there is no additional coherent
contribution on the projected side. Dividing by
$\dim\pi_f^K$ gives multiplicity $a$ for each term in
the weight calculation on $W$.

Finally, if $w^{-1}(n)=i$ in the distinguished factor,
\[
             -\nu_w(H)=\lambda_{\phi,i}+\rho_i-\rho_n
                         =h_{\phi,i}+t .
\]
There is one representative for each $i$. By
Lemma~\ref{lem:ht-crys} and the filtered exactness
following it, dividing by $a$ gives precisely
\eqref{eq:tw-ht}. This proves the theorem.
\end{proof}

The geometric argument uses the cohomology and good
trace theorems already specified, together with the
comparison, real representation theory and coherent
cohomology theorems cited here. In particular it does
not use compatibility with any ramified finite-place
Langlands parameter.

\subsection{Consequence for a residual product}
\label{sec:ht-product}

\sectionopening{In this subsection, we apply Theorem~\ref{th:ht-marked}
to a pair of congruent systems and deduce the criterion for a residual
tensor in Corollary~\ref{cor:ht-residual}.}

\begin{corollary}\label{cor:ht-lift}
Under the marked family, level and residual assumptions
of Section~\ref{sec:tw-modules}, take $\ell$ completely
split and $\ell-1$ larger than the diameters in
\eqref{eq:tw-ht}. Suppose at every $v\in R$ that
$\bar\rho|_{G_{F_v}}=1$ and $q_v\equiv1\bmod\ell$.
Then the lifting conclusion of Theorem~\ref{th:tw-autom}
holds without any further local comparison or component
hypothesis.
\end{corollary}
\begin{proof}
All the characteristic-zero systems stay spherical above
$\ell$ by the level and exact split matching, so
Theorem~\ref{th:ht-marked} applies to each. The weight
bound gives $\ell>n$, hence there are at least $n$
distinct $\ell$-power characters of the residue units at
each $v\in R$. Apply Proposition~\ref{prop:tw-ihara} and
Theorem~\ref{th:tw-autom}.
\end{proof}

\begin{corollary}\label{cor:ht-residual}
Take a prepared pair $P,Q$ of Section~\ref{sec:finite-wt}.
Suppose $\ell$ splits completely in $F$, avoids the nine
marking primes and orders, and satisfies
\begin{equation}\label{eq:ht-width}
       \ell-1>\max_\phi\big((p-1)d_\phi+(p'-1)d'_\phi\big).
\end{equation}
Require $P,Q$ spherical above $\ell$, and use ranks
$p,p',N$ with the same marking choices. Put
$S=r_P\otimes r_Q\otimes\epsilon_\ell^{-k}$
as in Corollary~\ref{cor:marked-tensor}. Assume that
the image of $\bar S$ on $G_{F(\mu_\ell)}$ satisfies
\eqref{eq:adequate}. Take $R$ away from the markings and $\ell$,
containing the remaining split ramification of $P,Q$,
one representative per pair, with $\bar S|_{G_{F_v}}=1$
and $q_v\equiv1\bmod\ell$ at every $v\in R$.

Then the weak product exists if and only if the first
base space in rank $N$ of Section~\ref{sec:tw-modules}
with the product weights and marked classes contains
the residual good Hecke system of $\bar S$. Only
ordinary residual occurrence is required.
\end{corollary}
\begin{proof}
The first part of the proof of
Theorem~\ref{th:finite-positive} places any weak product
in the required space. In particular the support at
$R$ consists of unramified lines by
\eqref{eq:two-line-support}. The marked types can be
imposed by \eqref{eq:tw-type}. Its good operators give
the traces of $S$, so reduction gives the desired system.

Conversely suppose the residual system occurs. The
residual Galois representation of the localized space is
isomorphic to $\bar S$. Indeed the good traces agree
and are dense in the trace data of the two finite images
by Chebotarev. At a common marking the two representations
have the same separated inertia roots and cycling element,
so \eqref{eq:order-coeff} gives the isomorphism without
a characteristic-zero trace criterion. Take the common
basis after finite coefficient extension.

The lift $S$ satisfies the trace polarization of
Corollary~\ref{cor:marked-tensor}. Its marked inertia
is precisely that of Lemma~\ref{lem:tw-markring} in rank
$N$ by multiplication of the two orbits. At $R$ both
inertia matrices are unipotent for every element by
Corollary~\ref{cor:first-tame}, hence so is their tensor.
At all remaining finite places away from $\ell$ use
the spherical comparison. At $\ell$ apply
Theorem~\ref{th:ht-marked} to the two factors. Tensor
compatibility and the convention
$\operatorname{HT}(\epsilon_\ell)=-1$ give weights
\[
     \frac{p-1}{2}+d_\phi i+\frac{p'-1}{2}+d'_\phi j+k
                  =\frac{N-1}{2}+d_\phi i+d'_\phi j,
 \qquad |i|\le\frac{p-1}{2},\quad |j|\le\frac{p'-1}{2}.
\]
These are exactly the product weights of
\eqref{eq:tw-ht}, with diameter as in
\eqref{eq:ht-width}. Thus Corollary~\ref{cor:ht-lift}
gives an attached cuspidal representation. The good Frobenius identities
of Corollary~\ref{cor:marked-tensor} give the weak
product. 
\end{proof}

This criterion can be used at a fixed prime satisfying
the local and residual conditions. It does not require
a characteristic-zero separation discriminant. The
residual occurrence itself remains a global automorphy
problem.

\paperpart{Changing inertia and weights}\label{part:inertia}

\section{Changing inertia at fixed regular weights}
\label{sec:kw-change}

\sectionopening{In this section, we change the action of inertia while
fixing the regular weights. The automorphy argument of
Theorem~\ref{th:kw-change} leads to the comparison in
Theorem~\ref{th:kw-move}.}

We now construct additional automorphic lifts. The method of
descending finiteness and using a dimension bound is due to
Khare and Wintenberger \cite[Thm.~10.1 and \S10.3.1,
pp.~90--92 of the preprint]{KW}. We give the argument
for the polarized problems here. In the application proposed
by \textit{constantterm} \cite{CT}, a new place with a full tame orbit
is introduced while keeping previously constructed places.
For the regular weights in the range of
Corollary~\ref{cor:ht-lift} we can do this in the original
rank. Two features are important. We can split the coefficient
places throughout, and we can make the new inertia trivial
over a further field before applying the lifting theorem.

\subsection{A local family with fixed inertia}

\sectionopening{In this subsection, we construct a local family with
prescribed inertia and specify the deformation condition used in
Lemma~\ref{lem:kw-finite}.}

All coefficient rings in this section can be enlarged by a
finite extension before beginning the corresponding deformation
problem. Use the notation $\mathcal O,\lambda,\kappa$ of
Section~\ref{sec:tw-presentation}, and let $E$ be the fraction
field. At a finite place $v\nmid\ell$ put $D=F_v$. Suppose
we have a continuous lift $t:G_D\to\GL_n(\mathcal O)$ of
the specified residual representation in its chosen basis.
The inertia of $t$ can be infinite.

\begin{lemma}\label{lem:kw-family}
There is a closed restriction of the local problem with a chosen basis,
invariant under strict conjugation, with the following properties.
\begin{enumerate}
\item Every characteristic polynomial on inertia is that of $t$.
If $t(i)=1$ for $i\in I_D$, the universal lift sends $i$ to $1$.
Both assertions hold over the whole quotient ring.

More generally, any closed system of equations on a finite
tuple of inertia matrices invariant under simultaneous
change of basis, such as an upper rank bound by minors,
persists if satisfied by $t$.
\item For a finite list of such places the completed product of
the local quotients over $\mathcal O$, with $b$ further power
series variables, has dimension at least
\[
                        1+b+\sum_v n^2 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $U=t(\Phi)$ for a lift of arithmetic Frobenius.
Let $C\subset M_n(\mathcal O)$ be the centralizer algebra
of $t(I_D)$. It is free over the discrete valuation ring.
Take an arbitrary variable matrix $X$ and a variable $Y$
in $C$, using independent variables in a basis of $C$.
Put $P=1+X$. In the formal power series ring in these
variables take
\begin{equation}\label{eq:kw-family}
             i\longmapsto Pt(i)P^{-1},\qquad
             \Phi\longmapsto PU(1+Y)P^{-1}.
\end{equation}
Indeed $\Phi$ defines a continuous splitting of the
procyclic quotient. Its conjugation rule on inertia is
unchanged before conjugation by $P$.

The rule for its
powers extends by continuity, as is seen in every finite
Artinian quotient. Thus this is a family of lifts.
Use the kernel of the map from the universal local lifting
ring as the ideal of the restriction. This proves item~1.
To see invariance, conjugate the universal matrices by
$1+W$ with $n^2$ new variables. On the family this
simply replaces $X$ by $(1+W)(1+X)-1$. Each coefficient
in $W$ of the transformed ideal therefore lies in the
same kernel, as required on every test ring.

At the origin over $E$ the differential on these matrix
entries is
\[
            [X,t(i)],\qquad XU-UX+UY.
\]
Its kernel consists precisely of
\[
              X\in C\otimes E,\qquad Y=X-U^{-1}XU.
\]
Here $U$ normalizes the centralizer, and any matrix in
the centralizer over $E$ becomes integral on clearing
denominators. The differential therefore has rank $n^2$.
A finite selection of the matrix entries already gives
this rank.

Map the completed product to the simultaneous power
series ring in the independent families and the $b$
extra variables, then include this ring in the power
series ring over $E$. Subtract the constant terms of
the selected matrix entries. Together with the extra
variables one gets $b+\sum_v n^2$ elements of the image
with independent linear parts. They extend to formal
coordinates over $E$. Indeed complete the linear parts
to a basis and invert the resulting substitution one
homogeneous degree at a time.

The successive ideals
generated by the first $j$ of these coordinates for
$0\le j\le b+\sum_v n^2$ are prime in the series ring
over $E$. Their contractions are strictly increasing,
since each successive coordinate lies in the larger ideal alone.
None contains a uniformizer of $\mathcal O$, so we can
append the maximal ideal of the local source. This proves
item~2 without requiring an integral inverse substitution.
\end{proof}

\subsection{Descent of finiteness}

\sectionopening{In this subsection, we descend finiteness of the
deformation ring and obtain a characteristic-zero lift in
Proposition~\ref{prop:kw-point}.}

\begin{lemma}\label{lem:kw-finite}
Use the unframed polarized deformation problem of
Lemma~\ref{lem:tw-functors}, without auxiliary primes
and with closed local restrictions. Write $R_F$ for
its ring. Suppose the residual representations are
absolutely irreducible over $F$ and over a finite
extension $L$, and the universal representation over
$R_F$ restricted to $G_L$ is a deformation for a problem
with unframed ring $R_L$ finite over $\mathcal O$.
Then $R_F$ is finite over $\mathcal O$.
\end{lemma}
\begin{proof}
Put $A=R_F/\lambda R_F$.

Over $A$ the image of $G_L$
is finite, since up to strict equivalence the action
comes from the finite ring $R_L/\lambda R_L$. Thus the
whole image of $G_F$ is finite. For any prime
$\mathfrak p$ of $A$, every eigenvalue of every group
element over an algebraic closure of the fraction field
of $A/\mathfrak p$ is a root of unity. Hence each trace
in this local domain is algebraic over $\kappa$.
The subalgebra generated by any such trace is a finite
field and maps injectively into the residue field
$\kappa$. So the trace is exactly the residual trace.

For clarity, choose group elements whose residual matrices
form a basis of the matrix algebra. The trace Gram matrix
is invertible, so the lifted matrices are also a basis.
The traces of products of two and of three group elements
give the coordinates of every group matrix and the
multiplication table in these bases. It follows that the
representation over $A/\mathfrak p$ is obtained from
the constant one by a matrix algebra automorphism reducing
to the identity. This is strict conjugation.

In fact, for
the images $e_{ij}$ of the matrix units choose the columns
$e_{i1}v_1$ with $v_1$ the first standard vector. They form
a basis reducing to the standard one, and the $e_{ij}$ act
as matrix units on it. Universality now says that the
quotient map factors through $\kappa$, as can also be
checked modulo every power of the maximal ideal. Hence
$\mathfrak p$ is maximal.

Thus the maximal ideal of $A$ is nilpotent, since it is
the nilradical in a Noetherian ring. In particular $A$ is
finite dimensional over $\kappa$. Lift a basis to $R_F$.
Successive reduction modulo powers of the uniformizer
expresses every element as a convergent linear combination
of these lifts with coefficients in $\mathcal O$. The
two adic topologies agree since a power of the maximal
ideal lies in $\lambda R_F$. This proves the lemma.
\end{proof}

In fact when $L/F$ is a tower of cyclic CM steps,
$\ell$ is odd and both problems impose
\eqref{eq:tw-tracepol} with the same restricted multiplier,
the restriction map $R_L\to R_F$ is surjective.
To see this, consider two lifts to an Artinian test ring
becoming strictly equivalent upstairs. Descend their
strict equivalence one step $M/J$ at a time. After
strict conjugation the two lifts agree on $G_M$.
For $g\in G_J$ the ratio of their matrices centralizes
the matrices on $G_M$ by normality, hence is scalar by
residual spanning and Nakayama.

This gives a character
$\chi$ of $\Gal(M/J)$ reducing to $1$. Complex conjugation
acts trivially on this cyclic quotient. Applying
\eqref{eq:tw-tracepol} to $gh$ with $h\in G_M$ gives
$\chi(g)=\chi(g)^{-1}$, since $h$ may be chosen with
$\operatorname{tr}\rho((gh)^{-1})$ a unit by the same
spanning and the nondegenerate trace pairing. Hence
$\chi=1$. This proves injectivity on test points.
Dual numbers give surjectivity on relative cotangent
spaces. Lifts of generators together with a uniformizer
then generate the maximal ideal by Nakayama, and successive
approximation in its powers proves surjectivity on rings.

\begin{proposition}\label{prop:kw-point}
Assume the setting of Proposition~\ref{prop:tw-rel}.
Take the marked restrictions of Lemma~\ref{lem:tw-markring}
and the nonempty crystalline restrictions of
Lemma~\ref{lem:tw-cris} above $\ell$, with $\ell$ split
completely. At each remaining place of $\Sigma$ fix an
integral local lift and use Lemma~\ref{lem:kw-family}.
If the hypothesis of Lemma~\ref{lem:kw-finite} holds
for these restrictions, there is a characteristic-zero
point of the unframed problem over the integers of a
finite extension of $E$.
\end{proposition}
\begin{proof}
Write $s=|\Sigma|$ and $d=[F^+:\Q]$. The $d$ places
above $\ell$ each give $n^2+\binom n2$ smooth variables,
and each mark gives $n^2$.

With the $a$ further variables
in the presentation of Proposition~\ref{prop:tw-rel},
Lemma~\ref{lem:kw-family} gives dimension at least
\[
                   1+n^2s+d\binom n2+a .
\]
All local rings have the specified residue point.
Each of the at most $a+1+d\binom n2$ relations drops
dimension by at most one \cite[Lemma~10.60.13]{StDim}.
Thus the ring with local bases has dimension at least $n^2s$.
Setting its $n^2s-1$ variables for the bases to zero still
leaves dimension at least one.

But the unframed ring is finite over $\mathcal O$ by
Lemma~\ref{lem:kw-finite}. If it vanished on inverting
$\ell$, it would be killed by a power of a uniformizer
and have dimension zero. Choose a field quotient after
inversion. This is a finite extension of $E$, and all
elements of the original ring have integral images there.
The induced map to the ring of integers is local since
the inverse image of its maximal ideal has finite domain
quotient, hence is maximal. This is the required point.
\end{proof}

\subsection{Preparing the upper field}

\sectionopening{In this subsection, we choose the extension in which
the lifted local conditions permit the automorphy argument of
Theorem~\ref{th:kw-change}.}

Fix a field $F$ and three markings as in
Section~\ref{sec:finite-wt}, with $n=p,p'$ or $N$,
including the indicated order bounds. Retain the
symmetric regular infinity type of
Theorem~\ref{th:ht-marked}. Take $\ell$ completely split,
away from the marking primes and orders, with
$\ell-1$ larger than every weight diameter. We use a
unitary conjugate self-dual cuspidal representation $\Pi$ of this rank
and type, spherical at inert places and above $\ell$,
with the prescribed marked classes. Allow arbitrary further
ramification at split places away from $\ell$. Write
$r_\Pi$ for its normalized attachment and
$\bar\rho$ for an integral reduction in a fixed basis.
Suppose that its image on $G_{F(\mu_\ell)}$ satisfies
\eqref{eq:adequate}.

Here and below one may also start over a CM tower in
which the \emph{selected places} split completely,
allowing different behavior at other places above the
same rational primes. We explain the scope of this
convention. For each marking $x$ we still have
$F_x=\Q_{q_x}$ and $q_x$ split in $B$. The cohomological
comparison of Proposition~\ref{prop:sch-sph} only requires
the latter rational splitting, and the choice of division
place for Theorem~\ref{th:ht-marked} uses the indicated
completion and splitting of the separate coefficient
prime.

The inertia arguments in
Theorem~\ref{th:marked-irr}, Lemma~\ref{lem:product-galois}
and Theorem~\ref{th:one-descent} prescribe their local
steps at the selected pairs, not at other places above
$q_x$. The local types and matrix units are unchanged.
Other places above $q_x$ are split over the real subfield
since $q_x$ splits in $B$. They can be treated among the
additional split levels in Section~\ref{sec:tw-global}.
The auxiliary places in Proposition~\ref{prop:tw-select}
avoid the whole finite set of rational primes. Thus the
same proofs give the statements used here under this
convention. It applies also to copies of the markings
in the field used for Corollary~\ref{cor:ht-residual}.

Let $T$ be a finite set of split places away from the
markings and $\ell$, one per pair, accounting with its
conjugate for all remaining nonspherical places. For
each $v\in T$ choose a continuous integral lift $t_v$
of $\bar\rho|_{G_{F_v}}$, with no common determinant
constraint. The conjugate choice is forced by polarization.
One may always use the original local lift. Let
$T_0\subset T$ consist of any places at which both
\begin{enumerate}

\item $t_v$ has finite inertia, and
\item $\Pi_v$ becomes spherical in a specified local
tower of prime cyclic extensions, possibly empty.
\end{enumerate}
A local tower in this condition specifies successive
cyclic lifts using the same chosen embeddings throughout.
Take $\Sigma$ downstairs to consist of the places below
the markings and $T$, and the places above $\ell$.

\begin{lemma}\label{lem:kw-upper}
There is a tower of prime cyclic CM extensions from $F$
to $L$, splitting all markings and coefficient places
completely, with the following properties.
\begin{enumerate}
\item The image of $G_{L(\mu_\ell)}$ under $\bar\rho$
equals the original image on $G_{F(\mu_\ell)}$.
\item The lift $\Pi_L$ is a cuspidal representation with the same prescribed
weights at the extending embeddings and with the same
marked classes. It is spherical outside the markings
and the places above $T\setminus T_0$ and their
conjugates. At these last places it has Iwahori vectors.

\item For $w\mid v\in T$, the residual restriction is
trivial, $q_w\equiv1\bmod\ell$, and $t_v$ has unipotent
inertia over $L_w$. This inertia is trivial for $v\in T_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
At $T_0$ begin with the prescribed towers. At each other
selected place apply the finite-list construction of
Corollary~\ref{cor:first-all} to the local support to
reach unramified lines. This use is relative to the
geometric theorems of Section~\ref{sec:direct-stop}.
Unramified lines remain so by norm pullback, and the
averaging argument of Section~\ref{rank:tower} gives
Iwahori vectors. Sphericity persists by the verification
of the cyclic rules there. In particular the latter
assertion works even for a ramified step.

Extend each local tower to include the finite extension
cut out by the local residual action, the $\ell$-th roots
of unity and a finite extension on which the inertia of
$t_v$ is unipotent. The last extension can be obtained
from Proposition~\ref{prop:monodromy} by taking an open
normal subgroup meeting inertia inside the kernel of
the smooth inertia action. Such a subgroup exists by
the profinite topology. For finite inertia the action then
becomes trivial. These further local extensions can be
taken along prime cyclic steps, since the finite local
Galois groups are solvable by the wild, tame and residue
filtrations used in Section~\ref{sec:towers}.

Realize these local prescriptions using
Lemma~\ref{rank:prescribe}. At successive stages prescribe
each next local step at every copy of the relevant pair.
When different prime degrees are needed, take them in
turn and split the other pairs completely, including those
already finished. At every stage impose complete splitting
at the marked pairs and above $\ell$. Take the extension to be
disjoint over the current field from its compositum
with the field cut out by $(\bar\rho,\bar\epsilon_\ell)$.
This proves the first assertion by induction.

All the
fields still have the form $L^+B$ of even real degree,
and unramifiedness of the CM quadratic extension at
finite places is preserved by base change. Lifting
preserves cuspidality by the unchanged marked component,
as in Section~\ref{rank:tower}. Conjugate self-duality
follows from the good roots, and the archimedean assertion
from strong lifting. Extra ramification of the field tower
over a spherical place preserves sphericity by the same
cyclic rules. This proves all three assertions.
\end{proof}

\subsection{Automorphy and descent for a changed lift}

\sectionopening{In this subsection, we apply automorphy lifting over
the field of Lemma~\ref{lem:kw-upper} and then descend the resulting
representation.}

\begin{theorem}\label{th:kw-change}
In the preceding setting there is a unitary conjugate
self-dual cuspidal representation $\Pi^*$ with the original weights and marked
classes, spherical away from the markings and $T$ and their
conjugates, including at $\ell$. Its normalized representation
$r^*$ admits a stable lattice with reduction $\bar\rho$.
For $v\in T$ and $i\in I_{F_v}$ one has
\begin{equation}\label{eq:kw-inertia}
       \det(1-Xr^*(i))=\det(1-Xt_v(i)),\qquad
       t_v(i)=1\ \Longrightarrow\ r^*(i)=1.
\end{equation}
The lift of $\Pi^*$ to $L$ is spherical over $T_0$,
and has Iwahori vectors over the rest of $T$. If $t_v$
is unramified at $v\in T_0$, then $\Pi^*_v$ itself is
spherical.
\end{theorem}

\begin{proof}
Use the local restrictions of Proposition~\ref{prop:kw-point}
downstairs with $t_v$ at $v\in T$. The crystalline
quotients are nonempty by Theorem~\ref{th:ht-marked}
applied to the original cuspidal representation using
Proposition~\ref{prop:definite-pair}. Since $\ell$ splits
completely and is odd we have $\mu_\ell\not\subset F$.
Apply Lemma~\ref{lem:kw-upper}, and at the top put
$R=\{w:w\mid v,\ v\in T\setminus T_0\}$.
Use the unframed problem of Corollary~\ref{cor:ht-lift}
on $L$ with exactly these additional places. We check
both the automorphic and the deformation parts of the
application.

The cuspidal representation $\Pi_L$ supplies the first base system by
Proposition~\ref{prop:definite-pair} and \eqref{eq:tw-type}.
Its normalized attachment equals $r_\Pi|_{G_L}$.
Indeed both are irreducible by the unchanged marked
inertia lines and cyclic permutation, and the good roots
agree by the power rule, including the factor
$q^{(n-1)/2}$. This proves equality by Chebotarev and
trace uniqueness. Its reduction on the restricted
lattice is the required residual representation.
Any other lattice gives the same residual class by
the separated marked matrix calculation
\eqref{eq:order-coeff}.

We fix compatible bases and
take a common sufficiently large finite coefficient
field for these constructions. At $R$ all hypotheses
of Corollary~\ref{cor:ht-lift} hold by the lemma.
The proof of Theorem~\ref{th:tw-autom} gives nilpotent
kernel for the map from the upper unframed ring to
a finite Hecke algebra. Hence this ring is finite over
$\mathcal O$. Indeed, filter by powers of the kernel.
Each successive quotient is finitely generated over the
image by Noetherianity, and the filtration terminates.

The universal representation downstairs restricts into
this upper problem over its \emph{whole} ring. At the
markings and $\ell$ the completions are unchanged and
we use the same quotients. Choose all representatives
above the corresponding downstairs representatives.
For a different prolongation transport the chosen basis
by a fixed integral lift of the residual change of basis.
The actual conjugator differs from this lift by a strict
conjugation. Thus the conditions agree on every
Artinian test ring.

At $R$
the inertia characteristic polynomials are those of
unipotent matrices by Lemmas~\ref{lem:kw-family}
and~\ref{lem:kw-upper}. Above $T_0$ inertia acts
trivially as matrices by the second assertion in
item~1 of Lemma~\ref{lem:kw-family}. At the conjugate
places use the pairing of Lemma~\ref{lem:tw-functors}
and the fact that the multiplier is unramified away
from $\ell$. All other finite places away from
$\ell$ are already unramified outside the markings.

Thus Proposition~\ref{prop:kw-point} gives an integral
global lift $r^*$ with \eqref{eq:kw-inertia}. Its
restriction to $G_L$ is attached to a cuspidal representation $A_L$ in
the specified upper space by Corollary~\ref{cor:ht-lift}.
In particular $A_L$ has exactly the asserted level
bounds. To descend we need to keep the full good roots
on the larger Galois group.

Consider one step $M/J$ and a cuspidal representation $A_M$ already
attached to $r^*|_{G_M}$. Its good data are invariant
under $\Gal(M/J)$ because $r^*$ is defined over $F$.
Classical cuspidal strong multiplicity one thus gives
invariance. As in the proof of
Theorem~\ref{th:one-descent},
\cite[Ch.~3, Thms.~4.2(d), 5.1, pp.~202, 212--213]{AC}
gives a unitary cuspidal descent $D$ with the required
complex components, unchanged supercuspidal components
at the split markings, and
$D^\vee\simeq D^c\otimes\theta$ for a power $\theta$
of the defining character. Here $A_M$ is conjugate
self-dual, initially by construction and subsequently
by the calculation below. We have $\theta^c=\theta$,
including for a quadratic step.

Apply the construction in the proof of
Lemma~\ref{lem:one-anchor} to $D$, giving the semisimple
representation $R_D$ with some multiplicity $a$. At this
point no spherical condition on $D$ at inert places is
being used. The same argument as for \eqref{eq:one-rest}
gives
\[
                R_D|_{G_M}\simeq (r^*|_{G_M})^{\oplus a}.
\]
Indeed the restriction remains semisimple, $r^*$ stays
irreducible by the original marked lines, and raising
good roots to the residue degree gives the same lists.

The marked component is split throughout the tower, so
the short relations at it are exactly those in
Theorem~\ref{th:marked-irr} or Lemma~\ref{lem:product-galois}.
Characteristic polynomials of $R_D$ are $a$-th powers
at every element by good-prime density. Thus
Theorem~\ref{th:global-power} gives
$R_D\simeq r_D^{\oplus a}$ with $r_D$ irreducible of
rank $n$. The line of intertwiners on $G_M$ gives
$r_D\simeq r^*|_{G_J}\otimes\xi$ for a character
$\xi$ of $\Gal(M/J)$.

Twist $D$ by the Hecke character corresponding by
geometric reciprocity to $\xi^{-1}$. This does not
change its lift, infinity type or split marked components.
The good roots of the resulting $A_J$ are now those of
$r^*|_{G_J}$ divided by $q^{(n-1)/2}$. Polarization
\eqref{eq:tw-tracepol} gives conjugate self-duality on
these roots, since $\epsilon_\ell$ on geometric Frobenius
is $q^{-1}$. Strong multiplicity one gives it globally.
This completes the induction. Put $\Pi^*=A_F$.

At places above $\ell$ the desired sphericity follows
by complete splitting. Consider any $v\nmid\ell$ where
$r^*$ is unramified and the top lift is spherical.
The smooth Weil action has $n$ unramified lines after
semisimplification. By Theorem~\ref{th:first-lines}
the full support of $\Pi^*_v$ consists of unramified
lines. No pair differs by the norm since their norm
pullbacks would still differ by the norm at the top,
contrary to generic sphericity there.

Thus the induction
of these lines is irreducible by
\cite[Thm.~9.7, p.~199]{Zel}, and is spherical by
Lemma~\ref{lem:sph-gen}. This proves the assertion
outside the stated set, and at $T_0$ when $t_v$ is
unramified. The normalized attachment of $\Pi^*$ now
agrees with the constructed $r^*$ by the good roots and
irreducibility. The originally chosen lattice gives the
asserted residual congruence.
\end{proof}

We record a second local consequence. If all matrices
$t_v(i)$ are unipotent, the same is true of $r^*(i)$
by \eqref{eq:kw-inertia}. By
Proposition~\ref{prop:monodromy} the smooth inertia
action is trivial. Indeed its elements have finite
order and the same characteristic polynomials as the
given inertia, since the exponential factor is commuting
and unipotent. Theorem~\ref{th:first-lines} then gives
unramified line support, hence Iwahori vectors. This
argument by itself does not identify the monodromy
partition or give sphericity at such a place.

\subsection{Inertia of a pure point of the family}
\label{sec:kw-pure}

\sectionopening{In this subsection, we use purity to identify the
inertial representation at a characteristic-zero point of the family
in Lemma~\ref{lem:kw-family}. Corollary~\ref{cor:kw-pure} gives
the resulting local condition for the lift of Theorem~\ref{th:kw-change}.}

The preceding proof used inertia polynomials for the
purpose of inserting a new marking. We give a stronger
statement about the chosen point, now using the independent
purity theorem. This strengthening is separate from the
argument of Proposition~\ref{prop:wt-no-stop}. Compare
Saha's purity theorem
\cite[Def.~2.10 and Thm.~3.1(2), pp.~888--889]{Saha}.
Here we only impose a modulus condition for the chosen
embedding. We include the argument to distinguish
characteristic-zero conjugacy from an assertion about
the lattice.

\begin{lemma}\label{lem:kw-pure}
Let $A$ be the quotient of the ring with local bases by the
kernel used in Lemma~\ref{lem:kw-family}, for the
fixed lift $t$. Let $z\colon A\to E'$ be a continuous
$\mathcal O$-algebra homomorphism, where $E'\subset\overline{\Q}_\ell$
is a finite extension of the fraction field of $\mathcal O$.
Suppose its local
parameter is pure of some weight $b$ for $\iota$.
Over $\overline{\Q}_\ell$ the inertia representation
of this point is isomorphic to $t|_{I_D}$.
\end{lemma}
\begin{proof}
\proofstep{A common finite quotient}
We have an injection
$A\hookrightarrow B=\mathcal O[[X,Y]]$
by construction.

Write $M$ for the universal matrices
in $A$, $\Phi$ now for \emph{geometric} Frobenius,
and $u:I_D\to\Z_\ell$ for the tame homomorphism with
fixed coordinates used in Proposition~\ref{prop:monodromy}.
Write
\[
         t(i)=s(i)\exp(u(i)N_t),\qquad H=\ker(s|_{I_D}).
\]
The group $I_D/H$ is finite. Choose $h\in H$ with
$u(h)\ne0$. Over $A[1/\ell]$ put
\[
 N_A=\frac{1}{u(h)}
      \sum_{a=1}^{n-1}\frac{(-1)^{a-1}}a(M(h)-1)^a,\qquad
 s_A(i)=M(i)\sum_{a=0}^{n-1}\frac{(-u(i)N_A)^a}{a!}.
\]
Under the injection into $B[1/\ell]$ these become
$PN_tP^{-1},Ps(i)P^{-1}$ by \eqref{eq:kw-family}.
Thus $N_A^n=0$ and $s_A$ is a representation of the
same finite quotient $I_D/H$ commuting with $N_A$.

Also $M(\Phi)N_AM(\Phi)^{-1}=q^{-1}N_A$, since the
centralizer variable in that family commutes with
$t(h)$ and hence with $N_t$. All of these identities
descend by injectivity. At $z$ this is the actual
inertia decomposition by uniqueness in
Proposition~\ref{prop:monodromy}. We have not assumed
that $z$ itself lifts to a point of $B$.

\proofstep{Sizes of Jordan blocks}
Let $\lambda$ be the partition for $N_t$. It is the
partition for $N_A$ over the fraction field of $A$,
since one may check the ranks over the fraction field
of $B$. At $z$ let $N_z=z(N_A)$ have partition $\mu$.
By vanishing of minors,
\begin{equation}\label{eq:kw-minor}
   \operatorname{rank} N_z^j\le\operatorname{rank} N_t^j
                        \qquad(j\ge0).
\end{equation}
Over an algebraic closure of the generic field the
roots of $M(\Phi)$ can be partitioned into strings
$\alpha,q\alpha,\ldots,q^{d-1}\alpha$, one for each
$d$ in $\lambda$. Indeed use the filtration by
$\ker N_A^j$.

The map $N_A^{j-1}$ from the $j$-th
successive quotient identifies it with
$\ker N_A\cap\operatorname{im}N_A^{j-1}$, multiplying
the Frobenius eigenvalues by $q^{1-j}$. The successive
differences in this decreasing image filtration count
the terminal roots of blocks of each exact length.
The same partition into strings of lengths $\lambda$
is possible for the specialized Frobenius roots, even
before knowing whether $\mu=\lambda$. To see this,
adjoin all generic roots inside an algebraic closure
of the fraction field.

They are integral over
$A[1/\ell]$ by the monic characteristic equation.
Extend $z$ to this finite integral algebra with values
in $\overline{\Q}_\ell$ by lying over its kernel and
embedding the resulting finite residue field extension.
The factorization and string identities specialize,
and no root becomes zero.

For each specialized root $\beta$ put
$x_\beta=2\log_q|\iota\beta|-b$. Along a string of
length $d$ the values have step two. The sum of their
squares is
\[
      \sum_{i=0}^{d-1}(2i+1-d)^2+d\bar x^2
        =\frac{d^3-d}{3}+d\bar x^2
\]
with $\bar x$ the mean for the string. The partition
$\lambda$ therefore gives a lower bound. The actual
partition $\mu$ gives equality with centered strings
by purity and the primitive decomposition of
Lemma~\ref{lem:point-pure}. For either partition
$\sum_d(d^3-d)/3$ equals twice the sum of $j$ times
the rank of the $j$-th power of its nilpotent, since
$2\sum_{j=1}^{d-1}j(d-j)=(d^3-d)/3$. Consequently
\[
 2\sum_{j\ge1}j\,\operatorname{rank}N_z^j
    =\sum_\beta x_\beta^2
    \ \ge\ 2\sum_{j\ge1}j\,\operatorname{rank}N_t^j.
\]
Every inequality in \eqref{eq:kw-minor} must be an
equality.

\proofstep{The inertia action}
Enlarge the coefficient field to split the finite
group $I_D/H$. The injection used above persists
after this extension, since we are tensoring vector
spaces over the original coefficient field. For each
central primitive idempotent $e$ of its group algebra,
the matrix $e(s_A)N_A^j$ becomes conjugate over the
extended power series ring with $\ell$ inverted to
$e(s)N_t^j$. Vanishing of minors gives
\[
       \operatorname{rank} e(s_z)N_z^j
       \le\operatorname{rank} e(s)N_t^j,\qquad j\ge0,
       \qquad s_z=z\circ s_A.
\]
Here $z$ is extended by the chosen coefficient embedding.

Summing over $e$ gives equality by the preceding paragraph.
Thus every isotypic dimension and every power rank there
is unchanged. On an isotypic summand the nilpotent acts
on the multiplicity space, and the ranks just computed
are its power ranks multiplied by the dimension of the
simple module. They determine its Jordan form. Choosing
the intertwiners on these multiplicity spaces identifies
the finite actions and the commuting nilpotents, and
hence the original inertia actions by exponentiation.
All divisions were made in characteristic zero. No bound
on the $\ell$-part of $|I_D/H|$ is required.
\end{proof}

\begin{corollary}\label{cor:kw-pure}
For the lift constructed in Theorem~\ref{th:kw-change}
one has, in characteristic zero,
\[
              r^*|_{I_{F_v}}\simeq t_v|_{I_{F_v}}
                           \qquad(v\in T).
\]
In particular $\Pi^*_v$ is spherical whenever $t_v$
is unramified, for all $v\in T$.
\end{corollary}
\begin{proof}
The point of Proposition~\ref{prop:kw-point} lies on
the stated quotient at each of these places. After
descent its good traces identify the irreducible
representation $r^*$ with $R_{\Pi^*}$. The original
supercuspidal markings are preserved, the infinity
type is algebraic and $T$ avoids $\ell$.

Therefore
Theorem~\ref{th:point-full} supplies local purity at
each $v\in T$. Apply Lemma~\ref{lem:kw-pure}. If
$t_v$ is unramified, trivial inertia gives zero
monodromy and unramified Weil action. The same
comparison and the block rule give sphericity.
This does not assert that Frobenius itself is fixed
or that the isomorphism carries the chosen lattice
to the prescribed one.
\end{proof}

\section{New supercuspidal places and transport}\label{sec:grp20}

\sectionopening{In this section, we introduce a new tame supercuspidal place, transport weak tensors under congruence and replace the original markings.}

\subsection{A new tame supercuspidal place}

\sectionopening{In this subsection, we prescribe a new tame
supercuspidal component by applying the change of inertia in
Theorem~\ref{th:kw-change}.}

Let $n$ be one of the prime ranks. We allow finitely
many additional split pairs, distinct from the three
selected pairs, of the same local form as a prime-rank
marking. They may include other places over the same
rational primes. Thus the
local lift to the unramified extension of degree $n$
has $n$ character lines with distinct unit restrictions,
a single Frobenius orbit. No numerical bound on the
orders of these additional characters is needed here.
They are included in $T$ and the three original markings
are retained.

\begin{corollary}\label{cor:kw-mark}
Let $v$ be a split place with $F_v=\Q_q$ for a rational
prime $q$ split in $B$, away from the markings, the
additional pairs and $\ell$, with $\Pi_v$ spherical.
Suppose for arithmetic Frobenius that
\begin{equation}\label{eq:kw-newprime}
       \operatorname{ord}_\ell(q)=n,\qquad
       \det(Z-\bar\rho(\Phi_v^{\rm ar}))=Z^n-c_v,
                                   \qquad c_v\in\kappa^\times .
\end{equation}
For any character of order $\ell$ of
$\mathbb F_{q^n}^\times$ there exists a cuspidal representation $\Pi^*$
as in Theorem~\ref{th:kw-change} with the associated
distinguished supercuspidal class at $v$ up to unramified
twist. The original additional pairs can all be retained
up to unramified twist. Away from these and the new and
original markings one can keep sphericity wherever
present and Iwahori vectors wherever present.
\end{corollary}

\begin{proof}
Write $D=F_v$, $D_n/D$ for the unramified extension
of degree $n$, and let $\vartheta$ on $I_D=I_{D_n}$
be the desired character via $a_{D_n}$ and $\iota^{-1}$.
It has order $\ell$ and factors through the tame
quotient. On a basis indexed cyclically modulo $n$ put
\[
          t_v(i)e_j=\vartheta(i)^{q^j}e_j,\qquad
          t_v(\Phi_v^{\rm ar})e_j=b_j e_{j-1},
          \qquad\prod_j b_j=\widetilde c_v
\]
where the $b_j$ are units and $\widetilde c_v$ is a
unit lift of $c_v$. Conjugation by arithmetic Frobenius
raises the inertia matrix to the $q$-th power.

Thus this
is a continuous local representation. Modulo $\lambda$
inertia is trivial and Frobenius has the prescribed
separable polynomial, since $\ell>n$.
The original residual representation is unramified here
by the spherical comparison. Matrices with this separable
polynomial are conjugate over $\kappa$ by the cyclic
basis theorem, so lifting a change of basis makes this an
integral lift in the specified residual basis.

Use this local choice at $v$, and use $r_\Pi$ at all
other places of $T$. At each additional pair $r_\Pi$
has precisely the finite inertia of its $n$ prescribed
lines, by passing to the unramified local step, realizing
it globally by Lemma~\ref{rank:prescribe}, and applying
Theorem~\ref{th:first-lines} to the lifted cuspidal representation. Indeed
the old markings ensure cuspidality, the power rule
gives the restricted good roots, and the distinct unit
characters exclude a norm ratio. The inertia group is
unchanged in the local step.

All these places may be
put in $T_0$. After the unramified step, kill the unit
characters by a further abelian extension, factored into
prime steps. Before this last pullback, the multiset of inducing
characters is stable under $\chi\mapsto\overline\chi^{-1}$.
Indeed the lifted cuspidal representation is unitary, so its
contragredient is its complex conjugate. Each unit restriction
is fixed by the involution, since it has finite image. Distinctness
therefore fixes every inducing character, proving unitarity.
Norm pullback preserves unitarity. The characters are now unramified, so
their induction is irreducible and spherical. At the new
place take the unramified step of degree $n$, then the
totally ramified cyclic step of degree $\ell$ given by the
residue character extended trivially on a uniformizer; this
kills the new inertia. The original spherical
component stays spherical. All these local choices
are compatible with the disjointness in
Lemma~\ref{lem:kw-upper}.

Apply Theorem~\ref{th:kw-change}. To identify a new or
retained additional class, use its first unramified
step, arranged before the further local steps. At
this intermediate field $r^*$ has finite inertia with
the specified characters by \eqref{eq:kw-inertia}. Indeed
it factors on inertia through the prescribed finite
quotient and has the same character there. Frobenius of
the original field permutes these distinct lines
transitively, so its $n$-th power acts by the same scalar
on them all.

To read the common scalar at a
uniformizer, take a geometric lift $\Phi$ over the
original local field $D$. The class $a_{D_n}(\Phi^n)$
is fixed by $\Gal(D_n/D)$ by equivariance of reciprocity
and has valuation one by \eqref{eq:artnorm}, so it is
a uniformizer in $D$. Theorem~\ref{th:first-lines} on the
intermediate cuspidal representation gives exactly the prescribed character
list up to a common unramified twist, including the common
normalizing power of the norm. Each support entry below
would contribute a nonempty invariant submultiset
by Lemma~\ref{lem:B}.

Transitivity forces a singleton.
Extracting an $n$-th root of the scalar of the twist on
a uniformizer and using \eqref{eq:gram} identifies this
singleton with the desired class up to unramified twist.
The conjugate class follows by conjugate self-duality.
At the other Iwahori places use Corollary~\ref{cor:first-tame}
and the unipotent consequence of the theorem. Omit all
other originally spherical places from $T$ to keep them
spherical.
\end{proof}

\subsection{Transport of a weak tensor under congruence}
\label{sec:kw-move}

\sectionopening{In this subsection, we compare the weak tensor
products before and after the change of inertia.
Theorem~\ref{th:kw-move} specifies the congruence required for this
comparison.}

We apply the preceding argument in ranks $p,p',N$.
Suppose $P,Q$ and $\widetilde P,\widetilde Q$ are two
pairs of cuspidal representations as in the preparation of
Lemma~\ref{lem:kw-upper}. Use the same three original
simultaneous markings up to unramified twists and the
same respective steps $d_\phi,d'_\phi$ with
$d'_\phi\ge p d_\phi$. No relation between the other
split levels is required. The coefficient prime is
completely split, away from the marking primes and orders,
and satisfies \eqref{eq:ht-width}. All four cuspidal representations are
spherical above it. Use one $\iota$ for all attachments.

\begin{theorem}\label{th:kw-move}
Write $S,\widetilde S$ for the two normalized
tensor representations of
Corollary~\ref{cor:marked-tensor}. Suppose there is
a tower of prime cyclic CM steps to $J$ splitting the
marked pairs and all coefficient places completely,
with
\[
         \bar S|_{G_J}\simeq\overline{\widetilde S}|_{G_J},
       \qquad
         \bar S(G_{J(\mu_\ell)})\text{ satisfying }
                                 \eqref{eq:adequate}.
\]
The tower may be empty. Then an isobaric weak tensor
exists for $P,Q$ if and only if one exists for
$\widetilde P,\widetilde Q$.
\end{theorem}
\begin{proof}
At each stage both initial pairs stay cuspidal by the
unchanged marked components.

At an inert place in the
new field the place below was inert and spherical, hence
the new component is spherical. The lifts preserve the
complex lists and conjugate self-duality. Their Galois
representations are the corresponding restrictions by
the good roots and irreducibility on the marked
decomposition group. The same marked matrix calculation
as in Theorem~\ref{th:kw-change} allows reduction in
the restricted lattices. By Theorem~\ref{th:one-descent}
we may therefore begin over $J$.

Make a further common tower as in
Lemma~\ref{lem:kw-upper}, keeping the residual tensor
image and the cyclotomic image jointly unchanged.
At the finite set consisting of the other split
ramification of all four forms and its conjugate,
apply the finite-list construction of
Corollary~\ref{cor:first-all} to the union of the four
supports. Require trivial residual tensor action, and
residue cardinality one modulo $\ell$, above this set.
This is precisely the local prescription argument in
the lemma with the finite extension cut out locally by
the residual tensor and $\mu_\ell$.

No local prescription
is needed at any further place since sphericity is
preserved. Thus at the top both pairs are prepared, and
the same $R$ is allowed for both in
Corollary~\ref{cor:ht-residual}. Use all places over the
specified set, one per conjugate pair. When only
unramified lines and additional prime-rank tame orbits
occur, this tower needs just the explicit steps in
Corollary~\ref{cor:kw-mark} and the finite residual
prescriptions.

The first base space in rank $N$ is identical for the
two tests, including its weights, compact types and
level. The residual systems agree there since the good
operators are the normalized traces of the restrictions.
Consequently the two existence tests of
Corollary~\ref{cor:ht-residual} are the same. Descend
by Theorem~\ref{th:one-descent} for each pair.
\end{proof}

In particular, replace one factor by the change of
Corollary~\ref{cor:kw-mark}, leaving the other fixed.
The two reductions agree already over $F$. If at one of
the original simultaneous markings the two order bounds of
Corollary~\ref{cor:tw-simple} hold and the residue size
has order prime to $N$ modulo $\ell$, the image
hypothesis for this theorem and the one for the
individual change both follow from
Proposition~\ref{prop:res-image}. Indeed a power of
Frobenius in the cyclotomic kernel still cycles the
separated lines there. This argument requires the
diameter bound for the \emph{product} when choosing the
prime of the individual change.

\subsection{Simultaneous selection by a power of Frobenius}
\label{sec:kw-frob}

\sectionopening{In this subsection, we impose the local conditions
simultaneously by a choice of a Frobenius power. We use the Kummer
calculation of Lemma~\ref{lem:kw-kummer}.}

Take a nonempty finite family of cuspidal representations in each of the two
ranks, with fixed steps in each family as above. All have
the three old simultaneous markings and satisfy the
hypotheses on the fields, levels away from split places
and infinite components just described. We now choose
the two coefficient primes. Denote two of the original
markings by $x_0,x_1$, over distinct rational primes
$q_0,q_1$ different from $p,p'$. Assume the order bounds
$r>C_p$, $r'>C_{p'}$ at $x_1$. All old marked data
still satisfy the size and distinctness conditions
of Section~\ref{sec:finite-wt}.

\begin{lemma}\label{lem:kw-kummer}
Let $Y/\Q$ be any finite Galois extension containing $F$.
For $n=p$ or $p'$ one can choose arbitrarily large
rational primes $\ell_n$ split completely in $Y$, avoiding
any finite set, such that
\begin{equation}\label{eq:kw-orders}
 \operatorname{ord}_{\ell_n}q_0=n a_n,\qquad
 \gcd(a_n,N)=1,\qquad
 \gcd(\operatorname{ord}_{\ell_n}q_1,N)=1.
\end{equation}
\end{lemma}
\begin{proof}
Apply the intersection calculation in the proof of
Lemma~\ref{lem:tw-ell-choice} to $q_0,q_1$.
Write $M=N^a$, $Y_a=Y(\mu_M)$ and
$L=Y_a(q_0^{1/M},q_1^{1/M})$. For all sufficiently
large $a$, $L\cap Y(\mu_{N^\infty})=Y_a$.

At $q_0$ the ramification indices of
$Y_a(q_1^{1/M})$ are bounded independently of $a$,
since both cyclotomic adjunction and these roots of
$q_1$ are unramified there. Indeed the roots of the
unit polynomial $X^M-q_1$ are simple on reduction.
Adjoining $q_0^{1/M}$ makes the absolute ramification
index divisible by $M$, by valuation. Thus for $a$
large enough inertia in
$\Gal(L/Y_a(q_1^{1/M}))$ has an element of order $n$.
This group acts faithfully by multiplication on
$q_0^{1/M}$.

Choose arithmetic Frobenius equal to this element on
$L$ and nontrivial on each next cyclotomic layer over
$Y_a$. This is possible by the intersection calculation
and Chebotarev \cite[Ch.~VIII, Thm.~7.4, p.~259]{CFT}.
We may take the actual representative by choosing the
prime in the Galois field. With $\ell_n$ the rational
prime, $b=(\ell_n-1)/M$ is prime to $N$. Reducing the
Frobenius ratios of the two radicals gives
$q_0^b$ of order $n$ and $q_1^b=1$ in
$\mathbb F_{\ell_n}^\times$. Reduction preserves the
orders of the roots of unity here. These assertions
give \eqref{eq:kw-orders}.
\end{proof}

\begin{proposition}\label{prop:kw-frob}
Choose distinct $\ell_p,\ell_{p'}$ by
Lemma~\ref{lem:kw-kummer}, satisfying \eqref{eq:ht-width},
outside the finitely many primes at which any cuspidal representation is
ramified, and away from all marked primes and orders.
There are arbitrarily large rational primes $q$ and a
single place $v$ with $F_v=\Q_q$ such that
\eqref{eq:kw-newprime} holds at $v$ simultaneously for
every cuspidal representation of each rank $n$, using $\ell_n$.
If $q_0$ splits completely in $Y$, we can take $q$
split completely in $Y$ as well.
\end{proposition}
\begin{proof}
Let $\Phi$ lift arithmetic Frobenius at $x_0$ and put
$a=\operatorname{lcm}(a_p,a_{p'})$.

The element $\Phi^a$
acts in every residual representation under consideration
by a weighted $n$-cycle on the marked inertia lines, since
$a$ is prime to $N$ and the roots stay separated.
Consequently its characteristic polynomial is $Z^n-c$
with $c\ne0$. This follows by successively applying the
matrix to one basis vector, obtaining a cyclic basis
with the $n$-th power acting by the product of the
weights. Also its cyclotomic image modulo $\ell_n$ has
order $n$ by \eqref{eq:kw-orders}.

Take the joint finite quotient for the residual matrices,
the two cyclotomic characters and $Y$. Apply Chebotarev
over $F$ to the image of this element. We can require
absolute degree one because the places of higher degree
have Dirichlet density zero, by comparison of their norm
series with $[F:\Q]\sum_j j^{-2s}$ for $s>1$.
Exclude ramified rational primes, the coefficient and
marking primes and all nonspherical places of the factors.
This gives the claimed $q,v$, with $q$ split in $B$
since $B\subset F$. If $q_0$ splits in $Y$, $\Phi$
acts trivially there, and the new arithmetic Frobenius
also acts trivially. The absolute degree-one condition
gives complete rational splitting in this case.
\end{proof}

This choice controls one place over $q$ and its
conjugate, irrespective of the number of cuspidal representations.
The scalars $c$ need not agree. There is no claim of
simultaneous Frobenius control at all places over $q$.
When an auxiliary field in which $q$ must split is
specified independently of $x_0$, a further argument
is needed. We give it next for the coprime steps used
in a change from weight zero.

\subsection{An independently prescribed splitting field}
\label{sec:kw-split}

\sectionopening{In this subsection, we prescribe the splitting field
independently of the Frobenius conditions in Proposition~\ref{prop:kw-frob}
and verify the simultaneous choice in Proposition~\ref{prop:kw-split}.}

We need a finite group observation for several possibly
related residual representations. For an upper and lower
pair in Theorem~\ref{th:prime-image}, write $D$ for the
lower group, $\mathcal D=D/Z(D)$ and $\mathcal U$ for
the projective image of the upper group. The prime
dimension is $n$ and the coefficient characteristic
$\ell$ is larger than $n$.

\begin{lemma}\label{lem:kw-cycle}
For $g$ in the upper group the following are equivalent.
\begin{enumerate}
\item The polynomial of $g$ is $Z^n-c$ for some $c\ne0$.
\item The automorphism of $\mathcal D$ induced by $g$
has order $n$, and its fixed subgroup has order prime
to $\ell$.
\end{enumerate}
Each coset of $D$ in the upper group contains an element
of this kind.
\end{lemma}

\begin{proof}
The action of $\mathcal U$ on $\mathcal D$ is faithful.
Indeed, a matrix inducing the identity gives a scalar
commutator with every element of $D$. These scalars give
a character of the perfect group $D$, hence are one.
Now use the scalar centralizer in
Lemma~\ref{lem:plane-adequacy}. Thus the automorphism
order is the projective order of $g$.
If that order is $n$, the matrix is semisimple with
eigenvalues among the $n$ distinct roots of $Z^n-c$
for $g^n=cI$.

Conversely, the indicated polynomial gives
projective order $n$. When all eigenvalues are distinct,
a projectively commuting element of $D$ permutes the
eigenlines, and the kernel of this permutation action
is diagonal in that basis. Both the kernel and the
permutation image have order prime to $\ell$.
This proves the forward implication.

If an eigenvalue is repeated, we claim that the
centralizer in $D$ contains a nonidentity unipotent
element. Remove the scalar from $g$ and denote the
remaining matrix by $g_0$. In the linear case the
centralizer algebra over $\mathbb F_Q$ is a product
of matrix algebras over finite fields. Indeed the
primary summands for the distinct irreducible factors
of the minimal polynomial are vector spaces over the
corresponding fields, since $g_0$ is semisimple. A
repeated root gives a matrix factor of size at least two.
An elementary transvection in this factor proves the claim.

In the unitary case take the same decomposition over
$\mathbb F_{Q^2}$. The adjoint involution stabilizes the
centralizer algebra since it sends $g_0$ to $g_0^{-1}$.
If the large factor is exchanged with a partner, pair a
transvection with its inverse adjoint there and take
identity on the remaining factors. If it is fixed, the
involution on that matrix factor induces a nontrivial
involution on its finite center extending $x\mapsto x^Q$
on $\mathbb F_{Q^2}$. Write a bar for this involution.

The adjoint has the form $X\mapsto H^{-1}\bar X^t H$.
Indeed composition with conjugate transpose gives a
linear matrix algebra automorphism, which is inner by
the matrix-unit basis argument of
Lemma~\ref{lem:kw-finite}, starting with any nonzero
vector in the first projector. Squaring the adjoint
gives $\bar H^t=uH$ with $u\bar u=1$. Scale $H$ to be
Hermitian, using that $z/\bar z$ runs over the norm-one
group by cyclicity. A nonsingular Hermitian space of
dimension at least two over this field has an isotropic
vector $e\ne0$.

Indeed a nonzero space with nonsingular
form contains a vector of nonzero length by polarization,
so diagonalize and use surjectivity of the norm to
cancel two diagonal entries. With the form linear in
the second variable,
\[
                    x\longmapsto x+b\,e\langle e,x\rangle
\]
is a nonidentity unitary unipotent for any nonzero $b$
of trace zero. Again take identity on the other factors.
In both cases the unipotent has determinant one also
over the original field and is nonscalar. Its projective
image contradicts the fixed subgroup condition.

Finally write a representative of a coset as $aB$
with $a$ scalar and $B$ linear or unitary over the
indicated finite field. For the permutation matrix $P$
of an $n$-cycle put
\[
              T=\operatorname{diag}(\det B,1,\ldots,1)P .
\]
Since $n$ is odd, $\det T=\det B$. In the unitary case
$\det B$ has norm one, so $T$ is again unitary in the
standard orthonormal basis. Hence $TB^{-1}\in D$ and
$aT$ works.
\end{proof}

\begin{lemma}\label{lem:kw-joint}
Consider the residual images of the two finite families
at distinct primes $\ell_p,\ell_{p'}$, using one prime
per rank. Suppose $\ell_n>\max(p',[Y:F])$, both primes
avoid the markings and their orders, and $Y/\Q$ is
finite Galois containing $F$. Assume the monomial
representations are diagonal on $G_Y$ in their
monomial bases. Given $g\in G_Y$, it can be multiplied
on the left by an element of $G_Y$ trivial on both
cyclotomic reductions and all monomial representations
so that in \emph{every} nonmonomial representation the
result has characteristic polynomial $Z^n-c$ for a
nonzero scalar depending on the representation.
\end{lemma}

\begin{proof}
Take the finite joint image of $G_Y$ including the two
cyclotomic characters, and let $H$ be the stable term
of its derived series. This subgroup is normal in the
joint image of $G_F$. It is trivial in the monomial and
cyclotomic coordinates. In each other coordinate use
Theorem~\ref{th:prime-image} at $x_1$. The image of
$G_Y$ contains $D$.

Indeed its index in the original
image is less than $\ell_n$, so it contains a nontrivial
unipotent of $D$, which exists by the argument of
Lemma~\ref{lem:kw-cycle} with $g_0=1$. The normal
closure of this nonscalar element in $D$ is $D$ by
simplicity modulo center and perfectness. Since the
quotient above $D$ is abelian and $D$ is perfect,
$H$ projects onto exactly $D$.

The projective image of $H$ is a subgroup of the
product of the nonabelian simple groups $\mathcal D_i$
surjective in every coordinate. It is a product of diagonally embedded simple groups on
disjoint parts of the index set (Goursat). By induction on
the number of coordinates: the kernel of the projection off
the last coordinate is normal in $\mathcal D_{\rm last}$. If
it is everything, that factor splits off; otherwise the
subgroup is the graph of a surjection from the preceding
product onto $\mathcal D_{\rm last}$, and since the images of
the commuting simple factors are commuting normal subgroups,
exactly one factor maps isomorphically and the others trivially.

Within a part the automorphisms induced by \emph{any}
element of $G_F$ correspond under the indicated
isomorphisms, by normality of $H$. A part cannot contain
both ranks. Indeed inertia at $x_1$ has a power acting
trivially in rank $p'$ and nonscalarly in rank $p$, by
the coprime inertia orders and the separated eigenvalues.
Use the faithfulness proved in Lemma~\ref{lem:kw-cycle}.
Thus both the rank and the coefficient characteristic
are constant within each part.

For one coordinate per part use the last assertion of
Lemma~\ref{lem:kw-cycle} to prescribe a left correction
in $D$, and take its projective class. These prescriptions
are independent by the product description, hence are
attained by a single element of $H$. Multiplication by
a scalar does not affect the required condition. Now the
automorphism order and the order of the fixed subgroup
are identical throughout a part, so the same lemma
propagates the assertion to every coordinate. Lift the
chosen element of $H$ back to $G_Y$.
\end{proof}

\begin{lemma}\label{lem:kw-mon}
Let $\Pi$ be a cuspidal representation of rank $n$ in one of our families.
Suppose $\ell$ splits completely in $F$, avoids
the old marking primes and orders, $\Pi$ is spherical
there, the diameter bound of
Theorem~\ref{th:tw-autom} holds and the residual
representation is monomial. At each $w\mid\ell$ at
which the local residual representation is diagonal
in the monomial basis, its restriction to inertia has
characters
\begin{equation}\label{eq:kw-mon}
       \bar\epsilon_\ell^{-h},\qquad
       h=\tfrac{n-1}{2}+d_{\phi,n}j,\quad
                 -\tfrac{n-1}{2}\le j\le\tfrac{n-1}{2}.
\end{equation}
Here $d_{\phi,n}$ is the step of that family at the
embedding corresponding to $w$.
\end{lemma}

\begin{proof}
The representation over $\Q_\ell$ in the sense of the
base local field is crystalline with the specified
Hodge--Tate weights at each embedding by Theorem~\ref{th:ht-marked}.
Apply the local theorem of Bartlett
\cite[Thm.~A, p.~2, Def.~2.1.3, p.~5,
Thm.~7.2.1, p.~29]{Bartlett}. The ground field is
unramified, the weight diameter is even less than
$\ell-1$, and the cyclotomic weight in that theorem
is $-1$. In the definition of its inertial weights each
irreducible residual constituent here is a line.

Hence
the unramified inducing degree is one and there is just
one embedding of the residue field of $\Q_\ell$.
Thus the multiset of characters is $\omega^{-h}$, with
$\omega$ the fundamental character of level one.
By the definition in \cite[\S2.1, p.~4]{Bartlett}
this is the residue of the inertia ratio on an
$(\ell-1)$-st root of a uniformizer. Replacing that
root by $\zeta_\ell-1$ does not change the ratio on
reduction, since they have the same valuation and
inertia acts trivially on residue units. The new ratio
reduces to $\bar\epsilon_\ell$ by the geometric sum
formula. This proves \eqref{eq:kw-mon}. Only the local
crystalline theorem is used here.
\end{proof}

\begin{proposition}\label{prop:kw-split}
Let $Y_0/\Q$ be any finite extension. Suppose that for
each rank $n$ at least one embedding has
$\gcd(d_{\phi,n},n)=1$. Then we can choose arbitrarily
large distinct coefficient primes $\ell_n$ as in
Proposition~\ref{prop:kw-frob}, with the condition on
$q_0$ in \eqref{eq:kw-orders} replaced by
$n\mid\ell_n-1$, and obtain the conclusion of that
proposition with $q$ split completely in $Y_0$ and $F$.
We can also impose $\ell_n$ split completely in $Y_0$.
\end{proposition}
\begin{proof}
Take a finite set $S$ of rational primes containing
all the ramification of the cuspidal representations and of $F$.

Enlarge
$Y_0$ to a finite Galois field $Y/\Q$ containing
$F$, $\mu_N$ and every extension of $F$ of degree
at most $p'!$ unramified outside $S$ at finite places.
Finiteness is \cite[Thm.~8.42, p.~151]{Milne} as in
Section~\ref{sec:regular-tame}. Use
Lemma~\ref{lem:tw-ell-choice} with $q_1$ to take
$\ell_p,\ell_{p'}$ split completely in $Y$, larger
than $[Y:F]$ and sufficiently large for all the weight
bounds. Exclude $S$ and the old character orders.

In a monomial coordinate the permutation extension is
unramified outside $S$. Away from $\ell_n$ this follows
from sphericity. Above $\ell_n$ one can use the first bound of
Corollary~\ref{cor:coefficient-transfer}. More directly
in this split case apply \cite[Def.~2.1.3, Thm.~7.2.1]{Bartlett}
as in Lemma~\ref{lem:kw-mon} before assuming local
diagonality. In an irreducible local residual constituent
of dimension $b$, the inertia characters are the conjugates
of a product of powers of the fundamental characters of
level $b$. The exponents are the negatives of $b$ of the
Hodge--Tate weights, one per residue embedding.

Translating
all weights by the common minimum changes the characters
by one common twist, since the product of the fundamental
characters over all embeddings is the character of level
one. Thus the digits up to twist and duality are bounded
by the weight diameter. Inertia is semisimple as the
monomial group has order prime to $\ell_n$. Take $\ell_n-1$
greater than twice the diameter and apply
Lemma~\ref{lem:inertia-permutation} to see that inertia
fixes the lines. Hence $G_Y$
acts diagonally in every monomial coordinate.

For each rank choose an embedding with the required
coprime step and take the associated place above
$\ell_n$ under the chosen $\iota_n$. Its full inertia
lies in $G_Y$ by complete splitting, and surjects on
$\mathbb F_{\ell_n}^\times$ by total ramification of
the cyclotomic field locally. Choose $g_n$ there with
$\bar\epsilon_{\ell_n}(g_n)$ of order $n$. It acts
trivially on every coordinate of the other rank and
on the other cyclotomic reduction by unramifiedness.
By \eqref{eq:kw-mon}, in each monomial coordinate of
rank $n$ its eigenvalues run once through a coset of
$\mu_n$, so the polynomial has the desired form.

Apply Lemma~\ref{lem:kw-joint} to $g_p g_{p'}$.
This preserves both cyclotomic values and every
monomial coordinate, while achieving the required
polynomials for the other coordinates. Chebotarev for
the joint quotient as in
Proposition~\ref{prop:kw-frob} now gives infinitely
many $q$ split completely in $Y$, with all conditions
at the same $v$. This proves the proposition.
\end{proof}

We can omit the coprime step condition in any rank
known to be nonmonomial for the chosen primes.
The coprime condition holds in particular for steps
$1$ and $p^2s$ with $s$ prime to $p'$. The proof
allows two or more cuspidal representations in the first rank, even if
some of their projective images on the splitting
field are identified.

\subsection{Replacing the three original markings}
\label{sec:kw-replace}

\sectionopening{In this subsection, we replace the three original
local components in succession. The congruence argument of
Theorem~\ref{th:kw-move} preserves weak product existence at each
step.}

In the two families suppose each member is spherical
outside the original marked pairs and finitely many
additional split pairs of the prime-rank tame form in
Corollary~\ref{cor:kw-mark}. At an additional pair a member
may also be spherical. We allow the original distinguished
classes to vary between members of the same family, provided
each pair from the two families satisfies the simultaneous
conditions at $x_0,x_1$ and the third original marking,
with the indicated bounds.

Indeed the proofs above only
use pairwise coprimality across the two ranks at $x_1$,
where for a given two coordinates one takes an inertia
power for those two coordinates. The transports in
Theorem~\ref{th:kw-move} will always retain the original
classes of the particular two members being changed.

\begin{theorem}\label{th:kw-replace}
Suppose the steps in the two families have the coprimality
in Proposition~\ref{prop:kw-split}. There is a tower of
prime cyclic CM steps to a field $J$ and new families over
$J$ with the following properties.
\begin{enumerate}
\item Members correspond to the original ones, with
the same weights at all extending embeddings. The new
cuspidal representations are unitary and conjugate self-dual, spherical
outside three new groups of marked pairs, one group
over each of three distinct rational primes split
completely in $J$. Each group consists of all prolongations
to $J$ of one chosen pair over the corresponding prime.
The components at the other pairs over that prime are spherical.

At each new group the marked class
up to unramified twist is common to all members of a
given rank and has the prescribed conjugate dual at
the conjugate places.
\item Fix $J$, then any finite set $S$ of rational primes containing
the primes required in Theorem~\ref{th:all-image} for $J$ and
the prescribed weights. The new orders and primes can then
be chosen outside $S$ to satisfy all the conditions of that theorem.
In particular the
conclusion there holds at every coefficient prime for
the new families and for other members of the same type
spherical off the new marks.

\item For every pair, one member from each original
family, the existence of an isobaric weak tensor is
equivalent to its existence for the corresponding pair
over $J$.
\end{enumerate}
\end{theorem}
\begin{proof}
First choose $J$ to remove the old local types. At
each of their places prescribe the unramified prime
step splitting a given supercuspidal class into its
orbit of unitary lines and a totally ramified cyclic
step killing the restrictions of these lines to units,
as in Corollary~\ref{cor:coefficient-transfer}(2).

For several classes use first an unramified extension
of degree the least common multiple of the ranks
present, factored into prime steps.
At its top kill all the prescribed inertia characters
by a finite abelian extension, again using prime steps.
Indeed a tame character of order $r$ of the original
inertia with $r\mid q_v^n-1$ is now Frobenius-invariant.
It extends to a character by assigning one to a lift of
Frobenius, and its kernel on inertia is unchanged.

Use the compositum of the extensions for these
characters. Accommodate all old and additional pairs
simultaneously by Lemma~\ref{rank:prescribe}. Once the prescribed
local extension at a pair is attained, impose complete splitting
at every place above that pair in each remaining step. These
choices depend only on the specified local types and
can be made before introducing the new primes. We do
not yet take the automorphic lifts to $J$.

Fix $S$ as in Theorem~\ref{th:all-image} over $J$.
Choose $Y_0$ to contain $J$, the roots of unity needed
for the prescribed congruences of the new rational
primes, and all extensions of $J$ of degree at most
$p'!$ unramified outside $S$ at finite places.
Perform the following operation three times over $F$.

At each operation apply Proposition~\ref{prop:kw-split}
to the \emph{current} families. Take the two coefficient
primes arbitrarily large and distinct from all primes
and orders already chosen. Require all the lower bounds
of Sections~\ref{sec:finite-wt} and~\ref{sec:prime-image}
for them as the new unit orders. Then take $q$ outside
the previous primes, $S$ and the two new orders. Impose
also both size bounds from
Corollary~\ref{cor:coefficient-transfer}(2) using
the steps over $J$. This is possible since $J$ and the
two orders are already fixed. The common place supplied
by the proposition is denoted by $v$. Choose a character
of order $\ell_n$ for each rank as in
Corollary~\ref{cor:kw-mark}, the same for that rank
throughout the families. The characters exist since
$\operatorname{ord}_{\ell_n}(q)=n$.

Change all members of the first family at $\ell_p$
and then all members of the second family at $\ell_{p'}$,
using Corollary~\ref{cor:kw-mark}. In each such
application put $T=T_0$, taking the new place
and all previously nonspherical additional pairs
of the given member. A pair at which only another
member is nonspherical need not be included.
Their inertia conditions become trivial and the
original components become spherical on the
explicit local towers of that corollary. Thus
$R=\varnothing$ in Theorem~\ref{th:kw-change}
and the single-system case of
Theorem~\ref{th:tw-patch} suffices for this
change of one factor.

Here one can also use $R=\varnothing$ for the tensor
comparison of Theorem~\ref{th:kw-move}. At every extra
ramified pair take the common unramified tower of degree
the least common multiple of the ranks present, then
kill the unit characters of all four representations
by the abelian steps above. Keep the three original
pairs and the coefficient places split, preserving the
joint residual and cyclotomic image by
Lemma~\ref{rank:prescribe}. The unitary lines become
unramified, hence all four lifts are spherical away
from the protected pairs. To justify either order of the
unramified steps, treat one extra pair at a time. Over the
current field take one cyclic CM extension for each distinct
prime rank present, inert and unramified at this pair and split
at every other prescribed pair and at the coefficient places.
In Lemma~\ref{rank:prescribe} impose disjointness from the joint
residual and cyclotomic field enlarged by the extensions already
chosen for this pair. Their compositum has the required local
degree by coprimality. The lifts in the two orders have identical
good roots by the power rule and hence agree by
Theorem~\ref{th:strong}. Thus for each rank one may take its
own degree first and then use norm pullback on the resulting
lines. Repeat at every remaining copy. The two tests of Corollary~\ref{cor:ht-residual}
now have the same spherical level. This simplification
uses the tame orbits here and does not apply to arbitrary
Iwahori components in Proposition~\ref{prop:wt-clear}.

Finiteness of the resulting upper ring
is still needed for Proposition~\ref{prop:kw-point}.
Keep the previously nonspherical additional
components of this member up to unramified twist, and sphericity
at the remaining places off these pairs and the
markings. In particular the changes in the first family retain
sphericity above $\ell_{p'}$. For an individual pair
the change at the first prime retains the same residual
tensor, and the change at the second prime retains the
residual tensor of the \emph{intermediate} pair there.

At each change the required image condition follows at
$x_1$ as explained after Theorem~\ref{th:kw-move},
since the order of $q_1$ modulo the current coefficient
prime is prime to $N$. Thus by that theorem existence
is unchanged for every pair. The next selection uses
new residual data. It does not presume that a congruence
at one prime preserves prescribed Frobenius data at
another prime.

After all three operations take the lifts to $J$.
The new places split completely throughout, preserving
cuspidality in both ranks. Spherical components remain
spherical. We check the old places, including those
where there were different ranks and the unramified
tower was taken in a fixed order.

Choose a fresh coefficient prime completely split and
away from all indicated primes, orders and ramification.
For each old nonspherical component the normalized
Galois representation has the prescribed finite inertia.
On restriction to the unramified extension of degree $n$
its geometric Frobenius roots satisfy
\[
          |\iota(\alpha)|=(q_v^n)^{(n-1)/2},
\]
by a separate global step splitting the new pairs and
Theorem~\ref{th:first-lines}. Indeed the distinct unit restrictions
force the inducing characters of the lifted unitary representation
to be unitary, as in Corollary~\ref{cor:kw-mark}.
This holds for every unramified twist that occurred,
is unchanged by finite inertia, and does not depend on the
order of the steps reaching $J$.

At a place $w$ of $J$ over $v$ the local restriction is
unramified by construction. Put $f=f(w/v)$. We have
$n\mid f$ and $\Phi_w=\Phi_v^f i$ with $i\in I_{F_v}$.
Since $\Phi_v^n$ acts by a common scalar on the orbit
of distinct lines, all geometric roots at $w$ have
absolute value $q_w^{(n-1)/2}$. The
global restriction has the required good roots by the
power rule. Applying Theorem~\ref{th:first-lines} to
the lift over $J$ gives a support of unitary unramified
characters.

Hence the component is spherical.
This proves the first assertion. The locations, size,
congruences and splitting in the bounded extensions
give the hypotheses used in the proof of
Theorem~\ref{th:all-image}, proving the second assertion.
Finally Theorem~\ref{th:one-descent} at any of the
new simultaneous markings gives the last equivalence,
since this tower preserves that completion.
\end{proof}

For example, take two members $A,B_1$ in rank $p$ of
step one and one member $C$ in rank $p'$ of step $p^2s$
with $p'\nmid s$. This puts both questions about
$A,C$ and $B_1,C$ over a single field, with the same
second member and with the two first members in one
weight-zero space with identical prescribed types.
The theorem constructs this common setting. For the connection between the first members and
the required transport see Sections~\ref{sec:cong}--\ref{sec:aux-cyclic}.
In particular the unrestricted image assertion at the
end of the theorem gives no crystalline deformation
theorem at a small coefficient prime.

\section{Changing weights by a congruence}
\label{sec:chg}

\sectionopening{In this section, we compare algebraic coefficients
modulo a prime by changing the local inducing character. This gives
the change of weights in Theorem~\ref{th:chg}.}

We give the weight-changing argument for algebraic forms
on the definite group of Proposition~\ref{prop:definite-pair}.
It uses the method of \textit{constantterm} \cite{CT} of changing
both the coefficient and the character at a deep split
level. We give an elementary version of the local calculation.
By allowing different off-diagonal depths we can use an
arbitrarily small residue field. The prime of congruence
can be $2$.

\subsection{A character forcing principal series}

\sectionopening{In this subsection, we choose a character of the
compact subgroup whose occurrence forces a principal series. We apply
this choice to both coefficient systems in Theorem~\ref{th:chg}.}

Let $D$ be a nonarchimedean local field of characteristic
zero, $\mathcal O_D$ its integers, $\varpi$ a uniformizer
and $\mathfrak p_D=(\varpi)$. Write $v_D(\varpi)=1$
and let the residue characteristic be $\ell$.
Fix a nontrivial additive character $\psi$ trivial on
$\mathcal O_D$ and nontrivial on $\mathfrak p_D^{-1}$.
Put $G=\GL_n(D)$ with $n\ge2$, and let $B=TU$ be its
standard upper triangular subgroup with diagonal torus
$T$ and unipotent radical $U$.

\begin{lemma}\label{lem:chg-local}
There are arbitrarily small compact open subgroups $J$
of $G$ with a smooth character $\eta$ of $\ell$-power
order such that every smooth irreducible complex
representation containing $\eta$ is an irreducible
normalized principal series induced from characters
of $D^\times$ with pairwise distinct restrictions to
$\mathcal O_D^\times$. In particular it becomes
spherical over a tower of cyclic extensions of prime
degree if its inducing characters are unitary.
\end{lemma}
\begin{proof}
Choose $a_1,\ldots,a_n\in\mathcal O_D$ distinct, with
$h_{ij}=v_D(a_i-a_j)$ even for $i\ne j$. For example
use $a_i=\varpi^{2i}$.

Put $h=\max_{i\ne j}h_{ij}$,
$A=\operatorname{diag}(a_i)$ and choose $m>3h$,
$m\ge1$. Use the following lattice and character.
\begin{align}
 \mathcal X&=\{X:v_D(X_{ii})\ge m,\quad
                v_D(X_{ij})\ge m-h_{ij}/2\ (i\ne j)\},
                  \qquad J=1+\mathcal X,
                     \label{eq:chg-subgroup}\\
 \eta(1+X)&=\psi\left(\varpi^{-2m}
      \left(\sum_i a_i X_{ii}
           -\sum_{i>j}a_i X_{ij}X_{ji}\right)\right).
                     \label{eq:chg-char}
\end{align}
The lattice lies in $\mathfrak p_D^{m-h/2}M_n(\mathcal O_D)$
and contains $\mathfrak p_D^mM_n(\mathcal O_D)$.
Products of two members lie in the latter lattice.
This and geometric series give the subgroup assertion.
Every triple product of entries vanishes modulo
$\mathfrak p_D^{2m}$.

In evaluating the expression in parentheses on
$X+Y+XY$ and subtracting its values on $X,Y$, the
terms with diagonal products vanish as well. The
remaining expression modulo $\mathfrak p_D^{2m}$ is
\[
             \sum_{i>j}(a_j-a_i)Y_{ij}X_{ji}=0
                             \pmod{\mathfrak p_D^{2m}}
\]
by the chosen depths. Thus $\eta$ is a character. Its
order is a power of $\ell$. Indeed it is trivial on
$J_{2m}=1+\mathfrak p_D^{2m}M_n(\mathcal O_D)$ by
\eqref{eq:chg-char}, and $J/J_{2m}$ is a subgroup of the finite
$\ell$-group $(1+\mathfrak p_DM_n(\mathcal O_D))/J_{2m}$.
It is trivial on $J\cap U$. On the diagonal subgroup
$J\cap T$ its $n$ component characters are distinct,
since on $1+\mathfrak p_D^m$ the ratio for $i\ne j$ is
nontrivial by $h_{ij}<m$ and the conductor of $\psi$.

Say $g\in G$ intertwines $\eta$ if
$\eta(gug^{-1})=\eta(u)$ whenever $u,gug^{-1}\in J$.
For any diagonal $t\in G$ we claim
\begin{equation}\label{eq:chg-int}
        g\in t^{-1}Jt,\quad g\text{ intertwines }\eta
                   \quad\Longrightarrow\quad g\in J .
\end{equation}
Write $d\ge0$ for the least integer such that
$\varpi^d g$ is integral. For every integral matrix $Y$
take $X=\varpi^{m+d}Yg$. Both $X$ and
$gXg^{-1}=\varpi^{m+d}gY$ have entries in
$\mathfrak p_D^m$, where the quadratic correction in
\eqref{eq:chg-char} is zero modulo $\mathfrak p_D^{2m}$.

Testing all such $Y$ gives
\[
                 \varpi^d(gA-Ag)\equiv0
                                    \pmod{\mathfrak p_D^m}.
\]
Indeed testing arbitrary multiples of one matrix unit
uses exactly the conductor of $\psi$. Consequently the
off-diagonal entries of $\varpi^d g$ have valuations
at least $m-h_{ij}>0$. The diagonal entries of $g$ are
$1$ modulo $\mathfrak p_D^m$ by the condition on
$t^{-1}Jt$. Thus $d=0$. Write $g=1+Z$, so all entries
of $Z$ have valuation at least $m-h$.

For $X\in\mathcal X$ expand
$gXg^{-1}=X+[Z,X]$ modulo $\mathfrak p_D^{2m}$.
Terms of degree at least three have valuation at least
$3(m-h)>2m$. In particular $gXg^{-1}\in\mathcal X$,
and the quadratic part of \eqref{eq:chg-char} does not
change modulo $\mathfrak p_D^{2m}$. Intertwining gives
\[
           \psi\big(\varpi^{-2m}\tr(A[Z,X])\big)=1.
\]
Taking just $X_{ji}$ variable in
$\mathfrak p_D^{m-h_{ij}/2}$ gives
$v_D(Z_{ij})+h_{ij}+m-h_{ij}/2\ge2m$.
Thus $Z\in\mathcal X$, proving \eqref{eq:chg-int}.

In the compactly supported convolution algebra take
the self-adjoint idempotent $e$ averaging over $J$ with
weight $\eta^{-1}$, using probability measure on $J$.
Use the same notation $t$ for the point mass at $t$.
A function in the corner $e*C_c^\infty(G)*e$ is
supported on intertwiners. Indeed comparing left and
right translations at $g$ by $gug^{-1}$ and $u$
gives the stated equality whenever the value at $g$
is nonzero. The intertwining set is stable under $J$
on both sides.

It follows from \eqref{eq:chg-int} that
\[
             e*t^{-1}*e*t*e=c_t e,\qquad c_t>0 .
\]
The support of the left hand side is contained in
$Jt^{-1}JtJ$, so it is contained in $J$, where the
corner is one-dimensional. Positivity follows by
evaluating at the identity the convolution of the
adjoint of $e*t*e$ with itself. This function
$e*t*e$ is nonzero at $t$ since the diagonal $t$
intertwines $\eta$ by \eqref{eq:chg-char}. Diagonal
entries and the products $X_{ij}X_{ji}$ do not
change under its conjugation. Thus the two character
factors in that integral cancel on an open subgroup.

For a nonzero $\eta$-vector $v$ in an irreducible
representation $\pi$ it follows that $e\pi(t)v\ne0$.
In particular $v$ survives in the $U$-coinvariants.
Otherwise write $v$ as a finite sum of vectors
$\pi(u_i)v_i-v_i$ with $u_i\in U$. For $t$ a sufficiently
large positive power of
$\operatorname{diag}(\varpi^{n-1},\ldots,\varpi,1)$
all $tu_it^{-1}$ belong to $J\cap U$, so $e\pi(t)v=0$.

In the normalized Jacquet module the image has the
same character on $T\cap J$ since the modulus is
trivial there. This torus module is finitely generated
over the complex group algebra of $T$. Indeed the
translates of $v$ by the standard maximal compact
span a finite-dimensional space by smoothness, and
$G=B\GL_n(\mathcal O_D)$. The $(T\cap J)$-isotypic
space is a nonzero direct summand by averaging.
It has a character quotient, since the torus modulo
$T\cap J$ is finitely generated abelian.

More explicitly
extend the character across the finite unit quotient by
taking roots, assign arbitrary values on uniformizers,
and untwist. The resulting module is finite over a
finitely generated commutative complex algebra. A
simple quotient has residue field $\C$. Thus $\pi$
embeds into the normalized induction of the resulting
tuple of characters by Frobenius reciprocity. Equivalently
a nonzero functional $\Lambda$ from the Jacquet quotient
gives the embedding by $v'\mapsto(g\mapsto\Lambda(\pi(g)v'))$.

Their unit restrictions are pairwise distinct, so the
induction is irreducible by
\cite[Thm.~9.7, p.~199]{Zel} and the embedding is an
isomorphism. For unitary inducing characters, kill
their finite unit restrictions by abelian extensions
and use the cyclic rules of Section~\ref{rank:tower}.
The resulting unramified unitary characters induce an
irreducible spherical representation.
\end{proof}

\subsection{Transport between two algebraic coefficients}

\sectionopening{In this subsection, we apply Lemma~\ref{lem:chg-local}
to compare the two algebraic coefficient systems and prove the
congruence of their Hecke eigenvalues.}

Let $F=F^+B$ be as in Section~\ref{sec:finite-wt}.
Let $n\ge3$ be odd and $D_0$ a finite set of split
places, one per conjugate pair, containing at least two
places over distinct places of $F^+$. Choose a prime
$\ell$ away from the residue characteristics in $D_0$
such that all places above $\ell$ are split over $F^+$.
Here complete splitting over $\Q$ is unnecessary.
Fix $\iota:\overline\Q_\ell\simeq\C$. Say two
cuspidal representations have congruent first eigenvalues at $\ell$ if
at every absolute degree-one place outside a finite
set the values
\begin{equation}\label{eq:chg-first}
       \iota^{-1}\left(q_w^{(n-1)/2}
                       \sum_{\alpha\in s_w(\Pi)}\alpha\right)
\end{equation}
are integral and have the same reduction. We will
in fact use all degree-one places outside the fixed
levels, coefficient places and rational ramification.

\begin{theorem}\label{th:chg}
Let $\Pi$ be a unitary conjugate self-dual cuspidal representation of
rank $n$, supercuspidal at $D_0$ and spherical at all
remaining finite places off $D_0$ and its conjugate.
Let its complex lists be those of
Proposition~\ref{prop:definite-pair}. Choose any other
dominant integral weights $\mu'_\phi$ subject to
$\mu'_{\bar\phi}=-w_0\mu'_\phi$. Then there exists a
unitary conjugate self-dual cuspidal representation $\Pi'$ such that
\begin{enumerate}
\item its infinity lists are $2(\mu'_\phi+\rho)$ with
zero radial exponents and it has congruent first
eigenvalues to $\Pi$,

\item at $D_0$ it is in the same unramified twist
classes as $\Pi$ and it is spherical away from these
pairs and the coefficient places,
\item at every place above $\ell$ it is an irreducible
principal series of unitary characters with pairwise
distinct unit restrictions.
\end{enumerate}
\end{theorem}
\begin{proof}
Use the definite group of
Proposition~\ref{prop:definite-pair} and a compact type
$\sigma_x$ as in \eqref{eq:tw-type} at each $x\in D_0$
for $\Pi_x$.

At the chosen places above $\ell$ take
the levels $J$ of Lemma~\ref{lem:chg-local} and its
characters, taking first projection. Take hyperspecial
level elsewhere. We compare two spaces at this same
level. For the first use the original infinity type and
trivial character at all $J$, for the second use the
desired type and the product of the characters $\eta$.

Use the integral function model of
Lemma~\ref{lem:tw-free}. For each infinity type choose
a lattice stable under the full compact at the coefficient
places. We may make all $J$ so small that they act trivially
on the reductions of both lattices, by continuity.
Also take them torsion-free. Indeed for
$j>e(D/\Q_\ell)/(\ell-1)$ and a matrix $X$ of minimum
entry valuation $j$, binomial expansion gives minimum
valuation $j+e(D/\Q_\ell)$ for $(1+X)^\ell-1$. The
term $\ell X$ is uniquely of smallest valuation,
including when $\ell=2$. Taking a power prime to
$\ell$ leaves $j$ unchanged. This works since the
minimum valuation of the lattice
\eqref{eq:chg-subgroup} tends to infinity.

Enlarge the finite coefficient field to contain the
two models, the types, the finitely many character
values and the eigenvalues in both spaces. One can
choose common lattices in all the dual types at $D_0$.
The two infinity lattices continue to have trivial
reduced $J$-actions after extending coefficients,
and the extra inverse character in the second
coefficient reduces to one by its $\ell$-power order.
All double coset stabilizers are trivial, being finite
and projecting injectively at any one of the torsion-free
levels.

Consequently after reduction both spaces are
direct sums of positive numbers of copies of the same
module $M$, consisting of functions with the residual
dual type coefficients and trivial coefficients at all
other places. This is an assertion for the good Hecke
operators as well. To see it choose a basis in each
reduced infinity lattice. Evaluation on double cosets
is unrestricted, and each good right translation sum
uses only the common residual compact action in
changing representatives. The operators therefore
act on every coordinate by the action on $M$.

The original cuspidal representation occurs on the first side by
Proposition~\ref{prop:definite-pair}, since its
spherical vectors are fixed by the smaller levels.
Its good eigensystem reduces to a simultaneous
eigenvector in the first reduction by scaling a nonzero
eigenvector to be primitive. One coordinate in $M$ is
nonzero. Thus the same residual eigensystem occurs in
the second reduction.

In characteristic zero the good operators in the
second space have a simultaneous eigenbasis by
Lemma~\ref{lem:def-free} and its proof. If no system
reduced to the one just obtained, choose for each of
the finitely many systems a first operator with a
different reduction and subtract its eigenvalue on
that system. The product of the resulting integral
operators vanishes on the space, hence on the lattice.
But it acts on our residual eigenvector by a nonzero
scalar. This contradiction gives a characteristic-zero
constituent.

Its transfer by
Proposition~\ref{prop:definite-pair} gives the asserted
$\Pi'$. The good operator normalization is
\eqref{eq:sat}, as in \eqref{eq:chg-first}.
The compact types at $D_0$ give exactly the required
classes. At the coefficient places use
Lemma~\ref{lem:chg-local} and conjugate self-duality
for the opposite members of the pairs. Finally unitarity of
the cuspidal representation makes the inducing multiset invariant
under $\chi\mapsto\overline\chi^{-1}$. This involution preserves
the restriction to units, hence fixes each character by distinctness.
Thus all inducing characters are unitary.
\end{proof}

\begin{corollary}\label{cor:chg}
Suppose $n$ is an odd prime and two of the places of
$D_0$ lie over distinct rational primes split in $B$.
Suppose one is a marking with
$r>(4n)^{n-1}$ and $\ell\nmid r$. Take centered
symmetric steps at infinity on both sides. Then the
normalized residual representations are isomorphic,
including at small $\ell$. One can take a tower of
prime cyclic CM steps splitting $D_0$ completely so
that the two lifted cuspidal representations are spherical above $\ell$
and still have the same normalized residual action.

The tower may be taken disjoint from any prescribed
finite Galois extension over $F$.
\end{corollary}
\begin{proof}
Use the construction in the proof of Lemma~\ref{lem:one-anchor}
for each of $\Pi,\Pi'$ with $\theta=1$. The ranks are odd,
the integral half-angles are distinct and centered, and the
retained split supercuspidal place gives the required discrete
series component. For clarity the three
choices in Theorem~\ref{th:marked-irr} serve there to
retain good markings as the coefficient prime varies.
Here the first one, with the second place retained,
already gives the marked comparison. Explicitly lift
at the first place to its unramified degree-$n$
extension keeping the second place split.

The lift stays
cuspidal. Theorem~\ref{th:first-lines} gives the finite
inertia orbit there with the original multiplicity,
and this is the original inertia group. The same
short relations and Theorem~\ref{th:global-power}
therefore divide the multiplicity. A single separated
inertia element and a cycling Frobenius recover the
matrices by \eqref{eq:order-coeff}. This argument uses
only the finite-place hypotheses at the selected
places and allows the new level at $\ell$.

The traces on the two residual representations agree by
\eqref{eq:chg-first} and density of absolute degree-one
Frobenius classes in every finite quotient. At the fixed
marking use the same ordering of the inertia roots and
the same Frobenius on both sides. Their differences
remain units since $\ell\nmid r$. Thus
\eqref{eq:order-coeff} gives equality in the corresponding
bases, also when $\ell\mid n$. This proves the residual
assertion using just the first operator.

Kill the unit characters at all coefficient places as
in Lemma~\ref{lem:chg-local}. Use
Lemma~\ref{rank:prescribe} for their prime steps with
trivial prescriptions at $D_0$ and the specified
disjointness. Both base changes are cuspidal. The normalized
attachments restrict by the good-root power rule and
the preserved marked irreducibility. Restricting the
congruence proves the assertion.
\end{proof}

This changes the weights of a single cuspidal representation. Even after
the final base change the two crystalline Hodge types
in general differ. The argument therefore cannot by
itself be applied to transport the weak tensor by
Theorem~\ref{th:kw-move}.

\section{Connecting the finite Hecke systems}
\label{sec:cong}

\sectionopening{In this section, we connect the finite Hecke
eigensystems by congruences. Theorem~\ref{th:cong-connected} allows us
to compare two forms with the same prescribed weights.}

We now prove a connectedness statement of the kind used
by \textit{constantterm} \cite{CT}. Its essential idea is the
integrality of a projection orthogonal at every infinite
embedding. We work on the definite unitary group already
used, so at the marked places the fibers of the space of
forms can have dimension larger than one. We use a further
split level to make the first Hecke operator transport
one whole fiber along each edge. Strong approximation
then determines the endomorphisms on that fiber. The
result allows a fixed nonzero highest weight and needs
no automorphism steps between systems.

\subsection{Level and determinant}

\sectionopening{In this subsection, we fix the level and determine the
restrictions imposed by the determinant on the integral Hecke algebra
used in Theorem~\ref{th:cong-connected}.}

Fix $F=F^+B$ as in Section~\ref{sec:finite-wt}, and an
odd prime rank $n$. Use $U$ for the standard definite
unitary group and write $U^1$ for its special unitary
subgroup, $T$ for the norm-one torus, $\Gamma=U(F^+)$
and $D_f=U(\A_{F^+,f})$. Fix an infinite type $V$
with centered symmetric steps as above, allowing step
one. Choose two distinct rational primes $a,b$ split
completely in $F$. At a fixed pair over $a$ denote by
$v$ the chosen place in $F$. We will use the first
spherical operator there.

At all pairs above $b$ choose the small compact subgroups
$J$ and characters of Lemma~\ref{lem:chg-local}, for
coefficient prime $b$. At all other places use the
standard maximal compact subgroups. Denote the resulting
level by $K$ and write $\eta$ for the product of the
chosen characters, extended by one elsewhere.
We first specify how small the subgroups should be.
The choices can be made before selecting any marked
pairs or compact types.

\begin{lemma}\label{lem:cong-level}
The subgroups at $b$ can be taken so that all stabilizers
$\Gamma\cap gKg^{-1}$ are trivial and the following
holds. For either of the two spherical double cosets at
$v$ with diagonal $(\varpi_v,1,\ldots,1)$ and its
inverse, and for every representative $g$, the endpoints
$\Gamma g hK$ indexed by its right cosets $hK$ are
distinct in
\[
                     \mathcal X=\Gamma\backslash D_f/K .
\]
\end{lemma}
\begin{proof}
All stabilizers are trivial if the compact subgroups
at $b$ are torsion-free, as arranged in the proof of
Theorem~\ref{th:chg}.

For the other assertion suppose
two representatives $h_1,h_2$ of right cosets in one
of the indicated double cosets, trivial elsewhere,
give the same endpoint from the representative $g$.
Then for some $\gamma\in\Gamma$ and $k\in K$,
\[
                    g^{-1}\gamma g=h_1 k h_2^{-1}.
\]
In the standard representation over $F$ the coefficients
of the characteristic polynomial of $\gamma$ are
integral away from $v,v^c$. At these two places its
$j$-th elementary coefficient has valuation at least
$-j$.

Indeed in the first coordinate one of the two
factors involving $h_i$ is integral and the other has
entries of valuation at least $-1$. In the other
coordinate take the inverse transpose. At every
infinite embedding the absolute value of that
coefficient is at most $\binom nj$, since $\gamma$
is unitary. Thus each coefficient belongs to a fixed
finite set, by discreteness of the corresponding
fractional ideal in the archimedean space.

At a chosen
place above $b$ the polynomial is congruent to
$(Z-1)^n$ to arbitrarily high precision as we deepen
the level. Consequently we can force equality for every
such $\gamma$ by one choice of depth. It is then
unipotent and unitary at infinity, so $\gamma=1$.
The right cosets coincide, as claimed.
\end{proof}

Take the levels deep enough also for Theorem~\ref{th:chg}
with the same coefficient $V$ on both sides. Consider
the group
\[
          C=T(F^+)\backslash T(\A_{F^+,f})/\det K.
\]
The determinant surjects on the torus, both rationally
and adelically, by the section $u\mapsto
\operatorname{diag}(u,1,\ldots,1)$. Its image on
$K$ is open by this same section at the finitely many
small levels. Thus $C$ is a finite abelian group, being
an image of the finite set $\mathcal X$.

Each character
$\chi$ of $C$ defines a finite-order Hecke character
\[
                 \chi_F(z)=\chi(z_f/z_f^c)
                     \qquad(z\in\A_F^\times).
\]
It is trivial on $F^\times$ and the map $\chi\mapsto
\chi_F$ is injective. Indeed the map on local points
$z\mapsto z/z^c$ is onto. At split places take $(u,1)$.
In a quadratic field one can take $1+u$ for $u\ne-1$
and a nonzero trace-zero element for $u=-1$. At
unramified nonsplit places divide by the appropriate
power of a base uniformizer to obtain a unit, which
proves surjectivity for the restricted products.

Choose three groups of marked pairs as in
Section~\ref{sec:kw-replace}, away from $a,b$.
At one selected marking $x$ take the order
$r>(4n)^{n-1}$ and assume that every $\chi_F$ is
trivial locally. This is a finite splitting
condition. By \cite[Ch.~V, Prop.~5.2 and Thms.~5.3, 5.5,
pp.~178--179]{CFT} it suffices to impose splitting in
the corresponding class fields. The group $C$ and all
these fields were fixed before the markings, whose
maximal compact subgroups have not been changed.
Thus this condition can be included in the field $Y_0$
of Proposition~\ref{prop:kw-split} when placing the
new markings.

At the markings fix the compact types $\sigma_x$ of
\eqref{eq:tw-type}. We use $x$ also as an index over
one representative of each of the marked pairs.
Let $H$ be the space of forms with these types, infinity
type $V$, character $\eta$ at the auxiliary levels and
invariants under the remaining factors of $K$. We
describe it in the complex coordinates of
Lemma~\ref{lem:def-free}. Put
\[
     W=V^\vee,\qquad
     \Sigma=\eta^{-1}\otimes\bigotimes_x\sigma_x^\vee,\qquad
     D_1=W\otimes\Sigma.
\]
The last expression denotes the coefficient space.

The functions satisfy
\begin{equation}\label{eq:cong-functions}
     f(\gamma g k)=\big(W(\gamma_\infty)\otimes
                              \Sigma(k)^{-1}\big) f(g).
\end{equation}
By Lemma~\ref{lem:cong-level} evaluation at representatives
$g_i$ of $\mathcal X$ identifies $H$ with a direct sum of
copies of $D_1$. We use the Hermitian structure making
them orthogonal, using in each copy the same tensor
product of invariant positive definite forms for the
compact factors. We work with the first spherical
operators at all absolute degree-one places outside
the marking primes, $b$ and the rational ramification
of $F$, in particular the two opposite operators at
$v$ and $v^c$. We call these the good operators.
Their simultaneous systems correspond to the cuspidal representations in
this space by Proposition~\ref{prop:definite-pair}.
Their first eigenvalues are \eqref{eq:chg-first} in
the respective coefficient fields.

\begin{lemma}\label{lem:cong-block}
Let $e$ be the identity on a sum of whole simultaneous
good eigenspaces in $H$ and zero on the remaining
simultaneous good eigenspaces. Suppose that at every finite
coefficient place of a common number field of definition
containing the eigenvalues, $e$ preserves some full
lattice which is a direct sum of lattices in the
evaluation fibers. Then $e$ acts in each fiber by
zero or the identity. It is constant on the fibers
with the same determinant class in $C$.
\end{lemma}

\begin{proof}
We first explain the field and the adjoints.
The rational finite matrices in \eqref{eq:cong-functions}
at infinity are evaluated in an algebraic representation
of the product of general linear groups over the complex
embeddings. They therefore have matrices over a number
field after choosing algebraic models. The finite compact
representations factor through finite groups and also
have such models. The matrix entries of all the operators
are sums of these products.

At each complex embedding of
the number field the compact factors admit invariant
positive forms. For the infinite factor, conjugation
of the coefficients merely changes the ordering and
choices of embeddings of $F$ in the algebraic construction.
Exchanging the two embeddings of a complex pair replaces
the standard matrix variable by its inverse transpose.
Thus the new action on rational points again comes
from the compact real group.

The good operators commute. In each of these realizations
their adjoints correspond to inverse double cosets, also
among the good operators. This follows either by right
translation on the adelic quotient or directly from
\eqref{eq:cong-functions}. Each individual right coset
from $g_i$ to $g_j$ contributes a unitary matrix and
has a reverse right coset contributing its inverse.
Indeed if $g_i h=\gamma g_j k$, then
$g_j k h^{-1}=\gamma^{-1}g_i$, and replacing
$k h^{-1}$ by a representative of its right coset
inserts the inverse compact transport.

The expression
for $\gamma,k$ is unique by trivial stabilizers, so
this pairs the terms bijectively. Thus the operators
are normal. They have finitely many systems with
algebraic coordinates in a fixed finite extension since
their finite-dimensional algebra is generated by
finitely many operators. Include those coordinates in
the number field. By interpolation $e$ belongs to this
algebra over that field and remains an orthogonal
projection under every complex embedding.

Write $e_{ij}$ for its blocks. Every eigenvalue
$\alpha$ of $e_{ii}$ is integral at every finite
place by the lattice hypothesis. Every conjugate lies
in $[0,1]$ by orthogonal compression. If
$\alpha(1-\alpha)\ne0$, its absolute norm to $\Q$
is a positive integer of absolute value less than one.
Thus $e_{ii}$ is itself an orthogonal projection.
The identity $e^*e=e$ gives
\[
                \sum_{j\ne i} e_{ji}^*e_{ji}
                              =e_{ii}-e_{ii}^2=0.
\]
Every off-diagonal block vanishes.

Use now the two operators at $v$. For any edge between
$i$ and $j$ the corresponding block of the operator
is a single invertible transport by
Lemma~\ref{lem:cong-level}. Since $e$ commutes with that
operator, $e_{ii}$ and $e_{jj}$ are conjugate by that
transport. Hence $e_{ii}$ commutes with every transport
along a loop at $i$. The loops include the actions
\begin{equation}\label{eq:cong-loop}
  W(\gamma_\infty)\otimes\Sigma(k^v)^{-1},\qquad
  \gamma\in\Gamma,\quad
  k^v=\big((g_i^v)^{-1}\gamma^v g_i^v\big)^{-1}\in K^v ,
\end{equation}
where a superscript $v$ omits the finite factor at the
pair of $v$.

To see this, take
$h_v=(g_i)_v^{-1}\gamma_v(g_i)_v$ and $h$ trivial
elsewhere. Then $g_i h=\gamma g_i k$ with $k_v=1$
and $k^v$ as indicated. The local group is generated
by the maximal compact and the two displayed
minuscule translations, by elementary divisors.
Factor $h_v$ accordingly. Move each intervening
compact factor into the next double coset, writing
the new factor as a chosen right coset representative
times a compact element. Applying
\eqref{eq:cong-functions} successively gives the claimed
transport since the compact action at $v$ is trivial
and the other compact factors commute with every step
at $v$.

Apply strong approximation to $U^1$ away from the
single finite place below $v$, including the real
places among the approximation targets
\cite[Thm.~2.3, p.~281]{Rap}. This is a connected
absolutely almost simple simply connected group, being
a form of $\mathrm{SL}_n$, and it is split noncompact
at that place. Thus the $\gamma\in U^1(F^+)$ occurring
in \eqref{eq:cong-loop} realize a dense set of the
product of the special unitary groups at infinity and
the conjugated level in $U^1$ at the other finite
places.

Indeed membership in that finite level is an
open condition in the adeles away from $v$. In
particular $e_{ii}$ commutes with the action on $W$
of the product of special unitary groups and separately
with every marked $\mathrm{SL}_n(\OO_{F_x})$ on the
corresponding dual type. The factors at $b$ have
dimension one.

The infinite factor is irreducible on these groups
since the compact unitary group is the product of
its center with its special unitary subgroup. We check
the finite factors too. Suppose $\sigma_x$ is reducible
on the special linear subgroup. The endomorphisms
commuting with that subgroup have dimension greater
than one by complete reducibility for the finite image.
Conjugation on them factors through the compact
determinant group and has only the scalars as invariants.
An eigenvector with nontrivial character then gives
\[
                     \sigma_x\simeq
              \sigma_x\otimes(\nu\circ\det)
\]
for a nontrivial unit character $\nu$.

Extend $\nu$
trivially on a uniformizer. By \eqref{eq:tw-type}
the marked supercuspidal twisted by $\nu$ is an
unramified twist of itself. After unramified lifting
of degree $n$ the pullback of $\nu$ permutes by
multiplication the $n$ different unit characters of
prime order $r>n$. Its order therefore divides $r$,
and if nontrivial every orbit would have $r$ elements.
The pullback must be trivial. Norm on units in
an unramified extension is onto, by unramified local
reciprocity \eqref{eq:artnorm}. This contradicts $\nu\ne1$.
Each dual type is therefore irreducible on its
special linear subgroup as well. By Schur's lemma
for the separate factors $e_{ii}$ is scalar.

Finally suppose that $g_i$ and $g_j$ have the same
determinant class. By the determinant section on
rational points and the definition of $\det K$, we
can replace $g_j$ within its double coset so that
$\det g_j=\det g_i$. Apply the same approximation
theorem to the finite coordinates of $g_jg_i^{-1}$
away from $v$, with no conditions at infinity.
There is a $\delta\in U^1(F^+)$ with
$\delta^v g_i^v\in g_j^v K^v$. Thus right translation
at $v$ alone takes $g_i$ to the class of $g_j$.
The factorization into the two kinds of edges shows
that the scalars agree.
\end{proof}

\subsection{Twists and integral projections}

\sectionopening{In this subsection, we use character twists and
integral projections to compare the Hecke eigensystems in the summands
of Lemma~\ref{lem:cong-block}.}

\begin{lemma}\label{lem:cong-support}
A nonzero simultaneous eigenvector for the good
operators has nonzero restriction to every determinant
class.
\end{lemma}
\begin{proof}
For $\chi\in\widehat C$ put
$f_\chi(g)=\chi(\det g) f(g)$. This defines another
vector in $H$. If $f$ has eigenvalues $\lambda_w$,
its twist has eigenvalues
$\chi_F(\varpi_w)\lambda_w$. Indeed the determinant
in the chosen split coordinate is a uniformizer
modulo units, and in the other coordinate its inverse.
For the inverse coset this gives the other member of
the pair, with the required normalization by
\eqref{eq:sat} and conjugate self-duality.

Suppose that a twist leaves the eigenvalues unchanged.
Take the cuspidal representation giving these eigenvalues by
Proposition~\ref{prop:definite-pair}. Use a fresh
completely split coefficient prime $\ell$ away from
the level, the markings and their orders. Apply the construction
of Lemma~\ref{lem:one-anchor} with $\theta=1$ and remove the
multiplicity as in Corollary~\ref{cor:chg}. The resulting
normalized attachment $r$ is irreducible even on the decomposition
group at the selected marking $x$. We choose that
marking for the calculation of the separated inertia
and the cycling Frobenius. By the good traces, density
and characteristic-zero semisimplicity,
\[
                        r\simeq r\otimes\chi_{F,\ell},
\]
where the finite Galois character has geometric
Frobenius values $\iota^{-1}\chi_F(\varpi_w)$.

Since this character is trivial at $x$, the
intertwiner is scalar. Hence $\chi_{F,\ell}=1$, so
$\chi_F=1$ by reciprocity and $\chi=1$ by injectivity.
It follows that the vectors $f_\chi$ belong to
pairwise distinct eigenspaces. Their linear combination
\[
                  |C|^{-1}\sum_{\chi\in\widehat C}
                          \chi(c_0)^{-1} f_\chi
\]
is nonzero for every $c_0\in C$ and is exactly the
restriction extended by zero.
\end{proof}

\begin{theorem}\label{th:cong-connected}
Take as vertices the simultaneous systems of good
eigenvalues occurring in $H$, over a common number
field $M$ as in Lemma~\ref{lem:cong-block}. Join two
distinct vertices by an edge when for some finite
place $\lambda\mid\ell$ of $M$ the eigenvalues agree
modulo $\lambda$ at every good operator away from
$\ell$. Then any two vertices are joined by a path.
\end{theorem}
\begin{proof}
Fix $\lambda$ and, if necessary, extend $M_\lambda$
finitely. In each evaluation fiber change coordinates
by $W_\ell((g_i)_\ell)^{-1}$ on the infinite factor,
using the algebraic realization attached to the
chosen embedding at $\lambda$.

In these coordinates
use the tensor product of compact stable lattices
in $W_\ell$ and in the finite factors. The sum over
the fibers is preserved by the good operators away
from $\ell$, as in Lemma~\ref{lem:def-free}. Indeed, write
$g_i h=\gamma g_j k$ with $h_\ell=1$. In
\eqref{eq:cong-functions} the change of coordinates gives
\[
 W_\ell((g_i)_\ell)^{-1}W_\ell(\gamma_\ell)W_\ell((g_j)_\ell)
   =W_\ell(k_\ell)^{-1}.
\]
This and $\Sigma(k)^{-1}$ preserve the two lattices, even when
$\ell$ is a
marking prime or $b$. Pull back the resulting lattice
to the original coordinates.

In particular all the
eigenvalues used in defining the edge at $\lambda$
are integral there. We may enlarge $M$ once so that
the algebraic models at the embeddings require no
further extensions. Alternatively for a block over
$M_\lambda$ preserving a lattice over an extension,
intersect it with the original vector space to obtain
a full stable lattice. Equality of the reductions of
elements of $M$ is unaffected by extending $\lambda$.

Suppose the vertices partition into two nonempty parts
with no edge across them. Let $e$ project onto the
first part along the second. For any $\lambda$ and
any pair of opposite vertices there is a good operator
away from $\ell$ with eigenvalues differing by a unit.
In the polynomial algebra over the valuation ring in
these operators, the kernels of the two evaluations
are therefore comaximal. The intersections of the
kernels within the two parts are again comaximal,
since the two parts are finite.

The Chinese remainder
theorem produces a polynomial which is one on the
first part and zero on the second. Its action is $e$.
Thus $e$ preserves the indicated direct sum lattice
at every finite place. Lemma~\ref{lem:cong-block}
shows that it is one or zero on each determinant
class. An eigenvector of the first part now forces
it to be one everywhere by Lemma~\ref{lem:cong-support}.
This contradicts the existence of the second part.
\end{proof}

\subsection{The auxiliary choices for each congruence}

\sectionopening{In this subsection, we choose the auxiliary local data
separately for each consecutive pair in the sequence of congruences of
Theorem~\ref{th:cong-connected}.}

We spell out the consequences for the two families. Use
the notation of Theorem~\ref{th:kw-replace} and assume
the same centered steps in each rank, with
$d'_\phi\ge p d_\phi$. Take two members of rank $p$
and a fixed partner of rank $p'$. In choosing the
tower to $J$ in that theorem we can adjoin
$\sqrt{-1}$ at the end, if necessary. This is a
quadratic CM step. The extension of the maximal real
field to the CM field is still unramified at finite
places, since it is a base change of the original
quadratic extension.

The old local conditions killed
by the tower remain killed. In that proof choose
$a,b$ for $J$ after fixing the tower and include them
in $S$. Fix the depths for rank $p$ and its weight
and include the class fields for $C$ over $J$ in
$Y_0$. We can fix any lower bounds on the nine
marking primes and orders before their selection.

\begin{proposition}\label{prop:cong-edges}
After this replacement one can connect the two
questions of weak tensor existence by a finite sequence
of pairs over $J$ with the fixed second member.
For each consecutive pair of questions there are a
prime $\ell$, a choice of $\iota$ and a common tower
of prime cyclic CM steps to a field $K$ such that the
following assertions hold.
\begin{enumerate}
\item For each question separately existence is
equivalent to existence for its lift to $K$.

The fields at the top contain $\sqrt{-1}$ and all
places above $\ell$ are split over the maximal real
field.
\item The four lifted cuspidal representations are spherical off two
groups of simultaneous marked pairs with unchanged
completions. The two rational primes of these groups
split completely in $K$. The types are the same up
to unramified twist for each rank throughout these
two questions. Their primes and orders avoid $\ell$.

\item The normalized tensor representations over $K$
have isomorphic reductions and their common residual
image on $G_{K(\mu_\ell)}$ satisfies \eqref{eq:adequate}.
\end{enumerate}
No inequality between $\ell$ and the weights or the
ranks is asserted.
\end{proposition}
\begin{proof}
Apply Theorem~\ref{th:chg} at $b$ to the first
member of each of the two questions with the same
weight on both sides. We use the levels and characters
already fixed, and identical compact types for the two
applications. The altered members give vertices of the
same space $H$.

Connect them by
Theorem~\ref{th:cong-connected}, keeping the two initial
congruences at the ends. Use one cuspidal representation giving each
intermediate system. If two different members give
the same system we can include an additional step
between them with any coefficient prime, since the
eigenvalues then agree exactly. All vertices have the
given marked types and are spherical elsewhere except
possibly above $b$. At $b$ the vertices arising from $H$
have the unitary principal series of Theorem~\ref{th:chg}
by its local argument. The two original endpoints and the
fixed partner of rank $p'$ are spherical there. We impose
no unitarity condition on their individual inducing characters.

For the two end congruences keep the embedding used in
Theorem~\ref{th:chg} at $b$. For each interior step take
$\iota$ inducing the selected finite place of the eigenvalue
field, with its given complex realization.
At most one group of markings has $\ell$
among its three primes. Retain two groups avoiding
$\ell$. The normalized residual representations of
the two first members agree by the proof of
Corollary~\ref{cor:chg}. The relevant comparison is at
a retained marking, keeping another one split, and the
good traces agree away from a finite set.

This argument
does not require splitting of $\ell$. Tensor with the
unchanged second representation and use the same
cyclotomic shift. Apply Theorem~\ref{th:all-image}(2)
over $J$ to either pair. Its hypotheses outside $S$
are satisfied since $b\in S$. In that theorem an
arbitrary extra split level inside $S$ is allowed.
In particular no Iwahori invariants are required at
$b$. This proves the residual claims over $J$.

Now prescribe complete splitting above both retained
rational primes at every step. Above $b$ kill the unit
characters of the members from $H$ in the given step by
the finite abelian extensions of Lemma~\ref{lem:chg-local}.
Their unitary lines become unramified. Spherical endpoints
and the fixed partner stay spherical even in a ramified
step. Indeed the norm pullbacks of their unramified lines
still have exponents in $(-1/2,1/2)$ and are pairwise
unlinked, as in Section~\ref{sec:grp8}. At the discarded marking use
the prescriptions of Theorem~\ref{th:kw-replace}
to make both ranks spherical. This works also when
$\ell$ equals the discarded prime or one of its unit
orders, since sphericity there was proved using a
fresh coefficient.

All these prescriptions concern
split places. If there are places above $\ell$ inert
over the real subfield, prescribe the unramified
quadratic character there in an additional quadratic
step, with trivial prescriptions at the split places
above $\ell$. Base change of the unramified quadratic
local algebra to that same quadratic field splits it.
Splitting persists afterwards.

Let $E/J$ be the finite Galois extension cut out jointly by
the residual representations and the mod $\ell$ cyclotomic
character. At each current field $J_i$ use
Lemma~\ref{rank:prescribe} with $X=J_iE$. Then
$J_{i+1}\cap J_iE=J_i$. Induction from $J_0=J$ gives
\[
 \Gal(KE/K)\simeq\Gal(E/J),\qquad
 \Gal(KE/K(\mu_\ell))\simeq\Gal(E/J(\mu_\ell)).
\]
Indeed the first isomorphism is restriction and preserves
the cyclotomic character, so it identifies its kernels.
This preserves the joint residual image on the required subgroup.
By the good
power rule and the two retained markings the new
attachments are the restrictions, with irreducibility
even on reduction by the same two local matrices as
before. Thus the residual claims persist. Finally
Theorem~\ref{th:one-descent} at a retained marking
gives the two asserted equivalences.
\end{proof}

The equivalence between the two questions \emph{across}
one such step still requires a lifting argument. In
particular Proposition~\ref{prop:cong-edges} gives no
reason that the coefficient prime falls in the range of
Theorem~\ref{th:kw-move}.

\section{Lifting on a common crystalline component}
\label{sec:anyprime}

\sectionopening{In this section, we compare two lifts on the same
crystalline component. Theorem~\ref{th:any-lift} gives the automorphy
assertion used in Section~\ref{sec:aux-cyclic}.}

We give the version of the patching argument needed
after Proposition~\ref{prop:cong-edges}. At the
coefficient places it uses equality of components.
We do not impose any additional Iwahori conditions.
This distinction allows us to use fixed modules under
finite stabilizers even at small primes. We follow the
Taylor--Wiles method of Sections~\ref{sec:tw-local}--\ref{sec:tw-fl},
in the approach of \textit{constantterm} \cite{CT} to minimal
lifting. Here we take a quotient of the auxiliary
unit group small enough to kill stabilizer images.
We separate the geometric hypotheses
on the spaces of cusp forms from the patching argument.

\subsection{Polarization and the prime two}

\sectionopening{In this subsection, we describe the polarized
deformation problem at all coefficient primes, including $2$. The
calculation in Lemma~\ref{lem:any-generators} gives the required
number of generators.}

Use the field, residual representation and finite sets
of Section~\ref{sec:tw-presentation}, with $n$ any odd
integer at least three, $\ell$ any prime and all places
of $\Sigma$ split in $F/F^+$. As there, $\Sigma$ is
nonempty and contains all places above $\ell$ and all
places below the residual ramification. Assume
\eqref{eq:adequate} on $G_{F(\mu_\ell)}$. If $\ell=2$
assume $\sqrt{-1}\in F$. We use the trace polarization
\eqref{eq:tw-tracepol} and quotient by strict equivalence,
without fixing a determinant.

Indeed, the pairing
\eqref{eq:order-pol} implies for any such lift that
$\chi=\det\rho\,\epsilon_\ell^{n(n-1)/2}$ satisfies
$\chi^c=\chi^{-1}$. In particular its composite with
the group transfer from $G_{F^+}$ to $G_F^{\rm ab}$
is trivial. With representatives $1,c$ the transfer
of $h\in G_F$ is represented by $hh^c$ and that of
$ch$ by $(ch)^2=h^ch$, both killed by $\chi$.
This uses no division by two in the coefficient ring.

\begin{lemma}\label{lem:any-generators}
The presentation \eqref{eq:tw-surj} is available for
every $\ell$ under these hypotheses. For any $m\ge1$
and $b_0\ge0$ we can require
\[
                q_v\equiv1\pmod{\ell^{m+b_0}}
                              \quad(v\in\mathcal Q_m)
\]
and still take each auxiliary cyclic group of order
$\ell^m$ in that presentation.
\end{lemma}
\begin{proof}
Write $j=m+b_0$. At odd primes apply
Proposition~\ref{prop:tw-select} with $j$ and use the
quotient of order $\ell^m$ in
Lemma~\ref{lem:tw-local-ring}. Its additive character
on inertia is still nonzero, and the orthogonality
condition \eqref{eq:tw-orth} is the same. Thus
Corollary~\ref{cor:tw-dual} bounds the dual dimension
by $h^0(M')$ with $E_j$ in place of $E_m$, and the
proof of Theorem~\ref{th:tw-gen} applies.

We give the changes at two. Compare the selection
argument of Thorne \cite[Prop.~2.21, pp.~14--15]{ThoTwo},
also over $F^+(\sqrt{-1})$, with different
conventions for the choice of bases. The matrix construction
of Proposition~\ref{prop:order-pol} uses the trace
pairing on all matrices and the equalities $a^2=a^n=1$
for the symmetry scalar. Thus it also gives symmetry on
Artin rings with residue characteristic two. A pairing
can still be normalized by a chosen entry and the slice
in Lemma~\ref{lem:tw-functors} still removes global
conjugation modulo scalars.

In particular one does not
take a square root to normalize the pairing. With a
chosen basis, forgetting the choice of pairing still removes
one tangent variable. The auxiliary ring and its tangent
space are unchanged. In the proof of
Lemma~\ref{lem:tw-local-ring} the sign in the
interchanged cup product is now trivial, and the
nonzero commutator in the unipotent group still gives
the required nonvanishing. No division by the
multiplicity of a root is involved.

Retain the notation $M,M'$ of Theorem~\ref{th:tw-gen}.
At real places take the full local $H^1$ on the
$M$ side and the zero subspace on the $M'$ side.
Use the subspace $D$ of the original dual group
whose classes restrict to zero at all real places.
On $D$ the kernel of restriction to
$G_{F(\mu_{2^j})}\cap\ker\bar\rho$ is exactly
$D\cap E_j$, by the cocycle calculation of
Proposition~\ref{prop:tw-select}. The same calculation
works since the scalar character is now trivial and
both cohomological vanishings for $H$ are assumed.

The full space $E_j$ can have dimension two. However
a scalar character in $D$ vanishes on complex
conjugation. Indeed trace splits the scalar inclusion
on the real decomposition group since $n$ is odd and
the action is transpose up to conjugation. Thus
restriction to zero in cohomology already forces the
scalar value on the involution to be zero.

Here $F=F^+(\sqrt{-1})$. For $j=1$ the quotient
$A_j$ of Section~\ref{sec:tw-select} is generated by
complex conjugation. For $j\ge2$ it embeds via the
cyclotomic character into $(\Z/2^j)^\times$ and that
conjugation maps to $-1$. Modulo $-1$ this is a
subgroup of the cyclic group of units $1\bmod4$,
generated in the ambient group by $5$. Indeed
$v_2(5^{2^i}-1)=2+i$ by repeated squaring.
Consequently $\dim(D\cap E_j)\le1=h^0(M')$.
The detection by a spectral projector and Chebotarev
in Proposition~\ref{prop:tw-select} applies on $D$,
with extra places added if needed. The annihilator
\eqref{eq:tw-orth} then gives $s'\le h^0(M')$ by the
same descent through the inertia kernels as before.

For the dimension calculation put the real places in
$P,L,\mathcal K^i$ of Theorem~\ref{th:tw-gen}, with the
local conditions just specified. At each real place
the involution on matrices becomes transpose under the
linear identification $X\mapsto U^{-1}X$ of that
proof. The norm is then $Y\mapsto Y+Y^t$. Its image
consists of the symmetric matrices with zero diagonal,
and its kernel is the space of symmetric matrices. The
cyclic cohomology calculation gives
\[
              h^0_v(M)=n(n+1)/2,\qquad
              h^1_v(M)=h^2_v(M)=n.
\]
In the Euler characteristic one uses ordinary
$h^0_v$, whereas in the duality sequence at infinity
one uses Tate cohomology, the same as ordinary
cohomology in positive degree.

More explicitly by
\cite[I, Thm.~2.13, p.~35, Thm.~4.10, pp.~56--57,
Thm.~5.1 and Remark~5.2, pp.~67--68]{MilADT}, for
the same finite modules and the set $T$ enlarged by
the real places,
\begin{align*}
 s-s'&=h^1(M)-\dim\mathcal K^1(M')-\dim P+\dim L,\\
 h^2(M)-\dim\mathcal K^1(M')
     &=\sum_{v\in T\cup\{\infty\}}h^2_v(M)-h^0(M'),\\
 h^1(M)&=h^0(M)+h^2(M)+d n^2-\sum_{v\mid\infty} h^0_v(M).
\end{align*}
In the middle sum $\{\infty\}$ denotes all real
places. They cancel in $-\dim P+\dim L$ and their
net contribution is
$\sum_{v\mid\infty}(h^2_v-h^0_v)=-d\binom n2$.
The finite local degrees above $2$ still sum to $d$.
With $t=|\mathcal Q|$ the two dimension counts are therefore
\begin{align*}
 s-s'&=h^0(M)-h^0(M')-\sum_{v\in\Sigma}h^0_v(M)+t-d\binom n2,\\
 s-h^0(M)+\sum_{v\in\Sigma}h^0_v(M)-1
     &=g+s'-h^0(M')\le g .
\end{align*}
In the second line the chosen local bases leave no strict
global stabilizer. Forgetting the pairing subtracts one
dimension even at two, since scaling the pairing by a
first-order unit is free. This proves \eqref{eq:tw-gen}
and \eqref{eq:tw-surj}.
We make no use here of the relation estimate in
Proposition~\ref{prop:tw-rel}.
\end{proof}

\begin{lemma}\label{lem:any-stabilizer}
Take $b_0$ sufficiently large that
$\varphi(\ell^{b_0+1})>n[F:\Q]$, with $\varphi$
Euler's function, and use the auxiliary places of
Lemma~\ref{lem:any-generators}. For the single system
of marked forms of Lemma~\ref{lem:tw-free} the conclusions
on freeness and invariants hold without any condition
on the orders of the stabilizers.
\end{lemma}
\begin{proof}
Every stabilizer at the larger level with the $J_v$
is a finite subgroup of $\GL_n(F)$. No element can
have order divisible by $\ell^{b_0+1}$. Otherwise
take a power of exact order $\ell^{b_0+1}$.

In characteristic zero this matrix is diagonalizable
and at least one eigenvalue has that order. Its
degree over $\Q$ would be at most $n[F:\Q]$,
contrary to the degree of the cyclotomic polynomial.
The cyclic residue unit group at an auxiliary place
has order divisible by $\ell^{m+b_0}$. Its quotient
of order $\ell^m$ therefore kills the entire subgroup
of order dividing $\ell^{b_0}$. The image of every
stabilizer under the product of the auxiliary block
determinants in $\Delta_m$ is trivial, since this is
also true of the part of order prime to $\ell$.

Thus the action on the smaller double coset set is
free. On each orbit take the fixed lattice at a
representative and transport it to the other points.
That lattice is a finite free module over the valuation
ring since it is a submodule of such a module, and it
spans the characteristic-zero invariants by clearing
denominators. This gives a sum of free group-ring
modules and the asserted invariants by the function
law. We have not used compatibility of stabilizer
invariants with reduction.
\end{proof}

\subsection{Support at the characteristic-zero point}

\sectionopening{In this subsection, we study the support of the
deformation module at a characteristic-zero point. We use
Proposition~\ref{prop:any-support} to deduce Theorem~\ref{th:any-lift}.}

Use the notation of Section~\ref{sec:tw-patch} with
Lemma~\ref{lem:any-generators}. At one place above
each element of $\Sigma$ away from $\ell$ use a
marked condition of Lemma~\ref{lem:tw-markring}.
Take a prescribed orbit of $n$ tame inertia
characters of order prime to $\ell$, with distinct
reductions, cyclically
permuted by Frobenius as there. At each chosen
$w\mid\ell$ use the full crystalline quotient for lifts with a chosen basis
of a fixed regular Hodge type at each embedding.

Write $I$ for
the sum of these local ideals and $A_*=A/I$.
The degrees $[F_w:\Q_\ell]$ can be arbitrary.
As usual take a sufficiently large finite coefficient
field $E$, with ring of integers $\mathcal O$,
containing all the embeddings of the local fields and
all the indicated eigenvalues for the base space.

For the crystalline assertion use the quotient for lifts with a chosen basis
with $*=\mathrm{cris}$ of \cite[\S1.4, pp.~25--26]{BLGGT}.
Here one imposes $N=0$ in the semistable problem with
trivial inertial type and takes reduced $\ell$-torsion-free
closure. This is a local construction, independent of the
global attachment theorem in that paper.
It is reduced and $\ell$-torsion free, with points of the
specified type at each embedding, compatible with extension of the
coefficient field. In particular we use the formal smoothness
of the \emph{whole} framed generic fiber, including at $\ell=2$,
by \cite[\S1.1, Cor.~2.7.7, Thm.~3.3.8, pp.~4, 23, 30]{KisDef}.
The scalar endomorphism hypothesis applies only to the unframed
assertion there. Trivial inertial type and zero monodromy
give crystallinity by unramified descent. We use the covariant
weight convention of \cite[\S\S1.1.1--1.1.3, pp.~4--5]{KisICM}.
In particular the inverse Hodge cocharacter induces the
filtration. To apply the contravariant convention of
\cite[\S2.6, p.~20]{KisDef} to $V$ with filtration degrees
$h_{\tau,i}$, use $V^\vee(c)$ with $c$ chosen so that
$0\le h_{\tau,i}+c\le h$ for some $h$. Indeed
\[
 \operatorname{Hom}_{E[G_{F_w}]}(V^\vee(c),B_{\rm dR}\otimes_{\Q_\ell}E)
      \simeq D_{\rm dR}(V(-c))
\]
where $E$ is the coefficient field.
The filtration degrees on the right are $h_{\tau,i}+c$,
since $\Q_\ell(1)$ has weight $-1$. Inverse transpose
and this fixed twist identify the framed lifting problems
for the correspondingly transformed residual representations.
They preserve crystallinity, dimensions and formal smoothness.
The dimension and the description
of points over finite local coefficient algebras are given
by \cite[Thm.~1.2.2, p.~7]{KisICM} with trivial inertial
type.

The problem with a chosen basis imposes no restriction on
residual endomorphisms, and we do not fix the determinant.
Here $F_w/\Q_\ell$ is finite, the residual
representation is continuous, and each list has $n$
distinct integers. The positive weight dimension on
endomorphisms is $\binom n2$ at each embedding. Thus at
an $E$-valued point the completed local ring after
inverting $\ell$ is a power series ring over $E$ with
\begin{equation}\label{eq:any-dimension}
                   n^2+[F_w:\Q_\ell]\binom n2
\end{equation}
variables. The sign convention for the Hodge type is
\eqref{eq:tw-ht}, with $\Q_\ell(1)$ of weight $-1$.
There is no Fontaine--Laffaille bound in the cited
local ring assertions.

Suppose two points of the unrestricted global problem
over $\mathcal O$ are given by lifts $\rho_1,\rho_2$.
Assume both satisfy the local conditions and at each
selected place above $\ell$ lie on a common geometric
irreducible component of the generic fiber of the
crystalline lifting ring with a chosen basis. The component condition is
independent of changing lifting bases compatibly with
the residual identification. For strict changes this
can be seen directly.

Join the identity to $U$ by
$1+z(U-1)$ in the ring of restricted power series
$\mathcal O\langle z\rangle$, consisting of series with
coefficients tending to zero. The inverse exists by
the geometric series. In the chosen bases the
conjugated matrices give a map to this ring, since
their differences from the fixed residual lifts have
coefficients divisible by a uniformizer. Each local
equation vanishes at every integral specialization
$z=\ell^j$, hence vanishes identically by the first
nonzero term as $j$ tends to infinity.

This gives an
irreducible family through both points, also over
algebraic coefficients by passage through finite
extensions. Smoothness gives a unique component at
each point. For a simultaneous change of residual basis
use conjugation of the whole lifting problem.
One may also use \cite[\S1.4, p.~26, Remark~(1)]{BLGGT}.
In particular it suffices to test in global lifting
bases before passage to the slice.

\begin{proposition}\label{prop:any-support}
Suppose there is one system of modules as in items
$1,3,4$ of Theorem~\ref{th:tw-patch}, with the
auxiliary sets just specified and local ideal $I$.
No irreducibility of $A_*$ is assumed.
If the point of $\rho_1$ occurs in $H_0[1/\ell]$
then so does the point of $\rho_2$, allowing scalar
extension to contain the points.
\end{proposition}
\begin{proof}
Use coefficients containing both lifts and take the
patching over this field.

The only specializations
of $A_*$ that we will need have coordinates in
$\mathcal O$. Indeed if necessary we enlarge the
field before choosing the modules. In the abstract
statement assume the modules over that coefficient
ring. A common geometric component gives a common
component over $E$ by taking the closure of its image.

Use the limit construction in the proof of
Theorem~\ref{th:tw-patch} through the construction of
the free module $M_*$ over
$S_\infty=\mathcal O[[Z_1,\ldots,Z_f,Y_1,\ldots,Y_t]]$.
It has a compatible $A_*$-action and a surjection
$\beta:A_*\to R_0^{(*)}$ to the unframed quotient at
the base with the given local conditions. With
$\mathfrak a=(Z_1,\ldots,Z_f,Y_1,\ldots,Y_t)$ we have
$M_*/\mathfrak a M_*=H_0$ through $\beta$.
Here the hypotheses concerning the two spectra and
comparison of reduced modules in that theorem were
only used after the limit. On the local lifting algebra with a chosen basis
the map $\beta$ evaluates the actual local restrictions
in the universal slice with identity basis matrices. Indeed
every finite-level map in the limit has precisely
that composite with $R_{\rm loc}$.

We claim that at any integral point $x$ of
$\operatorname{Spec}A_*[1/\ell]$ in the support, the
support contains every irreducible component through
$x$. By an integral point we mean an $E$-point
arising by inverting $\ell$ in a local map to
$\mathcal O$. The completed local ring at $x$ is
\begin{equation}\label{eq:any-reg}
                     E[[u_1,\ldots,u_r]],\qquad
         r=n^2|\Sigma|+d\binom n2+g=f+t .
\end{equation}
Indeed present each local factor by power series over
$\mathcal O$, use disjoint variables and append the
$g$ unrestricted variables. Translate each variable by
its value at $x$ before inversion.

Modulo every power
of the translated variables, inversion and localization
give the truncated polynomial ring over $E$ with the
translated equations imposed. Thus the completed local
ring is obtained from the individual completed local
rings by using disjoint parameters over $E$. Now apply
\eqref{eq:any-dimension} and Lemma~\ref{lem:tw-markring}.
This also proves uniqueness of the component through
$x$, since the local ring injects into its completion
by \cite[Lemma~10.97.3]{StFaith}.

The images of the $r$ variables of $S_\infty$ under
the scalar map, each minus its value at $x$, form a
regular sequence on $(M_*)_x$. Indeed the values
belong to the maximal ideal of $\mathcal O$.
Translation preserves the power series ring, so
freeness gives all the successive injections before
localization. They persist upon localization and
the successive quotients remain nonzero by Nakayama.
This gives dimension at least $r$ for the localized
support.

To see the last inequality directly, a
nonzerodivisor on a finite nonzero module avoids each
minimal prime of its support, since there the localized
module is nonzero of finite length. Thus every chain
in the support after dividing by this element can be
extended downwards by at least one prime in the old
support. Apply this successively.

The local ring has
dimension at most $r$ by \eqref{eq:any-reg} and faithful
flatness, or by its $r$ generators of the maximal ideal
and \cite[\S10.60]{StDim}. In a local domain of
dimension at most $r$ a proper closed subset has
dimension strictly less than $r$. The whole local
spectrum is therefore in the support. This proves the
claim by taking the closure of its generic point.

Apply this at the point $x_1$ above $\rho_1$ given by
$\beta$, which lies in the support by augmentation.
To reach the corresponding point $x_2$ replace one
local coordinate at a time by its value there, then
replace the unrestricted variables. At each step
the old point and the new point belong to a common
irreducible closed subset. Indeed specialize all the
other local factors and variables to their current
integral values, which defines a surjection onto the
remaining factor.

For a marking or a free variable
that factor is a power series domain. For a crystalline
place use the common component after inversion.
The image of this subset is contained in the unique
component through the old point, hence in the support.
This proves inductively that $x_2$ is in the support.
It kills $\mathfrak a$, so $(M_*/\mathfrak a M_*)_{x_2}$
is nonzero by Nakayama. This proves the assertion
about $H_0$.
\end{proof}

\subsection{Application to marked spaces}

\sectionopening{In this subsection, we apply Proposition~\ref{prop:any-support}
to the spaces of forms with prescribed local components and obtain the
lifting theorem used in Theorem~\ref{th:aux-transfer}.}

Fix $F=F^+B$ as in Section~\ref{sec:finite-wt}, the
prime $\ell$ and the splitting assumptions of this
section. Take a regular infinity list $2h_{\phi,i}$
as in \eqref{eq:tw-ht}, with the $h_{\phi,i}$ integral,
strictly decreasing and symmetric about zero. At a
finite set of split pairs away from $\ell$ fix
supercuspidal classes up to unramified twist. Assume
there are at least two such pairs over different
places of $F^+$. Choose compact types as in
\eqref{eq:tw-type}. Use maximal compact level at every
other place at the base and the auxiliary levels
of Lemma~\ref{lem:any-generators} at the varying
places. Take $\Sigma$ to consist of the marked places
downstairs and the places above $\ell$.

We specify the hypotheses on cuspidal representations of general linear groups
occurring in these spaces by
Proposition~\ref{prop:definite-pair}, including at all
the auxiliary levels.
\begin{enumerate}
\item Each $\Pi$ has a continuous rank-$n$ Galois representation
$r_\Pi$ unramified at every spherical place $v\nmid\ell$, with
\[
 \iota\det(1-Xr_\Pi(\Phi_v))
   =\prod_{\alpha\in s_v(\Pi)}(1-q_v^{(n-1)/2}\alpha X).
\]
\item At each marking inertia acts by the prescribed
$n$ tame characters of order prime to $\ell$, with
pairwise distinct reductions and with Frobenius
cycling the lines.

The orbit is the same throughout.
\item At every chosen $w\mid\ell$ these representations
are crystalline of the types \eqref{eq:tw-ht} for
every embedding inducing $w$.
\end{enumerate}
We verify these hypotheses for a further rank below.
The auxiliary local comparison required for these
spaces follows from item~1 and
Corollary~\ref{cor:first-tame}, since these are
conjugate self-dual algebraic cuspidal representations with a supercuspidal
component.

\begin{theorem}\label{th:any-lift}
Under these three hypotheses let $\rho_1$ be attached to
a cuspidal representation at the base, with adequate residual image on
$G_{F(\mu_\ell)}$ in the sense of \eqref{eq:adequate}.
Let $\rho_2$ be a continuous lift of its reduction,
satisfying \eqref{eq:tw-tracepol}, unramified away
from the places above $\Sigma$ and satisfying the
marked and crystalline conditions of items~2 and~3.
Assume the common geometric component condition of
Proposition~\ref{prop:any-support} at the chosen
places above $\ell$. Then $\rho_2$ is attached to a
cuspidal representation in this same base space.
\end{theorem}

\begin{proof}
Choose a common finite coefficient field containing
the two integral realizations and the data of
Corollary~\ref{cor:tw-fixed}, including all residual
roots of the finite residual image. For a continuous
lift over $\overline{\Q}_\ell$ the finite field of
definition follows by the Baire argument in
Theorem~\ref{th:marked-irr}. The same coefficient
choice suffices at all levels by the proof of that
corollary. At one marking choose a single inertia
element with distinct eigenvalues modulo $\ell$.

Such an element exists for our tame orbits, since the
characters factor through a common cyclic quotient
of order prime to $\ell$. Use the same
Frobenius lift to order the lines at every level.
Then \eqref{eq:order-coeff} works for this rank and
these systems. The normalized trace polarization
follows on good places from conjugate self-duality
and extends by density. It holds on the whole order
since the order injects into the product of its
characteristic-zero coordinates.

We check that the single system in
Proposition~\ref{prop:any-support} is available.
For each auxiliary set take the projected space
$H_1$ of Theorem~\ref{th:tw-order} for the residual
system determined by $\rho_1$. The proof there uses
only the three stated hypotheses, the comparison at
auxiliary places, and freeness from
Lemma~\ref{lem:tw-free}. For the latter use
Lemma~\ref{lem:any-stabilizer}. The projector proof
of Lemma~\ref{lem:tw-project} works also at two.
The auxiliary characters reduce to one and the trace
to the spherical line after projection is a unit by that
lemma, including the case where the chosen root is
repeated.

In the spherical base lattice a nonzero eigenvector giving
$\rho_1$ can be scaled to be integral and primitive. Its reduction
is nonzero at the corresponding residual maximal ideal. Omitting
the auxiliary places pulls this ideal back as in
Corollary~\ref{cor:tw-fixed}. By the norm isomorphism of
Corollary~\ref{cor:tw-level}, the coinvariants of each projected
module identify with this same localized base lattice. Thus
the free modules over $\mathcal O[\Delta_m]$ have a common
positive rank, also at $\ell=2$. This uses no prior occurrence
of $\rho_2$ in the base space. The diamond action
agrees with the character in
Lemma~\ref{lem:tw-local-ring} by item~2 of
Theorem~\ref{th:tw-order}. The integral polarized
matrices therefore give the $R_m$-action with this
group-ring map.

The local ideals at the markings are those of
Lemma~\ref{lem:tw-markring}. For the coefficient
places take the full crystalline quotients just
described. They are invariant under changes of lifting
basis. Indeed for a universal strict change of basis
over the power series extension of the local quotient
the equations vanish on all integral points in finite
extensions. Such points are dense in the generic
spectrum by \cite[Lemma~2.6, p.~193]{Tay08}, and
the ring is reduced and flat over $\mathcal O$.

Equivalently one can expand first in the additional
matrix variables and use the vanishing of every
coefficient, by evaluating on arbitrarily small
matrices. The local equations therefore hold on
the modules with formal changes of basis as in the proof of
Proposition~\ref{prop:tw-modules}, by testing on
each characteristic-zero coordinate. The group norm
and the inverse of the base projector identify
coinvariants with the localized base lattice $H_0$.
This respects the full $R_0$-action by the last
paragraph of that proof.

The first point occurs on $H_0[1/\ell]$. Apply
Proposition~\ref{prop:any-support}. The action there
factors through the good Hecke algebra, whose
characteristic-zero action is diagonalizable, and the
second point thus gives the full system of a cuspidal representation.
The integral matrices specialize to its attachment
by \eqref{eq:order-coeff}, proving the result.
\end{proof}

\paperpart{Cyclic induction and weak products}\label{part:crystalline}

\section{An auxiliary cyclic induction}
\label{sec:aux-cyclic}

\sectionopening{In this section, we use a further cyclic induction to
compare two congruent systems in higher rank. Theorem~\ref{th:aux-transfer}
returns the weak product to its original rank.}

We now work at a step of
Proposition~\ref{prop:cong-edges}. We use the same
induced representation on both sides. Its purpose is
to separate the Hodge weights while making the Newton
polygon strictly higher at every interior rank. We
first prove the Galois comparisons for the larger rank
independently of any assertion about components.

\subsection{Choices before and after the coefficient prime}

\sectionopening{In this subsection, we specify the local data chosen
before the coefficient prime and those that may depend on it. The
distinction is used in Proposition~\ref{prop:aux-geo}.}

Fix $p,p',N=pp'$ as before. Choose four distinct
odd primes different from $p,p'$, and denote their
maximum by $e_0$. Make these choices \emph{before}
the three new markings of Theorem~\ref{th:kw-replace}.
In addition to all the previous bounds require each
new triple $(q,r,r')$ to satisfy
\begin{equation}\label{eq:aux-sizes}
       q>4Ne_0,\qquad r>(4Ne_0)^{p-1},\qquad
                           r'>(4Ne_0)^{p'-1}.
\end{equation}
These requirements are compatible with the order of
choice in Proposition~\ref{prop:kw-split}.

Take the resulting field $K$ at the top for a
consecutive pair of questions. We retain both groups
of marked places of Proposition~\ref{prop:cong-edges},
one group over each of two completely split primes.
We may suppose $K=K^+B$ with $B$ imaginary quadratic
split at $\ell$ as well as at the two primes.
Indeed adjoin a new such $B$ as in the proof of
Corollary~\ref{cor:coefficient-transfer}, taking its
defining square class of odd valuation at an extra
odd rational prime unramified in the normal closure
of the joint residual and cyclotomic fields over
$\Q$.

This ensures disjointness over $K$ by ramification.
The completions at the retained primes and above
$\ell$ are unchanged, all residual assertions persist,
and Theorem~\ref{th:one-descent} applies. In particular
when $\ell=2$ we retain $\sqrt{-1}$ in $K$, even
though the imaginary quadratic field used for the
comparison splits at $2$.

Now choose one of the four primes, denoted
$e=2a+1$, different from $\ell$ and from
$\operatorname{ord}_\ell(q)$ for the two retained
primes $q$. There are at most three exclusions. Put
\[
            m=Ne,\qquad
            L_q=1+q+\cdots+q^{e-1}.
\]
At each marking we have
\begin{equation}\label{eq:aux-coprime}
          (L_q,\ell rr')=1,\qquad
          \operatorname{ord}_{L_q}(q)=e .
\end{equation}
Indeed if a prime $s$ divides $L_q$ then either
$q\equiv1\bmod s$ and $s=e$, or $q$ has order $e$
modulo $s$. The original orders are $p,p'$ and the
primes $r,r'$ themselves are larger than $e$. Also
$L_q>q-1$ and $L_q$ divides $q^e-1$.

At a marking $x$, let $D=K_x=\Q_q$ and let $D_j$
be its unramified extension of degree $j$. Use the
prescribed unit characters of orders $r,r'$ over
$D_p,D_{p'}$ and take in addition a unit character of
order $L_q$ over $D_e$ obtained from the residue field.
The last character is trivial on the units of $D$,
since the subgroup of order $q-1$ in the residue
multiplicative group is its kernel. Pull the three
orbits up by norm to $D_m$.

We call their product
list the marked list of rank $m$. It consists of
$m$ distinct unit characters in a single orbit. In
fact each unit norm is onto, the three orders are
coprime, the orbit lengths are $p,p',e$, and these
lengths are pairwise coprime. We use the same language
for the original one- and two-factor lists in ranks
$p,p'$ and $N$.

\begin{lemma}\label{lem:aux-mark}
In each of these four ranks $n$, the marked list
determines a unique supercuspidal class up to unramified
twist whose lift to $D_n$ has that unit list.
For rank $m$ the $m$ values on a generator of the
tame inertia quotient have distinct reductions and
satisfy \eqref{eq:short-weight-relations} with $n=m$.
\end{lemma}
\begin{proof}
The local assertion for the first three ranks is
Lemma~\ref{lem:marked-choice} and
Lemma~\ref{lem:product-marking}, with uniqueness by
the proof of the latter. Fix an order of the prime
steps in defining each lift.

For rank $m$ realize $D_m$
by the compositum of three cyclic extensions of
$K$ of degrees $p,p',e$ inert at the chosen split
pair, by Lemma~\ref{rank:prescribe}. Choose a global
finite-order character with one specified product
on units there by Lemma~\ref{lem:char}. Induce down
in three steps by Lemma~\ref{lem:adjoint}. At the
top the lift is the full conjugate list by the
good-place formula and multiplicity one. The list
of unit characters is a single orbit without repeats.

The lift of each bottom support entry is a nonempty
invariant submultiset by equivariance at every step,
as in Lemma~\ref{lem:product-marking}. Thus the bottom
support is a singleton. For any other candidate the
unit list at the top determines the entire character
list up to common unramified twist, since it is
transitive and the base uniformizer is fixed. Such
a twist lifts from below by extraction of an $m$-th
root.

Choose one matching character at the top and
a predecessor on each side through the last step.
By Lemma~\ref{lem:B} these two singleton predecessors
differ by an unramified twist, as the defining
character is unramified. Absorb the twist by a
further root extraction from the bottom and repeat
with these matching entries. This reaches the two
original singletons even if the intermediate
supports had several entries.

For a different order of the steps lift the
same global induced model up the reordered tower.
The top lists agree by the power rule at good
places, since the residue degrees multiply to
the same total residue degree, and then by
strong multiplicity one. Thus the model gives
the same marked list in every order. The preceding
singleton comparison applied in the chosen order
identifies every candidate up to unramified twist,
without invoking transitivity of arbitrary local
lifts through different towers.

The eigenvalues are of the form
\[
 z_{ijk}=\zeta^{q^i}(\zeta')^{q^j}\xi^{q^k},
   \quad 0\le i<p,\quad 0\le j<p',\quad 0\le k<e ,
\]
with $\zeta,\zeta',\xi$ primitive of orders $r,r',L_q$.
They stay distinct by \eqref{eq:aux-coprime}. If two
monomials of the same degree at most $2m$ agree, the
three contributions agree separately. The exponent
arrays have the same marginal sums for $i$ and for
$j$ by Lemma~\ref{lem:no-short} with $N=m$. For $k$
let $b_k$ be the difference of the marginal sums.

Then
\[
          \sum_k b_k=0,\qquad |b_k|\le2m,\qquad
          \sum_k b_k q^k=t L_q
\]
for some integer $t$. This $t$ is a weighted average of
the $b_k$, hence $|b_k-t|\le4m<q$. Reduce
$\sum_k(b_k-t)q^k=0$ successively modulo $q$,
dividing by $q$ after each zero digit. Every $b_k=t$,
so $t=0$. Thus the third marginal sums agree as well.
The weights $i+pj+Nk$ are all different, have minimum
zero and give equal weighted sums for the two arrays.
\end{proof}

\subsection{The larger rank and ramified coefficient fields}

\sectionopening{In this subsection, we check the geometric conditions
in the induced rank, allowing ramification in the coefficient field.
The result applies to Proposition~\ref{prop:aux-known}.}

\begin{proposition}\label{prop:aux-geo}
For $n=p,p',N,m$ and the classes just specified,
all three hypotheses of Theorem~\ref{th:any-lift} hold
for every centered symmetric regular infinity list
there. This holds also after any CM tower of prime
cyclic steps in which both marked rational primes
split completely, using all copies of the markings.
\end{proposition}

\begin{proof}
The fields remain composita with $B$, the maximal
real subfields have even degree over $\Q$, and the
CM extensions are unramified at finite places by
base change. In each rank every constituent comes
from Proposition~\ref{prop:definite-pair}, with two
protected supercuspidal components. Apply
Lemma~\ref{lem:first-global} with one of these places as $y$
and the other as $v$. Their rational primes split in $B$ and
avoid $\ell$. This gives $R$ with multiplicity $a$ satisfying
\eqref{eq:first-good}. Take its global semisimplification
before applying the power identities. This preserves dimension
and traces on every group element, in particular on all the
specified lifts of Frobenius. Corollary~\ref{cor:arbitrary-first}
gives the asserted unramified identity with each root repeated
$a$ times. We now remove the multiplicity. At a
given marking first split the two pairs in a quadratic
step by Lemma~\ref{rank:prescribe}.

Keep one copy
of each pair split in all following steps and at
another copy of the given marking take the unramified
local tower of total degree $n$. At every stage
cuspidality persists and the infinite lists are
copied. At the top the support at the selected copy
consists of the marked unit list extended to
characters, which have distinct restrictions to units.

The restriction of $R$ still satisfies \eqref{eq:first-good}
with multiplicity $a$. Indeed, outside the finitely many ramified
primes, an absolute degree-one place lies over a degree-one place
with the same completion. The local lift there preserves the
spherical roots. Apply Theorem~\ref{th:first-lines} at the
selected copy. No two lines differ by a norm power, so we get
the prescribed finite inertia action with each
character repeated precisely the original multiplicity.
The local inertia group has not changed. This works
at each marking, including with arbitrary extra
split levels away from it.

Every characteristic polynomial is a power of that
same multiplicity by closedness and density as in
Theorem~\ref{th:marked-irr}. At one marking a tame
generator separates the lines and Frobenius cycles
them. In ranks $p,p'$ use Lemma~\ref{lem:no-short},
in rank $N$ the two marginal sums in the proof of
Lemma~\ref{lem:product-galois}, and in rank $m$
Lemma~\ref{lem:aux-mark}. Thus
Theorem~\ref{th:global-power} gives a direct sum of
copies of one irreducible rank-$n$ representation
$r_\Pi$. Comparing the characteristic polynomials with constant
term one removes the common $a$-th power at every spherical
place away from $\ell$. This proves the first two hypotheses.

At every auxiliary level the varying places are away from
$\ell$ and the markings. We may choose the auxiliary neat level,
projector and cohomological multiplicity separately for each
constituent. For the third hypothesis use the proof of
Theorem~\ref{th:ht-marked} separately for every
$\phi:K\hookrightarrow\overline{\Q}_\ell$ inducing
a chosen $w\mid\ell$. The following checks explain the
extension in the rank and the local field.
\begin{enumerate}
\item Keep $\iota$ fixed, change the distinguished
place in the Shimura datum to $\iota\phi$, and
use its restriction on $B$. The dominant weight
$h_{\tau,i}-\rho_i$ in each matrix factor is still
self-dual of sum zero, with similitude weight zero.
Thus the coefficient calculation, the unramified
finite-order correction at $w$, and the fiber power
argument of Section~\ref{sec:ht-marked} apply.

For
\eqref{eq:ht-good} use the division just proved.
Even if the cohomological multiplicity and the
correction change, the irreducible representation is
the same by comparing the good traces after multiplying
by the other multiplicity on each side.
\item The smooth proper model used in
Lemma~\ref{lem:ht-crys} requires splitting of $\ell$
in $B$, a split algebra at the places over $\ell$
and maximal level at $w$ and on the similitude
units. The other factors over $\ell$ can have
sufficiently deep principal levels.

These are exactly
the choices in \cite[\S\S2--3, pp.~9--11, 14--16,
especially p.~15]{TY}. We use their integral model at the
prime $\ell$. At each place over the chosen prime of $B$ take
a maximal order, and at the conjugate places take the images
under the involution. Intersecting their product with the
rational algebra gives a stable $\Z_{(\ell)}$-order with these
completions by weak approximation. In this moduli problem
we require the two actions of $\OO_{K^+}$ on the
distinguished rank-$n$ summand of $\operatorname{Lie} A$
to coincide, one from the endomorphisms and one
from the structural map through $\OO_{K_w}$.
After the matrix idempotent this is the compatibility
condition on the one-dimensional Lie algebra at $w$.
Retaining this condition is important at ramified
places. Compare the deformation argument of
\cite[Lemma~5.1, pp.~64--66]{HT99}, retaining the equality of
Lie actions in \cite[p.~15]{TY} throughout.

The local field in that model is $K_w$, with
no absolute unramifiedness condition.
The division places are away from $\ell$. Thus the
rational comparison \cite[Thm.~14.6(i)]{BMS} in the
lemma applies even when $\ell=2$ and $K_w$ is
ramified. Degree concentration follows as before at
a good prime away from $\ell$, with central weight
zero.

\item For a fixed embedding the summand used in
\cite[\S6.2, pp.~54--56]{LLZ} is the multiplication
projection. Namely, over a common finite extension
$k_0$ of the embedded reflex completion and the
coefficient field $E$, their map
$E\otimes_{\Q_\ell} k_0\to k_0$ sends $u\otimes b$
to $ub$. The chosen inclusion of the completion
$K_w$ in $k_0$ is $\phi$. Thus under
$K_w\otimes_{\Q_\ell}E\simeq\prod_{\tau:K_w\to E}E$,
with $E$ enlarged to contain all images, the
restriction of that map is $b\otimes u\mapsto
\phi(b)u$. It gives exactly the $\phi$-component.

The filtered base change of
\cite[Prop.~6.3.8, p.~80]{BrCon} preserves this
calculation on extension to $k_0$.
The packet and coherent calculations of
Lemmas~\ref{lem:ht-packet} and~\ref{lem:ht-coherent}
use only odd rank, regularity of $\lambda+\rho$ and
the specified central and duality conditions. Thus
each of the $n$ terms again occurs with the full
multiplicity in \eqref{eq:ht-bgg} and has weight
$h_{\phi,i}+(n-1)/2$ for its corresponding index.
\end{enumerate}
This proves the third assertion for all embeddings. The
same argument works over the stated towers, using
the ground field at that stage in place of $K$.
\end{proof}
\proofstep{A second proof of the crystalline assertion for the tensor application}
If we use the established local correspondence, the third assertion
also follows from \cite[\S2.1, pp.~32--34, Thm.~2.1.1(2)--(4)]{BLGGT}.
We give the comparison to specify the normalization at every
auxiliary level. Let $\delta=\delta_{K/K^+}$ be the quadratic
idele class character. The pair $(\Pi,\delta)$ is polarized in
the convention of that theorem, since
\[
 \Pi^c\simeq\Pi^\vee,\qquad \delta\circ N_{K/K^+}=1,\qquad
 \delta_v(-1)=-1=(-1)^n \quad(v\mid\infty).
\]
Write $\rho_i=(n+1)/2-i$. The weight
$a_{\iota\phi,i}=h_{\phi,i}-\rho_i$ is integral and dominant by
strict decrease of the integral $h_{\phi,i}$. It is self-dual
by symmetry, so the infinitesimal character is that of the dual
algebraic representation required there. In particular $\Pi$ is
regular algebraic and cuspidal. At spherical $v\nmid\ell$ the twist
$|\det|_v^{(1-n)/2}$ in part~(2) gives exactly the roots
$q_v^{(n-1)/2}\alpha$. Thus the semisimple representation there
is $r_\Pi$ by Chebotarev and character comparison. At each
$w\mid\ell$ in question $\Pi_w$ is spherical, so part~(4)
gives crystallinity. For every $\phi$ inducing $w$, part~(3) gives
\[
 a_{\iota\phi,i}+n-i=h_{\phi,i}+(n-1)/2,
\]
as in \eqref{eq:tw-ht}. This alternative uses a global
compatibility theorem of class (c) only for the tensor application.
\subsection{Inducing fields and characters}

\sectionopening{In this subsection, we construct the inducing
characters and determine the residual image of the induced
representations by Lemma~\ref{lem:aux-image}.}

The following construction is also useful for starting
the congruence chain. We give it for a general odd prime
$c_1$.

\begin{lemma}\label{lem:aux-char}
Let $K$ be CM, unramified over $K^+$ at finite places.
Fix a finite Galois extension $X/K$ and a finite set of
split pairs, including at least one marked pair.
There is a CM extension $T/K$ cyclic of degree $c_1$,
disjoint from $X$, unramified and inert at every
place of these pairs and unramified at every place
inert over $K^+$. For each marked pair select the
unit character at one of its two extensions to $T$.

Require this character to be trivial on the base
units and prescribe the inverse conjugate character
at the opposite place. Give the complex embeddings
of $T$ integers $u_\tau$ such that
\[
            u_{\bar\tau}=-u_\tau,\qquad
            \sum_{\tau\mid\phi}u_\tau=0
                    \quad(\phi:K\hookrightarrow\C).
\]
There is a unitary algebraic Hecke character $\theta$
of $T$ with these unit characters, unramified at all
other finite places, trivial on $\A_{T^+}^\times$,
and with complex characters
$(z/\bar z)^{u_\tau}$ at one representative of each
complex pair.

After specifying $T$ and $\theta$ one can make a
further cyclic CM change of base $K_1/K$ of degree
$c_1$, split at all the specified pairs and disjoint
from any prescribed finite Galois enlargement of
$TX$. Then $TK_1/K_1$ is cyclic of degree $c_1$ and
can be required unramified at every finite place.
The norm pullback of $\theta$ has the same properties
at all copies of the specified pairs and the copied
infinity weights.
\end{lemma}

\begin{proof}
Enlarge $X$ to contain all cyclotomic fields of degree
at most $c_1[K:\Q]$. There are only finitely many
since a bound on Euler's function bounds every prime
power dividing the argument. Use
Lemma~\ref{rank:prescribe} with degree $c_1$ over
$K^+$, prescribing a nontrivial unramified character
at the indicated split places. We get $T$ with
$\mu(T)=\mu(K)$, where $\mu$ denotes roots of unity.
Indeed the field of each root of unity in $T$ lies in
this enlarged $X$.

Define the indicated character on the open group
\[
      J=T_\infty^\times
                 \times\prod_{y\ {\rm finite}}\OO_{T_y}^\times
                             \ \subset\ \A_T^\times .
\]
For $z\in J\cap(T^\times\A_{T^+}^\times)$ the ratio
$z/z^c$ is a diagonal element of $T^\times$ which is a unit at
every finite place. It has absolute value one at each
infinite place, hence is a root of unity. In fact all
its powers lie in a bounded subset of the integral
lattice. This ratio therefore belongs to $K$.

At
each marked pair the character on this element of $J$
is the chosen unit character on that ratio, hence
trivial. At infinity choose one embedding in each
complex pair of $K$ and use all its extensions.
The product on $z$ is one since the exponents above
each such embedding sum to zero. This proves that
the character extends trivially over
$T^\times\A_{T^+}^\times$. The remaining quotient
is finite by finiteness of the ideal class group
\cite[Ch.~IV, Thm.~4.4]{Milne}. Extend across it
one generator at a time by choosing roots on the
unit circle. The result is continuous because $J$
is open. Triviality on real-field ideles implies
$\theta^c=\theta^{-1}$.

At each ramified pair of $T/K$, prescribe for the
next application of Lemma~\ref{rank:prescribe}
exactly the corresponding local cyclic extension,
using the same local defining character. These pairs
are split over $K^+$ and disjoint from the protected
ones. Prescribe triviality at the protected pairs.
The new extension $K_1$ with the stated disjointness
makes $TK_1/K_1$ split at the formerly ramified
places. At all other finite places unramifiedness
persists by base change. The assertions about the
character follow from norm pullback, which does not
change the unit characters at the unchanged
completions. A norm of a real-field idele is again
a real-field idele.
\end{proof}

Let the two pairs at our step be $P_i,Q_i$ for
$i=1,2$, and put
\[
          S_i=r_{P_i}\otimes r_{Q_i}
                   \otimes\epsilon_\ell^{-(p-1)(p'-1)/2}.
\]
Write $\mathcal H_\phi(S_i)$ for the Hodge multiset
at a chosen embedding over $\ell$. By
Proposition~\ref{prop:aux-geo} and the de Rham tensor
rule it is
\begin{equation}\label{eq:aux-weights}
 \left\{\frac{N-1}{2}+d_\phi u+d'_\phi v:
     |u|\le(p-1)/2,\ |v|\le(p'-1)/2,\quad u,v\in\Z\right\}.
\end{equation}
It is common to both sides and regular since
$d'_\phi\ge p d_\phi$. The multisets come from the
infinity lists under $\iota$ and we use the same
notation for the corresponding complex embeddings.
Choose a positive integer $D_0$ greater than every
diameter of these multisets.

Apply Lemma~\ref{lem:aux-char} with $c_1=e$, with
every pair above the two retained rational primes
and every pair above $\ell$ as prescribed inert places
for $T/K$. At the actual markings prescribe the unit
character of order $L_q$ and its conjugate inverse. At every
other pair over the same rational primes require $\theta$
to be unramified. Above
each complex embedding give the $e$ extensions the
integers $D_0 j$, $-a\le j\le a$, once each, with
the opposite choice at the conjugate. Take $X$ to
contain the joint residual field of the two $S_i$
and $\mu_\ell$. Put
\begin{equation}\label{eq:aux-ind}
        W=\operatorname{Ind}_{G_T}^{G_K} r_\ell(\theta),
        \qquad R_i=S_i\otimes W\otimes\epsilon_\ell^{-Na}.
\end{equation}
Use the rank-one construction of
Proposition~\ref{prop:multiple}. In particular the
character on inertia away from $\ell$ is given by
the unit character with geometric reciprocity.
The cyclotomic shift accounts for
\[
                  (N-1)/2+Na=(m-1)/2 .
\]

\begin{lemma}\label{lem:aux-image}
The two $R_i$ have the marked inertia of rank $m$,
satisfy \eqref{eq:tw-tracepol} in that rank, and
have isomorphic absolutely irreducible reductions.
Their common residual image on $G_{K(\mu_\ell)}$
satisfies \eqref{eq:adequate}.
\end{lemma}
\begin{proof}
At a marking the induction restricts to inertia
as the orbit of the prescribed character of order
$L_q$, since the inducing field is locally inert.
The product is exactly the orbit in
Lemma~\ref{lem:aux-mark}. The cyclotomic twist is
unramified there.

In either characteristic the
inertia idempotents separate the $m$ lines and
Frobenius cycles them. The reductions agree by
Proposition~\ref{prop:cong-edges} using the same
induced lattice on the two sides. For polarization,
$W^c\simeq W^\vee$ since the cyclic extension is
CM and $\theta^c=\theta^{-1}$. The $S_i$ have the
multiplier $\epsilon_\ell^{1-N}$ by their good
roots and conjugate self-duality. Twisting as
indicated gives $\epsilon_\ell^{1-m}$.

On $G_{K(\mu_\ell)}$ write $A$ for the image on
$\bar S_1$ and $G$ for the joint image on
$\bar S_1,\bar W$, over $k=\overline{\mathbb F}_\ell$.
Let $D$ be the kernel of $G\to A$. It has order
prime to $\ell$, since the monomial image on $\bar W$
has diagonal kernel of order prime to $\ell$ and
permutation group of order $e$. This kernel $D$
acts irreducibly on $\bar W$.

Indeed some element
cycles its $e$ lines, since $T$ is disjoint from
the residual and cyclotomic fields jointly. Also
the $rr'$-th power of a tame generator at one
marking acts trivially on $\bar S_1$ and belongs
to the cyclotomic kernel. It separates the $e$ lines
by \eqref{eq:aux-coprime}. The span of $D$ on
$\bar W$ thus contains all matrix units by projection
and translation.

For the coefficient modules $k$ and
$\operatorname{End}(\bar S_1\otimes\bar W)/k1$
one can make any cocycle zero on $D$ by subtracting
a coboundary, by averaging. It then descends to
$A$ with values in the $D$-invariants. These
modules are $k$ and $\operatorname{End}(\bar S_1)/k1$
respectively by the matrix span, since taking
$D$-invariants is exact by the same averaging.
Thus both cohomology groups vanish by adequacy for
$A$. For any element of $A$ of order prime to $\ell$,
all its lifts to $G$ have order prime to $\ell$.

Their tensor matrices span that element tensored
with the full second matrix algebra, by varying the
lift through $D$. This proves the spanning assertion
for the joint image. Passing to its tensor image
preserves the spanning assertion and the two
vanishings, since cocycles on the quotient inflate
injectively on cohomology. The residual cyclotomic
twist is trivial on this group.
\end{proof}

Now take the change of base to $K_1$ in
Lemma~\ref{lem:aux-char}, disjoint over $K$ from the
joint compositum of $TX$ with the field cut out
by $\bar W$. Keep the notation $K,T$
for $K_1,TK_1$ and $\theta$ for the norm pullback.
The induction restricts to the new induction, since
the two fields over the old base are disjoint and
restriction of the character is norm pullback by
reciprocity.

All the residual assertions persist.
All four base changes are cuspidal, their Galois
representations restrict by the good traces and
marked irreducibility, and Theorem~\ref{th:one-descent}
again preserves each existence question. We now have
$T/K$ unramified at all finite places. In particular
$W$ and both $R_i$ are unramified outside the markings
and the coefficient places.

\subsection{Induction of the known product}

\sectionopening{In this subsection, we induce an existing weak product
and identify its local components using the characters of
Lemma~\ref{lem:aux-char}.}

Suppose a weak tensor exists for the first pair.
By Lemma~\ref{lem:product-marking} and
Theorem~\ref{th:first-shape} it is a unitary cuspidal representation
$A_1$ spherical off the two groups of markings, in
the marked classes of rank $N$. The argument of the
lemma is local at each marked pair and only requires
one such pair for cuspidality. Conjugate self-duality
follows by the good roots. By the infinity calculation
of Theorem~\ref{th:finite-positive} its half-angles
are $d_\phi u+d'_\phi v$ of \eqref{eq:aux-weights}
with zero radial exponents. Its normalized Galois
representation is $S_1$ by
Proposition~\ref{prop:aux-geo} and the good traces.

\begin{proposition}\label{prop:aux-known}
The automorphic induction
\[
               U_1=\operatorname{AI}_{T/K}
                     ((A_1)_T\otimes\theta)
\]
is a unitary conjugate self-dual cuspidal representation of rank $m$ in
the base space of Theorem~\ref{th:any-lift}. It has
the classes of Lemma~\ref{lem:aux-mark} and its
half-angles are
\[
            d_\phi u+d'_\phi v+D_0 j,
        \qquad -a\le j\le a
\]
for the $u,v$ in \eqref{eq:aux-weights}. Its
normalized Galois representation is $R_1$.
\end{proposition}
\begin{proof}
The cyclic lift $(A_1)_T$ is cuspidal.

Indeed a
self-twist by the defining character would imply
$e\mid N$ on comparing central characters, contrary
to our choice. Apply \cite[Ch.~3, Thms.~4.2 and
5.1, pp.~202, 212--213]{AC}. For induction we use
\cite[Ch.~3, pp.~215--217, Thm.~6.2]{AC}. First
consider the resulting unitary isobaric sum. Its lift back
to $T$ is the sum of the $e$ conjugates of
$(A_1)_T\otimes\theta$ by the good-place calculation
in Lemma~\ref{lem:adjoint} and multiplicity one.

Test this lift at a marking and then at the
unramified extension of total degree $m$. The
local lift of $(A_1)_T$ there has all $N$ product
characters of the first two orbits by norm
pullback, since the unramified steps can be taken in
any order. More explicitly, the lift of a support
singleton through the compositum can be checked
by adjoining to $K$ cyclic extensions of degrees
$p,p'$ inert there by Lemma~\ref{rank:prescribe},
and forming their compositum with $T$.

Taking the
three steps in either order gives identical good
roots over that same field, since
successive lifting raises to the total residue degree.
Hence their top supports agree by strong multiplicity
one. The $e$ twists contribute the last orbit, so
the entire unit list is the marked list of rank $m$.
As in Lemma~\ref{lem:aux-mark}, transitivity makes the
support at the bottom a singleton. The induction is
therefore a cuspidal representation in the required class at every
marking.

Away from the markings the strong lift
of $A_1$ is spherical by Proposition~\ref{prop:sph-lift},
as $T/K$ is unramified. All conjugates after twisting
by $\theta$ are spherical there, and so is their
unitary induction by Iwasawa decomposition.
Apply Proposition~\ref{prop:sph-lift} to $U_1$ to
get sphericity downstairs. The good roots give
conjugate self-duality,
and the strong lift at infinity gives the displayed
lists. They are symmetric and regular by the choice
of $D_0$. This proves membership in the base space
by Proposition~\ref{prop:definite-pair}.

Finally at a good split place of $T/K$ the roots of
$U_1$ are the roots of $A_1$ multiplied by the
respective values of $\theta$ upstairs. At an inert
place $v$ with extension $w$, each root $\alpha$
of $A_1$ gives the $e$ roots of
$X^e-\alpha^e\theta_w(\varpi_w)$. On $W$ the same
calculation gives all the roots of
$X^e-\iota^{-1}\theta_w(\varpi_w)$ by a cyclic
matrix with the indicated return scalar. The shift
in \eqref{eq:aux-ind} therefore gives exactly the
normalized good roots in rank $m$. Both representations
are irreducible by the marking, so comparison of
traces proves the assertion.
\end{proof}

\subsection{Newton and Hodge polygons}

\sectionopening{In this subsection, we compare the Newton and Hodge
polygons of the induced representation in Proposition~\ref{prop:aux-known}
and locate their points of contact.}

For a crystalline representation $V$ of $G_{K_w}$
over a finite coefficient field, let $H_V$ be the
average, over the embeddings of $K_w$, of the polygons
whose slopes are the weights at the given embedding in increasing
order. Let $N_V$ have slopes in increasing order
given by the valuations of the eigenvalues of
$\varphi^{f_w}$ in one unramified factor of the
covariant $D_{\rm cris}(V)$, divided by the absolute
residue degree $f_w$, with $v_\ell(\ell)=1$.
All polygons start at the origin. We record the
normalization of weak admissibility.

In this notation
\begin{equation}\label{eq:aux-wa}
                   H_V\le N_V
            \quad\text{with equal endpoints}.
\end{equation}
Indeed apply \cite[Thm.~9.3.4, p.~147]{BrCon}
after forgetting the coefficient field $E$, enlarged
to contain all the embeddings. For a filtered
Frobenius submodule of rank $k$ with $E$-action
the Hodge number divided by $[E:\Q_\ell]$ is the
average of the sums of its $k$ weights at each embedding.
This follows by the decomposition of
$K_w\otimes_{\Q_\ell} E$ into its factors indexed by the embeddings,
each of dimension $[E:K_w]$ over $K_w$.

The
Newton number divided by $[E:\Q_\ell]$ is the sum
of its normalized slopes. Indeed one can take the
determinant of $\varphi^{f_w}$ over the maximal
unramified subfield and divide the valuation by
$f_w$. There are $f_w$ coefficient factors with
the same eigenvalue multiset, each of coefficient
degree $[E:\Q_\ell]/f_w$ over this subfield.

At each break of the Newton polygon take the first
slope spaces, using generalized eigenspaces in one
factor and transporting them by Frobenius through
the other factors. Their rank-$k$ submodule has
Hodge number at least $[E:\Q_\ell]H_V(k)$, since
at each embedding any subspace has sum of induced weights
at least that of the $k$ smallest. This last fact
follows by injecting its graded pieces into the
ambient graded pieces. Weak admissibility proves the
inequality there and equality at full rank.
Convexity of $H_V$ proves it between the breaks.

\begin{lemma}\label{lem:aux-contact}
Suppose the first pair has a weak tensor. At each $w\mid\ell$ the representations $R_1,R_2$
are crystalline with the same regular weights at each embedding.
They satisfy
\[
              H_{R_i}(k)<N_{R_i}(k)
                     \qquad(0<k<m,\ k\in\Z).
\]
\end{lemma}
\begin{proof}
The first representation is crystalline by
Propositions~\ref{prop:aux-known} and~\ref{prop:aux-geo}.
We obtain crystallinity of $W$ without any further
rank-one comparison. It embeds in
$S_1^\vee\otimes R_1\otimes\epsilon_\ell^{Na}$
using the identity of $S_1$. Thus $W$ and $R_2$
are crystalline by the tensor and subobject properties
in Lemma~\ref{lem:ht-crys}. The assertion is required
at the chosen coefficient places.

For the opposite
members it also follows by polarization.
At each embedding form the Laurent polynomial summing
$X^h$ over the weights $h$ of a representation,
with multiplicity. This polynomial is multiplicative
on tensor products by filtered comparison. The formula
for $R_1$ from Proposition~\ref{prop:aux-geo} and
\eqref{eq:aux-weights} allows cancellation of the
nonzero polynomial for $S_1$, as well as the common
twist. The polynomial for $W$ is
$\sum_{j=-a}^a X^{D_0 j}$ at every embedding. This gives
the asserted equality and regularity for $R_1,R_2$.

All Newton slopes of $W$ are zero. Indeed the
restriction at the unramified degree-$e$ place of
$T$ is a sum of $e$ crystalline characters permuted
transitively by the local Galois group over $K_w$.
The de Rham modules of these characters have the
same sum of weights over all embeddings, since conjugation
permutes the embeddings. Their total sum is zero by
filtered base change, so each character has slope zero
by \eqref{eq:aux-wa}. The slopes are unchanged by
this unramified extension.

The natural base change
of the crystalline module is the crystalline module
upstairs, as is seen by extending the crystalline
comparison isomorphism and taking invariants over the
larger local field. The residue degree and the
Frobenius power have both been multiplied by $e$.
Tensor products add slopes with all multiplicities
by the tensor rule for $D_{\rm cris}$
\cite[Prop.~9.1.11, p.~135]{BrCon}.
The common Tate twist adds the same number to every
Hodge and Newton slope, so we can omit it.

Write $V=S_i$ locally. At one embedding write its
increasing weights as $h_1,\ldots,h_N$. Compare the
$k$ smallest elements of
$\{h_i+D_0 j\}_{i,j}$ with the $k$ smallest in
$e$ copies of the original list. Write $k=eb+c$,
$0\le c<e$. If $c>0$, take all the shifts of the
first $b$ entries and the $c$ lowest shifts of
$h_{b+1}$. Their sum is smaller than the repeated
sum by $D_0 c(e-c)/2$. If $c=0$ then $0<b<N$.
Among all shifts of the first $b$ entries replace
$h_b+aD_0$ by $h_{b+1}-aD_0$. The decrease
$2aD_0-(h_{b+1}-h_b)$ is positive. Averaging over
embeddings gives
\[
 H_{V\otimes W}(k)<eH_V(k/e)
               \le eN_V(k/e)=N_{V\otimes W}(k).
\]
This proves the strict inequalities.
\end{proof}

\subsection{Irreducible components of crystalline lifting rings}

\sectionopening{In this subsection, we formulate the local component
assertion needed for Theorem~\ref{th:aux-transfer}. We prove its
strict case in Sections~\ref{sec:strict-poly}--\ref{sec:grp21}.}

We isolate exactly one direction for empty contact
sets of a result announced by Dieulefait and Freitas.
We call this assertion $(\mathrm C_0)$.
\begin{quote}
Let $D$ be a finite extension of $\Q_\ell$. Two
crystalline representations of $G_D$ with identical
regular weights at each embedding and with
$H(k)<N(k)$ at every interior integral rank for
each representation lie, after restriction to some
finite extension of $D$, on the same geometric
irreducible component of the generic fiber of the
crystalline lifting ring with a chosen basis of the pulled-back
weights, with trivial reductions.
\end{quote}
The assertion is for arbitrary primes and ramification
and allows finite enlargement of the coefficient
field.

This is the sufficiency implication of
\cite[Thm.~1.2, pp.~2--3, proof p.~28]{DF},
in the covariant normalization on their p.~2. No
fixed determinant is required. The cited version is
a recent preprint whose public record describes
AI-assisted work with partial human understanding.
We first give the application conditional on
$(\mathrm C_0)$. Sections~\ref{sec:strict-poly}--\ref{sec:grp21} then
prove this case, including the interpolation of
periods and the argument at the original endpoints.
Its local period and deformation theorems are listed
in Section~\ref{sec:range}.

\begin{lemma}\label{lem:component-basis}
Let two crystalline representations of a finite
extension of $\Q_\ell$ give points of one geometric
irreducible component of the generic fiber of a
crystalline lifting ring with a chosen basis for a fixed regular Hodge
type, with trivial reductions and no fixed determinant.
They remain on a common component upon restriction
to any finite extension with the induced type.
After further finite restriction one may use any
prescribed lattices and bases.

If the prescribed
lattices agree with the original ones, no further
restriction is required for the changes of basis.
\end{lemma}
\begin{proof}
Restriction of lifts with a chosen basis gives a map
of lifting spaces to the lifting space over the larger
local field. It takes the crystalline locus into the
crystalline locus of the pulled-back Hodge type,
since comparison and filtrations extend by scalars.
For the reduced flat quotients this follows on rings
by testing on integral points over finite coefficient
extensions as in Theorem~\ref{th:any-lift}. A common
geometric irreducible component has irreducible image,
so its image lies in a common component.

This reasoning uses the fixed lattices. If different
stable lattices were used to establish the connection,
one may restrict further to transfer it to the fixed
ones, as specified in \cite[p.~2 and \S2.1]{DF}.
We give the elementary argument. For one representation
the two lattices, after homothety, have elementary
divisors $\varpi^{b_i}$ in a basis of the first lattice,
where $\varpi$ is a coefficient uniformizer. Restrict
to an open subgroup on which all matrices in the
first basis are the identity modulo $\varpi^M$, with
$M>2+2\max_{i,j}|b_i-b_j|$. The intermediate integral
changes of basis can be treated together with the
diagonal ones as follows.

For an integral change with trivial residual
representation, use elementary unipotent matrices and
diagonal unit matrices, which generate by Gaussian
elimination. For a unipotent matrix vary its off-diagonal
entry by multiplication by $z$ in the restricted power
series ring $\mathcal O\langle z\rangle$. For a unit
entry vary it through the Laurent series ring
$\mathcal O\langle z,z^{-1}\rangle$ with coefficients
tending to zero at both ends. In either case the
conjugated matrices are the identity modulo $\varpi$.
The ring maps in these coordinates exist by
$\varpi$-adic convergence.

The crystalline equations
vanish identically, since if one were nonzero we could
scale it to have nonzero polynomial or Laurent polynomial
reduction and specialize at a unit over some finite
extension where that reduction is nonzero. This is
impossible by conjugacy. Both rings are domains even
after finite coefficient extensions, by the same
reduction test. These families therefore give common
geometric components. Compare
\cite[Thm.~3.3.8, p.~30]{KisDef}, \cite[\S1.4, p.~26]{BLGGT}.

For the diagonal elementary divisors
use the complete local algebra
\[
       \mathcal B=\mathcal O[[X,Y]]/(XY-\varpi^3).
\]
It is a domain even after any finite extension of
the coefficient ring. Indeed send $X,Y$ to
$\varpi z,\varpi^2 z^{-1}$ respectively in the ring
of Laurent series whose coefficients tend to zero at
both ends in the extended valuation ring. This ring
is a domain by scaling nonzero series to have nonzero
Laurent polynomial reductions. The map is injective
since every series reduces to a constant plus pure
positive powers of $X$ and pure positive powers of
$Y$, using the relation and completeness. Its image
determines each of those coefficients.

Over $\mathcal B[1/\ell]$ conjugate by the diagonal
matrix with entries $(X/\varpi)^{b_i}$, using the
inverse matrix on the left. This multiplies entry
$(i,j)$ by $(X/\varpi)^{b_j-b_i}$. Both $X/\varpi$ and its
inverse $Y/\varpi^2$ have denominators bounded by
$\varpi^2$. Hence by the choice of $M$ the matrices
of the representation and their inverses are integral,
congruent to the identity modulo $\varpi$ and
continuous over $\mathcal B$. At every integral point
in a finite extension these matrices are conjugate
over the field to the original ones.

The crystalline
equations hold by density and reducedness as above.
The two points $X=\varpi,\varpi^2$ realize the
original and changed lattices by substitution in
$\mathcal B$, with $Y=\varpi^2,\varpi$ respectively.
The generic family is
geometrically irreducible by the domain calculation.
Formal smoothness at characteristic-zero points of
the whole crystalline generic fiber
\cite[Thm.~3.3.8, p.~30]{KisDef}, \cite[\S1.4, pp.~25--26]{BLGGT} makes the
connection transitive. Indeed the local rings at
these points are domains, also after arbitrary
finite coefficient extensions. Their filtered
union at an algebraic point is still a domain.
This proves the lemma.
\end{proof}

\begin{lemma}\label{lem:aux-common}
Assume $(\mathrm C_0)$ and that the first pair has
a weak tensor. There is a tower of prime
cyclic CM steps to $J$ preserving the two marked
rational primes completely split and preserving the
joint residual image of the $R_i$, the $\bar S_i$,
$\bar W$ and the cyclotomic character modulo $\ell$.
It is disjoint from $T$ over $K$. At the top
$R_1|_{G_J}$ and $R_2|_{G_J}$ satisfy the common
component hypothesis of Theorem~\ref{th:any-lift}.
\end{lemma}

\begin{proof}
Take the fixed global lifting bases identifying the
two reductions in Lemma~\ref{lem:aux-image}. Apply
$(\mathrm C_0)$ using Lemma~\ref{lem:aux-contact}
at one place of each split pair over $\ell$.
By Lemma~\ref{lem:component-basis} take Galois
closures after any further finite extensions needed
for the prescribed global lattices and bases.

For each chosen place, refine its resulting Galois
extension into a tower of prime cyclic steps as in
Lemma~\ref{lem:kw-upper}. Apply
Lemma~\ref{rank:prescribe} successively over the
maximal real subfields, using the chosen local tower
at every copy of that place and the trivial character
at the two retained rational primes. Use compatible
prolongations of the chosen Galois closure at every
copy. Changing prolongations conjugates the restrictions
in integral bases, which preserves the connection
after the local reductions are trivial.

Process the coefficient pairs successively. At each step
prescribe triviality at all copies of every other pair,
including those already treated. Let $X$ be the compositum of
$T$ and the field cut out by
$(\bar S_1,\bar S_2,\bar W,\bar\epsilon_\ell)$ over $K$.
For each successive step require $K_{i+1}\cap XK_i=K_i$ by
Lemma~\ref{rank:prescribe}. Its auxiliary ramified place is
available even for a step of degree $e$ or $\ell$. Thus
\[
 [XK_{i+1}:K_{i+1}]=[XK_i:K_i],\qquad
 \operatorname{Gal}(XJ/J)\simeq\operatorname{Gal}(X/K).
\]
Restricting this isomorphism to the kernel of $\bar\epsilon_\ell$
preserves the joint residual image over $J(\mu_\ell)$, hence
adequacy by Lemma~\ref{lem:aux-image}. Every selected place
now has the asserted connection. The induction field
$TJ/J$ is still cyclic of degree $e$, unramified
at all finite places and inert at the markings.
It need no longer be inert at the coefficient places.
\end{proof}

\subsection{Returning to the original rank}

\sectionopening{In this subsection, we use the cyclic self-twist to
recover the weak tensor before the auxiliary induction. We apply the
common local extensions of Lemma~\ref{lem:aux-common}.}

\begin{theorem}\label{th:aux-transfer}
Assume $(\mathrm C_0)$ and use the choices
\eqref{eq:aux-sizes} in Proposition~\ref{prop:cong-edges}.
Existence of an isobaric weak tensor is equivalent
for the two questions across every step of that
proposition.
\end{theorem}
\begin{proof}
All the preliminary changes of field preserved each
question separately. Suppose the answer is affirmative
for the first. Take $J$ from Lemma~\ref{lem:aux-common}
and change all the notation to this new base field.
In particular $T$ now means $TJ$ and $\theta$ the
norm pullback.

The lift of $U_1$ remains a cuspidal representation with
the same prescribed data, since each step keeps the
marked completions unchanged. The Galois representation
$R_1$ restricts to its normalized attachment by the
power rule and marked irreducibility. The representation
$R_2$ also restricts with the same inertia and the
corresponding Hodge weights. It remains unramified
outside the specified set. The hypotheses on the
residual image and the common components hold by
Lemmas~\ref{lem:aux-image} and~\ref{lem:aux-common}.
Apply Theorem~\ref{th:any-lift}, with the three
assertions of Proposition~\ref{prop:aux-geo}. We obtain
a unitary conjugate self-dual cuspidal representation $U_2$ attached to
$R_2$ in rank $m$, with the same specified marked
classes, infinity lists and spherical conditions.
We must recover a weak tensor in rank $N$.

The defining character of $T/J$ fixes $U_2$. Indeed
its twist fixes $W$ by induction, hence $R_2$,
and the good roots give the self-twist by strong
multiplicity one. By \cite[Ch.~3, Thms.~4.2,
5.1, pp.~202, 212--213]{AC} the strong cyclic lift is
\[
                  (U_2)_T=\boxplus_{i=0}^{e-1} A^{(i)}
\]
with $e$ distinct unitary rank-$N$ cuspidal representations permuted
transitively by $\operatorname{Gal}(T/J)$.

Each $A^{(i)}$ is conjugate self-dual. Indeed the
isobaric sum is preserved by conjugate duality by the good
roots. The resulting permutation commutes with the
$e$-cycle, since every automorphism of a CM field
commutes with complex conjugation. A permutation
commuting with a transitive cycle is a power of it
by its value at one index. Here the power has square
one and $e$ is odd, so it is trivial.

At a marked pair the lift all the way to $D_m$
has the $m$ distinct unit characters of
Lemma~\ref{lem:aux-mark}. Indeed $U_2$ and $U_1$
differ there by an unramified twist. For $U_1$
the order $e,p,p'$ was computed in
Proposition~\ref{prop:aux-known}, and Lemma~\ref{lem:B}
transports the twist by norm at each step. Under
the $e$-th power of Frobenius the characters have
orbits of length $N$.
Every support term of every $A^{(i)}$ there has
nonempty invariant lifted list, by equivariance
through the remaining unramified steps.

Its rank
is at least $N$. Thus each $A^{(i)}$ is supercuspidal
there. At an inert place of the CM extension over
$T^+$ the place below is inert over $J^+$, hence
spherical downstairs. Sphericity persists on
lifting and implies it for each $A^{(i)}$ by taking
maximal compact invariants in the normalized induction
using Iwasawa decomposition. At infinity the lists
are sublists of the regular even list of $U_2$, by
the strong lift at split complex places. Each such
sublist is algebraic in the required convention,
since $N$ is odd and the decreasing half-angles
minus $\rho$ are dominant integral. No symmetry of
an individual sublist is needed here.

Apply Lemma~\ref{lem:first-global} to $A^{(i)}$,
using one marking for the division place and another
over a different rational prime for its initial
test. These primes split in $B$ and avoid $\ell$.
The algebraic correcting character may now have
infinite order, which is allowed in the rank-one
calculation of Proposition~\ref{prop:multiple}.
Semisimplify the resulting representation to give
$V_i$. At almost all places of absolute degree one its traces
are the normalized traces of $A^{(i)}$ with multiplicity $a_i>0$,
and Theorem~\ref{th:first-lines} at spherical places
gives the good roots repeated $a_i$ times with
normalizing power $(N-1)/2$. Put $b=\operatorname{lcm}_i a_i$
and let $\sigma$ generate $\operatorname{Gal}(T/J)$.
Write
\[
             Y_j=S_2|_{G_T}\otimes
                         r_\ell(\theta^{\sigma^j}),
                        \qquad 0\le j<e .
\]

At a marking, inertia on these $e$ representations
has disjoint simple spectra on a common element.
Each spectrum has $N$ entries, permuted transitively
by a lift of Frobenius over $D_e$. Indeed the
$L_q$-coordinate is fixed and the $p,p'$ coordinates
cycle because $(e,N)=1$. In particular the $Y_j$
are irreducible and pairwise inequivalent. At all
good places the strong lift and the identity
\[
          R_2|_{G_T}\otimes\epsilon_\ell^{Na}
                                   \simeq\bigoplus_j Y_j
\]
give equality of normalized roots with the combined
rank-$N$ lists. The twist subtracts $Na$ from the
normalizing power at geometric Frobenius.

Thus by
Chebotarev and semisimplicity
\[
        \bigoplus_i V_i^{\oplus b/a_i}
                  \simeq\bigoplus_j Y_j^{\oplus b}.
\]
Each $V_i$ is therefore a sum of $Y_j$ with
multiplicities $m_{ij}$. For each $i$ the characteristic
polynomial on $V_i$ is an $a_i$-th power on the good
degree-one Frobenius classes above. These classes are dense
by Chebotarev, since the primes of higher absolute degree
have Dirichlet density zero. The power condition is closed.
Indeed for a monic root of degree $N$ its $h$-th coefficient
in descending order, $1\le h\le N$, is recovered by subtracting
a polynomial in the preceding coefficients from the $h$-th
coefficient of the power and dividing by $a_i$ in characteristic
zero. The remaining coefficients give polynomial identities.
Thus the condition holds also at the separating inertia element.
Each eigenvalue from $Y_j$ has multiplicity exactly $m_{ij}$
there on $V_i$, so $a_i\mid m_{ij}$. Since $\sum_j m_{ij}=a_i$, exactly one is
nonzero and it equals $a_i$. For that $j$ the cuspidal representation
$A^{(i)}\otimes(\theta^{\sigma^j})^{-1}$ has the
required good roots over $T$, on cancelling the
common normalization and multiplicity.

Finally the passage from $J$ to $T$ has residue
degree $e$ at the selected marking, prime to $N$.
All preceding steps kept its completion unchanged.
Theorem~\ref{th:one-descent} gives the desired weak
tensor for the second question. Interchanging the
questions proves the converse.
\end{proof}

\section{Weak products for the two test families}
\label{sec:wt-end}

\sectionopening{In this section, we construct the weak products
required by Theorem~\ref{th:wild-conditional} for the specified
markings and weights. We specify the order of these choices in
Theorem~\ref{th:wt-test}.}

We now combine the constructions. The first issue
is that a preliminary tower only gives Iwahori
invariants at some split places. Ramified base
change alone need not remove monodromy there.
We change the forms before the last step of
preparation. The second issue is the starting
point for the chain. We construct it with the
same infinity lists and original marked classes
as the given forms.

Throughout this section take odd primes $p<p'$
and $N=pp'$. Use three original markings of
Lemma~\ref{lem:marked-choice} over $q_0,q_1,q_2$,
different from $p,p'$. Choose the orders to satisfy
the bounds of Section~\ref{sec:finite-wt} and
$r>C_p,\ r'>C_{p'}$ at $q_1$. Use every split
pair over each of the three rational primes,
imposing the two simultaneous types at one member
of each pair and the conjugate duals at the other.
We call the resulting union $S_0$. On subsequent
fields before replacement we always split $S_0$
completely, retaining all its copies.

One pair
over each rational prime can serve as the three
selected pairs. Any extra copies have the same
local form as the additional pairs of
Corollary~\ref{cor:kw-mark}. We use the marked
spaces with all these pairs. Each extra pair
contributes its compact type at the chosen member,
the corresponding formally smooth local ring and
its variables for the bases. These are separate factors
at disjoint places.

The change of bases and
the stabilizer comparisons in
Section~\ref{sec:tw-modules} apply with the tensor
product of these types, since the averaging is on
the whole coefficient module. The three selected
pairs still suffice for the irreducibility and
trace comparisons. For copies retained in $S_0$, in Theorem~\ref{th:kw-move} we prescribe
complete splitting at all additional copies of the protected
markings in $S_0$ by Lemma~\ref{rank:prescribe}. The places
where the local conditions are being changed are separate.
In the application of Theorem~\ref{th:kw-replace}, extra copies
treated as ramified pairs to be changed are outside this protected set.

\subsection{From Iwahori invariants to spherical components}

\sectionopening{In this subsection, we replace Iwahori fixed vectors
by spherical vectors at the auxiliary places. We use the congruence
comparison of Theorem~\ref{th:kw-move}.}

\begin{proposition}\label{prop:wt-clear}
Let $P,Q$ be a prepared pair as in
Section~\ref{sec:finite-wt} with this $S_0$.
There are a tower of prime cyclic CM steps splitting
$S_0$ and a new pair over the top field, with the
same weights and the same classes up to unramified
twist at $S_0$, spherical everywhere else, such
that existence of an isobaric weak tensor for the
new pair is equivalent to existence for $P,Q$.
\end{proposition}

\begin{proof}
Write $F$ for the ground field of the pair.
Choose a sufficiently large prime $\ell$ split
completely in $F$, avoiding the markings, their
orders and all nonspherical places, with
$\gcd(\operatorname{ord}_\ell q_1,N)=1$. This is
possible by Lemma~\ref{lem:tw-ell-choice}. Require
\eqref{eq:ht-width}. In particular $\ell>N$,
since the product weights give $N$ distinct integers.
Let $R$ contain one place per split pair outside
$S_0$ at which either factor is nonspherical. We use
exactly these pairs.

First make a tower splitting
$S_0$ and the coefficient places completely and
making the residue sizes above $R$ congruent to
one modulo $\ell$. For each pair take the unramified
extension of degree the order of its residue size
modulo $\ell$ and realize its prime steps by
Lemma~\ref{rank:prescribe}. At these places both
supports are unramified lines, which stay such by
norm pullback. Thus Iwahori invariants persist by
the same averaging as in Section~\ref{rank:tower}.
The lifts stay cuspidal at every stage by the fixed
markings. Other spherical components remain spherical.
Use Theorem~\ref{th:one-descent} to replace the
question by that over this top field. Keep the
notation $F,R,P,Q$ for the resulting data.

For each rank $n=p,p'$ separately use the two
\emph{base} spaces of Section~\ref{sec:tw-modules},
with the prescribed types at all pairs of $S_0$.
In the first require Iwahori invariants above $R$
and in the second use \eqref{eq:tw-iwchi} with $n$
distinct characters of order dividing $\ell$ at
each such place. These exist by the residue size
condition and $\ell>n$. The level everywhere else
is maximal. Both spaces have the same infinity type
in the given rank.

Every stabilizer has order prime to $\ell$ since
$\ell$ splits completely in $F$ and
$[F(\mu_\ell):F]=\ell-1>n$. Thus averaging gives
identical reductions of the two lattices for the
good operators by the argument at the start of
Proposition~\ref{prop:tw-modules}. This uses only the
identification before localization. We impose no
requirement of trivial residual Frobenius above $R$
for this comparison. The given cuspidal representation
occurs on the first side by
Proposition~\ref{prop:definite-pair}. Scale one of
its eigenvectors to be primitive. Its nonzero
reduction is a simultaneous eigenvector on the
second side too.

If none of the characteristic-zero
systems there reduced to these eigenvalues, take
one operator distinguishing each system and
subtract its eigenvalue on that system. The
product kills the lattice but acts by a nonzero
scalar on that residual vector, a contradiction.
This uses semisimplicity in characteristic zero
as in Theorem~\ref{th:chg}. We obtain a second
cuspidal representation by Proposition~\ref{prop:definite-pair}, and
the congruence of traces is an isomorphism on
reductions by \eqref{eq:order-coeff} at the fixed
marking. Use a common $\iota$ in both ranks.

For the two new cuspidal representations $P',Q'$ the tensor reductions
therefore agree with the original tensor reduction.
The residual images on $G_{F(\mu_\ell)}$ of each
factor and of the tensor satisfy \eqref{eq:adequate}
by Proposition~\ref{prop:res-image}. Indeed the
power of Frobenius of exponent
$\operatorname{ord}_\ell q_1$ still cycles the
distinct inertia lines of either rank. Also
$\ell>p'$, as in Corollary~\ref{cor:tw-simple}. Apply
Theorem~\ref{th:kw-move} with the identity as the initial tower.
The further common extension used in its proof to trivialize
the residual local actions and arrange $q_w\equiv1\bmod\ell$
is still taken.
Its hypotheses allow the new split components at
$R$, and require spherical components at the
coefficient places on both sides, as arranged.

This transfers the question to $P',Q'$.
Here the rank-$N$ comparison in
Corollary~\ref{cor:ht-residual} uses both systems
when ramification persists. The congruence
of the two given spaces alone does not give
support on the components with nontrivial
unipotent inertia. Indeed a nonidentity
unipotent matrix in characteristic zero remains
nonidentity under every positive power, by
the finite polynomial logarithm. The special-fiber
comparison and (P4) are what give that support.

At $R$, Proposition~\ref{prop:pc-table} gives
irreducible principal series with distinct unit
characters for each new cuspidal representation. As in the proof of
Theorem~\ref{th:chg}, the involution $\chi\mapsto\overline\chi^{-1}$
fixes each inducing character by its unit restriction. Thus the
characters are unitary. Take a common finite abelian extension
at each pair killing all their unit characters by
norm pullback. Realize these prescriptions by
prime steps of Lemma~\ref{rank:prescribe} splitting
$S_0$ completely. All the new inducing characters
are unramified unitary, so even repeated characters
give an irreducible spherical induction. The other
spherical components remain spherical. A final
application of Theorem~\ref{th:one-descent} proves
the proposition.
\end{proof}

\subsection{A starting product at the same weights}

\sectionopening{In this subsection, we use cyclic induction to obtain
an initial weak product at the weights fixed for
Theorem~\ref{th:wt-test}.}

\begin{lemma}\label{lem:wt-start}
Suppose $P,Q$ are a prepared pair of ranks $p,p'$
with the prescribed markings on $S_0$, conjugate
self-duality, the centered infinity lists and
spherical components off $S_0$.
After a prime cyclic CM change
of base splitting $S_0$ completely there exists
a unitary conjugate self-dual cuspidal representation $P_0$ with the
same weights and marked classes up to unramified
twist as the lift of $P$, spherical elsewhere, such
that a weak tensor exists for $P_0$ and the lift
of $Q$.
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:aux-char} with $c_1=p$ and
all of $S_0$ prescribed inert for the inducing
extension. Take at each marked pair one of the
characters giving the specified rank-$p$ unit orbit.
Its order is $r$ with $\operatorname{ord}_r(q)=p$,
so it kills the base residue units. Above each
complex embedding $\phi$ choose the $p$ integers
$d_\phi i$, $-(p-1)/2\le i\le(p-1)/2$, with the
opposite choice at the conjugate. These sum to zero.
Write $K_0$ for the present field and $T_0/K_0,\theta_0$
for the extension and character just constructed. Change base
for $P,Q$ to the further field $K=K_1$ of the lemma, split
at $S_0$ and disjoint from $T_0$ over $K_0$. Put
\[
 T=T_0K,\qquad \theta=\theta_0\circ N_{T/T_0}.
\]
Thus $T/K$ is cyclic of degree $p$, unramified at every finite
place and inert at every copy of the markings. Write $P,Q$
again for the lifts to $K$.

Take $P_0=\operatorname{AI}_{T/K}\theta$. By
\cite[Ch.~3, Thms.~4.2, 5.1 and 6.2, pp.~202,
212--213, 215--217]{AC} its strong lift to $T$ is the
isobaric sum of the conjugates of $\theta$, as in
Lemma~\ref{lem:adjoint}. At each marking their unit characters
form a single orbit of size $p$. By Lemma~\ref{lem:B} each
entry of the supercuspidal support downstairs contributes a
nonempty invariant submultiset upstairs. Transitivity and
multiplicity one give a single entry downstairs. Thus the local
component is supercuspidal, and $P_0$ has only one cuspidal
summand. To identify its class, match one character upstairs
with a character of the prescribed lift on units. Their quotient
is unramified and descends by the norm, since its value on a
uniformizer has a $p$-th root. Twisting by the descended character
matches the entire orbit. The ambiguity in Lemma~\ref{lem:B}
is a power of the unramified character defining the extension.
This proves the prescribed class up to unramified twist.
The unitary isobaric sum $P_0$ is therefore a unitary cuspidal
representation. It is conjugate self-dual by the
good roots and $\theta^c=\theta^{-1}$. The split
infinite lifts give the required weights. At
all other finite places it is spherical by
Proposition~\ref{prop:sph-lift} since $T/K$ is
unramified and the character is spherical there.

The lift $Q_T$ is cuspidal by the central character
argument, since $p\nmid p'$. Apply cyclic induction
to $Q_T\otimes\theta$. This gives at least the
unitary isobaric sum we need. At a good split place its
roots are the roots of $Q$ multiplied by the $p$
local values of $\theta$, exactly the pairwise
products with the roots of $P_0$. At an inert
good place $v$ with extension $w$ a root $\beta$
of $Q$ gives all the roots of
$X^p-\beta^p\theta_w(\varpi_w)$, which are exactly
$\beta$ times the $p$ roots for $P_0$. Thus this
sum is a weak tensor by cyclic induction alone.
\end{proof}

\subsection{Uniformity in the original family of twists}

\sectionopening{In this subsection, we apply the change of local
conditions and the congruences of Section~\ref{sec:cong} to the two
prescribed families.}

\begin{theorem}\label{th:wt-test}
Assume $(\mathrm C_0)$ of Section~\ref{sec:aux-cyclic}
and the results used in the unramified and crystalline
comparisons of Proposition~\ref{prop:aux-geo},
in the cyclic descent of Theorem~\ref{th:one-descent}
and in the congruence and lifting arguments of
Theorems~\ref{th:kw-replace} and~\ref{th:aux-transfer}.
For the unrestricted preparation use
Corollary~\ref{cor:first-all}.
In an admissible field of
Section~\ref{sec:wild-auxiliary-tensor} choose the
types at $S_0$ as above, outside any given finite
avoidance set.

Let
\[
    d'_\phi\ge p d_\phi,\qquad
    p\nmid d_{\phi_0},\qquad p'\nmid d'_{\phi_1}
\]
for some embeddings $\phi_0,\phi_1$, with positive
integral steps constant on conjugate pairs.
Then every pair of cuspidal representations of these initial types
and weights in the test families has an isobaric
weak tensor. In particular the conclusion applies
to every pair after any enlargement by the
distinguished classes of the two applications in
Section~\ref{sec:wild-auxiliary-tensor}.
\end{theorem}

\begin{proof}
Write $k$ for the given field. It is a compositum
$k^+B$ of its real subfield and an imaginary quadratic
field by the conventions of
Section~\ref{sec:wild-auxiliary-tensor}. Its real
degree is even since $k^+$ contains a real quadratic
field. The CM extension is unramified at all finite
places. Lemma~\ref{lem:marked-choice} therefore
supplies the required initial types. The same
argument works at every admissible field.

Take any pair of the indicated cuspidal representations. They have the
required infinity lists and supercuspidal classes,
with unramified twists necessarily unitary for
unitary representatives by central characters.
First prepare them by the tower of
Section~\ref{rank:tower}, using
Corollary~\ref{cor:first-all} for the unrestricted
local splitting. Here it is important that this
last result follows from the direct geometric argument and
is independent of Proposition~\ref{rank:drop}.
In detail, after the initial quadratic prescription
all the finitely many nonspherical places outside
$S_0$ are split over the maximal real subfield.

At one place of each pair carry the two lists
simultaneously to unramified lines, using prime
cyclic prescriptions with complete splitting of
$S_0$. The conjugate lists have the corresponding
dual behavior. The averaging argument gives
Iwahori vectors and the other spherical components
stay spherical. Cuspidality is preserved by the
unchanged supercuspidal components. Thus we have a
prepared pair with unchanged question by
Theorem~\ref{th:one-descent}.

Apply Proposition~\ref{prop:wt-clear}, then take the
extra cyclic step of Lemma~\ref{lem:wt-start}.
The latter preserves the original question by
Theorem~\ref{th:one-descent}. We now have two
members $P,P_0$ of rank $p$ and one common partner
$Q$ of rank $p'$. They are spherical off the
original markings. The question for $P_0,Q$ has
an affirmative answer. All the copied infinity
steps still satisfy the two coprimality requirements.

Apply Theorem~\ref{th:kw-replace} to these families,
using the three selected pairs as the original
markings and all other copies as the additional
pairs. The original markings satisfy the prescribed conditions
at $q_0,q_1$. For the new primes use Proposition~\ref{prop:kw-split},
which replaces the order condition at $q_0$ in
Proposition~\ref{prop:kw-frob} by $n\mid\ell_n-1$.
Only the new primes must split in the auxiliary field $Y_0$.
First fix $J$ containing $\sqrt{-1}$, then $a,b$, the depths
and the class fields specified
before Proposition~\ref{prop:cong-edges}. Fix the avoidance
set $S$ and the four candidate primes for the auxiliary degree
in Section~\ref{sec:aux-cyclic}. Only now choose the three
new triples, imposing also \eqref{eq:aux-sizes}. We obtain the
two questions with a common partner over the new field and
the congruence path between them.
The equivalences of Theorem~\ref{th:kw-replace}
hold for both questions, including the known one.

Transport existence along the path by
Theorem~\ref{th:aux-transfer}. Each edge may use
its own coefficient prime and its own disjoint
towers. Only existence for the pair over the common
field is passed on to the next edge. This proves
existence for $P,Q$, hence for the original pair.
Enlarging the types only restricts the set of
permitted pairs.
\end{proof}

\begin{corollary}\label{cor:wt-end}
Under the same hypotheses, $(\mathrm{WT})$ of
Theorem~\ref{th:wild-conditional} holds for the
two enlarged test families over every indicated
admissible field. Thus the auxiliary square and
the conclusion of Proposition~\ref{rank:drop} follow
under these hypotheses.
\end{corollary}
\begin{proof}
Fix the ranks as in the two applications. Denote the auxiliary
prime of Theorem~\ref{th:wild-conditional} by $N_0$, reserving
$N=pp'$ here for the tensor rank. Fix
the field, $U$ containing every place of residue
characteristic at most $p'$, and the avoidance set.
Choose $S_0$
as above avoiding both sets. Append the distinguished
classes at $U$.

For any prescribed lower bound $H$
take an integer $s\ge\max(1,H)$ prime to $pp'$,
increasing it if necessary to cover both thresholds
of the restricted converse. Use
\[
                  d_\phi=s,\qquad d'_\phi=p^2s
\]
at all complex embeddings. These choices precede the
selection of either cuspidal representation. They satisfy the hypotheses
of Theorem~\ref{th:wt-test}. Thus each pair has a weak
tensor. Corollary~\ref{cor:first-hook} gives the local
conditions of $(\mathrm{WT})$, including the tower
with any prescribed disjointness.

For the proof without general splitting one uses
the restricted argument below, through sphericity
and then the unramified block calculation upstairs.
The tower used in that corollary is chosen anew for
the given pair.
In particular none of the coefficient primes or
local towers used during transport has to work for
all pairs simultaneously. The argument applies at
each admissible field, as required by
Theorem~\ref{th:wild-conditional}.
\end{proof}

\subsection{Avoiding a presupposition of unrestricted splitting}

\sectionopening{In this subsection, we check which local extensions
are used in Theorem~\ref{th:wt-test}. This allows us to apply the
argument before proving general termination.}

We note a subtlety in the last corollary.
The unrestricted version of
Theorem~\ref{th:wt-test} used
Corollary~\ref{cor:first-all}. In the application
where the auxiliary square itself is intended to
give splitting, one can omit that result, including
in the intermediate arguments. We give the details.

\begin{proposition}\label{prop:wt-no-stop}
Retain the hypotheses of Theorem~\ref{th:wt-test}
other than unrestricted preparation by
Corollary~\ref{cor:first-all}. In particular retain
the unramified and crystalline comparisons, cyclic
descent, congruence and lifting theorems specified
there. Suppose that $U$ contains all places of
residue characteristic at most $M=p'$ and these
are split, as in the second application of the
converse.
Then the proof of Corollary~\ref{cor:wt-end} for
these enlarged families can be made without
Lemma~\ref{lem:stop}, Theorem~\ref{th:first-stop},
Corollary~\ref{cor:first-all} or an assumed splitting
of arbitrary supercuspidals. It retains the direct
trace and line comparisons preceding
Theorem~\ref{th:first-stop}, the geometric theorems
of Lemma~\ref{lem:half-weights} and
Proposition~\ref{prop:aux-geo}, and $(\mathrm C_0)$.
\end{proposition}
\begin{proof}
Use the cohomological proof of Proposition~\ref{prop:aux-geo},
omitting the alternative via \cite[Thm.~2.1.1]{BLGGT}.
For Theorem~\ref{th:one-descent} use the good-place construction
of Lemma~\ref{lem:point-good} as in Lemma~\ref{lem:one-anchor}.
We check the places at which general splitting might have entered.

\proofstep{Preparation and changes of field}
For the given enlarged pair use exactly the
preliminary construction in
Corollary~\ref{cor:prepared-pairs}. Its small residue
characteristic step uses the specified self-twists
on $U$ and its other reductions use ranks prime to
the residue characteristic, as proved in
Section~\ref{rank:tower} before the unrestricted
variant. It does not require any result on a weak
product. After this preparation, the only extra
nonspherical components of representations used in
Theorems~\ref{th:kw-change} and~\ref{th:kw-move}
are of the following forms.
\begin{enumerate}

\item The support already consists of unramified
lines at Iwahori level.
\item It consists of character lines at the split
places with a new character of the compact subgroup.
\item It is a prescribed tame singleton, split by the
specified unramified extension of prime degree.
\end{enumerate}

For all the occurrences of Lemma~\ref{lem:kw-upper}
and the common preparation in Theorem~\ref{th:kw-move}
one therefore has explicit local prescriptions in
place of Corollary~\ref{cor:first-all}. Use the
indicated unramified extensions first, using both
degrees if necessary as in
Theorem~\ref{th:kw-replace}. For instance first take
degree $p$. A rank-$p'$ singleton stays a singleton
since $p\nmid p'$. Its defining unramified self-twist
of order $p'$ persists, the value on a uniformizer
being raised to the power $p$. The unramified
degree-$p'$ step therefore splits this remaining
singleton, while lines remain lines.

When precise
orbit representatives are required, the two orders give
the same lift over the compositum by comparison
of good roots and strong multiplicity one, as
in Proposition~\ref{prop:aux-known}. Then kill
the finitely many unit characters by abelian extensions. While
taking further local steps to control residual
images one keeps unramified lines by norm pullback.
The characteristic-zero point produced in
Theorem~\ref{th:kw-change} need not be assumed to
have these particular supports at intermediate
fields in its descent. Its local conditions were
imposed before descent on Galois matrices, and the
subsequent identification of the support on the
specified unramified step in
Corollary~\ref{cor:kw-mark} uses
Theorem~\ref{th:first-lines} and rank exhaustion.

\proofstep{Required absolute values}
For the marked algebraic initial cuspidal representations and
their prepared variants the ranks $p,p'$ are
odd, as are $pp'$ and the auxiliary rank $epp'$
with $e$ odd. The fields retain the
imaginary quadratic subfield and even real degree,
and the cuspidal representations are unitary and conjugate self-dual
with a protected split supercuspidal pair.
When the support consists of unramified lines
away from this pair, Lemma~\ref{lem:half-weights}
therefore applies. In particular at every
spherical place it gives unit absolute values
of the roots directly.

The degree assertion
in Lemma~\ref{lem:ht-crys} itself uses only the
strict generic unitary bounds, even at auxiliary
level. For a principal series whose support
characters have pairwise distinct unit restrictions
one can check unitarity of each character directly.
The support of a unitary representation is fixed by
$\lambda\mapsto\overline{\lambda}^{-1}$. Each unit
restriction is fixed separately, so each character
is fixed and hence unitary. More generally at a
split place with support consisting of characters,
take prime cyclic steps
killing their unit restrictions, preserving a
different supercuspidal pair.

At the top the support
is on unramified lines, so
Lemma~\ref{lem:half-weights} makes its segment
centers unitary. Each support exponent there is
therefore a half-integer. These are the original
support exponents since norm pullback preserves real
exponents, including when some lines coincide at the
top. The original centers then have half-integral
exponents and lie strictly between $-1/2$ and $1/2$
by generic unitarity. Thus they too have exponent
zero. This also proves temperedness for the new principal
series and for the character lines at the unramified steps.
The original supercuspidal
components of unitary cuspidal representations are already tempered.

For either original cuspidal representation at a nonspherical place
outside $S_0$, the preliminary tower makes its support
consist of unramified lines. The same reasoning then
applies, using at each local step also that the
support entries lifting a unitary supercuspidal remain
unitary \cite[Ch.~1, Thm.~6.2 and Lemma~6.10,
pp.~51, 62]{AC}. By the twist rule each descendant
of a support entry keeps its real exponent, so the two
original factors are tempered at all finite places. In
later descent towers the factors are lifts of these, or of
the prepared cuspidal representations above, and stay tempered under cyclic
lifting; this includes the final degree-$e$ step of
Theorem~\ref{th:aux-transfer}.

\proofstep{Properties of a proposed product}
For a proposed isobaric weak tensor, unitarity follows
from the absolute values at good places by the first
paragraph of Theorem~\ref{th:first-shape}. The
twisted factor identity and the spherical assertion
in that theorem were proved before using any tower
on the product. For unitarity use the unitary roots from
Lemma~\ref{lem:half-weights} and use the absolute
value of the central character on each proposed
member. In the comparison of gamma factors use
multiplicativity on the cuspidal supports and
Proposition~\ref{prop:autstab}.

The gamma equalities
require no temperedness. The pole separation needs
only the bound on the two lists of segment centers
at the place being compared. At spherical places this
follows directly from Lemma~\ref{lem:half-weights}.
For the comparison after killing the unit restrictions
it applies upstairs on the unramified line supports by
the same lemma. The angular calculation uses only the
gamma equalities. Thus these uses do not require a
general temperedness theorem at the intermediate fields
or an identification of nonlinear parameters.

Stop before the appeal to
Corollary~\ref{cor:first-all} in the proof of
Theorem~\ref{th:first-shape}.
These assertions, the elementary support identity
\eqref{eq:two-line-support}, and the resulting
infinity computation of Theorem~\ref{th:finite-positive}
suffice in Lemma~\ref{lem:product-marking},
Corollary~\ref{cor:ht-residual},
Theorem~\ref{th:one-descent} and
Proposition~\ref{prop:aux-known}. In particular the angular
calculation in Theorem~\ref{th:one-descent} requires no
splitting tower for the unknown product.

The inertia computations in
Theorem~\ref{th:marked-irr} and
Lemma~\ref{lem:product-galois} also have a direct
verification in the geometric setting here. On
the specified unramified step the support consists
of lines with pairwise distinct unit characters.
Use the restriction of the original cohomology
representation in Theorem~\ref{th:first-lines}.
It has the required degree-one traces by the
power rule, and a spare marked pair preserves
cuspidality. No two of the indicated lines differ
by a norm power.

Thus inertia is finite and its
list is exactly the prescribed one, repeated with
the original multiplicity. The local extension
being unramified, the inertia group is unchanged.
This uses neither the full arbitrary-support
comparison nor the splitting of a general
supercuspidal. It permits extra level at other
split places throughout, as needed for the
principal series with distinct unit characters in
Proposition~\ref{prop:wt-clear}.

For the hook in $(\mathrm{WT})$ repeat the
preliminary tower after obtaining a weak tensor,
with the disjointness prescribed there. Since all
three cuspidal representations have a supercuspidal component at the
same unchanged marking, all three stay cuspidal.
At the top off $S_0$ the supports of the two factors consist of
unramified lines. So does the product support by
\eqref{eq:two-line-support}. Thus it has Iwahori
invariants. At each such place the twisted factor
argument just recalled applies upstairs.

The last
paragraph of Theorem~\ref{th:first-shape} now gives
the length list directly there, since all three
supports consist of unramified lines. Every segment
center on the product is on a line and its strict
unitary bound determines the length from the absolute
value of the corresponding root. Apply the flag calculation
of Lemma~\ref{lem:weighted-hook} at this upper place only.
The product is spherical wherever both factors are
spherical by the same factor proof, including at
the nonsplit places at the top. No assertion on an
arbitrary local tower of the product has been used.
This completes the check.
\end{proof}

\subsection{From the auxiliary square to a local tower}

\sectionopening{In this subsection, we apply Corollary~\ref{cor:wt-end}
to the auxiliary square and deduce the cyclic tower assertion of
Theorem~\ref{th:wt-stop}.}

\begin{theorem}\label{th:wt-stop}
Assume the hypotheses retained in
Proposition~\ref{prop:wt-no-stop}, including those
of Theorem~\ref{th:wt-test} for the restricted
preparation. One may use Theorem~\ref{th:pd-strict}
for $(\mathrm C_0)$ with its local period, lattice
and deformation theorems. Assume also the analytic
and trace formula theorems listed just before
Theorem~\ref{th:wild-conditional}, for the line
identity \eqref{eq:wild-lines-exact},
Section~\ref{sec:exact-parahoric} and
Corollary~\ref{cor:two-split-converse}.
Here $(\mathrm{WT})$ is a conclusion for the
enlarged types, and no unrestricted preparation or
termination is assumed. Then the termination
statement of Lemma~\ref{lem:stop} holds over every
finite extension of every $\Q_s$. This gives a fifth
proof of that statement, relative to those theorems.
It requires neither the numerical correspondence nor
an initial association of Weil parameters to
supercuspidals.
\end{theorem}

\begin{proof}
Fix a finite extension $K/\Q_s$ and a finite list
of supercuspidals over $K$. Let $c_0$ bound their ranks,
taking $c_0\ge1$. Fix the integers $M,N$ of
Theorem~\ref{th:wild-conditional} for $c_0$.
Here $N$ denotes the rank of the auxiliary cuspidal representation
in Proposition~\ref{rank:drop}. Its two test ranks
are chosen separately.

Choose a totally real field $T$ with a completion
$K$ by the polynomial argument at the start of
Lemma~\ref{lem:globalize}. Choose a positive integer
$d_0$ congruent to $-1$ modulo $8$ and modulo every
odd prime in $\{s\}\cup\{r:r\le M,\ r\text{ prime}\}$.
Then $B=\Q(\sqrt{-d_0})$ is split at all these primes,
including $2$. Choose a positive nonsquare integer
$h$ which is a square in $\Q_s$ and has the square
class of $-d_0$ at each finite rational prime ramified
in $B$. The conditions are disjoint.

By weak
approximation \cite[Thm.~7.20]{Milne} apply these
open conditions to a positive rational number,
requiring valuation one at a fresh prime. Clear
denominators by a square. Openness of the square
classes follows from the argument in
Lemma~\ref{lem:globalize}.
Put
\[
                  k^+=T(\sqrt h),\qquad k=k^+B.
\]
Every prime that ramifies in $B$ splits in $k/k^+$
at each place above it, since the local field then
contains $\sqrt{-d_0}$. Elsewhere unramified local
extensions stay unramified or split under base
extension. Thus $k$ satisfies all the conventions of
Section~\ref{sec:wild-auxiliary-tensor}. Every place
of residue characteristic at most $M$ is split and
there is a split place $w$ with $k_w=K$.

Suppose the list contains an entry $a$ of rank
$d>1$. Apply Corollary~\ref{cor:wt-end} in the
form proved by Proposition~\ref{prop:wt-no-stop}.
Over $k$ obtain the auxiliary $Q,Y$ at $w$ for $a$.
We need no global realization of the rest of the
list. Apply Lemma~\ref{rank:clean} to $Q,Y$ alone,
with $R=\{w\}$, $S$ empty, no disjointness
constraint and $C=N^2$. Follow one prolongation of
$w$. Each step on completions is trivial or cyclic
of the indicated prime degree. Delete the trivial
steps and write $B_*$ for the composite on supports.
By Lemma~\ref{lem:B} and strong cyclic lifting, the
support of the lifted $Q$ at the last completion is
$B_*\{a\}$ twisted by the pullback of the initial
unramified twist, together with $N-d$ lines.

Suppose $B_*\{a\}$ still consists of one entry
of rank $d$. Denote the resulting rank-$d$ entry
in the lifted $Q$ by $b$. If $s\nmid d$, every
prime dividing $d$ divides the final residue
cardinality minus one. The lemma of
Section~\ref{tame:filtration} gives $b$ a nontrivial
self-twist, contrary to Lemma~\ref{rank:clean}.
If $s\mid d$, the quotient rule at almost every
place persists under lifting, since both sides
are raised to the same residue degree there.

The entry $b$ has no nontrivial self-twist. By
\eqref{eq:wild-lines-exact} the lifted $Y$ has
exactly $(N-d)^2+1$ lines at the last completion.
Its remaining rank is
\[
        N^2-(N-d)^2-1=d(2N-d)-1\equiv-1\pmod s.
\]
Some nonlinear entry consequently has rank prime
to $s$, at most $N^2$. The same self-twist argument
for this entry again contradicts
Lemma~\ref{rank:clean}. Thus $B_*\{a\}$ contains
only entries of strictly smaller rank.

Apply these local steps to the entire list.
Additivity and preservation of degree imply that the
sum of squares of the ranks, counting occurrences,
strictly decreases. Indeed splitting any one integer
into two or more positive parts strictly decreases its
contribution. No rank exceeds $c_0$ in the new list.
The final global field is admissible and retains
all the required splitting conditions. We may
therefore repeat the argument there with the same
$M,N$ and the selected prolongation of $w$.

After
finitely many repetitions only characters remain.
For each take its unit restriction extended by one
on a uniformizer. The compositum of the finite abelian
extensions cut out by these characters kills the
restrictions by norm pullback. Refine it into prime
steps. The Galois closure over $K$ has solvable
Galois group by \cite[Cor.~7.59]{Milne}. Refine
its subgroup fixing the last field by a composition
series to append prime cyclic steps up to the closure.
Pullback by norms preserves unramified characters
since norms preserve units. This gives the required
Galois endpoint.
\end{proof}

\begin{corollary}\label{cor:wt-llc}
Under the same hypotheses and those of the regular
representation construction and the local quotient
and uniqueness arguments, one obtains all the
conclusions of Theorem~\ref{th:llc}.
\end{corollary}
\begin{proof}
Use Theorem~\ref{th:wt-stop} in Theorem~\ref{th:tower},
using Proposition~\ref{prop:multiple} for the good
places. The finite tests and the regular representation
give the supercuspidal bijection with the rank,
determinant, dual, twist and pair identities of
Theorem~\ref{th:sim}. The character normalization is
that of Lemma~\ref{lem:art} and Proposition~\ref{prop:tate}.
Take this map from irreducible Weil classes to
supercuspidal classes as $\pi^0$ at the beginning of
the proof of Theorem~\ref{th:llc}.

Its inverse is
$\operatorname{rec}_K$ on supercuspidals. Here only
the finite construction in Theorem~\ref{th:sim}
through removal of the scalar is used. Surjectivity follows from
the regular tests of Theorem~\ref{th:tower} and the termination
just proved.
From the segment and Langlands classifications onward
that proof uses only these properties and the stated
local results. In particular surjectivity is now
available in all smaller ranks for the converse
argument. The assertions on transport and rank zero follow
as there.
\end{proof}

\paperpart{Strict polygons and crystalline components}\label{part:polygons}

\section{A component argument for strict polygons}
\label{sec:strict-poly}

\sectionopening{In this section, we prove the strict case of the
crystalline component assertion of Section~\ref{sec:aux-cyclic}. We
follow the argument of Dieulefait and Freitas~\cite[Thm.~1.2]{DF} in
the case required for Theorem~\ref{th:pd-strict}.}

We return to $(\mathrm C_0)$. This section gives
the details of the local argument needed here. The
method of using integral Frobenius matrices, varying
the reduced lattices, then approximating the de Rham
flags at a finite chain of intervals, is due to
Dieulefait and Freitas \cite[\S\S3--6]{DF}. We
explain the argument in the regular case. The
normalization of exterior powers will allow us to
use the strict polygon inequalities only at our two
original points. No assertion on constancy of
contacts in families is needed.

\subsection{Hodge--Tate weights and discs of lifts with a chosen basis}

\sectionopening{In this subsection, we describe the lifts with chosen
bases and the analytic discs on which they vary. We use the
intersections in Lemma~\ref{lem:pd-inter} to compare irreducible
components.}

Throughout Sections~\ref{sec:strict-poly} and~\ref{sec:grp21}
write $p$ for the coefficient prime, which may equal $2$.
Let $K/\Q_p$ be finite
with maximal unramified subfield $K_0$. Take two
crystalline representations of $G_K$ of dimension
$n\ge1$ over a finite extension $E/\Q_p$. The
zero representation in rank zero has a single
point for the unique choice of basis and needs no comparison. Enlarge $E$
to contain a normal closure of $K$. For each
embedding $\sigma$ of $K$ in $\overline{\Q}_p$
we have the same increasing list of distinct
Hodge--Tate weights for both representations.

Use
weight $-1$ on the cyclotomic character. Assume
the strict interior inequalities $H(d)<N(d)$ of
Lemma~\ref{lem:aux-contact} for each. We can take
all the weights positive by a common Tate twist.
Indeed the twist shifts every slope and every
weight by the same integer. Over a field killing
the reduction of the twist, twisting gives mutually
inverse maps of lifting problems with a chosen basis with the
two corresponding Hodge types, by the crystalline
tensor rule. We can always make this finite field
change at the end.

Write $C=\widehat{\overline{\Q}}_p$. A factor in
a period ring tensored with $E$ will be indexed
by an embedding $\tau:E\hookrightarrow C$ on the
coefficient side. Its list is
\[
        h_{\tau,1}<\cdots<h_{\tau,n},\qquad
        h_{\tau,i}=h_{\tau^{-1}|_K,i}^{\,K},
        \qquad a_{\tau,d}=\sum_{i\le d}h_{\tau,i}.
\]
Here $h^K$ denotes the original list after twisting.
The inverse is well defined on $K$ since
$\tau(E)$ contains $K$. For example the factor
of $K\otimes E$ indexed by $\sigma$ survives in
this factor of $C\otimes E$ precisely when
$\tau\sigma$ is the inclusion. The lists repeat
under coefficient extension. Put $a_{\tau,0}=0$
and $m=n\max_\tau h_{\tau,n}$.

We give some details about the one-variable
rings used to pass from periods to components.
Write $E\langle z\rangle$ for series with
coefficients tending to zero, with the maximum
coefficient norm. In the closed unit disc take
finitely many disjoint open discs with centers
$c_i\in\OO_E$ of a common radius $|\eta|<1$,
$\eta\in E^\times$, avoiding $0,1$. The list
can be empty. The ring for the complement is
\[
 R=E\langle z,W_1,\ldots,W_b\rangle
       \big/\big((z-c_i)W_i-\eta\big)_{1\le i\le b}.
\]
Take the completed quotient, equivalently the
quotient by the closure of the displayed relations.
Its points in finite extensions include all $z$
with $|z|\le1$ and $|z-c_i|\ge|\eta|$, with
the indicated values of $W_i$.

\begin{lemma}\label{lem:pd-disc}
The ring $R$ is a domain after any finite
extension of coefficients. Its norm is detected
by evaluation at points in finite extensions.
The analogous normal form below holds also with
complete coefficients in $C$.
\end{lemma}
\begin{proof}
Every element can be expressed as
\[
               f(z)+\sum_i g_i(W_i),
      \qquad g_i(0)=0,
\]
with convergent restricted series. For polynomials
use $zW_i=c_iW_i+\eta$ and
$W_iW_j=\eta(W_i-W_j)/(c_i-c_j)$ for $i\ne j$.
All coefficients of these reductions have norm
at most one, so the reduction extends to series.

Scale a nonzero expression to have largest
coefficient of norm one. If $f$ has nonzero
reduction, specialize $z$ at a residue away from
the centers and the roots of that reduction.
Otherwise select $i$ for which $g_i$ has nonzero
reduction. Put $z=c_i+\eta u$ with $|u|=1$.
For $|c_j-c_i|>|\eta|$ the variable $W_j$
reduces to zero. The remaining variables reduce
to the reciprocals of $u-(c_j-c_i)/\eta$ in the
residue field. The poles are distinct since the
discs are disjoint.

At $u=0$ the term from $g_i$
has a pole, so the resulting rational function is
nonzero. Choose a residue avoiding all the poles
and zeros. All choices can be made over a finite
residue extension. Thus some point attains the
largest coefficient norm. This proves uniqueness,
the norm assertion and the description after
scalar extension.

To prove integrality, for any allowed point $x$
over $C$ use the multiplicative seminorms given
on polynomials by
\[
       \left|\sum a_k(z-x)^k\right|_s
                    =\max_k |a_k|s^k,\qquad 0<s\le1.
\]
The highest index attaining the maximum in each
factor proves multiplicativity by considering
the sum of the two indices. On rational functions
substitute $W_i=\eta/(z-c_i)$. Their seminorms
are at most one on the generators, since
$|z-c_i|_s=\max(s,|x-c_i|)$. Thus the seminorms
extend to $R$, continuously in $s$ even down to
evaluation at $s=0$, by uniform approximation.

Between successive radii $|x-c_i|$, the logarithm
of the seminorm of a nonzero rational expression
with just these denominators is convex in $\log s$.
Indeed each denominator contributes an affine
function there and the numerator gives a maximum
of affine functions. The multiplicative convexity
inequality passes to uniform limits, including
zero endpoint values. If an element has seminorm
zero at $1$, this forces zero on the preceding
interval, then at its other endpoint by continuity.

Continuing through the finite list gives zero at
$x$. But at $1$ the seminorm is independent of
$x$ by integral translation. The point test shows
this one multiplicative seminorm has zero kernel,
as required. It need not be the quotient norm.
For example $W_i$ has seminorm $|\eta|$ at
radius one and quotient norm one.
\end{proof}

\begin{lemma}\label{lem:pd-inter}
Let $L/K$ be finite. Suppose over each of finitely
many rings $R$ as above we have a continuous
$G_L$-representation in $\GL_n(R)$ whose
specializations in finite extensions are crystalline
of the indicated pulled-back type. Assume that the
value at $1$ on each interval is isomorphic to the
value at $0$ on the next over some finite coefficient
extension. Then the two outside points lie after
restriction to a finite extension on one geometric
irreducible component with trivial reductions,
allowing any prescribed lattices and bases after
sufficient restriction.
\end{lemma}

\begin{proof}
Restrict to one finite extension $M/L$ on which
all the matrices belong to $1+p^2 M_n(R^\circ)$,
where $R^\circ$ is the unit ball. Enlarge
coefficients to contain all necessary embeddings of
$M$. The norm calculation proves that the same
containment persists. The image is compact and
pro-$p$, since at each finite congruence level it
is finite by compactness, and the successive
congruence quotients have exponent dividing $p$.
It is topologically finitely generated.

Indeed the
continuous homomorphisms to $\mathbb F_p$ inject
into those of $G_M$, a finite set by local class
field theory and finiteness of
$M^\times/(M^\times)^p$. The latter follows from
valuation, finite residue quotients and the
logarithm on sufficiently deep units. Choose a
finite list of elements on which every nonzero
such homomorphism is nonzero somewhere. If the
list generated a proper closed subgroup, in a
finite $p$-group quotient its image would lie in a
maximal proper subgroup, normal of index $p$ by
the normalizer property, a contradiction.

Substitute the entries of these generators minus
the identity into a formal power series ring over
$\OO_E$ in finitely many variables. The substitution
converges in $R^\circ$ and is continuous from the
maximal-ideal topology. Its image is therefore
compact, closed and homeomorphic to the quotient
by its kernel. It is a complete Noetherian local
algebra with residue field that of $E$. The
representation lands continuously in its general
linear group, since the generators and their
inverses do and it is closed.

The universal lifting
ring of the trivial reduction consequently maps
to $R^\circ$. After inverting $p$ the map factors
through the crystalline quotient for the specified
weights. Indeed this holds after each evaluation by
\cite[Thm.~1.2.2, p.~7]{KisICM}, with trivial inertial type
and the covariant convention of \cite[\S\S1.1.1--1.1.3, pp.~4--5]{KisICM}.
These
evaluations detect zero by Lemma~\ref{lem:pd-disc}.
The Hodge type is regular and we have imposed no
determinant condition. By that lemma
$R\otimes_E\overline{\Q}_p$ is a domain, as the
filtered union of the domains for finite coefficient
extensions.

The image on spectra therefore lies
in one geometric irreducible component. The entire
crystalline generic fiber is formally smooth at
the characteristic-zero points in question
\cite[Thm.~3.3.8, p.~30]{KisDef}, \cite[\S1.4, pp.~25--26]{BLGGT},
using the dual and Tate twist of Section~\ref{sec:anyprime}
to convert the filtration convention. So the local rings at these points over finite extensions
are regular, hence domains, and the geometric local ring,
a filtered union of these along flat local injections, is
a domain. This gives uniqueness of the component at the
junctions. The change of lattices
and bases and the compatibility with restriction
proved in Lemma~\ref{lem:component-basis} apply
separately at every junction. Take a common extension
and apply transitivity.
\end{proof}

\subsection{Two period rings and a bounded linear correction}

\sectionopening{In this subsection, we compare the two period rings
and solve the required linear equation with a uniform bound. The
result gives the period comparison of Proposition~\ref{prop:pd-periods}.}

Put $\mathcal V=\OO_{C^\flat}$ for the valuation
ring of the tilt, with valuation $v(p^\flat)=1$,
using a compatible system of roots of $p$. Write
\[
 A_{\inf}=W(\mathcal V),\quad
 u=[p^\flat],\quad \xi=u-p,\quad
 B=B_{\rm cris}^+=A_{\rm cris}[1/p],\quad
 D^+=B_{\rm dR}^+,\quad J_a=D^+/t^a .
\]
Here $[\,]$ denotes Teichm\"uller lift, $t$ is the
logarithm period of a generator of $\Z_p(1)$,
and $\varphi$ is Witt Frobenius, so $\varphi(t)=pt$.
We recall the precise period theorems.

The tilt is
algebraically closed, the map
$\theta:A_{\inf}\to\OO_C$ given on Teichm\"uller
representatives by the sharp map is onto with
kernel $(\xi)$, and $D^+$ is a complete discrete
valuation ring with residue field $C$ in which
$t$ and $\xi$ each generate the maximal ideal
\cite[Thm.~4.3.5, Props.~4.4.2--4.4.3, 4.4.6
and 4.4.8, pp.~54--62]{BrCon}. We use the
$p$-adically completed divided power envelope
$A_{\rm cris}$ of $(\xi)$, the continuity of the Galois
action in its $p$-adic topology and the extension of Frobenius
\cite[Props.~9.1.2--9.1.3, Lemma~9.1.7, pp.~129--133]{BrCon}.
For the injectivity assertions we give direct proofs below.

\begin{lemma}\label{lem:pd-inclusion}
The natural map $A_{\rm cris}\to D^+$ is injective.
For each $a\ge1$ the induced map $B\to J_a$ is bounded
for the quotient norm from $A_{\inf}[1/p]$.
\end{lemma}
\begin{proof}
We give the injectivity argument omitted in \cite[p.~129]{BrCon}.
For $a\ge1$ the ring $A_{\inf}/(\xi^a)$ is $p$-adically complete
and $p$-torsion free by its finite filtration with quotients
$\OO_C$, since $\xi$ is a non-zero-divisor. In particular
\[
 J_a=(A_{\inf}/(\xi^a))[1/p],\qquad
 A_{\inf}\cap \xi^a A_{\inf}[1/p]=\xi^a A_{\inf}.
\]
Modulo $\xi^a$ the divided powers of order at least $a$ vanish
and the remaining denominators divide $(a-1)!$. This gives
the bound and extends the map to the completion, compatibly
for every $a$.

Write an element in the kernel as
$\sum_{i\ge0}a_i\xi^i/i!$, with $a_i\in A_{\inf}$ tending to
zero $p$-adically. Such a presentation follows by writing
successive $p$-adic corrections as finite divided power sums
and collecting coefficients. For $n=p^k$ put
$P_n=\sum_{i<n}a_i\xi^i/i!$. Its image in $J_n$ vanishes, so
\[
 (n-1)!P_n\in \xi^n A_{\inf},\qquad
 P_n\in n\,\frac{\xi^n}{n!}A_{\inf}\subset p^k A_{\rm cris}.
\]
Thus the partial sums converge to zero in $A_{\rm cris}$,
as required.
\end{proof}

\begin{lemma}\label{lem:pd-ramified}
Frobenius on $B$ is injective. For every finite $L/\Q_p$
with maximal unramified subfield $L_0$ the natural map
\[
             L\otimes_{L_0}B_{\rm cris}\longrightarrow B_{\rm dR}
\]
is injective, and $B_{\rm cris}^{G_L}=L_0$.
\end{lemma}
\begin{proof}
We give the injectivity arguments for
\cite[Thms.~9.1.5 and 9.1.8, pp.~131,133]{BrCon}.
On $A_{\inf}[1/p]$ and for real $s\ge1$ put
\[
 w_s\left(\sum_{i\gg-\infty}p^i[x_i]\right)
    =\min_{i:x_i\ne0}\{i+s v(x_i)\},\qquad |x|_s=p^{-w_s(x)} .
\]
Use $w_s(0)=+\infty$. On Witt vectors these are the norms of
Kedlaya~\cite[Lemma~4.1, pp.~19--21]{KedWitt} for the
perfect ring $\mathcal V$ with $x\mapsto p^{-s v(x)}$,
extended by inverting $p$. To check the valuation rule, when
adding terms with a common index $i$ factor out $p^i[y]$
with $y$ of least valuation among the digits. The resulting
Witt sum is integral. Thus every carry has strictly larger
weight than the least weight of these terms. This proves
the triangle inequality. For multiplication choose in each
factor the smallest index attaining the minimum. Their sum
is the first index at which a product of minimal weight can
occur, and only that pair contributes at minimal weight
there. Its residue after dividing out the common digit of
least valuation is nonzero. This proves multiplicativity,
since only finitely many indices can occur below a fixed
weight bound.

We have $w_s(\xi)=1$ and $w_s(\xi^j/j!)=j-v_p(j!)\ge0$.
Hence these norms extend to multiplicative seminorms on $B$,
uniformly in $s\ge1$, by $p$-adic approximation with finite
divided power sums. For each element their values depend
continuously on $s$ and satisfy the multiplicative convexity
inequality, first for Witt expansions by the displayed
minimum and then by uniform limits. Explicitly, if $s=(1-\lambda)s_0+\lambda s_1$
and $0<\lambda<1$, then
\[
 |x|_s\le |x|_{s_0}^{1-\lambda}|x|_{s_1}^{\lambda}.
\]
Indeed finite divided power sums with coefficients in $A_{\inf}$ have norm at most
one for every $s$. Differences in $p^N$ times this envelope
therefore have norm at most $p^{-N}$ uniformly, which justifies
the passage to the completion.

The seminorm at $s=1$ has zero kernel. In fact in the quotient
norm of $J_a$ one has
\[
                   \|x\bmod t^a\|\le p^a|x|_1 .
\]
For a nonzero digit take $b=\lfloor v(x_i)\rfloor$.
Then $[x_i]\in(p+\xi)^b A_{\inf}$. Modulo $\xi^a$, expanding
this power gives the estimate since
$i+b-(a-1)\ge i+v(x_i)-a$. Pass to sums and then to $B$
by Lemma~\ref{lem:pd-inclusion}. The assertion follows
from that lemma and separatedness of $D^+$. If $|x|_s=0$
at some $s>1$, multiplicative convexity gives zero throughout
$(1,s)$, hence also at $1$ by continuity. Thus every $w_s$
is a valuation on $B$. Since $|\varphi(x)|_1=|x|_p$,
where the subscript on the right denotes $s=p$, Frobenius
is injective.

Let $f$ be the Eisenstein polynomial of a uniformizer of
$L$ over $L_0$, of degree $e$. We claim that $B[X]/(f)$ is
a domain. For two nonzero polynomials of degree less than
$e$, each nonzero coefficient $c$ has $w_s(c)$ piecewise
affine with integer intercepts near $1$. Indeed approximate
$c$ by an element of $A_{\inf}[1/p]$ with error strictly
smaller than $|c|_1$ uniformly in $s$. Near $1$ the norms
then agree and only finitely many digits can minimize.
These valuations on $B$ restrict to $v_p$ on $L_0$, since
a nonzero unramified Witt digit has tilt valuation zero.
Choose a common $s$ there so that in each polynomial
the minimum of $w_s(c_i)+i/e$ is attained only once.
This is possible since $0\le i<e$ gives distinct fractional
parts of the intercepts. The product has a unique term of
least weight before collecting terms. On reducing by $f$,
the constant coefficient in the substitution for $X^e$
has weight one and all other terms have larger weight.
Thus a unique term of least weight survives, proving the
claim. After inverting $B\setminus\{0\}$ the source is
a finite-dimensional domain over a field, hence a field.
The original free $B$-module injects into this localization.
Evaluation at the uniformizer in $B_{\rm dR}$ is therefore
injective, also after inverting $t$.

Finally $B_{\rm dR}^{G_L}=L$ by
\cite[Thm.~4.4.13, p.~64]{BrCon}. The injection just
proved gives $L\cap B_{\rm cris}=L_0$ by expanding in
the power basis, which proves the invariant assertion.
\end{proof}

It follows that $B$ is a Banach algebra for the norm of the
integral lattice $A_{\rm cris}$.
For each integer $a\ge1$ we use the fundamental
exact sequence
\begin{equation}\label{eq:pd-fund}
  0\longrightarrow\Q_p t^a\longrightarrow
       B^{\varphi=p^a}\longrightarrow J_a
                         \longrightarrow0
\end{equation}
as recalled in \cite[\S1.1, p.~3]{BSPris}. Indeed Fontaine's
theorem \cite[Th\'eor\`eme~5.3.7(ii), pp.~100--101]{FontPer}
gives a surjection
\[
 p^{-a}\varphi-1:\operatorname{Fil}^a B\longrightarrow B
 \quad\text{with kernel }\Q_p t^a .
\]
Lift $x\in J_a$ to $b\in A_{\inf}[1/p]$ by the quotient
description in Lemma~\ref{lem:pd-inclusion}. Choose
$c\in\operatorname{Fil}^a B$ with
$(p^{-a}\varphi-1)c=(p^{-a}\varphi-1)b$.
Then $b-c$ lifts $x$ and has Frobenius eigenvalue $p^a$.
The kernel in \eqref{eq:pd-fund} is exactly the displayed kernel,
since $\operatorname{Fil}^a B=B\cap t^a D^+$.
We also use the density of $\overline{\Q}_p$
inside $D^+$ for the inverse limit of these
quotient topologies \cite[Th\'eor\`eme~1(iii),
p.~103]{ColDens}. This is the induced period
topology on the algebraic numbers.

For $R$ as above, or simply $E$, put
\[
    B_R=B\widehat\otimes_{\Q_p}R,\qquad
    D_R=\varprojlim_a(J_a\widehat\otimes_{\Q_p}R).
\]
Use the completed projective tensor product and
let $\varphi$ and Galois act only on periods.
We will use
\begin{equation}\label{eq:pd-int}
 B_R\hookrightarrow D_R,\qquad
 D_R/t^aD_R=J_a\widehat\otimes R,\qquad
 (B_R[1/t])^{\varphi=1}\cap D_R=R.
\end{equation}
For clarity, the relevant Banach exact sequences
split boundedly as vector spaces. Replace norms
by equivalent norms with nonzero values in
$p^\Z$. A basis of the unit ball modulo $p$ lifts
to a basis in the sense of unique sums with
coefficients tending to zero, by successive
reduction and completeness.

In a continuous
surjection bounded lifts of those basis vectors
exist by the open mapping theorem and give a
bounded section. One can also see the bound
directly. By Baire's theorem the closure of the
image of some ball contains a neighborhood of
zero, since the target is a countable union of
such closures and each is an additive subgroup.

Successive approximation with errors decreasing
by a factor $p^{-1}$ then gives lifts in that
ball. In particular \eqref{eq:pd-fund} admits such
a section, since its middle space is closed.
Tensoring with $R$ amounts, in a basis as above,
to taking families tending to zero. This follows
on finite sums using the bounded coordinate
functionals and then by completion.

Consequently the injection can be tested on each
coordinate. The kernel of $J_{a+b}\to J_a$ is
$t^a J_b$ with bounded division by $t^a$, by the
same splitting argument. Taking inverse limits
after tensoring proves the quotient assertion
and completeness, including injectivity of $t$.
For a denominator $t^a$ in the intersection
assertion apply \eqref{eq:pd-fund} coordinatewise
to the numerator, increasing $a$ to at least one.
It is a scalar times $t^a$ on each coordinate
and scalar extraction is bounded for fixed $a$.
This proves \eqref{eq:pd-int}.

\begin{lemma}\label{lem:pd-fixed}
Let $L/\Q_p$ be finite with maximal unramified subfield $L_0$.
Then $B_{\rm cris}^{G_L}=L_0$. If a finite-dimensional
$\Q_p$-representation has an invariant basis over $B_{\rm cris}$,
so does every subquotient. Such a basis gives a de Rham basis
after extending scalars to $B_{\rm dR}$.
\end{lemma}
\begin{proof}
Write $A=B_{\rm cris}=B[1/t]$. The fixed field follows from
Lemma~\ref{lem:pd-ramified}. We give a second argument using
only the scalar intersection in \eqref{eq:pd-int}. By
\cite[Thm.~4.4.13, p.~64]{BrCon},
$A^{G_L}\subset B_{\rm dR}^{G_L}=L$. Hence $A^{G_L}$ is a
finite-dimensional $\Q_p$-algebra without zero divisors, thus
a field. Frobenius commutes with $G_L$ and restricts to a
unital endomorphism of this field, hence to an automorphism
of finite order $m$. Let $U/\Q_p$ be unramified of degree $m$,
embedded by Witt vectors in $B$. For $x\in A^{G_L}$ and $c\in U$,
\[
 y_c=\sum_{i=0}^{m-1}\varphi^i(c)\varphi^i(x)
        \in A^{\varphi=1}\cap D^+=\Q_p .
\]
Indeed the sum is fixed by cyclic permutation, its terms are
algebraic in $B_{\rm dR}$, and the equality is the scalar case
of \eqref{eq:pd-int}. Taking a $\Q_p$-basis $(c_j)$ of $U$,
the matrix $(\varphi^i(c_j))_{j,i}$ is invertible by separability.
Thus $x\in U\cap L\subset L_0$. The reverse inclusion follows
from the Witt embedding of $L_0$.

In an invariant basis over $A$, write the inclusion of a stable
subspace of dimension $d>0$ as a matrix $M$ with $d$ columns,
using a rational basis of the subspace. The inclusion splits
as a map of $A$-modules, so the maximal minors $a_i$ generate
the unit ideal by Cauchy--Binet. Choose $a_1\ne0$.
All minors transform by the same determinant character. Thus
$x_i=a_i/a_1\in B_{\rm dR}^{G_L}=L$ and each $x_i$ is integral
over $A$, being algebraic over $\Q_p$. From $\sum_i b_i a_i=1$
with $b_i\in A$ it follows that
\[
 a_1^{-1}=\sum_i b_i x_i
\]
is integral over $A$. Multiplying its monic equation of
degree $s$ by $a_1^{s-1}$ gives $a_1^{-1}\in A$.

Make the selected rows of $M$ the identity by a column
operation over $A$. All remaining entries are signed ratios
of minors by Cramer's rule, hence lie in $A^{G_L}=L_0$.
These columns give an invariant basis of the subspace
and the other coordinate vectors give one of the quotient.
The same bases over $B_{\rm dR}$ compute the de Rham invariants
by taking $G_L$-invariants coordinatewise.
\end{proof}

\proofstep{An interval of periods}
In $D_R$ use the idempotents of
$\overline{\Q}_p\otimes_{\Q_p} E$. In factor $\tau$
put $\Gamma_\tau=\diag(t^{h_{\tau,i}})_i$. Let
$R_0=E\langle z\rangle$. Suppose
\begin{equation}\label{eq:pd-P}
 P,\ t^mP^{-1}\in M_n(B_{R_0}),\qquad
    \varphi(P)=PD,\qquad
 D\in\GL_n(F_{\ur}\otimes_{\Q_p}R_0)
\end{equation}
for some finite unramified extension $F_{\ur}/\Q_p$.
In each factor require the $d$-minors of $P$ to
be divisible by $t^{a_{\tau,d}}$ in $D_{R_0}$,
and require the elementary divisor exponents
at $0,1$ to be exactly the given lists. The
associated lattice is
$\Lambda(P)=P^{-1}D_{R_0}^n$. At a point over
$E$ call it arithmetic if it is
$U^{-1}\Gamma^{-1}D_E^n$ with
$U\in\GL_n(\overline{\Q}_p\otimes_{\Q_p} E)$.

\begin{lemma}\label{lem:pd-pivot}
On a domain of Lemma~\ref{lem:pd-disc}, after finite
coefficient extension, one has
$P=L\Gamma U$ with $L,U\in\GL_n(D_R)$.
At $z=0,1$ one may prescribe $U$ to be any
invertible right factors giving the respective
endpoint lattices.
\end{lemma}
\begin{proof}
First multiply on the left and right by constant
matrices in $\GL_n(\Q_p)$ so that every leading
$d$-minor, divided by $t^{a_{\tau,d}}$, is
nonzero modulo $t$ at both endpoints in each
factor. The minor bounds and Cauchy--Binet make
each such test polynomial in the two matrices.
It is a nonzero polynomial since permutations
can put a minor attaining the bound in the
leading position. Avoid their finitely many
zero loci using infinitude of $\Q_p$.

Each normalized leading minor modulo $t$ is a
restricted series over $C$. We justify removing
its zeros. Scale such a nonzero series to have
norm one and leading unit coefficient one at the
largest index $b$ attaining that norm. Its
truncation $P_0$ through degree $b$ is monic and
the tail has norm strictly less than one.
Division by $P_0$ on polynomials has quotient and
remainder of norm bounded by the given norm,
so extends to restricted series.

Correcting the
divisor by the tail gives division by the series
itself. Indeed redivide the error, the negative
of the tail times the quotient, which shrinks by
a fixed factor each time. Dividing $z^b$ yields
a quotient of norm distance less than one from
$1$ and a remainder of degree less than $b$.
Thus the series is a unit times a monic polynomial
of degree $b$ with integral coefficients.

Take tiny open discs of one common radius
$|\eta|$ with $\eta$ a power of $p$ around
algebraic approximations to these finitely many
roots, close enough to contain the roots. Include
all conjugates, removing repetitions. The radius
can be chosen to retain $0,1$ since the original
roots avoid these points, and distances of
algebraic centers to them are unchanged by
conjugation. Enlarge $E$ to contain the centers.

In each coefficient factor, $z-\alpha$ for a root
$\alpha$ in the disc about $c_i$ is now invertible
by expanding in $(\alpha-c_i)W_i/\eta$, of norm
strictly less than one. Here reduction modulo $t$
on that factor gives precisely the ring of
Lemma~\ref{lem:pd-disc} with coefficients in $C$
through the given embedding, by its normal form.
The normalized leading minors are therefore units
modulo $t$, hence units in the corresponding
factors of $D_R$.

The first pivot is $t^{h_{\tau,1}}$ times a unit
and divides all entries. After elimination each
minor of the remaining block is the corresponding
bordered minor divided by the pivot. Induction
gives the asserted factorization and we absorb
the initial constant matrices back into the outside
factors. At endpoint $e=0,1$ multiply the right
factor on the left by $B_e=U_eU(e)^{-1}$ for the
desired $U_e$. Equality of lattices says
$\Gamma B_e\Gamma^{-1}$ is integral invertible.

Thus $B(z)=(1-z)B_0+zB_1$ and
$\Gamma B(z)\Gamma^{-1}$ are integral. Their
common determinant modulo $t$ is a polynomial
nonzero at $0,1$. Its extra roots can be included
in the original removal, since the endpoint
values were computed using only the pivots there.
Then $B$ is invertible, and replacing $U$ by $BU$
and $L$ by $L\Gamma B^{-1}\Gamma^{-1}$ proves
the claim.
\end{proof}

\begin{lemma}\label{lem:pd-correct}
In this factorization replace $U$ by any
$V\in\GL_n(D_R)$ sufficiently close modulo $t^m$,
in the quotient Banach norm. There is a matrix
$F\in\GL_n(B_R[1/t])$ fixed by $\varphi$ such that
\[
                 \Lambda(FP)=V^{-1}\Gamma^{-1}D_R^n .
\]
\end{lemma}
\begin{proof}
Put $\mathcal M=M_n(D_R)$ and denote by brackets
the class modulo $\mathcal M$. Use the space of
principal parts
\[
       W=(\mathcal M\Gamma^{-1})/\mathcal M
                  \ \subset\ t^{-m}\mathcal M/\mathcal M .
\]
It is closed. With common denominator $t^m$ the
numerator in column $i$ at $\tau$ must be divisible
by $t^{m-h_{\tau,i}}$, the kernel of a bounded
projection.

Construct a bounded $\Q_p$-linear map
$S$ from $W$ to Frobenius-fixed matrices in
$t^{-m}M_n(B_R)$ with
\[
                       [S(w)L]=w.
\]
Indeed right multiply the principal part by $L^{-1}$,
lift its numerator modulo $t^m$ using the bounded
section of \eqref{eq:pd-fund} with $a=m$, and
divide by $t^m$. Consequently $S(w)L\Gamma$ and
$S(w)P$ are integral over $D_R$.

The endomorphism $T_V(w)=[S(w)PV^{-1}\Gamma^{-1}]$
of $W$ is the identity at $V=U$. It varies
continuously in operator norm with $V\bmod t^m$.
Indeed to know $S(w)P\bmod t^m$ one computes
$t^mS(w)P\bmod t^{2m}$ and divides on the kernel
of reduction modulo $t^m$, a bounded operation.
The rest is multiplication in the Banach quotient,
with inversion continuous on the units. For $V$
sufficiently close the geometric series gives a
uniformly bounded inverse. Set
\[
 F=1-S\bigl(T_V^{-1}([PV^{-1}\Gamma^{-1}])\bigr).
\]
Then $FPV^{-1}\Gamma^{-1}$ is integral and $F$
approaches $1$ in $t^{-m}M_n(B_R)$ as
$V\bmod t^m$ approaches $U\bmod t^m$.

The determinant of $PV^{-1}\Gamma^{-1}$ is a
unit of $D_R$ by the original factorization,
so $\det F\in D_R$. It is Frobenius-fixed and
therefore belongs to $R$ by \eqref{eq:pd-int}.
With denominator $t^{nm}$ scalar extraction is
bounded, so $\det F$ is close to $1$ in $R$ and
is a unit. The adjugate now proves invertibility
both of $F$ over $B_R[1/t]$ and of the integral
product over $D_R$. This gives the stated lattice.
\end{proof}

\begin{proposition}\label{prop:pd-periods}
Consider finitely many consecutive intervals of
periods as in \eqref{eq:pd-P}, with the minor and
endpoint requirements stated there. At each
junction suppose
\[
 P_{\rm next}(0)=aP_{\rm prev}(1)b,\qquad
 a\in\GL_n(E),\qquad b\in\GL_n(F_{\ur}\otimes E).
\]
Suppose the two outside lattices are arithmetic.
Then the two outside representations given on a
sufficiently small open subgroup by
$P_*g(P_*)^{-1}$ are crystalline and connected
in the sense of Lemma~\ref{lem:pd-inter}.
\end{proposition}
\begin{proof}
At each junction choose one right factor $U_*$
for the preceding endpoint.

Use $U_*b$ at the
next endpoint, which gives its lattice by the
displayed equality. At the two outside endpoints
choose the algebraic right factors in the definition
of arithmeticity. Lemma~\ref{lem:pd-pivot} realizes
all choices, taking common coefficient extensions.
By the density theorem cited above and density of
finite tensors, approximate each $U$ modulo $t^m$
by a matrix $V$ over $\overline{\Q}_p\otimes R$.
At each internal junction approximate $U_*$ just
once in $\overline{\Q}_p\otimes E$, using the
same approximation times $b$ on the next side.

Preserve the two outside choices exactly. If $V_0(z)$ is
the approximation and $A_0,A_1$ are the required endpoint
values, put
\[
 V(z)=V_0(z)+(1-z)(A_0-V_0(0))+z(A_1-V_0(1)).
\]
The endpoint values are now exact. The error stays arbitrarily
small in the quotient norm since evaluation is bounded,
$z,1-z$ have norm at most one and there are finitely many
intervals. At a common endpoint we use one approximation and
its product with $b$, since a nonzero algebraic error can
have arbitrarily small $p$-adic norm but has $t$-order zero.
In particular $V$ remains invertible modulo $t$,
hence over $D_R$. All algebraic coefficients on
the period side lie in a common finite extension
$L/\Q_p$ containing $K,F_{\ur}$ and all conjugates
of $E$.

Use Lemma~\ref{lem:pd-correct} and write
$P'=FP$. Then $\varphi(P')=P'D$ and
$\Lambda(P')=V^{-1}\Gamma^{-1}D_R^n$.
The group $G_L$ fixes $V$ and the corresponding
idempotents, and $g(t)/t$ is a unit, so this
lattice is stable. Therefore
\[
                  r(g)=P'g(P')^{-1}
\]
preserves the standard lattice, since
\[
 r(g)D_R^n=P'g(\Lambda(P'))=P'\Lambda(P')=D_R^n .
\]
It is Frobenius-fixed since $g(D)=D$. By
\eqref{eq:pd-int} both $r(g)$ and its inverse have entries in
$R$. Thus $r(gh)=r(g)g(r(h))=r(g)r(h)$.
Moreover $F\in t^{-m}M_n(B_R)$ and $\det F\in R^\times$.
The adjugate formula and \eqref{eq:pd-P} give
\[
 P'\in t^{-m}M_n(B_R),\qquad
 (P')^{-1}\in t^{-nm}M_n(B_R).
\]
The Galois action is continuous on $B$
and preserves its integral lattice, hence is
continuous on vectors after completed tensor
product, by approximation with finite sums.
Thus $t^{(n+1)m}r(g)$ varies continuously in $M_n(B_R)$,
since $g(t)/t$ is the continuous cyclotomic character.
Bounded scalar extraction with this fixed denominator
proves continuity of $r$.

At each finite-extension point the columns of
$P'$ are invariant and form a basis over
$B_{\rm cris}=B[1/t]$ with the specialized
coefficients. Lemma~\ref{lem:pd-fixed} shows that they
give bases of the crystalline and de Rham invariants over
$L_0$ and $L$, respectively, with coefficients. Indeed
the Galois action is trivial on the coefficient field, so
invariants commute with this finite scalar extension.
In that basis, with $E'$ the coefficient field of
the point, the filtration is
\[
    \mathrm{Fil}^j=\{x\in (L\otimes_{\Q_p}E')^n:
                 P'x\in t^j(D^+\otimes_{\Q_p}E')^n\}.
\]
This is precisely membership in $t^j\Lambda(P')$.

The specialized $V$ is
invertible over the tensor product of $L$ with
the coefficient field of the point. Indeed it is
so after scalar extension from $L$ to $C$ by
reduction modulo $t$. Every nonzero algebraic
coordinate has $t$-order zero in its factor.
Consequently in $V$-coordinates the filtration
just sets the entries with $h_{\tau,i}<j$ equal
to zero. For an embedding $\sigma'$ of $L$ use a
coefficient embedding extending the inverse of
$\sigma'$ on its image, after extending coefficients
if necessary. Its inverse on $K$ is $\sigma'|_K$.
Thus these are exactly the pulled-back embeddings.

At a junction we have
$D_{\rm next}=b^{-1}D_{\rm prev}\varphi(b)$
at the two endpoints by \eqref{eq:pd-P}. Our simultaneous
choice gives
$\Lambda(P'_{\rm next})=b^{-1}\Lambda(P'_{\rm prev})$.
It follows that $P'_{\rm next}(P'_{\rm prev}b)^{-1}$ and its
$P'_{\rm next}(P'_{\rm prev}b)^{-1}$ and its
inverse are integral over $D_E$. They are
Frobenius-fixed by this equality of Frobenius
matrices, so their entries lie in $E$. This
is a constant change of basis between the two
representations since $G_L$ fixes $b$. The same
argument with $b=1$ compares $P'$ and $P$ at
each outside endpoint. Apply
Lemma~\ref{lem:pd-inter}.
\end{proof}

\subsection{Recovering periods from integral matrices}

\sectionopening{In this subsection, we recover the periods from the
integral matrices of Proposition~\ref{prop:pd-periods}. We control
convergence by the iteration in Proposition~\ref{prop:pd-dwork}.}

We construct intervals to which
Proposition~\ref{prop:pd-periods} applies. The next
argument is the normalized Frobenius iteration
of \cite[\S4]{DF}. Let $\pi$ be a uniformizer
of $E$, $e$ its ramification index and $f$ its
residue degree. Take $f\ge2$ by an initial
unramified extension, before choosing bases.
Put
\[
       A=A_{\inf}\otimes_{\Z_p}\OO_E,\qquad
       \mathcal W=W(C^\flat)\otimes_{\Z_p}\OO_E .
\]
Index the $f$ embeddings of the maximal unramified
subextension of $E$ by $j\bmod f$, in Frobenius
order. The corresponding factors $A_j$ are obtained
by adjoining $\pi$ with the transported Eisenstein
polynomial to $A_{\inf}$.

In particular they are
$\pi$-adically complete local domains with quotient
modulo $\pi$ equal to $\mathcal V$. Indeed they
embed in the corresponding complete discrete
valuation ring factors of $\mathcal W$ and the
reduced maps are injective. Here reduction will
always mean modulo $\pi$, unless indicated
otherwise. Frobenius fixes the coefficient field
and takes factor $j-1$ to factor $j$.

For integral coefficient rings use restricted
power series for the $\pi$-adic topology. Inside
$A\langle z\rangle$ use the subring $\mathcal G(z)$
of expressions
\begin{equation}\label{eq:pd-good}
        a=a_0+[d]a_+,\qquad
        a_0\in(W(k')\otimes_{\Z_p}\OO_E)\langle z\rangle,
       \quad a_+\in A\langle z\rangle,\quad
                  0<v(d)<\infty .
\end{equation}
Here $k'$ can be any finite subfield of the residue
field $\overline{\mathbb F}_p$ of $\mathcal V$
containing the residue field of $E$. Thus $a_0$
is determined by residue specialization on the
tilt. Denote it by $\operatorname{sp}(a)$. Use
$\mathcal G$ for the constants.

For finitely many
expressions one common $k'$ and one $d$ of least
valuation suffice, which proves the subring
claim. The subring is preserved by Frobenius.
It is saturated for $\pi$. If $\pi\mid a$, then
$\pi\mid a_0$ in its smaller ring by specialization
and reduction. Then $\pi\mid a_+$ by regularity of
$[d]$ modulo $\pi$. It is also closed under
inverses of ambient units.

Indeed $a_0$ for a
unit is already invertible in its smaller ring,
by reducing to the polynomial unit test in a
product of fields and using completeness. Use
$a^{-1}-a_0^{-1}=-[d]a^{-1}a_+a_0^{-1}$.
The idempotents indexing $j$ belong to the
subring. It maps onto $\prod_j\mathcal V[z]$
by reduction. For each coefficient lift its
residue first and then add the Teichm\"uller
lift of the difference, which has positive
valuation if nonzero.

For a coefficient embedding $\tau$ above $j$
choose $y_\tau\in\mathcal V$ with
$y_\tau^\sharp=\tau(\pi)$, so $v(y_\tau)=1/e$.
In $\mathcal G_j$ set
$\xi_\tau=[y_\tau]-\pi$. Write
$\theta_\tau:A_j\to\OO_C$ for $\theta$ with
coefficients evaluated by $\tau$. It maps
$\mathcal G_j$ onto $\OO_C$, by the same residue
argument using compatible roots for the difference.
Moreover
\begin{equation}\label{eq:pd-primes}
       \ker\theta_\tau=(\xi_\tau),\qquad
       \xi\in\mathcal G_j^\times\prod_{\tau\mid j}\xi_\tau .
\end{equation}
In fact modulo $\pi$ the kernel of the map to
$\OO_C/\tau(\pi)$ is the ideal of valuations
at least $1/e$. For an element of the kernel
subtract a multiple of $\xi_\tau$ and divide
the remainder by $\pi$.

Iteration in the complete
ring proves the first equality. These are distinct
prime factors since at $\tau'\ne\tau$ the value
is $\tau(\pi)-\tau'(\pi)\ne0$. They all divide
$\xi$ and the quotient by their product has
valuation zero modulo $\pi$, hence is a unit.
Division of elements of $\mathcal G_j$ by
$\xi_\tau$ when possible in $A_j$ stays in
$\mathcal G_j$, since $[y_\tau]A_j$ is contained
in it and it is $\pi$-saturated. This also puts
the unit in \eqref{eq:pd-primes} in the specified
ring. In a de Rham factor $\tau$, precisely its
own $\xi_\tau$ has order one, the others having
order zero.

\begin{lemma}\label{lem:pd-triv}
Let $C_1\in M_n(A\langle z\rangle)$ have reduction
$\bar C_1$. Suppose
\[
  \varphi(\bar N)=\bar N\bar C_1,\quad
   \bar N\in M_n\Big(\prod_j\mathcal V[z]\Big),
               \qquad \det\bar N_j\in(C^\flat)^\times .
\]
There is a lift $N$ solving $\varphi(N)=NC_1$
over $A\langle z\rangle$ and invertible over
$\mathcal W\langle z\rangle$. Every solution
invertible over the latter ring has entries in
$A\langle z\rangle$. Two invertible solutions
differ on the left by a matrix in
$\GL_n(\OO_E\langle z\rangle)$.
\end{lemma}
\begin{proof}
To lift one more power of $\pi$ we must solve
$\varphi(X)-X\bar C_1=Y$ modulo $\pi$, with
integral polynomial $Y$ the negative normalized
error.

Over $\prod_j C^\flat[z]$ substitute
$X=Z\bar N$, which is allowed because the
determinants are nonzero constants. Solve
$\varphi(Z)-Z=Y\varphi(\bar N)^{-1}$ one
coefficient at a time. Going around the cycle
reduces this to $x^{p^f}-x=b$ in the algebraically
closed tilt. If the least coefficient valuation of
$X$ were $s<0$, that of $\varphi(X)$ would be
$ps<s$, impossible for $X\bar C_1+Y$. Thus the
correction is integral. Iterate and use completeness,
including for the inverse over
$\mathcal W\langle z\rangle$.

Two invertible solutions have Frobenius-fixed
left ratio with fixed inverse. The fixed ring is
$\OO_E\langle z\rangle$, by taking a $\Z_p$-basis
of $\OO_E$ and using the Witt expansions. An
arbitrary invertible solution has integral
reduction by the same valuation argument with
$Y=0$. Its reduction satisfies the determinant
condition. Comparing with the lift of that
reduction proves integrality also in this case.
The argument for constants is identical.
\end{proof}

\begin{proposition}\label{prop:pd-dwork}
Suppose $C_1$ has entries in $\mathcal G(z)$,
has a solution $N$ as in Lemma~\ref{lem:pd-triv}
and satisfies
\[
                (\det C_1)c=(-\xi)^m,\qquad
                             c\in\mathcal G(z).
\]
Put $D=\operatorname{sp}(C_1)$ and, for any
square matrix $H$, write
$H_{[r]}=H\varphi(H)\cdots\varphi^{r-1}(H)$.
Then
\begin{equation}\label{eq:pd-limit}
       P=\lim_{r\to\infty}\varphi^r(N)D_{[r]}^{-1}
\end{equation}
satisfies the displayed conditions in \eqref{eq:pd-P}.
Over $D_{R_0}$ the
matrices $P$ and $C_1$ differ by invertible
multiplication on the left and right.
\end{proposition}
\begin{proof}
The determinant of $D$ divides $p^m$ in the
specialized integral coefficient ring. Thus it
has the required inverse over $F_{\ur}\otimes R_0$
with $F_{\ur}=W(k')[1/p]$.

Passing to
$A_{\rm cris}$, the element
$\varphi^r([d])=[d^{p^r}]$ is divisible by
$u^{\lfloor p^rv(d)\rfloor}$. In $(p+\xi)^b$
the term containing $\xi^i$ has $p$-divisibility
at least $b-i+\lfloor i/p\rfloor$ by divided
powers. By \eqref{eq:pd-good}, it follows that
$\varphi^r(C_1-D)$ has $p$-divisibility at least
$\delta p^r-O(1)$ for some $\delta>0$, uniformly
in the restricted series. For
$Q_r=(C_1)_{[r]}D_{[r]}^{-1}$ we have
\[
       Q_{r+1}-Q_r=(C_1)_{[r]}
                  \varphi^r(C_1-D)D_{[r+1]}^{-1}.
\]
The last inverse has denominator dividing $p^{(r+1)m}$.
This gives convergence in $M_n(B_{R_0})$.
With $Q$ the limit we obtain
\[
           P=NQ=NC_1\varphi(Q)D^{-1},
           \qquad \varphi(P)=PD,
\]
by the Frobenius equation for $N$.

To check the inverse and the elementary divisors,
take $b\in A_{\inf}$ solving
$\varphi(b)=-\xi b$, with nonzero reduction.
Lemma~\ref{lem:pd-triv} in rank one over $\Q_p$
gives this starting with a $(p-1)$-st root of
$-p^\flat$. The same convergence gives
\[
   b_*=\lim_r p^{-r}\varphi^r(b)
            =b\prod_{i\ge0}\big(1-\varphi^i(u)/p\big).
\]
The factors are nonzero in the domain $B$ since
their reductions before division by $p$ are
nonzero in $A_{\inf}/p$. The tail is a unit by
the preceding estimate, so $b_*\ne0$. Also
$\theta(b_*)=0$ and $\varphi(b_*)=p b_*$,
whence $b_*\in\Q_p^\times t$ by
\eqref{eq:pd-fund}.

The scalar $y=b^m/\det N$ belongs to
$\mathcal W\langle z\rangle^\times$ and
$\varphi(y)=yc$, so it belongs to
$A\langle z\rangle$ by Lemma~\ref{lem:pd-triv}.
Put $c_0=\operatorname{sp}(c)$ and form
$P_c=yQ_c$ by the same iteration with $c,c_0$.
Since $(\det D)c_0=p^m$, taking determinants in
the approximants proves
\[
             \det(P) P_c=b_*^m .
\]
The adjugate gives $t^mP^{-1}\in M_n(B_{R_0})$.
In the last identity replace $P$ by
$NC_1\varphi(Q)D^{-1}$ and $P_c$ by
$yc\varphi(Q_c)c_0^{-1}$. The middle factors
contribute $(-\xi)^m$. In $D_{R_0}$ both
$b_*$ and $\xi$ generate $(t)$, with $t$ regular.
After cancellation all the remaining factors
must be units. Thus both $N$ and
$\varphi(Q)D^{-1}$ are invertible over $D_{R_0}$,
as claimed.
\end{proof}

There is a useful change of basis rule. For
$U\in\GL_n(\mathcal G(z))$ replace
$C_1,N$ by $U^{-1}C_1\varphi(U),NU$.
Then $P$ is replaced by $P\operatorname{sp}(U)$.
Indeed, writing $U_0=\operatorname{sp}(U)$,
the new approximant is
$\varphi^r(N)\varphi^r(UU_0^{-1})D_{[r]}^{-1}U_0$.
The same estimate shows that the second factor
may be replaced by $1$ in the limit. A change of
the solution with $C_1$ fixed changes $P$ on the
left by the same Frobenius-fixed factor as $N$.
These rules apply in particular at endpoints.

\begin{lemma}\label{lem:pd-endpoint}
Each of the two given lattices in the crystalline
representations supplies constant data
$C_1,N$ of Proposition~\ref{prop:pd-dwork}, with
arithmetic lattice at $P$ and elementary divisor
exponents $h_{\tau,i}$ for $C_1$ at $\tau$.
The matrix $D$ belongs to $\GL_n(K_0\otimes E)$
and represents crystalline Frobenius as $D\varphi$.
The representation in the chosen basis is
$P g(P)^{-1}$.
\end{lemma}
\begin{proof}
Use an $\OO_E$-lattice $T$ stable under $G_K$.
Write $S=\OO_{K_0}[[X]]$ and let $F(X)$ be the
Eisenstein polynomial of a uniformizer
$\varpi_K$ of $K$.

Use the map
$S\to A_{\inf}$ sending $X$ to
$x=[\varpi_K^\flat]$ with compatible roots,
and the usual Frobenius sending $X$ to $X^p$.
The series converge in the weak Witt topology
since the reduction of $x$ has positive valuation.
Their images are a constant in $\OO_{K_0}$ plus
a multiple of $x$ and so belong to the subring
of \eqref{eq:pd-good}. Also $F(x)$ generates
$(\xi)$, since its $\theta$-image is zero and
its valuation modulo $p$ is one. The quotient
and inverse unit lie in the good subring by the
division assertion of \eqref{eq:pd-primes} over
$\Q_p$.

We use the finite-height and period comparison
theorem of Kisin in the form
\cite[\S2.1.2, Def.~2.1.4, (2.1.7)--(2.1.9)
and Prop.~2.1.10(1), pp.~4--5]{BartBK}.
It applies over any finite $K/\Q_p$ to our
$G_K$-stable finite free $\Z_p$-lattice with
crystalline rationalization and weights in
$[0,h]$ for $h=\max_\tau h_{\tau,n}$.
The cyclotomic character has weight $-1$ in
this reference (p.~5, footnote~4).
There is a finite free Breuil--Kisin module
$\mathfrak M$ over $S$ with injective linearized
Frobenius of cokernel killed by $F(X)^h$ and a
Frobenius-equivariant identification
\[
       \mathfrak M\otimes_S W(C^\flat)
                    \simeq T\otimes_{\Z_p}W(C^\flat)
\]
from (2.1.3) there.

Each coefficient endomorphism of the associated \'etale
module preserves $\mathfrak M$ by full faithfulness
\cite[Prop.~2.1.12, pp.~23--24]{KisF}.
Thus $\mathfrak M$ carries the entire $\OO_E$-action.
The ring $S\otimes_{\Z_p}\OO_E$ is a product
of copies of $\OO_E[[X]]$. On each factor,
reduction of $\mathfrak M$ modulo $X$ is
$\Z_p$-free and hence $\OO_E$-torsion free and
free.

Lifting a basis gives a basis by $X$-adic
completeness and injectivity of multiplication
by $X$. The ranks agree by Frobenius after
inverting the height polynomial, hence equal
$n$ by the total rank. In these bases let $C_1$
be the matrix of linearized Frobenius evaluated
at $x$. The height bound gives
$(\det C_1)c=(-\xi)^m$ with $c\in\mathcal G$
by taking determinants of the integral
complementary map for $F(X)^h$.

Write $N$ for the comparison matrix, so
$\varphi(N)=NC_1$ and $N\in\GL_n(\mathcal W)$.
Lemma~\ref{lem:pd-triv} supplies integrality
and its reduced determinant condition. Write $C(X)$
for the matrix before evaluation, so $D=C(0)$ is
invertible over $K_0\otimes E$. We identify the
period matrix of \eqref{eq:pd-limit} with the one
in the comparison theorem.

Put $\mathfrak M^\varphi=\operatorname{im}
(\varphi^*\mathfrak M\to\mathfrak M)$. Write
$\mathcal O^{\rm rig}$ for the series over $K_0$
converging on the open unit disc. Apply
\cite[Lemma~1.2.6, pp.~8--9]{KisF} to
$\mathfrak M\otimes_S\mathcal O^{\rm rig}$. The normalized
Frobenius-equivariant map from the constant module
$(\mathfrak M/X\mathfrak M)[1/p]$ after extension of scalars
has target $\mathfrak M\otimes_S\mathcal O^{\rm rig}$ and
reduces to the identity at zero. Its image lies in
$\mathfrak M^\varphi\otimes_S\mathcal O^{\rm rig}$ as in
\cite[(2.1.9), p.~5]{BartBK}. Indeed $D$ is invertible
and the matrix $H(X)$ of the map satisfies
\[
          H(0)=1,\qquad
          C(X)\varphi(H(X))=H(X)D .
\]
Here $\varphi$ raises $X$ to $X^p$ and fixes
the coefficient field $E$. Coefficient linearity
also follows by uniqueness, initially writing
the equation on the underlying $K_0$-spaces.
A difference of two solutions with the same
constant term is divisible first by $X$ and
then successively by $X^{p^j}$ by the equation.
Apply this to the maps obtained by acting by a
coefficient on either side.

The entries can be evaluated at $x$ in
$B_{\rm cris}^+$. Indeed the divided power
estimate of Proposition~\ref{prop:pd-dwork}
puts $x^i$ in
$p^{\lfloor i/(p e_K)\rfloor-O(1)}A_{\rm cris}$,
where $e_K$ is the absolute ramification index
of $K$. The losses from coefficients of an
open-disc series are $o(i)$ at worst, by
convergence at radii approaching one. For an
integral series the result agrees with its image
from $A_{\inf}$, since every tail starting at
$i$ is a multiple of $x^i$ there.

To compare
with the evaluation in \cite[pp.~4--5, including
footnote~2]{BartBK}, use the inclusion
$B_{\rm cris}^+\subset B_{\max}^+$. Indeed
$x^{e_K}/p\in A_{\max}$ by the series definition
there. Thus even for an open-disc series with
unbounded denominators the same polynomial
truncations converge in $B_{\max}^+$, with
term valuations at least $\lfloor i/e_K\rfloor-o(i)$
for the lattice $A_{\max}$. This gives the
same evaluation, since $A_{\rm cris}\subset A_{\max}$
by $v_p(i!)\le i$.
We obtain
\[
      H(x)=(C_1)_{[r]}\varphi^r(H(x))D_{[r]}^{-1}
                         \qquad(r\ge1).
\]
Write $H(x)-1=xY$ with entries of $Y$ in
$B_{\rm cris}^+$ with coefficients.

The iterates
$\varphi^r(Y)$ have bounded denominators since
Frobenius preserves $A_{\rm cris}$. Thus replacing
$\varphi^r(H(x))$ by $1$ on the right gives an
error of $p$-divisibility at least
$\delta p^r-O(r)$ for some $\delta>0$, by the
same estimate on $x$ and the linear loss in
$D_{[r]}^{-1}$. Consequently $H(x)=Q$ in the
notation of Proposition~\ref{prop:pd-dwork}.

For clarity the integral comparison in
\cite[Lemma~2.1.8, p.~5]{BartBK} uses the tensor product over
$\Z_p$ on the representation side, as in \cite[Lemma~4.26]{BMS}.
More precisely,
\[
 \mathfrak M^\varphi\otimes_S A_{\inf}[1/\mu]
        =T\otimes_{\Z_p} A_{\inf}[1/\mu]
\]
inside the common extension to $W(C^\flat)$,
where $\mu=[\epsilon]-1$ for a compatible
primitive system of $p$-power roots. Apply
\cite[Def.~4.22 and Lemma~4.26, pp.~40--41]{BMS}
to $\mathfrak M^\varphi\otimes_S A_{\inf}$ over
the completed algebraic closure $C$. The module
is finite free. In its Frobenius-image basis
the linearized Frobenius has matrix $\varphi(C_1)$,
hence is invertible after inverting $\varphi(\xi)$
by the height bound and $(F(x))=(\xi)$.

After extension to $W(C^\flat)$ the fixed vectors
are $T$ by the given identification and
$W(C^\flat)^{\varphi=1}=\Z_p$, the latter
coefficient by coefficient. In this basis
the comparison matrix is $NC_1$. It has entries
in the common subring since $N$ is integral. Its
map to $W(C^\flat)$ is injective, as $\mu$ is
nonzero modulo $p$ and invertible in that larger
ring. Now use the map from the common subring to
$B_{\max}$ in \cite[(2.1.7), p.~5]{BartBK}.

The
matrix of the normalized analytic inclusion
in the Frobenius-image basis is
$\varphi(H(x))D^{-1}$ by the displayed equation.
Hence the composed period matrix is
\[
             NC_1\varphi(H(x))D^{-1}=NQ=P .
\]
By \cite[Prop.~2.1.10(1), p.~5]{BartBK} its
columns are $G_K$-invariant in the representation
tensored with $B_{\max}$. We already have
$P$ and its inverse over $B_{\rm cris}$ with
coefficients. This proves $\rho_T(g)=P g(P)^{-1}$
and gives the asserted crystalline basis, with
Frobenius $D\varphi$.

By Lemma~\ref{lem:pd-fixed} the columns give a de Rham basis.
The strict filtered comparison
\cite[Prop.~6.3.7, pp.~79--80]{BrCon} gives
\[
  \Lambda(P)=\sum_i t^{-i}
            (\mathrm{Fil}^i D_{\rm dR}(T[1/p])
                                    \otimes_K D^+)
\]
in these coordinates. Indeed the left side is
filtration zero in the representation basis,
and the right side is filtration zero in the
tensor filtration on the comparison space.
A basis adapted to the filtration over
$K\otimes E$ makes this lattice arithmetic and
gives the required elementary divisors. They are
also those of $C_1$ by
Proposition~\ref{prop:pd-dwork}.
\end{proof}

\section{Reduced lattices and strict inequalities}\label{sec:grp21}

\sectionopening{In this section, we give a criterion by reduced lattices and connect reduced chains with the same array.}

\subsection{A criterion in terms of reduced lattices}

\sectionopening{In this subsection, we reduce the component comparison
to a statement about lattices modulo the coefficient prime. The
criterion is Proposition~\ref{prop:pd-reduced}.}

Write $D_r(a)=\diag(aI_r,I_{n-r})$. For every
$j$ fix an order of the pairs $(\tau,k)$ with
$\tau\mid j$ and $1\le k\le h_{\tau,n}$.
Write them in positions $s=1,\ldots,b_j$ so that
each $\tau$ has its $k$'s decreasing from left to
right. At position $s=(\tau,k)$ put
\[
             r_s=\#\{i:h_{\tau,i}\ge k\},
           \qquad D_s^*=D_{r_s}(\xi_\tau).
\]
Consider products
\begin{equation}\label{eq:pd-factor}
                 U_0D_1^* U_1\cdots D_{b_j}^*U_{b_j}
\end{equation}
in factor $j$, with each $U_s$ invertible over
$\mathcal G_j$ or $\mathcal G_j(z)$. At the
embedding $\tau$ a nonzero minor of size $d$
of its $k$-th diagonal factor uses at least
$(d+r_s-n)_+$ of the modified coordinates.

Summing these numbers over $k$ gives $a_{\tau,d}$
since they count the entries at least $k$ among
the first $d$ weights. Hence Cauchy--Binet gives
the minor inequalities of \eqref{eq:pd-P} for
the product. For the determinant, the exponent
of $\xi_\tau$ is exactly $a_{\tau,n}\le m$.
Thus the determinant condition of
Proposition~\ref{prop:pd-dwork} holds by
\eqref{eq:pd-primes}.

\begin{lemma}\label{lem:pd-factor}
The two original matrices $C_1$ admit the
factorizations \eqref{eq:pd-factor} in the same
prescribed order. Under a totally ramified
coefficient extension of degree $b$ one may
replace each position for $\tau$ by $b$
consecutive positions of the same size, one
for each extension of $\tau$.
\end{lemma}
\begin{proof}
By \eqref{eq:pd-primes} and the determinant bound,
the original determinants in factor $j$ are
units times products of the $\xi_\tau$. Indeed
any divisor of a product of primes has this
property by removing the primes one at a time.

Their exponents are $a_{\tau,n}$ by
Lemma~\ref{lem:pd-endpoint}. Proceed from right
to left. For the current matrix $H$ the kernel
of $\theta_\tau(H)$ on $\OO_C^n$ is a direct
summand, since the image is finitely generated
and torsion free over a valuation ring, hence
free by elimination. Its rank is the number
of positive elementary divisor exponents at
$\tau$, by passing to $C$. Choose a basis with
the kernel first and lift its matrix to
$U\in\GL_n(\mathcal G_j)$ using the surjectivity
of $\theta_\tau$ and the local unit test.

We obtain
$HU=H'D_r(\xi_\tau)$ with $r$ this rank and
$H'$ integral in $\mathcal G_j$ by the division
rule. Over $D^+$ at $\tau$ this enlarges the
source lattice by adjoining $t^{-1}$ times
lifts of its reduced kernel. It is independent
of those lifts since differences lie in the old
lattice after division. In a Smith basis the
enlargement subtracts one from every positive
exponent. At the other embeddings it changes
none. This proves inductively that the sizes
are $r_s$. The remaining determinant is a unit,
which gives the left factor.

For the extension, the original $\xi_\tau$ is
a unit times the product of its $b$ new factors,
again by the kernel calculation and the valuation
$1/e=b/(be)$ modulo the new uniformizer. Absorb
the unit in an adjacent invertible matrix. We
can choose the same order of new embeddings in both
products. The old subring maps into the new
one by \eqref{eq:pd-good}.
\end{proof}

\proofstep{Paths over the tilt}
A reduced path consists, at every $j$, of a
product of the form \eqref{eq:pd-factor} over
$\mathcal V[z]$ with each $\xi_\tau$ replaced by
$y_\tau$ and all the $U_s$ polynomially invertible.
Write $\bar C_{1,j}$ for this product. Also give
polynomial matrices $\bar N_j$ over $\mathcal V$
with nonzero constant determinant satisfying
\[
               \varphi(\bar N_{j-1})
                             =\bar N_j\bar C_{1,j}.
\]
Frobenius still fixes $z$. At either endpoint
the columns of $\bar N_j$ span a lattice $L_j$
in $(C^\flat)^n$.

Taking the columns after
multiplication on the right by the successive
prefixes through position $s$ gives a chain
\[
       L_j=L_{j,0}\supset L_{j,1}\supset\cdots
          \supset L_{j,b_j}=\varphi L_{j-1}.
\]
Each step in an appropriate basis multiplies
$r_s$ coordinates by an element of valuation
$1/e$. The notation $\varphi L$ means the
span of the $p$-th powers of a basis. Paths may
be joined if these chains agree at the adjacent
endpoints, with all the intermediate lattices
and the same ordered positions. Reversal uses
$1-z$. The given crystalline points also give
such chains by reduction and
Lemma~\ref{lem:pd-factor}.

\begin{proposition}\label{prop:pd-reduced}
If after finite totally ramified extension of
the coefficients one can join the two given
chains by finitely many reduced paths, then
the two crystalline representations satisfy
the conclusion of $(\mathrm C_0)$.
\end{proposition}
\begin{proof}
We give the lifting details, following
\cite[Lemmas~5.2--5.3, Prop.~5.4, pp.~20--21]{DF}.

\emph{Matching bases.} At an endpoint suppose
an integral lift of the product and solution
has already been chosen for a chain, with
exact elementary divisors at each embedding.
First adjust the initial matrices to the
specified $\bar N_j$. Equality of initial
lattices gives a right basis change over
$\mathcal V$ in each factor. Lift them together
to $U\in\GL_n(\mathcal G)$ and use
$U^{-1}C_1\varphi(U),NU$. Only the outside
invertible factors change. The reduced total
products now agree by the equation for
$\bar N_j$.

In one factor write $\bar U_i$ for the current
reduced invertible factors and $V_i$ for the
desired ones, with $b=b_j$. The desired prefix
through $V_i$ equals the current prefix through
$\bar U_i$ multiplied on the right by some
$H_i\in\GL_n(\mathcal V)$, by equality of
the prefix lattices. Thus $H_b=1$ and
\[
    H_{i-1}\bar D_i^*=\bar D_i^* J_i,\qquad
                  J_i=\bar U_i H_i V_i^{-1}
                  \qquad(1\le i\le b).
\]
Each pair $H_{i-1},J_i$ has block form
\[
 \begin{pmatrix}A'&y_\tau B'\\ C'&D'\end{pmatrix},
       \qquad
 \begin{pmatrix}A'& B'\\ y_\tau C'&D'\end{pmatrix}.
\]
Lift the four blocks to $\mathcal G_j$, replacing
$y_\tau$ by $\xi_\tau$.

Both matrices stay
invertible and satisfy the exact intertwining
equation. Each $H_i$, $i<b$, has been lifted
just once. Put $\widehat H_b=1$. The replacements
\[
    U_0\longmapsto U_0\widehat H_0,\qquad
    U_i\longmapsto \widehat J_i^{-1}U_i\widehat H_i
                          \quad (1\le i\le b)
\]
telescope without changing the product and give
precisely the required reductions.

\proofstep{Interior points} At each internal
junction choose either of its sets of reduced
matrices. Lift the invertible factors arbitrarily
and replace all their lifts $U_i$ by
$(1-\alpha)U_i+\alpha I_n$, using one scalar
$\alpha\in p\Z_p$. No reduction changes. For each
embedding and each $d$, take the lower right
$d$-minor divided by $t^{a_{\tau,d}}$ and reduce
modulo $t$. This is polynomial in $\alpha$ by
the minor bound applied termwise in Cauchy--Binet.
At $\alpha=1$ it is nonzero.

Indeed the last
$d$ coordinates meet each initial block of size
$r_s$ in exactly $(d+r_s-n)_+$ coordinates. The
factors for the other embeddings are units there. Thus we
can choose $\alpha$ avoiding the finitely many
zeros for every size, embedding and junction. This
gives exact elementary divisors at each internal
junction. Lift the reduced solution by
Lemma~\ref{lem:pd-triv}. The two endpoints retain
their original lifts.

\emph{Lifting an interval.} Apply the matching
procedure independently to both endpoints of
each incident interval. Lift every polynomial
invertible factor coefficient by coefficient,
then add linear interpolation of the endpoint
errors so that its endpoint values are exactly
the specified lifts. The errors have zero
reduction. The result is invertible over $\mathcal G_j(z)$: its
reduction is invertible, the ambient ring is complete,
and the subring is closed under ambient inverses. The product thus lifts the
required $\bar C_1$ and admits a solution $N$
lifting the polynomial $\bar N$ by
Lemma~\ref{lem:pd-triv}. At each end the solution
differs from the chosen solution by a left factor
in $\GL_n(\OO_E)$.

Apply Proposition~\ref{prop:pd-dwork}. Its change
of basis rule gives just the left constant and
right unramified factors of
Proposition~\ref{prop:pd-periods} at the junctions.
It preserves the arithmetic condition at the
outside points and changes their representations
at most by constant conjugacy on a small subgroup.
The de Rham equivalence carries the minor bounds
and the endpoint exponents to the period matrices.
Thus Proposition~\ref{prop:pd-periods} gives the
desired conclusion.
\end{proof}

\subsection{Triangular bases and the strict inequalities}

\sectionopening{In this subsection, we choose triangular bases adapted
to the filtrations and translate the strict polygon inequalities into
the conditions of Lemma~\ref{lem:pd-tight}.}

For $j\bmod f$ write
\[
 h_i^{(j)}=\frac1e\sum_{\tau\mid j}h_{\tau,i},
      \qquad a_{j,d}=\sum_{i\le d}h_i^{(j)}.
\]
Each list $h^{(j)}$ is strictly increasing. For
a vector $x$ write $x(I)=\sum_{i\in I}x_i$. Put
\[
 \mathcal P_j=\left\{x\in\R^n:
    x(\{1,\ldots,n\})=a_{j,n},\quad
    x(I)\ge a_{j,|I|}\ \text{for all }I\right\}.
\]
The averages are unchanged by totally ramified
refinement. A nonempty proper subset $I$ is called
tight for $x\in\mathcal P_j$ if its inequality
is an equality.

Consider lattices $L_j\subset\mathcal V^n$ of
full rank with $\varphi L_{j-1}\subset L_j$.
We require that in any bases every $d$-minor of
the inclusion have valuation at least $a_{j,d}$,
with equality for the determinant. This condition
is independent of bases by Cauchy--Binet. It holds
for our original chains, since in the reductions
of \eqref{eq:pd-factor} each modification has
valuation $1/e$ and the minor counts add over all
$\tau\mid j$. Call such a tuple admissible.

Take one common order of the coordinates. Each
$L_j$ has an upper triangular basis matrix $B_j$
in this order, by eliminating along the last coordinate
and induction. Indeed among finitely many
nonzero entries one of least valuation divides
all the others. The valuations $\lambda_{ji}$ of
the diagonal entries are intrinsic to the order,
since the transition between two such bases is
upper triangular and integrally invertible.
The matrix
\[
               M_j=B_j^{-1}\varphi(B_{j-1})
\]
is upper triangular with diagonal valuations
$s_{ji}=p\lambda_{j-1,i}-\lambda_{ji}$. Principal
minors show $s_j\in\mathcal P_j$.

We call any
rational tuple $(s_j)_j$ with $s_j\in\mathcal P_j$
an array. It recovers its lattice valuations by
\begin{equation}\label{eq:pd-cycle}
       (p^f-1)\lambda_j
                  =\sum_{b=1}^f p^{f-b}s_{j+b}.
\end{equation}
This follows by iterating the recurrence.
In particular for every array the resulting
$\lambda_{ji}$ are nonnegative. All valuations
of nonzero entries over $C^\flat$ are rational,
as $v(x)=v_p(x^\sharp)$ and each nonzero
element in the completed algebraic closure has
the absolute value of a sufficiently close
algebraic approximation.

\begin{lemma}\label{lem:pd-tight}
For either original crystalline point and
any chosen order there is no nonempty proper
$I$ tight for $s_j$ at every $j$.
\end{lemma}
\begin{proof}
Fix $0<d<n$. For the integral Frobenius matrices
of Lemma~\ref{lem:pd-endpoint} form the normalized
compound matrices
\[
 X_j=\left(\prod_{\tau\mid j}\xi_\tau^{-a_{\tau,d}}\right)
                           \bigwedge^d C_{1,j}.
\]
These are integral in $\mathcal G_j$. Indeed
each Cauchy--Binet term in the factorization
contains the displayed powers before division.

Reduce first modulo $\pi$ and then modulo the
maximal ideal of $\mathcal V$. The result is
also obtained by specialization on the tilt
followed by reduction modulo $\pi$, since the
operations agree on $A_j$ after these two
reductions. In particular the resulting matrix
is the reduction of
\[
         (-\pi)^{-e a_{j,d}}\bigwedge^d D_j,
\]
as $\operatorname{sp}(\xi_\tau)=-\pi$.

On the other hand $B_j=\bar N_jU_j$ for some
$U_j\in\GL_n(\mathcal V)$. Before the second
reduction, change basis on the exterior powers by
$\bigwedge^d U_j$. The normalized matrices now
have numerator $\bigwedge^d M_j$, since
$\varphi(\bar N_{j-1})=\bar N_j\bar C_{1,j}$,
and denominator $\prod_{\tau\mid j}
y_\tau^{a_{\tau,d}}$. They are upper triangular
in the induced order, with $I$-diagonal valuation
$s_j(I)-a_{j,d}$. Their final reductions have
nonzero $I$-entry on the diagonal precisely
when $I$ is tight there. If one $I$ were tight
throughout the cycle, the reduced matrix products
over arbitrarily many turns, each next factor
acted on by the next power of Frobenius, would
be nonzero. More explicitly put $V_j=\bigwedge^d U_j$.
For the first reductions the transformed matrices satisfy
\[
 X'_j=V_j^{-1}\bar X_j\varphi(V_{j-1}).
\]
In the twisted product of $tf$ factors all interior basis
changes cancel. The two outside factors are $V_j^{-1}$
and $\varphi^{tf}(V_j)$, both invertible after the second
reduction. Nonvanishing therefore holds in the original bases
without assuming that $V_j$ is fixed by $\varphi^f$.

But $D$ is defined over $K_0\otimes E$.
Its factors are periodic under $\varphi^f$,
as $[K_0:\Q_p]$ divides $f$. The specialized
normalized product over one turn is the
corresponding factor of
\[
 (-\pi)^{-efH(d)}
      \bigwedge^d\!\left(D\varphi(D)\cdots
                              \varphi^{f-1}(D)\right).
\]
Indeed $\sum_j e a_{j,d}=efH(d)$ by equal
multiplicities of the embeddings of $K$ among the
embeddings of $E$. This multiplicity assertion
can be seen by extending to a normal closure and
counting the automorphisms with a given inverse
restriction to $K$.

Here $\varphi$ acts trivially
on the scalar $\pi$. The smallest valuation of
an eigenvalue of this integral product is
$f(N(d)-H(d))>0$ by the definition of the Newton
slopes. Its reduction is nilpotent, since its
characteristic polynomial reduces to a power of
the variable. Further complete turns give its
ordinary powers, contradicting the preceding
nonvanishing. This proves the lemma.
\end{proof}

\subsection{Connecting reduced chains with the same array}

\sectionopening{In this subsection, we connect the reduced chains with
fixed numerical data by changes of triangular basis.
Proposition~\ref{prop:pd-tri} applies the criterion of
Proposition~\ref{prop:pd-reduced}.}

We next prove the precise interpolation property
of these arrays. Apart from the two original
points we will work entirely over $\mathcal V$.
We need no arithmetic flags for intermediate
arrays. Compare \cite[pp.~21--25]{DF}.

\begin{lemma}\label{lem:pd-binary}
For $x\in\mathcal P_j\cap\Q^n$ and a totally ramified refinement of
sufficiently divisible ramification index $e'$, there exists a matrix
\[ A=(a_{is}),\qquad a_{is}\in\{0,1\},\qquad
 \sum_i a_{is}=r_s,\quad \sum_s a_{is}=e'x_i , \]
where $s$ runs over the refined positions. Any two such matrices
are related by a finite sequence of exchanges
\[ (a_{is},a_{ks})\longmapsto(a_{ks},a_{is})\quad (s\in J),
 \qquad \sum_{s\in J}a_{is}=\sum_{s\in J}a_{ks} ,\]
where $J$ is an interval of consecutive positions.
\end{lemma}
\begin{proof}
Take $e'$ so that $b_i=e'x_i\in\Z_{\ge0}$. We have
$\sum_i b_i=\sum_s r_s$. Taking complements in the defining
inequalities for $\mathcal P_j$ gives
\[ \sum_{i\in I} b_i\le\sum_s\min(\lvert I\rvert,r_s), \]
since the right hand side counts the contributions of the $\lvert I\rvert$
largest weights at each refined embedding.

Join two vertices $u,v$ by the directed paths $u\to i\to s\to v$
for all $i,s$, with respective upper bounds $b_i,1,r_s$ on the
integral flows. Start with zero. From $u$ traverse an edge forwards
if its value is below the bound, and backwards if its value is positive.
Whenever $v$ is reached, increase the flow by one along such a path.
This procedure stops since the total flow is at most $\sum_i b_i$.

Let $I$ and $J$ be the two sets of intermediate vertices reachable
from $u$ at termination. Every outgoing edge of the reachable set
attains its bound, and every incoming edge has value zero. By summing
the conservation equations, the final flow is
\[ \sum_{i\notin I} b_i+\sum_{s\notin J}|I|+\sum_{s\in J}r_s
 \ge \sum_{i\notin I}b_i+\sum_s\min(|I|,r_s)\ge\sum_i b_i .\]
Consequently all edges incident to $u$ or $v$ attain their bounds.
The values on $i\to s$ give $a_{is}$.

For the second assertion we use an argument of \emph{constantterm} \cite{CT}.
Let $A=(a_{is})$ and $B=(b_{is})$ first differ at position $s_0$.
Choose $i,k$ where
$a_{is_0}-b_{is_0}$ and $a_{ks_0}-b_{ks_0}$ have opposite signs.
For each index, the sum over $s\ge s_0$ agrees in $A$ and $B$.
Interchange $i,k$ and then $A,B$ if necessary so that
\[ \sum_{s\ge s_0} a_{is}\le\sum_{s\ge s_0}a_{ks},\qquad
 a_{is_0}=1,\qquad a_{ks_0}=0 .\]
The integers $d_t=\sum_{s=s_0}^t(a_{is}-a_{ks})$ start at one,
change by at most one, and end at a nonpositive value.
At the first $t$ with $d_t=0$ make the exchange on $[s_0,t]$.
It removes two discrepancies at $s_0$ and leaves all earlier
positions unchanged. Repetition and reversal of the exchanges
performed on $B$ prove the assertion.
\end{proof}

Use a common $w\in\mathcal V$ of valuation
$1/e'$ at all positions, absorbing $w/y_\tau$
into unit factors for each new embedding. With this
convention a binary column means multiplying
precisely its selected coordinates by $w$.
For any array take $e'$ also clearing all
denominators of \eqref{eq:pd-cycle}. Then the
diagonal bases
$\diag(w^{e'\lambda_{ji}})_i$ and the successive
columns of the tables for the $s_j$ give a
reduced chain. The total transition at $j$ has
diagonal $w^{e's_{ji}}$, as required by Frobenius.
The lattice at each stage of such a diagonal
chain is determined by the valuations alone.

For an interval exchange in one factor insert
\[
          W(z)=(1+zE_{ik})(1-zE_{ki})(1+zE_{ik})
\]
on the left of the first transition of the
interval and $W(z)^{-1}$ on the right of its
last transition. The total on the two chosen
coordinates is scalar, so the entire product and
the solution $\bar N$ stay fixed. Both inserted
matrices are polynomially invertible and
$W(1)$ interchanges the coordinates up to signs,
also in characteristic two.

In the basis before
the interval the intermediate diagonal sublattices
therefore differ precisely by the transposition of the two coordinates.
Since the total stays fixed, this is a reduced
path giving the required operation. Converting
$w$ back to each $y_\tau$ and using permutations
to put modified entries first gives
\eqref{eq:pd-factor} modulo $\pi$. Consequently
all diagonal chains for a given array connect
after common refinement.

Here diagonality refers to the reduced chain. Only the two
original endpoints need be arithmetic. At an internal
junction use the minor perturbation in
Proposition~\ref{prop:pd-reduced} to choose a common integral
lift, which need not be diagonal. One may then adjust bases
separately on the two adjacent intervals. Thus the binary
tables at these junctions need no diagonal lift assigning
a permutation of the weights at each embedding.

\begin{proposition}\label{prop:pd-tri}
For an admissible tuple, the arrays obtained in
any two coordinate orders have diagonal chains
joined by reduced paths after common refinement.
For each original crystalline point its given
chain is likewise joined to a diagonal chain of
its array.
\end{proposition}
\begin{proof}
Choose once and for all the chains of intermediate
lattices at all $j$. For the original points
retain those of Lemma~\ref{lem:pd-factor}. For
an arbitrary tuple take Smith bases for the
inclusions $\varphi L_{j-1}\subset L_j$. The
Smith valuations belong to $\mathcal P_j$.

Indeed divisibility of the minors is invariant
under integral basis changes, and the sum of the
$d$ smallest valuations is the least valuation
of a $d$-minor in Smith form. By
Lemma~\ref{lem:pd-binary} we can thus make the
required intermediate chain in these bases
after refining. Its last lattice agrees with the
specified one since principal ideals of a valuation
ring are determined by valuation. Any subsequent
refinement divides each step into equal parts
in the same basis. The field with a required
ramification multiple can always be obtained by
adjoining a root of an Eisenstein polynomial
$X^b-\pi$.

For either order put upper triangular bases on
every lattice, using $\varphi(B_{j-1})$ for the
last one. We explain why a further common
refinement makes every diagonal increment equal
to either zero or $1/e'$. For a single original
step of size $r$ in some adapted basis $B$, vary
the lattice as $BD_r(y_u)\mathcal V^n$, with
$v(y_u)=u$ ranging rationally from $0$ to the
step valuation. The ideal generated by the minors with first index set
$\{n-d+1,\ldots,n\}$ is invariant under right integral basis
change.

In a triangular basis its valuation is
the sum of the last $d$ diagonal valuations.
In the adapted basis this minimum is that of
finitely many affine functions $b+ku$ with
rational $b$ and integral $k$, by counting the
scaled columns of each nonzero minor. Taking
successive differences proves each diagonal
valuation is piecewise affine with rational
breakpoints and integral slopes.

For $u<u'$ the later lattice is contained in
the earlier one and contains its multiple by
$y_{u'}/y_u$. In triangular bases both inclusion matrices have
integral diagonals, so each diagonal valuation increases
by an amount in $[0,u'-u]$, and all slopes are $0$ or $1$.
Choose $e'$, common to the two orders, clearing the
denominators of all breakpoints and endpoint valuations;
sampling at multiples of $1/e'$ gives the asserted
increments. The intermediate lattice is the later endpoint
plus $y_u$ times the earlier one, so the refinement depends
only on the endpoints and is compatible with the factor
refinement at a crystalline point.

Normalize triangular diagonals to powers of $w$
of valuation $1/e'$ by unit changes of columns.
For each upper triangular basis $B$ in the chosen
order form the polynomial matrix
\[
      B(z)=T(z)BT(z)^{-1},\qquad
                  T(z)=\diag(z^{n-1},z^{n-2},\ldots,1)
\]
in that order. Although written using $z^{-1}$,
the entries use only nonnegative powers. Its
determinant is a nonzero constant. The last bases
remain Frobenius transforms of the initial ones
at the preceding index since $\varphi(z)=z$.
For each step matrix $M$ between the triangular
bases, $M$ and $wM^{-1}$ are integral upper
triangular by the two inclusions. Thus the
conjugates $M(z)$ and $wM(z)^{-1}$ are integral
polynomial matrices. The diagonal of $M(z)$
has entries $1,w$, the latter occurring exactly
$r$ times by determinant valuation.

We must factor each transition polynomially.
Permute both index sets simultaneously, preserving order
within each part, to move the indices with unit
diagonal first. The principal block $A'$ on
those indices is upper unitriangular with
polynomial inverse. Integral block operations give
\[
  \begin{pmatrix}A'&B'\\ C'&D'\end{pmatrix}
       \ \sim\ \diag(I_{n-r},J),\qquad
                         J=D'-C'(A')^{-1}B'.
\]
The corresponding lower right block of the
inverse multiplied by $w$ is $wJ^{-1}$, integral
polynomial with determinant one since
$\det J=w^r$. Thus $J$ is $w$ times an
invertible polynomial matrix. This includes
$r=n$ with the empty block omitted. Absorb the
permutations and units to give the required
reduced factor of size $r$ with $y_\tau$.

Multiplying these factorizations gives the reduced
products and taking $\bar N_j(z)=B_j(z)$ gives
their solutions by telescoping. At $1$ these
are the initial chains. At $0$ they are diagonal
chains with matrices satisfying $\sum_s a_{is}=e's_{ji}$,
by \eqref{eq:pd-cycle} and telescoping on the
diagonal. The two orders use the very same
intermediate lattices at $1$. Joining through
them and using the interval exchanges proves
the first assertion. For an original point use
the path starting at its given chain. A finite collection of these constructions has finitely
many denominator and breakpoint requirements, so one
common refinement suffices, after which all triangular
deformations and table exchanges may be performed.
\end{proof}

\subsection{Adjacent changes and a common interior point}

\sectionopening{In this subsection, we connect adjacent choices
through a common interior point. This completes the proof of
Theorem~\ref{th:pd-strict} and its application in
Corollary~\ref{cor:pd-llc}.}

The only moves needed on arrays in the regular
case affect consecutive indices $r,r+1$ modulo
$f$. Write $e_i$ for the $i$-th coordinate vector.
For $i\ne k$, $v_0=e_i-e_k$ and rational
$\delta>0$ consider
\begin{equation}\label{eq:pd-adj}
        s'_r=s_r-\delta v_0,\qquad
        s'_{r+1}=s_{r+1}+p\delta v_0 ,
\end{equation}
leaving the other indices unchanged. We require
both new vectors to belong to the corresponding
$\mathcal P_j$. The factor $p$ is essential.

\begin{lemma}\label{lem:pd-adj}
The diagonal chains of arrays related by
\eqref{eq:pd-adj} can be joined by reduced paths
after refinement.
\end{lemma}
\begin{proof}
This is the one-step case of the deformation
in \cite[Prop.~6.1, pp.~26--27]{DF}. In
\eqref{eq:pd-cycle} the change is
$\lambda'_r=\lambda_r+\delta v_0$ with all other
$\lambda$ unchanged, by uniqueness of the cyclic
solution. For the finite set of rational exponents
here choose multiplicative powers $w^a$ of
valuation $a$ by taking integral powers of a
single element of valuation $1/D$ for a common
denominator $D$. Temporarily write
$B_j=\diag(w^{\lambda_{ji}})_i$.

Keep these
bases except at $r$, where we use
\[
                  B_r^*=B_r(1+w^{-\delta}E_{ki}).
\]
This matrix is integral since the extra entry has
valuation $\lambda_{rk}-\delta=\lambda'_{rk}\ge0$.
We check admissibility directly. The original
transitions were diagonal with valuations $s_j$.
Since $f\ge2$, the only additional entries are
at $(k,i)$, one at $r$ and one at $r+1$. They
are respectively
\[
               -w^{s_{ri}-\delta},
               \qquad w^{s_{r+1,k}-p\delta}.
\]
A term of a minor using such an entry can use
only diagonal entries away from $i,k$.

Thus
its valuation for a minor of size $d$ is a sum
of $d$ entries of $s'_r$ including $i$ and
omitting $k$, or of $s'_{r+1}$ including $k$
and omitting $i$, respectively. Each meets the
bound $a_{j,d}$. The pure diagonal terms meet
it by the old array, and the determinant is
unchanged. In particular all transitions are
integral and the tuple is admissible.

Take the two coordinates adjacent in the common
order. With $k$ first the new basis is upper
triangular, giving the original array. With
$i$ first, the projection onto coordinate $k$
in the two-coordinate plane has valuation
$\lambda_{rk}-\delta$ at $r$. This is the last
diagonal valuation on the plane. The determinant
valuation has not changed, so the other one is
$\lambda_{ri}+\delta$. The remaining coordinates
are independent diagonal lines. We have therefore
obtained the new array in the second order.
Apply Proposition~\ref{prop:pd-tri}.
\end{proof}

\begin{lemma}\label{lem:pd-open}
Suppose no proper nonempty subset of coordinates
is tight at every index of an array. Then finitely
many moves \eqref{eq:pd-adj}, allowing interchange
of $i,k$, take the array to
\[
                      s_{ji}^*=\frac{a_{j,n}}{n}
                                    \qquad\text{for all }j,i.
\]
\end{lemma}
\begin{proof}
For $n=1$ there is nothing to prove. Fix any
index $j$, write $x=s_j$, and say the transfer
$i\to k$ is possible there if
$x-\delta(e_i-e_k)$ stays in $\mathcal P_j$
for all sufficiently small positive $\delta$.

Exactly the tight sets containing $i$ but not
$k$ obstruct this transfer, since all other
inequalities are unchanged, increase or are already strict.
For any tight set $I$ of size $d$,
applying the inequalities to $I\setminus\{i\}$
and $I\cup\{k\}$ gives
\begin{equation}\label{eq:pd-sep}
             x_i\le h^{(j)}_d<h^{(j)}_{d+1}
                         \le x_k\qquad(i\in I,\ k\notin I).
\end{equation}
In particular at least one direction between
any two coordinates is possible.

Suppose $I$ is tight at one index. The inequality for $I$ is strict
at another by hypothesis. At that second index
take $i$ maximal in value among $I$ and $k$
minimal outside $I$. The transfer $i\to k$ is
possible. Indeed any tight set containing $i$
but not $k$ must contain all of $I$ and omit
every coordinate outside $I$ by
\eqref{eq:pd-sep}. It would equal $I$, contrary to
strictness. Starting just after the original
index move cyclically to the first index
$r+1$ allowing $i\to k$.

At $r$ that transfer
is obstructed, so the reverse is possible.
Perform \eqref{eq:pd-adj} with $i,k$ interchanged.
Choose $\delta$ rational and sufficiently small
also for the factor $p$ at $r+1$. At least one
equality at $r$ becomes a strict inequality. Since there are
only finitely many inequalities, we can preserve
all previously strict inequalities. This
both preserves the hypothesis and decreases the
total number of tight pairs $(j,I)$. Iterating
leaves every inequality for a nonempty proper
subset strict.

The prescribed endpoint $s^*$ is also strict
because the average of a nonempty proper initial segment
of a strictly increasing list is less than its
full average. The segment from the current
array to $s^*$ is compact, so the differences
between the two sides of all inequalities for
nonempty proper subsets have a common lower bound $\eta>0$. For $\Delta s=s^*-s$
compute $\Delta\lambda$ by \eqref{eq:pd-cycle}.
Each $\Delta\lambda_j$ has coordinate sum zero,
since each $\Delta s_j$ does.

Write it as a sum
of positive rational multiples of differences
of two coordinate vectors, for instance by
using one fixed last coordinate and interchanging
the order for negative coefficients. Each change
in $\lambda_j$ corresponds exactly to a move
\eqref{eq:pd-adj}. Use all these changes in
any fixed order, first dividing every amount
by a positive integer $B$, and repeat the list
$B$ times. After each whole list we are on the
specified segment.

Within a list the changes in
every subset sum from that starting point are
bounded by the sum of the absolute changes for
the undivided list divided by $B$. Choose $B$
so large that this is below $\eta$.
All moves are then permitted and the last array
is $s^*$.
\end{proof}

\begin{theorem}\label{th:pd-strict}
Assertion $(\mathrm C_0)$ holds in every rank and
at every prime with the local period, lattice
and deformation theorems specified in
Sections~\ref{sec:strict-poly}--\ref{sec:grp21}.
\end{theorem}
\begin{proof}
The chosen lattices yield the two factorizations
by Lemmas~\ref{lem:pd-endpoint} and~\ref{lem:pd-factor}.
Choose any coordinate order at each of the two
points, using it for all indices there.
Lemma~\ref{lem:pd-tight} rules out a common tight
set in either array. By Lemma~\ref{lem:pd-open}
both arrays reach the same $s^*$ in finitely many
adjacent moves. For each move use the tuple in
Lemma~\ref{lem:pd-adj}.

This makes a finite list
of tuples containing also the two original ones.
Choose common ordered positions, use the given
chains at the outside points and the Smith
constructions at the other tuples, and make the
common refinement of Proposition~\ref{prop:pd-tri}.
More explicitly choose one totally ramified
extension whose degree clears all the Smith
denominators in the finite list at once. After
choosing the chains, take one further totally
ramified extension clearing all their breakpoint
and diagonal denominators together.

This single
tower leaves the residue degree $f$ fixed.
That proposition and the exchanges of
Lemma~\ref{lem:pd-binary} now give a finite
chain of reduced paths between the two original
chains. A constant path suffices if they already
agree. Proposition~\ref{prop:pd-reduced} gives
the claimed common component. Restrict further
if necessary to undo the common Tate twist and
use the given lattices and bases, as in
Lemma~\ref{lem:pd-inter}.
\end{proof}

\begin{corollary}\label{cor:pd-llc}
In Corollaries~\ref{cor:wt-end} and~\ref{cor:wt-llc}
one may replace the assumption $(\mathrm C_0)$ by
the local theorems used in Sections~\ref{sec:strict-poly}--\ref{sec:grp21}. In
particular the enlarged-family argument for cyclic
termination and the resulting derivation of the
local correspondence do not require a general
potential diagonalizability theorem.
\end{corollary}
\begin{proof}
The only component comparison of this kind
in Theorem~\ref{th:aux-transfer} is in
Lemma~\ref{lem:aux-common}. Its two representations
meet precisely the strict regular hypotheses by
Lemma~\ref{lem:aux-contact}.

Use
Theorem~\ref{th:pd-strict} at each of the finitely
many selected places. The subsequent disjointness
requirements concern the global realizations of
these finite local extensions, handled after
choosing them in Lemma~\ref{lem:aux-common}.
In particular none of the local component
arguments uses the auxiliary square or an
automorphy assertion. Now use
Proposition~\ref{prop:wt-no-stop} and
Theorem~\ref{th:wt-stop} as before.
\end{proof}

\paperpart{Local constituents from regular products}\label{part:tempered}

\section{Weak tensors and local supports from regular products}
\label{sec:regular-product}

\sectionopening{In this section, we construct weak products in
arbitrary ranks from the two regular families in
Theorem~\ref{th:wt-test}. We use Proposition~\ref{prop:intro-marked}
in the form stated below, separating the choice of types from
the choice of weights.}

We apply the two test families after constructing the local
correspondence. The first application gives existence of
weak products of arbitrary ranks over CM or totally real
fields and then over towers of prime cyclic extensions
of such fields. The second concerns the exceptional places.
We first treat the initial fields and then ascend, keeping
track of the monodromy at the finite places.

An isobaric weak tensor
specifies roots only at almost all places. The question here
is what that specification forces at a chosen exceptional
place. The conclusion concerns every supercuspidal in the
support, including those of rank greater than one. The proof
uses two comparisons of pairs. No functional equation for a
triple product is required.

At finite places $D_v(X)$ here denotes supercuspidal support,
$\mathcal U_v(X)$ its semisimple Weil representation, and
$\mathcal D_v(X)$ the full parameter with monodromy.
The last of these is denoted by $D_v(X)$ in the introduction.

\subsection{The hypothesis on products}

\sectionopening{In this subsection, we formulate the hypothesis used in
Proposition~\ref{prop:regular-product-adm}. Corollary~\ref{cor:marked-steps}
deduces it from Theorems~\ref{th:wt-test} and~\ref{th:pd-strict}
under their stated hypotheses.}

Call a CM field admissible as in Section~\ref{sec:wild-auxiliary-tensor}.
We shall use the following hypothesis over each such field.

\proofstep{Marked products} For any distinct odd primes
$p<p'$ and any finite avoidance set, there are two initial
types of these ranks on a common half-set of at least
two split places, with full set disjoint from the avoidance
set. The local classes are distinguished. For these fixed
types $T,T'$ and every $H>0$, there are positive integral steps
constant on conjugate pairs and satisfying
\[ d_\phi\ge H,\qquad d'_\phi\ge p d_\phi \]
such that every pair
\[ (\tau,\tau')\in\mathcal T(T,d)\times\mathcal T(T',d') \]
has an isobaric weak tensor. The families allow arbitrary
ramification away from the marked set.

\begin{corollary}\label{cor:marked-steps}
Assume the geometric and automorphic hypotheses of
Theorem~\ref{th:wt-test} and the local hypotheses of
Theorem~\ref{th:pd-strict}. Then marked products exist.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:marked-choice} choose the three rational
primes outside the prescribed finite set, with the order bounds
of Section~\ref{sec:wt-end}. Include in $S_0$ every split pair
above these primes, with the simultaneous types and their
conjugate duals as there. Theorem~\ref{th:pd-strict}
gives $(\mathrm C_0)$. Given $H>0$, choose an integer $s\ge H$
prime to $pp'$ and set
\[ d_\phi=s,\qquad d'_\phi=p^2s . \]
Then $p\nmid d_\phi$, $p'\nmid d'_\phi$ and $d'_\phi\ge p d_\phi$.
These choices precede the choice of $\tau,\tau'$.
Theorem~\ref{th:wt-test} applies to the entire Cartesian product.
\end{proof}

For the unrestricted families in Proposition~\ref{prop:intro-marked},
Theorem~\ref{th:wt-test} uses the direct geometric splitting
argument of Corollary~\ref{cor:first-all}. The separate proof of
termination by an auxiliary square uses restricted families.
In the rest of this section we assume only marked products.

\subsection{Existence from the two families}\label{sec:regular-product-exist}

\sectionopening{In this subsection, we bound the real twists of the
cuspidal summands and apply Corollary~\ref{cor:two-split-converse}
twice to obtain the desired weak tensor.}

We first give an estimate which works over any number field,
with no hypotheses on test families.

\begin{lemma}[Bound on the real shifts]\label{lem:regular-product-shifts}
Let $Y,Z$ be nonempty unitary isobaric sums and let $A$ be
an isobaric weak tensor of the two sums. Suppose that
$|\beta|\le q_v^\gamma$ for every $\beta\in s_v(Z)$ at
almost every finite place, for a fixed $\gamma\ge0$.
Every real shift in $A$ belongs to $[-\gamma,\gamma]$.
In particular it suffices for one factor to be tempered at
almost every finite place to make the product a unitary isobaric sum.
\end{lemma}

\begin{proof}
Write $A=\boxplus_i\rho_i|\det|^{a_i}$ with each $\rho_i$
a unitary cuspidal representation and set $y=\min_i a_i$. At good places
conjugation of the roots of either factor gives the dual
list, by unitarity. Thus $\overline A=A^\vee$ by
Theorem~\ref{th:strong}. On the left, conjugation preserves
the real shifts, on the right, duality negates them. It
suffices to rule out $y<-\gamma$.

Suppose this strict inequality holds. Let $J$ be a finite
set including infinity, all exceptional places of the weak
identity and bound, and the nonspherical places of all
the sums. For real $s>1-2y$ we claim that
\begin{equation}\label{eq:regular-product-shifts}
  0<\prod_{i,j}L^J(s+a_i+a_j,\rho_i\times\rho_j^\vee)
       \ \le\ L^J(s-2\gamma,Y\times Y^\vee)^{r(Z)^2}.
\end{equation}
First take a finite set of places outside $J$. At each such
place expand each factor by its absolutely convergent Euler
logarithm and sum over the ordered pairs. The resulting sums
are real by the squares below.

Indeed all arguments on both sides exceed one and the
individual unitary cuspidal roots have modulus less than
$q_v^{1/2}$. The term multiplying $q_v^{-hs}/h$ on the
left, for $h\ge1$, is
\[
   \left|\sum_{\alpha\in s_v(A)}\alpha^h\right|^2
     =\left|\sum_{\lambda\in s_v(Y)}\lambda^h\right|^2
       \left|\sum_{\beta\in s_v(Z)}\beta^h\right|^2
     \le r(Z)^2 q_v^{2h\gamma}
                    \left|\sum_{\lambda\in s_v(Y)}\lambda^h\right|^2 .
\]
This gives \eqref{eq:regular-product-shifts} on each finite set.
Pass to the limit by the absolute convergence theorem
of Jacquet--Shalika recalled before Theorem~\ref{th:strong}.

Now let $s$ decrease to $1-2y$. Every pair on the left
has limiting argument at least one. A diagonal term with
$a_i=y$ has a pole and all other terms have either a pole
or a nonzero finite limit by the same boundary theorem.
The right side is bounded since $1-2y-2\gamma>1$.
This is impossible.
\end{proof}

\begin{proposition}\label{prop:regular-product-adm}
Assume marked products over a fixed admissible field $k$.
Let $X,Y$ be unitary isobaric sums over $k$ spherical at
every nonsplit finite place. Then they have an isobaric
weak tensor.
\end{proposition}
\begin{proof}
Suppose both ranks are positive, the other case giving
the empty sum. Choose odd primes $p=2n+1$, $p'=2n'+1$
with
\[
               n\ge r(X)r(Y),\qquad n'\ge p\,r(Y).
\]
Let $U$ be the conjugation closure of the nonspherical
places of the two sums. This is a finite set of split
places.

Take initial types avoiding $U$. Enlarge both
by prescribing distinguished classes at one member of
each pair in $U$ as in Section~\ref{sec:wild-auxiliary-tensor}.
Write $T,T'$ for these types and $S$ for their common
full set. Each has at least two marked pairs. With
$T,T'$ now fixed choose
\[
        H\ge \max(1,\kappa(T),\kappa(T'))
\]
in marked products and keep the resulting steps.

Every pair $\tau,\tau'$ in the enlarged families belongs to the
initial families. Marked products therefore give an isobaric weak
tensor for each pair. Both factors satisfy the hypotheses of
Proposition~\ref{prop:first-temp}, since their centered weights are
regular algebraic and each has a marked supercuspidal component.
By Theorem~\ref{th:first-shape} the product is a unitary isobaric
sum and its finite $L$-factors agree with the pair factors after
every smooth character twist. In particular it is exact off $S$.
For fixed $\tau$, Proposition~\ref{prop:complex-test} gives the
common infinite components as $\tau'$ varies, with scalar one
in item~4 of Section~\ref{sec:wild-auxiliary-tensor}.
Corollary~\ref{cor:two-split-converse} for
$T'$ with first argument $Y$ and second argument $\tau$
therefore gives $\mathcal C_S(Y,\tau;A_\tau)$.
Here $Y$ is spherical off $S$ and $p\,r(Y)\le n'$.
This holds for every $\tau$ with the same $S$ and steps.

The important point is that $\tau$ is tempered at
good places by Proposition~\ref{prop:first-temp}.
Lemma~\ref{lem:regular-product-shifts} with $\gamma=0$ now
makes $A_\tau$ a unitary isobaric sum, even if it has several
members. The generic induction assertion in $\mathcal C_S$ and
Lemma~\ref{lem:unitary-exact} give exactness off $S$.
Proposition~\ref{prop:complex-test} applies to the whole unitary isobaric sum and gives common infinite components with scalar one. Apply
Corollary~\ref{cor:two-split-converse} again, now for $T$
with arguments $X,Y$. Indeed $X$ is spherical off $S$
and $r(X)r(Y)\le n$. We obtain $\mathcal C_S(X,Y;A)$,
which includes the required weak identity.
\end{proof}

This proof uses the geometric temperedness theorem for the
smaller family. In exchange it needs no auxiliary place
with trivial unramified self-twists or product hypothesis
over an extension of $k$.

\subsection{Prescribing the rank of a local constituent}

\sectionopening{In this subsection, we prescribe one supercuspidal
representation in the local support of a test representation. The
other characters in Lemma~\ref{lem:regular-product-family} allow us to vary the
rank.}

\begin{lemma}\label{lem:regular-product-family}
Over an admissible field let $T,d$ be one of the initial
types and step systems in marked products, of rank $p$.
Let $v$ be split and outside $S(T)$. For every supercuspidal
$\rho$ over $k_v$ of rank $e\le p$ there is
$Z\in\mathcal T(T,d)$, spherical at every nonsplit place,
with
\begin{equation}\label{eq:regular-product-padding}
        D_v(Z)=\{\rho\nu^z\}\sqcup
                     \{\lambda_1,\ldots,\lambda_{p-e}\}
\end{equation}
for some $z\in\C$ and unramified characters $\lambda_i$.
\end{lemma}
\begin{proof}
Use the compact unitary group in Lemma~\ref{lem:nonempty},
projecting at the new place to the specified side $v$.

We explain the required choice of its extra local test.
For $G=\GL_p(k_v)$ take the Bernstein component
$\mathfrak s$ of
\[
      \big(\GL_e\times\GL_1^{p-e},
                    \rho\boxtimes1^{\boxtimes(p-e)}\big).
\]
It consists precisely of irreducibles with support of the
form \eqref{eq:regular-product-padding}, by the definition of inertial
equivalence. A constituent of the corresponding normalized
induction belongs to this component. By the decomposition
of the compactly supported Hecke algebra into two-sided
ideals \cite[Thm.~1.41, p.~24]{Sol}, there is a nonzero
$h$ in the ideal of $\mathfrak s$.

Indeed a compact open
averaging operator acting nontrivially on such a constituent
has nonzero projection to that ideal. Use $h^*\ast h$, with
$h^*(g)=\overline{h(g^{-1})}$, at this place. This function
belongs to the ideal, vanishes as an operator outside
$\mathfrak s$, and has value $\int_G|h(g)|^2\,dg>0$ at
one. In particular this does not fix any of the separate
unramified twists.

Retain the infinity projector and the truncated coefficients
at the places of $T_1$. At each inert place take the
hyperspecial unit. The definite odd rank group is quasi-split
there and the extension is unramified. One can use the
standard self-dual lattice, since the identity Hermitian
matrix defines a reductive unitary group scheme over the
integer ring. Indeed after the finite \'etale quadratic
base change it becomes $\GL_p$ by projection to one
factor of the split algebra, including in residue
characteristic two.

At a further split place outside
all prescriptions shrink the compact level as in
Lemma~\ref{lem:nonempty}. The same compactness argument
leaves only the identity term in the trace, of strictly
positive value. We obtain an automorphic constituent of
the specified infinity type with the indicated local
Bernstein support, the prescribed supercuspidals up to
unramified twist and spherical components at all inert
places.

Apply \cite[Thm.~2.2.2, p.~21]{HL} as in that lemma.
The rank is odd, the group is quasi-split at finite
places, and there are at least two distinct split
supercuspidal places already in $T_1$. Thus the lift
is cuspidal, conjugate self-dual, has the exact projected
component also at $v$, and is spherical at the inert
places by unramified base change. The infinity calculation
and unitarity are those of Lemma~\ref{lem:nonempty}.
\end{proof}

\subsection{Comparing two factorizations of the good roots}

\sectionopening{In this subsection, we compare two products with the
same spherical roots at almost all places. By varying the local
representation of Lemma~\ref{lem:regular-product-family} we recover the full
support in Theorem~\ref{th:regular-product-support}.}

For semisimple Weil modules over a finite completion $K$
put
\[
       [V,U]_K=\dim(V\otimes U)^{W_K}.
\]
Use the bilinear extension to virtual classes. For an
irreducible $C$, $[V,C^\vee]_K$ is the multiplicity of $C$.
For a smooth character $\xi$ of $K^\times$ we write
$\xi$ also for its pullback by $a_K$.

\begin{lemma}\label{lem:regular-product-compare}
Let $P_1,P_2,Q_1,Q_2$ be isobaric sums over a number
field $F$, with arbitrary real shifts. Suppose that almost
everywhere the two multisets of products of spherical
roots agree, one from $P_1,P_2$ and the other from
$Q_1,Q_2$. For every finite $v$, $K=F_v$, and every
smooth $\xi$,
\begin{equation}\label{eq:regular-product-compare}
 [\mathcal U_v(P_1),\mathcal U_v(P_2)\otimes\xi]_K
       =[\mathcal U_v(Q_1),\mathcal U_v(Q_2)\otimes\xi]_K.
\end{equation}
\end{lemma}
\begin{proof}
Use the product of the cuspidal Rankin--Selberg functional
equations on each side, with the second variables twisted
by a finite-order Hecke character trivial at infinity.

Each real shift of a pair translates its own variable in
the equation, and the opposite translation appears for
the dual. Choose a finite exceptional set containing $v$,
all nonspherical places, the additive-character exceptions
and the exceptions to equality of the product roots. At
all other finite places, equality of the product lists gives
equality of the gamma factors also for new ramification of
the twist by the formula on lines. Thus the product of
the gamma ratios on the exceptional set is independent of
this twist.

Prescribe any finite-order character at $v$ and
the trivial one elsewhere in the set by Lemma~\ref{lem:char}.
The local ratio is invariant under every such twist. In
particular it is a nonzero rational function of $q^{-s}$
invariant under multiplication of the variable by all
roots of unity. Its nonzero finite zeros and poles would
have infinite orbits, and the only invariant Laurent
monomials are constants. Translation by unramified norm
powers now proves constancy for every $\xi$.

By multiplicativity on supercuspidal supports, the gamma
factor on the first side has order at $s$ equal to
$m_P(s)-m_P(s-1)$, where
\[
 m_P(s)=[\mathcal U_v(P_1),\mathcal U_v(P_2)
                                \otimes\xi\nu^s]_K.
\]
Indeed the supercuspidal pair identities give the factor
of the semisimple tensor with zero monodromy. Its forward
pole count is the dimension of the fixed space after
twisting by $\nu^s$. The reflected dual gives the second
count by duality, as in Theorem~\ref{th:recognition}.
Thus $m_P-m_Q$ is periodic with period one and vanishes
far to the right, since all eigenvalue lists are finite.
It is identically zero. Evaluate at $s=0$.
\end{proof}

Here is the elementary separation that will be used twice.
Let $V$ be the difference of two semisimple Weil modules
of ranks at most $m$. Suppose $[V,\xi]_K=0$ on all
lines. Take any one family as in Lemma~\ref{lem:regular-product-family}
of rank at least $m$. If
\begin{equation}\label{eq:regular-product-van}
          [V,\mathcal U_v(Z)\otimes\xi]_K=0
\end{equation}
for every $Z$ provided by that lemma and all $\xi$,
then $V=0$. Indeed given an irreducible $C$ of dimension
at most $m$, apply the lemma to the supercuspidal
corresponding to $C^\vee$ by
Theorem~\ref{th:point-correspondence}. Use $\xi=\nu^{-z}$
in \eqref{eq:regular-product-van}. The padding lines contribute
zero separately. The remaining term is the multiplicity
of $C$ in $V$. Larger irreducibles cannot occur.

\begin{theorem}\label{th:regular-product-support}
Assume marked products on the admissible fields. Let $F$
be totally real or CM. Let $A$ be any isobaric weak tensor
of isobaric sums $X,Y$ over $F$. Allow arbitrary real
shifts on all three sums. Then at every finite place
\begin{equation}\label{eq:regular-product-support}
           \mathcal U_v(A)\simeq
                        \mathcal U_v(X)\otimes\mathcal U_v(Y).
\end{equation}
There is no condition on the ranks or local ramification
of $X,Y,A$.
\end{theorem}
\begin{proof}
The empty cases follow by rank. First let $F=k$ be
admissible, let $v$ be split, and assume the members
of $Y$ are spherical at every nonsplit place.

Write
$x=r(X)$, $y=r(Y)$ and $K=k_v$. Take odd primes
\[
                         p>xy,\qquad p'>2py.
\]
Let $J$ be the conjugation closure of the nonspherical
places of members of $Y$. These are all split. Choose
the two initial types in marked products with avoidance
set containing $v,v^c$ and $J$. Enlarge only the second
type by imposing distinguished classes at one place of
each pair in $J$. Denote it by $T^+$ and the new full set
by $S^+$. The original types are fixed before choosing
the lower bound, so require $H\ge\kappa(T^+)$ from
Corollary~\ref{cor:two-split-converse}. Choose the two
step systems in marked products for this $H$.

Denote by $Z$ and $T$ variable tests in the two
\emph{initial} families, of ranks $p,p'$ respectively.
Lemma~\ref{lem:regular-product-family} permits the full range
of local prescriptions of that lemma for each variable
independently.

Fix $Z$. We first construct an isobaric weak tensor
$B$ of $Y,Z$. Restrict $T$ temporarily to the family for
$T^+$. Every such $T$ is still in the original family.
Thus $Z,T$ have a product which by
Theorem~\ref{th:point-strong} is a unitary cuspidal representation with
full local tensor identity. This gives exactness off
$S^+$ by the factor identities, and the fixed archimedean
components give the infinity condition in item~4 of
Section~\ref{sec:wild-auxiliary-tensor}. In that condition
$c_T=1$ by the complex tensor rule.

Apply
Corollary~\ref{cor:two-split-converse} for $T^+$ to
each unitary part of a member of $Y$ as first argument
and $Z$ as second. The first argument is spherical off
$S^+$, the product of the two ranks is at most
$py\le(p'-1)/2$, and all the steps of the larger test
exceed or equal the required threshold. Restore the
real shift of each member on every constituent of its
product and take the isobaric sum of the resulting representations to obtain $B$.

Keep $B$ fixed and now return to the original family
of rank $p'$. This distinction matters when $v\in J$,
since we need to vary the local support there. For
every $T$ the marked product
$C$ of $Z,T$ satisfies
\[
                        \mathcal U_v(C)
                 \simeq\mathcal U_v(Z)\otimes\mathcal U_v(T)
\]
by Theorem~\ref{th:point-strong}. Compare $B,T$ with
$Y,C$. Both lists of good products are the triplets
of roots from $Y,Z,T$ multiplied together. Thus
Lemma~\ref{lem:regular-product-compare} gives
\[
  [\mathcal U_v(B),\mathcal U_v(T)\otimes\xi]_K
   =[\mathcal U_v(Y)\otimes\mathcal U_v(Z),
                                      \mathcal U_v(T)\otimes\xi]_K .
\]
Comparison of $B,1$ with $Y,Z$ gives the same equality
with $\mathcal U_v(T)$ replaced by the trivial line.
Now $r(B)=py<p'$. Applying \eqref{eq:regular-product-van} to
the difference gives
\begin{equation}\label{eq:regular-product-inter}
                  \mathcal U_v(B)
                 \simeq\mathcal U_v(Y)\otimes\mathcal U_v(Z).
\end{equation}

Next compare $A,Z$ with $X,B$. The good products come
from $X,Y,Z$. By the same lemma and
\eqref{eq:regular-product-inter},
\[
  [\mathcal U_v(A),\mathcal U_v(Z)\otimes\xi]_K
    =[\mathcal U_v(X)\otimes\mathcal U_v(Y),
                                      \mathcal U_v(Z)\otimes\xi]_K .
\]
The line test comes from $A,1$ and $X,Y$. Since
$r(A)=xy<p$, variation of $Z$ now gives
\eqref{eq:regular-product-support}. All comparisons here use
the good places of only finitely many sums at a time.
In particular the exceptional set can vary with both
tests, and $B$ need not itself be spherical at nonsplit
places.

We pass to the general case by preserving the chosen
completion. Let $\mathcal P$ contain $2$ and the rational
primes below $v$ and every nonspherical place of the
members of $Y$. Choose $d_0>0$ with $d_0\equiv7\bmod8$
and $d_0\equiv-1\bmod r$ at odd $r\in\mathcal P$,
and with valuation one at a fresh odd prime unramified
in $F$. Put $B_0=\Q(\sqrt{-d_0})$. Thus $B_0$ is split
at all primes of $\mathcal P$ and disjoint from $F$.

Choose a positive rational integer $h$ square locally
at $\mathcal P$, of the same local square class as
$-d_0$ at the rational primes ramifying in $B_0$, and
of valuation one at a further odd prime unramified
in $FB_0$. These are disjoint finite prescriptions by
the choice of $B_0$. Apply weak approximation
\cite[Thm.~7.20]{Milne} and clear denominators by a square
prime to the last odd prime. Then $k=FB_0(\sqrt h)$
is obtained by two quadratic steps.

It is CM, since
conjugation is simultaneous conjugation on each factor,
trivial on the real ones, and its fixed field is totally
real. Also $k=k^+B_0$ and $\sqrt h\in k^+$. The extension
$k/k^+$ is unramified at every finite place. Away from
the ramification of $B_0$ this follows by base change of
an unramified algebra, and at its ramification it splits
by the local square-class condition. Thus $k$ is admissible.
All places of $F$ over $\mathcal P$ split completely in
$k/F$, and the resulting places are split over $k^+$
because $B_0$ splits there.

Lift $X,Y,A$ through these two cyclic steps, acting on
the unitary parts and restoring their real shifts.
Strong cyclic base change \cite[Ch.~3, Thms.~4.2, 5.1]{AC}
preserves the local lists at split places and takes spherical
components to spherical components. For the latter
assertion, even at a ramified step, use the local identification following
Theorem~\ref{th:lab-local} and \eqref{eq:point-res}
on each unitary part. Its unramified support lines remain
unramified and their real exponents stay strictly between
$-1/2$ and $1/2$. Every lifted cuspidal summand is generic,
so no string of length greater than one is possible and
the unlinked principal series is spherical.

Restoring
the real shifts preserves this property. In particular
every lifted member of $Y$ is spherical at every nonsplit
place. The weak tensor property persists by the power
rule at the good places. Apply the first part above at
one prolongation of $v$. Since the completion is unchanged
and the support multisets there are the original ones,
we obtain \eqref{eq:regular-product-support} over $F$.
\end{proof}

\subsection{Two quadratic steps}\label{sec:regular-product-tower}

\sectionopening{In this subsection, we pass from the admissible fields
to all CM and totally real fields by two quadratic extensions. We then
apply Corollary~\ref{cor:up-ranks} to cyclic towers.}

\begin{theorem}\label{th:regular-product-exist}
Assume marked products over all admissible fields. Let $F$
be CM or totally real. Every two isobaric sums $X,Y$ over
$F$, with arbitrary real shifts, have a unique isobaric
weak tensor. It has the support identity
\eqref{eq:regular-product-support} at every finite place.
\end{theorem}
\begin{proof}
By applying the assertion to each pair of unitary parts,
adding back the sum of the two shifts on every resulting
member, and concatenating with multiplicities, we reduce
existence to unitary cuspidal representations. This includes the empty case.
Use Proposition~\ref{prop:vary-tower} with two quadratic
steps. We describe the choices separately to verify the
splitting requirement over the intermediate field.

Fix the set $\mathcal P$ consisting of $2$ and the rational
primes below the nonspherical places of either factor.
At the first step allow every $F_1=FB_0$ as in the proof
of Theorem~\ref{th:regular-product-support}, with $B_0=\Q(\sqrt{-d_0})$
split at $\mathcal P$ and ramified at a fresh odd prime
unramified in $F$. Every prescribed finite set of finite
places of $F$ splits completely for some such choice. Indeed
add the underlying rational primes to $\mathcal P$ in
the congruences for $d_0$ before choosing the fresh prime.
The ramification ensures $[F_1:F]=2$.

For each first extension choose one such $B_0$ and exclude
from the next splitting requirement the finite places of
$F_1$ over rational primes ramified in $B_0$. Given any
finite set of remaining finite places choose $h>0$ locally
square at their underlying primes and at $\mathcal P$,
of the square class of $-d_0$ at primes ramified in
$B_0$, and of valuation one at a further odd prime
outside these prescriptions unramified in $F_1$.
Such $h$ exists by weak approximation
\cite[Thm.~7.20]{Milne}, after clearing denominators by a
square prime to the further odd prime. Then
$k=F_1(\sqrt h)$ is quadratic over $F_1$ with the required
splitting. Allow all such second steps.

Each terminal $k$ is admissible by the local square-class
argument of Theorem~\ref{th:regular-product-support}. Above
$\mathcal P$ every place splits over $k^+$. At all
other places both original cuspidal representations were spherical. Their
lifts, with all constituents and multiplicities, are still
spherical there by the same proof, also where a quadratic
step ramifies. So the two lifts are unitary isobaric sums
spherical at all nonsplit places, and
Proposition~\ref{prop:regular-product-adm} gives a weak
tensor over each maximal tower. This verifies the
hypotheses of Proposition~\ref{prop:vary-tower}; its proof
uses the two-line support calculation at all split places,
with no uniformity in the exceptional sets.

We obtain the required weak tensor over $F$.
Theorem~\ref{th:strong} gives uniqueness and
Theorem~\ref{th:regular-product-support} the stated support.
\end{proof}

\begin{corollary}[Prime cyclic towers above the initial fields]
\label{cor:regular-product-up}
Assume marked products over the admissible fields.
Over every field reached from a totally real or CM field
by a finite tower of cyclic extensions of prime degree,
each pair of isobaric sums has a unique isobaric weak
tensor. In particular this holds over any solvable Galois
extension of a totally real or CM field. At a finite
place where the two supports consist of characters, the
product support is their product.
\end{corollary}

\begin{proof}
Start with Theorem~\ref{th:regular-product-exist}. Ascend one
step at a time by Corollary~\ref{cor:up-ranks} for all
positive ranks. At each step restore real shifts by
adding the two given shifts to every member of the
corresponding product, and concatenate over the pairs.
Apply Theorem~\ref{th:strong} and Lemma~\ref{lem:up-split}
with trivial extension. A solvable Galois extension has
the required tower by a composition series of its group.
\end{proof}

The ascent uses no local correspondence in higher rank
beyond its use in the initial existence theorem.
For the full support identity \eqref{eq:regular-product-support}
and sphericity at prescribed places in the larger fields
we will use the additional local argument of
Theorem~\ref{th:up-finite}. A support list of unramified
characters alone need not force every local member
of the product to be spherical.

\begin{corollary}\label{cor:regular-product-tempered}
With the hypotheses of Theorem~\ref{th:regular-product-support},
suppose $X,Y$ are unitary and that at one finite place
both supports consist of unitary supercuspidals. Then
$A$ is a unitary isobaric sum. At every finite $v$ where the real
segment centers $x_i,y_j$ of the two factors satisfy
$|x_i+y_j|<1/2$ for all $i,j$, one has
\[
              \mathcal D_v(A)
                 \simeq\mathcal D_v(X)\otimes\mathcal D_v(Y).
\]
In particular if $X,Y$ are tempered at every finite place,
the conclusion holds at every finite place and $A$ is
tempered there.
\end{corollary}

\begin{proof}
At the one specified place the right side of
\eqref{eq:regular-product-support} is bounded, since each irreducible
Weil module with unitary determinant is bounded. Every
support entry on the left therefore has unitary central
character. Their products give the central characters
of the individual local members of $A$. For a global
member of rank $r$ with real shift $t$, the local
absolute value on a prime element is $q^{-rt}$. Thus
$t=0$ summand by summand.

At the place under consideration all resulting segment
centers have real exponents strictly between $-1/2$
and $1/2$ by generic unitarity. The same is true for
the proposed tensor. Indeed tensor the bounded parts
of the centers and decompose into bounded irreducibles.
The centered factors $S_d\otimes S_e$ give centered
strings of lengths $d+e-1-2a$ for $0\le a<\min(d,e)$
by Section~\ref{sec:completed}. Each resulting center
has real exponent $x_i+y_j$ from the corresponding
given pair.

As in the proof of
Theorem~\ref{th:first-shape}, any two strings on an
integral norm orbit with real center exponents in this
open interval are unlinked. To see uniqueness directly,
on a fixed orbit the strings are nested. The largest
string is the entire support there without multiplicities.
Remove it once and repeat. Thus the common Weil support
determines the same strings with their maps on both sides,
giving the assertion about $\mathcal D_v$.

In the everywhere tempered case there is a common spherical
place with unitary lines and all the $x_i,y_j$ vanish.
The tensor strings just described are then tempered.
\end{proof}

The support assertion by itself permits arbitrary real
shifts. A support containing the two characters
$\nu^{-1/2},\nu^{1/2}$ does not distinguish $S_2$ from
the direct sum of the same characters with zero operator.
The last corollary uses the strict center bounds precisely
to exclude such ambiguity.

\section{Automorphic constituents and tensor powers}\label{sec:grp22}

\sectionopening{In this section, we realize the finite tensor as an automorphic constituent and bound real exponents by tensor powers.}

\subsection{The finite tensor as an automorphic constituent}
\label{sec:regular-product-wd}

\sectionopening{In this subsection, we prove that the tensor parameter
at each finite place occurs in the local induction associated with the
weak product. We use the support identity in Theorem~\ref{th:regular-product-support}.}

We now use the full local intertwiners of the restricted
converse. We first record why one can still use their
images when the retained cuspidal representations have real shifts.

\begin{lemma}\label{lem:regular-product-delete}
In Section~\ref{sec:class-padding} take any nonempty $S_1$
and suppose the test and the weight threshold of the
conclusion hold. Let $Q_v$
be the Langlands quotient for the list of all segments of
the datum $D_v$, placed in standard order. At every
$v\notin S$, this quotient occurs as a subquotient of
the normalized induction of the retained local members,
in any order. If $D_v$ consists of unramified lines, all
the retained members are spherical there.
\end{lemma}

\begin{proof}
The last assertion was proved after (P). Write $I$ for
the standard module of $D_v$, and $\eta_1,\ldots,\eta_l$
for the added singletons in descending order. Each added
singleton occurs once and is absent from the support of
the retained members by (P) and the separation of the
exponents. The padded standard module is
\[
                     I'=I\times\eta_1\times\cdots\times\eta_l.
\]
Indeed all the added exponents are below the lower bound
for the original support. Let $Q'$ be its irreducible head.

The map $I'\to J_v$ constructed before (P) is nonzero.
Its image has an irreducible quotient by finite length,
necessarily $Q'$. Thus $Q'$ is a subquotient of $J_v$.
The composition multiplicities in parabolic induction
are invariant under reordering by
\cite[Thm.~1.9, p.~174]{Zel}. We may therefore take
$J_v$ with the retained factors first, followed by the
same singletons in the same order. This proves the claim
if $l=0$.

Suppose $l>0$. The quotient
$Q_v\times\eta_1\times\cdots\times\eta_l$ of $I'$ is
nonzero, so it too has $Q'$ as a quotient. Take smooth
duals. The embedding of $(Q')^\vee$ into the induction
of $Q_v^\vee,\eta_1^{-1},\ldots,\eta_l^{-1}$ shows that
its normalized Jacquet module for the partition
$(r,1,\ldots,1)$ has quotient
\[
              Q_v^\vee\boxtimes
                   \eta_1^{-1}\boxtimes\cdots\boxtimes\eta_l^{-1}.
\]
Here $r$ is the original rank. We used exactness,
adjunction and compatibility with duality from
\cite[Prop.~1.1, p.~170]{Zel}. This tensor must occur
in the same Jacquet module of $J_v^\vee$.

In the
geometric lemma
\cite[Thm.~1.2 and \S\S1.3--1.6, pp.~170--172]{Zel}
each of the last $l$ factors must come from its own
singleton. Indeed the union of the supports of the
pieces of any inducing factor is its original support,
as follows by the same lemma applied to its cuspidal
support and exactness. No other factor can supply the
required character. The remaining rank-$r$ induction
in this filtration term consists exactly of the duals
of the retained factors. Hence $Q_v^\vee$ occurs there,
and dualizing proves the assertion.
\end{proof}

\begin{theorem}\label{th:regular-product-finite}
Assume marked products over the admissible fields.
Let $X,Y$ be isobaric sums over a CM or totally real
field $F$, and $A$ their weak tensor. At each finite $v$
write $Q_v$ for the irreducible representation with
parameter $\mathcal D_v(X)\otimes\mathcal D_v(Y)$,
including the monodromy operator. Then the following hold.
\begin{enumerate}
\item At any finite place where $X,Y$ are spherical,
all the members of $A$ are spherical, with the prescribed
product roots in their union.

\item The representation $Q_v$ occurs in the induction
of the local members of $A$ at every finite $v$. There
is a single irreducible automorphic subquotient up to
isomorphism having these finite components and at
infinity the components of the ordered quotient of $A$.
\item If $A$ is a unitary isobaric sum, then at all finite $v$
\begin{equation}\label{eq:regular-product-finite}
               \mathcal D_v(A)\simeq
                      \mathcal D_v(X)\otimes\mathcal D_v(Y).
\end{equation}
The same identity holds if all members of $A$ have
a common real shift.
\end{enumerate}
\end{theorem}

\begin{proof}
First suppose $F=k$ is admissible and $X,Y$ are nonempty
unitary isobaric sums. Fix a finite place $v_0$, possibly
nonsplit. Put $a=r(X)$, $b=r(Y)$ and $r=ab$. Take a
prime $M=2m+1$ with $m\ge r$. Prescribe a type $T$ of
this rank at two split pairs avoiding $v_0,v_0^c$ and
all nonspherical places of $X,Y$ and their conjugates.
Take the marked classes $b_w$ unitary. Fix one tuple of
centered steps $(d_\phi)$ for all tests $\tau$ of type $T$,
with every step sufficiently large for the
padding argument of Section~\ref{sec:class-padding}
at $B=m+1$, $x=3$. This is a fixed threshold by
Corollary~\ref{cor:two-split}. There are such tests by
Lemma~\ref{lem:nonempty}.

For each test take the weak tensor $C_\tau$ of $Y,\tau$
from Theorem~\ref{th:regular-product-exist}. The test is tempered
at every finite place by Proposition~\ref{prop:first-temp}.
Thus $C_\tau$ is a unitary isobaric sum by
Lemma~\ref{lem:regular-product-shifts}. The support identity and the
string argument of Corollary~\ref{cor:regular-product-tempered}
give
\begin{equation}\label{eq:regular-product-helper}
                \mathcal D_w(C_\tau)
                 \simeq\mathcal D_w(Y)\otimes\mathcal D_w(\tau)
                 \qquad(w\text{ finite}).
\end{equation}
Indeed unitarity of the product is already known, and
the proposed centers have exactly the real exponents
of the centers of $Y$. At infinity apply the character
calculation of Proposition~\ref{prop:complex-test} with
$(Z,A)=(Y,C_\tau)$, since
\eqref{eq:regular-product-helper} gives the finite gamma identities
after every character twist and the test has radial
exponents zero. Hence the infinite components of $C_\tau$
are common to all the tests.

For $w\notin S=S(T)$ take as datum the individual
essentially square-integrable blocks of
$\mathcal D_w(X)\otimes\mathcal D_w(Y)$. This is a list
of generic entries whether or not different entries
are linked. Each pair of strings of lengths $i,j$
contributes strings of length at most $i+j-1$, with
real center exponent of absolute value less than one.
Therefore the support exponents have absolute values
strictly less than
\[
             1+(i+j-2)/2\le (a+b)/2\le (r+1)/2 .
\]
At almost all places all the blocks are unramified lines.

By associativity of the tensor product and
\eqref{eq:regular-product-helper} the local factors of this list
against $\tau_w$ are exactly the local factors of
$X_w$ against $(C_\tau)_w$. This includes the dual
and epsilon factors, by additivity on parameters and
the pair comparison at the same additive character.

We check the test at the omitted places without an
auxiliary twist. Every component of $Y$ there is spherical,
so \eqref{eq:regular-product-helper} makes the support of $C_\tau$
a list of twists of the prescribed rank-$M$ supercuspidal.
Each member of $C_\tau$ thus has rank at least $M>a$.
There is no matching global pair even after twisting.
Since $X$ too is spherical there, all omitted pair
$L$-factors and their duals are one.

At $w\in T_1$,
write the local pair epsilon factor with the unshifted
$b_w$ in place of $\tau_w$ as $c_wq_w^{-f_w t}$ at
argument $t$, and at $w^c$ do the same with the transported
dual of $b_w$. The exponents are integers, including
the additive conductor contribution. With the two test
shifts $z_w,-z_w$ the product at $t=1-s$ changes by
\[
                        q_w^{-(f_w-f_{w^c})z_w}.
\]
The power is exactly of the allowed form. All other
omitted terms are common, including the infinite
multiplier by the calculation above.

Consequently the test equation of
Section~\ref{sec:class-padding} is the product of the
ordinary Rankin--Selberg equations for $X,C_\tau$.
The forward finite product is entire of polynomial
growth in vertical strips as in
Section~\ref{sec:paired-conductors}, using
\cite[Thm.~2.1, pp.~9--11]{Cog} on each pair.
There is no pole by the strict rank inequality.
Absolute convergence of both Euler products for
$\Rea s\ge3$ follows from the unitary pair bounds there.
In particular all the bounds used to choose the
padding and the weight threshold are independent of the
members of $C_\tau$.

We obtain an isobaric sum by
Section~\ref{sec:class-padding}. By the equality of its
good supports and Theorem~\ref{th:strong} this is $A$.
Lemma~\ref{lem:regular-product-delete} proves both local assertions
at $v_0$. Here the datum consists of unramified lines
whenever both factors are spherical at $v_0$. We used
no restriction on $X,Y$ at the nonsplit places.

For general $F$ and unitary factors take the two
quadratic steps of Theorem~\ref{th:regular-product-support}
splitting $v_0$ completely. Lift $X,Y,A$ summand by summand.
The third lift is the weak tensor of the first two by
the good power rule. At a chosen place over $v_0$ the
local induction for each sum has the same constituents
with the same multiplicities as downstairs. Indeed a
unitary cuspidal representation may lift to several members, but at a split
place their induction is the original local representation
by strong cyclic lifting
\cite[Ch.~3, Thm.~5.1, pp.~212--213]{AC} and irreducibility
of induction for unitary generic components.

Twisting
a whole group of such factors back by its original real
shift and using induction in stages proves the assertion.
In this argument the tensor parameters of the two
factors are unchanged at the split place. Sphericity
of a local member is equivalent to sphericity of all
its lifted factors there by the compact picture.
The two local assertions therefore descend.

For arbitrary shifts work pair by pair on the unitary
parts and restore the sums of shifts. By exactness and
induction in stages the local induction of the resulting
$Q_{v,ij}$ for the separate pairs is a subquotient of
the induction for $A$ ordered in the corresponding
groups. We will transport the irreducible constituent
to any other ordering by \cite[Thm.~1.9]{Zel}. We explain why the required
$Q_v$ occurs in it, since induction of arbitrary
Langlands quotients need not be irreducible.

In general take several finite multisegments, their
Langlands quotients $L_i$, and the Langlands quotient
$L$ for their union. Order all the segments now by
\emph{increasing} real center and group equal centers.
For each group let $V_j$ be the full product at that
center. It is irreducible since no two segments of
equal center can be linked. By dualizing the Langlands
quotient for the dual list, $L$ embeds in
$V_1\times\cdots\times V_s$. Thus its Jacquet module
has quotient $V_1\boxtimes\cdots\boxtimes V_s$.

This tensor occurs with multiplicity one in the Jacquet
module of the entire segment product for this partition.
Indeed, in the geometric lemma the part sent by a segment
to the first group is its initial piece with the largest
exponents \cite[Prop.~9.5, p.~198]{Zel}. If nonempty,
its mean exponent is at least the least real center,
strictly greater unless the whole segment of least
center is sent. Comparing the absolute central character
of the first group and its rank forces precisely all
the least-center segments to go there intact. Induction
on the groups forces the unique remaining allocation and
gives the asserted multiplicity.

For each $L_i$ the same embedding gives the corresponding
Jacquet quotient in its own groups. In the geometric lemma
for the induction of the $L_i$, use the term sending
each such group to its corresponding center in the combined
list, allowing empty intersections. Exactness now gives
$V_1\boxtimes\cdots\boxtimes V_s$ as a constituent there.
But the product of the $L_i$ is a subquotient of a
permutation of the entire segment product.

The latter
has the same composition multiplicities as before.
By exactness and the multiplicity one just proved, the
only constituent which can contribute that Jacquet
tensor is $L$. This proves the claim applied to the
separate pairs. The same pairwise argument already
gives sphericity of all retained members where both
factors are spherical.

Finally, at almost every finite place $Q_v$ is the
spherical constituent by the good tensor roots.
Use the global induction from the members of $A$
in Theorem~\ref{th:sum}. The prescribed local factors
are constituents, including the chosen quotients at
infinity. To see simultaneous occurrence, present each prescribed
factor as $V_v/U_v$ inside the local induction. Almost everywhere
take $V_v$ generated by the fixed line and $U_v$ the sum of all
proper submodules. None contains that line, so their sum has
no fixed vector by exactness of compact averaging. The quotient
is therefore the irreducible spherical constituent. Tensor the
$V_v$ using vectors on these lines and quotient by the sum of
the subspaces having a factor in $U_v$. Exactness on finite
tensors and passage to the union give precisely the prescribed
restricted tensor. It is irreducible by Proposition~\ref{prop:flath}'s
finite tensor argument. Langlands
\cite[Lemma~1 and Prop.~2, pp.~1--2]{LangAut} gives its automorphy
over the number field $F$. Uniqueness
with these local prescriptions follows from
Proposition~\ref{prop:flath}. If the real shifts in $A$
are equal, removing their common twist leaves a product
of unitary generic factors with strictly bounded centers.

It is irreducible at every finite place by the unlinked
segment criterion, which is unchanged by twisting back.
Thus at such a place the only constituent has exactly
the direct-sum parameter, proving \eqref{eq:regular-product-finite}.
If a sum is empty use the rank-zero convention throughout.
\end{proof}

The assertion about an automorphic constituent prescribes
the ordered quotient at infinity. In
Theorem~\ref{th:regular-product-complex} we will obtain the
prescribed tensor parameters at the complex places.
For unequal real shifts it is important to distinguish
a constituent of the induction from its ordered quotient.

\subsection{Finite components along a cyclic tower}
\label{sec:up-finite}

\sectionopening{In this subsection, we extend Theorem~\ref{th:regular-product-finite}
along cyclic towers. We restrict the multisegments and separate the
conjugate representations by ramified twists.}

Let $\mathcal F_{\rm cyc}$ consist of the number fields
reached from a totally real or CM field by a finite tower
of cyclic extensions of prime degree. Include towers of
length zero. We now transfer the local conclusions of
Theorem~\ref{th:regular-product-finite}. We use the local correspondence
in the following argument. In particular we can restrict
an individual Weil representation, including at ramified
steps.

For a nonarchimedean local field of characteristic zero and
a Frobenius semisimple parameter $D$, let $M(D)$ be its
multisegment, using the essentially square-integrable
representation of each segment. Write $Q(D)$ for the
Langlands quotient of their ordered product. Put
$D\preceq D_0$ if $Q(D)$ occurs as a subquotient of the
normalized induction of all the separate segments of
$D_0$. Their order is immaterial for this relation by
\cite[Thm.~1.9]{Zel}.

We use the following form of the
multisegment theorem \cite[\S2.1, pp.~6--7,
\S2.5, Prop.~2.3, pp.~8--9]{BadGlob}. The relation
$D\preceq D_0$ holds precisely when one can go from
$M(D_0)$ to $M(D)$ by finitely many replacements of a
linked pair by its union and intersection, deleting an
empty intersection. Zero replacements are allowed. In
this convention two adjacent singletons can become one
length-two segment.

\begin{lemma}\label{lem:up-order}
The relation $\preceq$ is preserved by restriction to
a finite extension of local fields. Suppose that
\[
          \bigoplus_a D_a\ \preceq\ \bigoplus_a D'_a ,
\]
and, in the two multisegments together, no cuspidal entry
in the support at one index is an unramified twist of
an entry at a different index. Then $D_a\preceq D'_a$
for every $a$.
\end{lemma}
\begin{proof}
In a linked pair choose a common supercuspidal representation, up to
norm powers, and use its irreducible Weil representation
$V$.

Write the restricted $V$ as a sum of irreducibles.
Indeed a real norm twist makes $V$ bounded, after which
we can restrict a unitary representation, and then undo
the twist. Norm powers restrict to the same powers of
the normalized norm by residue degree scaling. Each
segment therefore restricts to one segment of the
same length and with the same offsets for each occurrence
in that sum.

Make the given replacement separately on
each corresponding pair. Unions and intersections give
exactly the restrictions of the two resulting segments.
Index the occurrences separately during these operations,
so that repeated segments and coincidences with other
segments do not affect the argument. This proves the
first assertion by iterating.

For the second assertion each replacement stays on a
single orbit under integral norm twists and preserves
that part of the cuspidal support with multiplicities.
Consequently all its entries belong to one index.
Taking just the operations at the given index proves
the claim.
\end{proof}

\begin{lemma}[Separating the twists at a nonsplit place]
\label{lem:up-inertia}
Let $E/K$ be a finite Galois extension of number fields
with group $H$. Let $w\mid v$ be finite, $U$ an open
subgroup of $\mathcal O_{E_w}^\times$ and $N$ a positive
integer. There are two finite-order Hecke characters
$p=(\alpha,\beta)$ of $E$, trivial at infinity, such that
for every $a\ne b$ in $H\times H$ the restriction
\[
              \left.(\lambda_{a,w}(p)/\lambda_{b,w}(p))
                   \right|_U
\]
has order greater than $N$.
\end{lemma}
\begin{proof}
Put $T=\prod_{z\mid v}\mathcal O_{E_z}^\times$, and
let $i_g:U\to T$ insert $g^{-1}u$ at $g^{-1}w$, with
ones elsewhere.

For $g\ne g'$ the map $i_g/i_{g'}$
has infinite image. This is immediate if the target
components differ. Otherwise finite image would give
an open subgroup on which the two embeddings agree.
They would then agree on the field, since this subgroup
contains every $1+tx$ for each fixed $x\in E_w$ and
all sufficiently small nonzero rational $t$. Restriction
to $E$ would give $g=g'$.

Thus for each $a=(g,h)\ne b=(g',h')$ and each integer
$1\le r\le N$ the homomorphism
\[
 U\longrightarrow T^2,\qquad
 u\longmapsto
 \left((i_g(u)/i_{g'}(u))^r,(i_h(u)/i_{h'}(u))^r\right)
\]
has infinite image, since the $r$-torsion of $T$ is finite.
Let $M$ be the number of these homomorphisms. Pass to
one finite quotient of $T^2$ in which each image has
size greater than $M$, by retaining $M+1$ distinct points
from each image modulo sufficiently deep units.
In the character group of this quotient the fraction
annihilating each such image is at most $1/(M+1)$,
by counting characters of the quotient by that image.

Some character therefore annihilates none. Its two
restrictions to $T$ prescribe unit characters at the
places above $v$. Extend each trivially across a local
uniformizer and apply Lemma~\ref{lem:char} to both sets
of prescriptions. No ratio on $U$ has a trivial $r$-th
power for $1\le r\le N$, as required.
\end{proof}

\begin{theorem}\label{th:up-finite}
Under marked products over the admissible fields,
Theorems~\ref{th:regular-product-support}, \ref{th:regular-product-exist}
and~\ref{th:regular-product-finite} hold for every
$E\in\mathcal F_{\rm cyc}$. In particular the finite
parameters prescribed in Theorem~\ref{th:regular-product-finite}
occur simultaneously, with the ordered quotient at
infinity. All shifts and ramification allowed there
are still allowed.
\end{theorem}

\begin{proof}
Existence and uniqueness are in Corollary~\ref{cor:regular-product-up}.
We prove the finite-place conclusion by induction on
the tower, the cited theorems giving the initial case.
Write $E/K$ for one prime cyclic step, $H$ for its group
and $w\mid v$ for the place under consideration. Use $B,I$
for the two transfers of Corollary~\ref{cor:up-ranks}.
For every isobaric sum $W$ over $K$ one has
\begin{equation}\label{eq:up-full-bc}
   \mathcal D_w(BW)=\mathcal D_v(W)|_{W_{E_w}},
\end{equation}
where the notation keeps the monodromy. At a split place
this is the split rule of strong cyclic lifting.

Otherwise
remove the real shift of each member separately. By
\cite[Ch.~3, Thm.~5.1, pp.~212--213]{AC},
the local identification following Theorem~\ref{th:lab-local} and \eqref{eq:point-res},
its lifted support gives precisely
the restricted Weil support. The global lift here is that of \cite{AC}, since
the infinite places need not split. The local identification
uses tempered lifting and \eqref{eq:ell-transport}. The proposed segments after
restriction retain their lengths and real centers.
These centers lie strictly between $-1/2$ and $1/2$,
and the same holds for the actual lifted unitary isobaric sum.
On each integral norm orbit both lists of segments are
nested by the proof of Corollary~\ref{cor:regular-product-tempered}.
Hence their common support determines identical segments.
Restore the shift of that member and add over members.
This proves \eqref{eq:up-full-bc} without any common
bound on the real shifts of $W$.

Write $X*Y$ for the weak tensor. The sums may have
arbitrary real shifts. For $a=(g,h)\in H^2$ put
\[
 C_a=X^g*Y^h,\qquad
 D_a=\mathcal D_w(X^g)\otimes\mathcal D_w(Y^h),\qquad
 D'_a=\mathcal D_w(C_a).
\]
For any pair $p=(\alpha,\beta)$ of finite-order Hecke
characters of $E$, set
\[
          W(p)=I(X\alpha)*I(Y\beta).
\]
We have
\begin{equation}\label{eq:up-polarize}
 BI(Z)=\boxplus_{g\in H} Z^g,\qquad
 BW(p)=\boxplus_{a\in H^2} C_a\otimes\lambda_a(p).
\end{equation}
For the first equality the roots at a good split place are
the union of the conjugate multisets. At a good inert place
induction replaces a root $\alpha$ by the roots of
$T^{|H|}-\alpha$. Lifting raises each to the power $|H|$,
giving $|H|$ copies of $\alpha$, as on the right since every
conjugate fixes the place and the unramified class.
The second equality follows by substitution at good places.
Theorem~\ref{th:strong} proves both identities, also for
arbitrary unitary Hecke characters.

By the induction hypothesis at $v$,
\[
   \mathcal D_v(I(X\alpha))\otimes\mathcal D_v(I(Y\beta))
                        \preceq \mathcal D_v(W(p)).
\]
Indeed each local member on the right is generic up
to twist, so it is the irreducible product of its
separate segments. Normalize induction in stages.
Restrict the displayed relation by
Lemma~\ref{lem:up-order}. By \eqref{eq:up-full-bc}
and \eqref{eq:up-polarize} it reads
\begin{equation}\label{eq:up-colored}
 \bigoplus_a D_a\otimes\lambda_{a,w}(p)
     \preceq \bigoplus_a D'_a\otimes\lambda_{a,w}(p).
\end{equation}

Take an open subgroup $U$ of the local units on which
the central characters of every cuspidal support entry
of every $D_a,D'_a$ are trivial. When the ranks are
positive, take $p$ as in Lemma~\ref{lem:up-inertia}
with $N=r(X)r(Y)$. Two entries at different indices
which became unramified twists would have some common
rank $r\le N$. Comparing central characters on $U$
would make the $r$-th power of the ratio trivial,
a contradiction. We can thus separate the indices
in \eqref{eq:up-colored} by Lemma~\ref{lem:up-order}.
Untwisting the part at $(1,1)$ gives
\begin{equation}\label{eq:up-order}
        \mathcal D_w(X)\otimes\mathcal D_w(Y)
                         \preceq \mathcal D_w(X*Y).
\end{equation}
Empty factors give the rank-zero identity.

Elementary replacements preserve the cuspidal support,
so \eqref{eq:up-order} gives \eqref{eq:regular-product-support}.
If the target on the left consists of singletons,
no replacement could have occurred. Indeed the sum
of squared segment lengths strictly increases under
each replacement, by twice the product of the two
positive differences between the old lengths and
the intersection length. A list of singletons has
the least possible sum for its total length. Thus if
both factors are spherical, every local member of
the product has only unramified singleton segments.
It is generic up to twist, so their induction within
that member is irreducible and spherical.

For general factors \eqref{eq:up-order} gives exactly
the required local constituent by induction in stages
on the generic members. The same argument with
\cite[Lemma~1 and Prop.~2]{LangAut} as in
Theorem~\ref{th:regular-product-finite} gives simultaneous
automorphic occurrence, since we have the spherical
constituent almost everywhere. Uniqueness with these
components follows by Proposition~\ref{prop:flath}.
When the resulting members have a common real shift,
the entire induction at $w$ is irreducible by the
strict center bound after that common twist is removed.
This gives \eqref{eq:regular-product-finite}, completing the
induction.
\end{proof}

In what follows, references to the finite-place assertions
of Theorems~\ref{th:regular-product-support}, \ref{th:regular-product-exist}
and~\ref{th:regular-product-finite} on $\mathcal F_{\rm cyc}$ include
Theorem~\ref{th:up-finite}. In particular the inequalities
for real centers below use these extended assertions.

\begin{lemma}[Comparison of real centers]\label{lem:regular-product-centers}
For a parameter $D$ at a finite place let $Z(D)$ be
the multiset of real segment centers, each repeated with
the full rank of that block. Thus a summand given by
a bounded Weil module of dimension $a$ times $\nu^t$
and a centered string of length $h$ contributes $ah$
copies of $t$. Write $Z_v(A)=Z(\mathcal D_v(A))$.
Under the hypotheses of Theorem~\ref{th:up-finite},
for every convex real function $f$,
\begin{equation}\label{eq:regular-product-centers}
   \sum_{x\in Z_v(X)}\sum_{y\in Z_v(Y)} f(x+y)
                 \le\sum_{z\in Z_v(A)}f(z).
\end{equation}
\end{lemma}

\begin{proof}
Write $I$ for the induction of the local members of
$A$. They are generic up to twist, so $I$ is an
induction of segments. Its list of real centers
with ranks is $Z_v(A)$. The list for the prescribed
constituent $Q_v$ is the list of $x+y$ on the left
by decomposition of the bounded parts and the centered
strings. By Theorem~\ref{th:up-finite} and the multisegment
criterion preceding Lemma~\ref{lem:up-order}, it suffices to
prove that one replacement of a linked pair cannot increase
the sum of $f$ over the centers.

On a common cuspidal line write the real exponents of the
segments as $[a,b]$ and $[c,d]$ with $a<c$, $b<d$.
The union and intersection have centers
\[
           (a+d)/2,\qquad (b+c)/2,
\]
omitting the second when the segments are adjacent.
Both lie between the old centers $(a+b)/2$ and $(c+d)/2$.
The total rank and the sum of the centers weighted by rank
are unchanged, since the support with multiplicities is unchanged.
Let $L$ be the affine function agreeing with $f$ at the old centers.
By convexity $f\le L$ between them. Thus, counting ranks,
\[
 \sum_{\rm new} f(z)\le\sum_{\rm new} L(z)
     =\sum_{\rm old} L(z)=\sum_{\rm old} f(z).
\]
Iteration gives \eqref{eq:regular-product-centers}.
\end{proof}

\begin{corollary}\label{cor:regular-product-zero}
At a finite place where both given monodromy operators
vanish, \eqref{eq:regular-product-finite} holds even for arbitrary
real twists in the three isobaric sums.
\end{corollary}
\begin{proof}
The sum of squared real support exponents of a parameter
exceeds the sum of squared real centers by
\[
              \sum_{\text{blocks}}\frac{ah(h^2-1)}{12},
\]
using the notation of Lemma~\ref{lem:regular-product-centers}.
This is the sum of the squares of the centered
progressions. The support sum is the same for $Q_v$
and for the direct sum on $A$ by
Theorem~\ref{th:regular-product-support}. On $Q_v$ the displayed
difference is zero. By \eqref{eq:regular-product-centers} with
$f(z)=z^2$ it must also be zero on $A$. Thus every
resulting string is a singleton, as desired.
\end{proof}

\subsection{Real exponents and tensor powers}
\label{sec:regular-product-height}

\sectionopening{In this subsection, we compare the exponents at
different places by taking tensor powers. Theorem~\ref{th:regular-product-height}
relates the largest exponent to the real twists of the cuspidal
summands. Corollary~\ref{cor:regular-product-coset} gives a temperedness
criterion when the exponents at one finite place lie in a coset of $\Z$.}

Assume marked products over the admissible fields and take
$F\in\mathcal F_{\rm cyc}$ unless otherwise specified.
By Theorem~\ref{th:up-finite}, the support, existence and
finite constituent theorems apply over every such $F$.
Write $P*D$ for the unique weak tensor.
This operation distributes
over sums, commutes with twists and duals and is associative,
by the good roots and Theorem~\ref{th:strong}. We give
the power comparison of \textit{constantterm} \cite{CT} and explain
why a single finite place can suffice for a temperedness
criterion.

For any finite $v$ and isobaric sum $P$, let $E_v(P)$ consist of
the real numbers $\log_{q_v}|\alpha|$ for the eigenvalues
$\alpha$ of geometric Frobenius on $\mathcal U_v(P)$.
Take the whole Weil space, with multiplicities. This
convention makes a twist by $|\det|^a$ translate the
numbers by $-a$. The list is independent of the lift.
Indeed each irreducible smooth Weil summand is a bounded
one times a real norm power, by factoring out the
absolute value of the determinant per rank.

A power of
Frobenius centralizing the finite inertia image is scalar
there, and after normalization has modulus one. For a
bounded part all the eigenvalues of every lift have
modulus one. At a spherical place this gives the same
list from the Satake roots. For a unitary isobaric sum $P$,
$E_v(P)$ is symmetric under negation by Hermitian
duality. When the monodromy operator is zero all its
entries belong to $(-1/2,1/2)$ by generic unitarity.

\begin{theorem}\label{th:regular-product-height}
Let $P$ be a nonempty unitary isobaric sum.
\begin{enumerate}
\item At all finite places $v$ where $P$ has zero
monodromy, the multiset $E_v(P)$ is one and the same
multiset $E(P)$. Put $c(P)=\max E(P)$, so that
$0\le c(P)<1/2$.
\item For any nonempty unitary isobaric sum $D$ write $b(P,D)$
for the largest absolute real shift in $P*D$. Then
\begin{equation}\label{eq:regular-product-max}
 b(P,D)\le\min(c(P),c(D)),\qquad
 c(P)=\sup_{D} b(P,D).
\end{equation}
It suffices to take $D$ a single unitary cuspidal representation of arbitrary
positive rank in the supremum.

\item The following are equivalent. The number $c(P)$ is
zero. All powers $P^{*m}$ are unitary isobaric sums. Every product
$P*D$ with a unitary isobaric sum $D$ is a unitary isobaric sum. Finally,
$P$ is tempered at every finite place.
\end{enumerate}
\end{theorem}
\begin{proof}
For real $t$ put
\[
       M_v(P,t)=\sum_{x\in E_v(P)} e^{tx}.
\]
By Theorem~\ref{th:regular-product-support} the function $M_v$ is
multiplicative for $*$, since on a tensor the eigenvalues
of Frobenius multiply.

For each $m\ge1$ write
\[
      P^{*m}=\boxplus_i D_{m,i}|\det|^{a_{m,i}},
 \qquad C_m(t)=\sum_i r(D_{m,i})e^{-ta_{m,i}},
\]
with unitary cuspidal representations $D_{m,i}$. At every finite $v$ the
symmetry of $E_v(D_{m,i})$ gives
$M_v(D_{m,i},t)\ge r(D_{m,i})$. If $P$ has zero
monodromy at $v$, then so does every $D_{m,i}$ there
by induction from Corollary~\ref{cor:regular-product-zero}.
The strict center bound now gives
\[
              C_m(t)\le M_v(P,t)^m\le e^{|t|/2} C_m(t).
\]
Compare two such places, take $m$-th roots and let
$m$ tend to infinity.

The two exponential sums are
equal for every $t$. Their largest exponents and
multiplicities agree by letting $t$ tend to $+\infty$,
and subtraction proves equality of the multisets.
There are such places since almost every component
is spherical. More generally, we have
\begin{equation}\label{eq:regular-product-major}
             M_v(P,t)\ \ge\ \sum_{x\in E(P)} e^{tx}
              \qquad(v\text{ finite},\ t\in\R)
\end{equation}
by retaining just the lower bound at $v$.

The first bound of \eqref{eq:regular-product-max} follows from
Lemma~\ref{lem:regular-product-shifts} in both orders. Let $b$ be
the supremum over the single cuspidal representations in that formula.
In forming a power by multiplying successively by $P$,
each unitarized member acquires shifts of absolute value
at most $b$ at that step. Thus $|a_{m,i}|\le(m-1)b$.
At one spherical place of $P$, all the $D_{m,i}$ are
spherical by Theorem~\ref{th:up-finite}, and
\[
              m c(P)<(m-1)b+1/2 .
\]
This proves the reverse inequality in the supremum.
It also shows directly that if all powers are unitary,
then $c(P)=0$ by using zero for every shift.

If $c(P)=0$ every product with a unitary isobaric sum is unitary,
in particular all powers by induction. At each finite $v$,
Theorem~\ref{th:regular-product-finite} applied successively now
identifies the actual parameter of every power with
$\mathcal D_v(P)^{\otimes m}$. If a block has real center
exponent $x$, tensor that block $m$ times. Its bounded Weil
part decomposes into bounded summands and the tensor of
the centered strings is a nonempty sum of centered strings.
Hence the product has a block of center exponent $mx$.
Unitary genericity on every member requires $|mx|<1/2$
for every $m$, forcing $x=0$. This proves temperedness
at all finite places, and its converse implication for
$c(P)$ follows at a spherical place.
\end{proof}

\proofstep{Attainment in a finite rank}
We sharpen \eqref{eq:regular-product-max}. There is a
single cuspidal representation attaining the indicated supremum.
The argument also reduces a possible failure
of temperedness to a special case of the
product of a cuspidal representation with its own dual.

For an isobaric sum $A$ call the number $-a$
the growth exponent of a member $D|\det|^a$
with $D$ unitary and $a$ real. Thus its roots
at a spherical place are multiplied by $q_v^{-a}$
relative to those of $D$. For $j\ge1$ write
$b_j(P)$ for the maximum growth exponent in
$P^{*j}$. The shifts occur symmetrically, since
$\overline{P^{*j}}=(P^{*j})^\vee$ at good places
and hence as sums, by Theorem~\ref{th:strong}.
In particular $b_1(P)=0$ and $b_2(P)=b(P,P)$.
The same symmetry holds for $P*D$ with both
sums unitary.

\begin{lemma}\label{lem:regular-product-moment}
For unitary isobaric sums $P,D$ as above one has
\[
 \begin{gathered}
 2b_j(P)\le b_{j-1}(P)+b_{j+1}(P)\quad (j\ge2),
             \qquad b_2(D)=b(D,D^\vee),\\
              j\,b(P,D)\le b_j(P)+b_2(D)
                              \quad (j\ge2).
 \end{gathered}
\]
\end{lemma}
\begin{proof}
Fix a finite set $J$ including the infinite
places and all exceptions for any finite collection
of the products being compared. For an isobaric sum $A$ with
maximum growth exponent $b$ let $p_h(A_v)$ denote
the $h$-th power sum of its roots. The series
\begin{equation}\label{eq:regular-product-abscissa}
                  \sum_{v\notin J,\ h\ge1}
             \frac{|p_h(A_v)|^2}{h q_v^{h s}}
\end{equation}
has abscissa of convergence $1+2b$.

Indeed write $A=\boxplus_i D_i|\det|^{-x_i}$
with $x_i\le b$ and $D_i$ unitary cuspidal representations. For
real $s>1+2b$ the series is the real logarithm
of
\[
       \prod_{i,l} L^J(s-x_i-x_l,D_i\times D_l^\vee).
\]
For a finite set of good places this follows
by the power series for the logarithm of each
Euler product and unitarity. The finite product
is positive by this expression. Pass to the limit
by Section~\ref{sec:strong}, using convergence to
nonzero values on the right and nonnegativity of
all the terms on the left.

As $s$ decreases to
$1+2b$, a diagonal term for a maximal $x_i$ has
a pole. Every limiting argument is at least one
and the boundary theorem precludes cancellation.
Thus \eqref{eq:regular-product-abscissa} diverges at
$1+2b$. Enlarging $J$ by any finite set does
not affect this proof.

Apply this observation to $P^{*j}$ and to $P*D$.
Their numerators in \eqref{eq:regular-product-abscissa} are
$|p_h(P_v)|^{2j}$ and
$|p_h(P_v)|^2|p_h(D_v)|^2$ respectively.
The second is unchanged on dualizing $D$, so
taking $P=D$ gives the asserted equality.
Cauchy--Schwarz between the neighboring powers
gives convexity of their abscissae. More explicitly
one uses an exponent of convergence for each
neighbor and their arithmetic mean in the middle,
then decreases the two chosen exponents to their
abscissae.

For the last assertion take the
weighted geometric mean of the three numerators
\[
             |p_h(P_v)|^{2j},\qquad
             |p_h(D_v)|^4,\qquad
             |p_h(D_v)|^2
\]
with weights $1/j,1/j,1-2/j$, omitting a term
of weight zero. The result is exactly the
numerator for $P*D$. H\"older's inequality
with the same weights on the exponents of
convergence gives
\[
 1+2b(P,D)\le
    \frac{1+2b_j(P)}j+\frac{1+2b_2(D)}j
                                  +1-\frac2j .
\]
This proves the lemma.
\end{proof}

\begin{proposition}\label{prop:regular-product-maximum}
Write $c=c(P)$. Let $\mathcal S$ be the additive
monoid in $\R_{\ge0}$ generated by all $c-x$ for
$x\in E(P)$, including zero, and put
\[
          N=\#\big(\mathcal S\cap[2c,1)\big).
\]
Then $1\le N<\infty$ and
\[
  d_j=jc-b_j(P) \quad\text{is constant for }j\ge N .
\]
Let $d$ be its eventual value. The supremum in
\eqref{eq:regular-product-max} is a maximum. Among single
unitary cuspidal representations $D$ with $b(P,D)=c$ the two minima
\begin{equation}\label{eq:regular-product-minima}
                  \min_D b(D,D^\vee)=\min_D c(D)=d
\end{equation}
are attained by the same cuspidal representation, of rank at most
$r(P)^N$. Every cuspidal representation attaining both minima has
\begin{equation}\label{eq:regular-product-linear}
             b_j(D)=(j-1)d\qquad(j\ge1).
\end{equation}
\end{proposition}

\begin{proof}
There are only finitely many positive generators
of $\mathcal S$, and each can occur only a bounded
number of times in a sum below one. Also $-c$ is
in $E(P)$, so $2c$ belongs to the indicated set.
The case $c=0$ gives $N=1$ and $d_j=0$ by
Theorem~\ref{th:regular-product-height}. The trivial character
attains both minima and the asserted maximum.
For any $D$ attaining both minima in this case
all its powers are unitary by the same theorem.

Suppose $c>0$. Multiplying successively by $P$
increases the maximum growth exponent by at most
$c$, by \eqref{eq:regular-product-max} applied to each
unitary part. Thus $d_j$ is nondecreasing,
starting at $c$. At a common good place the
largest exponent in $P^{*j}$ is $jc$, whereas
each member contributes exponents strictly below
$b_j(P)+1/2$. Hence $d_j<1/2$. For a member
$D|\det|^{-b_j(P)}$ its two extreme exponents
$b_j(P)\pm c(D)$ occur among the sums of $j$
entries of $E(P)$. Subtracting each from $jc$
gives $d_j\mp c(D)$ in $\mathcal S$. Adding
the two shows $2d_j\in\mathcal S\cap[2c,1)$.

By Lemma~\ref{lem:regular-product-moment} the successive
differences of $d_j$ are nonincreasing. Once a
difference is zero, all later differences vanish.
There can be at most $N-1$ strictly positive
differences, proving the asserted bound on the
stationary index.

Since $b_{N+1}(P)=b_N(P)+c$, a member at the
largest growth exponent of $P^{*(N+1)}$ comes
from a member $D|\det|^{-b_N(P)}$ of $P^{*N}$
with $b(P,D)=c$. Any smaller initial exponent
or smaller increment would give a strict
inequality. This $D$ has rank at most $r(P)^N$
and $c(D)\le Nc-b_N(P)=d$ by its extreme
exponents at a good place. For \emph{every}
maximizer $D$, the last assertion of
Lemma~\ref{lem:regular-product-moment}, taken at
$j\ge\max(2,N)$, gives
\[
              d=jc-b_j(P)\le b_2(D)
                      =b(D,D^\vee)\le c(D).
\]
This proves \eqref{eq:regular-product-minima}. Finally if
$b_2(D)=c(D)=d$, the defects for $D$ in degrees
one and two are already equal. The same monotonicity
and concavity give \eqref{eq:regular-product-linear}.
\end{proof}

In particular, under the marked-products
hypothesis, to prove temperedness in all ranks
it would suffice to exclude single unitary cuspidal representations
$D$ satisfying
\[
                         0<c(D)=b(D,D^\vee).
\]
Conversely any failure of temperedness at a finite
place produces such a cuspidal representation by
Theorem~\ref{th:regular-product-height} and
Proposition~\ref{prop:regular-product-maximum}.
The rank bound depends on the gaps in $E(P)$.
It does not give a uniform finite list of ranks
independent of the factor.

\proofstep{Consequences of weak tensor products}
Here is a version over an arbitrary fixed
number field, assuming just the following
statement over that field.
\begin{quote}
Every pair of unitary cuspidal representations of positive rank
admits an isobaric weak tensor. Real shifts are
allowed in this tensor.
\end{quote}
By Theorem~\ref{th:finite-line} it is equivalent
to the finite sum criterion for those pairs with
a choice of $S$ for each pair.

For the deductions
from this hypothesis we need only the ordinary
cuspidal theory of pairs, the local bounds for
spherical unitary generic representations and
strong multiplicity one. In particular no matching
of ramified parameters is needed. We make this
variant explicit to separate the consequences of
weak existence from the stronger assertions on
local components.

Throughout this argument the unitary isobaric sums are nonempty. Extend products to shifted sums by distributing
and restoring the shifts. The good roots and
Theorem~\ref{th:strong} still give all the
algebraic rules for $*$. For a unitary isobaric sum
$P$ order the numbers
\[
                     \log_{q_v}|\alpha|,
                         \qquad \alpha\in s_v(P)
\]
at spherical places. We claim that as
$q_v\to\infty$ the sorted tuple converges. Denote
the limiting multiset by $E_\infty(P)$ and its
maximum by $c_\infty(P)$. This notation refers to
a limit over finite places.

Indeed the tuples are in the compact cube with
coordinates in $[-1/2,1/2]$. For every fixed
$m\ge1$ and real $t$ the bounds
\[
             C_m(t)\le M_v(P,t)^m\le e^{|t|/2}C_m(t)
\]
in the proof of Theorem~\ref{th:regular-product-height}
hold outside a finite set depending on $m$.
Here $M_v$ is just the exponential sum of the
spherical exponents. For each of two limiting
tuples pass to the limit with $m$ fixed. The
ratio of their positive exponential sums is
between $e^{-|t|/(2m)}$ and $e^{|t|/(2m)}$.

Let $m$ tend to infinity. Equality for every
$t$ identifies the tuples as in that proof,
and compactness gives convergence. The symmetry
under negation persists. In every fixed finite
identity of weak products we may pass to these
limits, since sorting, forming pairwise sums
and taking unions commute with convergence of
fixed finite lists.

In fact, if $k$ entries attain the limiting
maximum $a=c_\infty(P)$, then
\begin{equation}\label{eq:limit-max}
                         a\le\frac{k-1}{2k}.
\end{equation}
To prove this, divide all roots at $v$ by
$R_v=\max_{\alpha\in s_v(P)}|\alpha|$.
For the top $k$ divided roots one of the first
$k$ power sums has modulus at least a positive
constant depending only on $k$. This follows
by compactness of the tuples in the closed unit
disk with at least one coordinate on its
boundary. If all those sums vanished, Newton's
identities would give the polynomial $T^k$,
a contradiction.

The other divided roots, if
any, tend uniformly to zero because of the gap in
the limiting tuple. Fix $\epsilon>0$. At every
sufficiently large spherical place, some
$1\le h\le k$ therefore has
\[
             |p_h(P_v)|\gg_k R_v^h
                               \gg q_v^{h(a-\epsilon)} .
\] If
\eqref{eq:limit-max} failed we could take
$\epsilon,u>0$ with
$k(1+u-2(a-\epsilon))<1$. The terms at these
places in \eqref{eq:regular-product-abscissa} with
$s=1+u$ would each contribute at least a
constant times $q_v^{-1}$. This sum diverges
by the pole of the trivial pair at one, since
the terms with $h\ge2$ in its logarithm stay
bounded by
$\sum_v q_v^{-2}/(1-q_v^{-1})<\infty$.
This contradiction proves the claim.

Consequently $c_\infty(P)<1/2$. Apply
Lemma~\ref{lem:regular-product-shifts} with bound
$c_\infty(P)+\epsilon$ for one factor and then
let $\epsilon$ decrease to zero. Interchanging
the two sums gives
\[
             b(P,D)\le\min(c_\infty(P),c_\infty(D)).
\]
Lemma~\ref{lem:regular-product-moment} uses just the weak
identities. All of Proposition~\ref{prop:regular-product-maximum}
now holds with $E_\infty,c_\infty$ in place of
$E,c$. Indeed the proof uses the lists of exponents
only in identities for a fixed power or fixed pair,
so use the limiting identities just proved.
For $c_\infty(P)=0$ use the last displayed bound
and induction on powers for the zero case.
Under the original marked-products hypotheses
over fields in $\mathcal F_{\rm cyc}$ one has
$E_\infty(P)=E(P)$ by
Theorem~\ref{th:regular-product-height}. Under weak
existence alone the limit argument gives no
such identity at an individual place.

\proofstep{Closure at the largest exponent}
Still assume just weak existence over the fixed
field. Fix a unitary isobaric sum $P$ with
$c=c_\infty(P)>0$. Use the monoid $\mathcal S$
of Proposition~\ref{prop:regular-product-maximum} for the
limiting exponents. Consider the single unitary
cuspidal representations $X$ such that
\begin{equation}\label{eq:allowed-gaps}
              c_\infty(X)-x\in\mathcal S
                            \qquad(x\in E_\infty(X)).
\end{equation}
A member of $P$ with maximum $c$
has this property. The values $2c_\infty(X)$
belong to the finite set $\mathcal S\cap[0,1)$.
Thus among these cuspidal representations the maximum
\[
                         e=\max_X c_\infty(X)
\]
exists and $c\le e<1/2$.

Let $\mathcal D$ be
the nonempty set of cuspidal representations attaining it in
\eqref{eq:allowed-gaps}. For each $X$ let $k(X)$
be the multiplicity of its maximum, and extend
$k$ to sums of members of $\mathcal D$ by
addition. For $Y\in\mathcal D$ and $X$ satisfying
\eqref{eq:allowed-gaps} write $T(X,Y)$ for the
sum of unitary parts of the occurrences with
growth exponent $c_\infty(X)$ in $X*Y$.

\begin{proposition}\label{prop:regular-product-leading}
For such $X,Y$ every member of $T(X,Y)$ belongs
to $\mathcal D$, and
\[
                     k(T(X,Y))=k(X)k(Y).
\]
In particular this sum is nonempty. Write
$[Z:B]$ for the multiplicity of $Z$ in $B$.
For $Y,Z\in\mathcal D$,
\begin{equation}\label{eq:leading-adjoint}
           [Z:T(X,Y)]=[Y:T(X^\vee,Z)].
\end{equation}
On sums of members of $\mathcal D$ the operation
$T$, extended by addition in each variable, is
commutative and associative. Every $Y\in\mathcal D$
satisfies
\[
   b(Y,Y^\vee)=e,\qquad
     E_\infty(Y)\cap(-e,e)\ne\varnothing,\qquad
                    r(Y)\ge 2k(Y)+1 .
\]
\end{proposition}

\begin{proof}
Write $a=c_\infty(X)$. Consider an occurrence
$U|\det|^{-g}$ contributing to the largest
limiting exponent $a+e$ of $X*Y$. Then
$g+c_\infty(U)=a+e$. Every gap from the
maximum for $U$ is a gap from $a+e$ for this
product, hence a sum of one gap from each
factor. Thus $U$ satisfies
\eqref{eq:allowed-gaps}, so $c_\infty(U)\le e$.
Since $g\le a$, both inequalities are equalities.

Conversely suppose $g=a$. Compare
\[
 L^J(s,(X*Y)\times U^\vee)
            =L^J(s,(X*U^\vee)\times Y)
\]
by the good roots with sufficiently many places
omitted. Every growth exponent on both product
sums is at most $a$, by the bound with first
factor $X$ on each side. The pole order at
$1+a$ on the left is precisely the multiplicity
of $U|\det|^{-a}$ by Section~\ref{sec:strong}.
On the right the pole order is the multiplicity
of $Y^\vee|\det|^{-a}$ in $X*U^\vee$. Conjugation
preserves the real shift and dualizes the unitary
parts.

Since it commutes with $*$ by the good
roots and Theorem~\ref{th:strong}, this last
multiplicity is that of $Y|\det|^{-a}$ in $X^\vee*U$.
This proves the asserted reciprocity of
multiplicities. In particular $X^\vee*U$
contains $Y|\det|^{-a}$. Taking largest
limiting exponents gives $a+c_\infty(U)\ge a+e$.
The opposite inequality follows for $X*Y$
from the given occurrence. Thus $c_\infty(U)=e$
and this is one of the occurrences already
considered in the first paragraph.

It follows by counting the multiplicity of $a+e$
that $k(T(X,Y))=k(X)k(Y)$. For three members of
$\mathcal D$ each multiplication by a single
member adds at most $e$ to any growth exponent.
Thus the sum with growth exponent $2e$ in
the triple product is obtained precisely by
applying $T$ twice. This proves associativity,
and commutativity is immediate on this set.

Finally $\mathcal D$ is closed under duality
by symmetry of exponents. The sum $Y*Y^\vee$
therefore has occurrences of growth $e$ whose
unitary parts have maximum $e$ of total multiplicity
$k(Y)^2$. By symmetry within these parts their
bottom exponents give $k(Y)^2$ zeros after
shifting. The occurrences with growth $-e$ give
a further $k(Y)^2$ zeros. But $Y*Y^\vee$ also
contains the unshifted trivial character. Indeed
its standard incomplete product has the diagonal
pole at one and a cuspidal summand can contribute
a pole there only if it is that character, since
all shifts have absolute value below $1/2$.
If $E_\infty(Y)$ contained only $\pm e$, the
multiplicity of zero in the pairwise sum would
be exactly $2k(Y)^2$, a contradiction.
\end{proof}

Thus a nonzero limiting maximum would require a
whole collection with the multiplication and
adjunction above. The conclusion about an interior
exponent in particular forces $\mathcal S$ to
contain an element in $(0,e]$, by symmetry. For
example if the original tuple consists of just
$\pm c$ then necessarily $2c\le e<1/2$.
These deductions are conditional on weak existence
over the chosen field. We now return to the
marked-products hypothesis and the actual local
exponents over a field in $\mathcal F_{\rm cyc}$.

\begin{corollary}\label{cor:regular-product-coset}
Let $P$ be a nonempty unitary isobaric sum.
Suppose that at some finite place $v$ the entries of
$E_v(P)$ lie in a single coset $a+\Z$. Then $P$ is
tempered at every finite place. In particular this applies
to a unitary cuspidal representation with a square-integrable modulo center
component at one finite place.
\end{corollary}
\begin{proof}
By symmetry $2a\in\Z$. Assume inductively that $P^{*(m-1)}$
is unitary. Every shift $u$ in $P^{*m}$ has $|u|<1/2$
by \eqref{eq:regular-product-max}. Its member gives a nonempty
submultiset of $E_v(P^{*m})$ symmetric about $-u$.

But all entries of this list lie in $ma+\Z$ by
Theorem~\ref{th:regular-product-support}. A reflected pair thus
gives $-2u\in 2ma+\Z=\Z$, even when both entries coincide.
It follows that $u=0$. Starting with $m=2$ gives the
power condition of Theorem~\ref{th:regular-product-height}.
A unitary square-integrable modulo center component
is a single centered string on a bounded irreducible,
so its exponents have the required spacing.
\end{proof}

\paperpart{Exponent bounds in small ranks}\label{part:smallrank}

\section{The symmetric square test and rank six}\label{sec:grp23}

\sectionopening{In this section, we test the largest exponent by symmetric squares and treat the three extreme phases in rank six.}

Throughout this part we assume marked products over the admissible
fields and take $F\in\mathcal F_{\rm cyc}$, unless otherwise specified.
We retain the notation $E(P)$ and $c(P)$ of
Theorem~\ref{th:regular-product-height}.

\subsection{A symmetric square test for the largest exponent}
\label{sec:regular-product-square}

\sectionopening{In this subsection, we use the symmetric square to
restrict the multiplicity of the largest exponent in
Theorem~\ref{th:regular-product-height}.}

There is a short way to exclude a largest positive
exponent of multiplicity one or two. It uses Takeda's
theorem for a symmetric square. We use the incomplete
Euler product and need holomorphy only strictly to the
right of one.

\begin{proposition}\label{prop:regular-product-square}
Let $P$ be a single unitary cuspidal representation of rank $n$. If
$c=c(P)>0$ and $k$ is its multiplicity in $E(P)$, then
\[
   3\le k\le\lfloor n/2\rfloor,\qquad
   c<\frac{k-1}{2k},\qquad
   c\le\frac{k-2}{2k}\quad\text{if $k$ is even}.
\]
In particular every unitary cuspidal representation of rank at most five is
tempered at every finite place. All its products with
unitary isobaric sums are unitary and satisfy \eqref{eq:regular-product-finite}.
\end{proposition}

\begin{proof}
The upper bound on $k$ follows from symmetry. Write
$W=P*P^\vee=\boxplus_i D_i|\det|^{a_i}$, with $D_i$
unitary cuspidal representations. All $|a_i|\le c$ by
Theorem~\ref{th:regular-product-height}. For a sufficiently
large finite set $J$ containing infinity and the
nonspherical places of these data form
\begin{equation}\label{eq:regular-product-sym}
\begin{split}
 H(s)={}&\prod_i L^J(s+2a_i,D_i,\operatorname{Sym}^2)\\
        &{}\cdot\prod_{i<j}L^J(s+a_i+a_j,D_i\times D_j).
\end{split}
\end{equation}
This is the symmetric square Euler product of the
whole sum, since the indices $i$ distinguish occurrences.
For $r(D_i)\ge3$ use Takeda
\cite[Cor.~5.8, p.~60]{TakedaSquare} with trivial twist.
More precisely, write $D_i=D_i^0|\det|^{it}$, $t\in\R$, so that
$\omega_{D_i^0}$ is trivial on the positive split factor. Then
\[
 L^J(s,D_i,\operatorname{Sym}^2)
 =L^J(s+2it,D_i^0,\operatorname{Sym}^2).
\]
Thus the possible translated pole still has real part one.
We use holomorphy to the right of that line and meromorphy
near it.

For $r(D)=2$ one has
\[
 L^J(s,D,\operatorname{Sym}^2)
       =L^J(s,D\times D)/L^J(s,\omega_D),
\]
since the exterior square of the Satake class is its determinant.
The denominator is nonzero for $\Rea s>1$, and the quotient is
meromorphic near the boundary by ordinary pair and Hecke theory.

In rank one the corresponding factor is the Hecke
factor for the square of the character. These theorems
and ordinary pair theory give holomorphy for $\Rea
s>1+2c$. We may enlarge $J$ to cover the finitely
many omitted sets, since the reciprocals of the
additional local factors are entire.

Write $p_h(v)=\sum_{\alpha\in s_v(P)}\alpha^h$.
At $v\notin J$ the $h$-th power sum of $W$ is
$|p_h(v)|^2$. The $h$-th power sum of the symmetric
square in \eqref{eq:regular-product-sym} is therefore
\[
                   \tfrac12\big(|p_h(v)|^4+
                                          |p_{2h}(v)|^2\big).
\]
Indeed, adding the diagonal twice to the sum over
distinct ordered pairs and dividing by two counts each
unordered pair with repetition once. Expanding the
logarithm far to the right and exponentiating gives
an ordinary Dirichlet series for $H$ with nonnegative
coefficients, after collecting equal integer norms.
In particular the series dominates
\[
                 \tfrac12\sum_{v\notin J}
                     \big(|p_1(v)|^4+|p_2(v)|^2\big)q_v^{-s}
\]
on the real axis in its region of convergence.

For completeness, this series for $H$ converges for
real $s>1+2c$. Choose $s_0>s$ far to the right so the
series may be differentiated termwise at $s_0$. For
coefficients $b_l\ge0$ the Taylor series at $s_0$
evaluated at $s$ is
\[
 \sum_{j\ge0}\frac{(s_0-s)^j}{j!}
                 \sum_l b_l(\log l)^j l^{-s_0}
       = \sum_l b_l l^{-s}.
\]
The left side converges by holomorphy on the indicated
half-plane, and the interchange follows by nonnegativity.
In fact the same argument, using individual terms
from the exponential expansion, shows for every $h\ge1$
that
\begin{equation}\label{eq:regular-product-even}
  \sum_{v\notin J}\big(|p_h(v)|^4+|p_{2h}(v)|^2\big)
                     q_v^{-hs}<\infty\qquad(s>1+2c).
\end{equation}

We make precise the consequences for the top phases.
Put $z_i(v)=\alpha_i/q_v^c$ for the $k$ roots of
largest modulus. They are on the unit circle. The
other roots divided by $q_v^c$ have modulus at most
$q_v^{-\eta}$ for some fixed $\eta>0$, by constancy
of the exponent multiset. For every fixed $j\ge1$
\[
       q_v^{-jc}p_j(v)
             =\sum_{i=1}^k z_i(v)^j+O(n q_v^{-j\eta}).
\]
For each $h$ with $h(1-2c)<1$ the two power sums on
these phases of orders $h$ and $2h$ tend to zero in
the following sense.

For each fixed positive tolerance
the exceptional places have finite sum of $q_v^{-1}$.
Indeed choose $s>1+2c$ so close to the boundary that
$h(s-4c)<1$. On places where either phase sum exceeds
the tolerance in modulus, after omitting finitely many
small norms the summand in \eqref{eq:regular-product-even} is
bounded below by a fixed positive multiple of
$q_v^{-h(s-4c)}$. This proves the claim.

The sum of $q_v^{-1}$ over all places outside $J$
diverges. More precisely
\begin{equation}\label{eq:regular-product-harmonic}
           \sum_{v\notin J}q_v^{-1-u}
                   =\log(1/u)+O(1)\qquad(u\downarrow0).
\end{equation}
This follows by taking the logarithm of the partial
product of the trivial character with itself at $1+u$,
which has a simple pole there in the boundary sense
of Section~\ref{sec:strong}. The terms of prime-power
order at least two are bounded by convergence at two.
In particular the phase sum of order one cannot be
small as required for $k=1$.

Suppose $k\ge2$. On the compact space of $k$ unit phases,
vanishing of all power sums through order $\lfloor k/2\rfloor$
forces a rotated regular $k$-gon. In fact Newton's
identities give zero for the elementary symmetric
functions $e_j$ through that order. The identity
$e_{k-j}=e_k\overline{e_j}$ gives all the remaining
ones except $e_k$. Thus the monic polynomial of the
phases has only the leading and constant terms,
giving the assertion. Its power sum of order $k$ has
modulus $k$. By continuity and compactness this last
modulus is at least $k-\varepsilon$ as soon as the
first $\lfloor k/2\rfloor$ sums have sufficiently small
moduli, for any prescribed $\varepsilon>0$.

For even $k$ the inequality $c>(k-2)/(2k)$ gives
$h(1-2c)<1$ for every $h\le k/2$. Hence all these
first sums and also the sum of order $k$ must be
arbitrarily small outside a set of finite reciprocal
norm sum. This contradicts compactness and
\eqref{eq:regular-product-harmonic}. In particular $k=2$
is impossible for $c>0$.

Finally suppose $c\ge(k-1)/(2k)$ for odd $k\ge3$.
The same reasoning for $h\le\lfloor k/2\rfloor$
shows
\[
                  |p_k(v)|\ge (k-2\varepsilon)q_v^{kc}
\]
outside a set of finite reciprocal norm sum. Now
use the unshifted Rankin--Selberg logarithm. Its
diagonal pole is simple since $P$ is a single cuspidal representation.
For small $u>0$, retaining just the $k$-th terms gives
\[
\begin{split}
  \log(1/u)+O(1)
     &=\log L^J(1+u,P\times P^\vee)\\
     &\ge \frac1k\sum_{v\notin J}|p_k(v)|^2 q_v^{-k(1+u)}
       \ \ge\ \frac{(k-2\varepsilon)^2}{k}
                      \log(1/u)+O_\varepsilon(1).
\end{split}
\]
Indeed $k(1+u-2c)\le1+ku$, so the last step follows
from \eqref{eq:regular-product-harmonic} with $ku$ in place of
$u$. For sufficiently small $\varepsilon$ the last
coefficient exceeds one, a contradiction. This
proves the bounds. The assertion through rank five
follows from Theorems~\ref{th:regular-product-height}
and~\ref{th:regular-product-finite}.
\end{proof}

The first two phase sums can vanish simultaneously for
three phases, as for the three cube roots of unity.
Hence this last exclusion of a positive exponent in
small rank does not by itself apply to rank six.

\subsection{Three extreme phases in rank six}
\label{sec:regular-product-six}

\sectionopening{In this subsection, we study the case in which three
Satake parameters have the largest absolute value. This completes the
rank-six argument of Theorem~\ref{th:regular-product-six}.}

We adapt the three-phase argument of \textit{constantterm} \cite{CT}
to the symmetric square test above. All the means below
are over places of the original field.

\begin{lemma}\label{lem:regular-product-three}
For a finite multiset $D$ of complex numbers of modulus
one write $p_i(D)=\sum_{z\in D}z^i$. Let $U$ have three
entries and let $V$ be a conjugation-invariant submultiset
of the nine ordered ratios $U\overline U$. Put
\[
 x=|p_1(U)|^2,\qquad y=|p_2(U)|^2,\qquad
 d=|p_1(V)|^2+|p_2(V)|^2.
\]
For $|V|\in\{3,6,9\}$ and each $\varepsilon>0$ there is
a constant $K_\varepsilon$, uniform in $U,V$, such that
\begin{equation}\label{eq:regular-product-three}
              |x^2+y-4x|\le\varepsilon x+K_\varepsilon d.
\end{equation}
If $|V|=3$ and $U$ too is invariant under conjugation,
one also has
\begin{equation}\label{eq:regular-product-three-real}
              |x^2-4x|\le\varepsilon x+K_\varepsilon d .
\end{equation}
\end{lemma}

\begin{proof}
We first analyze $d=0$. When $|V|=9$ we have
$x=y=0$ directly. For $|V|=3$, vanishing of the first
power sum forces a rotated regular triangle. By
conjugation invariance this is the set of cube roots of
unity or its negative, since the single real vertex is
$1$ or $-1$. In either case $U$ has a primitive cube
ratio. In the negative case it has an antipodal pair
and a nonreal ratio equal to the negative of a primitive
cube root. The other member of the antipodal pair
reverses the sign of this ratio.

Let $|V|=6$. Each real entry contributes $1$ to $p_2(V)$
and each nonreal conjugate pair at least $-2$, so $V$ has at
most two real entries. With three nonreal pairs $V$ exhausts
the off-diagonal ratios and $x=y=3$. Otherwise there are two
nonreal pairs. If both real entries are $1$, the real parts
$a,b$ of the pairs satisfy $a+b=-1$, $a^2+b^2=1/2$, so
$a=b=-1/2$. If a $-1$ occurs, $U$ has an antipodal
pair, so the nonreal pairs must have representatives
$z,-z$. The equation $p_2(V)=0$ gives
$\Rea(z^2)=-1/2$. One of $z,-z$ is a primitive cube
root. Thus in both remaining cases we again have a
primitive cube ratio.

Whenever $U$ has such a ratio we may rotate it to
$\{1,\omega,w\}$ with $\omega^2+\omega+1=0$.
Set $a=1+\omega$, of modulus one. Then
\[
          x=|w+a|^2,\qquad y=|w^2-a^2|^2=x(4-x).
\]
This proves $x^2+y=4x$ when $d=0$ in all cases.
Writing $b=p_1(U)$ and $e=\prod_{z\in U}z$, we have
$p_2(U)=b^2-2e\overline b$. Thus
\[
             |x^2+y-4x|\le 2x^2+4x^{3/2}.
\]
This gives \eqref{eq:regular-product-three} near $x=0$.
On the complement, taken closed with $x$ bounded below
by a positive constant, the part where the left side
is at least $\varepsilon x$ is compact and contains
no zero of $d$. Indeed there are only finitely many
choices of the indices in the ratio list, and conjugation
invariance is closed. The required bound follows.

For the second assertion, up to a common sign we have
$U=\{1,z,\bar z\}$. This also covers three real entries.
If $d=0$ a primitive cube ratio is $z$ or $z^2$ up to
conjugation. Hence $\Rea z=\pm1/2$ and $x\in\{0,4\}$.
Near $x=0$ put $a=\Rea z$, so that $a$ is near $-1/2$
and $x=(1+2a)^2$. No ratio is $-1$ in this neighborhood.
If $V$ is real, $p_1(V)=3$. Otherwise $V$ consists
of $1$ and one conjugate pair, giving
\[
          p_1(V)=1+2a\quad\text{or}\quad
          1+2\Rea(z^2)=(1+2a)(2a-1).
\]
Thus $d\ge c_0x$ for some fixed $c_0>0$ throughout
that neighborhood. The preceding compactness
argument on its complement proves
\eqref{eq:regular-product-three-real}.
\end{proof}

\proofstep{The two orders at the shifted boundary}
Let $P$ be a unitary cuspidal representation with $c=c(P)>0$ and use
$W=P*P^\vee$ and $H$ of \eqref{eq:regular-product-sym}.
Use a common finite omitted set $J$, containing infinity,
all places over two and all nonspherical places in
the finitely many products under consideration. We
enlarge it further if needed. Let $C$ be the unitary isobaric sum of the members of $W$ of real shift $-c$, with
that shift removed. Thus these occurrences contribute
$q_v^c s_v(C)$ at good places. Let $m_D$ be the
multiplicities in $C$. Put
\[
          \kappa=\sum_D m_D^2,\qquad
          b=\text{pole order of }H\text{ at }1+2c,
\]
where an order below zero denotes a zero.

\begin{lemma}\label{lem:regular-product-orders}
The sum $C$ is self-dual. Every member $D$ has
$c(D)=c$. With $a(D)$ the pole order of
$L^J(s,D,\operatorname{Sym}^2)$ at $1$, we have
\begin{align}
 0\le a(D)&\le \mathbf 1_{D\simeq D^\vee},\notag\\
 \operatorname{poleord}_{1+2c} L^J(s,W\times W^\vee)
       &=\kappa,\qquad
 2b-\kappa=\sum_D m_D\big(2a(D)-\mathbf 1_{D\simeq D^\vee}\big)
                  \le \sum_D m_D. \label{eq:regular-product-orders}
\end{align}
Moreover $W$ contains the trivial character.
\end{lemma}
\begin{proof}
The good roots of $W$ are stable both by inversion and
by complex conjugation. Thus $W=W^\vee=\overline W$
by Theorem~\ref{th:strong}. Conjugation preserves shifts
and dualizes the unitary parts, proving $C=C^\vee$.
Moreover $L^J(s,W)=L^J(s,P\times P^\vee)$ has a pole
at $1$. Since all absolute shifts are below $1/2$,
the only member which can contribute this pole is
the unshifted trivial character, by the ordinary
cuspidal $L$-function theorem.

For $D$ in $C$ the largest exponent in its shifted roots
is $c+c(D)$, so $c(D)\le c$ by the roots of $W$.
Compare the partial products
\[
       L^J(s,W\times D^\vee)
                       =L^J(s,P\times(P^\vee*D^\vee)).
\]
They have the same good roots. At $1+c$ the left side
has a pole from $D|\det|^{-c}$ and all arguments are
at least one, so the boundary theorem rules out
cancellation. If $c(D)<c$, every shift on the right
has absolute value strictly below $c$ by
\eqref{eq:regular-product-max}, which is impossible.

The pair order in \eqref{eq:regular-product-orders} is precisely
the sum of the squared multiplicities in $C$. In fact
only the two sums of most negative shift can give
argument one, and one is the dual of the other before
the shifts. All other arguments exceed one.
For an individual unitary cuspidal representation $D$ use the identity
\[
 L^J(s,D\times D)
     = L^J(s,D,\operatorname{Sym}^2)L^J(s,D,\wedge^2).
\]
In rank two the exterior factor is $L^J(s,\omega_D)$.
If $\omega_D=1$, inversion preserves the good Satake pairs,
so $D\simeq D^\vee$ by Theorem~\ref{th:intro}. The simple poles
of the pair and exterior factors cancel in their quotient at
one. Otherwise the exterior factor is finite and nonzero there,
and the pair factor is nonzero or has a pole. Thus neither
square has a zero at one in rank two. In ranks at least three
the exterior factor is
holomorphic for $\Rea s>1$ by
\cite[Thm.~5.2 and following remark, p.~41, and Thm.~6.2, p.~45]{Belt}
and neither square has a zero at one by
\cite[Thm.~1.1, p.~312]{ShaSquare}.

Both results are used over the given number field
with trivial twist. Possible translates of poles in
the even-rank case of the first result have real
part zero or one. Removing further unramified factors
does not affect nonvanishing at one, since products of
two unitary generic spherical roots have modulus
strictly less than $q_v$. In rank one the exterior
factor is identically one.

Thus the symmetric square
is nonzero for real $s>1$, by the pair product, and
$0\le a(D)\le\mathbf 1_{D\simeq D^\vee}$ by the two
nonvanishing statements and the order of the pair
product at one.
At $1+2c$ in \eqref{eq:regular-product-sym} only the terms on
$C$ can now contribute. In the second product the
number of unordered contragredient pairs of distinct
occurrences is
\[
           \tfrac12\Big(\kappa-
                   \sum_D m_D\mathbf 1_{D\simeq D^\vee}\Big),
\]
since $C=C^\vee$. This proves the formula.
\end{proof}

\proofstep{An obstruction from doubling the powers}
We now work under the marked-products hypothesis,
so that the exponents are determined at every
good place. We allow an arbitrary $0<e<1/2$.
Let $\mathcal D_e$ be the set of unitary cuspidal representations
with $c(X)=e$. For $X,Y\in\mathcal D_e$ let
$X\diamond Y$ be the sum of unitary parts of
the members of growth exponent $e$ in $X*Y$,
possibly empty. As in
Proposition~\ref{prop:regular-product-leading}, this
operation stays within $\mathcal D_e$ and
satisfies adjunction and associativity.

To see
this without a maximality assumption, if
$Z|\det|^{-e}$ occurs then $c(Z)\le e$ by
the largest exponent in $X*Y$. At $1+e$ the
comparison
\[
     L^J(s,(X*Y)\times Z^\vee)
                =L^J(s,(X*Z^\vee)\times Y)
\]
has all limiting arguments at least one, by
\eqref{eq:regular-product-max}. Thus it gives
$Y|\det|^{-e}$ in $X^\vee*Z$ with the same
multiplicity by conjugation, exactly as in
\eqref{eq:leading-adjoint}. This forces
$c(Z)\ge e$ and gives the adjoint identity.
In a product of three members the total growth
$2e$ requires $e$ at each step. This gives
associativity, and commutativity is immediate.

At a good place of $X\in\mathcal D_e$ let
\[
           U_v(X)=\{q_v^{-e}\alpha:
                  \alpha\in s_v(X),\ |\alpha|=q_v^e\}.
\]
This is a multiset of $k(X)$ unit phases.
Use union and addition respectively for $U_v$
and $k$ on sums. At common good places we have
\begin{equation}\label{eq:leading-multiset}
        U_v(X\diamond Y)\ \subseteq\ U_v(X)U_v(Y),
                   \qquad k(X\diamond Y)\le k(X)k(Y)
\end{equation}
as multisets, by retaining these particular
occurrences of exponent $2e$. Equality of the
counts forces equality of the multisets.
For the collection $\mathcal D$ in
Proposition~\ref{prop:regular-product-leading} one has
equality throughout.

\begin{proposition}\label{prop:leading-odd}
Suppose $I$ is a nonempty finite subset of
$\mathcal D_e$, closed under duals and under
taking members of $X\diamond Y$ for $X,Y\in I$.
Assume $k(X\diamond Y)=k(X)k(Y)$ for every
such pair.
There is no fixed odd integer $N\ge1$ such
that at all but finitely many places every
phase in every $U_v(X)$ for $X\in I$ is an
$N$-th root of unity.
\end{proposition}
\begin{proof}
Let $\mathcal A$ have orthonormal basis $I$ over
$\C$ and multiplication $\diamond$, extended
bilinearly.

Write $x^*$ for conjugating scalars
and dualizing the basis and $T_x$ for multiplication
by $x$. By \eqref{eq:leading-adjoint} these
operators satisfy $T_x^*=T_{x^*}$. They are commuting
normal operators and we use the scalar product
linear in the second argument. Put
\[
                   \tau(X)=2a(X)-\mathbf1_{X=X^\vee}
\]
on $I$, with $a(X)$ as in
Lemma~\ref{lem:regular-product-orders}, and extend linearly.
The only property needed here of these constants
besides their pole formula is integrality.

Take a common exceptional set $J$ as in that
lemma, enlarged for all the finitely many
products being used and for the stated hypothesis
on phases. For $i=1,2$ put
\[
 f_i(X;v,h)=q_v^{-ihe}p_{ih}(X_v),\qquad
 \phi_{v,h}(X)=\sum_{z\in U_v(X)} z^h ,
                     \qquad v\notin J,\quad h\ge1.
\]
The $i$ in $ih$ here is the integer index.
Use linear extension to $\mathcal A$. The
$f_i$ are bounded for a fixed argument, and
for some $\epsilon>0$ one has
\begin{equation}\label{eq:leading-phase}
            f_i(x;v,h)=\phi_{v,ih}(x)
                         +O_x(q_v^{-h\epsilon}).
\end{equation}
This follows from the gap to the remaining
exponents and finiteness of $I$. Each
$\phi_{v,h}$ is multiplicative by
\eqref{eq:leading-multiset}, with the zero
functional allowed.

For functions of $v,h$ write
\[
       I_u(G)=\frac1{\log(1/u)}
              \sum_{v\notin J,\ h\ge1}
             \frac{G(v,h)}{h q_v^{h(1-2e+u)}},
                         \qquad 0<u<1.
\]
We verify
\begin{align}
 \lim_{u\downarrow0}I_u(\overline{f_1(x)}f_1(y))
          &=\langle x,y\rangle,\label{eq:leading-inner}\\
 \lim_{u\downarrow0}I_u(\overline{f_2(x)}f_2(y))
          &=\tau(x^*\diamond y),\label{eq:leading-second}\\
 \lim_{u\downarrow0}I_u(|f_i(x)f_i(y)
                      -f_i(x\diamond y)|^2)&=0
                         \quad(i=1,2).\label{eq:leading-mass}
\end{align}
It suffices to check basis vectors $X,Y$.
The first identity is the logarithm of the
partial product for $X^\vee\times Y$ at $1+u$,
using Section~\ref{sec:strong}. Its absolute
convergence follows by Cauchy--Schwarz from the
two diagonal series.

For the second identity
we will use the summed version of
\eqref{eq:regular-product-even} for a unitary cuspidal representation $V$,
\[
        \sum_{v\notin J,\ h\ge1}
                \frac{|p_{2h}(V_v)|^2}{h q_v^{h s}}
                    <\infty\qquad(s>1+2c(V)).
\]
Indeed the proof by nonnegative Dirichlet
coefficients there majorizes this whole sum
divided by two by the convergent series for the
symmetric square of $V*V^\vee$. If $c(V)=0$,
the assertion also follows from bounded roots
directly.

Put $B=X^\vee*Y$. To compute
\eqref{eq:leading-second}, use for real $s>1+2e$
the series
\[
                  \sum_{v\notin J,\ h\ge1}
                         \frac{p_{2h}(B_v)}{h q_v^{hs}} .
\]
It converges absolutely by the summed bound
for $X,Y$ and Cauchy--Schwarz, since the
numerator is $\overline{p_{2h}(X_v)}p_{2h}(Y_v)$.
The same majorants give locally uniform
convergence on the complex half-plane $\Rea s>1+2e$.
Its exponential equals the ratio of the
symmetric and exterior square products for $B$.
This holds first far to the right by the
difference of the two local power sums, then
by continuation.

The ratio is the product of
the individual ratios for members $V|\det|^{-g}$
at $s-2g$, since the cross terms cancel.
All $g\le e$. Each individual ratio is regular
and nonzero at real arguments greater than one
by the pair factorization and holomorphy used
in Lemma~\ref{lem:regular-product-orders}. At one the
pole order of such a ratio is exactly
$2a(V)-\mathbf1_{V=V^\vee}$, by the same
factorization. Thus at $s=1+2e+u$ division
of the series by $\log(1/u)$ gives in the
limit precisely the sum of these orders for
$g=e$.

This proves \eqref{eq:leading-second}.
For either logarithm this argument also works
with complex coefficients. Near the endpoint
a meromorphic function of pole order $b$
is $u^{-b}$ times a nonvanishing holomorphic
function. The latter has a bounded logarithm
locally, and any two continuous logarithms on
a sufficiently short open real interval differ
by a fixed multiple of $2\pi\ii$.

For \eqref{eq:leading-mass} the error is the
sum over occurrences $V|\det|^{-g}$ with $g<e$
in $X*Y$ of
\[
                        q_v^{-ih(2e-g)}p_{ih}(V_v).
\]
For $i=1$ the weighted square sum before
division by the logarithm is bounded by the pair
series at $1+2(e-g)>1$. For $i=2$ it is bounded
by the summed estimate above at $1+6e-4g$.
Indeed $c(V)\le 2e-g$ by the spherical identity
and $6e-4g>2(2e-g)$. There are only finitely
many occurrences. This proves all three limits.

Diagonalize the $T_x$ simultaneously. The
common zero space is the annihilator of
$\mathcal A$. Each other joint eigenvalue is
a nonzero multiplicative functional $\chi$
with $\chi(x^*)=\overline{\chi(x)}$. Its space
is one-dimensional. Indeed let $P_\chi$ be
the orthogonal projection to the space and
choose $x$ with $\chi(x)=1$. For each vector $y$
in this space,
\[
        y=P_\chi(y\diamond x)=\chi(y)P_\chi x .
\]
Thus $e_\chi=P_\chi x$ spans the space and has
$\chi(e_\chi)=1$.

In particular it is an
idempotent. These idempotents multiply to zero
in distinct spaces. Every nonzero multiplicative
functional vanishes on the annihilator and must
be one on just one of the idempotents, so it is
among these $\chi$. Also $e_\chi^*=e_\chi$ by
the adjoint identity, or by conjugating the
eigenvalue equations. Put
$w_\chi=\langle e_\chi,e_\chi\rangle>0$.

We claim that
\[
 \begin{split}
  \lim_{u\downarrow0}I_u({\bf1}_{\phi_{v,h}=\chi})&=w_\chi,\\
  \lim_{u\downarrow0}I_u({\bf1}_{\phi_{v,2h}=\chi})&=\tau(e_\chi).
 \end{split}
\]
In fact $\phi_{v,ih}(e_\chi)$ is precisely the
indicator in question. By \eqref{eq:leading-phase},
except at finitely many $(v,h)$ the number
$z=f_i(e_\chi;v,h)$ is within $1/2$ of that
indicator. Its distance to it is then at most
$2|z^2-z|$. By \eqref{eq:leading-mass} the
weighted mean square of the distance tends to
zero, including the harmless finite set. The
triangle inequality for the square roots of
the weighted sums of squares and
\eqref{eq:leading-inner}--\eqref{eq:leading-second}
prove the two assertions. This step avoids
multiplying a uniform error by the possibly
infinite mass of the whole set.

Every nonzero $\chi$ consequently occurs as
some $\phi_{v,h}$. Under the hypothesis on $N$,
doubling $h$ acts on these values by the field
automorphism $\sigma$ of $\Q(\zeta_N)$ sending
$\zeta_N$ to $\zeta_N^2$. For completeness, the
two monic minimal polynomials over $\Q$ have
integral coefficients. If distinct their product
divides $T^N-1$, whereas the first divides the
second evaluated at $T^2$. Reduction modulo two
would give a common factor since substitution
of $T^2$ is squaring there.

This contradicts
separability of $T^N-1$ modulo two for odd $N$.
Thus substitution gives the asserted automorphism.
It acts on the values on the basis of $\mathcal A$,
sending $\phi_{v,h}$ to $\phi_{v,2h}$ and the
zero functional to itself. It therefore permutes
the nonzero characters. The two limits yield
\[
                        \tau(e_\chi)=w_{\sigma^{-1}\chi}.
\]

Let $\nu=\sum_{X\in I}\tau(X)X^\vee$. By
\eqref{eq:leading-adjoint},
$\langle x,T_\nu y\rangle=\tau(x^*\diamond y)$.
Indeed on a pair of basis vectors $X,Y$ the
coefficient of $\tau(Z)$ on the left is the
multiplicity of $X$ in $Z^\vee\diamond Y$,
which is that of $Z$ in $X^\vee\diamond Y$.
It follows that
\[
                \chi(\nu)=\frac{\tau(e_\chi)}{w_\chi}
                         =\frac{w_{\sigma^{-1}\chi}}{w_\chi}.
\]
The product of these nonzero eigenvalues is one.
The matrix $T_\nu$ has integral entries.

Removing
the power of $T$ for the annihilator from its
characteristic polynomial gives $g(T)\in\Z[T]$
with $g(0)=\pm1$. The polynomial
$1-g(T)/g(0)$ has zero constant term, hence can
be evaluated at $\nu$ even without a unit in
$\mathcal A$. Let $E$ be its value. This is an
integral linear combination of the basis and
$\chi(E)=1$ for every nonzero character.

At each good place $h\mapsto\phi_{v,h}(E)\in\{0,1\}$ has
period dividing $N$, and its average over a period is an
integer (on each basis element it counts phases equal to
one). Since $\phi_{v,N}(X)=k(X)>0$ for every basis element
$X\in I$, the character $\phi_{v,N}$ is nonzero. Hence
$\phi_{v,N}(E)=1$. The average is therefore positive and at
most one, so it equals one. In particular $\phi_{v,1}(E)=1$
at every good place. By \eqref{eq:leading-phase}
the power sum $p_1(E_v)$, formed by linearity,
has absolute value at least $q_v^e/2$ at every
sufficiently large such place. But
\[
            \sum_{v\notin J}|p_1(E_v)|^2q_v^{-1-e}<\infty
\]
by Cauchy--Schwarz on the finite linear
combination and the individual diagonal
products at $1+e$. This contradicts the
divergence of $\sum_{v\notin J}q_v^{-1}$.
\end{proof}

\begin{corollary}\label{cor:leading-odd}
For any unitary cuspidal representation $P$ with $e=c(P)>0$, put
$k=k(P)$ and $C=P\diamond P^\vee$.
With the multiplicities $m_D$ in $C$ let
$\kappa=\sum_D m_D^2$ as in
Lemma~\ref{lem:regular-product-orders}. Then
\[
      m_D\le k(D)\quad(D\in\mathcal D_e),\qquad
               \kappa\le k(C)\le k^2 .
\]
If $k$ is odd then $m_D<k(D)$ for every such
$D$, and $\kappa<k^2$.
\end{corollary}
\begin{proof}
Use the square-summable space with orthonormal
basis $\mathcal D_e$. For $X\in\mathcal D_e$,
multiplication by $X$ on the basis elements
defines a bounded operator $T_X$ of norm at most
$k(X)$. Indeed write $n_{ZY}=[Z:X\diamond Y]$.

The sums $\sum_Z k(Z)n_{ZY}$ and $\sum_Y k(Y)n_{ZY}$ are at most
$k(X)k(Y)$ and $k(X)k(Z)$ respectively by
\eqref{eq:leading-multiset} and adjunction.
For any finitely supported vector $a$ one has
\[
  \left|\sum_Y n_{ZY}a_Y\right|^2
           \le k(X)k(Z)\sum_Y n_{ZY}|a_Y|^2/k(Y).
\]
Summing over $Z$ proves the bound and justifies
the adjoint identity on the completed space.
Thus $m_D=\langle P,T_D P\rangle\le k(D)$ by
adjunction and commutativity. This proves both
weak inequalities for $\kappa$.

Consider the set $I$ of all $D$ for which
$m_D=k(D)$. It is finite because it is contained
in the support of $C$, and closed under duals by
Lemma~\ref{lem:regular-product-orders}. Equality in the norm
bound implies
\[
                          T_D P=k(D)P .
\]
For $D,E\in I$ it follows that
\[
 \begin{split}
 k(D)k(E)
   &=\langle P,T_D T_E P\rangle
        =\sum_F [F:D\diamond E]m_F \\
   &\le \sum_F [F:D\diamond E]k(F)
                         \le k(D)k(E).
 \end{split}
\]
All contributing $F$ therefore belong to $I$
and the counts multiply exactly.

For $D\in I$ the equality $T_D P=k(D)P$ gives
$U_v(D)U_v(P)=k(D)U_v(P)$ at every common good
place. This means that every $z\in U_v(D)$
preserves the multiset $U_v(P)$ under translation
by multiplication. Indeed, for its counting
function $f$ on the circle and the translate $L_zf$,
one has $\sum_{z\in U_v(D)}L_z f=k(D)f$.
Expanding the sum of $\|L_z f-f\|_2^2$ with
counting measure gives zero. Multiplying the
entries of $zU_v(P)=U_v(P)$ gives $z^k=1$.
Thus if $k$ is odd and $I$ is nonempty it
contradicts Proposition~\ref{prop:leading-odd}
with $N=k$. This proves strictness for $m_D$.
If $C$ is nonempty it also gives $\kappa<k(C)$,
whereas if $C$ is empty then $\kappa=0<k^2$.
\end{proof}

For a function $f_v$ at the good places write
\[
    M_u(f)=\frac{\sum_{v\notin J} f_v q_v^{-1-u}}
                       {\log(1/u)}\qquad(0<u<1),
 \qquad  M(f)=\lim_{u\downarrow0}M_u(f)
\]
when the series and limit exist. Thus $M(1)=1$ and
finite changes have no effect. For nonnegative $f$
with bounded $M_u(f)$ as $u\downarrow0$, a factor
$o(1)$ in $v$ gives mean zero by cutting off a finite
set. In applications below all series will converge
absolutely for $u>0$ sufficiently small.

\begin{theorem}\label{th:regular-product-six}
Every unitary cuspidal representation of rank six is tempered at every finite
place, under the same marked-products hypothesis.
\end{theorem}
\begin{proof}
Let $P$ be such a representation and suppose $c=c(P)>0$.
Put $W=P*P^\vee$. By Proposition~\ref{prop:regular-product-square},
at every good place with $q=q_v$ the roots of $P$ are
\[
                 q^c U\ \sqcup\ q^{-c} U
\]
for a multiset $U=U_v$ of three unit phases.
The two copies agree by Hermitian symmetry. Put
$Q=q^{2c}$ and $T=U\overline U$. The roots of $W$ are
\[
                     QT\ \sqcup\ 2T\ \sqcup\ Q^{-1}T ,
\]
where $2T$ means two copies.

An individual shifted
member of $W$ has exponents in $\{2c,0,-2c\}$ symmetric
about the negative of its shift. Since all absolute
shifts are at most $c$, they are zero or $c$ in
absolute value. We therefore have
\[
           W= C|\det|^{-c}\boxplus R\boxplus C|\det|^c
\]
with $R$ a self-dual unitary isobaric sum, using
Lemma~\ref{lem:regular-product-orders} and self-duality of $W$.
Every member of $C$ has exponents $c,-c$ only, by
reflection about $c$ after translation. Its positive
exponent has multiplicity at least three by
Proposition~\ref{prop:regular-product-square}.

Remove the phases of these positive exponents in $C$
from $T$, respecting multiplicities, and denote the
remaining list by $V=V_v$. By self-duality and Hermitian
symmetry it is conjugation invariant. The two shifted
copies of $C$ therefore leave exactly
\begin{equation}\label{eq:regular-product-rem}
                   s_v(R)= QV\ \sqcup\ 2V\ \sqcup\ Q^{-1}V .
\end{equation}
Its size $r=|V|$ is independent of $v$ and positive
since $R$ contains the trivial character by
Lemma~\ref{lem:regular-product-orders}. In particular $2c<1/2$
by generic unitarity of $R$. At most two members occur
in $C$, since each accounts for at least three of the
nine entries and $r>0$.

Enlarge $J$ to include the exceptional places for $R*R^\vee$
and the incomplete square factors used below. This leaves the
orders in Lemma~\ref{lem:regular-product-orders} unchanged,
since its proof applies with this enlarged set.
Use the functions $x,y,d$ of Lemma~\ref{lem:regular-product-three}.
We claim
\begin{equation}\label{eq:regular-product-means}
            M(Qx)=1,\quad M(Qx^2)=\kappa,\quad
            M(Q(x^2+y))=2b,\quad M(Qd)=0.
\end{equation}
For the first three formulas take real logarithms,
respectively, of
\[
 L^J(1+u,P\times P^\vee),\quad
 L^J(1+2c+u,W\times W^\vee),\quad H(1+2c+u).
\]
The terms of orders $h\ge2$ in each logarithm are
bounded in sum as $u\downarrow0$. In fact the roots
in the first product have modulus at most $q^{2c}$
and those in the other two at most $q^{4c}$. Thus
the tails are bounded by a constant times
$\sum_v\sum_{h\ge2}q_v^{-h(1-2c)}<\infty$.
All the logarithm identities apply to the right of
the respective boundaries by ordinary absolute
convergence for pairs and the nonnegative expansion
of \eqref{eq:regular-product-sym}. In particular the real
logarithms divided by $\log(1/u)$ tend to the pole
orders $1,\kappa,b$.

After extracting $q^{-1-u}$, the first terms of
the three logarithms are respectively
\[
   Q(1+Q^{-1})^2x,\qquad Q(1+Q^{-1})^4x^2,\qquad
   \frac Q2\big((1+Q^{-1})^4x^2+(1+Q^{-2})^2y\big).
\]
The extra factors tending to one may be removed by
positivity and the finite-set argument above.

For the last formula of \eqref{eq:regular-product-means}, write
$p_j(R;v)$ for the power sums of $s_v(R)$. By
\eqref{eq:regular-product-rem} we have
$p_j(R;v)=(Q^j+2+Q^{-j})p_j(V)$. Since $Q=q^{2c}$ and
$Q^j+2+Q^{-j}\ge Q^j$, we obtain
\[
      Qd\le q^{-2c}|p_1(R;v)|^2+q^{-6c}|p_2(R;v)|^2.
\]
The first term is summable against $q^{-1}$ by the
pair logarithm for $R,R^\vee$ at $1+2c$. The second
is summable against it by \eqref{eq:regular-product-even} at
$h=1$, $s=1+6c$. Indeed its proof applies without
change to a unitary isobaric sum $R$ with $c(R)=2c$.
The shifts of $R*R^\vee$ have absolute value at
most $2c$, so the required strict inequality is
$1+6c>1+4c$. This proves \eqref{eq:regular-product-means}.

We check the divisibility needed for the phase lemma.
Since $M_u(Q(x+d))$ is bounded and $Q$ tends to infinity,
$M(x+d)=0$. By $M(1)=1$ there is a sequence of places
tending to infinity on which $x+d\to0$. Pass to a convergent
subsequence of the three phases, keeping fixed the indices
selecting $V$ in the ordered ratios. The limiting $U$
forms a rotated equilateral triangle. The limiting $V$
has sum zero and consists of cube roots of unity.
The three multiplicities must be equal, so $3\mid r$.

Apply \eqref{eq:regular-product-three}, multiply by $Q$ and
take means. Equation~\eqref{eq:regular-product-means} gives
$|2b-4|\le\varepsilon$ for every $\varepsilon>0$.
Thus $b=2$. By \eqref{eq:regular-product-sym} and
Lemma~\ref{lem:regular-product-orders}, at most one occurrence
in $C$ would give $b\le1$. There are therefore two.
If $C=D\boxplus D^\vee$ with $D\not\simeq D^\vee$, only the
pair contributes and $b=1$. For two copies of a self-dual $D$
the order is $2a(D)+1$, again impossible. Since $C=C^\vee$,
there are two distinct self-dual members, each with $a(D)=1$.
Each uses exactly three positive exponents, since
$r\ge3$. Thus $r=3$, each member has rank six, and
$\kappa=2$.

The argument applies to every rank-six unitary cuspidal
representation with $c>0$. Choose either member $P'$ of $C$.
It has $c(P')=c>0$. Repeating the argument for $P'$ gives
$r'=3$ and $\kappa'=2$ for its own decomposition.
Now $U'=\overline{U'}$ by self-duality and Hermitian symmetry.
Multiplying \eqref{eq:regular-product-three-real} by $Q$ and
taking means as in \eqref{eq:regular-product-means} gives
$|\kappa'-4|\le\varepsilon$ for every $\varepsilon>0$,
a contradiction. Theorem~\ref{th:regular-product-height}
gives the asserted temperedness.
\end{proof}

\section{Rank seven}\label{sec:grp24}

\sectionopening{In this section, we treat the middle character, the square, the mixed products and the multiplicities in rank seven.}

\subsection{A middle character in rank seven}
\label{sec:regular-product-seven}

\sectionopening{In this subsection, we deduce temperedness in rank
seven when one Hecke character occurs among the Satake parameters at
almost all places. We use the boundary orders of
Lemma~\ref{lem:regular-product-orders}.}

\begin{theorem}\label{th:regular-product-seven}
Assume marked products over the admissible fields, and
let $P$ be a unitary cuspidal representation of rank seven over a field in
$\mathcal F_{\rm cyc}$. If a unitary
Hecke character has its unramified root among those
of $P$ at almost every finite place, then $P$ is
tempered at every finite place. In particular this
holds if $P\simeq P^\vee\otimes\lambda$ for a Hecke
character $\lambda$.
\end{theorem}
\begin{proof}
Suppose $c=c(P)>0$.

Include in $J$ the finitely many exceptional places for
the character condition, including those of ramification.
The multiplicities and symmetry of
$E(P)$ force
\begin{equation}\label{eq:regular-product-7roots}
                    s_v(P)= q^c U\sqcup\{w\}\sqcup q^{-c}U
\end{equation}
at good places, with three unit phases in $U$ and $w$
the root of the prescribed unitary character $\chi$.
In the essentially self-dual case, $\lambda$ is unitary
by central characters. The permutation
$\alpha\mapsto\lambda_v(\varpi_v)/\alpha$ interchanges
the upper and lower triples and fixes the middle root.
Thus the determinant gives
$w=\omega_{P,v}(\varpi_v)/\lambda_v(\varpi_v)^3$.
This supplies $\chi=\omega_P\lambda^{-3}$.

In Lemma~\ref{lem:regular-product-orders} every member of $C$ has
largest exponent $c$, of multiplicity at least three by
Proposition~\ref{prop:regular-product-square}.
As $W$ has just nine roots of exponent $2c$, we have
$\sum_D m_D\le3$. Using the same notation as there, we get
\begin{equation}\label{eq:regular-product-7bound}
             \limsup_{u\downarrow0}
                M_u(q^{-2c}|p_2(v)|^2)\le 2b-\kappa\le3.
\end{equation}
Indeed for real $s>1+2c$,
\[
   2\log H(s)-\log L^J(s,W\times W^\vee)
              =\sum_{v\notin J}\sum_{h\ge1}
                           \frac{|p_{2h}(v)|^2}{h q_v^{hs}}.
\]
The two logarithmic expansions converge there.

For the
first, all finite sums of its nonnegative terms are
bounded by the convergent positive series for $H$ as in
Proposition~\ref{prop:regular-product-square}. Exponentiating
recovers that series by monotone convergence.
The second is an ordinary absolutely convergent shifted
pair logarithm. Their displayed difference permits
discarding every term but $h=1$. Taking $s=1+2c+u$
gives \eqref{eq:regular-product-7bound} without an estimate for
the higher powers at the boundary.

Put $B=q^cp_1(U)$ and $p=p_1(v)$. The unitary pair
logarithm gives $\limsup_{u\downarrow0}M_u(|p|^2)\le1$ by
positivity and the simple pole. Also $M(p\overline w)=0$
by the logarithm of $L^J(1+u,P\times\chi^{-1})$. Indeed
this unequal-rank pair has a finite nonzero limit at one,
and the terms of order at least two in its logarithm are
bounded in absolute sum by
\[
           7\sum_{v\notin J}\sum_{h\ge2} q_v^{-h(1-c)}<\infty .
\]
The logarithm starting from the absolutely convergent
region stays bounded near one along the real interval,
since it differs from a local branch there by a fixed
multiple of $2\pi\ii$.

The first terms converge absolutely
for $u>0$ by Cauchy--Schwarz and the diagonal pair bound.
Now
\[
                 p=(1+q^{-2c})B+w .
\]
Thus $M_u(|B|^2)$ stays bounded as $u$ decreases to zero,
and $M(B\overline w)=-1$ since $M(1)=1$. In particular
$\liminf M_u(|B|)\ge1$ and $M(q^{-c}|B|^2)=0$.

Using $p_2(U)=p_1(U)^2-2(\prod_{z\in U}z)\overline{p_1(U)}$
and \eqref{eq:regular-product-7roots}, we obtain
\[
  q^{-c}|p_2(v)|
     \ge q^c |p_2(U)|-q^{-c}
     \ge 2|B|-q^{-c}|B|^2-q^{-c}.
\]
The lower limit of its $M_u$ is therefore at least two.
By Cauchy--Schwarz the lower limit of the mean square
is at least four, contradicting \eqref{eq:regular-product-7bound}.
Thus $c=0$. Theorem~\ref{th:regular-product-height}(3)
gives temperedness at every finite place.
\end{proof}

\subsection{The square in rank seven}\label{sec:seven-square}

\sectionopening{In this subsection, we study the square and the
product with the contragredient in the remaining rank-seven case.
Theorem~\ref{th:seven-square} determines the shifts in both
products.}

We prove a further restriction without prescribing
the middle root. Continue to assume marked products.
For a unitary cuspidal representation $P$ of rank seven over a field in
$\mathcal F_{\rm cyc}$, put $c=c(P)$. We will prove
the following necessary conditions for $c>0$.

\begin{theorem}\label{th:seven-square}
If $c>0$ then
\begin{enumerate}
\item Both $P*P$ and $P*P^\vee$ are unitary isobaric sums.
\item In $P*P^\vee$ the trivial character occurs
once. Every other member has maximum exponent $2c$
and its multiplicity of that exponent is a positive
multiple of three. In particular $c<2/9$.
\item For every $j\ge2$,
$b_j(P)=(j-2)c$.
\end{enumerate}
\end{theorem}
This does not assert that the first two products
are cuspidal. It is important that the shifts
in higher powers can still be nonzero in these
necessary conditions.

\proofstep{A specialization of the product law}
The following observation will handle the case
where all the largest local products occur in
the members of largest possible growth.

\begin{lemma}\label{lem:seven-permute}
Let $P$ be any unitary cuspidal representation with $c=c(P)>0$ and
$E(P)\subset c\Z$. If
\begin{equation}\label{eq:seven-permute}
       P*P^\vee=1\boxplus C|\det|^{-c}\boxplus C|\det|^c
\end{equation}
for a unitary isobaric sum $C$, then $P$ is essentially
self-dual.
\end{lemma}
\begin{proof}
Take the basis of single unitary cuspidal representations $X$ all
of whose exponent differences belong to $c\Z$.
Products of two basis vectors have unitary parts
in the same basis. Indeed the exponents in an
occurrence come from the sums of the two given
lists at any common good place.

By symmetry the
exponents of each basis vector lie in
$\tfrac c2\Z$, and so do all shifts in these
products. Record an occurrence of growth $g$
by multiplying its unitary part by $z^{2g/c}$.
The complex vector space on the basis extended
to Laurent polynomials in $z$ therefore has a
commutative associative product by the rules
for $*$. These are algebraic operations on finite
sums. The multiset of unitary parts at $g$ and
$-g$ is identical by conjugation and duality.

In multiplication by $P$ or $P^\vee$ only
$0,\pm c/2,\pm c$ are possible by
\eqref{eq:regular-product-max}. At $z=\exp(\pi\ii/4)$ the
two matrices have nonnegative entries of the
form $a+\sqrt2 b$ with $a,b$ nonnegative
integers. Their product is the identity by
\eqref{eq:seven-permute}. Thus they are inverse
permutations. Indeed each positive summand in
the image of a basis vector has nonzero inverse
image supported on that one vector. There can
be only one such summand and both coefficients
must equal one since each positive entry is at
least one. In particular no shifts $\pm c/2$
occur in either multiplication.

Write $\sigma$ for the first permutation and
$T$ for the coefficient of growth $c$ in
multiplication by $P$. The corresponding coefficient
for $P^\vee$ is the transpose $T^*$ on this basis.
In fact at $1+c$ compare
$L^J(s,(P*X)\times Y^\vee)$ and
$L^J(s,(P*Y^\vee)\times X)$ just as in
\eqref{eq:leading-adjoint}. In both products
all growth exponents are bounded by $c$,
regardless of $c(X),c(Y)$. This proves the
identity of the matrix coefficients and also
finiteness for each fixed first index.

With $x=z^2+z^{-2}$ the two
original multiplication matrices are exactly
\[
                         \sigma+xT,\qquad
                         \sigma^{-1}+xT^* .
\]
Comparing the quadratic and linear coefficients
in their commutation gives
\[
        TT^*=T^*T,\qquad
        \sigma T^*+T\sigma^{-1}=\sigma^{-1}T+T^*\sigma .
\]
Apply the second identity to $P$. We have
$\sigma^{-1}P=1$, $T1=0$ and $T^*P=C$.
Consequently
\[
                \sigma C=\sigma^{-1}TP+T^*\sigma P .
\]
The first summand on the right has the full norm
of the left side for the orthonormal basis,
since $\|TP\|=\|T^*P\|$. Both summands have
nonnegative coefficients. Hence $T^*\sigma P=0$.
It follows before specialization that
$P^\vee*(\sigma P)=P$. Counting ranks shows
that $\sigma P$ is a character. This is the
required essential self-duality.
\end{proof}

\proofstep{Power sums and the two largest levels}
Suppose for the rest of this subsection that
$P$ has rank seven and $c>0$.
Use \eqref{eq:regular-product-7roots}, now with no
global prescription on $w$. In formulas
depending on $v,h$, where $h\ge1$, write $U,w$
for their $h$-th powers at $v$, $Q=q_v^{hc}$,
and
\[
       u_1=p_1(U),\quad x=|u_1|^2,\quad
       y=|p_2(U)|^2,\quad B=Q u_1,\qquad
       p=p_h(P_v)=(1+Q^{-2})B+w .
\]
Use the positive averages
\[
 \mathbb E_u f=\frac1{\log(1/u)}
       \sum_{v\notin J,\ h\ge1}\frac{f(v,h)}{h q_v^{h(1+u)}}
                    \qquad(0<u<1).
\]
Here $J$ can be enlarged for each finite
calculation.

Finite sets of places have no effect
on limits of the convergent series used below
when their local sums stay bounded at $u=0$.
For example, the moment limits from
\eqref{eq:leading-inner}--\eqref{eq:leading-mass}
are unchanged, since the functions $f_i$ there
are bounded and $1-2e>0$. Write $\mathbb E f$
when the limit exists. Write $f\sim g$ if
$\mathbb E|f-g|^2=0$. We have $\mathbb E1=1$
and $\mathbb E|p|^2=1$ by the two diagonal
poles. In particular $\mathbb E_u(Q^2x)$ stays
bounded. Multiplying such a nonnegative integrand
of bounded mean by $Q^{-\epsilon}$, $\epsilon>0$,
gives limit zero by first omitting finitely many
pairs $(v,h)$. Thus
\begin{equation}\label{eq:seven-cross}
      \mathbb E_u(Q^2x)+2\Rea\mathbb E_u(B\bar w)=o(1).
\end{equation}

Put $W=P*P^\vee$, $C=P\diamond P^\vee$ at
height $c$, $K=k(C)$, $\kappa=\|C\|^2$, and use
$\tau$ as in Proposition~\ref{prop:leading-odd}.
We use the inner product and the norm for the
orthonormal basis of unitary cuspidal representations. In particular
$\tau$ has integer values of absolute value at
most one on each basis vector by
Lemma~\ref{lem:regular-product-orders}. For the product
$\diamond$ put $T=T_C$ on the space at height
$c$. This is the bounded positive operator
$T_P^*T_P$ by adjunction, associativity and
Corollary~\ref{cor:leading-odd}.

The moments needed below are
\begin{align}
 \mu_j:=\mathbb E(Q^2 x^j)
       &=\langle C,T^{j-2}C\rangle &&(j\ge2),\label{eq:seven-mux}\\
 \nu_j:=\mathbb E(Q^2 y^j)
       &=\tau(C^{\diamond j}) &&(j\ge1).\label{eq:seven-muy}
\end{align}
Indeed the proof of
\eqref{eq:leading-inner}--\eqref{eq:leading-mass}
applies at $e=c$ to any finitely many products.
Those three limits do not require the assumption
on phases or equality of leading counts.
For $i=1,2$ take the $j$-fold product of $f_i(P)$
in the weighted mean square with weight $Q^2$.
The error in replacing it by $f_i(P^{\diamond j})$
is negligible by \eqref{eq:leading-mass} and
boundedness of the finitely many functions.

By the formula for $p$ and its analogue at $2h$,
the errors in replacing $f_1(P)$ by $u_1$ and
$f_2(P)$ by $p_2(U)$ are $O(Q^{-1})$ and
$O(Q^{-2})$. For $i=1$ we use $j\ge2$, so after
squaring the difference of the $j$-th powers
and multiplying by $Q^2$ the error is
$O_j(x+Q^{-2})$ of mean zero. For $i=2$ the
single error already suffices. Now
$\|P^{\diamond j}\|^2
=\langle C,T^{j-2}C\rangle$ for $j\ge2$ by
successive adjunction, and
$(P^{\diamond j})^\vee\diamond P^{\diamond j}
=C^{\diamond j}$. This proves both formulas.

\proofstep{The contribution below the largest shift}
Use multiset notation for the roots after taking
$h$-th powers. Put $Z=U\bar U$, the nine ordered
ratios, and $M=U\bar w\sqcup w\bar U$. Then $W$
has multiset
\[
       Q^2 Z\sqcup QM\sqcup 2Z\sqcup\{1\}
                   \sqcup Q^{-1}M\sqcup Q^{-2}Z ,
\]
where $2Z$ denotes repetition. By the shift
symmetry each occurrence of $D$ in $C$ gives
both shifts $\pm c$ in $W$. The only possible
exponents in $D$ are $c,0,-c$, and its extreme
phases are the same at the two ends by
unitarity. Write $H$ for the union of upper
phases of $C$ and $A$ for its union of phases
at exponent zero. Then $H\subseteq Z$ has
size $K$ and is stable under conjugation.

\begin{lemma}\label{lem:seven-K}
Every member $D$ of $C$ has $k(D)\equiv0\pmod3$. In particular
$K\in\{0,3,6,9\}$.
\end{lemma}
\begin{proof}
Put $V=Z\smallsetminus H$. Upon removing both
shifts of $C$, the remaining sum $W_0$ has
\begin{equation}\label{eq:seven-rest}
\begin{array}{c|ccc}
      \text{exponent}&2c&c&0\\ \hline
      \text{phases}&V&M\smallsetminus A&2V\sqcup\{1\}.
\end{array}
\end{equation}
The negative exponents repeat the phases for
the corresponding positive exponents by the same
symmetry.

Every member $D|\det|^{-g}$ of $W_0$ has
$|g|\le c/2$ since $2g$ is a difference of
exponents of $W$ and $|g|<c$. Also
$c(D)\le2c-g$. Consequently
\[
     Q^{-1}p_h(W_{0,v})\sim0,\qquad
     Q^{-3}p_{2h}(W_{0,v})\sim0 .
\]
For the first use \eqref{eq:regular-product-abscissa}
on $D$ at $1+2(c-g)>1$. For the second use
the summed version of \eqref{eq:regular-product-even}
at $1+6c-4g>1+2c(D)$. In both cases the
convergent majorant is divided by $\log(1/u)$.
As $|p_1(M)|\le2\sqrt x$ and $\mathbb E x=0$,
\eqref{eq:seven-rest} gives
\begin{equation}\label{eq:seven-Vfirst}
        Qp_1(V)-p_1(A)\sim0,\qquad Qp_2(V)\sim0 .
\end{equation}

In fact, with $d_V=|p_1(V)|^2+|p_2(V)|^2$, we have
\begin{equation}\label{eq:seven-V}
             \mathbb E(Q^2d_V)=0,\qquad p_1(A)\sim0 .
\end{equation}
Here are details to exclude a possible
cancellation by the middle phases. Uniformly
for every submultiset $V$ of $Z$ one has
\[
                     |p_1(V)|\ll |p_2(V)|+x .
\]
It suffices to work at small $x$. Each $z\in U$
satisfies $|z^3-\prod U|\le2\sqrt x$ by the
cubic equation with middle coefficients
$-u_1,(\prod U)\bar u_1$. Each $z\in Z$ is
therefore within $O(\sqrt x)$ of a cube root
of unity $\zeta_z$.

Expanding on the unit circle,
\[
                 z^2+2\bar z=3\bar\zeta_z+O(x).
\]
If $\sum_{z\in V}\bar\zeta_z\ne0$, then $|p_2(V)|$
is bounded below for sufficiently small $x$,
since there are only finitely many such sums.
Otherwise summing the expansion proves the bound.
On $x\ge\delta$ for fixed $\delta>0$ the mass
under $\mathbb E_u$ tends to zero, so the bounded
$p_1(A)$ there disappears in mean square and
\eqref{eq:seven-Vfirst} suffices. On $x<\delta$
use $x^2\le\delta x$ and boundedness of
$\mathbb E_u(Q^2 x)$. Letting $\delta$ decrease
to zero proves \eqref{eq:seven-V}.

In using ordinary primes below, convergence in
probability refers to $h=1$ with weights
$q_v^{-1-u}$ divided by their sum, as $u\downarrow0$.
By \eqref{eq:regular-product-harmonic} this is equivalent
to using the $h=1$ weights of $\mathbb E_u$ for
statements of vanishing mass. The terms $h\ge2$
have negligible mass for bounded functions.
In probability $U$ approaches the set of rotated
regular triangles, since $x$ tends to zero.
Thus $Z$ approaches three copies of the cube
roots of unity.

Every member of $C$ has upper
phases in $Z$ with first power sum tending to
zero in probability by the argument after
\eqref{eq:regular-product-even}. In a zero sum of cube
roots the three multiplicities are equal.
Compactness, or taking a convergent subsequence
of the multisets outside the exceptional sets,
shows that $k(D)$ is divisible by three for
every $D$ in $C$. This argument applies as
well to the upper multiset of any fixed unitary
cuspidal representation of positive maximum exponent if it is
contained in $Z$ or $UU$ at almost all places, since
in the second case the limiting triples are
rotated by a common phase. In particular
$K\in\{0,3,6,9\}$.
\end{proof}

\begin{lemma}\label{lem:seven-not9}
$K\neq9$.
\end{lemma}
\begin{proof}
Suppose $K=9$. Then $V$ is empty. The unique central
term of $W_0$ is the trivial character,
which occurs by Lemma~\ref{lem:regular-product-orders}.
All remaining exponents are $\pm c$. A member
supported on these exponents has to be
unshifted, since its shift has absolute value
at most $c/2$ and is the midpoint of its
extreme exponents. By Theorem~\ref{th:regular-product-six}
such a member uses at least four of the six
terms of largest exponent in $M$.

If it exists it
is the only remaining member and $|A|\le2$.
Both power sums of orders one and two on $M$
tend to zero in probability by the regular
triangle limit, and those on this member's
upper phases do so by \eqref{eq:regular-product-even}.
The same then holds for $A$. No one or two
unit phases have both sums zero, so compactness
forces $A$ empty in this case.

If $A$ is empty, however, the entire sum $C$
has only exponents $\pm c$ and
\[
                       p_h(C_v)=(Q+Q^{-1})x\ge0 .
\]
Its standard partial product is entire since
every member is cuspidal of rank greater than
one, by Theorem~\ref{th:complete} with the rank-one
trivial character and removal of the local factors
by their entire reciprocals. Exponentiating the
logarithm gives a
Dirichlet series with nonnegative coefficients,
which must then converge at every real argument
by the Taylor argument of
Proposition~\ref{prop:regular-product-square}.

This is
impossible even for the contribution of a
single good place at zero. There are arbitrarily
large $h$ for which the three original unit
phases raised to $h$ are simultaneously close
to one, by taking differences of far apart
indices in a convergent subsequence on the
three-dimensional torus. The terms
$p_h(C_v)/h$ cannot tend to zero on this
sequence. Thus there was no remaining member
after the trivial character, and
\eqref{eq:seven-permute} holds. Lemma~\ref{lem:seven-permute}
now contradicts Theorem~\ref{th:regular-product-seven}.
\end{proof}

\proofstep{The two moment sequences when $K<9$}
By Lemma~\ref{lem:regular-product-three} and \eqref{eq:seven-V},
using boundedness of $\mathbb E_u(Q^2x)$ and then
letting the tolerance tend to zero,
\begin{equation}\label{eq:seven-curve}
              \mathbb E\big(Q^2|y-x(4-x)|\big)=0 .
\end{equation}
In particular $\mathbb E(Q^2x)$ exists, and using
\eqref{eq:seven-mux} and \eqref{eq:seven-muy}
we obtain
\begin{align}
  \lambda:=\mathbb E(Q^2x)&=(\kappa+\tau(C))/4,
                                    \label{eq:seven-lambda}\\
  \nu_j&=\langle C,T^{j-2}(4I-T)^j C\rangle
                    =\tau(T^{j-1}C)\qquad(j\ge2).
                                    \label{eq:seven-pol}
\end{align}
Indeed the difference of the $j$-th powers of
$y$ and $x(4-x)$ is bounded by a fixed multiple
of the absolute difference in \eqref{eq:seven-curve}
since $0\le x,y\le9$.

\begin{lemma}\label{lem:seven-not3}
$K\neq3$.
\end{lemma}
\begin{proof}
If $K=3$ then $C$ is a single self-dual cuspidal representation,
$k(C)=3$, $\kappa=1$. We have $\tau(C)=1$ by
$\nu_1\ge0$. At points with $d_V=0$, the three
phases of $H$ have first and second power sums
$x,y$ and product $\epsilon=\pm1$, so
$y=x^2-2\epsilon x$. Equation~\eqref{eq:regular-product-three}
with arbitrarily small tolerance gives $y=x(4-x)$.
Hence $x=0,1$ or $3$, and $x^4+y^2=10x^2$.
For all the multisets, $y\le(\sqrt x+2)^2x$
by the formula for $p_2(U)$. Near $x=0$ the
error in this last identity for $x^4+y^2$ is
therefore $O(x^2)$.

Elsewhere compactness and
the identity at $d_V=0$ give, for every $\delta>0$,
\[
                 |x^4+y^2-10x^2|\le\delta x+B_\delta d_V .
\]
More precisely, on the compact set where $x$
is bounded below and the left side is at least
$\delta x$, $d_V$ is bounded below by a positive
constant if the set is nonempty. Thus
$\mu_4+\nu_2=10$. But $C\diamond C$ has at
most three occurrences by \eqref{eq:leading-multiset}.
It cannot have three identical ones, since that
would force $k(D)=3$ for the repeated member and
contradict Corollary~\ref{cor:leading-odd}.
Consequently $\mu_4=\|C\diamond C\|^2\le5$ and
$\nu_2=\tau(C\diamond C)\le3$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:seven-not6}
$K\neq6$.
\end{lemma}
\begin{proof}
Suppose $K=6$.

\proofstep{An operator bound when $K=6$}
Then $C$ consists of either one or two occurrences.
Since $\tau(C)=\nu_1\ge0$, we have
$0<\lambda\le3/2$. Let $\mathcal H$ be the
closed linear span of $T^j C$ for $j\ge0$.
Set $L=\lambda-\lambda^2/4>0$. On $\mathcal H$
we claim that
\begin{equation}\label{eq:seven-order}
       L^{-1}|\langle C,z\rangle|^2
                   \le\langle z,Tz\rangle\le4\|z\|^2 .
\end{equation}
It is enough to take $z=f(T)C$ with $f$ a
polynomial. For any polynomial $g$,
\[
              \langle C,g(T)C\rangle
                    =\mathbb E(Q^2 x^2 g(x)).
\]
The upper bound follows from \eqref{eq:seven-curve}
and $y\ge0$ by testing against $x|f(x)|^2$.

For the lower bound fix $\delta>0$. On $x\ge\delta$
the mean of $B\bar w$ tends to zero by
Cauchy--Schwarz, since this set has vanishing
mass and the second moments of $B$ are bounded.
By \eqref{eq:seven-cross} the real part of its
mean on $x<\delta$ tends to $-\lambda/2$.
Another Cauchy--Schwarz inequality gives
\[
         \limsup_{u\downarrow0}
          \mathbb E_u(Q^2x\mathbf 1_{x\ge\delta})\le L .
\]
In the mean for $\langle C,z\rangle$, the part
on $x<\delta$ is bounded in upper limit by
$\delta\lambda\sup_{[0,9]}|f|$. On $x\ge\delta$
use Cauchy--Schwarz with the two squared norms
given by the means of $Q^2x$ and $Q^2x^3|f(x)|^2$.
Letting $\delta$ tend to zero gives the lower
bound in \eqref{eq:seven-order}.

Write $\ell=\mu_3$, $a=\mu_4$. It follows that
\begin{equation}\label{eq:seven-order2}
       \kappa\le4L,\qquad
       \kappa^2/L\le\ell\le4\kappa,\qquad a\le4\ell,
       \qquad \tau(TC)=16\kappa-8\ell+a .
\end{equation}
The bound on $a$ uses $T^2\le4T$ on $\mathcal H$.
In particular $C=2D$ is impossible since then
$\kappa=4$, $\lambda\le3/2$ and $4L<4$.
If $C=D+E$ for distinct members, $\tau(C)$
is zero or two by duality and nonnegativity.
Zero gives $\kappa=2$, $\lambda=1/2$ and
$4L<2$, again impossible. For a single member
$\tau(C)=1$. In the remaining cases $\tau(C)>0$,
and the upper bounds on $\ell$ and $a$ are
strict. Indeed equality for $\ell$ would give
$TC=4C$ and then $0=\nu_2=4\tau(C)$. Equality
for $a$ would give $T(4I-T)C=0$ by positivity.
The lower bound in \eqref{eq:seven-order} makes
$\ker(T|_{\mathcal H})$ orthogonal to $C$, so this
also gives $TC=4C$.

We recall the elementary matrix test used below.
On an orthonormal sequence beginning with
$C/\sqrt\kappa$, apply positive semidefiniteness
to $T-L^{-1}C\langle C,\cdot\rangle$ and $4I-T$.
Their first diagonal entries are
$\ell/\kappa-\kappa/L$ and $4-\ell/\kappa$.
Suppose the matrix of $T$ along the sequence is
tridiagonal with successive off-diagonal entries
$\sqrt h$ obtained by normalizing the remaining
component of the image of the last vector.

If the two residual diagonal entries at that
vector are $a_-,a_+>0$, then at the next vector
with diagonal $r$ for $T$ the two residual
entries are
\begin{equation}\label{eq:seven-residual}
                      r-h/a_-,\qquad 4-r-h/a_+ .
\end{equation}
Both must be nonnegative, by completing squares
in the preceding coordinates in each form.
A vanishing residual entry forces the next
off-diagonal entry to vanish by the two by two
minor test. This applies to all the vectors we
successively construct, as they lie in $\mathcal H$.

\proofstep{Excluding $K=6$ with two members}
Now $\kappa=2$, $\tau(D)=\tau(E)=1$,
$\lambda=1$, $L=3/4$. Thus the integer $\ell$
is six or seven. Write $d_D,d_E$ for the
coefficients of $D,E$ in $TC$, of sum $\ell$.
Since all other multiplicities are nonnegative
integers and each individual sign has absolute
value at most one, \eqref{eq:seven-order2} gives
\[
                     |32-9\ell+a|\le a-d_D^2-d_E^2 .
\]
For $\ell=7$ this forces $a\ge28$, contrary to
$a<4\ell$. For $\ell=6$ it gives $a\ge20$.
On the first unit vector the diagonal is three,
and the squared norm of the component leaving
it is $h=(a-18)/2\ge1$.

The two initial residuals
are $1/3$ and $1$, so \eqref{eq:seven-residual}
requires $3h\le4-h$. Hence $h=1$, $a=20$,
$d_D=d_E=3$. We get
\[
              TC=3C+F+G,\qquad T(F+G)=C+3(F+G)
\]
for two distinct further basis vectors with
$\tau(F)=\tau(G)=-1$. Indeed the remaining
squared norm is two and the remaining sign
sum is $-2$. The second equation follows from
the zero residuals at the next unit vector.
On these two orthogonal vectors of squared
norm two, $T$ has eigenvalues four and two
with equal spectral weights for $C$. Thus
\eqref{eq:seven-pol} gives
$16=\nu_3=\tau(10C+6(F+G))=8$, a contradiction.

\proofstep{Excluding $K=6$ with one member}
Now $\kappa=\tau(C)=1$, $\lambda=1/2$, $L=7/16$.
Hence $\ell=3$. As before $|16-9\ell+a|\le a-\ell^2$
forces $a\ge10$. Here $h=a-9\ge1$, and
\eqref{eq:seven-residual} gives $7h/5\le4-h$.
Thus $h=1$, $TC=3C+D$ with $\tau(D)=-1$, and
the integer diagonal at $D$ is two or three.
If it is three the upper residual is zero,
$TD=C+3D$, and the same two-dimensional
calculation gives $8=\nu_3=\tau(10C+6D)=4$.

It remains to examine
$TD=C+2D+F$ with $F$ orthogonal to $C,D$.
Put $h=\|F\|^2$. The two residuals at $D$ are
$3/5$ and one, so $h\le1$ by
\eqref{eq:seven-residual} and integrality.
From $T^2C=10C+5D+F$ we have $\mu_5=35$ and
$\mu_6=125+h$. Formula~\eqref{eq:seven-pol} gives
\[
                7-h=\nu_3=5+\tau(F).
\]
Consequently $h=1$ and $F$ is a single basis
vector of sign one. Put $TF=D+fF+G$ with $G$
orthogonal to the three preceding vectors,
and set $h=\|G\|^2$. The two residuals at $F$
are $f-5/3$ and $3-f$, so $f$ is two or three.

We compute
\[
 \begin{gathered}
        T^3C=35C+21D+(5+f)F+G,\qquad
        \mu_6=126,\\
        \mu_7=460+f,\qquad \mu_8=1666+(5+f)^2+h .
 \end{gathered}
\]
This time \eqref{eq:seven-pol} gives
\[
               27-6f+f^2+h=\nu_4=19+f+\tau(G).
\]
If $f=3$, $G=0$ by the upper residual and the
two sides differ. Hence $f=2$ and $h-\tau(G)=2$,
so $h>0$. Now the residuals $1/3,1$ at $F$ force
$h=1$ and a final diagonal of three as before.
We have $\tau(G)=-1$ and $TG=F+3G$.

The resulting four by four matrix has diagonal
$3,2,2,3$ and unit entries immediately above
and below it, all others zero. Its eigenvalue
four is simple, since the first coordinate
determines each eigenvector by recurrence.
The constant eigenvector for four is killed
by $\tau=(1,-1,1,-1)$. Since $0\le T\le4I$
on this span, $\tau(T^{j-1}C)=o(4^j)$. But
$(1,-1,-1,1)$ is an eigenvector for two with
nonzero projection of $C$ onto its line.
Its contribution to the first expression
for $\nu_j$ in \eqref{eq:seven-pol} is
$2^{j-2}2^j/4$, and every other contribution
is nonnegative. This contradiction finishes
the exclusion of $K=6$.
\end{proof}

\proofstep{Eliminating the intermediate shift}
By Lemmas~\ref{lem:seven-K}, \ref{lem:seven-not9}, \ref{lem:seven-not3}
and~\ref{lem:seven-not6}, $K=0$, hence $C=0$. By
\eqref{eq:seven-lambda},
\begin{equation}\label{eq:seven-zero}
                \mathbb E(Q^2x)=0,\qquad p\sim w .
\end{equation}
By Lemma~\ref{lem:regular-product-moment}, $P*P$ and $W$
have the same maximum growth. The only remaining
possibilities are zero and $c/2$. Suppose the
latter occurs. Write
\[
         P*P=S_0\boxplus B_0|\det|^{-c/2}
                           \boxplus B_0|\det|^{c/2}
\]
with $S_0,B_0$ unitary isobaric sums and $B_0$ nonempty.
The only exponents in $B_0$ are $\pm3c/2,\pm c/2$
since both translates must occur. At $h=1$ let
$R_0,L_0$ be its phases at $3c/2,c/2$ respectively.
By comparing the exponents $2c,c,0$ of $P*P$,
\[
          R_0\subseteq UU,\qquad
          R_0\sqcup L_0\subseteq 2wU,\qquad
          2L_0\subseteq 2UU\sqcup\{w^2\}.
\]
In particular $L_0\subseteq UU$ by multiplicities.

The first sum of $R_0$ tends to zero in probability,
since it is the sum of the upper traces of the
members of $B_0$ of maximum exponent $3c/2$.
As $U$ approaches a rotated regular triangle,
this implies that with probability tending to
one $R_0$ is an integer number of copies of $wU$.
Indeed the three phases of $wU$ then lie in
disjoint small neighborhoods of the vertices,
and unbalanced integer multiplicities between
zero and two would give a sum bounded away from
zero by compactness.

In particular $Qp_1(R_0)$
tends to zero in probability by
\eqref{eq:seven-zero}. The traces $p^2$ and
$p_1(S_{0,v})$ are bounded in probability by
their first absolute moments. Hence
$(Q^{1/2}+Q^{-1/2})p_1(B_{0,v})$ is bounded in
probability. Dividing $p_1(B_{0,v})$ by $Q^{1/2}$
shows that
\[
            (Q+Q^{-2})p_1(R_0)+(1+Q^{-1})p_1(L_0)
\]
tends to zero in probability. Thus $p_1(L_0)$
does also. Applying the same argument on the
three vertices gives, with probability tending
to one,
\[
                    R_0\sqcup L_0=jwU,\qquad j=1\text{ or }2
\]
for a fixed $j$ determined by the rank of $B_0$.

Write $\omega_P,\omega_{B_0}$ also for the good
roots of the central characters, using their
product for the sum. Then
$\omega_P=w(\prod U)^2$, and on the last event
\[
                   \omega_{B_0}=(w^5\omega_P)^j .
\]
Moreover $U/w$ approaches the cube roots of
unity in probability. Indeed a limiting coset
of the cube roots meets its square by
$wU\subseteq UU$, so is the subgroup itself.
It follows that $w^7/\omega_P\to1$ in probability.
Choose integers $a,b$ with $7a+5jb=1$. The
unitary character
$\chi=\omega_P^a(\omega_{B_0}\omega_P^{-j})^b$
therefore satisfies $\chi_v(\varpi_v)-w\to0$
in probability.

By boundedness this holds in
mean square on ordinary primes as well. Extending
to all $h$ by taking $h$-th powers, we have
$p_h(\chi_v)\sim w$ since the higher powers
have vanishing mass for bounded functions.
This contradicts \eqref{eq:seven-zero}, since
$\mathbb E(p\overline{p_h(\chi_v)})=0$ by the
unequal-rank pair logarithm at one, as in
Theorem~\ref{th:regular-product-seven}. Both squares
must therefore be unitary isobaric sums.

\begin{proof}[Proof of Theorem~\ref{th:seven-square}]
It remains to extract the consequences of
unitarity of $W$. Write $W=1\boxplus R$.
The trivial character occurs exactly once by
the simple pole of $L^J(s,P\times P^\vee)$
and boundary nonvanishing for the unitary
members of $W$. We have
\begin{equation}\label{eq:seven-ordinary}
      \mathbb E|p|^4=\|W\|^2,\qquad
      \mathbb E|p_{2h}(P_v)|^2=\tau(W).
\end{equation}
The first identity is the diagonal pair logarithm
of $W$. For the second use the logarithm of
the ratio of its symmetric and exterior squares
at $1+u$ as in \eqref{eq:leading-second}.

In
this case the summed bound for $|p_{2h}(P_v)|^2$
holds for all $s>1$, since the proof of
\eqref{eq:regular-product-even} uses only the growth
exponents in $W$, now all zero. Since the maximum
exponent of $W$ is $2c$, unitarity of the sum
already gives $2c<1/2$. Thus finitely many good
places can also be omitted in the following means
with weight $Q^4$ and bounded remaining factor.

Consequently $\mathbb E_u(Q^4x^2)$ and
$\mathbb E_u(Q^4y)$ are bounded by the formulas
for $p$ and $p_{2h}(P_v)$. As
$2\sqrt x\le x+\sqrt y$, we obtain
\begin{equation}\label{eq:seven-four}
      \limsup_{u\downarrow0}\mathbb E_u(Q^4x)<\infty ,
         \qquad p_h(R_v)=|p|^2-1\sim Q^2x .
\end{equation}
For the equivalence, subtract the leading term
and use $\mathbb E_u(Q^2x)\to0$ for the cross
term and $\mathbb E x^2=0$ for the remaining
terms. For any unitary cuspidal representation $D$ with $c(D)<2c$,
$\mathbb E(Q^2x\overline{p_h(D_v)})=0$ since
the integrand is bounded in modulus by
$r(D)Q^4 x q_v^{-h(2c-c(D))}$.

By the ordinary pair logarithm and
\eqref{eq:seven-four} this excludes $D$ from
$R$. Thus every member of $R$ has maximum
exponent $2c$. Its upper phases belong to $Z$,
so the upper multiplicities are divisible by
three as proved after \eqref{eq:seven-V}. They
sum to nine and
Proposition~\ref{prop:regular-product-square} gives
$2c<4/9$.

Finally $\mathbb E(Q^4 x^2)=\|R\|^2>0$ by
\eqref{eq:seven-four}. By the first bound there,
the part with $x\ge\delta$ has positive lower
limit for some $\delta>0$. For large $Q$ on
this set $|p|\ge Q\sqrt x/2$. Thus for every
fixed $j\ge3$ the mean of
$Q^{-2(j-2)}|p|^{2j}$ has positive lower
limit, allowing infinite values. If
$b_j(P)<(j-2)c$, \eqref{eq:regular-product-abscissa}
at $1+2(j-2)c$ would instead give limit zero.
The reverse inequality follows by multiplying
successively by $P$ starting at $b_2(P)=0$,
since each increase is at most $c$. This
proves all three assertions.
\end{proof}

\subsection{Mixed products in the remaining rank-seven case}
\label{sec:seven-interaction}

\sectionopening{In this subsection, we compare the mixed products of
the constituents in Theorem~\ref{th:seven-square} and use their
multiplicities to restrict the possible ranks. In Corollary~\ref{cor:seven-six}
we deduce the vanishing of six twisted moments when $Y_{<2}$ is nonempty.}

Continue with the marked-products hypothesis and
the notation of Section~\ref{sec:seven-square}.
In particular $P$ has rank seven, $c>0$, and $Q$,
$U$, $w$, $u_1$, $x$ and $y$ always use the power
$h$ in the averages. Write
\[
   P*P^\vee=1\boxplus R,\qquad
   P*P=Y=Y_2\boxplus Y_{<2},
\]
where $Y_2$ consists of the members with maximum
exponent $2c$ and $Y_{<2}$ consists of all the
remaining members. Put $\rho=\|R\|^2$. All these
sums are unitary by Theorem~\ref{th:seven-square}.

\begin{proposition}\label{prop:seven-mixed}
We have $c<1/6$, $\tau(R)\ge0$ and
\[
                 \rho\in\{1,2,3,5,9\},\qquad
                 \|Y\|^2=1+\rho.
\]
For any unitary cuspidal representation $D$ of maximum exponent $t$,
\begin{equation}\label{eq:seven-mixed}
             b(P,D)\le\min\{c,\max(0,t-c)\}.
\end{equation}
If $t<c$, the product $P*D$ is a single
unitary cuspidal representation. The sum $Y_{<2}$ is empty or
a single cuspidal representation $D$ with $c(D)=c$, $k(D)=3$ or
$6$ and $p_h(D_v)\sim w^2$. If $\rho\ge3$ this
sum must be nonempty.
\end{proposition}
\begin{proof}
In the proof of Theorem~\ref{th:seven-square}
all nine upper phases of $R$ belong to
$U\bar U$. For $h=1$ they approach cube roots
of unity in probability.

Fix any member $D$ of
$R$. The absolute value of its third power sum
divided by $q_v^{6c}$ therefore tends to
$k(D)\ge3$ in probability. If $3(1-4c)\le1$,
the $h=3$ terms of its diagonal pair logarithm
at $1+u$ alone give, for $0<\epsilon<1$,
\[
  1\ \ge\ \frac{(k(D)-\epsilon)^2}{3}
\]
on division by $\log(1/u)$ and passage to the
limit. In fact on the indicated good set one
can bound $q_v^{-3(1+u-4c)}$ below by
$q_v^{-1-3u}$, using the probability statement
at $3u$. Taking $\epsilon$ small gives a
contradiction. Thus $c<1/6$.

We record two consequences of \eqref{eq:seven-four}
at height $2c$. For $X\in\mathcal D_{2c}$ write
$f_i(X)=Q^{-2i}p_{ih}(X_v)$ for $i=1,2$,
as in \eqref{eq:leading-phase}. Use $\diamond$
now at this height, and extend linearly to
sums. Then
\begin{equation}\label{eq:seven-Rmass}
 \mathbb E\big(Q^4|f_1(R)-x|^2\big)=
 \mathbb E\big(Q^4|f_2(R)-y|^2\big)=0.
\end{equation}
The first identity is just \eqref{eq:seven-four}.
In the second use
$p_{2h}(R_v)=|p_{2h}(P_v)|^2-1$ and
$p_{2h}(P_v)=(Q^2+Q^{-2})p_2(U)+w^2$.
The squared error after weighting is
$O(y+Q^{-4})$, of mean zero.

If $\tau(R)<0$, \eqref{eq:seven-ordinary}
forces $\tau(R)=-1$ and $p_{2h}(P_v)\sim0$.
It follows that $Q^2\sqrt y\sim1$ by the
reverse triangle inequality. Since $y$ is
bounded and $\mathbb E y=0$, this gives
$\mathbb E(Q^4y^2)=0$. Also
$\sqrt y\ge\sqrt x\,|\sqrt x-2|$, so
$|x^2-4x|^2\ll xy$. Cauchy--Schwarz and
$\mathbb E(Q^4 x^2)=\rho$ show that the mean
of $Q^4|x^2-4x|^2$ is zero. By
\eqref{eq:leading-inner}--\eqref{eq:leading-mass}
and \eqref{eq:seven-Rmass} this says
$R\diamond R=4R$ and
$\tau(R\diamond R)=\mathbb E(Q^4y^2)=0$,
which is impossible.

The sum of the upper multiplicities in $R$ is
nine, and each is divisible by three, so
there are at most three occurrences. This gives
the asserted possibilities for $\rho$.
As $|p_h(Y_v)|=|p|^2$,
\eqref{eq:seven-ordinary} gives $\|Y\|^2=1+\rho$.
There are likewise at most three occurrences
in $Y_2$ with upper multiplicities divisible
by three by the argument after \eqref{eq:seven-V},
now using $UU$.

For the mixed bound we need convergence of
\[
       \sum_{v\notin J,\ h\ge1}\frac{Q^4x}{h q_v^{hs}}
                         \qquad(s>1).
\]
The proof of \eqref{eq:seven-four} gives this
as well. Indeed $Q^4x\ll Q^4(x^2+y)$ is bounded
by a constant multiple of
$1+|p|^4+|p_{2h}(P_v)|^2$, and all three series
converge there. Now $|p-w|^2\ll Q^2x$ and
\[
       |p-w|^2|p_h(D_v)|^2
                \ll_D Q^4 x q_v^{2h(t-c)} .
\]
The series with numerator $|w p_h(D_v)|^2$
converges at every $s>1$. This proves
\eqref{eq:seven-mixed} by \eqref{eq:regular-product-abscissa}
and \eqref{eq:regular-product-max}. When $t<c$,
$(p-w)p_h(D_v)\sim0$, so the unitary product
has squared norm one by the diagonal pair
logarithm. It is a single cuspidal representation.

Finally $p^2-w^2\sim Q^2u_1^2$ by
\eqref{eq:seven-zero}. For $c(D)<2c$ the
mean of $Q^2u_1^2\overline{p_h(D_v)}$ vanishes
as in \eqref{eq:seven-four}. Thus
\[
                 [D:Y]=\mathbb E(w^2\overline{p_h(D_v)}) .
\]
Taking $Y_{<2}$ in place of $D$ on the right
gives $\|Y_{<2}\|^2\le\|Y_{<2}\|$ by
Cauchy--Schwarz. If nonempty the sum is a
single cuspidal representation $D$ and $p_h(D_v)\sim w^2$.
If $c(D)=0$, the traces are bounded, so
$\mathbb E|p_h(D_v)|^4=1$. But $D*D^\vee$
is unitary by \eqref{eq:regular-product-max}, with the
trivial character present, so the last identity
forces $D*D^\vee=1$ by the diagonal logarithm.

Thus $D$ is a character. The occurrence in
$Y$ would imply $P\simeq P^\vee\otimes D$
by the pole of the pair product at one,
contrary to Theorem~\ref{th:regular-product-seven}.
Hence $c(D)=c$ by the exponents of $Y$.
Its upper phases are contained in $2wU$, so
again $3\mid k(D)$ and $k(D)\le6$. If
$Y_{<2}$ is empty, $1+\rho=\|Y_2\|^2$ must
belong to $\{1,2,3,5,9\}$, which leaves
only $\rho=1,2$. This proves the proposition.
\end{proof}

\proofstep{The middle phase and characters}
The fact that the middle phase is not globally
prescribed can be strengthened to an orthogonality
property. Here a character means a unitary Hecke
character. In expressions averaged over $(v,h)$
we abbreviate $p_h(\chi_v)$ to $\chi$.

\begin{proposition}\label{prop:seven-middle}
For every character $\chi$,
\[
         \mathbb E(w^j\bar\chi)=0 \qquad (1\le j\le4).
\]
For all integers $m\ge0$ one has
\begin{equation}\label{eq:seven-singular}
                 \mathbb E(Q^4u_1^4x^m\bar\chi)=0.
\end{equation}
\end{proposition}
\begin{proof}
We compare unit phases in probability using
ordinary primes as after \eqref{eq:seven-V}.
An equality in this limit of bounded functions
is also an equivalence $\sim$ on all powers
when these functions remain bounded there.
Write $\delta_U=\prod_{z\in U}z$, so that
$\omega_P=w\delta_U^2$. At a limiting rotated
regular triangle all three phases have cube
$\delta_U$. In particular taking cubes of
products of a fixed number of them replaces
each factor by $\delta_U$ up to an error tending
to zero in probability, uniformly over all the
choices of indices.

For $j=1$ use $p\sim w$ and the unequal-rank
pair logarithm. For $j=2$ use $p^2$ in the
mean in place of $w^2$ by Cauchy--Schwarz
and $p\sim w$. Its mean against $\chi$ is
$[\chi:Y]=0$ by Proposition~\ref{prop:seven-mixed}.
For $j=3$ one may again use $p^3$, since
$\mathbb E|p|^4<\infty$ and
$p^3-w^3=(p-w)(p^2+pw+w^2)$. The resulting
mean is $[P^\vee\otimes\chi:Y]$ by the ordinary
pair logarithm. A positive value would require
$\chi\bar U\subseteq2wU$ at exponent $c$ for
all good primes. Taking cubes in probability
gives $\chi^3\sim w^3\delta_U^2=\omega_P w^2$,
contrary to the assertion for $j=2$ with
character $\chi^3\omega_P^{-1}$.

For the fourth power we must retain a contribution
from large values. We prove \eqref{eq:seven-singular}
first for $m\ge1$. Compare the sums
\[
                 P^{*(m+2)},\qquad
             \chi\otimes(P^{*m}*(P^\vee)^{*2}).
\]
Their maximum growth exponents are both $mc$
by Theorem~\ref{th:seven-square} and
\eqref{eq:regular-product-abscissa}, since the absolute
values of their traces agree. Each unitary part
at this growth has maximum exponent $2c$.
Indeed begin with the first two factors $P,P$
in the first sum and $P^\vee,P^\vee$ in the
second. They yield unitary isobaric sums of maximum
exponent at most $2c$.

Each of the $m$ subsequent
multiplications by $P$ must add growth $c$.
By \eqref{eq:seven-mixed} this requires a unitary
part of maximum exponent at least $2c$ each
time. For a member $D$ of maximum exponent
$2c$, a growth-$c$ occurrence $E$ in $P*D$
has $c(E)\le2c$ by the good roots. Also $D$
occurs at growth $c$ in $P^\vee*E$ by comparing
the two groupings of the pair logarithm at
$1+c$ as in Lemma~\ref{lem:seven-permute}.
Hence $c(E)\ge2c$ again by \eqref{eq:seven-mixed}.

If these two sums shared any unitary part at
growth $mc$, the upper phases of that member
would give an intersection of
$U^{m+2}$ and $\chi U^m\bar U^2$ at all good
primes, with multiset powers denoting products.
This would imply $\chi^3\sim\delta_U^4
=\omega_P^2/w^2$ in the triangle limit, again
impossible for $j=2$. Thus pairing the first
sum with the complex conjugate of the second,
which retains the growth exponents and dualizes
the unitary parts, gives by the pair logarithm
\[
                \mathbb E(Q^{-2m}p^4 |p|^{2m}\bar\chi)=0 .
\]
Indeed at $1+2mc$ all limiting arguments are
at least one and only a common unitary part at
maximum growth could give a pole.

Absolute
convergence to the right follows from the two
diagonal logarithms. Replacing $p$ in this
integrand by $Q u_1$ incurs an error
\[
    \ll_m Q^{-2m}\big(1+(Q\sqrt x)^{2m+3}\big)
      \ll_m Q^{-2m}+Q^3 x
\]
of mean zero by \eqref{eq:seven-four}. This proves
\eqref{eq:seven-singular} for positive $m$. For
$m=0$ insert $1-(1-x/9)^N$ into its integrand.
The modified mean is zero for every $N\ge1$,
and the error in absolute value is bounded by
$9Q^4x/(N+1)$ since $x(1-x/9)^N\le9/(N+1)$.
Use \eqref{eq:seven-four} and let $N\to\infty$.

Now in $p^4=(w+(1+Q^{-2})Q u_1)^4$ the three
mixed terms have vanishing absolute mean since
$\mathbb E(Q^2x)=0$ and $\mathbb E(Q^4x^2)<\infty$.
The fourth-degree term has zero mean against
$\chi$ by \eqref{eq:seven-singular}. Consequently
\[
          \mathbb E(w^4\bar\chi)
                   =\mathbb E(p^4\bar\chi)
                   =\langle \chi\otimes Y^\vee,Y\rangle .
\]
This nonnegative integer is at most one. If
positive then $w^4\sim\chi$. A common member
of maximum exponent $2c$ is already excluded
by the same upper-phase intersection with
$m=0$. A common lower member has maximum
exponent $c$ by Proposition~\ref{prop:seven-mixed}.
Its phases there imply an intersection of
$2wU$ and $2\chi\bar w\bar U$. Cubing in the
limit yields $\chi^3\sim w^6\delta_U^2=\omega_P w^5$.
Together with $w^4\sim\chi$, this gives
$w\sim\chi^2\omega_P^{-1}$, contrary to $j=1$.
\end{proof}

\proofstep{A lower member has only three upper phases}
There is a further restriction on the lower
member which does not follow from the count of
the phases alone.

\begin{theorem}\label{th:seven-lower}
If $Y_{<2}=D$ is nonempty, then $k(D)=3$.
Both $D*D^\vee$ and $D*D$ are unitary isobaric sums.
We have $D*D^\vee=1\boxplus R_D$, where every
member of $R_D$ has maximum exponent $2c$ and
its upper multiplicity is divisible by three.
Moreover
\[
                       \langle R,R_D\rangle\ge1 .
\]
If $R$ or $R_D$ is a single cuspidal representation, then
$R_D=R$, $r(D)=7$, and
$w^7\sim\omega_D\omega_P^{-1}$.
\end{theorem}

\begin{proof}
For the multiset $H$ of the upper phases of $D$,
again taken to the $h$-th power, put
\[
      a=|p_1(H)|^2,\qquad b=|p_2(H)|^2,\qquad
      d=p_h(D_v).
\]
All the exponents of $D$ are in $\{0,\pm c\}$.
We have $H\subseteq 2wU$ and
\begin{equation}\label{eq:seven-lower-traces}
             d=Qp_1(H)+O(1),\qquad
             p_{2h}(D_v)=Q^2p_2(H)+O(1).
\end{equation}
If $k(D)=6$, then $H=2wU$ and $a=4x$.
Suppose $k(D)=3$. There are only two types of
selection from the two copies of the three
indexed entries. Either $H=wU$ or it takes two
copies of one entry and one copy of another.

In the latter case $a\ge1$ by the triangle
inequality. We call these two selections
balanced and unbalanced, respectively, counting
a multiset admitting both descriptions as
balanced. As $x\to0$ an unbalanced selection
satisfies $a,b\to3$, uniformly by compactness
and the regular triangle limit. In particular
these statements apply at arbitrary powers $h$.

First we show $g=b(D,D^\vee)=0$.
Suppose $g>0$, so $g\le c$, and let $C$ be
the nonempty sum of unitary parts at growth
$g$ in $D*D^\vee$. Put $e=2c-g$ and
$\gamma=2e/c<4$. Then
\begin{equation}\label{eq:seven-lower-orders}
         \|C\|^2=\mathbb E(Q^\gamma a^2),\qquad
         \tau(C)=\mathbb E(Q^\gamma b).
\end{equation}
Indeed the two pairings are obtained first
with $Q^{-2g/c}|d|^4$ and
$Q^{-2g/c}|p_{2h}(D_v)|^2$ as integrands.
Use the pair logarithm and the ratio of the
two squares of $D*D^\vee$ at $1+2g+u$,
respectively. As in \eqref{eq:seven-ordinary},
the nonnegative expansion of the symmetric
square converges to the right of $1+2g$,
since $g$ is the largest growth.

At the
boundary all arguments are at least one.
The top sum is self-dual by conjugation.
In the first pairing one may replace
$Q^{-g/c}|d|^2$ by $Q^{\gamma/2}a$ in mean
square. Their difference is
$O(Q^{-g/c}(|d|+1))$ by
\eqref{eq:seven-lower-traces}, with vanishing
second moment by the diagonal logarithm for
$D$. In the second pairing the same replacement
for $Q^{-g/c}p_{2h}(D_v)$ by
$Q^{\gamma/2}p_2(H)$ has error $O(Q^{-g/c})$.
This proves \eqref{eq:seven-lower-orders}.

The case $k(D)=6$ is impossible under $g>0$
since $\mathbb E(Q^\gamma x)=0$ by
\eqref{eq:seven-four}. In the case of three
entries the same bound shows that balanced
selections contribute zero to both means, using
$y\ll x$. On unbalanced selections
$\mathbb E_u(Q^\gamma)$ restricted to this
set stays bounded by the first identity of
\eqref{eq:seven-lower-orders} and $a\ge1$.
Its part on $x\ge\epsilon$ tends to zero for
every fixed $\epsilon>0$. Hence the two limits
$a,b\to3$ on the remainder give
\begin{equation}\label{eq:seven-lower-count}
        \|C\|^2=3\tau(C),\qquad
        \limsup_{u\downarrow0}\mathbb E_u(Q^\gamma a)<\infty .
\end{equation}

For a member $F$ of $C$ put
$z_F=q_v^{-he}p_h(F_v)$. Comparing upper
exponents gives $c(F)\le e$. At $1+g+u$ the
logarithm for $(D*D^\vee)\times F^\vee$ yields
\[
       [F:C]=\mathbb E(Q^\gamma a\bar z_F).
\]
In fact $Q^{\gamma/2}z_F=p_h(F_v)$ has bounded
second moment, so one uses the replacement
already justified for the first identity in
\eqref{eq:seven-lower-orders}. By the last bound
in \eqref{eq:seven-lower-count}, the mean would
vanish for $c(F)<e$. Thus every member of $C$
contributes at least three terms of largest exponent in $H\bar H$.
There are at most three occurrences. Their
squared norm belongs to $\{1,2,3,4,5,9\}$,
so by \eqref{eq:seven-lower-count} there must
be three distinct members or three identical
ones. In particular each has upper multiplicity
three and at least one member $F$ is self-dual.

Let $H_F\subseteq H\bar H$ be its upper phases.
As $x\to0$ on the unbalanced selections this
conjugation-invariant triple approaches a triple
of cube roots of unity. Its first sum therefore
approaches the set $\{0,3\}$, since the two
nonreal multiplicities must agree. Also
$z_F=p_1(H_F)+O(q_v^{-h\epsilon_0})$ for some
$\epsilon_0>0$. On this set the difference
\[
                a\bar z_F-|z_F|^4/9
\]
thus tends uniformly to zero as $x\to0$ and
$Q\to\infty$.

The bounded restricted mass used
in \eqref{eq:seven-lower-count} allows this
replacement. The balanced part contributes
zero to the mean for $[F:C]$. Consequently,
using the leading product now at height $e$,
\[
       1\le [F:C]\le
         \tfrac19\mathbb E(Q^\gamma|z_F|^4)
           =\tfrac19\|F\diamond F^\vee\|^2<1.
\]
Here we used \eqref{eq:leading-inner},
\eqref{eq:leading-mass} and
Corollary~\ref{cor:leading-odd} for $k(F)=3$.
This contradiction proves $g=0$. The other
square is unitary by Lemma~\ref{lem:regular-product-moment}.

We can therefore write $D*D^\vee=1\boxplus R_D$
by the usual diagonal pole. Now
$\mathbb E_u(Q^4a^2)$ stays bounded by
\eqref{eq:seven-lower-traces} and the unitary
square. Hence $\mathbb E_u(Q^4 a)$ is bounded
too, since $a\le4x$ or $a\ge1$. In particular
$Qp_1(H)\sim0$. The bounded lower part
$d-Qp_1(H)$ is equivalent to $w^2$ by
Proposition~\ref{prop:seven-mixed}. Expanding
its squared modulus gives
\[
                   p_h(R_{D,v})\sim Q^2a .
\]
As for $R$ in Theorem~\ref{th:seven-square},
pairing with any cuspidal representation of maximum exponent
below $2c$ gives zero.

Each member of $R_D$
therefore has upper phases in $H\bar H$ at
exponent $2c$. In probability on ordinary
primes $H$ approaches one or two copies of a
rotated regular triangle, by
$\mathbb E_u(Q^4a)=O(1)$ and the description
of the selections. This proves the asserted
divisibility. If $k(D)=6$, then $a=4x$ gives
$R_D=4R$ by the diagonal pair norm of the
difference. But $r(R)=48$ would give
$r(D)^2=193$, impossible.

For $k(D)=3$ we have $a=x$ or $a\ge1$, so
$xa\ge x^2/9$. It follows that
\[
          \langle R,R_D\rangle=\mathbb E(Q^4xa)
                      \ge \rho/9>0 .
\]
If either sum is a single cuspidal representation, it contributes all nine
terms of largest exponent and hence exhausts the other sum too.
Counting ranks gives $r(D)=7$. There is now one
middle phase $w_D$, which is equivalent to $w^2$
by the formula for $d$. At ordinary primes we
have $H=wU$ with probability tending to one.
Thus $\omega_D=w_D(\prod H)^2\sim
w^8\delta_U^2=w^7\omega_P$, as claimed.
\end{proof}

\begin{corollary}\label{cor:seven-six}
If $Y_{<2}$ is nonempty, then
$\mathbb E(w^j\bar\chi)=0$ for every character
$\chi$ and $1\le j\le6$.
\end{corollary}
\begin{proof}
Retain $D,H,a,d$ from the preceding proof. Put
$V=P*D$, a unitary isobaric sum by \eqref{eq:seven-mixed}.
Recall that $p\sim w$, $d\sim w^2$ and
$\mathbb E_u(Q^4(x+a))=O(1)$. The latter bound
gives
\begin{equation}\label{eq:seven-Vtrace}
                 pd\sim w^3+Q^2u_1p_1(H).
\end{equation}
Indeed the two mixed terms involving one
leading trace have zero limiting mean square
by boundedness of the lower parts, and these
lower parts are equivalent to $w,w^2$.

By Proposition~\ref{prop:seven-middle} only
$j=5,6$ need attention. For $j=5$,
\[
         \mathbb E(w^5\bar\chi)=\mathbb E(pd^2\bar\chi)
                        =[\chi\otimes D^\vee:V].
\]
First replace one $d$ by $w^2$ using
Cauchy--Schwarz with $pd$, then use
$p\sim w,d\sim w^2$ for the remaining product
in first absolute mean. If the displayed
integer is positive it is one and $w^5\sim\chi$.
At exponent $c$ the upper phases of
$\chi\otimes D^\vee$ must be in the sum of
$V$. In the ordinary-prime triangle limit these
upper phases lie in $\chi\bar w\bar U$ and the
phases at $c$ of $V$ lie in $w^2U$ or $U^3$.

Indeed $H=wU$ with probability tending to one,
and the middle phases in $D$ are drawn from
$2UU\sqcup\{w^2\}$. Cubing gives
\[
          \chi^3\ \text{approaching either }\
                         w^8\omega_P\ \text{or }\ w\omega_P^2.
\]
This means that the minimum of the two distances
tends to zero in probability. With $\chi\sim w^5$
either alternative gives $w^{14}\sim\omega_P^2$,
hence $w^4\sim\omega_P^2\chi^{-2}$, impossible.

For $j=6$ we first check that
\begin{equation}\label{eq:seven-six-top}
            \mathbb E(Q^4 u_1^2 p_1(H)^2 x^m\bar\chi)=0
                               \qquad(m\ge0).
\end{equation}
For $m\ge1$ compare $P^{*m}*V$ with
$\chi\otimes(P^{*m}*V^\vee)$ via their pair
logarithm at $1+2mc+u$, conjugating the second
sum. Both have growth at most $mc$, and any
unitary part at this growth has maximum exponent
$2c$ by the same argument as in
\eqref{eq:seven-singular}, since the exponents
of $V$ lie in $[-2c,2c]$. Such a common part
would give an intersection of $U^{m+1}H$ and
$\chi U^m\bar U\bar H$.

In the triangle limit
this implies $\chi^3\sim w^6\delta_U^4
=w^4\omega_P^2$, already excluded. The mean
of $Q^{-2m}|p|^{2m}(pd)^2\bar\chi$ is therefore
zero. The bounded multiplier $Q^{-2m}|p|^{2m}$
differs from $x^m$ by $O_m(Q^{-1})$, so one
can first replace this multiplier and then
use \eqref{eq:seven-Vtrace} by Cauchy--Schwarz.
The term with $w^6$ vanishes since $m>0$,
and the mixed term has absolute mean zero by
$\mathbb E(Q^2(x+a))=0$. This proves the
identity for $m\ge1$. Insert the same polynomial
as in the proof of \eqref{eq:seven-singular}
for $m=0$. Now the error is at most
$9Q^4 a/(N+1)$, which suffices.

Thus $\mathbb E(w^6\bar\chi)=
\langle\chi\otimes V^\vee,V\rangle$ by
\eqref{eq:seven-Vtrace} and
\eqref{eq:seven-six-top}. If positive then
$w^6\sim\chi$. A common member at maximum
exponent $2c$ is excluded by the preceding
intersection argument with $m=0$. For any
member of maximum exponent $t<2c$ the leading
term $Q^2u_1p_1(H)$ in \eqref{eq:seven-Vtrace}
pairs to zero with its trace, by
$2|u_1p_1(H)|\le x+a$ and the bound for the
mean of $Q^4(x+a)$. Hence as in
Proposition~\ref{prop:seven-mixed} any such
member has trace equivalent to $w^3$.

For
$t=0$ it would be a character, excluded by
$j=3$. At $t=c$ compare again the phases
$w^2U$ or $U^3$, now with their conjugates
times $\chi$. Thus $\chi^3$ approaches one of
\[
                     w^{11}\omega_P,\qquad
                     w^4\omega_P^2,\qquad
                     w^{-3}\omega_P^3.
\]
With $z=w\chi/\omega_P\sim w^7/\omega_P$
we obtain $(z^2-1)(z^3-1)\sim0$. Its mean,
however, is one by the cases $j=2,3,5$.
This proves the corollary.
\end{proof}

\subsection{Multiplicity in the rank-seven square with the dual}
\label{sec:seven-multiplicity}

\sectionopening{In this subsection, we study repeated summands in the
product of a rank-seven cuspidal representation with its contragredient.
Theorem~\ref{th:seven-repeated} gives the multiplicities needed in the
classification of Section~\ref{sec:seven-classify}.}

We continue with the hypotheses and notation of
Section~\ref{sec:seven-interaction}. We will prove
the following statement.

\begin{theorem}\label{th:seven-repeated}
The sum $R$ in $P*P^\vee=1\boxplus R$ has
no repeated member.
\end{theorem}

\proofstep{A finite representation of the moments}
Throughout this subsection products of vectors
in the basis $\mathcal D_{2c}$, including powers
of such vectors, denote $\diamond$ at height
$2c$. Thus $D^2=D\diamond D$, while $D*D$ still
denotes the full weak product. Denote by $H_D$
the upper multiset of $D\in\mathcal D_{2c}$ with
all phases raised to the power $h$ as before.
In formulas for moments we write $s_D=p_1(H_D)$,
$t_D=p_2(H_D)$, extending the sums linearly to
vectors with finite support. Use the involution
$D^*=D^\vee$ and conjugate coefficients on
vectors. We recall that $k(R)=9$, $s_R=x$,
$t_R=y$, and $\mathbb E_u(Q^4x)$ is bounded.

\begin{lemma}\label{lem:seven-samples}
For any finite collection of the identities below
we may use a common finite set of points with
positive real weights. A point is a limit of
tuples of phases at pairs $(v,h)$ with $Q\to\infty$.
Write $\int$ for the weighted sum, without
normalizing the total mass. Then
\begin{align}
   s_{AB}&=s_A s_B,\qquad t_{AB}=t_A t_B
                          \quad\text{at every point},\label{eq:seven-sample1}\\
   \int |s_A|^2&\le\|A\|^2,\qquad
   \int |t_A|^2\le\tau(A^* A),\label{eq:seven-sample2}\\
   \int x s_A&=\langle R,A\rangle,\qquad
   \int x^2=\rho,\label{eq:seven-sample3}\\
   \int \bar s_A s_B s_C&=\langle A,BC\rangle,\qquad
   \int \bar t_A t_B t_C=\tau(A^*BC).\label{eq:seven-sample4}
\end{align}
The letters may denote arbitrary fixed finite
vectors, in particular products.

The multiset
inclusions at good places also hold among the
chosen phases at each point.
\end{lemma}
\begin{proof}
Choose a finite list $\mathcal F$ of basis
vectors containing every entry used in the
identities, including the products occurring
in them and the members of $R$. Use a common
set $J$ as above and put
\[
 \mathcal W=x+\sum_{D\in\mathcal F}
             (|f_1(D)|^2+|f_2(D)|^2),
 \qquad f_i(D)=Q^{-2i}p_{ih}(D_v).
\]
The means $\mathbb E_u(Q^4 \mathcal W)$ are bounded
by \eqref{eq:seven-four},
\eqref{eq:leading-inner} and
\eqref{eq:leading-second}.

Make a finite tuple
of bounded coordinates consisting of $Q^{-1}$,
the phases in question, $x$, $f_i(D)$, and
the following additional coordinates.
Take each integrand in
\eqref{eq:seven-sample2}--\eqref{eq:seven-sample4}
with $s,t$ replaced by $f_1,f_2$, respectively,
and divide by $\mathcal W$, giving value zero for $\mathcal W=0$.
Add also the two nonnegative coordinates
\[
          |f_i(AB)-f_i(A)f_i(B)|^2/\mathcal W,\qquad i=1,2
\]
for each required product, with the same
convention. Each ratio is bounded since the
functions in the finite list are bounded and
each $f_i(A)$ is $O(\sqrt \mathcal W)$.

Take limits along a sequence $u\downarrow0$
of the total mass and the averages of all
coordinates with this weight $Q^4\mathcal W$. The
mass limit is positive since $x^2\le9\mathcal W$
and $\mathbb E(Q^4x^2)=\rho>0$. The resulting
vector divided by that limiting mass is in
the convex hull of the compact closure of the
tuples. Indeed finite convex combinations suffice
up to any accuracy by truncation. In dimension
$d$ over $\R$ each such combination is a convex
combination of at most $d+1$ points, since an
affine dependence among more points lets one
vary the coefficients preserving the sum until
some coefficient vanishes.

Taking a limit in
this compact space proves the assertion. Restore
the mass as a common multiplier of the weights
and discard all zero weights. Since the weighted
mean of $Q^{-1}$ tends to zero by the finite-set
argument, each point has $Q^{-1}=0$. Thus
$f_1(D),f_2(D)$ there agree with $s_D,t_D$
by \eqref{eq:leading-phase}. The inclusions
are closed conditions on finite multisets.

At the points with limiting $\mathcal W>0$ divide the
weights by the limiting $\mathcal W$, and discard the
other points. The two nonnegative ratios of
squared errors have zero original mean by
\eqref{eq:leading-mass}. This gives
\eqref{eq:seven-sample1}. The ratios used
for \eqref{eq:seven-sample2} are nonnegative,
so discarding points gives the two inequalities.
For the other integrands their ratios tend to
zero whenever $\mathcal W\to0$, since each is
$O(\sqrt \mathcal W)$ there. Thus the corresponding
formulas are equalities. Their original means
have the asserted limits by
\eqref{eq:leading-inner}--\eqref{eq:leading-mass}
and Cauchy--Schwarz, using
\eqref{eq:seven-Rmass} to replace $x$ by
$f_1(R)$ in the products. This proves the lemma.
\end{proof}

We use this convention for any finitely many
calculations at once, including the analogous
identities with longer products obtained by
grouping factors. In particular for a self-dual
$D$ and $j\ge3$,
\begin{equation}\label{eq:seven-Dpower}
       \int s_D^j=\langle D,D^{j-1}\rangle,\qquad
       \int t_D^j=\tau(D^j).
\end{equation}
For a vector $B$ which is a sum of products of
at least two factors, with arbitrary complex
coefficients, $\int|s_B|^2=\|B\|^2$ by
\eqref{eq:seven-sample4}. Thus polynomial
identities on these points can give exact
identities between such vectors. The inequality
for an individual $D$ in
\eqref{eq:seven-sample2} need not be used as
an equality.

\proofstep{Self-dual triples and partial upper multisets}
The upper phases of any member $D$ of $R$ are
contained in $Z=U\bar U$. More generally consider
members obtained by further
leading products of these members. At ordinary
primes their upper phases approach cube roots
of unity in probability, since $Z$ does and
each step takes a submultiset of products.
Their individual upper traces tend to zero
in probability by \eqref{eq:regular-product-even}. In
particular every such upper count is divisible
by three. This reasoning in probability is
independent of the points representing the
moments in Lemma~\ref{lem:seven-samples}.

Let $D$ be a self-dual member of $R$ with
$k(D)=3$. Put $H=H_D$, $z=s_D$, $z'=t_D$,
$m_D=[D:R]$, $\kappa_D=\|D^2\|^2$. Here
$H$ is invariant under conjugation by
unitarity and self-duality. We claim
\begin{equation}\label{eq:seven-full-D}
                          k(D^2)=9.
\end{equation}
In fact suppose $k(D^2)<9$. In $H\bar H$ remove
the upper phases of $D^2$, leaving $V$. The
size of $V$ is three, six or nine by the preceding
divisibility. At the points of the moment
calculation, both $p_1(V)$ and $p_2(V)$ vanish
by \eqref{eq:seven-sample1}. The multiset $V$
is invariant under conjugation since $D^2$ is
self-dual.

Put $\epsilon=\prod H=\pm1$.
The first conclusion of Lemma~\ref{lem:regular-product-three}
applied to $H$ in place of $U$, together with
$z'=z^2-2\epsilon z$, gives
\[
       0=z^4+(z')^2-4z^2=2z^3(z-2\epsilon).
\]
Thus $z^4=4z^2$ and $z'=0$. Hence $D^4=4D^2$
by the norm assertion after
\eqref{eq:seven-Dpower}, and
$4\tau(D^2)=\tau(D^4)=0$. Also
\[
             0<\kappa_D=\int z^4=4\int z^2\le4 ,
\]
where positivity follows from
$\int xz=m_D\ge1$. The self-dual sum $D^2$
has at most two occurrences, and its sign sum
is zero. This rules out a singleton as well
as two copies of one member. Thus it has two
distinct members, both with upper count three,
and $\kappa_D=2$.

The mass at $|z|=2$ is $1/8$. At $z=-2$
the multiset $H$ must contain $-1$, since a
conjugate pair with an additional $1$ has
trace at least $-1$. Thus $U$ has an antipodal
pair and $x=1$. At $z=2$ we have
$H=\{1,\zeta_6,\bar\zeta_6\}$ for a primitive
sixth root of unity. Two entries of $U$ then
have sum of modulus $\sqrt3$, so
$x\le(1+\sqrt3)^2<8$. Now
$\int z^3=[D:D^2]$ is an integer between zero
and one.

If zero, the masses at $2,-2$ would
each be $1/16$, giving $\int xz<1$. Hence it
is one, $z$ is zero or two, and
$m_D=\int xz<2$ forces $m_D=1$.
Write $D^2=D+F$. The other member $F$ is
self-dual, and
$s_F=z^2-z=z$ on the points. It satisfies
$[F:R]=\int x s_F=1$. Thus $R=D+F+G$ with a
third, distinct, self-dual member of upper
count three.

At points with $z=2$, the two disjoint triples
$H_D,H_F$ now each require a conjugate pair of
primitive sixth roots among the ordered ratios.
The two corresponding edges between indices
of $U$ share one endpoint. Rotating this entry
to one gives either the triple with both signs
of the angle $\pi/3$ or the triple with the
same sign twice. Thus $x=4$ or $7$. Since
the mass at $z=2$ is $1/8$ and $\int xz=1$,
only $x=4$ occurs there. In this case $y=0$.
Also $t_F=(z')^2-z'=0$, so $s_G=t_G=0$
where $z=2$.

At all other points $s_G=x$ and $t_G=y$.
The complement $H_D\sqcup H_F$ in $U\bar U$
has both sums zero. By Lemma~\ref{lem:regular-product-three}
we have $y=x(4-x)$ there. As $H_G$ is a
conjugation-invariant triple, $y=x^2-2\epsilon x$
with $\epsilon=\prod H_G=\pm1$. As in the
case $K=3$ of Section~\ref{sec:seven-square},
$x^4+y^2=10x^2$. It follows at all points that
$s_G^4+t_G^2=10x s_G$. But this gives
\[
            10=10[G:R]\le \|G^2\|^2+\tau(G^2)\le 5+3 .
\]
The last bound holds since $G^2$ has at most
three occurrences and three identical ones
are excluded by Corollary~\ref{cor:leading-odd}.
This proves \eqref{eq:seven-full-D}.

\proofstep{The diagonal coefficient of a triple}
We give a separate argument which applies also
to any self-dual $D$ with $k(D)=3$ obtained by
further leading products of members of $R$.
In particular it does not require
\eqref{eq:seven-full-D}. We claim
\begin{equation}\label{eq:seven-diagonal}
                         [D:D^2]\le1.
\end{equation}
Three copies are excluded as above. If the
coefficient were two, then $D^2=2D$ or
$D^2=2D+E$ for one self-dual $E$ with $k(E)=3$.
In the former case $z^2=2z$, so $z=0$ or $2$
and $z'=z^2-2(\prod H)z=0$, using $\prod H=1$
at $z=2$. Thus $\tau(D^3)=\int (z')^3=0$,
contradicting $D^3=4D$.

In the latter case $H^2=2H\sqcup H_E$ as
multisets at every good place by the full
count. Write $g=s_E=z^2-2z$. If $\prod H=1$
then $z'=g$. Otherwise $H$ contains $-1$ and
the containment $2H\subseteq H^2$ leaves just
$\{-1,1,1\}$ or $\{-1,\ii,-\ii\}$. Indeed
three negative signs do not work, and for a
nonreal pair one of the two squares must be
$-1$. Thus wherever $z'\ne g$ the two numbers
are $3,-1$ in one order or the other. Since
$3^3-(-1)^3=28$ and $3^4-(-1)^4=80$ we obtain
\begin{equation}\label{eq:seven-mod7}
    20\big(\tau(D^3)-[E:E^2]\big)
       =7\big(\tau(D^4)-\|E^2\|^2\big)
\end{equation}
by \eqref{eq:seven-Dpower}. Both differences
are nonnegative. Indeed $\tau(D^4)\ge0$,
$\|E^2\|^2\le5$, and a negative right-hand
difference would have to be a multiple of $20$.

Write $DE=D+\beta E+F$ with $F$ disjoint
from $D,E$. The coefficient of $D$ is one
by adjunction. There are at most $2-\beta$
occurrences in $F$. From $E^2=D(DE)-2DE$,
\[
            [D:E^2]=\beta,\qquad
            r:=[E:E^2]=(\beta-1)^2+\|F\|^2.
\]
Here the second identity uses
$[E:DF]=\langle DE,F\rangle=\|F\|^2$.
Again $r\le2$ by Corollary~\ref{cor:leading-odd}.
Now
\[
        \tau(D^3)=5\tau(D)+(2+\beta)\tau(E)+\tau(F)
                           \equiv r\pmod7 .
\]
If $\tau(D)=-1$ this would be negative.
Thus $\tau(D)=1$. For $\beta=0,1$ with $F=0$
the difference from $r$ is respectively in
$\{2,6\}$ or $\{2,8\}$, impossible. For $\beta=0$
with $\|F\|^2\ge2$ one has $r\ge3$.

Hence the
only cases are
\[
     (\beta,\|F\|^2,r)=(0,1,2),\ (1,1,1),\ (2,0,1).
\]
A nonempty $F$ is a single self-dual member.
The congruence gives $\tau(E)=-1$, also
$\tau(F)=-1$ if present, and $\tau(D^3)=r$
in all three cases. It follows that
$\tau(D^4)=\|E^2\|^2$. But
\[
             \tau(D^4)=4\tau(D^2)+4\tau(DE)+\tau(E^2).
\]
In the first case $E^2$ contains $2E$ and
at most one further member, giving
$\tau(D^4)\le3<4\le\|E^2\|^2$. In the second
case $E^2$ contains $D+E$ and at most one
further member, giving
$\tau(D^4)\le1<2\le\|E^2\|^2$. In the third
case $E^2=2D+E$ gives $\tau(D^4)=1<5$.
This proves \eqref{eq:seven-diagonal}.

\begin{proof}[Proof of Theorem~\ref{th:seven-repeated}]
A repeated member $D$ must have $k(D)=3$ and
be self-dual since $R$ is self-dual and has only
nine terms of largest exponent. If $R=3D$, then $Z=3H$.
Three distinct entries in $U$ give exactly
three copies of $1$ in $Z$ and each other
ratio must occur with multiplicity divisible
by three. Translation by such a ratio then
permutes $U$, since there are only three
ordered pairs with prescribed first entries.
Thus $U$ is a rotated regular triangle.

Two equal entries and a distinct third give
five copies of $1$, impossible. If all are
equal $x=9$. Consequently $x=y$ and
$x^2=9x$ in either possible case. By
\eqref{eq:seven-Rmass} and the leading
identities, $R^2=9R$ and
$\tau(R^2)=\int y^2=\rho=9$, contrary to
$3\mid\tau(R)$. Here the equality for the
second moment of $y$ uses \eqref{eq:seven-Rmass}
directly, or simply $x=y$ at every good place.

The remaining possibility is $R=2D+E$ with
$E$ distinct, also self-dual with $k(E)=3$.
Since $2H\subseteq Z$ we have $z^2\le x$.
Indeed if $H$ has three real entries, three
positive signs force $U$ constant, three negative
signs are impossible, and mixed signs give
$z^2=x=1$ by an antipodal pair in $U$.
Otherwise $H=\{\epsilon,b,\bar b\}$ with $b$
nonreal. The two unordered pairs with ratios
$b,\bar b$ have a common endpoint. Thus up
to rotation and possibly conjugating $b$ the
triple $U$ is $\{1,b,\bar b\}$ or $\{1,b,b\}$.
For $\epsilon=1$ the corresponding values of
$x$ are $z^2$ or $3+2z\ge z^2$ since
$-1\le z\le3$. For $\epsilon=-1$ there must
also be an antipodal pair, forcing $b=\pm\ii$
and $z^2=x=1$.

It follows that
\[
          \|D^2\|^2=\int z^4\le\int x z^2
                       =\langle R,D^2\rangle .
\]
By \eqref{eq:seven-full-D} the upper multiplicity of $D^2$ is nine.
A single constituent would therefore have upper multiplicity nine
and be orthogonal to $R$. Two identical members give even multiplicity,
and \eqref{eq:seven-diagonal} excludes two
copies of $D$. If there are two distinct
members their upper counts must be three
and six, so the right side is at most two.
For three distinct members it is at most three.

If there is a repeated member with one other,
the squared norm is five, and Cauchy--Schwarz
forces $D^2=R$, contrary to
\eqref{eq:seven-diagonal}. Three identical
members are again impossible. Hence the
displayed inequality must be equality.
At every point with $z\ne0$ this gives
$z^2=x$, whence
\[
                [D:D^2]=\int z^3=\int xz=2 ,
\]
another contradiction. This proves the theorem.
\end{proof}

\section{Reducibility of the complement of the trivial representation}\label{sec:grp25}

\sectionopening{In this section, we determine the possible products when the complement $R$ is reducible and exclude both tables.}

\subsection{The two possible products when the complement is reducible}
\label{sec:seven-classify}

\sectionopening{In this subsection, we classify the possible
multiplication tables if the complement of the trivial representation
is reducible. The classification in Theorem~\ref{th:seven-tables} uses
the multiplicities of Theorem~\ref{th:seven-repeated}.}

Continue under the hypotheses of
Section~\ref{sec:seven-interaction}, using the
notation of Lemma~\ref{lem:seven-samples}.
Here and below $+$ inside the leading algebra
denotes addition with multiplicities. For a
formal sum $L$ with nonnegative integral coefficients write $\#L$ for the
number of occurrences. The zero sum is allowed.
For any integral vector $B$,
\begin{equation}\label{eq:seven-sign-ineq}
             |\tau(B)|\le\sum_A|[A:B]|\le\|B\|^2 .
\end{equation}
If $B=B^*$ also $\tau(B)\equiv\|B\|^2\bmod2$,
since the non-self-dual entries come in pairs.
Equality $\tau(B)=\|B\|^2$ requires every nonzero
coefficient to be $1$ or $-1$ and equal to the
sign of the corresponding basis vector.

\begin{theorem}\label{th:seven-tables}
If $R$ is not a single cuspidal representation, it consists of two
distinct self-dual members $D,F$ with $k(D)=3$
and $k(F)=6$. Their products at height $2c$
satisfy one of the following two systems of identities.
\[
 \begin{array}{c|ccc|c}
           &D^2&DF&F^2&\tau(R)\\ \hline
   \mathrm{I}&D+F&D+F&D+F&0\\
   \mathrm{II}&D+F&D&F&2
 \end{array}
\]
In particular $U\bar U=H_D H_D$ at every good
place, with the notation of the preceding subsection.
\end{theorem}

\begin{proof}
For any self-dual member $D$ of $R$ with
$k(D)=3$, let $H=H_D$, $z=s_D$, $z'=t_D$ and
$\kappa=\|D^2\|^2$. By Theorem~\ref{th:seven-repeated},
\eqref{eq:seven-sample3} and \eqref{eq:seven-sample4},
\begin{equation}\label{eq:seven-incidence}
       \int xz=1,\qquad
       \langle R,D^2\rangle=\int xz^2>0 .
\end{equation}
The last assertion follows since $x\ge0$.
All upper multiplicities under consideration
are divisible by three, by the argument before
\eqref{eq:seven-full-D}. In particular the
self-duality of $R$ and $k(R)=9$ show that,
if $R$ is not a singleton, there is at least
one such $D$.

\proofstep{A positive diagonal must occur}
We first show that some such $D$ has $[D:D^2]=1$.
By \eqref{eq:seven-diagonal} the only other
possibility is zero. Suppose all these diagonal
coefficients vanish.

If $R$ has just one self-dual triple, its
complement in $R$ is a single member of upper
count six or a pair of contragredients of upper
count three. In either case it is contained in
$D^2$ by \eqref{eq:seven-incidence} and
self-duality. Thus at every point
\[
                   H\ \subseteq\ U\bar U\
                      \subseteq\ H\sqcup H^2
\]
as multisets. We check that this forces $x=z^2$.
If $H$ consists of signs and only positive
signs occur, all ratios are one. If both signs
occur, $U$ has an antipodal pair and $x=z^2=1$.

If all signs are negative, the right side
contains only three negative signs whereas the
middle must contain an even number at least
three. If $H=\{-1,a,\bar a\}$ with $a$ nonreal,
the middle again has an antipodal ratio and
the right must contain at least two copies
of $-1$. Thus $a^2=-1$, giving $x=z^2=1$.
Finally let $H=\{1,a,\bar a\}$ with $a$ nonreal.
The right side has just four copies of one.
So the three entries in $U$ are distinct.

For $a^3=1$ they form a rotation of $H$. Otherwise
at most one of the three unordered pairs can
have ratio $a^{\pm2}$, since $H^2$ supplies just
the two terms $a^2,\bar a^2$, even when they
coincide. Two pairs with ratios $a^{\pm1}$ and
a common endpoint now give the same conclusion.
This proves $x=z^2$ in every case. It gives
$[D:D^2]=\int z^3=\int xz=1$, a contradiction.

In the remaining case $R=D_1+D_2+D_3$ with
three distinct self-dual triples. Put
$z_i=s_{D_i}$, so $x=\sum_i z_i$.
Expanding the cube and using the assumed
vanishing gives
\[
  \int x^3=3\sum_i\int x z_i^2
                   +6\langle D_1,D_2D_3\rangle
                 \le 3\sum_i\int x z_i^2 .
\]
The inequality follows pointwise from
$x^2\le3\sum z_i^2$. Thus every point with $x>0$
has $z_i=x/3$ for each $i$. At $x=0$ the triple
$U$ is a rotated regular triangle. Then every
$H_{D_i}$ is a self-dual triple of cube roots of
unity and $z_i=0$ or $3$. Their sum is zero,
so they all vanish. This gives $\int z_i^3>0$
by \eqref{eq:seven-incidence}, again impossible.

\proofstep{The two exceptional values for doubling}
Fix $D$ with $[D:D^2]=1$. By
\eqref{eq:seven-full-D} the upper phases of
$D^2$ fill $H^2$. Thus $H\subseteq H^2$.
The possibilities are
\[
  H=\{1,a,\bar a\}\quad (|a|=1),\qquad
  H=\{-1,1,1\},\qquad H=\{-1,\ii,-\ii\}.
\]
Indeed three negative signs are impossible and
a nonreal pair accompanying $-1$ must supply
$-1$ as a square. In particular $-1\le z\le3$.
Put
\[
       B=D^2-2D,\qquad b=s_B=z^2-2z,\qquad
       \theta=\int z^2\le1 .
\]
The trace $z'$ equals $b$ except on the last
two triples, where the pairs $(z',b)$ are
$(3,-1)$ and $(-1,3)$, respectively. Write
$m_+,m_-$ for their masses. By
\eqref{eq:seven-Dpower}, for $t=4(m_+-m_-)$,
\begin{align}
  7t&=\tau(D^3)-\langle B,B^2\rangle,\label{eq:seven-b-cube}\\
 20t&=\tau(D^4)-\|B^2\|^2 .\label{eq:seven-b-four}
\end{align}
Hence $t$ is an integer. Moreover
\begin{equation}\label{eq:seven-b-mass}
 9m_-\le\int b^2=\kappa-4+4\theta\le\kappa,
 \qquad 9m_+\le\int (z')^2\le\tau(D^2).
\end{equation}

The two remaining upper triples in $D^2$
cannot be two copies of one member. Indeed
$D^2=D+2G$ would give equality modulo two of
the multiplicities in $H$ and the multiset of
squares of the individual entries of $H$, as
all off-diagonal products occur twice. In the
list above this leaves just the regular triangle
and the triples of signs with an even number
of negative signs. For a nonreal $a$ one uses
$\{a,\bar a\}=\{a^2,\bar a^2\}$, which requires
$a^3=1$. Thus $z\in\{-1,0,3\}$. Now
$\int(z^4-3z^3)=5-3=2$ forces mass $1/2$ at
$z=-1$, where $z'=3$. This contradicts
$\int(z')^2\le\tau(D^2)\le3$.

Thus $\kappa\le3$ and $|t|\le4/3$. Moreover
\[
 \langle B,B^2\rangle\equiv
 \langle D^2,D^4\rangle=\|D^3\|^2\equiv
                  \tau(D^3)\pmod 2 .
\]
Equation~\eqref{eq:seven-b-cube} gives $2\mid t$.
Consequently $t=0$, so both differences in
\eqref{eq:seven-b-cube}--\eqref{eq:seven-b-four}
vanish and $\int(z')^2=\int b^2$.

\proofstep{Two distinct further triples}
Suppose $D^2=D+F+G$ with $k(F)=k(G)=3$ and
all three distinct. The two new members are
self-dual or exchanged by duality. By adjunction
write
\[
 \begin{split}
        DF&=D+aF+b_0G+X,\qquad
        DG=D+b_0F+dG+Y,\\
        p&=a+b_0,\qquad q=b_0+d,\qquad
        u=p+q,\qquad L=X+Y,\qquad n=\|L\|^2 ,
 \end{split}
\]
where $X,Y$ are disjoint from $D,F,G$.
Interchange $F,G$ so $0\le p\le q\le2$.
The last bound and $\#X\le2-p$, $\#Y\le2-q$
follow from the upper count. When $F^*=G$
we have $p=q$. Directly
\begin{align*}
 D^3&=3D+(1+p)F+(1+q)G+L,\\
 \int z^5&=\langle D^2,D^3\rangle=5+u,\qquad
 \int z^6=\|D^3\|^2=9+(1+p)^2+(1+q)^2+n,\\
 \tau(D^3)&=\int b^3=9-4u+p^2+q^2+n .
\end{align*}

As $\tau(D^2)$ is odd and nonnegative it is
one or three. If it is one, then
\eqref{eq:seven-b-mass} gives $4\theta-1\le1$,
so $\theta\le1/2$. Cauchy--Schwarz with the
nonnegative weight $z+1$ gives
\[
  (1+\theta)(8+u)
   =\int z^2(z+1)\int z^4(z+1)
   \ge\left(\int z^3(z+1)\right)^2=16 .
\]
Thus $u\ge3$. For $u=4$ we would have
$D^3=3D^2$ and $\tau(D^3)=3$, while the
computed $\int b^3$ is one. Therefore
$(p,q)=(1,2)$ and $F,G$ are self-dual.

Whenever $F,G$ are self-dual we have
$\|DG\|^2=\langle D^2,G^2\rangle\le3$ by the
upper count, so $d=2$ is impossible. Also,
writing $r=[G:F^2]$ and $s=[F:G^2]$, we have
\begin{equation}\label{eq:seven-fg}
 \begin{aligned}
 \langle DF,DG\rangle &= b_0+r+s,\\
 \|DF\|^2&=a+[F:F^2]+r,\qquad
 \|DG\|^2=d+[G:G^2]+s .
 \end{aligned}
\end{equation}
These follow by moving $D$ across the pairing
and expanding $D^2$. For $(p,q)=(1,2)$ we must
have $a=0$, $b_0=d=1$. Hence $DG=D^2$ and
$\langle DF,DG\rangle=2$. We get $r+s=1$,
whereas $[F:F^2]+r\ge2$ and $[G:G^2]+s=2$.
This violates \eqref{eq:seven-diagonal} for
$F$ or $G$.

It remains to treat $\tau(D^2)=3$. Here all
three members are self-dual with positive signs.
Comparing the two formulas for $\tau(D^3)$ gives
\begin{equation}\label{eq:seven-L}
           n-\tau(L)=-4+5u-p^2-q^2 .
\end{equation}
This excludes $(p,q)=(0,0)$ by
\eqref{eq:seven-sign-ineq}. It excludes $(1,2)$
and $(2,2)$ since $\#L\le1$ in those cases and
the right side is at least six. The pair $(0,2)$
requires $d=2$, already excluded.
For $(1,1)$ the difference in \eqref{eq:seven-L}
is four and $\#X,\#Y\le1$. Each singleton would
be self-dual. Two identical singletons would give
$n=4$ and $\tau(L)=\pm2$. Thus $X,Y$ must be two
distinct singletons with negative signs.
Now $\|DF\|^2=\|DG\|^2=3$,
$\langle DF,DG\rangle=1$ and $a=d=1-b_0$.
Again \eqref{eq:seven-fg} contradicts
\eqref{eq:seven-diagonal}, as $r+s=1-b_0$
and both $r,s$ would be at least $1+b_0$.

Finally $(p,q)=(0,1)$ gives
\[
             DF=D+X,\qquad DG=D+G+Y,\qquad n=\tau(L).
\]
Thus all entries of $X,Y$ together are distinct
self-dual members of positive sign. Put
$l=\#X\le2$, $m=\#Y\le1$. Expanding
$B^2=D^4-4D^3+4D^2$ gives
\begin{align*}
 B^2&=-2D+(3+l)F+(1+m)G+O,\\
 O&=-3X-2Y+(DL)_{\mathrm{out}},
\end{align*}
where the subscript means the part outside
$D,F,G$. Indeed $D^3=3D+F+2G+L$ and the
coefficients of $F,G$ in $DL$ are $l,m$ by
adjunction. By \eqref{eq:seven-b-four} and
$\tau(D^2)=3$, $\tau(D^3)=6+l+m$,
\begin{align*}
 0\le\|O\|^2-\tau(O)
    &=4(3+l+m)-6-(3+l)(2+l)-(1+m)m\\
    &=-l-l^2+3m-m^2 .
\end{align*}
Therefore $X=0$ or $l=m=1$.

To rule these out, first consider $z\ne1,-1$.
Then $H=\{1,a,\bar a\}$, and
\[
             H_F\sqcup H_G=H^2\setminus H
                     = H\sqcup K,\qquad K=\{1,a^2,\bar a^2\} .
\]
Here multiset subtraction is used. For $a=1$
all entries are one. Otherwise the right side
has only two real entries, both one, since
$a=-1,\ii,-\ii$ would give $z=\pm1$.
Conjugation invariance therefore forces
$H_F,H_G$ to be $H,K$ in some order.

If $X=0$, the identity $DF=D$ gives $s_F=1$
where $z\ne0$ and $t_F=1$ where $z'\ne0$.
For $z=\pm1$ the list of possibilities for $H$
shows $z'\ne0$ and $H^2$ consists of fourth
roots of unity. A self-dual triple of fourth
roots has second trace $3$ or $-1$, a contradiction.
So at $z\ne0$ we must have $H_F=K$ and
$z^2-2z=1$. This gives
$\int z^5=2\int z^4+\int z^3=7$, contrary to $5+u=6$.

If $l=m=1$, put $g=s_G$. For $z\ne\pm1$, the
identity $DG=D+G+Y$ forces $H_G=H$. Indeed if
$H_G=K\ne H$, the product $HK$ would have to
contain $H\sqcup K$, but it contains only one
copy of one, since $a^3\ne1$.
Thus $z(z^2-1)(z-g)=0$ on the points.
As $D(D-G)=F-Y$, the norm identity after
\eqref{eq:seven-Dpower} gives $D^2(F-Y)=F-Y$.
Both sides here are products. Consequently
$\|D(F-Y)\|^2=\|F-Y\|^2=2$. In
$D(F-Y)=D+X-DY$ the coefficients of $D,G$
are $1,-1$ by adjunction. This accounts for
the entire norm, so $DY=G+X$. But now
\[
      [Y:O]=-2+\langle DY,X+Y\rangle=-1 .
\]
Since $\tau(Y)=1$, this contributes two to
$\|O\|^2-\tau(O)$, which was zero. This
finishes the exclusion of three distinct
members in $D^2$.

\proofstep{The member of upper count six}
We have proved $D^2=D+F$ for a self-dual $F$
with $k(F)=6$. Thus $\tau(D^2)$ is zero or
two. In the first case $z'=0$ at every point,
so $z=0$ or $2$ by the list for $H$.
Consequently $D^3=2D^2$ by the norm identity,
and $DF=F^2=D^2$ by substitution. Also
$s_F=z^2-z=z$, so $[F:R]=\int xz=1$.
This gives case~$\mathrm I$.

If $\tau(D^2)=2$, both signs are positive.
Write
\[
 DF=D+aF+G,\qquad F^2=aD+rF+X,\qquad
                        g=\|G\|^2 ,
\]
where $G,X$ are disjoint from $D,F$.
Since $k(DF)\le18$, we have $a\le2$ and
$\#G\le5-2a$. Also
\[
     a+r=\langle D^2,F^2\rangle=\|DF\|^2
          =1+a^2+g .
\]
Now $B=F-D$, so
\[
       B^2=(a-1)D+(r-2a+1)F+X-2G .
\]
Using $D^3=2D+(1+a)F+G$,
\eqref{eq:seven-b-cube} gives
\[
              0=3+a+\tau(G)-(r-3a+2)
                 =a(5-a)+\tau(G)-g .
\]
For $a=2$ this would require $g-\tau(G)=6$
with $\#G\le1$, impossible. Moreover
$\tau(D^4)=\|B^2\|^2$ by \eqref{eq:seven-b-four}.

Expanding $D^4=(D+F)^2$ and applying
\eqref{eq:seven-sign-ineq} to $X-2G$ gives
\begin{align*}
 0&=5+2a+a^2+g+2\tau(G)+\tau(X)\\
  &\hspace{2em}-(a-1)^2-(r-2a+1)^2-\|X-2G\|^2\\
  &\le5+2a+a^2+g+4\tau(G)-(a-1)^2-(r-2a+1)^2 .
\end{align*}
For $a=1$ the last expression is $5g-g^2-8<0$.
For $a=0$ it equals $g-g^2$, so $g=0$ or $1$
and equality holds. If $g=1$ then $G$ is a
single member with positive sign and the
equality case of \eqref{eq:seven-sign-ineq}
gives $[G:X]\ge2$. On the other hand comparison
of $D(DF)$ and $(D+F)F$ gives $DG=F+G+X$.
Thus $k(DG)>3k(G)$, impossible.

It follows that $DF=D$, hence $F^2=F$ by
multiplying $D^2=D+F$ by $F$. This implies
$s_F\in\{0,1\}$, with $s_F=1$ wherever
$z\ne0$. By \eqref{eq:seven-incidence} we
have $[F:R]=\int xs_F>0$. This gives case~$\mathrm{II}$.
In each case $k(D)+k(F)=3+6=k(R)$. Every member of $R$
has positive upper multiplicity, so $R=D+F$. Thus $D^2=R$,
as asserted.
\end{proof}

\subsection{Forcing a lower member}
\label{sec:seven-force}

\sectionopening{In this subsection, we show that the alternatives in
Theorem~\ref{th:seven-tables} force $Y_{<2}$ to consist of one cuspidal representation of
rank seven.}

\begin{theorem}\label{th:seven-force}
Under the hypotheses of Section~\ref{sec:seven-interaction},
suppose $R$ is not a singleton. Then $Y_{<2}$ is
a single cuspidal representation $X$ of rank seven,
\[
       X*X^\vee=1\boxplus R,\qquad
       w^7\sim\omega_X\omega_P^{-1}.
\]
In particular $Y_2$ consists of two distinct cuspidal representations,
with upper multiplicities three and six.
\end{theorem}

\begin{proof}
Apply the two alternatives of Theorem~\ref{th:seven-tables}.
For the proof of existence we suppose $Y_{<2}$
empty. Then $\|Y_2\|^2=3$ by
Proposition~\ref{prop:seven-mixed}. Thus $Y_2$
has three distinct members, each of upper
multiplicity three.

\proofstep{Multiplication by $P$ at growth $c$}
On $\mathcal D_{2c}$ define $A$ by taking for
$AB$ the unitary parts at growth $c$ in $P*B$.
Use linear extension to vectors. These parts
have maximum exponent $2c$, by the proof of
Proposition~\ref{prop:seven-middle}, and
$A^*$ is the same operation with $P^\vee$.
We have $k(AB)\le3k(B)$ for a sum with nonnegative integral coefficients,
with the corresponding upper inclusion
$H_{AB}\subseteq U H_B$. As before juxtaposition
of vectors means multiplication at height $2c$.
Write $T_B$ for this multiplication operator.

Then
\begin{equation}\label{eq:seven-A}
      A^* A=AA^*=T_R,\qquad A^2=T_{Y_2},\qquad
             A(BC)=(AB)C=B(AC).
\end{equation}
For the first two identities compare the two
groupings of the product with two factors from
$P,P^\vee$ and the third of height $2c$, at
growth $2c$. Multiplication by either of the
first factors adds at most $c$. Grouping them
first, the product is unitary and a member
of height below $2c$ cannot add $2c$ by
\eqref{eq:regular-product-max}. For the last identity
compare the two groupings of $P*B*C$ at
growth $3c$.

Again the two increases must
be maximal since multiplication by $B$ or
$C$ adds at most $2c$. These arguments also
apply to $A^*$. They hold for all finitely
supported vectors and do not require $Y_{<2}$
to be empty. In particular
\begin{equation}\label{eq:seven-AA}
        (AB)^*(AC)=RBC\quad(B=B^*),
       \qquad (AB)(AC)=Y_2BC .
\end{equation}
Indeed $(AB)^*=A^*B^*$ by dualizing the
unitary parts and retaining the same growth
under complex conjugation.

In either case $D^2=R$ and $H=H_D$ is self-dual.
Use $z=s_D$, $z'=t_D$, so $x=z^2$ and $y=(z')^2$
at all pairs $(v,h)$ by the upper counts.

\proofstep{Case $\mathrm{II}$}
Here $DF=D$, $F^2=F$. Thus $T_F$ is a symmetric
idempotent with nonnegative integral entries.
Such a matrix is a diagonal projection, since
the squared norm of each column equals its
diagonal entry. Put $J=AF$, $K=AD-AF$. Both
are single basis vectors. Indeed
$\|AF\|^2=1$, $\|AD\|^2=2$ and
$\langle AF,AD\rangle=1$ by \eqref{eq:seven-A}.
Their upper counts are divisible by three.
At ordinary primes the upper phases of $AF$ and
$AD$ approach a common rotation of cube roots
of unity in probability by the upper inclusion,
and each constituent has upper trace tending
to zero in probability. By \eqref{eq:seven-AA}
and $D(D-F)=F$,
\[
     J^*J=R,\qquad K^*K=F,\qquad DK=J .
\]

We need a count restriction for any sum with nonnegative integral coefficients $B$
with $B^*B=F$ and $3\mid k(B)$. On the
points of Lemma~\ref{lem:seven-samples},
write $f=s_F$. The identities $f^2=f$,
$zf=z$, $z^2=z+f$ show that where $z\ne0$
we have $f=1$ and $z$ is one of the two
roots of $z^2=z+1$. Such points exist by
\eqref{eq:seven-incidence}. There $z'=z^2-2z=1-z$
by the list of possible $H$, and
$t_F=(z')^2-z'=1$. If $k(B)=3$, the complement
of $H_F$ in $H_B\overline{H_B}$ has size three
and is invariant under conjugation. Both its
power sums of orders one and two vanish by
\eqref{eq:seven-sample1}. But
$|s_B|^2=|t_B|^2=1$ here, contradicting
\eqref{eq:regular-product-three}. Hence $k(B)\ge6$.

In particular $k(K)\ge6$ and
$k(J)+k(K)=k(AD)\le9$, forcing $k(K)=6$,
$k(J)=3$. Put $L=K^2$ and $M=DL$. Then
\[
       \|L\|^2=\|F\|^2=1,\quad L^*L=F,\quad
       \|M\|^2=\langle R,F\rangle=1,\quad
       \langle L,M\rangle=\langle F,D\rangle=0 .
\]
Moreover $FK=K$ by \eqref{eq:seven-A},
so $FL=L$. Thus
\[
            T_F Y_2=J^2=D^2 L=L+M
\]
by \eqref{eq:seven-AA}. The diagonal projection
property gives $L,M$ as actual members of $Y_2$.
Hence $3\mid k(L)$ and the restriction just
proved gives $k(L)\ge6$, contrary to our
assumption that all three members have upper
count three.

\proofstep{Case $\mathrm I$}
Here $(D-F)^2=0$, so $T_D=T_F=T$, say.
Indeed $T_{D-F}$ is symmetric and its square
is zero. Now $T^2=2T$. Its diagonal entries are
zero, one or two by taking the squared norms
of the columns. A zero gives a zero column,
a two gives a one by one block $[2]$, and
a one gives exactly one other entry equal
to one. By symmetry the latter gives a
two by two block of ones. A vector $B$ of
upper count three cannot be in a $[2]$ block.
Otherwise $B^*B$ would contain $2D+2F$ by
adjunction, impossible by the upper count.

On the points of Lemma~\ref{lem:seven-samples}
we have $z=0,2$ by the proof of case~$\mathrm I$.
Therefore $x=0,4$ and
\[
         2\langle Y_2,T Y_2\rangle
          =\langle Y_2,R Y_2\rangle
          =\int x|s_{Y_2}|^2=\int x^3=8
\]
since $H_{Y_2}=UU$ and $\int x^2=2$.
Thus among the three members of $Y_2$, two
members $Z,Z'$ occupy a full two by two block
and the last, $G$, has zero column. Indeed
three singly occupied blocks contribute at most
three, and a full block already contributes four.
By adjunction and the upper count,
\[
                    Z^* Z=(Z')^* Z'=Z^* Z'=R .
\]
In particular $|s_Z|^2=x$ and $|t_Z|^2=y$ at
every pair, and likewise for $Z'$.

For a member $B$ of $R$ or $Y_2$ denote its
phases of exponents $c$ and zero by $C_B$ and
$N_B$ respectively, retaining the power $h$.
The only exponents possible are $0,\pm c,\pm2c$.
By unitarity the phases at opposite exponents
agree, so
\begin{equation}\label{eq:seven-layers}
 p_{ih}(B_v)=(Q^{2i}+Q^{-2i})p_i(H_B)
             +(Q^i+Q^{-i})p_i(C_B)+p_i(N_B).
\end{equation}
Each of $C_Z,C_{Z'},C_D,C_F$ is nonempty.
Indeed in each of the four products $B*B^\vee$
the shift of $R$ with growth $2c$ already
requires phases at exponent $3c$, since
$R$ has six phases of exponent $c$.
These can only arise on the left by adding
$2c$ and $c$.

In the next argument convergence in probability
is on ordinary primes, as in
Proposition~\ref{prop:seven-middle}.
By the pair logarithm $p_h(Z_v)$ is bounded
in probability. So is $Q^2s_Z$ by
\eqref{eq:seven-four}. Hence $p_1(C_Z)\to0$
in probability by \eqref{eq:seven-layers}.
The same holds for $Z'$. Since $C_Z,C_{Z'}$
are submultisets of $2wU$ and $U$ approaches
a rotated regular triangle in probability,
their nonzero sizes are multiples of three.
Thus both have size three and $C_G$ is empty.
In particular $p_2(C_Z)\to0$ in probability.

The doubled trace gives
\[
     \mathbb E\big|Q^{-2}p_{2h}(Z_v)\big|^2
                  =\tau(Z^*Z)=\tau(R)=0
\]
by \eqref{eq:leading-second}. By
\eqref{eq:seven-layers} this implies
$Q^2\sqrt y\to0$ in probability. As $x\to0$
and $\sqrt y\ge\sqrt x\,|\sqrt x-2|$, we
also have $Q^2\sqrt x\to0$ in probability.
Thus $Q^2s_D,Q^2t_D$ tend to zero in probability,
as do $Q^2s_F,Q^2t_F$ by subtraction from $R$.
For each $B=D,F$ the ordinary trace is bounded
in probability, and the normalized doubled
trace $Q^{-2}p_{2h}(B_v)$ again tends to zero in
probability since $B^2=R$. Applying
\eqref{eq:seven-layers} twice proves
$p_1(C_B),p_2(C_B)\to0$ in probability.

A nonempty multiset of size below three cannot
have both sums approaching zero, by compactness
or Newton's identities. Hence $C_D,C_F$ each
have size three. In particular $C_D$ contains
a real phase by self-duality. Its phases occur in
$w\bar U\sqcup\bar wU$, so at least one entry
of $U$ equals $\pm w$. Cubing at the limiting
regular triangle yields
\begin{equation}\label{eq:seven-caseI-omega}
               w^6\sim\delta_U^2,\qquad w^7\sim\omega_P ,
                        \qquad \delta_U=\prod U .
\end{equation}

We next determine $n_Z=|N_Z|$. On ordinary
primes $Y_2$ has central phases in
$2UU\sqcup\{w^2\}$. Thus all their cubes approach
$\delta_U^2$ in probability by
\eqref{eq:seven-caseI-omega}. Also
\[
                p_h(Z_v)-p_1(N_Z)\longrightarrow0
                         \quad\text{in probability}.
\]
Indeed the upper term tends to zero by
$Q^2\sqrt x\to0$, and $C_Z=wU$ with probability
tending to one. For the latter, a selection
of three entries from $2wU$ with a doubled
vertex has sum of modulus at least one, whereas
$p_1(C_Z)\to0$.

If $3\nmid n_Z$, the modulus of the limiting
central sum is at least one. In fact for
multiplicities $a,b,d$ of the three possible
cube roots its square is
$\tfrac12((a-b)^2+(b-d)^2+(d-a)^2)$, a positive
integer. This contributes at least one to the ordinary-prime part
of $\mathbb E|p_h(Z_v)|^2$. There is a disjoint positive
contribution: take $\eta>0$ so small
that $\limsup_u\eta\mathbb E_u(Q^4 x)<1$ by
\eqref{eq:seven-four}. Then
\[
     \liminf_u \mathbb E_u(Q^4 x^2\mathbf1_{x>\eta})
       \ \ge\ 2-\limsup_u\eta\mathbb E_u(Q^4x)>1 .
\]
On $x>\eta$, uniformly for sufficiently large
$Q$, \eqref{eq:seven-layers} gives
$|p_h(Z_v)|^2\ge Q^4x/2\ge Q^4x^2/18$.
The ordinary-prime set with $x\le\eta$ still has
limiting probability one. Thus the full second
moment would exceed one, impossible. We conclude
$3\mid n_Z$.

The cubes of the three upper phases approach
$\delta_U^2$, those of the three phases in
$C_Z$ approach $w^3\delta_U$, and the lower
layers have the same phases. Taking the cube
of the determinant gives
\[
    \omega_Z^3\sim
     \delta_U^{12}(w^3\delta_U)^6\delta_U^{2n_Z}
                   =\omega_P^{9+n_Z}w^{9-n_Z}.
\]
By \eqref{eq:seven-caseI-omega} we can reduce
$9-n_Z$ modulo seven to an integer of absolute
value at most three. A nonzero result contradicts
Proposition~\ref{prop:seven-middle}, also using
complex conjugation. Hence $n_Z\equiv9\bmod7$.
As $0\le n_Z\le19$ and $3\mid n_Z$ we get
$n_Z=9$. The same argument gives $n_{Z'}=9$.

There remains one central term for $G$ and
no term of exponent $c$. Thus $G$ has rank
seven and maximum exponent $2c$. By
Theorem~\ref{th:seven-square}, $G*G^\vee$ is
unitary with every nontrivial member of height
$4c$. The product $P^\vee*G$ is unitary as well.
Indeed the square of its trace modulus is
bounded by the arithmetic mean of $|p|^4$
and $|p_h(G_v)|^4$, whose logarithmic series
converge to the right of one. Use
\eqref{eq:regular-product-abscissa} and symmetry of the
growth exponents. Thus the pair logarithm gives
\[
         \|P^\vee*G\|^2=\langle 1\boxplus R,G*G^\vee\rangle=1 .
\]
Yet the same logarithm gives
$[P:P^\vee*G]=[G:Y]=1$. This contradicts
$r(P^\vee*G)=49$, completing the proof that
$Y_{<2}$ is nonempty in both cases.

\proofstep{Identifying the complement of the trivial representation in the lower member}
Put $X=Y_{<2}$. We have $k(X)=3$ and the sum
$R_X$ of Theorem~\ref{th:seven-lower} has nine
terms of largest exponent. Use the upper phases $H_X$ of $X$
at height $c$ and put $a=|p_1(H_X)|^2$.
We may arrange in Lemma~\ref{lem:seven-samples}
that
\begin{equation}\label{eq:seven-lower-moment}
       [D:R_X]=\int za,\qquad
       [F:R_X]=\int fa,\qquad f=s_F .
\end{equation}
Indeed include the members of $R_X$ and add
$a$ to the weight $\mathcal W$, using the bound
on $\mathbb E_u(Q^4a)$ in the proof of
Theorem~\ref{th:seven-lower}. Add the two indicated
integrands with $z,f$ replaced by $f_1(D),f_1(F)$
before division by the weight. The ratios
vanish as $\mathcal W\to0$ and the moments
follow by $p_h(R_{X,v})\sim Q^2 a$.

In case~$\mathrm I$ we have $z=f$ at the points.
Thus the two multiplicities are equal. At least
one is positive by Theorem~\ref{th:seven-lower},
so $R_X=R$. Consider case~$\mathrm{II}$. Here
$f=1$ when $z\ne0$ and $f=0$ otherwise,
since $f=z^2-z$ and $zf=z$. Where $z\ne0$
the two possible values are
$\phi=(1+\sqrt5)/2$ and $1-\phi$. The moments
\[
         \int f= \int f^3=1,\qquad
         \int fz=\int f^2z=\langle D,F\rangle=0
\]
follow from $F^2=F$. Both values therefore
occur with positive weight. Also $a>0$ on
this set since $a=x$ or $a\ge1$, and $x=z^2$.
Thus $[F:R_X]=1$ by the upper count. If
$[D:R_X]=0$, then $\int f(a-1)=\int z(a-1)=0$,
so the weighted mean of $a$ on each of the
two values is one.

At $z=\phi$ the multiset $H$ is
$\{1,\zeta,\bar\zeta\}$ with $\zeta$ a primitive
fifth root, $\zeta+\bar\zeta=\phi-1$.
Since $U\bar U=H^2$, $U$ is a rotation of $H$,
by the two-edge argument in the proof of
Theorem~\ref{th:seven-tables}. For a balanced
selection $a=\phi^2>1$. Otherwise $a$ is
$5+4\Rea(\zeta)$ or $5+4\Rea(\zeta^2)$,
that is, $4+\sqrt5$ or $4-\sqrt5$, both
greater than one. This excludes the stated
mean, proving $R_X=R$ also in this case.

Counting ranks now gives $r(X)=7$. The final
determinant calculation of
Theorem~\ref{th:seven-lower} gives the asserted
equivalence for $w^7$. Finally $\|Y_2\|^2=2$
and $k(Y_2)=9$, which proves the last assertion.
\end{proof}

\subsection{Excluding both tables}
\label{sec:seven-exclude}

\sectionopening{In this subsection, we exclude the two possibilities
of Theorem~\ref{th:seven-tables} and deduce that the complement of the
trivial representation is cuspidal.}

\begin{theorem}\label{th:seven-simple}
Assume marked products over the admissible fields.
Let $P$ be a rank-seven unitary cuspidal representation over a field in
$\mathcal F_{\rm cyc}$ with $c(P)>0$. Then
\[
        P*P^\vee=1\boxplus R
\]
where $R$ is a single self-dual unitary cuspidal representation of
rank $48$, $c(R)=2c(P)$, $k(R)=9$ and $\tau(R)=1$.
\end{theorem}

\begin{proof}
Suppose $R$ is not a singleton.
We retain the notation of Theorems~\ref{th:seven-tables}
and~\ref{th:seven-force}, in particular $X=Y_{<2}$.
It remains to exclude both cases.
All statements about phases at good places use a
common complement of a finite set, enlarged as needed.

\proofstep{Excluding case $\mathrm I$}
We have $Y_2=Z+Z'$ with $k(Z)=3$, $k(Z')=6$.
The argument with $T=T_D=T_F$ in the proof
of Theorem~\ref{th:seven-force} still gives
$\langle Y_2,T Y_2\rangle=4$. Indeed the upper
phases are unchanged by deleting $X$. Since
$\|Y_2\|^2=2$ and $T^2=2T$, this gives $T Y_2=2Y_2$
by taking the squared norm of the difference.
The count-three member cannot lie in a $[2]$
block. Thus $Z,Z'$ form a full block of ones.
We obtain $Z^*Z=R$ and $(Z')^*Z'\supseteq R$
by adjunction, with the equality for $Z$ by
the upper count.

Both $C_Z,C_{Z'}$ are nonempty
since the shift of $R$ of growth $2c$ requires
phases of exponent $3c$. As before $|s_Z|^2=x$,
so $Q^2s_Z$ and $p_h(Z_v)$ are bounded in
probability on ordinary primes. Thus $p_1(C_Z)$
tends to zero and $3\mid |C_Z|$. Yet the two
nonempty multisets have only three terms in total,
as $X$ uses three. This excludes case~$\mathrm I$.

\proofstep{The six cuspidal representations in case $\mathrm{II}$}
Put $\omega=\omega_P$. Take $P_1=P$, $P_2=X$ and
apply Theorem~\ref{th:seven-force} successively to $P_2$
and to its lower member $P_4$, producing $P_8$.
These all have rank seven, maximum exponent $c$
and the same product $1\boxplus R$ with the dual.
For each index denote by $U_i,w_i$
the upper triple and middle phase of $P_i$,
respectively, and put $d_i=p_h(P_{i,v})$.
As usual the phases in these formulas are taken
to the power $h$. In particular $U_1=U$, $w_1=w$.

We have
\[
            d_i\sim w_i\sim w^i,\qquad
       \omega_{P_{2i}}\omega_{P_i}^{-1}\sim w^{7i}
                         \quad (i=1,2,4).
\]
Indeed $d_i\sim w_i$ holds for any such rank-seven
cuspidal representation by \eqref{eq:seven-zero}, and the trace of
the lower member is equivalent to the square
of the preceding middle phase. Put
$\chi=\omega_{P_2}\omega^{-1}$. Equivalent
Hecke characters are equal by the pair logarithm,
and equivalent unitary cuspidal representations are isomorphic by
the same calculation. Hence
\begin{equation}\label{eq:seven-orbit}
        \omega_{P_{2i}}=\chi^i\omega_{P_i}
                        \quad(i=1,2,4),\qquad
                       P_8=\chi\otimes P_1 .
\end{equation}
For the last assertion use $w^7\sim\chi$.

Define $P_i$ for all integers $i$ not divisible
by seven by the rules $P_{-i}=P_i^\vee$ and
$P_{i+7}=\chi\otimes P_i$. These rules are
consistent since $1,2,4$ and their negatives
are distinct modulo seven and \eqref{eq:seven-orbit}
holds. All have $d_i\sim w_i\sim w^i$ and common
square with the dual. Only six cuspidal representations and twists
by powers of a single character are involved.

Whenever the indices are defined the product
$P_i*P_j$ is unitary of squared norm three.
Indeed $|d_i d_j|^2=|p|^4$ at the good places
by the common square with the dual. This gives
absolute convergence to the right of one for
the diagonal logarithm, hence unitarity by
\eqref{eq:regular-product-abscissa}, and the claimed norm.
When $i+j$ is not divisible by seven, $P_{i+j}$
occurs once. Its multiplicity is
$\mathbb E(d_i d_j\bar d_{i+j})=1$.
First replace the last trace by its bounded
equivalent $\bar w^{i+j}$ using the squared
norm just proved. Then replace each remaining
trace in turn using Cauchy--Schwarz.

We claim $\chi=\omega$. On ordinary primes
$U_2=wU$ and $U_4=w_2U_2$ with probability
tending to one by the balanced selections in
the proof of Theorem~\ref{th:seven-lower}.
Thus $U_4$ approaches $w^3 U$ in probability.
The occurrence of $P_3=\chi\otimes P_4^\vee$
in $P_1*P_2$ requires
\[
                  \chi\bar U_4\subseteq w U_2\sqcup w_2 U .
\]
Cubing in the triangle limit gives
$\chi^3\sim w^{15}\delta_U^2\sim\chi^2\omega$
using $\omega=w\delta_U^2$ and $w^7\sim\chi$.
This proves the claim. It follows from
\eqref{eq:seven-orbit} and the twist and dual
rules that
\begin{equation}\label{eq:seven-orbit-det}
                \omega_{P_i}=\omega^i
                       \qquad (7\nmid i).
\end{equation}

\proofstep{Passing from the moment calculation to every good place}
We show that
\begin{equation}\label{eq:seven-pair-equal}
              P_i*P_j=P_k*P_l\qquad (i+j=k+l)
\end{equation}
for all indices prime to seven, including sums
divisible by seven. Reducing each index modulo
seven and factoring out the corresponding powers
of $\chi$ reduces all comparisons to finitely
many products, with one common finite set of
exceptional places. At this stage we do not
assume $w_i=w^i$ at individual places.
Write $u_i=p_1(U_i)$ for the sum of the
three powered phases. Then $|u_i|^2=x$ by comparison of
the exponents $2c$ in $P_i*P_i^\vee$.

In the pair logarithm for the squared norm of
the difference in \eqref{eq:seven-pair-equal},
the terms other than the two upper contributions
$Q^2u_i u_j$ and $Q^2u_k u_l$ cancel in mean
square. Indeed their middle phase products
are equivalent, the terms linear in upper
traces use $\mathbb E(Q^2x)=0$, and the remaining
terms are $O(x)$. Thus the squared norm is
\[
       \mathbb E(Q^4|u_i u_j-u_k u_l|^2)
                   =\int |u_i u_j-u_k u_l|^2 .
\]
For the equality include the new phases and
divide this integrand by $\mathcal W$ in
Lemma~\ref{lem:seven-samples}. The ratio is
bounded by $4x$ and vanishes as the weight
goes to zero.

Only points with $x>0$ matter. At these points,
as in the proof of Theorem~\ref{th:seven-force},
$H=H_D=\{1,\zeta,\bar\zeta\}$ where $\zeta$
is a primitive fifth root. Indeed $z^2=z+1$
and $z\ne0$ give this description for both
roots. Each $U_i$ is a rotation $\alpha_i H$
by $U_i\bar U_i=H^2$ and the two-edge argument.
It has three distinct vertices and trivial
rotation stabilizer. The inclusions
$U_{2i}\subseteq2w_i U_i$ for $i=1,2,4$
therefore force
$\alpha_{2i}=w_i\alpha_i$. Let $\lambda_i=w_i/\alpha_i$.
The common phases at exponent $c$ in the products
with the dual give
\[
       (\lambda_i+\bar\lambda_i) z
             =(\lambda_1+\bar\lambda_1) z
\]
by taking first sums.

By \eqref{eq:seven-orbit-det}
and $w_i\alpha_i^6=\omega^i$ we have
\[
     w_{2i}=w_i^2\lambda_i^{-6},\qquad
     \lambda_{2i}=\lambda_i^{-5},\qquad
     \lambda_8=\lambda_1 .
\]
Since $\lambda_2=\lambda_1^{\pm1}$, either
$\lambda_1^6=1$ or $\lambda_1^4=1$.
In the second case the operation $\lambda\mapsto
\lambda^{-5}$ is inversion, so three iterations
fixing $\lambda_1$ require $\lambda_1^2=1$.
In particular $w_2=w^2$, $w_4=w^4$,
$\omega=w^7$ and $U_4=w^3U$ at these points.
Now the inclusion for $P_3$ gives
$w^4\bar U\subseteq2w^2 U$, whence
$w^2\bar U=U$ by distinctness. Therefore
$U_i=w^{i-1}U$ at the points for all defined
indices, by the twist and dual rules. The
integrand vanishes as claimed. This proves
\eqref{eq:seven-pair-equal} by the norm of
unitary isobaric sums.

At any common good place and for each $h$,
equality of products gives the polynomial
identity
\[
 (w_i+t u_i)(w_j+t u_j)
            =(w_k+t u_k)(w_l+t u_l)\qquad(i+j=k+l)
\]
in an indeterminate $t$. Indeed use a formal
variable $T$ for a step $c$ in the exponents
and take $t=T+T^{-1}$. We are comparing the
power sums separately at each exponent, which
is justified by equality of the Satake multisets.
The constant terms give $w_i=w_1 r^{i-1}$ for
$i=1,\ldots,6$ with $r=w_2/w_1$, by comparing
$(1,i+1)$ and $(2,i)$ for $2\le i\le5$.

The pairs $(6,4)$ and $(2,8)$ then give
$r^7=\omega$. Dividing the linear terms by
the constant terms shows that $u_i/w_i$ is
an arithmetic progression over $1,\ldots,6$.
The same pairs $(6,4)$ and $(2,8)$ give
seven times its common difference equal to
zero since $u_8/w_8=u_1/w_1$. All ratios
are therefore equal. Using every positive
power $h$ shows equality of the actual
multisets $U_i/w_i$, including the dual pairs,
by Newton's identities.

In particular
$H_0=U/w$ is self-dual. Thus
$\omega=w^7(\prod H_0)^2=w^7$ exactly.
Also $w_6=\omega\bar w_1$ gives $(r/w)^5=1$.
Since $(r/w)^7=1$, we have $r=w$. We have
proved at every good place, with no exclusions
for repeated vertices,
\begin{equation}\label{eq:seven-scalar}
  w_i=w^i,\qquad U_i=w^i H_0,\qquad
        H_0=\overline{H_0},\qquad w^7=\omega .
\end{equation}
Here $w$ still denotes a local phase and is
not assumed to define a Hecke character.

We will use
\begin{equation}\label{eq:seven-sign}
                  H_0=\sigma H,\qquad \sigma\in\{1,-1\}.
\end{equation}
Indeed $H_0^2=H^2$, so the first sums agree
up to a sign. Adjusting the sign of one
triple, let both sums equal $z$. If $z\ne0$,
the products $\epsilon$ of their entries agree
as well, since $(z^2-2\epsilon z)^2$ is the
same for the two triples and determines $\epsilon$.
This fixes both multisets by Newton's identities.
At $z=0$ the two triples are self-dual regular
triangles, again differing by at most a sign.
The same argument applies to limits of the
powered multisets.

\proofstep{Two ways of obtaining members at height $2c$}
For $i=2,4,8$ put $B_i=P_{i/2}*P_{i/2}-P_i$,
with subtraction of the single occurrence.
Thus $B_2=Y_2$ and each $B_i$ has rank $42$ with
two distinct members, by Theorem~\ref{th:seven-force}.
Let $z_0=p_1(H_0)$, $t=Q+Q^{-1}$ and $V=1+t z_0$.
By \eqref{eq:seven-scalar}
\begin{equation}\label{eq:seven-Bi}
        d_i=w^i V,\qquad p_h(B_{i,v})=w^i(V^2-V),
        \qquad p_h(R_v)=V^2-1 .
\end{equation}
The three phase multisets of $B_i$ at exponents
$2c,c,0$, after division by $w^i$, are therefore
$H^2,H_0,2H^2$, respectively. One can also
read this directly by multiset subtraction.

Let $A_i$ denote the operator of \eqref{eq:seven-A}
for $P_i$. For $i=1,2,4$ set
\[
              J_i=A_i F,\qquad K_i=A_i D-A_i F .
\]
The calculation in case~$\mathrm{II}$ of the proof of
Theorem~\ref{th:seven-force}, up to the assumption on
the three upper counts of $Y_2$, applies verbatim.
In particular $J_i,K_i$ are distinct single cuspidal representations,
\begin{align}
    k(J_i)&=3,\quad k(K_i)=6,\quad
    J_i^*J_i=R,\quad K_i^*K_i=F,\label{eq:seven-jk}\\
    DK_i&=J_i,\quad DJ_i=J_i+K_i,\quad
                     FJ_i=J_i,\quad FK_i=K_i .\nonumber
\end{align}
The operator identities follow also directly
from $F^2=F$, $DF=D$, $D^2=D+F$.

For $i=2,4,8$ put
$L_i=K_{i/2}^2$ and $J'_i=DL_i$. As proved there,
\begin{equation}\label{eq:seven-primed}
   L_i^*L_i=F,\quad (J'_i)^*J'_i=R,\quad
   T_F B_i=L_i+J'_i,\quad FL_i=L_i,\quad FJ'_i=J'_i .
\end{equation}
In the second equality use $D^2 F=R$.
These two distinct cuspidal representations are all of $B_i$
since $T_F$ is a coordinate projection. Also
$k(L_i)\ge6$ by the same argument with the
two power sums in the complement of $H_F$,
so $k(L_i)=6$ and $k(J'_i)=3$.

We record the upper phases. By
$A_i^*J_i=R$ the upper inclusion is an equality
$\bar U_i H_{J_i}=H^2$. Similarly $DJ'_i=B_i$
gives $H H_{J'_i}=w^i H^2$. Comparing power
sums gives
\begin{equation}\label{eq:seven-upper-two}
            H_{J_i}=w^i H_0,\qquad H_{J'_i}=w^i H
\end{equation}
for each defined index. Indeed $|s_{J_i}|^2=
|s_{J'_i}|^2=x$ by \eqref{eq:seven-jk} and
\eqref{eq:seven-primed} with the full counts.
Thus at powers with $x=0$ both sums vanish.
At the other powers divide by the nonzero
sum of the first factor and use $z_0^2=z^2=x$.
The assertion follows by Newton's identities.
Subtracting in $B_i$ gives $H_{L_i}=w^i H_F$.
The upper inclusion in $A_i D=J_i+K_i$ is
also an equality by counting. Subtraction gives
$H_{K_i}=w^i\sigma H_F$, using $H_F=H^2\setminus H$.

For the layers of exponent $c$,
$C_{J'_i}$ is nonempty by the shifted copy of $R$
in $J'_i*(J'_i)^\vee$, as in case~$\mathrm I$.
By \eqref{eq:seven-four} and $|s_{J'_i}|^2=x$,
$p_1(C_{J'_i})\to0$ in probability, so it
accounts for all three terms of $B_i$. Thus
\begin{equation}\label{eq:seven-c-two}
            C_{J'_i}=w^i H_0,\qquad C_{L_i}=\varnothing,
             \qquad C_F=\varnothing,\qquad C_D=2H_0 .
\end{equation}
In fact the shift of $F$ of growth $2c$ in
$L_i*L_i^\vee$ cannot have any phase of exponent
$3c$ since $C_{L_i}$ is empty. The asserted
layer of $D$ is then all of that of $R$.

\proofstep{Vanishing in probability and divisibility of ranks}
Here probabilities always refer to ordinary
primes. For every basis vector $B$ with $FB=B$,
\eqref{eq:leading-mass} gives
\[
     \mathbb E\big(Q^4 |f_j(B)|^2 |1-f_j(F)|^2\big)=0,
                  \qquad j=1,2 .
\]
Since $f_j(F)\to0$ in probability by
\eqref{eq:leading-inner} and \eqref{eq:leading-second},
this proves
\[
        p_h(B_v)\to0,\qquad Q^{-2}p_{2h}(B_v)\to0
                       \quad\text{in probability}.
\]
For $B=D$ the second conclusion, together with
\eqref{eq:seven-layers} and \eqref{eq:seven-c-two},
gives $Q^2 z'\to0$, since $p_2(C_D)\to0$.
Near $z=0$, $|z'|=|z^2-2(\prod H)z|\ge |z|$.
Consequently
\begin{equation}\label{eq:seven-strong-ordinary}
                    Q^2|z|=Q^2|z_0|\to0
                           \quad\text{in probability}.
\end{equation}

Consider $B=J_i,K_i,J'_i,L_i$ whenever defined.
Its exponents belong to $\{0,\pm c,\pm 2c\}$.
For the unprimed pair this follows from the
occurrence of the shift by $c$ in $P_i*D$,
and for the other pair from $B_i$.
Divide all its phases by $w^i$. Every phase
at exponent $\pm2c$ and at zero belongs to
$\sigma(H\sqcup H^2\sqcup H^3)$ for the unprimed pair, and to
$H^2$ for the primed pair $J'_i,L_i$, in the
sense of inclusion of the individual values.
Here for the unprimed pair the upper values
come from $H_0 H$.

At zero, comparison at
exponent $c$ in $P_i*D$ gives values from
$H_0 H$, $H_0 N_D$, or $C_D$. In this description
$N_D\subseteq2H^2$ and $C_D=2H_0$.
At exponent $c$ of the unprimed pair the
comparison is at $2c$, giving values from
$H$ or $H_0 C_D$. These inclusions will
only be used as products of at most three
entries of $H$, with the indicated signs.
For the primed pair use \eqref{eq:seven-c-two}.

It follows that
\begin{equation}\label{eq:seven-ranks}
     3\mid |C_B|,\qquad p_1(N_B)\to0\text{ in probability},
               \qquad 21\mid r(B) .
\end{equation}
Here are the details. The upper sums have absolute
value $|z|$ or $|z^2-z|$ by the formulas above, so
their contributions to \eqref{eq:seven-layers}
tend to zero by \eqref{eq:seven-strong-ordinary}.
The whole trace tends to zero since $FB=B$.
Thus $p_1(C_B)\to0$. For $|z|$ small the
triple $H$ is within $O(|z|)$ of the cube roots
of unity, entry by entry after ordering. Indeed
$H=\{1,a,\bar a\}$ with $2\Rea(a)=z-1$, and
$|\Im(a)|$ stays bounded away from zero.

Each normalized layer of $B$ is therefore within
$O(|z|)$ of a common sign times a multiset of
cube roots. Any unbalanced choice of these
roots has sum of modulus at least one. It follows
that the layer $C_B$ is balanced in this limit
with probability tending to one, so $3\mid |C_B|$
and $|p_1(C_B)|\ll |z|$ on that set. This
includes the empty layer. Hence $Q p_1(C_B)\to0$
in probability by \eqref{eq:seven-strong-ordinary}.
Now \eqref{eq:seven-layers} gives the assertion
about $N_B$, and $3\mid |N_B|$ follows as well.

The upper count is three or six. Thus $3\mid r(B)$.
Moreover every normalized layer has balanced
limiting multiplicities, including the upper
layer by the same argument. A balanced multiset
of cube roots has product one. Using the lower
layers too, the square of the determinant gives
\[
                  \omega_B^2\sim w^{2i r(B)} .
\]
Reduce $2i r(B)$ modulo seven to an integer
of absolute value at most three using
\eqref{eq:seven-scalar}. Proposition~\ref{prop:seven-middle}
forces this integer to be zero. As $7\nmid i$,
this proves $7\mid r(B)$, completing
\eqref{eq:seven-ranks}. In particular
\begin{equation}\label{eq:seven-21}
                        r(J'_i)=r(L_i)=21
\end{equation}
since their ranks sum to $42$.

\proofstep{A sign detected by an odd rank}
We need an odd rank in the unprimed pair with
$i=4$. By \eqref{eq:seven-Bi},
\[
             P_2*B_2\boxplus B_4=P_4*R ,
\]
since the traces at all powers agree by
$V(V^2-V)+(V^2-V)=V(V^2-1)$. Newton's
identities and Theorem~\ref{th:strong} give
the stated equality of sums. Taking growth $c$
and using $B_2=R L_2$ in the leading algebra
yields
\[
              R(A_2 L_2)=A_2 B_2=A_4 R=R J_4 .
\]
Both $A_2 L_2$ and $J_4$ are fixed by $T_F$.
On that subspace $T_R=I+T_D$ has inverse
$2I-T_D$, since $T_D^2=T_D+I$ there.

Hence
\[
                A_2 L_2=J_4,\qquad
                A_2 J'_2=D J_4=J_4+K_4 .
\]
In the full product $P_2*J'_2$ both the shifts
by $c$ and by $-c$ of $J_4,K_4$ occur.
This uses symmetry of growth with the same
unitary parts, from duality and conjugation of
the good roots. Consequently
\[
                2\big(r(J_4)+r(K_4)\big)\le7\cdot21=147 .
\]
If both ranks were even, each would be at
least $42$ by \eqref{eq:seven-ranks}, impossible.

Choose $B$ of odd rank in this pair and put
\[
                    \eta=\omega_B\,\omega^{-4r(B)/7}.
\]
This is a Hecke character and $\eta^2=1$, by
the squared determinant calculation and the
pair logarithm. At the points of
Lemma~\ref{lem:seven-samples} with $x>0$ all
entries in $H$ are fifth roots of unity.
We may include $\eta$ and all layers of the
finite set of cuspidal representations under discussion among
the coordinates, retaining determinant and
multiset identities by passage to limits.

Include also the cuspidal representation $\eta\otimes J'_4$ and
the norm identity for the difference
$F(J_4-\eta\otimes J'_4)$ in the same finite
calculation. For $B$ the normalized upper phases and
central phases are $\sigma$ times fifth roots,
by the inclusions above. The paired layers
at exponents $\pm c$ have products whose
signs cancel. Since $|N_B|$ is odd, the product
of all the normalized phases is $\sigma$ times
a fifth root. This product equals $\eta$
by \eqref{eq:seven-scalar}. As $\eta^2=1$,
\begin{equation}\label{eq:seven-eta}
                   \eta=\sigma\qquad(x>0)
\end{equation}
on the chosen points, whether the odd rank
comes from $J_4$ or $K_4$.

By \eqref{eq:seven-upper-two}, $s_{J_4}=
s_{\eta\otimes J'_4}$ on these points, and
both vanish for $x=0$. Both basis vectors
are fixed by multiplication by $F$, since
a unitary character twist commutes with
taking the prescribed growth. Thus their
difference is a product and the exact norm
identity after \eqref{eq:seven-Dpower} applies.
We obtain
\begin{equation}\label{eq:seven-J-equal}
                        J_4=\eta\otimes J'_4 .
\end{equation}
This conclusion holds for the actual cuspidal representations,
so in particular determines their phases of
exponent $c$ at every good place.

\proofstep{The last product}
The use of the lower layer in
\eqref{eq:seven-J-equal} permits a cancellation
with integral coefficients. Form the formal difference of isobaric sums
\[
 \mathcal E=P_4*J_4
       - B_8|\det|^{-c}-B_8|\det|^c-\eta\otimes B_8 ,
\]
where differences are taken in the free
abelian group of cuspidal classes with real
shifts. By \eqref{eq:seven-upper-two},
\eqref{eq:seven-c-two} and \eqref{eq:seven-J-equal},
with $S=w^{-4}p_1(N_{J_4})$,
\begin{align*}
 p_h(J_{4,v})&=w^4\big((t^2-2)z_0+\eta t z_0+S\big),\\
 p_h(\mathcal E_v)
     &=w^8\big(V((t^2-2)z_0+\eta t z_0+S)
                              -(t+\eta)(V^2-V)\big)\\
     &=w^8 V(S-2z_0).
\end{align*}
The factor $S-2z_0$ is bounded and tends to
zero in probability by \eqref{eq:seven-ranks}.
Thus it tends to zero in square mean, including
the terms $h\ge2$ since their unweighted mass
vanishes. Also $V\sim1$ by
\eqref{eq:seven-scalar} and $d_1\sim w$.
It follows that $p_h(\mathcal E_v)\sim0$.

A nonzero formal difference of isobaric sums of this form cannot
have vanishing square mean. Indeed its
coefficients are symmetric in opposite
growth exponents, so its largest growth
$g$ after collecting coefficients is
nonnegative. Multiplication of the trace
by $q_v^{-hg}$ preserves the vanishing.
Every term below $g$ now has zero square
mean by its strictly negative growth exponent
after rescaling and absolute convergence of the diagonal
logarithm to the right of one.

The terms
at $g$ have square mean the sum of squares
of their collected coefficients by the
ordinary pair logarithm. Hence the sum
would have to be zero. But by
\eqref{eq:seven-J-equal} and \eqref{eq:seven-21}
its signed rank is $7\cdot21-3\cdot42=21$.
This contradiction excludes case~$\mathrm{II}$.
We conclude that $R$ is a single self-dual
cuspidal representation. Its sign is positive by
Proposition~\ref{prop:seven-mixed}, and
Theorem~\ref{th:seven-square} supplies the
other assertions of Theorem~\ref{th:seven-simple}.
\end{proof}

\section{Temperedness at one place and nonvanishing}\label{sec:grp26}

\sectionopening{In this section, we propagate temperedness from one
place and determine the local constituents using simultaneous
nonvanishing. Except in Theorem~\ref{th:regular-product-nonzero},
we assume marked products over the admissible fields and take
$F$ CM or totally real.}

\subsection{One tempered place}\label{sec:regular-product-one}

\sectionopening{In this subsection, we prove that temperedness at one
finite place implies temperedness at every finite place. We apply the
tensor power criterion of Theorem~\ref{th:regular-product-height}.}

First note the two-sided bound
\begin{equation}\label{eq:regular-product-center-major}
 \sum_{z\in Z_v(P)} e^{tz}\ \le\ \sum_{x\in E(P)} e^{tx}
                     \ \le\ \sum_{x\in E_v(P)}e^{tx}
           \qquad(t\in\R)
\end{equation}
for every unitary isobaric sum $P$ and every finite place $v$.
The right inequality is \eqref{eq:regular-product-major}. For the
left use \eqref{eq:regular-product-centers} repeatedly with
$f(z)=e^{tz}$. With $C_m(t)$ as in the proof of
Theorem~\ref{th:regular-product-height},
\[
 \left(\sum_{z\in Z_v(P)} e^{tz}\right)^m
    \le \sum_{z\in Z_v(P^{*m})} e^{tz}
    \le e^{|t|/2}C_m(-t).
\]
The second inequality uses the strict center bound for
the unitary parts. At a spherical place the lower bound
of that proof gives
$C_m(-t)\le(\sum_{x\in E(P)}e^{tx})^m$
by symmetry. Taking roots gives the assertion.
In particular all real centers of $P$ at any finite
place lie in $[-c(P),c(P)]$.

\begin{lemma}\label{lem:regular-product-quarter}
There is no unitary cuspidal representation $D$ for which at one finite
place $v$ all the entries of $E_v(D)$ belong to
$1/4+\tfrac12\Z$.
\end{lemma}
\begin{proof}
Suppose there were one. All real centers at $v$ would
belong to the same set, since each differs from a
support exponent, up to sign, by a half-integer.
The strict bound leaves only $1/4,-1/4$. They have
equal total ranks since the product central character
is unitary. Thus their mean square with ranks is
$1/16$. For the tensor of $D$ and $D^\vee$ the mean
square of the real centers is $1/8$ by addition of
independent centered lists.

In $W=D*D^\vee$ all the support exponents at $v$,
and hence all real centers, are in $\tfrac12\Z$.
An individual member of shift $u$ gives a support
list symmetric about $-u$, so $2u\in\tfrac12\Z$.
Since $|u|<1/2$ by \eqref{eq:regular-product-max}, the choices
are $0,\pm1/4$. If $u=0$ all its centers vanish.
If $u=1/4$ they are $0,1/2$ by the strict bound
after removing the shift, and if $u=-1/4$ they are
$0,-1/2$.

For either nonzero shift the two possibilities occur
with equal ranks by their mean $u$, giving mean square
$1/8$. For a sufficiently large finite set $J$ containing
infinity, the identity
\[
 L^J(s,W)=L^J(s,D\times D^\vee)
\]
gives a pole at one by the diagonal pole theorem recalled
before Theorem~\ref{th:strong}. Each shifted cuspidal standard
factor is holomorphic there unless it comes from the unshifted
trivial character. Indeed $|u|<1/2$ excludes the endpoint
at zero, and deleting local factors multiplies by entire
reciprocals. Thus $W$ contains the trivial character, whose
center is zero. The overall mean
square is therefore strictly less than $1/8$, contrary
to \eqref{eq:regular-product-centers} with $f(z)=z^2$.
\end{proof}

\begin{theorem}\label{th:regular-product-one}
If a nonempty unitary isobaric sum $P$ is tempered at
one finite place, it is tempered at every finite place.
All its weak products with unitary isobaric sums are unitary
and satisfy \eqref{eq:regular-product-finite}.
\end{theorem}
\begin{proof}
At the given $v$, $E_v(P)\subset\tfrac12\Z$, so by
Theorem~\ref{th:regular-product-support} the same holds for all
powers. Assuming $P^{*(m-1)}$ unitary, the shifts of
$P^{*m}$ have absolute values strictly below $1/2$
by \eqref{eq:regular-product-max}. The reflection argument in
Lemma~\ref{lem:regular-product-quarter} leaves only $0,\pm1/4$.
Either nonzero shift would make the unitary part of
that member a forbidden cuspidal representation in the lemma. Thus all
powers are unitary. Apply
Theorems~\ref{th:regular-product-height} and~\ref{th:regular-product-finite}.
\end{proof}

\subsection{Simultaneous nonvanishing of Rankin--Selberg products}
\label{sec:regular-product-mellin}

\sectionopening{In this subsection, we prove simultaneous nonvanishing
for a family of Rankin--Selberg products. The argument is independent
of the existence hypothesis in Section~\ref{sec:regular-product} and will be
used in Theorem~\ref{th:regular-product-rectangle}.}

At a complex place the gamma divisor can lose the matching
of the two infinitesimal character lists when a radial
exponent reaches $1/2$. We prove a simultaneous nonvanishing
result instead. We adapt the contour argument of
\textit{constantterm} \cite{CT}. The two signs of the Asai factor
will come from two separate contour identities, so that
we can keep the full rank allowance in the test. We use
the proof of the restricted rank-$m$ assertion, including
its analytic and trace theorems. For the following theorem
alone we drop the marked-products hypothesis.

\begin{theorem}\label{th:regular-product-nonzero}
Let $k$ be admissible, $M=2m+1$ prime, and $T$ a
type of rank $M$ with at least two split pairs, including
all pairs above an odd rational prime $p$ split completely
in $k$. Let $U_i$ be finitely many unitary cuspidal representations over
$k$ of total rank at most $m$. Fix numbers
$\beta_i\in\C$ with $\Rea\beta_i\ge1/2$.

For sufficiently large centered steps $d$, and for
all but finitely many characters $\eta$ of $p$-power
order pulled back to $k$ by the norm from Dirichlet
characters of $p$-power conductor, there is a single
$\tau\in\mathcal T(T,d)$ with
\begin{equation}\label{eq:regular-product-nonzero}
           L_{\rm fin}(\beta_i,(U_i\otimes\eta)\times\tau)
                     \ne 0 \qquad\text{for every }i .
\end{equation}
The exceptional set of characters may depend on the
steps. The characters are trivial at infinity.
\end{theorem}

\begin{proof}
As above, write $S=S(T)$ and use the subscript $T$ in
the adelic decompositions for $S$ together with infinity.

\proofstep{The test representations and the two lines of integration}
Absorb the imaginary parts into the unitary cuspidal representations by
norm twists, so $\beta_i=1/2+b_i$ with $b_i\ge0$.
Use the sum $Y$ of $U_i\nu^{b_i}$, padded by trivial
characters to total rank $m$. Since the test has larger
rank than each member, the completed pair functions
are entire by \cite[Thm.~2.1, pp.~9--11]{Cog} and translation.
Their finite parts are entire as well, by the reciprocal
gamma functions. Thus it suffices to prove nonvanishing
for their product at $1/2$.

For $a\ge1$ let $\Xi_a$ be the characters of
$(\Z/p^{a+1}\Z)^\times$ of $p$-power order. Identify
them with Hecke characters of $\Q$ trivial at infinity
and with their pullbacks to $k$ by norm. Concretely
one may use the convention in which the value at a
prime element at $v\nmid p$ is $\eta(q_v)$, with the
inverse character on the $p$-adic units and value one
on $p$ there. This is trivial on $\Q^\times$ since
$\eta(-1)=1$, and the formula at $v$ follows by the
norm.

The groups are nested by inflation and have
order $p^a$. Indeed the principal units modulo
$p^{a+1}$ form a cyclic group generated by $1+p$ of
order $p^a$, by the binomial expansion, with quotient
of order $p-1$ in the full group. The pullbacks are
distinct since the completion at any place above $p$
is $\Q_p$.

Let $\delta$ be the quadratic Hecke character of $k^+$
for $k/k^+$. Fix a unitary Hecke character $\theta$
of $k$ restricting to $\delta$. We need only the extension of
id\`ele class characters in the proof of Proposition~\ref{prop:multiple}.
Use its construction with trivial $\eta_0$ and $n=2$, taking angular index one
at each chosen complex embedding, which gives the
required sign over the reals. We use the two sums
\[
           B=Y,\quad B=Y\otimes\theta,\qquad
           j_B=1,\quad j_B=0
\]
respectively, keeping them indexed even if isomorphic.
Fix steps above the uniform threshold specified
below. Suppose infinitely many $\eta$ admit no test satisfying
\eqref{eq:regular-product-nonzero}. In what follows use these
$\eta$. For each such $\eta$ and every $\tau\in\mathcal T(T,d)$
at least one index $i=i(\eta,\tau)$ gives a zero. Thus the finite
product for $B=Y$ vanishes at $1/2$ for every $\tau$. We assume
no vanishing for $Y\otimes\theta$.

At each place off $T$ take the ordered induction
$I_v$ from the individual essentially discrete blocks
of $B\otimes\eta$. By Lemma~\ref{lem:swap}, their real centers
have absolute value less than $1/2+\max(\{0\}\cup\{b_i\})$.
The support exponents differ from these centers by at most
$(m-1)/2$. Thus
\[
                H=m+1+\max(\{0\}\cup\{b_i\})
\]
bounds both sets of exponents independently of $\eta$. At $S$ the
test is supercuspidal of rank $M>m$. Thus the omitted
finite $L$-factors on both sides are one, by the
supercuspidal rank criterion. Normalize the prescribed $b_w$ in the definition of
the type to be unitary as in Section~\ref{sec:class-padding},
using the subscript $w$ for this local class.

Write $f_w,f_{w^c}$ for the integral epsilon exponents
at a pair with the test shifts set to zero. The
omitted epsilon factors give the monomial
$q_w^{-(f_w-f_{w^c})z_w}$ times a factor independent of
$z_w$, since the local twists are opposite. They are
computed with $B\otimes\eta$ fixed.
The infinite multiplier is common by the fixed
infinite type. This verifies the Euler test of
Section~\ref{sec:class-padding} at $x=H+2$, using
\cite[Thm.~2.1, pp.~9--11]{Cog} for both shifted products
and the finite strip estimate in
Section~\ref{sec:paired-conductors}, translated
separately for each member. In particular the finite
function $E_\tau(s)$ of the test is the whole finite
product for $(B\otimes\eta)\times\tau$, and vanishes
at the center if $j_B=1$.

Choose the abscissa $\Sigma$, the decay order $K$ and
then the lower bound for the steps as in the proof of
Corollary~\ref{cor:two-split}, using this bound $H$. We impose also the lower bounds
on $\Sigma$ in the estimate for the series below. They involve
only the constants fixed before $\Sigma$ in
Proposition~\ref{prop:unitary-series}. The proof of
Proposition~\ref{prop:restricted-euler} applies with
the replacements
\begin{equation}\label{eq:regular-product-divide}
                   h_\pm(t)\longmapsto
                        h_\pm(t)/z_\pm^{\,j_B}.
\end{equation}
Indeed these divisors are bounded away from zero
on both integration lines.

The only new possible
pole in the final contour displacement is at zero
for $j_B=1$ and is canceled in
\[
              e^{z^2}y^z R(z)
                        \frac{E_\tau(1/2+z)}{z^{j_B}}
\]
for every contributing summand separately. The algebraic
cuspidal decomposition, local integrations, estimates
on the lines and decay of horizontal integrals are
unchanged. Thus \eqref{eq:contours} holds with
\eqref{eq:regular-product-divide}. This step uses no division
of an individual local $L$-factor at the center.

\proofstep{A common scalar for the needed translations}
Write $G=\GL_m$ and choose an off-$T$ pure Whittaker
vector $\xi$ for the blocks of $B$ before twisting by $\eta$, with $\xi(1)\ne0$
and the usual spherical factors almost everywhere.
We will use also its right translates by a fixed compact
set of upper unipotents off $T$. These give only finitely
many vectors by smoothness.

The set, described below,
can be fixed now as all products of the successive
last-column unipotents in dimensions $m,m-1,\ldots,2$
with coordinates in the integral finite adeles off $T$.
The corresponding vectors for the twist are
$\xi_\eta(g)=\eta^T(\det g)\xi(g)$ and the same right
translates, since these translations preserve determinant.
Fix $W_+$ and $g_0$ with $W_+(g_0)\ne0$ as in
Section~\ref{sec:unitary-tests}. Only the minus test needs
the variable determinant exponents of the functional
equation.

Here is the precise control of the scalar $p(z)$ in
Corollary~\ref{cor:unitary-contours}. Denote it now by
$p_\eta(z)$ to distinguish it from the rational prime.
Apply the construction of
Proposition~\ref{prop:paired-sections} just to the finite
set of pure vectors above. That construction works for
any finite set, as is clear from its common denominator
step. The full spectral family in
Section~\ref{sec:paired-sections} and the lifts fixed
there do not depend on $\eta$. Indeed its restrictions
are the global Whittaker character, the infinite type
and the given local supercuspidals up to unramified
twist.

The determinant powers in the local tests select
within this family. Keep the same reference and the
same auxiliary comparison lists at $S$ and the
same finite exceptional set $\mathcal D$ of places
downstairs off $T$, using the empty-family choice of
that proof if necessary. A reference member may
be used whether or not its pairing with a particular
vector is nonzero. Enlarge $\mathcal D$ for the two
sums simultaneously, including the ramification of
$\theta$ and all exceptions to the spherical calculation
for either sum. One may use the exceptional-place
construction at any additional place.

At $v^+\in\mathcal D$ the unramified twist multiplies
each coordinate of \eqref{eq:diag-X} by the same number
$\eta(q_v)$, since every $v$ over $v^+$ has the same
norm. By Lemma~\ref{lem:polynomial-model}, in particular
its assertion about a common norm twist, one may take
the same compact-model vectors before this change of
variables. Hence the factors $K_D D$ in
\eqref{eq:sections-final} can be fixed before choosing
$\eta$, as polynomials in the independent variables
with the original unitary blocks. The comparison with
the reference uses those blocks for all $\eta$.

More explicitly, set
$X_j=X_j^0\eta(q_v)q_v^{-z}$ in each block.
In removing the norm twists extract just the
$\nu_v^{\pm z}$, retaining $\eta_v$ in the plus
model and the conjugate contragredient twist in
the minus model. The Laurent identities hold before
this evaluation, even if other denominators had
zeros on the line before clearing. At one the plus
values are therefore
the required twisted vectors times the same scalar
for the entire finite collection. In particular
\[
 p_\eta(z)=\prod_{v^+\in\mathcal D}
              P_{v^+}\big(\eta(q_v)q_v^{-z}\big)
\]
for fixed nonzero one-variable Laurent polynomials
$P_{v^+}$, by the common-line condition in
Section~\ref{sec:siegel}.

All these choices have
$a_\xi=1$. The off-$T$ scalar on the plus line
outside $\mathcal D$ is the product
\begin{equation}\label{eq:regular-product-as}
       L_\eta(z)=\prod_{v^+\notin T\cup\mathcal D}
                         D_{+,\eta,v^+}(z)^{-1}
\end{equation}
from \eqref{eq:asai-good}. In this product $T$ indicates
the places downstairs below the excluded set. On a sufficiently far right half-plane this
product converges absolutely and is bounded and
bounded away from zero. Indeed at a spherical place
the root bound is $q_v^{1/2}$ since the shifts of
the unitary cuspidal representations are nonnegative. We suppress the
dependence on $B$ in $p_\eta,L_\eta$ until we
combine the two calculations.

Only finitely many characters in $\bigcup_a\Xi_a$
can have $p_\eta(0)=0$ for either sum. For each fixed $q_v$ in
this product $p\nmid q_v$. If $\eta$ has order $p^a$
it is faithful on the principal units modulo $p^{a+1}$.
In fact a character of this order at any higher level
factors through this quotient since the principal units
are cyclic. Now $q_v^{p-1}-1$ is a nonzero integer of
some fixed positive $p$-adic valuation $b$.

Taking a
$p$-th power of an element of $1+p\Z_p$ distinct from
one increases that valuation of its difference from
one by exactly one, by binomial expansion. Thus
$\eta(q_v)$ has order $p^{\max(0,a+1-b)}$. These values
eventually avoid the finitely many forbidden roots.
This holds simultaneously at the finitely many places
in $\mathcal D$.

\proofstep{The value at the last coordinate covector}
For each of the characters use the divided weights
in the proof of Corollary~\ref{cor:unitary-contours}.
In \eqref{eq:first-cell} the function of $u$ now has
the form
\begin{equation}\label{eq:regular-product-kap}
  \kappa_\eta(u)=\int_{\R}
      \frac{e^{z^2} p_\eta(z)L_\eta(z)}{z^{j_B}}\,u^z\,dt ,
               \qquad z=\Sigma+\ii t .
\end{equation}
We claim that this single function for the collection
of vectors satisfies
\begin{equation}\label{eq:regular-product-kap-bound}
      \kappa_\eta(u)\ll_\eta
                 \min(u^\Sigma,u^{-2})\qquad (u>0).
\end{equation}
We prove the claim directly to justify the use of
Mellin inversion through zero.
Use $C_{\xi_\eta}(e,h,u)$ in
Section~\ref{sec:unitary-kernels} and the preceding
definition of the series with $w(h)=W_+(\iota(h)g_0)$ and the
new $\kappa_\eta$.

We use the same notation for any of
the finitely many translated vectors. Let $h$ vary
in a fixed compact set. These sums converge absolutely
and uniformly for such $h$ and $u$ in compact intervals.
Indeed use \eqref{eq:one-cell-term} at a fixed sufficiently
divisible level with $q=1$ and $c=0$ in
\eqref{eq:minor-general}. By \eqref{eq:first-cell}
the series is part of the first sum after division by $V_l$,
and the bound is a constant times
$u^\Sigma\mathcal H(\gamma)^{-L_0}$. In particular the
series is $O(u^\Sigma)$ as $u$ decreases to zero.

For $u\ge1$ we repeat the averaging proof of
Proposition~\ref{prop:unitary-series} at the single
covector $r=e$. Take an integer $q$ prime to $S$ with
$u^2\le q\ll u^2$, for instance a power of one
fixed prime. Set $l=l_0q$, $x=u/q^E$ with $l_0$
sufficiently divisible. This time $l_0$ is independent
of $q$ since $lr/q=l_0e$ is integral. The same average
over $c\in\mathcal D_l$ with multiplier
$V_l^{-1}q^{-EA}\omega(q)\psi_T(-2e\cdot c/q)$
gives $C_{\xi_\eta}(e,h,u)$ from the terms with $ea=e/q$,
by the substitution $a'=qa$. By orthogonality, any other
surviving term of the first cell satisfies
\[
  0\ne 2(ea-e/q)\in(\different_k^{-1}\OO_S)^m .
\]
Here $|\omega(q)|\le q^{EH}$ by the
central estimate following \eqref{eq:first-cell}, so
the same choice of $B_0=H$ applies throughout.

For clarity, the resulting estimate with the $u$-powers
retained separately is
\[
 |C_{\xi_\eta}(e,h,u)|
   \ll u^\Sigma(lq)^{B_3}q^{-\sigma}
                    +u^{-\Sigma}(lq)^{B_3},
           \qquad \sigma=\Sigma-C_0.
\]
Indeed for the other admissible first covectors the product
formula and \eqref{eq:covector-arch-bound} give
$\Theta_*\gg q$ as in the proof there, since $e$ and
$Y(\iota(h)g_0)$ are bounded. Together with
\eqref{eq:minor-general} this leaves at most
$q^{E\sigma-\sigma}$ from the two inverse powers in
\eqref{eq:one-cell-term}. For the first terms outside
this cell use \eqref{eq:minor-middle} for the same
bound. The factor $x^\Sigma$ contributes
$u^\Sigma q^{-E\Sigma}$.

In the second sum
\eqref{eq:minor-open} gives at most $q^{-E\sigma}$
up to a constant, and $x^{-\Sigma}$ contributes
$u^{-\Sigma}q^{E\Sigma}$. The remaining powers of
$l,q$ are absorbed by $(lq)^{B_3}$ exactly as in that
proof, since $E(\Sigma-\sigma)=EC_0$. Summing the
common majorant $\mathcal H^{-L_0}$ proves the estimate.
As $B_3,C_0$ were fixed before $\Sigma$, take
$\Sigma>4B_3+2C_0+2$. The series is then $O(u^{-2})$
at infinity, uniformly for the indicated $h$ and
the finite collection of vectors.

We extract $\kappa_\eta$ before integrating in $u$.
Take representatives $d_j$ for the compact additive
quotients $k^{j-1}\backslash\A_k^{j-1}$, for
$j=m,m-1,\ldots,2$, with probability Haar measure.
For measurable representatives take integral finite
entries and a half-open lattice parallelepiped for
$\OO_k$ at infinity. Indeed one first clears the
finite residues by Chinese remaindering, after
which the translations are exactly by $\OO_k$. Thus
all representatives lie in a fixed compact set. Put $n_j(d_j)$ equal to the
upper unipotent in the first $j$ coordinates with
last column $(d_j,1)$, and put
$n=n_m(d_m)\cdots n_2(d_2)$.

Use
$h=n_T$ and vector $R(n^T)\xi_\eta$. The latter
belongs to the chosen finite collection. Average
against
\[
                \prod_{j=2}^m\psi(-e_{j-1}d_j)
\]
with the global character, $e_{j-1}$ the last coordinate
covector in rank $j-1$. The bounds just obtained apply to
this average. The absolute majorant for fixed $u$ is
uniform, justifying the integrations term by term.

The first average is over $d_m$. Represent the classes
of the covector $e$ by $\diag(\delta',1)$, as in
Proposition~\ref{prop:semiloc}. Moving $n_m(d_m)$ to
the left produces the global character
$\psi(e_{m-1}\delta' d_m)$, since the determinant
weight does not depend on $d_m$ and the $T$ and
off-$T$ Whittaker characters multiply. Orthogonality
keeps exactly $e_{m-1}\delta'=e_{m-1}$. In those
classes replace $\delta'$ by a representative with
the final coordinate vector and covector fixed. This is legitimate
by left rational unipotent invariance, including the
factor $d^T(\delta')$.

Continue in the successive
upper left blocks. The integration is iterated in
this order. At each step the surviving terms have
rational frequencies and hence are periodic in
the variable being integrated. At the end only the identity remains.
Thus the average is
$w(1)\xi_\eta(1)\kappa_\eta(u)$, also directly for
$m=1$. Since both constant factors are nonzero, this
proves \eqref{eq:regular-product-kap-bound}.

\proofstep{Mellin inversion}
By \eqref{eq:regular-product-kap-bound} the function
\[
             F_\eta(z)=\int_0^\infty
                    \kappa_\eta(u)u^{-z}\,\frac{du}{u}
\]
is holomorphic for $-2<\Rea z<\Sigma$. On
$\Sigma-1<\Rea z<\Sigma$, with $\Sigma$ chosen far
enough right for absolute convergence there, we have
\begin{equation}\label{eq:regular-product-mell}
           F_\eta(z)=
              2\pi\,\frac{e^{z^2}p_\eta(z)L_\eta(z)}{z^{j_B}}.
\end{equation}
Indeed shift the line in \eqref{eq:regular-product-kap} to
$\Rea z$ by absolute bounds on the product and
Gaussian decay. With $u=e^y$, the resulting identity
is ordinary Fourier inversion. More explicitly,
insert $e^{-\epsilon y^2}$ into the Mellin integral.
After exchange with the absolutely integrable shifted
weight, the kernel is
$\sqrt{\pi/\epsilon}\exp(-(t-\Im z)^2/(4\epsilon))$.
Its integral is $2\pi$ and its mass outside any
neighborhood of $\Im z$ tends to zero. Dominated
convergence on the Mellin side and continuity and
boundedness of the weight give \eqref{eq:regular-product-mell}.

\proofstep{Pairing the two signs}
Write superscripts $(0),(1)$ for $B=Y,Y\otimes\theta$,
respectively, and write $J$ for the places of $k$
over $T$ and $\mathcal D$, including infinity.
With $V=Y\otimes\eta$ we claim on that same strip
\begin{equation}\label{eq:regular-product-as-pair}
        L_\eta^{(0)}(z)L_\eta^{(1)}(z)
                   =L^J(1+2z,V\times V^c).
\end{equation}
At a split place the twist has product one on the
two prime elements, since the restriction to the
diagonal is trivial there. In \eqref{eq:asai-good}
this gives two identical factors, one for each place
of $k$ over that place.

At an inert place the prime
element downstairs is still a prime element upstairs.
The twist takes the value $-1$ there, the value
of the unramified quadratic character. Thus with
$Y_i=\alpha_{v,i}(V)q_v^{-1/2-z}$ the two denominators
have product
\[
       \prod_i(1-Y_i^2)
                  \prod_{i<j}(1-Y_iY_j)^2
                      =\prod_{i,j}(1-Y_iY_j).
\]
This is the pair denominator since conjugation preserves
the unramified list there. These are all the places
in the products, proving \eqref{eq:regular-product-as-pair}.

Choose one of the infinitely many assumed exceptions
with $p_\eta^{(0)}(0)p_\eta^{(1)}(0)\ne0$.
Multiply \eqref{eq:regular-product-mell} for the two sums.
Meromorphic continuation of the individual Rankin--Selberg
pairs \cite[Thm.~2.1]{Cog}, with \cite[Thm.~5.22]{Poonen}
for pairs of characters, gives throughout
$-2<\Rea z<\Sigma$,
\[
 z F_\eta^{(0)}(z)F_\eta^{(1)}(z)
     =(2\pi)^2 e^{2z^2} p_\eta^{(0)}(z)p_\eta^{(1)}(z)
                         L^J(1+2z,V\times V^c).
\]
The left side vanishes at zero. The pair product
on the right has no zero there. Indeed its individual
unitary pairs are evaluated at $1+b_i+b_j\ge1$,
with zero shifts for the padding. Apply the boundary
theorem in Section~\ref{sec:strong} and absolute
convergence farther right. The removed local factors
have neither zeros nor poles there by the strict
bounds on the unitary centers. A possible pole of
a pair only strengthens the contradiction.
\end{proof}

\subsection{Counting poles at one infinite place}
\label{sec:regular-product-arch}

\sectionopening{In this subsection, we compare the orders of poles at
a prescribed infinite place by applying Theorem~\ref{th:regular-product-nonzero}.
The resulting inequalities control the two infinitesimal
characters.}

We resume the marked-products hypothesis. Let $v$ be
an infinite place of a CM or totally real field $F$.
For a parameter at $v$, restrict to $\C^\times$ if
$v$ is real. Choose an embedding at a complex place.
Write the resulting normalized list as $(h,u)$ for
$\chi_{h,u}$ as in Section~\ref{sec:arch}. Its two
coordinates for the infinitesimal character will be
\[
               a=u+h/2,\qquad b=u-h/2 .
\]
They belong to the same coset of $\Z$ in $\C$.

We
order such a coset by integer differences. Denote by
$\mathcal C_v(X)$ the list of pairs $(a,b)$ for $X$
at $v$, and by $Z_v(X)$ the list of real numbers
$\Rea u$ with these multiplicities. In particular
a plane at a real place counts twice.

\begin{theorem}\label{th:regular-product-rectangle}
Assume marked products over the admissible fields.
Let $X,Y$ be isobaric sums with arbitrary shifts over
a CM or totally real field and write $A=X*Y$. At
an infinite place compare the following multisets,
where the sum on the right uses all pairs with
multiplicity:
\[
           P=\mathcal C_v(A),\qquad
           Q=\mathcal C_v(X)+\mathcal C_v(Y).
\]
For $r,t$ in any one coset $\lambda+\Z$, let $N_P(r,t)$
count the pairs in that coset with $a\le r$, $b\le t$.
Then the two coordinate multisets agree separately
and
\begin{equation}\label{eq:regular-product-rectangle}
               N_P(r,t)\ \ge\ N_Q(r,t) .
\end{equation}
For unitary isobaric sums $X,Y$ equality holds unless
$-1<\Rea((r+t)/2)<0$. In particular, for every convex
real function $f$,
\begin{equation}\label{eq:regular-product-arch-convex}
      \sum_{x\in Z_v(X)}\sum_{y\in Z_v(Y)} f(x+y)
                 \le \sum_{z\in Z_v(A)} f(z) .
\end{equation}
\end{theorem}

\begin{proof}
It suffices to prove this for nonempty unitary isobaric sums. For arbitrary isobaric sums group the calculation by
pairs of unitary parts and translate both coordinates
by the sum of the two real shifts, then add. For
unitary factors the radial real parts of both $P,Q$
lie strictly between $-1$ and $1$, by
Lemma~\ref{lem:swap} and Lemma~\ref{lem:regular-product-shifts}
with $\gamma=1/2$. Indeed each unitary part has radial real
parts strictly between $-1/2$ and $1/2$, and every shift
of $A$ has absolute value at most $1/2$.

As in Theorem~\ref{th:regular-product-support} take two quadratic
steps to an admissible $k$, putting in $\mathcal P$
all rational primes under nonspherical places of
either factor. After lifting all three sums, $A$ is
still the weak tensor, the factors are still unitary isobaric sums, and all their nonspherical finite places are
split over $k^+$. The complex lists at a chosen
prolongation of $v$ are exactly $P,Q$. For clarity,
at a split infinite place each local extension
is trivial.

The split rule is the identical
representation at every copy
\cite[Ch.~1, \S\S5,7, pp.~48--50,71, Ch.~3,
Def.~1.2, p.~199 and Thm.~5.1, pp.~212--213]{AC}.
For a real place becoming complex use
\cite[Ch.~1, \S7, p.~71, Ch.~3, Thms.~4.2,5.1,
pp.~202,212--213]{AC}. The lift of a generalized
principal series replaces a real character by its
composition with $N_{\C/\R}$ and a plane by its
two conjugate characters. The formulas apply to
the full inductions. Here each unitary cuspidal
component is generic, hence is that full induction,
and after restriction the strict real bound still
gives the full irreducible product.

Indeed the restriction lists remain
Hermitian, and so group into unitary lines and
complementary pairs with real parameters less than
$1/2$. Apply the unitary product theorem in the proof
of Lemma~\ref{lem:swap} and strong lifting.
For a shifted member restore its shift afterwards.
We retain $X,Y,A$ for the lifted sums and $v$ for
the chosen complex place.

Fix $r,t$ as in the statement. Put
\[
               s_0=-(r+t)/2,\qquad L=t-r\in\Z .
\]
At a complex place a twist by $\chi_{L,0}$ makes a
line $(h,u)$ contribute a simple pole at $s_0$ to
its infinite $L$-factor $\Gamma_\C(s+u+|h+L|/2)$
exactly when
\[
          s_0+u+|h+L|/2 \in -\Z_{\ge0}.
\]
This says precisely $a\in r-\Z_{\ge0}$ and
$b\in t-\Z_{\ge0}$, since the two arguments before
taking the larger differ by the integer $h+L$.
We next isolate this pole count simultaneously in
two products of pairs.

Take a unitary Hecke character $\chi$ of $k$ whose
angular integer at $v$ is $L$ and whose other angular
integers are sufficiently large to give no pole at
$s_0$ for either list at any other complex place,
with zero radial exponent everywhere at infinity.
The extension was proved in
Section~\ref{sec:paired-conductors}. Choose a prime
$M=2m+1$ with $m\ge r(A)$ and a type $T$ of that
rank. Include all nonspherical finite places of
$X,Y$ in $S(T)$, all places over a completely split
odd rational prime $p$ away from them, and a further
fresh split pair.

This is possible by
\cite[Thm.~8.31]{Milne} applied to the Galois
closure and the cyclic types of
Section~\ref{sec:wild-auxiliary-tensor}. Choose
centered steps arbitrarily large. In the product with
$\tau\in\mathcal T(T,d)$ the angular indices added
are $2d_\phi(m-i)$, each once, with radial exponents
zero. Choose the steps so large that at $s_0$ all
nonzero indices added this way give regular factors
everywhere for both lists after twisting by $\chi$.
There are just finitely many lines to consider.
Consequently the two total pole counts are exactly
$N_P(r,t)$ and $N_Q(r,t)$.

Write $A$ as the isobaric sum of the $D_i\nu^{a_i}$ with $D_i$
unitary and $a_i$ real. Put $s_i=s_0+a_i$ and
\[
 t_i=\begin{cases}
        s_i,&\Rea s_i\ge 1/2,\\
        1-\overline{s_i},&\Rea s_i<1/2 .
      \end{cases}
\]
The total rank of the $D_i\otimes\chi$, counting repetitions,
is $r(A)\le m$. Increase the steps to meet the common threshold
of Theorem~\ref{th:regular-product-nonzero} for this list and
$\beta_i=t_i$. With these steps fixed, choose $\eta$ outside
the finite exceptional set and take the single $\tau$ supplied
for all $i$. The completed unitary pair functions for
$(D_i\otimes\chi\eta)\times\tau$ are nonzero at
$t_i$ since all the infinite gamma factors are
regular and nonzero there by the strict bound on
$D_i$ and the zero radial exponents of $\tau$.
The functions are entire by rank.

They are nonzero
at $s_i$ as well. Indeed the functional equation
reflects to $1-s_i$ with both factors dualized, and
complex conjugation takes this value to the value
with the original factors at $1-\overline{s_i}$
by unitarity. For the last step one may first
compare the factors far to the right and then
continue. In particular
\begin{equation}\label{eq:regular-product-ord-P}
    \operatorname{ord}_{s=s_0}
          L_{\rm fin}(s,(A\otimes\chi\eta)\times\tau)
                       = N_P(r,t)
\end{equation}
with a zero counted positively.

Let $C=Y*\tau$. As in the proof of
\eqref{eq:regular-product-helper}, $C$ is a unitary isobaric sum
with the exact tensor parameters at all places.
This uses Proposition~\ref{prop:first-temp}, the
support identity, strict centers and the angular
calculation, independently of the present assertion.
Every member of $C$ has rank at least $M$ by the
supercuspidal support at the fresh split pair where
$Y$ is spherical. Hence the completed product for
$(X\otimes\chi\eta)\times C$ is entire, and nonzero
for $\Rea s\le0$ and $\Rea s\ge1$ by
Theorem~\ref{th:complete}. Its infinite factors have
pole count $N_Q(r,t)$ at $s_0$.

The two finite products agree. Off $S(T)$ this
follows at every place from the spherical assertion
of Theorem~\ref{th:regular-product-finite} on $X,Y,A$,
followed by tensoring their identical parameters
with the local character and test parameter. This
allows additional ramification of $\chi$. At $w\in S(T)$
both factors are one. Indeed let $U$ be the underlying Weil
module of either $\mathcal D_w(A)$ or
$\mathcal D_w(X)\otimes\mathcal D_w(Y)$ with the indicated
character twist, and $V$ the irreducible test parameter.
Then $\dim U=r(A)<M=\dim V$. If
\[
 (U\otimes V)^{I_w}=\operatorname{Hom}_{I_w}(V^\vee,U)\ne0,
\]
a Frobenius eigenline in this space gives a nonzero Weil map
from an unramified twist of $V^\vee$ to $U$. This is
impossible by irreducibility and dimension. The argument
does not require equality of the two monodromy operators.
Thus the order in
\eqref{eq:regular-product-ord-P} is at least $N_Q(r,t)$ and
equals it for $\Rea s_0\notin(0,1)$. This proves
\eqref{eq:regular-product-rectangle} including the equality
range.

Let $d(r,t)=N_P(r,t)-N_Q(r,t)$. In any given coset
the difference vanishes for all sufficiently large
$r$ with $t$ fixed, and likewise with the roles
reversed. This gives both marginal identities.
Only finitely many $d(r,t)$ are nonzero since both
lists are finite and the marginal differences vanish.
In the free abelian group on pairs, double differencing
gives
\begin{equation}\label{eq:regular-product-diamond}
 P-Q=\sum_{r,t}d(r,t)
 \big([(r,t)]+[(r+1,t+1)]-[(r+1,t)]-[(r,t+1)]\big).
\end{equation}
Each term contributes
$f(x)+f(x+1)-2f(x+1/2)\ge0$ per copy to the
difference of the sums of $f$, where
$x=\Rea((r+t)/2)$. This proves
\eqref{eq:regular-product-arch-convex}.
\end{proof}

\subsection{The prescribed constituent at complex places}
\label{sec:regular-product-complex}

\sectionopening{In this subsection, we use the inequalities of
Theorem~\ref{th:regular-product-rectangle} and a rank-two differential operator
to obtain the prescribed constituent at complex places.}

We pass from inequalities to local subquotients without
a formula for composition multiplicities.

\begin{lemma}\label{lem:regular-product-uncross}
Let $P,Q$ be finite lists in cosets as above with equal
coordinate multisets separately, satisfying
\eqref{eq:regular-product-rectangle}. Then $P$ can be changed into
$Q$ by finitely many exchanges
\begin{equation}\label{eq:regular-product-uncross}
       (a,b),(a',b')\ \longmapsto\ (a',b),(a,b'),
       \qquad a<a',\quad b<b'
\end{equation}
inside single cosets.
\end{lemma}
\begin{proof}
Work in one coset and list the entries in increasing
order of the first coordinate, breaking ties by the
second, on each side.

At every prefix and every
threshold in the second coordinate the number at
or below the threshold for $P$ is at least that for
$Q$. This holds at the ends of groups with a common
first coordinate by hypothesis. Within a group, after
$l$ entries, the count is the minimum of the count
at the preceding end plus $l$ and the count at the
new end. Thus it holds throughout.

Keep the first coordinates in this order and
consider the two words of second coordinates. At a
first disagreement $i$ the current letter $a_0$
must be smaller than the target letter $b_0$ by the
prefix inequalities. Take the first $j>i$ with
current letter $c_0$ satisfying $a_0<c_0\le b_0$.
There is one because the remaining words have the
same multiplicities. Exchange the two current letters.
The only counts that decrease are at prefixes ending
in $[i,j)$ and thresholds $d$ in $[a_0,c_0)$, and
they decrease by one.

In such a prefix from $i$
onwards there are no current letters in $(d,b_0]$,
whereas the target includes $b_0$. Thus the current count
minus the target count at $d$ exceeds the corresponding
difference at $b_0$ by at least one. The latter difference
is nonnegative. Hence all inequalities persist. The current
word increases lexicographically and there are finitely
many words. This gives the target after finitely many
steps. An exchange between equal first coordinates
has no effect on the multiset. Every other exchange
is of the displayed form.
\end{proof}

\begin{lemma}\label{lem:regular-product-derivative}
In \eqref{eq:regular-product-uncross} suppose
$-1<\Rea((a+b)/2),\Rea((a'+b')/2)<1$, both entries
being in the same coset. In the normalized principal
series of $\GL_2(\C)$ induced from the two lines on
the left, the induction of the two lines on the right
occurs as an irreducible subquotient.
\end{lemma}
\begin{proof}
Put $r=a'-a$, $t=b'-b$. These are positive integers
and $r+t<4$. Thus the crossed lines have difference
of real exponents $|r-t|/2<1$ in absolute value,
so their induction is irreducible by
Lemma~\ref{lem:swap}.

We give the intertwining operator. Use left covariance
under the upper Borel and right translation. A line
with coordinates $(a,b)$ has value $z^a\bar z^b$,
using the single-valued interpretation
$\chi_{a-b,(a+b)/2}(z)$. Put
\[
 n^-(z)=\begin{pmatrix}1&0\\z&1\end{pmatrix},
 \quad n^+(z)=\begin{pmatrix}1&z\\0&1\end{pmatrix},
 \qquad
 (\mathcal T f)(g)=
       \left.\partial_z^r f(n^-(z)g)\right|_{z=0},
\]
where $\partial_z$ is the Wirtinger derivative. For
$\diag(x,y)$ on the left the derivative introduces
$(x/y)^r$, since the argument in the lower unipotent
becomes $zx/y$. This changes exactly the two
holomorphic coordinates to $a',a$.

To verify upper
unipotent invariance, use for $z$ near zero
\[
 n^-(z)n^+(w)
    =n^+\big(w/(1+zw)\big)
       \diag\big((1+zw)^{-1},1+zw\big)
       n^-\big(z/(1+zw)\big).
\]
The covariance factor, including the square root
of the modulus, is
$(1+zw)^{r-1}\overline{(1+zw)}^{\,t-1}$.
In the purely holomorphic part of the Taylor
polynomial through degree $r$, a term of degree
$j<r$ contributes a multiple of
$z^j(1+zw)^{r-1-j}$ and so contributes nothing in
degree $r$. The term of degree $r$ retains its
coefficient. Every term involving $\bar z$ vanishes
under the indicated evaluation. This proves the
remaining covariance. Right translations commute
with the differential operator.

It is nonzero already on compact-finite vectors.
On $\mathrm U(2)$ take
\[
             f(k)=\det(k)^{a-b}k_{21}^{\,r}
                                  \overline{k_{22}}^{\,t}.
\]
The two left diagonal weights are $a-b$ and
$a-b+r-t=a'-b'$, as required. In the upper triangular
times unitary decomposition of $n^-(z)$ the unitary
factor $k$ satisfies $\det k=1$ and
$e_2^{\rm t}k=(z,1)/(1+|z|^2)^{1/2}$, taking the triangular
diagonal positive. The extended section has value
$z^r$ times a smooth function of $|z|^2$ equal to one
at zero. Thus $(\mathcal T f)(1)=r!$. The image in
the irreducible target is the whole target.
\end{proof}

\begin{theorem}\label{th:regular-product-complex}
Assume marked products over the admissible fields. For
two isobaric sums $X,Y$ with arbitrary real shifts
over a CM field, there is an irreducible automorphic
subquotient whose parameters at \emph{every} place
are the tensor products of the prescribed parameters.
It is unique up to isomorphism. Its isobaric data at
almost all places are those of $A=X*Y$.

At a given complex place, the ordered quotient of
$A$ itself has the prescribed parameter whenever
the radial real parts of the ordered quotient
lie in an interval of length strictly less than one.
Another sufficient condition is that the prescribed
parameter contain no two characters with equal
imaginary radial parts and with
\[
  (|h-h'|,|\Rea(u-u')|)\ \in\ \{(2,0),(3,1/2)\}.
\]
\end{theorem}
\begin{proof}
Take unitary isobaric sums first. Apply
Theorem~\ref{th:regular-product-rectangle} and
Lemma~\ref{lem:regular-product-uncross} at the chosen complex
place. Initially all radial real parts lie in
$(-1,1)$.

At each exchange the two new real parts
lie strictly between the old ones. Thus
Lemma~\ref{lem:regular-product-derivative} applies at every
step. In the product of all the lines the full
induction after the exchange is a subquotient of
the one before it, in the order grouping the
chosen two terms. For other orders we require
only the composition multiplicities. These are
unchanged, by the commutative product on classes
used in Lemma~\ref{lem:swap}.

Exactness of induction
also follows in the compact picture, by exactness on
each compact type. Thus the class of the initial
induction contains that of the final induction
coefficient by coefficient. The former is induction
from the local members of $A$, expanded by genericity.
The latter contains the Langlands quotient for the
prescribed tensor.

If the initial radial real parts lie in an interval
of length strictly less than one, no first exchange is
possible, since it needs a difference at least one.
If an exchange did occur, the last one would give
in the prescribed list two characters with the same
imaginary radial part, and differences $r+t$ in
angular integer and $|r-t|/2$ in real part in
absolute value, with $r,t>0$ integral and $r+t<4$.
This proves both exactness criteria.

For arbitrary shifts, do the comparison on each
pair of unitary parts and restore the sum of their
shifts. Multiply the class inequalities. This is
permitted since multiplying two positive classes
has nonnegative composition multiplicities. The
result again dominates the induction from all lines
of the prescribed tensor, hence contains its ordered
quotient. Both exactness criteria pass to these
separate comparisons since the relevant differences
are unchanged by the common translation of each
pair and each translated list occurs as a sublist
of the corresponding full list.

At finite places use Theorem~\ref{th:regular-product-finite}.
There is a single global induction from the members
of $A$. At each place we have exhibited the required
constituent, and at almost every place it is the
spherical constituent. As in that theorem use
\cite[Lemma~1 and Prop.~2]{LangAut} and
Proposition~\ref{prop:flath} for simultaneous
automorphic occurrence and uniqueness with these
local components. Empty sums give the rank-zero case.
\end{proof}

\subsection{All places and the strict range}
\label{sec:regular-product-all}

\sectionopening{In this subsection, we bound the real exponents at
infinity and distinguish the signs at real places. We combine the
result with Theorem~\ref{th:regular-product-one} to obtain the criterion at a
single place.}

The pole inequalities also give exact statements
for the ordered quotient, including the signs at a
real place in the strict range.

\begin{theorem}\label{th:regular-product-all}
Assume marked products over the admissible fields.
Let $X$ be a nonempty unitary isobaric sum over
a CM or totally real field.
\begin{enumerate}
\item For every place $v$, all the real centers in
$Z_v(X)$ lie in $[-c(X),c(X)]$.
\item Temperedness of $X$ at any one place is
equivalent to $c(X)=0$ and to temperedness at all
places.
\item For another nonempty unitary isobaric sum $Y$, the
parameter of the ordered quotient of $A=X*Y$ is
the tensor of the two given parameters at every
place if either $A$ is a unitary isobaric sum or
$c(X)+c(Y)<1/2$. In particular this holds for every
$Y$ if $X$ has one tempered component, and then
$A$ is a unitary isobaric sum.
\end{enumerate}
\end{theorem}

\begin{proof}
For part 1 the finite places were treated in
\eqref{eq:regular-product-center-major}. At infinity apply
\eqref{eq:regular-product-arch-convex} to $X^{*j}$ and $X$
successively, starting with $j=1$, with the function
$f(z)=e^{tz}$, $t\in\R$. The same proof gives
\[
              \sum_{z\in Z_v(X)} e^{tz}
                        \le\sum_{x\in E(X)} e^{tx}.
\]
Indeed the $m$-th power of the left side is bounded
by the sum over $Z_v(X^{*m})$, hence by
$e^{|t|/2} C_m(-t)$ by the strict bounds for the
unitary parts at infinity.

The estimate for $C_m$
still comes from a spherical finite place. Take
$m$-th roots and then let $t$ tend to either infinity.
This proves part 1 and the implication from
$c(X)=0$ to temperedness everywhere. Here at
infinity temperedness means that the real parts
of the radial exponents vanish, by the tempered
parametrization in Section~\ref{sec:arch}.

For the converse in part 2 it remains by
Theorems~\ref{th:regular-product-one} and~\ref{th:regular-product-height}
to treat a tempered infinite component. At such
a place all first coordinates $a$ have real part
in $\tfrac12\Z$. By the first marginal in
Theorem~\ref{th:regular-product-rectangle} this persists in
every power, so the same holds for all radial real
parts, since $a-u=h/2$.

We give details of the exclusion of quarter shifts
here. There cannot be a unitary cuspidal representation $D$ with all
radial real parts at this place in
$1/4+\tfrac12\Z$. They would have to be $1/4,-1/4$
with equal total multiplicities. In $D*D^\vee$
all radial real parts would lie in $\tfrac12\Z$
by the first marginal. Each member of shift $b$
has its list of real parts symmetric about $b$,
so $2b\in\tfrac12\Z$ and
\eqref{eq:regular-product-max} leaves $b=0,\pm1/4$.
For $b=0$ all its real parts vanish.

For
$b=\pm1/4$ they are $0,2b$ with equal multiplicities
by strict unitarity bounds and symmetry. Thus the
mean square within each member is at most $1/8$,
and for the trivial member it is zero. The latter
occurs by the diagonal pole argument used in
Lemma~\ref{lem:regular-product-quarter}. This contradicts
\eqref{eq:regular-product-arch-convex} with $f(z)=z^2$, since
the mean square in the formal product is $1/8$.

Induct on the powers of $X$. If the preceding power
is unitary, every member of the next one has shift
of absolute value less than $1/2$. Its radial real
parts are half-integral and symmetric about that
shift. A nonzero shift would therefore be $\pm1/4$,
giving the excluded unitary cuspidal representation on removing the
shift. All powers are unitary, which proves part 2
by Theorem~\ref{th:regular-product-height}.

For part 3 suppose first $c(X)+c(Y)<1/2$. For any
member $D\nu^b$ of $A$ with $D$ unitary, at a
common spherical place its exponents occur among
the sums of those of the factors. Hence
\[
             |b|+c(D)\le c(X)+c(Y)
\]
by symmetry. Part 1 bounds all real centers of
$A$ in absolute value strictly below $1/2$ at
every place. If instead we assume $A$ unitary,
we have the same strict bound directly. At each
finite place the induction of the local members
of $A$ is therefore irreducible.

Indeed after
expanding the generic members no two segments can
be linked, since linked segments have real centers
at distance at least one. By Theorem~\ref{th:regular-product-finite}(2)
the prescribed constituent occurs in this irreducible induction,
so it equals its Langlands quotient. At all infinite
places the initial sum in
Theorem~\ref{th:regular-product-rectangle} is in the same
strict range. Consequently no exchange of
Lemma~\ref{lem:regular-product-uncross} is possible. Indeed an exchange
requires two positive integral differences, so the radial real
parts differ by at least one, impossible in the open interval. This
gives the identity at each complex place and after
restriction at each real one.

At real places it remains to distinguish the two
signs of each line. The planes and the total number
of lines of each exponent already agree by
Section~\ref{sec:arch}. Twist by a unitary Hecke
character whose infinity type is sign at just one
chosen real place and trivial elsewhere. It exists by the proof of Lemma~\ref{lem:char} with
$S=\emptyset$, $m=2$: a deep congruence subgroup of global
units consists of squares, so triviality on the
corresponding finite units and on principal id\`eles is
compatible with the sign prescription, and one extends
across the finite ideal and unit quotient.

Compare the standard functional equation for the
twisted $A$ with the pair functional equation for
$X,Y$ with the twist on $X$. These hold by translating
the individual unitary equations, and can also be used
without the twist. The finite factors, dual factors
and local constants agree, including with the twist,
by the parameter identity already proved. Thus the
two products of infinite gamma ratios agree for
each choice. On $\Rea s<1/2$ all numerator factors
are regular and nonzero, by the strict bounds for
the parameters just identified after restriction.
The denominator poles from a real line
$\lambda_{e,u}$ are $-u-e-2j$, $j\ge0$.

Let $D$ be the formal sum of $[u]$ for the even
lines in the actual parameter minus that for the
even lines in the prescribed parameter at the
chosen place. For odd lines the difference is
$-D$. Negate the zero divisors of the ratios in the
sense of sending their points $s$ to $-s$, and
subtract the two comparisons with and without the
sign twist.

The other places and all planes drop
out. Writing $T_b[u]=[u+b]$ gives
\[
               2\sum_{j\ge0}T_{2j}(1-T_1)D=0.
\]
The sum is locally finite. Applying $1-T_2$ gives
$(1-T_1)D=0$, hence $D=0$ by finite support.
This proves the identity at every real place.
If $X$ is tempered at any one place use part 2
and \eqref{eq:regular-product-max}. This completes the proof.
\end{proof}

\begin{corollary}\label{cor:regular-product-low}
Under the same marked-products hypothesis, unitary
cuspidal representations over CM and totally real fields in ranks at most
six, and those of rank seven satisfying the character
condition of Theorem~\ref{th:regular-product-seven}, are
tempered at every place. Each has the exact ordered
tensor parameters everywhere in products with any
isobaric sum, allowing arbitrary real twists of its summands.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:regular-product-square} in ranks at most
five and Theorems~\ref{th:regular-product-six}
and~\ref{th:regular-product-seven} in ranks six and seven.
Pass from finite places to all places by
Theorem~\ref{th:regular-product-all}.
For an isobaric sum with real twists do this
separately for each unitary part, restore the real
shift and use direct sum on parameters.
\end{proof}

The sign argument uses the strict bound on the
\emph{product}. For arbitrary shifts we have proved
the global occurrence with prescribed parameters
at every place over a CM field. Over a totally real
field the general occurrence statement of
Theorem~\ref{th:regular-product-finite} prescribes the ordered
quotients at infinity. Restriction to $\C^\times$
alone does not distinguish the signs at a real place.

\paperpart{The comparison theorem and its hypotheses}\label{part:comparison}

\section{The local and global comparison}\label{sec:range}

\sectionopening{In this section, we combine the local characterization
of Theorem~\ref{th:llc} with the global factorization of
Proposition~\ref{prop:flath} and the pole calculation of
Theorem~\ref{th:complete}.}

\subsection{Compatibility of the normalizations}\label{sec:comparison-normalization}

\sectionopening{In this subsection, we show that the local and global
parameters in Parts~\ref{part:local} and~\ref{part:autom} are
independent of the auxiliary choices in the local functional equations.}

\begin{theorem}[Local and global comparison]\label{th:comparison}
Use any reciprocity, local constants and correspondence satisfying
the rules of Lemma~\ref{lem:art}, Proposition~\ref{prop:const}
and Theorem~\ref{th:llc}. Such choices exist. For every number
field, every presentation of it in an algebraic closure of $\Q$,
and all ranks, the following assertions hold.
\begin{enumerate}
\item Each irreducible automorphic subquotient determines exactly
one class of full local parameter families. Two subquotients have
the same class if and only if they are isomorphic. For a fixed
subquotient a family of irreducible local representations occurs exactly when its
parameters give this family.

Every choice of almost everywhere
spherical reference vectors for this list gives a restricted
tensor realization.
\item In positive rank the continuous cuspidal copies and actual
cuspidal finite-vector subspaces are in bijection, compatible
with transport of the field, all central exponents, local
occurrences and spherical eigenvalues.
\item Each finite multiset of cuspidal classes gives a unique
family up to isomorphism and is recovered from it. For every
subset of $\R$, being a formal sum with exponents in the subset
is equivalent to admitting the ordered automorphic quotient
with these data.

Even agreement of two such families at almost
all finite places forces agreement everywhere.
\item Local inverse factors coincide in the parameter and block
descriptions at every place, as do local constants at the
standard character. For unitary isobaric sums the global constants and
conductor coincide for the two descriptions. For every auxiliary
choice and dual representative the completed conditions of
Theorem~\ref{th:complete} hold exactly for the indicated pole
multiset.

Tensor products, restriction, induction and finite-image
comparison for \emph{given} objects can all be checked by the
corresponding local multiset rules.
\end{enumerate}
\end{theorem}
\begin{proof}
Existence follows from Lemma~\ref{lem:art},
Proposition~\ref{prop:const} and Theorem~\ref{th:llc}. For the
supercuspidal correspondence one may use Henniart~\cite[\S\S1.1--1.3]{Hen}.
Alternatively one may use Theorem~\ref{th:point-correspondence},
\ref{th:sim} or~\ref{th:tower}, or Corollary~\ref{cor:wt-llc}
under its stated hypotheses.

\proofstep{The additive character}
Let $K$ be a finite completion, and let $\sigma,\tau$ be generic
representations of ranks $n,m$. Put $D=\rec_K(\sigma)\otimes\rec_K(\tau)$.
For $t\in K^\times$ write $\psi_t(x)=\psi(tx)$. By
Lemma~\ref{lem:scalejp}, Proposition~\ref{prop:epsilon-scale} and
the determinant identity of Theorem~\ref{th:llc},
\[
\begin{aligned}
\frac{\gamma(s,\sigma\times\tau,\psi_t)}{\gamma(s,\sigma\times\tau,\psi)}
 &=\omega_\sigma(t)^m\omega_\tau(t)^n |t|^{mn(s-1/2)}\\
 &=\det D(\Art_K(t))|t|^{mn(s-1/2)}
  =\frac{\eps(s,D,\psi_t)}{\eps(s,D,\psi)} .
\end{aligned}
\]
Here $\det D$ is the determinant of the underlying Weil representation.
The $L$-factors are unchanged. Thus the same map satisfies the test
equations for every $\psi_t$, and uniqueness in Theorem~\ref{th:llc}
gives independence of the nontrivial additive character. In rank zero
the parameter is zero and each factor is one.

\proofstep{Local families and cuspidal realizations}
By Proposition~\ref{prop:flath} and Section~\ref{sec:arch},
\[ \pi\simeq\pi'\quad\Longleftrightarrow\quad
    \pi_v\simeq\pi'_v\ \text{for every }v\quad\Longleftrightarrow\quad
    D_v(\pi)\simeq D_v(\pi')\ \text{for every }v .\]
At every finite place the spherical line is unique when it exists.
The restricted tensor construction in Section~\ref{sec:forms}
therefore applies to every choice of reference vectors in (1).
The primitive calculation at finite places and the diagonalization
and trace calculation at infinity recover the local families.
The passage to cuspidal subspaces and transport under a field
isomorphism in Section~\ref{sec:forms} prove (2).

\proofstep{Isobaric sums and local factors}
Theorems~\ref{th:sum} and~\ref{th:strong} and
Corollary~\ref{cor:dictionary} prove (3). For (4), apply
\eqref{eq:l}--\eqref{eq:eps}, part~3 of Theorem~\ref{th:llc}
and \eqref{eq:jp} at finite places, and the formulas of
Section~\ref{sec:arch} at infinity. The local multiset identities
are those of Section~\ref{sec:gal}.

By Proposition~\ref{prop:globalpsi} each global dilation determines
the additive characters at all places. The product formula makes
the global multiplier independent of the dilation. The contragredient
is determined up to isomorphism. Finally Theorem~\ref{th:complete}
gives, for each $t\in\R$,
\[ \operatorname{mult}_T(t)=-\ord_{s=1+\ii t}\Lambda(s,\mathcal D) ,\]
since $p_T(s)\Lambda(s,\mathcal D)$ is regular and nonzero there.
This proves uniqueness of the pole multiset for all the stated choices.
\end{proof}

\subsection{The supercuspidal correspondence and cyclic base change}\label{sec:comparison-cyclic}

\sectionopening{In this subsection, we specify the theorems used
in the constructions of Sections~\ref{sec:sim}, \ref{sec:towers}
and~\ref{sec:direct-stop}.}

Both Theorems~\ref{th:sim} and~\ref{th:tower} use cyclic transfer
and the Galois representations of Proposition~\ref{prop:multiple}
at unramified places. The first uses Henniart's numerical theorem.
The second uses Lemma~\ref{lem:stop}.

The first two proofs of that lemma use Scholze~\cite[Thm.~12.1]{Sch}
or Henniart's cyclic base change theorem
\cite[\S1, pp.~138--139]{Hen90}. We specify their dependence on
Harris--Taylor and on the numerical theorem below.
Section~\ref{sec:direct-stop} deduces termination from the geometric
trace and the automorphic comparisons in Sections~\ref{sec:div-sep}
and~\ref{sec:first-orbital}. For $p\nmid n$ the elementary reduction in
Corollary~\ref{cor:tower-tame} avoids both results on termination
and the numerical theorem. Uniqueness then holds for $n\le 2p-1$.
With the numerical theorem, the results of class (a) below give
existence and uniqueness in every rank.

The construction of Section~\ref{sec:wild-auxiliary-tensor}
gives the fifth proof of termination by
Theorem~\ref{th:wt-stop}, relative to the geometric
comparisons and the local theorems in
Sections~\ref{sec:strict-poly}--\ref{sec:grp21}. Only the enlarged-family
specialization in Proposition~\ref{prop:wt-no-stop}
is used in this implication. The comparison
does not establish general automorphic transfer, the strong Artin
conjecture, Ramanujan bounds or the location of interior zeros.

\begin{corollary}\label{cor:comparison-tame}
For $K/\Q_p$ finite, the construction of Theorem~\ref{th:tower}
with the third proof of Lemma~\ref{lem:stop} gives a bijection
in every rank prime to $p$. In all ranks the same construction
without a termination hypothesis gives an injection. Its value
at each irreducible Weil representation $R$ with $\dim R\le 2p-1$
is determined by finitely many regular tests, character identities and pair factors.
\end{corollary}
\begin{proof}
The first two assertions are Corollary~\ref{cor:tower-tame}. For the
last, write $n=\dim R$.

If $n>1$, Proposition~\ref{prop:finite-force}
requires \eqref{eq:tower-cover} only for ranks
\[ 1\le r\le\lfloor n/2\rfloor\le p-1 . \]
All these ranks are prime to $p$, so the third proof of
Lemma~\ref{lem:stop} supplies the required finite towers. Each further
application concerns a strictly smaller rank. The character rule
settles rank one. This argument makes no surjectivity assumption
in rank $p$.
\end{proof}

\proofstep{Dependence on earlier theorems}
We classify the results used in Sections~\ref{sec:recognition}--\ref{sec:wild-auxiliary-tensor}
and \ref{sec:direct-stop}
according to dependence on the nonarchimedean
local Langlands correspondence in higher rank.
Here (a) denotes an input for which we have examined the
indicated argument without using that correspondence.
Class (b) records a result whose independence we take from
the source or a published account. These designations concern
the steps used here and do not certify every background theorem.
Class (c) denotes dependence on that correspondence. Local class field
theory and the archimedean parametrization are
available throughout.

The alternative constructions in Theorems~\ref{th:sim},
\ref{th:tower} and~\ref{th:point-correspondence} avoid class (c)
when the inputs indicated below are chosen. In particular they
do not assume the existence assertion of Theorem~\ref{th:llc}.
They still use earlier results of Harris and Taylor, Henniart or
Scholze as specified for each construction.
Proposition~\ref{prop:scalar-converse}
proves the required converse directly from mirabolic
restriction, multiplicativity, the local functional
equation and separation. Section~\ref{sec:sat} proves
the spherical rule independently of any correspondence in
higher supercuspidal rank. The following standard results on
representations of $p$-adic and adelic groups and on number fields
that involve no local Langlands parameters, namely \cite{Con}, \cite{Milne},
class field theory \cite{CFT}, \cite{Zel}, \cite{Mat}, \cite{GZ},
\cite{BZfirst}, \cite{Sol}, \cite{Muic}, \cite{CS}, \cite{GK}, \cite{GJ},
and \cite{JS85} are of class (a) wherever they are used
and are not repeated below.

Harris's notes \cite{Har96,Har} on the
correspondence are cited in Section~\ref{sec:sim} for terminology,
and before and in the proof of Proposition~\ref{prop:multiple} only
for the method of choosing the
second place and the conjugate self-dual twist, which the proof
carries out itself, and as a further reference for the cohomological
formulation; no result of theirs is used.
\begin{itemize}
\setlength\itemsep{2pt}
\item \emph{Finite lists with the numerical theorem}
(Theorems~\ref{th:recognition} and~\ref{th:sim}).

Class (a):
\cite{Tate} and \cite{Wed} on Weil groups and local factors,
\cite{CL,CLcorr,LabCM}, \cite{JPSS}, \cite{JS}, the stability of \cite{JS85}, the numerical
theorem and the Jacquet--Langlands finiteness of \cite{Num}, the
cyclic transfer of \cite{AC} and the twisted character formula of
\cite{LemTwist} in Lemma~\ref{lem:point-orbit},
the cohomological attachment of
\cite{Clo} used through Proposition~\ref{prop:multiple}, Henniart's
converse theorem \cite[\S1.4]{Hen} as proved above, and the global functional
equations of \cite{Cog} and \cite{Poonen}. The variants through
Proposition~\ref{prop:cyc} (which uses \cite{HLTT}) and through
\cite[Cor.~13.2]{Sch} are not used.

The statement of \cite[Ch.~1, Thm.~6.2, pp.~51--52]{AC}
allows general unitary central characters. Its globalization
on pp.~54--56 treats the trivial central character explicitly.
One cannot in general make a central character trivial by
a determinant twist, since an $n$-th power of a character
is trivial on $\mu_n(K)$. For the separate construction with
arbitrary unitary central character, use
Lemma~\ref{lem:lab-globalize} and Theorems~\ref{th:lab-single}
and~\ref{th:lab-local} in the order described after
Corollary~\ref{cor:tower-tame}. This construction uses the
trace comparison listed below in class (b).
\item \emph{Cyclic towers} (Theorem~\ref{th:tower}).

The theorems above
except the numerical theorem and the finiteness of the sets $X_R$,
together with \cite[Ch.~1, Prop.~6.9(i)]{AC} and
\cite[Prop.~6.6]{Num}, all of class (a), and the termination
Lemma~\ref{lem:stop}. The alternative derivation of
Lemma~\ref{lem:B} and Corollary~\ref{cor:ell-product}
in Section~\ref{sec:ell-cyclic} uses the tempered
lifting theorem and induced lift of \cite{AC},
the character formula of \cite{LemTwist} and the
segment and factor formulas of \cite{Zel,Hen,Wed},
all of class (a), together with the elliptic
orthogonality theorem of \cite[\S7.4]{WaldTw},
of class (b). This changes no global hypothesis.

For extensions split at infinity, the alternative
proof of global cyclic transfer in
Section~\ref{sec:ell-global} uses the trace
comparison of \cite{LabBC}, the global intertwiners
of \cite{ArIntro,ArDist} and the residual spectrum
of \cite{MWres}. We count these as class (b) for
their underlying proofs. The local construction in
Section~\ref{sec:ell-separate} then needs only the
Poincar\'e series globalization with one supercuspidal
factor, the global functional equation \cite{Cog},
the line induction and stability theorems
\cite{Tate,JS85}, twisted character integrability
and independence \cite[Ch.~1, Prop.~2.2 and
Lemma~6.3]{AC}, the character formula
\cite{LemTwist} and the local representation
and factor formulas above.

It avoids the tempered
lifting theorem, both parts of \cite[Ch.~1,
Prop.~6.9]{AC} and the elliptic product theorem.
The additional identification with Arthur and
Clozel's lift uses their tempered lifting theorem
and the preceding segment calculation.
Alternatively Section~\ref{sec:lab-strict}
proves the normalized tempered character
identity itself. It uses the trace Paley--Wiener
and Plancherel theorems in \cite{Choiy} and
the geometric limit and spectral expansion of
\cite[Cor.~3.3, Thm.~4.1]{FLM}, also of class (b).
It does not use the estimates for intertwining
operators in the later sections of that paper.
The second proof of Lemma~\ref{lem:stop} uses Henniart's 1990 theorem
\cite[\S1, pp.~138--139]{Hen90}. For the historical dependence
on the numerical theorem see \cite[\S1.11, pp.~502--503]{Num}
and Harris~\cite[abstract and p.~3]{HarInc}. The independent
derivation following Lemma~\ref{lem:stop} instead uses
\cite[Thm.~1.2, Props.~6.5--6.6 and \S7.14]{Num}, together
with the cyclic support calculation \eqref{eq:gram}.

The first proof uses Scholze's preliminary semisimple
assignment and \cite[Thms.~1.2(a),(b), 12.1(i),(ii),(v)]{Sch}.
For the cohomological input to Lemma~3.2(ii) there we may
use Proposition~\ref{prop:sch-geometric-input}. This retains
the geometric trace and the automorphic comparisons of
class (b), including discrete transfer for the residual case.
The argument for part (iv) after Theorem~\ref{th:tower}
avoids the appeal to Lemma~VII.2.4 of \cite{HT01}.
It uses neither bijectivity nor the comparison of pair factors.
The third proof, including Lemma~\ref{lem:joint-p-twist},
uses only Lemma~\ref{lem:B}, whose proof invokes
\cite[Ch.~1, Thm.~6.2, Props.~6.8, 6.9(i)]{AC} and
\cite[\S\S2.6, 2.8]{Hen}, together with the lemma of Section~\ref{tame:filtration}, which uses the
Jacquet--Langlands theorem of \cite[\S\S2.5--2.6]{Num}, and
\cite[Ch.~1, p.~62 and Lemma~6.10]{AC}; all are of class (a).
The fourth proof in Section~\ref{sec:direct-stop} uses
\cite[\S2, Lemma~8.1 and Thm.~9.3]{Sch},
of class (b) for the underlying geometric
and deformation-theoretic results.

The two-place
globalization in Lemma~\ref{lem:first-produce}
uses \cite[Props.~1.10.4(B) and 1.10.5(i)]{HL}
and \cite[Lemmas~4.4 and 4.6]{LabCM}.
Section~\ref{sec:first-orbital} gives the local
matching with integral lattice measures and the
passage from the geometric formula
\cite[Thm.~9.3]{Sch} to the selected identity, including
a division factor over the test prime. For the weighted sum of triples
we use \cite[Thm.~9.3]{Sch} in its stated generality.
We compare the support conditions with the unramified calculation
of \cite[Lemmas~17.2 and~18.1]{Kot92}, keeping track of the
possibly nonsplit factors and the rational norm issue of
\cite[Prop.~4.5.2]{ChiH}. It uses none of the results
of that paper involving local Langlands parameters.

For the two integral Dieudonn\'e conventions we use
\cite[Prop.~3.28 and Lemma~3.33]{MonOne} and
\cite[Cor.~2.2.7]{MonTwo}. The parallel calculation via
\cite{Rom,ALB} and \cite[Thm.~1.8(1)]{BSCompare}
retains Berthelot--Breen--Messing's comparison. We count
the cohomological inputs in class (b). We use the explicit
local theorems of \cite{StrLev,MieLev,IllNear,JannCont,SchCurve,GabPur,StComp}
at the stated level, also counting deep theorems such as absolute
purity in class (b). No property of a local Langlands parameter
enters the proof of rank drop.
\item \emph{The unaveraged local calculation}
(Theorem~\ref{th:point-correspondence}). Use the cyclic
transfer and finite induction tests above, together with
the geometric theorems of the fourth proof and the
Weil-equivariant connected and \'etale decomposition of
\cite[Prop.~5.1]{Sch}.

Lemma~\ref{lem:point-good} replaces
\cite[Thms.~5.3, 5.7]{Clo} here, retaining division
transfer and the coefficient trace comparison. This
variant therefore has theorems of class (b). It requires
neither the numerical theorem nor the assertion of
\cite[Thm.~2.7]{Sch}. In the proof starting from
finite lists, descent uses only the orbit
intersection of Lemma~\ref{lem:point-orbit},
\eqref{eq:point-res}, the finite twist choices
\eqref{eq:finite-orbit} and the absence of an
unramified line in higher supercuspidal rank.
For the latter one needs only the vanishing of
Corollary~\ref{cor:first-vanish} after the
unramified extensions.

For the spherical calculation
one uses \eqref{eq:first-test} with the spherical
unit over the same extensions. These two steps use
the field constructions in Theorem~\ref{th:first-powers}
and Corollary~\ref{cor:arbitrary-first}, independently
of the averaged trace formula on arbitrary supports. The character
extraction of Theorem~\ref{th:first-lines}, the
adjunction \eqref{eq:adjreg} and a local converse
are unnecessary for this proof.
In Section~\ref{sec:point-tame} we also
obtain integrality at every local supercuspidal
and a coefficient-independent bijection
before using any monomial matching. This proof
uses the same cohomological trace,
Corollary~\ref{cor:lab-Galois} for a free
unramified orbit, and the unitary trick of
\cite[\S5.3.1]{SerreNX}.

For the rationality
of the test we use \cite[Thm.~2.6]{Sch} and
\cite[Thm.~6.2.2]{Mieda}, counting the underlying
geometric theorems in class (b). No Hodge--Tate
comparison or automorphy lifting enters.
Sections~\ref{sec:point-swan}--\ref{sec:point-scalar}
give the full conductor calculation and partial
epsilon comparisons under their explicit hypotheses.
The proofs there use neither the conductor formula
of \cite{BHRam} nor the general reduction theorem
of \cite{KMRS}. For general epsilon factors
Corollary~\ref{cor:point-pairwise} uses the global
comparison for just two weak matches at a time,
with twist selection in Proposition~\ref{prop:point-marks}
by restriction at the marked place.

That last
step uses the earlier bijection. The finite-list
proof avoids this dependence by making its
selection in Proposition~\ref{prop:multiple}
at a good Frobenius instead.
For the extension to all supports in
Theorem~\ref{th:point-all} we also use the discrete
quotient theorem \cite{MWres} and the full division
transfer for a pair of full division places. The argument
in Lemma~\ref{lem:point-speh} deduces this case of
\cite[Thm.~V.1]{HT99} and \cite[Thm.~5.1]{BadGlob}
from Arthur's two-place formula \cite[Cor.~7.5]{ArGlobal}
and the local inner product formula
\cite[(6.4)--(6.7)]{ArEll}.
It also gives the local character identity needed here.
These inputs belong to
class (b). At complex places the normalizations of
\cite[\S I.1, p.~607]{MWres} use the archimedean
parameter description.

Neither the residual construction
nor the division comparison needs the nonarchimedean
supercuspidal correspondence. The rank-$n$ construction in
Theorem~\ref{th:point-patch} additionally uses the
Hodge--Tate comparison of \cite{LLZ}, coherent cohomology
of \cite{SuCoh} and real representation theory in
Section~\ref{sec:ht-marked}, also allowing theorems of
class (b). It uses no automorphy lifting theorem.

The additional monodromy assertion of
Theorem~\ref{th:point-full} uses
\cite[Thm.~10.4]{HT99}, \cite[Prop.~3.4, Lemma~4.1 and
Cor.~4.2]{TY}, \cite{SaiWt,DelWeil,BrCon,ConLoc} and
the elliptic character calculation
\cite[Lemma~6.7]{MieJL}, allowing theorems of class (b).
The proof replaces the appeal to the local correspondence in
\cite[Prop.~4.4]{TY} by the preceding construction and
the strict bounds of generic unitarity. This extra calculation
does not enter the proof of
Theorem~\ref{th:point-correspondence}.
\item \emph{The even-rank comparison}
(Theorems~\ref{th:one-line-even},
\ref{th:power-one-line} and~\ref{th:finite-line},
Corollaries~\ref{cor:one-line-equivalent}
and~\ref{cor:triple-line}).
The sufficient direction uses the standard theorems
of class (a) above, the ordinary cuspidal standard
function and the stated single-line hypothesis
or the finite sum bound \eqref{eq:finite-line}.

The necessary direction also uses the group-side
conductor inequality from \cite{LapCond,APcond}.
We checked the corrected-exponent deduction and
the transfer statement, and count their underlying
Plancherel and local Jacquet--Langlands theorems as
class (b). The final statement for the marked
families in the discussion of
Corollary~\ref{cor:triple-line} also has the
hypotheses of the weak products used there. Neither
direction of the criterion enters the local
correspondence constructions.
\item \emph{Auxiliary tensors} (Theorem~\ref{th:wild-conditional}).
The enlarged families use two split places.

The extension
of the restricted converse to one prescribed pair additionally
uses the archimedean cohomology and coefficient comparison
of \cite{VZ,LabCM,CLcorr} and \cite[Prop.~3.1.1]{HL}
in Theorem~\ref{th:trace-one}. We count these as class (b)
for their underlying proofs.
Class (a): \cite{HL}, \cite{AC}, \cite{Num}, \cite{BHK}~\S\S2.3--2.4,
\cite{JPSS}, \cite{JS}, the global functional equations of
\cite{Cog}, \cite{Wald}, \cite{AGRS}, the integral formulas recalled in \cite{CW}, \cite{BL}, class
field theory and the archimedean theorems; the first assertion of
the splitting rule \cite[\S2.6(f)]{BHK}, that a non-supercuspidal
lift is a product of $\ell$ supercuspidals of rank divided by $\ell$,
also follows from \cite[Ch.~1, p.~62 and Lemma~6.10]{AC}, of class (a),
although the appendix proof in \cite{BHK} invokes the
automorphic induction of Henniart and Herb, which we have not checked independently.

Class (b) includes the
unrestricted tower through Henniart's 1990
theorem, if used, and in the geometric variant
the geometric results used in Lemma~\ref{lem:half-weights}.
They include the Shimura datum and geometric fixed
point formula of \cite[\S\S8--9]{Sch}, the
characteristic-zero moduli and coefficient construction
of Lemma~\ref{lem:weighted-coeff}, and the
alteration and weight theorems of \cite{dJ,RZ}
used in Lemma~\ref{lem:integral-weights}. For the
descent of $\Pi^\vee$ to the similitude group,
the prescribed component at the split place $w$
may be ramified. Almost-everywhere matching would
be insufficient.

At $w$ the needed case of \cite[Cor.~10.1, p.~26]{Sch}
is derived in \eqref{eq:first-test} from
\cite[Thm.~9.3]{Sch} and separation away from $p$.
Theorem~\ref{th:first-powers} then gives the formula on
unramified supports. For the separation at rational primes split
in the chosen imaginary quadratic field see
\cite[Cor.~VI.2, p.~205]{HT99}. The initial hypotheses give
one supercuspidal pair. After the preparatory quadratic step
in Lemma~\ref{lem:half-weights} the pair splits into two
pairs, so an extra supercuspidal component is then available
away from the new division pair.

The published base change theorem of Harris and Labesse
\cite[Thm.~3.1.3, p.~24]{HL} does accept the hypothesis at a division
place, in the form that the Jacquet--Langlands transfer of the local
component be supercuspidal, for a cohomological representation, and
gives a weak base change with exact components at the split places
where the group is quasi-split; but it concerns the unitary group of
the algebra, not the similitude group, and its descent statement
\cite[Thm.~3.1.2]{HL} concerns the quasi-split unitary group and
matches only almost everywhere.

For the cuspidal representation in
Lemma~\ref{lem:half-weights} one uses a finite part $\pi_f$
on the similitude group of the algebra with division places
$x,x^c$, occurring in coefficient cohomology, with
$\pi_{w'}\simeq\Pi^\vee_{w'}$ away from this pair above rational
primes split in the chosen imaginary quadratic field
as in \cite[Thm.~10.5, p.~27]{Sch}, applied to $\Pi^\vee$. The other theorem is determination of the
component at one such rational prime by the components away
from it, as used in \cite[Cor.~10.1]{Sch}.
Section~\ref{sec:div-sep} proves both assertions
for these systems.

It replaces the passage through
\cite[Thm.~VI.1 through Lemma~VI.6]{HT99} by a
direct argument with coefficient traces and the
multiplicity-one theorem for the given division
transfer. In particular the proof does not require
the spherical base change map to distinguish the
nonsplit unitary classes. The underlying geometric
and automorphic trace comparisons, division transfer
and stable local transfer in \cite{KotSimple,CL,Clo,HL}
remain theorems of class (b) for this argument.
The construction of (WT) in Section~\ref{sec:wt-end}
additionally uses the crystalline assertion
$(\mathrm C_0)$ proved in Theorem~\ref{th:pd-strict}.

See
Proposition~\ref{prop:wt-no-stop} for the scope of
the splitting assertions used in that construction.
The finite criterion of Section~\ref{sec:finite-wt} also
uses the definite group comparison of
Proposition~\ref{prop:definite-pair} and the preliminary
geometric results above. Its arithmetic test is the
finite comparison argument of Faltings, proved here with
a trace field bound. For the single-tower descent of
Theorem~\ref{th:one-descent} we also use the good-place
construction of Proposition~\ref{prop:multiple}, with
multiplicity and a finite-order central character twist.
Here too the version of Lemma~\ref{lem:point-good}
suffices.

No statement of the conditional
automorphy lifting discussion in Section~\ref{sec:wt-move}
enters this criterion.
\item \emph{Congruence transport}
(Theorems~\ref{th:any-lift}, \ref{th:aux-transfer}
and~\ref{th:wt-test}). The local ring theorems are
\cite[Thm.~1.2.2]{KisICM} and the crystalline
quotient, including smoothness of the entire generic
fiber, in \cite[Thm.~3.3.8]{KisDef} and \cite[\S1.4, pp.~25--26]{BLGGT}. These are
distinct from the global automorphy theorems in that
paper. Use the comparison, archimedean multiplicity
and geometric theorems of Section~\ref{sec:ht-marked},
the local crystalline and ramification results of
\cite{BooLev,Bartlett,BrCon} and the results used in
Theorem~\ref{th:pd-strict}, all counted as class (b)
for the underlying proofs.
The finite image argument uses \cite[Thm.~0.6 and Prop.~2.3(b)]{LP}
and the bound on dual mod $\ell$ cohomology of
\cite[Thm.~5.3.1]{Car}. For the marked types and the
global duality calculation see \cite[Prop.~3.1]{PasType}
and \cite[I, Thms.~4.10 and 5.1]{MilADT}, respectively. The second proof of crystallinity
after Proposition~\ref{prop:aux-geo} uses
\cite[Thm.~2.1.1]{BLGGT} instead. This class (c) alternative
is unnecessary for the preceding argument.
In Theorem~\ref{th:pd-strict} we
use the finite-height and period comparisons
of \cite[(2.1.3), (2.1.7)--(2.1.9) and
Prop.~2.1.10(1)]{BartBK} and \cite[Lemma~4.26]{BMS},
the tilt and period comparisons of
\cite[\S\S4, 6.3 and 9.1]{BrCon}, the fundamental
exact sequence from \cite[Th\'eor\`eme~5.3.7(ii)]{FontPer}, density
\cite[Th\'eor\`eme~1(iii)]{ColDens} and the same
local crystalline lifting rings as above.
The proof for regular weights and strict polygons
in Sections~\ref{sec:strict-poly}--\ref{sec:grp21} follows
\cite[\S\S3--6]{DF} with the changes explained there. The global patching and
change of inertia are proved here. Cyclic induction
and descent use \cite{AC}. No lifting assertion of
Section~\ref{sec:wt-move} enters these arguments.
\end{itemize}

\subsection{Proofs of the global applications and the role of the hypotheses}\label{sec:conditional-table}

\sectionopening{In this subsection, we trace the proof of
Proposition~\ref{prop:intro-marked} and its use in
Theorems~\ref{th:intro-transfer} and~\ref{th:intro-tempered}.
We distinguish the hypotheses used in intermediate results
from the open conditions in separate arguments.}

\proofstep{Construction of marked products}
The proof of Proposition~\ref{prop:intro-marked} proceeds in
the following order.
\begin{enumerate}
\item Use the direct termination argument of
Theorem~\ref{th:first-stop} in Corollary~\ref{cor:first-all}
for unrestricted preparation. Theorem~\ref{th:first-lines}
computes the characters after the local splitting steps.
Proposition~\ref{prop:first-temp} applies to the regular
cuspidal factors. In Lemma~\ref{lem:product-galois} the
comparison in the proof of Theorem~\ref{th:sph-to-par} is used with the
cohomological multiplicity, using Proposition~\ref{prop:sch-sph}
for the spherical comparisons. Irreducibility and
Theorem~\ref{th:global-power} then remove the multiplicity.
This step does not require the general assertion $(\mathrm U)$
or the auxiliary square of Theorem~\ref{th:wt-stop}.
\item Theorem~\ref{th:pd-strict} proves $(\mathrm C_0)$ using
the period and deformation results listed under congruence
transport in Section~\ref{sec:comparison-cyclic}.
Proposition~\ref{prop:aux-geo} verifies the three family hypotheses of
Theorem~\ref{th:any-lift} for the chosen classes. At each congruence,
Lemmas~\ref{lem:aux-image} and~\ref{lem:aux-common} give the
residual image and common component conditions, respectively.
\item Proposition~\ref{prop:wt-clear} prepares the pair.
Lemma~\ref{lem:wt-start} gives a second pair with a known product.
Theorem~\ref{th:kw-replace} preserves both existence questions.
Proposition~\ref{prop:cong-edges} joins the two resulting pairs.
Order this path starting at the known product. At each step
the product already constructed supplies the hypothesis of
Lemma~\ref{lem:aux-common}, and Theorem~\ref{th:aux-transfer}
gives existence at the next vertex. Theorem~\ref{th:one-descent}
allows the auxiliary field to vary from step to step. This proves
Theorem~\ref{th:wt-test} for the indicated types.
\end{enumerate}
Taking $d_\phi=s$ and $d'_\phi=p^2s$ for a single sufficiently
large $s$ prime to $pp'$ completes the proof of
Proposition~\ref{prop:intro-marked}. Corollary~\ref{cor:marked-steps}
records the uniform choice separately.

\proofstep{Proof of Theorem~\ref{th:intro-transfer}}
In Proposition~\ref{prop:regular-product-adm} the ranks and
the nonspherical places of $X,Y$ are fixed first.
Proposition~\ref{prop:intro-marked} gives initial types avoiding
these places. Enlarging the types restricts the two families.
We impose both converse thresholds before choosing the steps.
For each pair of tests Theorem~\ref{th:first-shape} gives
unitarity and the finite $L$- and $\eps$-factor identities for all character twists. The first application of
Corollary~\ref{cor:two-split-converse} gives a weak tensor
of $Y$ with the smaller test $\tau$. Proposition~\ref{prop:first-temp}
gives temperedness of $\tau$ at the good places, so
Lemma~\ref{lem:regular-product-shifts} gives unitarity for the
second application. Neither application uses
Theorem~\ref{th:intro-tempered}.

For the support comparison in Theorem~\ref{th:regular-product-support},
we return to the original larger family after constructing the
intermediate product. This permits variation at the chosen
place even when $Y$ ramifies there. At this stage
Theorem~\ref{th:point-strong}, using
Theorems~\ref{th:point-correspondence} and~\ref{th:point-full},
identifies the local parameters with monodromy of the marked
products already constructed.
Theorems~\ref{th:regular-product-exist} and~\ref{th:regular-product-finite}
give existence and simultaneous occurrence of the prescribed
finite constituents. At infinity the pole comparison uses
Theorem~\ref{th:regular-product-nonzero}, which is independent
of marked products. Theorem~\ref{th:regular-product-all}(3)
identifies the ordered quotient when all three sums are unitary.

\proofstep{Proof of Theorem~\ref{th:intro-tempered}}
Theorem~\ref{th:regular-product-height} compares the tensor
powers supplied by Theorem~\ref{th:intro-transfer}.
Theorem~\ref{th:regular-product-all}(2) propagates temperedness.
Proposition~\ref{prop:regular-product-square} and
Theorems~\ref{th:regular-product-six} and~\ref{th:regular-product-seven}
give the rank bounds. For ranks at least three the square
argument uses \cite[Cor.~5.8]{TakedaSquare},
\cite[Thms.~5.2, 6.2]{Belt} and \cite[Thm.~1.1]{ShaSquare}.
The character hypothesis in rank seven
remains part of the statement.

Thus marked products are a proved intermediate assertion in
both arguments. We retain them as a hypothesis in the intermediate
theorems to make the dependence on the prime-rank construction
explicit. We use the external theorems listed in
Section~\ref{sec:comparison-cyclic}, including those of class (b).

An entry marked \emph{open} in the table denotes a hypothesis
not established here. None of those entries is used in
Proposition~\ref{prop:intro-marked}, Theorems~\ref{th:intro-transfer},
\ref{th:intro-tempered} and~\ref{th:comparison},
or the alternative constructions of
Theorems~\ref{th:sim}, \ref{th:tower} and~\ref{th:point-correspondence}.

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
Statement & Hypothesis & Proved in \\
\midrule
\endfirsthead
\toprule
Statement & Hypothesis & Proved in \\
\midrule
\endhead
\bottomrule
\endfoot
Theorem~\ref{th:comparison} & supercuspidal correspondence &
\cite[\S\S1.1--1.3]{Hen}; alternatively Theorems~\ref{th:sim},
\ref{th:tower}, \ref{th:point-correspondence} \\
Theorem~\ref{th:sim} & numerical theorem & \cite[Thm.~1.2]{Num} \\
Theorem~\ref{th:tower} & Lemma~\ref{lem:stop} &
proofs in Section~\ref{sec:towers}; Corollary~\ref{cor:tower-tame}
($p\nmid n$); Corollary~\ref{cor:first-all}; Theorem~\ref{th:wt-stop} \\
Theorem~\ref{th:wild-conditional} & (WT) &
Corollary~\ref{cor:wt-end}, from Theorem~\ref{th:wt-test};
Proposition~\ref{prop:wt-no-stop} removes the use of
Corollary~\ref{cor:first-all} \\
Theorem~\ref{th:wild-conditional} & analytic theorems over admissible
fields & Corollary~\ref{cor:two-split-converse},
Lemma~\ref{lem:square-lines}, Section~\ref{sec:exact-parahoric} \\
Proposition~\ref{rank:drop} & auxiliary square &
Theorem~\ref{th:wild-conditional} and Corollary~\ref{cor:wt-end} \\
Proposition~\ref{rank:clean} & cyclic support rules &
\cite[Ch.~3, Thms.~4.2, 5.1]{AC}, Lemma~\ref{lem:B} \\
Propositions~\ref{prop:first-family}, \ref{prop:second-family} &
items 1--6 of Section~\ref{sec:wild-auxiliary-tensor} &
Lemmas~\ref{lem:cyclic-types}, \ref{lem:unitary-exact},
Proposition~\ref{prop:global-two},
Corollary~\ref{cor:two-split-converse}; item~2 by (WT) \\
Theorems~\ref{th:wt-test}, \ref{th:aux-transfer} & $(\mathrm C_0)$ &
Theorem~\ref{th:pd-strict} \\
Lemma~\ref{lem:aux-common} & weak tensor for the first pair &
Lemma~\ref{lem:wt-start} and induction along the path of
Proposition~\ref{prop:cong-edges} by Theorem~\ref{th:aux-transfer} \\
Theorem~\ref{th:any-lift} & geometric hypotheses, adequacy
and common components &
Proposition~\ref{prop:aux-geo}, Lemmas~\ref{lem:aux-image}
and~\ref{lem:aux-common} \\
Corollary~\ref{cor:first-hook} & existence of an isobaric weak tensor &
Theorem~\ref{th:wt-test} \\
Theorem~\ref{th:wt-stop}, Corollary~\ref{cor:wt-llc} &
hypotheses of Proposition~\ref{prop:wt-no-stop} &
Proposition~\ref{prop:wt-no-stop}, Theorem~\ref{th:pd-strict},
relative to cited theorems \\
Proposition~\ref{prop:intro-marked} & prime-rank construction and
$(\mathrm C_0)$ & Theorems~\ref{th:wt-test} and~\ref{th:pd-strict},
Corollary~\ref{cor:marked-steps} \\
Intermediate results from Proposition~\ref{prop:regular-product-adm}
through Corollary~\ref{cor:regular-product-low} & marked products
where stipulated & Proposition~\ref{prop:intro-marked} \\
Theorem~\ref{th:intro-transfer} & weak transfer and local realization &
Theorems~\ref{th:regular-product-exist}, \ref{th:regular-product-finite}
and~\ref{th:regular-product-all} \\
Theorem~\ref{th:intro-tempered} & tensor powers and exponent bounds &
Theorems~\ref{th:regular-product-height}, \ref{th:regular-product-all}
and Corollary~\ref{cor:regular-product-low} \\
Theorem~\ref{th:ps-compat} & (T), (D) & Proposition~\ref{prop:cm-T}
(CM families) \\
Theorem~\ref{th:ps-compat} & (U) &
With multiplicities in the proof of Theorem~\ref{th:sph-to-par};
division for the marked prime ranks by Theorem~\ref{th:marked-irr}.
Open in general \\
Theorems~\ref{th:sph-to-par}, \ref{th:marked-irr},
Corollary~\ref{cor:marked-tensor} & $(\mathrm U_{\rm mult})$ &
Proposition~\ref{prop:sch-sph} for its two marked pairs and specified CM fields \\
Theorems~\ref{th:par-interpolation}, \ref{th:varmulti} &
(C1) and the variants of (C2), (C3), (C5) &
Corollary~\ref{cor:C1-cm}, Lemma~\ref{lem:bounded-loss} in place of
(C2), and normalized traces with variable multiplicities in the
proof of Theorem~\ref{th:sph-to-par} \\
Theorem~\ref{th:pc-unip} & (C1)--(C5) & (C1) by
Corollary~\ref{cor:C1-cm}; (C2)--(C5) open; not used later \\
Theorem~\ref{th:pc-ihara} & (P1)--(P5) & applied in
Theorem~\ref{th:tw-patch}; (P4) by Proposition~\ref{prop:tw-ihara} \\
Theorems~\ref{th:tw-patch}, \ref{th:tw-autom} & dimension and component
hypotheses & Proposition~\ref{prop:tw-ihara} for the auxiliary
places with trivial residual restriction and the specified
congruence on $q_v$ \\
Proposition~\ref{prop:rank-reduction} & restricted rank-$m$ assertion &
Corollary~\ref{cor:two-split} via
Proposition~\ref{prop:paired-sections}. The reduction then gives
Corollary~\ref{cor:two-split-converse} \\
Theorems~\ref{th:one-line-even}, \ref{th:power-one-line},
\ref{th:finite-line}, Corollaries~\ref{cor:one-line-equivalent},
\ref{cor:triple-line} & one-line growth; finite-sum bound &
open in general; for triples over $\mathcal F_{\rm cyc}$ see Theorem~\ref{th:up-finite} and Corollary~\ref{cor:triple-line} \\
Proposition~\ref{prop:large-m-conditional},
Corollary~\ref{cor:decay-second} & operator and reproduction bounds &
Theorem~\ref{th:poisson-norm}, under the one-line hypothesis; open \\
Deductions from weak existence in Part~\ref{part:tempered} &
weak existence over an arbitrary number field & open in general; Theorem~\ref{th:up-finite} over $\mathcal F_{\rm cyc}$ \\
Propositions~\ref{prop:wt-move}, \ref{prop:wt-descent},
Corollary~\ref{cor:wt-link}, Theorem~\ref{th:wt-assembly} &
(AL); class (c) & open; not used later \\
\end{longtable}}

\proofstep{Order of the arguments}
For the unrestricted preparation in Theorem~\ref{th:wt-test}
we use Corollary~\ref{cor:first-all} with the geometric proof
of termination in Theorem~\ref{th:first-stop}. This proof precedes
the construction of weak products and does not invoke it.
Conversely, for the proof of termination using auxiliary squares,
Proposition~\ref{prop:wt-no-stop} removes the use of
Corollary~\ref{cor:first-all} for the enlarged types.
The preliminary towers of Section~\ref{rank:tower} do not use
Proposition~\ref{rank:drop}. No consequence of marked products
enters the proof of Corollary~\ref{cor:marked-steps}.

\subsection{Existence, compatibility and uniqueness}\label{sec:comparison-uniqueness}

\sectionopening{In this subsection, we separate the arguments for existence,
preservation of pair factors and uniqueness in Theorems~\ref{th:sim}
and~\ref{th:tower}.}

We use Henniart's paper~\cite{Hen}
only through its \S\S2.4, 2.6 and~2.8, which classify and compute the factors of
Weil--Deligne representations and recall those of \cite{JPSS} on the
representation side. For the converse of \cite[\S1.4]{Hen}
we gave a proof in Section~\ref{sec:local-converse}.
No correspondence theorem from that paper is used in
these two constructions.

\begin{lemma}\label{lem:compare-small}
Let $b\ge1$ be an integer. For a fixed $p$-adic field $K$ let
$f,g$ send irreducible Weil classes to supercuspidal classes of the
same rank. Suppose both maps satisfy the character rule and preserve
the pair gamma factors for a fixed nontrivial $\psi$. Suppose that
every supercuspidal of finite-order central character and rank
$r\le b$ occurs in the image of $f$. Then
\[ f(R)\simeq g(R)\qquad(\dim R\le 2b+1). \]
\end{lemma}
\begin{proof}
Argue by induction on $n=\dim R$.

The maps agree in rank one.
For $1<n\le2b+1$ and every supercuspidal $\tau$ with finite-order
central character and rank $1\le r\le\lfloor n/2\rfloor$, choose
$S$ with $f(S)=\tau$. Then $g(S)=\tau$ by induction. Thus
\[ \gamma(1/2,f(R)\times\tau,\psi)=\gamma(1/2,R\otimes S,\psi)
       =\gamma(1/2,g(R)\times\tau,\psi) . \]
Since $r<n$, these values are finite and nonzero by the factor
formula for unequal supercuspidal ranks. Proposition~\ref{prop:scalar-converse}
with $c=1$ concludes the induction.
\end{proof}

We indicate the theorems used for each property of the two maps.
\begin{itemize}
\setlength\itemsep{2pt}
\item \emph{Existence of the partner of a Weil class.} Brauer spanning
as proved in Lemma~\ref{lem:finite-brauer}, the weak matches of Lemma~\ref{lem:globalize}
built on Proposition~\ref{prop:multiple} (\cite{Clo}, \cite{CL,CLcorr,LabCM},
\cite{AC}, \cite{JS}), the comparison of Lemma~\ref{lem:common}
(\cite{Cog}, \cite{Poonen}, Proposition~\ref{prop:ramind}) and the
isometry of Theorem~\ref{th:recognition} (\cite{Wed}). Class (a).
\item \emph{Dimension, conductor and central character.} The degree
in Theorem~\ref{th:recognition}, the argument of
Corollary~\ref{cor:numeric} (\cite{Wed}), and
Lemma~\ref{lem:weak-det} (\cite{Tate,CFT,Milne}).
Class (a).

\item \emph{Twists, duals and the rule for lines.} Closure of the
finite collections under twist and dual, the trivial weak match and
Lemma~\ref{lem:art}. Class (a).
\item \emph{$L$- and epsilon factors of pairs.} Lemma~\ref{lem:common}
for the fixed additive character, with one high twist per
finite list using Propositions~\ref{prop:stable} and~\ref{prop:autstab}
(\cite[(2.3.1)]{Tate}, \cite{JS85}, \cite[\S\S2.6, 2.8]{Hen}).
Then Lemma~\ref{lem:scalejp} and \eqref{eq:scale} give the
identities for all other characters. Class (a).

\item \emph{Consistency of finite constructions.} Finiteness of $X_R$
from \cite[\S\S2.5--2.6]{Num}, which uses the Jacquet--Langlands
correspondence, class (a); in Theorem~\ref{th:tower} the finite
candidate sets from \eqref{eq:adjreg} use
Lemmas~\ref{lem:B}, \ref{lem:globalize} and~\ref{lem:common}
and strong cyclic lifting \cite[Ch.~1, Prop.~6.9(i),
Ch.~3, Thm.~5.1]{AC}, class (a).
The finite-quotient count of
Corollary~\ref{cor:finite-quotient} uses the same theorems
and Lemma~\ref{lem:finite-brauer}. The other proof
of \eqref{eq:adjreg} uses Lemma~\ref{lem:adjoint}
and Theorem~\ref{th:strong}.
\item \emph{Surjectivity.} In Theorem~\ref{th:sim}, the numerical
theorem \cite[Thm.~1.2]{Num}, class (a).

In Theorem~\ref{th:tower},
Lemma~\ref{lem:stop} follows from \cite[Thm.~12.1]{Sch}
with Proposition~\ref{prop:sch-geometric-input}, of class (b),
or through Henniart's 1990 theorem,
class (b), which by \cite[abstract and p.~3]{HarInc} rests on the numerical
theorem. Corollary~\ref{cor:first-all} supplies another
class (b) proof using only the earlier global trace and descent
results of \cite{Sch} in addition to the local geometry and
globalization specified there. Theorem~\ref{th:wt-stop}
gives a fifth proof from the auxiliary square, including
the class (b) theorems specified for congruence transport
and the local period theorems of Corollary~\ref{cor:pd-llc}.

In ranks prime to the residue characteristic the third
proof of Lemma~\ref{lem:stop} uses only class (a) theorems
(Corollary~\ref{cor:tower-tame}). In every rank, surjectivity of the
injection of that corollary also follows from \cite[Thm.~1.2]{Num} as
in Corollary~\ref{cor:numeric}, class (a). This uses the numerical
theorem, which the second proof of Lemma~\ref{lem:stop} uses anyway.
So every assertion of Theorem~\ref{th:tower} holds with class (a)
results alone. Theorems of class (b) are needed here only when avoiding the
numerical theorem in ranks divisible by the residue characteristic,
here and, through this assertion in lower ranks, in the next.

\item \emph{Uniqueness.} Apply Lemma~\ref{lem:compare-small}
with $b=p-1$ to the injection of Corollary~\ref{cor:comparison-tame}.
This gives uniqueness through $2p-1$ without the numerical theorem.
With that theorem we may take $b$ arbitrarily large. Here we use
the half-rank method of Jacquet and Liu~\cite[Thm.~1.3, p.~3]{JacLiu}.
Section~\ref{sec:local-converse} proves the version with a common
scalar needed here.
\end{itemize}
\subsection{Comparison with the arithmetic tensor curve}\label{sec:related-curve}

\sectionopening{In this subsection, we compare the normalizations
of Section~\ref{sec:comparison-normalization} and the applications
of Section~\ref{sec:intro-products} with the results of OpenAI.}

\proofstep{Local parameters}
For a unitary cuspidal representation $\pi$, the local reciprocity
theorem of~\cite[Thm.~1.1, p.~2]{openaiATC8} uses the dual
coefficient $P_\pi=V_\pi^\vee$ and gives
$D_v(P_\pi)\simeq\rec_{F_v}(\pi_v)$. Its formulation uses the local correspondence
of Harris and Taylor and of Henniart~\cite[\S2.2, p.~8]{openaiATC8}.
For a later proof of this local correspondence see
Scholze~\cite[Thms.~1.2, 12.3 and 14.1]{Sch}.
The constructions in Theorems~\ref{th:sim}, \ref{th:tower}
and~\ref{th:point-correspondence} address the prior question of
constructing the local map itself.

\proofstep{Global applications}
The uniqueness theorem of~\cite[Lemma~15.1, p.~53]{openaiATC8}
allows real twists and uses only first Satake traces at places of
degree one outside a set $D$ containing the nonspherical places, with
\[
  \sum_{\substack{v\in D,\ f_v=1\\q_v\le H}}q_v^{-1}
       =o(\log\log H),
\]
where $f_v$ is the absolute residue degree. The argument of
Theorem~\ref{th:intro} uses the full Euler polynomials and
the classical boundary theorem. For the comparison with
Theorem~\ref{th:intro-poles}, the completed functions in
\cite[(1.1), Thm.~1.1, pp.~1--2]{openaiATC4} and
\cite[Thm.~11.1, p.~37]{openaiATC7} include $Q^{s/2}$.
Removing it gives $Q^{(1-s)/2}/Q^{s/2}=Q^{1/2-s}$ as in
\eqref{eq:fe}.

Theorem~15.3 of~\cite[p.~55]{openaiATC8} treats algebraic operations
on isobaric sums allowing real twists. Its irreducibility assertion for
the full induced representation concerns unitary inputs.
In particular, tensor products there and temperedness in
\cite[Thm.~1.2, p.~2]{openaiATC7} are stated over arbitrary number fields.
Theorems~\ref{th:intro-transfer} and~\ref{th:intro-tempered} concern CM
and totally real fields and use the prime-rank families of
Section~\ref{sec:regular-product}.

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}